\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Payoff Correlation and the Typical Number of Nash Equilibria},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\newcommand{\paperversion}{1.4}
\newcommand{\paperdate}{18 December 2026}
\newcommand{\repourl}{https://github.com/tatashbar/payoff-correlation-typical-number-nash-equilibria}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\ \nolinkurl{#1}}}
\allowdisplaybreaks[2]
\newcommand{\contentsgroup}[1]{\par\addvspace{8pt}\noindent\textbf{#1}\par\nobreak\vskip1pt}
\newcommand{\partheading}[2]{%
  \clearpage
  \addtocontents{toc}{\protect\contentsgroup{#1\quad #2}}%
  \begin{center}\large\bfseries #1\\[2pt] #2\end{center}\par\nobreak\medskip}
\title{Payoff Correlation and the Typical Number\\ of Nash Equilibria}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version \paperversion, \paperdate}
\begin{document}
\maketitle
\begin{abstract}
Consider an $n$-action bimatrix game with independent cells and standard Gaussian payoffs of within-cell correlation $r$. We count all pure and mixed Nash equilibria. We prove the formula for the exponent of the expected count on $[-1,1]$, and we prove that, for each fixed $-1<r\le1$, the count grows exponentially with high probability while its normalized logarithm stays a fixed amount below that exponent. The mean exponent agrees with the annealed calculation of Berg and Weigt, and the replica calculation of Berg predicted the gap. The positive lower bound is uniform on $[0,1]$. For $|r|<1$ the normalized log count concentrates around its expectation; our text ``Concentration of the Number of Nash Equilibria in Gaussian Bimatrix Games Across the Full Correlation Range'' (version 1.2, doi:10.5281/zenodo.25365353) extends this to the closed interval $[-1,1]$. If each game is weighted in proportion to its number of equilibria, then for $|r|<1$ the normalized log count concentrates exponentially about a continuous rate $c_\star(r)>\beta(r)$, where $\beta(r)$ is the exponent of the mean; under the original law such games are exponentially rare. For $|r|<1$ a signed block comparison bounds the oscillation of the mean log count per action across dimensions, and we prove convergence of a smoothed pressure, the expected logarithm of the conditional mean count after independent Gaussian noise is added to the payoffs, when that noise is sufficiently strong; whether the mean log count itself converges at general fixed correlations remains open. Near zero sum, put $\epsilon=1+r$. There is an $\epsilon_0>0$, whose value the proof does not give, such that for each fixed $0<\epsilon<\epsilon_0$ the log count per action converges in probability and almost surely to a limit $s$, with $s=\epsilon/2-\epsilon^2/4+(29/48-\pi/4)\epsilon^3+O(\epsilon^4)$, and, with high probability, a uniformly chosen equilibrium in a game drawn first has support share within any fixed tolerance of $p_s=1/2-\epsilon/2+(7/8-\pi/4)\epsilon^2+O(\epsilon^3)$; the constants in these $O$-terms are not computed. An entropy inequality for two copies gives the lower bound, and conditioning successively on Gaussian matrix images gives the matching upper bound, the count on a window of support sizes and the limiting empirical law of strategies and scores. A separate shrinking-window analysis gives the critical mean and the localization of all equilibria simultaneously. At nonnegative correlations we determine the small-support exponent through order $p$ as the support fraction $p$ decreases, uniformly up to identical payoffs. At identical payoffs, computer-assisted rational certificates show that the log count per action is at most $.3608$ with exponentially high probability, while the exponent of the mean exceeds $.3615$, and a rotation argument bounds the average variance of the log count per action over dimensions $N$ to $2N$ by $O(1/\log N)$. At $r=0$ the model is the independent Gaussian game, whose typical rate is identified with computer assistance in our paper ``The Typical Number of Nash Equilibria in Gaussian Bimatrix Games'' (version 1.5, doi:10.5281/zenodo.25341317). Taking computer-assisted results of that paper (its Lemma~4, Theorem~5, Lemmas~10--11 and exterior comparisons) as hypothesis (H), we show that the typical rate exists near independence and equals the value of a stationary branch, whose slope at zero is $0.12867234$ to eight digits by a computer-assisted enclosure. Interval calculations validate an increasing, strictly concave stationary value and a decreasing candidate support share on $[-0.60,1]$, and a signed determinant estimate shows that the transfer test holds along this branch. Two additional global comparisons suffice to identify that value with the typical rate at a fixed correlation. At $r=-9/20$ both are proved with computer assistance in our text ``The Typical Number of Nash Equilibria in Gaussian Bimatrix Games at Correlation $-9/20$'' (version 1.1, doi:10.5281/zenodo.25370097). Using them we show that, along every deterministic sequence of correlations tending to $-9/20$, the log count per action converges almost surely to the stationary value, which lies in $(.1981269210,.1981269238)$, and that at $-9/20$ a uniformly chosen equilibrium in a game drawn first has support share converging in probability to a limit in $(.33469910,.33469922)$. By a further result of that text the identification extends to an open interval about $-9/20$, on which the typical rate is increasing and strictly concave; the proof does not give the length of this interval. At the other correlations of the branch, apart from the neighborhood of independence under (H), the identification remains open. In our companion text ``Finite-Variance Universality for the Typical Number of Nash Equilibria'' (version 1.3, doi:10.5281/zenodo.25362771) we compare the count for independent payoffs with a general finite-variance law with a smoothed Gaussian integral. In our text ``The Dimension Limit for the Number of Nash Equilibria in Gaussian Bimatrix Games'' (version 1.0, doi:10.5281/zenodo.25400153) we prove conditions that any failure of convergence of the mean log count per action must satisfy; that text does not prove convergence, and whether the limit exists at every correlation remains open. The paper has not yet been peer reviewed.
\end{abstract}


\clearpage
\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage
\section{The count in a typical game}\label{sec:intro}
Let $X,Y$ be independent $n\times n$ arrays of independent standard normal entries and set
\[
 A=X,\qquad B=rX+\sqrt{1-r^2}\,Y,\qquad -1\le r\le 1 .
\]
An equilibrium is a pair of probability vectors $(\sigma_1,\sigma_2)$ such that each positive coordinate is a best reply to the other vector, under $A\sigma_2$ for rows and $B^\top\sigma_1$ for columns. Write $N_n(r)$ for the number of such pairs and $Z_{n,k}$ for the number with $k$ positive coordinates on each side. Genericity of each marginal Gaussian matrix gives equal support sizes, strict off-support comparisons and uniqueness per support pair, also at $r=\pm1$. Thus by existence \cite{nash}
\[
 1\le N_n(r)=\sum_{k=1}^n Z_{n,k}\le\binom{2n}n\le4^n .
\]
All logs are natural, $\log 0=-\infty$, and probabilities concern the game unless the sampling rule is specified. Write
\[
 L_n(r)=\frac{\log N_n(r)}n,\qquad
 \beta(r)=\lim_{n\to\infty}\frac{\log\mathbb E N_n(r)}n .
\]
We use $s(r)$ for a probability limit of $L_n(r)$ wherever one is established, and $\mathcal S$ for a stationary value. The exponent $\beta$ is computed in Theorems~\ref{thm:annealed}--\ref{thm:anneal-symmetric}. A game-first equilibrium is uniform within a game drawn from its original law. A property with count $Z$ then has probability $\mathbb E[Z/N_n]$. The pooled probability $\mathbb E Z/\mathbb E N_n$ gives more weight to games with many equilibria.

\begin{theorem}[Exponential growth and separation]\label{th:growth}
For every fixed $-1<r\le1$ there are $b(r),c(r)>0$ such that
\[
 \Pr\{b(r)\le L_n(r)\le\beta(r)-c(r)\}\longrightarrow1 .
\]
The probability of violating the lower bound tends to zero uniformly on $[0,1]$ for a common $b>0$. In particular, the zero-sum game is the only point in $[-1,1]$ at which subexponential total growth occurs with high probability. At each fixed $r>-1$, with probability tending to one an exponentially small fraction of equilibria have either support fraction sufficiently close to zero or sufficiently close to one.
\end{theorem}
\begin{proof}
For $-1<r<0$ use Theorem~\ref{thm:negative}. For $0\le r<1$ take $p$ small enough for Theorem~\ref{th:linear} with tolerance $1/2$ and Corollary~\ref{cor:uniformfine} with tolerance $1$. For each fixed $r$ the two high-probability bounds intersect. With $L=\log(1/p)$ they give
\[
 A_p(r)/p\ \ge\ \frac{2rL+\log L}{2(1+r)}-1\ \ge\ \tfrac12\log L-1 .
\]
Continuity extends this deterministic bound to $r=1$. Fix $p$ still smaller so $\tfrac12\log L>2$. The uniform conclusion of Corollary~\ref{cor:uniformfine} now gives a common $b=p(\tfrac12\log L-2)>0$. Theorem~\ref{th:quality} supplies the upper gap throughout. At zero sum the equilibrium is unique almost surely. For the last assertion, the number in the two support tails is at most $2(n+1)e^{2nH(\delta)}$ by uniqueness per support pair, with $H$ binary entropy and tail width $\delta$. Choose $2H(\delta)<b(r)$.
\end{proof}

\smallskip
{\small\textit{Status.} Version \paperversion, \paperdate. Not yet peer reviewed. Theorems~\ref{th:growth} and~\ref{th:zero-law}, the concentration results of Part~II and the boundary results are proved analytically, without computer assistance and without hypothesis (H) below; so are the count-weighted law (Theorem~\ref{intro:weighted}), the dimension comparisons of Part~III and the concentration results at identical payoffs in Part~VII; the proof of Theorem~\ref{th:zero-law} gives no numerical value of its interval. At identical payoffs Proposition~\ref{prop:cap} and Theorem~\ref{th:totalcap} are computer assisted: they rest on rational certificates. The results at $r=-9/20$ in Part~XI are computer assisted. Theorem~\ref{fixed:rate} identifies the typical rate at $-9/20$, and Corollary~\ref{fixed:interval} on an open interval about $-9/20$ whose length the proof does not give; both rest on the computer-assisted global comparisons of \cite{exact}. The local typical rate near independence (Theorems~\ref{th:main} and~\ref{th:strength}) is conditional on (H), which consists of computer-assisted results of \cite{gaussian}, and uses a computer-assisted enclosure (Theorem~\ref{thm:scalarresponse}). Section~\ref{sec:howdone} states the status of each claim.}

\subsection{Concentration and the role of the mean logarithm}
For every $r_*<1$ and every deterministic sequence $|r_n|\le r_*$ we prove
\[
 L_n(r_n)-\mathbb E L_n(r_n)\longrightarrow0
\]
almost surely under any coupling across dimensions and in every finite $L^a$.
Theorems~\ref{th:vcon} and~\ref{th:vexp} give inverse-power bounds of every order on the two tails and an exponential bound on the upper tail. A row of $A$, given the other payoff matrix, has a mean chosen from the very matrix that determines the column player's best replies. The proof compares two nearby versions of this row and bounds the sum of the resulting costs in the observed game. In particular a scalar formula for the limit is unnecessary for this step.
Our text \cite{concentration} proves, by replacing one random projection, that concentration holds on the closed interval: for every $h>0$ the probabilities $\Pr\{L_n(r)-\mathbb E L_n(r)>h\}$ and $\Pr\{\mathbb E L_n(r)-L_n(r)>h\}$ are at most $Ce^{-cn}$ and $Ce^{-cn^\nu}$, uniformly in $-1\le r\le1$, and $L_n(r_n)-\mathbb E L_n(r_n)\to0$ almost surely and in every finite $L^p$ for every deterministic sequence $r_n\in[-1,1]$, including zero sum and identical payoffs \cite[Theorem~1.1]{concentration}. It also proves that the functions $\mathbb E L_n$ are equicontinuous on $[-1,1]$ \cite[Theorem~1.2]{concentration}.

The functions $g_n(r)=\mathbb E L_n(r)$ are locally equicontinuous in the interior. Thus the growth bounds of Theorem~\ref{th:growth} hold uniformly on compact interior sets with inverse-power error of every order, by Corollary~\ref{cor:interior}. To prove a typical rate there it remains to prove convergence of $g_n$. We do so in the following region without imposing the independent comparisons used later. Part~XI gives a separate identification at $r=-9/20$ and on an open interval about it (Section~\ref{fixed:sec}), using the computer-assisted comparisons of \cite{exact}. Our text \cite{dimension} proves conditions that any failure of convergence of the means $g_n(r)$ must satisfy; it does not prove convergence, and whether the limit exists at every correlation remains open.

\subsection{The exact rate and support law near zero sum}
\begin{theorem}[An interval of exact identification]\label{th:zero-law}
There is an $\epsilon_0>0$ with the following property. Fix $0<\epsilon=1+r<\epsilon_0$. Let $\pi$, $p_s$, $S_s$ be the solution of \eqref{eq:tilted-ray}--\eqref{eq:tilted-score} singled out by Corollary~\ref{cor:peak}, with $\alpha^2=p_s$. Then
\[
 L_n(r)\longrightarrow s(r)= S_s=2\mathbb E\log K
\]
in probability, in every finite $L^a$ and almost surely under any joint realization over dimensions. As $\epsilon\downarrow0$,
\begin{align*}
 s(-1+\epsilon)&=\epsilon/2-\epsilon^2/4+
                    (29/48-\pi/4)\epsilon^3+O(\epsilon^4),\\
 p_s&=1/2-\epsilon/2+(7/8-\pi/4)\epsilon^2+O(\epsilon^3).
\end{align*}
On a possibly shorter such interval $s$ is strictly increasing and strictly concave, and $p_s$ is strictly decreasing and strictly convex as a function of $r$.

For every fixed tolerance, the fraction deviating from $p_s$ in support share or from $\nu/\sqrt{1+q}$ in either tie against a Euclidean unit opponent strategy is at most $e^{-cn}$ with probability tending to one for some $c>0$. The same conclusion holds for deviations in quadratic Wasserstein distance of either empirical distribution of
\[
 (n\sigma_{i,a},\sqrt n\,u_{i,a})_{a=1}^n
 \quad\text{from}\quad
 \mathcal L(x/\mathbb E x, y/\mathbb E x),\qquad
 u_1=A\sigma_2,\quad u_2=B^\top\sigma_1,
\]
where $(x,y)$ is sampled from $\pi$ after sampling its fields.
\end{theorem}

The statement takes the dimension limit at fixed correlation. In particular for each $\delta>0$ and all sufficiently small fixed $\epsilon>0$, the probability that $L_n(-1+\epsilon)$ exceeds
$\epsilon/2-\epsilon^2/4+(29/48-\pi/4-\delta)\epsilon^3$
tends to one. Theorem~\ref{th:exactprofile} gives an exact support-specific formula on every bounded window in $(k/n-p_1)/\epsilon^2$, where $p_1$ is the one-field support in Section~\ref{sec:tilts}. It implies strict concavity of the limiting profile there. Theorem~\ref{th:window} gives a separate, shorter argument through the cubic order. The proof of Theorem~\ref{th:zero-law} concludes in Section~\ref{sec:identification}. The interval is existential: the proof gives no numerical value of $\epsilon_0$.

The support shift determines the cubic term. Write $p_1=p_-(r)$ for the fraction in \eqref{eq:negativep}. At $p_1+x\epsilon^2$ the change in the limiting rate relative to the one-field construction is
\[
 \epsilon^3(x-4x^2/3)+O_M(\epsilon^4),\qquad |x|\le M .
\]
The quadratic is maximized at $3/8$, with value $3/16$. This calculation explains why a lower bound at the single fraction $p_1$ misses the cubic coefficient of the total.

\paragraph{The two orders of limits.}
At the same fixed correlation the pooled support share is $1/2-3\epsilon/8+O(\epsilon^2)$ and $\beta=\epsilon/2-3\epsilon^2/16+O(\epsilon^3)$ by Section~\ref{sec:anneal}. The difference $\beta-s$ therefore starts at $\epsilon^2/16$. If instead $r_n\to-1$, Theorem~\ref{thm:minus} gives $L_n\to0$, a support fraction tending to $1/2$ for every equilibrium, and the mean count in the critical window $n(1+r_n)=O(1)$. In particular if $n(1+r_n)\to0$, the equilibrium is unique with high probability. Corollary~\ref{cor:commonlimit} reconciles the two empirical limits. The fixed-correlation expansion does not specify a count distribution in the critical window.

\subsection{Support size and identical payoffs}
For $-1<r<0$, Theorems~\ref{thm:negative} and~\ref{th:profilegap} single out $p_-(r)$ as the unique interior support fraction where the typical count attains the fixed-support exponent of the mean. At every nonnegative correlation there is a strict gap at each fixed interior fraction. The gap is $o(p)$ in the small-support limit described below. For a small fixed fraction $p$ write $L=\log(1/p)$. At identical payoffs Corollary~\ref{cor:uniformfine} gives
\[
 \frac{\log Z_{n,\lfloor pn\rfloor}(1)}{np}
  =L-\tfrac12\log L+\tfrac12\log\pi+o(1).
\]
Here $o(1)$ means that for every tolerance, for all sufficiently small fixed $p$, the probability of exceeding that tolerance tends to zero as $n\to\infty$. At independence the expression on the right becomes $\log L+\log\pi+o(1)$. The interpolation between them is given by the one-variable optimization in Theorem~\ref{th:sparsefine}.

For any sequence $r_n\to1$, including identical payoffs, the probability of even one equilibrium with support share at least $.66$ is exponentially small. The same holds for $L_n(r_n)>.3608$, while the exponent of the mean exceeds $.3615$ (Proposition~\ref{prop:cap} and Theorem~\ref{th:totalcap}). These two results are computer assisted: their numerical steps are rational certificates (Appendix~\ref{sec:verification}). These estimates apply to the mixed count alone as well.

\subsection{How the lower bounds work}
At $r=-\rho$ choose $p=\Pr(G>a_*)$ so the mean squared excess given $G>a_*$ is $\rho$ for a standard normal $G$. A Gaussian split of one variable then supplies both the support label and the inactive slack. At this one fraction the upper exponent $-p\log\rho$ from a biased zero-sum comparison is attained. This is the fraction $p_-(r)$ defined above. The key step is an entropy comparison with two reciprocal changes of scale. It controls all interior overlaps at identical noise. Positivity of the Hermite coefficients of the rotation kernel then controls intermediate noise correlations. Corollary~\ref{cor:negperturb} shows that almost all equilibria have strictly larger supports. This explains why a fixed-size identity alone cannot determine a typical total.
\par At $r\ge0$ we place mass on small supports and high scores. Two conditional means remove the linear overlap terms. For the central region a sparse concentration inequality pays for the residual gain. For far overlaps the number of distinct pinned coordinates limits the joint probability. Theorem~\ref{th:sparsefine} then matches the sparse mean and typical exponents to $o(p)$ in successive limits. Neither argument assumes that all important equilibria have a prescribed scalar form.

\subsection{A local rate and its independent-case inputs}\label{sec:setup}
The preceding bounds apply to the actual count without assuming a scalar solution. A stronger question asks when $L_n$ itself converges in probability and which supports then dominate. Write $\mathcal S$ and $p_{\rm stat}$ for the value and activity of the stationary system of Section~\ref{sec:scalarbranch}. Close to independence the following comparison hypotheses suffice to identify them with $s$ and the game-first limit $p$.

\paragraph{Hypothesis (H).}
Use the independent solution and strict comparisons proved in \cite{gaussian}, version 1.3 of 17 December 2026 (its statement and equation numbers are those of version 1.1). To specify exactly which parts enter, we list the inputs in the variables used below.
\begin{enumerate}
\item At $r=0$ the selected root with $D=1$ satisfies the normalization and stability bounds of Section~\ref{sec:scalarbranch}, in particular $\sqrt{A_0D_0}+B_0<.576$ (identified with the contraction factor (11) of \cite{gaussian} in Section~\ref{sec:synthesis}). This is Lemma 4 and equations (6), (10) and (11) of \cite{gaussian}. We repeat the root and stability check.
\item At this root the untruncated site law with $\alpha=1$ has $\mathbb E\log Q(u,v)\le-.00245(u^2+v^2)$ for $|u|,|v|<1$, with $Q$ defined just above \eqref{eq:Quniform}. This is the strict two-coordinate inequality of \cite[Theorem 5]{gaussian}. Lemma~\ref{lem:rotation} proves the analytic rotation implication used with it.
\item At independence the ordinary exterior cuts and the field and box bounds of Section~\ref{sec:correlated-upper} hold with strict slack. The smooth upper majorant there has negative definite Hessian at the center and lies strictly below the target off its local neighborhood. These are the comparisons of \cite[Sections 3 and 7, Lemmas 10--11]{gaussian}. The hypothesis includes the analytic error bounds and arithmetic assumptions underlying those certificates in Sections 11.2 and 12 of that work.
\end{enumerate}
Knowing only the limiting independent count would leave the required margins unspecified. Each of the three items is proved in \cite{gaussian} with computer assistance: Lemma~4, Theorem~5 and Lemmas~10--11 there, with the exterior comparisons of its Sections~3 and~7; Section~12 there lists them among the results proved with computer assistance. We state them as a hypothesis because their correctness rests on those certificates and on their arithmetic assumptions, which this text uses but does not reprove. The \texttt{gaussian} target of our programs reruns the published verifiers (Appendix~\ref{sec:verification}). No correlated version of its count theorem is assumed. Theorem~\ref{th:growth} uses the counting identity, analytic transfer, pair and rotation arguments developed below without invoking (H).
\begin{theorem}[Local count and game-first selection, conditional on (H), computer assisted]\label{th:main}
There is a $\delta>0$ such that for every fixed $|r|<\delta$,
\[
 L_n\xrightarrow{\mathbb P}s(r)=\mathcal S(r),\qquad
 \frac{k}{n}\xrightarrow{\mathbb P}p(r)
\]
under game-first sampling. The functions are smooth. They are given by the continuation of \eqref{eq:coupledscalar} specified in Theorem~\ref{thm:scalarresponse}, with $\mathcal S=2\mathbb E\log K$. Their first responses are nonzero, with
\begin{align*}
 0.27724911574&<s(0)<0.27724911592,
 &0.30350612381&<p(0)<0.30350612384,\\
 0.12867233720&<s'(0)<0.12867233721,
 &-0.03725103756&<p'(0)<-0.03725103740.
\end{align*}
The rate is strictly increasing and strictly concave locally, with
\[
 -0.154937669<s''(0)<-0.154937667,
\]
and the game-first support share is locally strictly decreasing.
For the empirical law scale $x_i=\sqrt n\,\sigma_i/\|\sigma_i\|_2$, $y_i=M_{ij}x_j$, $M_{12}=A/\sqrt n$, $M_{21}=B^\top/\sqrt n$. Write $J=\mathbf1_{\{x>0\}}$. On each side the empirical distribution of $(J,x,y)$ converges weakly in probability to the field mixture of the two-ray law in Section~\ref{sec:scalarbranch}, now scaled so $q+D=1$. For each fixed finite list of bounded tests Lipschitz on each label, and each fixed positive tolerance, the exceptional fraction in a typical game is exponentially small. This also holds for the support and the two maximum scores.
\end{theorem}

The claim is local in the mathematical sense. The proof supplies one positive radius independent of the desired accuracy. It gives no certified decimal value of that radius. In particular the following response table does not extrapolate the four slopes to a fixed distance from zero.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Value at $0$ & Derivative at $0$\\
\midrule
Typical normalized log count $s$ & $0.27724912$ & $+0.12867234$\\
Log mean per action $\beta$ & $0.28164438$ & $+0.12803589$\\
Game-first support $p$ & $0.30350612$ & $-0.03725104$\\
Pooled support $p_{\rm pool}$ & $0.31591589$ & $-0.04348714$\\
\bottomrule
\end{tabular}
\end{center}
Thus both gaps are strictly positive and decrease locally with $r$. The pooled entries follow from Theorem~\ref{thm:anneal-symmetric}. For the strict comparisons it suffices to bound $\sqrt{2/\pi}$ between $.79788$ and $.79789$ and $p_{\rm pool}(0)$ between $.3159$ and $.3160$, by integrating the alternating Taylor bounds for $e^{-x^2/2}$ on $[0,.798]$.

Under (H), Corollary~\ref{cor:interior} gives almost sure convergence of the total throughout the interval of Theorem~\ref{th:main}. The separate rotation estimate in Theorem~\ref{th:strength} also gives summable error bounds for empirical selection on a possibly smaller interval. Theorem~\ref{thm:certpath} validates the stationary solution on $[-0.60,1]$, where $\mathcal S$ increases strictly and is strictly concave and $p_{\rm stat}$ decreases strictly. These are properties of the equations. They supply a candidate at each correlation of the segment; the two global comparisons that suffice to identify the count with it are separate from the continuation argument (Sections~\ref{sec:fixed} and~\ref{sec:outlook}).

\paragraph{An interval around a fixed interior correlation.}
At $r_0=-9/20$ the two comparisons are completed with computer assistance in \cite{exact}. Theorem~\ref{fixed:rate} gives, for each prescribed deterministic $r_n\to r_0$,
\[
 L_n(r_n)\longrightarrow S=\mathcal S(r_0)\quad\text{almost surely},
 \qquad .1981269210<S<.1981269238 .
\]
At $r_0$, a uniformly selected equilibrium in a game drawn first uses a fraction of actions converging in probability to $p\in(.33469910,.33469922)$ on each side. These results use the stationary branch, the transfer arguments in this paper and the global certificates in \cite{exact}. Corollary~\ref{fixed:interval} identifies the same branch on an open interval containing $r_0$. The proof does not determine its length or whether it meets the interval of Theorem~\ref{th:zero-law}.

\subsection{Changing the sampling law and the dimension}

Pooling all equilibria weights a game by its count. The next result identifies the typical log count under that change of measure even at correlations where the ordinary limit is unknown. We write $a_n(r)=g_n(r)=\mathbb E L_n(r)$ throughout.

\begin{theorem}[The count-weighted game]\label{intro:weighted}
For $-1<r<1$ let $dP_n^\star/dP=N_n/\mathbb E N_n$. There is a continuous function $c_\star(r)>\beta(r)$ such that, for every $\delta>0$,
\[
 P_n^\star\{|L_n-c_\star(r)|>\delta\}\le e^{-c_{r,\delta}n}
\]
for all sufficiently large $n$, with $c_{r,\delta}>0$. The relative entropy per action $n^{-1}D_{\rm KL}(P_n^\star\Vert P)$ tends to $c_\star(r)-\beta(r)$.
\end{theorem}
\begin{proof}
Theorem~\ref{f5:weighted} gives concentration, and Corollary~\ref{f5:cont} gives continuity. For the entropy, $n^{-1}D_{\rm KL}(P_n^\star\Vert P)
=\mathbb E_{P_n^\star}L_n-n^{-1}\log\mathbb E N_n$. The first term tends
to $c_\star(r)$ by Theorem~\ref{f5:weighted} and $0\le L_n\le\log4$,
and the second tends to $\beta(r)$ by Theorem~\ref{thm:annealed}.
\end{proof}

Under the original law these games are exponentially rare. Indeed, on $|L_n-c_\star|<\delta$ the inverse density lies between $\exp(n(\beta-c_\star-\delta+o(1)))$ and $\exp(n(\beta-c_\star+\delta+o(1)))$. Letting $\delta$ decrease to zero after taking upper and lower limits in dimension recovers the cost $c_\star-\beta$. Theorem~\ref{th:growth} places a typical game on the other side of $\beta$.

\paragraph{A comparison across dimensions.}
For fixed interior $r$, choose a sufficiently small support cutoff $d$ and put $s_n=n^{-1/10}$. The signed integral $J_{n,m}$ in \eqref{gl:J} compares $m$ independent blocks of size $n$ to a single game of size $mn$. Writing $(x)_-=\max(0,-x)$, we have
\begin{equation}\label{main:osc}
 \limsup_n a_n(r)-\liminf_n a_n(r)
 \le\limsup_{n\to\infty}\limsup_{m\to\infty}
 \big(J_{n,m}(s_n,d)\big)_- .
\end{equation}
Indeed, with $n$ fixed, replace each large dimension by its nearest multiple of $n$. The resulting change tends to zero by \eqref{eq:vrel} in Theorem~\ref{th:vexp}. Take the lower limit over $m$ in Theorem~\ref{gl:quant}, then choose a subsequence on which $a_n$ approaches its upper limit. The resulting inequality is \eqref{main:osc}. At a fixed noise level $s$ with $(1-s^2)(1+|r|)\le s^2$, Theorem~\ref{g5:th}
proves $\lim_n\sup_m(J_{n,m}(s,d))_-=0$, and hence convergence of the smoothed
pressure $h_n(s)$. This fixed level is not the level $s_n\to0$ of
\eqref{main:osc}. Conditioning on the row sums extends the result strictly beyond this threshold by Proposition~\ref{g5:center}. Passing to small noise requires additional control.

\paragraph{Powers between the two game laws.}
The log moment $b_n(\theta,r)=(n\theta)^{-1}\log\mathbb E N_n(r)^\theta$ interpolates between $a_n$ at $\theta=0$ and the log mean per action at $\theta=1$. Theorem~\ref{sc:fracthm} gives a uniform approximation near zero. Near one, Theorem~\ref{f5:main} makes the oscillation in dimension smaller than $(1-\theta)$ times every fixed inverse power of $\log(e+1/(1-\theta))$, up to a constant. Together with Corollary~\ref{f5:threshold} and Theorem~\ref{f5:weighted}, this control identifies the limit $c_\star(r)$ of the slope of $\theta b_n(\theta,r)$ at one, even though convergence at arbitrary intermediate powers remains open.

\paragraph{Identical payoffs.}
When $r=1$, the same Gaussian entry appears in both players' comparisons. Rotations of groups of rows at identical payoffs, combined with deletions and a relative margin bound, yield
\[
 \frac1N\sum_{n=N}^{2N}\operatorname{Var}L_n(1)=O(1/\log N).
\]
Theorem~\ref{ep:density} and Corollary~\ref{ep:rate} give convergence of $L_n(1)-a_n(1)$ in every finite $L^p$ along a single set of dimensions of natural density one. By a different argument, our text \cite{concentration} proves this convergence along all dimensions, uniformly in $-1\le r\le1$ \cite[Theorem~1.1]{concentration}; with the lower bound of Theorem~\ref{th:growth} it gives $\operatorname{Var}L_n(1)=O(1/n)$ \cite[Section~7.5]{concentration}. Proposition~\ref{ep:layer} compares the counts themselves in a shrinking neighborhood of the endpoint.

\subsection{What earlier counts measure}\label{sec:literature}
\paragraph{The mean and the typical game.}
Berg and Weigt \cite{bw} computed, by an annealed calculation, the entropy of equilibria and the fraction of actions in use as functions of the payoff correlation on all of $[-1,1]$; at identical payoffs they report an entropy of about $0.362$. Berg \cite{berg} used replicas for the typical logarithm, with a replica-symmetric saddle and an assumption on the determinant contribution. He found a typical entropy that increases with the correlation, vanishes at zero sum, where the support fraction is $1/2$, and is about $0.358$ at identical payoffs; at zero correlation McLennan and Berg \cite[Section~2]{mb} report $0.2773$ and a support share of $30.35$ percent. These calculations are not rigorous, and the two objectives differ by Jensen's inequality: an annealed saddle cannot by itself identify the log count of a typical game. Theorem~\ref{thm:annealed} proves the annealed formula, with $\beta(1)=0.36163\ldots$; Theorem~\ref{th:growth} proves the strict gap between the typical count and the mean that the replica calculation predicts, Theorem~\ref{th:main} identifies the typical rate near independence under (H), and Theorem~\ref{th:zero-law} identifies it near zero sum. At independence McLennan and Berg \cite{mb} proved the expected-count asymptotics; our formula reduces to their exponential rate and pooled support. In the pooled experiment a game with twice as many equilibria receives twice as much weight. A uniform draw within a game sampled first removes that weighting.

To see which step of the replica calculation needs control, set $f_n(a)=n^{-1}\log\mathbb E N_n^a$. The deterministic bound on $N_n$ gives $f_n'(0)=\mathbb E L_n$, whereas $f_n(1)$ tends to $\beta$. Even exact limiting values at positive integers would leave the behavior of $f_n$ near zero to be justified. We instead use stationary equations to select trial laws and compare them with counts of exact equilibria.

\paragraph{Conditioning and the second moment.}
Two moment calculations give useful comparisons. The first \cite{earlier} bounds the typical log count above by $.27909$, analyzes an exponent conditional on action qualities, and gives a second-moment exponent at least $.5715780$. The second \cite{second} identifies a symmetric maximizer of the second-moment problem using the earlier reduction. Its uniqueness assertion is local. Neither moment result identifies the typical law for nonzero $r$. Our analysis of the independent case \cite{gaussian} supplies the comparison inequalities in (H), as well as the projection and rotation strategy we adapt. Near zero sum we prove the required comparisons separately. Galla \cite{galla} extended the annealed count to games with a cooperation pressure and found a transition to a unique equilibrium at a pressure that depends on the correlation. In random non-gradient systems with tunable reciprocity, Lacroix-A-Chez-Toine, Le Doussal and Ros \cite{llr} find by replicated Kac--Rice that the typical number of equilibria is exponentially below the mean except in the fully non-reciprocal limit; in the game the gap is present at every correlation above zero sum and closes only there.

\paragraph{Dependence and the two endpoints.}
Our finite-variance universality argument \cite[Theorem 13 and Corollary 2]{univ} compares the exact count for independent payoffs with a smoothed integral without a positive-exponent assumption. Its typical count and selection theorems require other Gaussian and arithmetic inputs. In the present model conditioning on one player's entry changes the other player's conditional mean: revealing $B$ shifts the conditional mean of row $i$ of $A$ to $rB_{i\cdot}$. We therefore work directly with the joint Gaussian law, and Section~\ref{sec:vcon} controls these shifts jointly over the rows of the observed game.

At exact zero sum the equilibrium is unique almost surely. For square zero-sum games with independent entries from a symmetric law of finite positive variance, Zhou \cite{zhou} proves that both support sizes are $n/2+O_{\mathbb P}(\sqrt n)$, that $n\sum_i\sigma_i^2\to\pi$, and that the scaled weights $n\sigma_i$ have the limit law of $\sqrt{2\pi}\,G_+$; Jonasson \cite{jonasson} had shown that the mean support is asymptotic to $n/2$ for Gaussian entries, and Berg and Engel \cite{be} had obtained these values by replicas. Theorem~\ref{thm:minus} recovers the Gaussian case and extends it to every sequence $r_n\to-1$, including the critical window $n(1+r_n)=O(1)$, where it gives the mean. At the other end, Rinott and Scarsini \cite{rinott} studied pure counts with dependent payoffs, and the distribution of the pure count in common-payoff games was studied by Roberts \cite{roberts}. At most $n$ pure equilibria can occur here. The exponential growth at $r=1$ therefore comes from mixed equilibria.

\clearpage
\subsection{Notation and proof guide}
The number $n$ counts actions per player. The following conventions distinguish the observed game, the auxiliary projected games and the two-copy calculations.
\begin{center}
\begin{tabular}{@{}p{.21\linewidth}p{.745\linewidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
$r$, $t$, $\kappa$ & Payoff correlation, innovation correlation between copies, and strength of the reverse observation. In a deformation $t$ is the path coordinate. In the mean integral $t,u$ are tie scores.\\[3pt]
$Z_{n,k}$, $N_n$ & Number at prescribed support size $k$, and total over all sizes.\\[3pt]
$\beta$, $s$, $\mathcal S$ & Log-mean exponent, probability limit when established, and stationary value. In local coordinates $s$ can also denote a scalar field scale.\\[3pt]
$p$, $p_{\rm pool}$ & A support fraction specified in each argument, and the support share under pooling. The activity of the scalar solution and the support $p_-(r)$ of the one-axis construction need not agree.\\[3pt]
$\epsilon$, $\varepsilon$, $\eta$ & The letter $\epsilon$ is always the distance $1+r$ (and $\epsilon_0$, $\epsilon_1$ bound intervals of it). The letter $\varepsilon$ is a tolerance or a small auxiliary parameter: the exponent in $n^{3/4+\varepsilon}$ of Theorem~\ref{th:vcon}, the optional variance of Theorem~\ref{th:ct}, the regularization $\mathcal D_\varepsilon$ in Section~\ref{sec:signed}; $\varepsilon_0$ is also the added channel variance in Section~\ref{sec:linendpoint}, and a coefficient and a step size in Section~\ref{sec:correlated-upper}. In Section~\ref{sec:minus}, $\omega=\sqrt{\epsilon/2}$ is a scale. The letter $\eta$ is the mixed moment $\mathbb E m\psi$ in the field equations.\\[3pt]
$L$, $d$, $\lambda$ & $L=n\epsilon$ in Theorem~\ref{thm:minus}, $L=\log(1/p)$ in Sections~\ref{sec:linear}--\ref{sec:sparse}, and a stationary variable in Section~\ref{sec:anneal}. The letter $d$ is the design constant of the scalar law at nonnegative correlation; the damping fraction of Section~\ref{sec:linendpoint} is $\vartheta$. There $\lambda=1-r$; elsewhere $\lambda$ is a scalar multiplier or a tilt.\\[3pt]
$w$, $t$ & The letter $w$ is the tilt parameter of Sections~\ref{sec:tilts}--\ref{sec:count} and~\ref{sec:exactprofile}; in Section~\ref{r3:uniform} and the proof of Theorem~\ref{th:zero-law}, $w$ and $w_i$ are moment displacements; in Sections~\ref{sec:corrtransfer}--\ref{sec:paircorr}, \ref{sec:linear} and~\ref{sec:discussion}, $(z,w)$ is a pair of standard fields. In Sections~\ref{r3:edge}, \ref{r3:uniform} and~\ref{r3:second-axis}, $t=\epsilon=1+r$. Otherwise the letter $t$ is $\sqrt{1-h^2}$ in Section~\ref{sec:vrecover} and $\sqrt{1-s^2}$ in Section~\ref{sec:vexp}; in the mean integral $t,u$ are tie scores.\\[3pt]
Local letters & Some letters are redefined locally where they appear: $B,T$ (a payoff matrix and a field covariance; $B=\sqrt q$, $T=\sqrt\mu$ in Section~\ref{sec:bounded}), $L$ (also a constant in \eqref{eq:ctstab}), $S$ (an axis covariance; the stationary value is $\mathcal S$), $\beta$ (regression vectors and $\beta(r)$), $K$ (a mark constant and a Gram-type matrix), and in Section~\ref{sec:linear} also $v,V,C,R$. The letter $\eta$ is also the near-identical cutoff $(\log L)/(32L)$ in Sections~\ref{sec:linear} and~\ref{sec:linendpoint} and the scalar noise $\eta_i$ in Sections~\ref{sec:corrtransfer} and~\ref{sec:linendpoint}; $\pi$ and $\pi_b$ also denote site densities; $\beta$ is also a small constant in Proposition~\ref{g5:center} and a retention probability in Section~\ref{ep:rotation}.\\[3pt]
$x,y$ & Unit directions in the mean integral. At a site the two coordinates denote strategy and score. The label $J$ records whether the strategy is positive.\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}p{.21\linewidth}p{.745\linewidth}@{}}
\toprule
Symbol & Meaning in Parts III, VII and XI\\
\midrule
$a_n$, $b_n$, $c_\star$ & $a_n(r)=g_n(r)=\mathbb E L_n(r)$; $b_n(\theta,r)=(n\theta)^{-1}\log\mathbb E N_n(r)^\theta$ (written $b_n(t,r)$ in Section~\ref{sc:moment}) and $f_n=\theta b_n$; $B_n(\theta,s,r)$ its smoothed version; $\mathfrak b_n$ the pressure at a deterministic support of Section~\ref{gl:section}; $c_\star(r)$ the rate under the count-weighted law $P_n^\star$; $b(r)$ the lower bound of Theorem~\ref{th:growth}.\\[3pt]
$s$, $h$, $\alpha$ & In Sections~\ref{sec:det}--\ref{f5:sec}, $s\in(0,1)$ is a smoothing noise level, $s_n=n^{-1/10}$, $t=\sqrt{1-s^2}$, $h_n(s)$ the smoothed pressure, $h(p)$ the binary entropy, $d$ and $T$ the support and tie cutoffs, $J_{n,m}$ the signed block integral and $\alpha=t^2(1+|r|)/s^2$; elsewhere $s(r)$ is the probability limit.\\[3pt]
Part~VII & At identical payoffs, $\eta$ and $\eta_0$ are small fixed exponents, $D=n^{1-\eta}$, and $Q=e^{\gamma n}+N_n(1)$ with a floor exponent $\gamma$.\\[3pt]
Part~XI & At $r=-9/20$: $S=\mathcal S(-9/20)$, $F=\mathcal F_r$ the tower functional, $P$ the activity probability; in Sections~\ref{sec:entropy4}--\ref{sec:low5}, $u_i,t_i,z_i,w_i$ are overlaps of two copies and $\rho=9/20$; in Sections~\ref{up:section}--\ref{r5:upper}, $t_i$ are raw ties, $u,w$ their half sum and half difference, $D_i^\pm$ divergences, $\rho$ a projected radius and $\zeta=S-F$ a gap; in Section~\ref{fixed:sec}, $r_0=-9/20$, $p$ the stationary activity and $v_*$ the stationary triple of support fraction and ties.\\
\bottomrule
\end{tabular}
\end{center}

We use two normalizations for empirical laws. If $i\ne j$ and $x_i,y_i$ have the unit-direction scaling in Theorem~\ref{th:main}, let $\bar x_i=n^{-1}\sum_a x_{i,a}$. The scaling in Theorem~\ref{th:zero-law} is then
\[
 n\sigma_i=x_i/\bar x_i,\qquad \sqrt n\,u_i=y_i/\bar x_j.
\]
In the scalar system with mean conditional variance $D=1$, dividing both coordinates by $\sqrt{1+q}$ gives the unit-direction normalization. The tilted law in Section~\ref{sec:tilts} permits either sign of $\lambda$ and requires positive active precision $k^2+\lambda$.

\paragraph{How the proofs fit together.}
Parts I and II compare the mean with a typical game and establish interior concentration. Part III studies the effect of changing the dimension or the sampling law. Part IV constructs two Gaussian observations and proves the conditional law near independence. Its transfer and rotation arguments have separate analytic statements. Parts V and VI use the comparison methods to obtain lower bounds without (H). Part VII treats the loss of independent payoff noise at the common-payoff endpoint.

Part VIII isolates two comparisons sufficient to turn a stationary solution into a typical rate. The estimates on a single axis in Part V restrict the upper problem in Part X. Part IX proves the lower bound near zero sum, including the contribution from unequal overlaps. The cubic expansion follows at Theorem~\ref{th:window}. Part X proves the matching upper bound and the empirical law. Part XI develops both comparisons at $-9/20$, and Section~\ref{fixed:sec} shows how their completion in \cite{exact} identifies there the total count, the count at prescribed support sizes and the typical support fraction and ties.

\paragraph{Guide to the results.}
\begin{center}
\begin{tabular}{@{}p{.21\linewidth}p{.745\linewidth}@{}}
\toprule
Analytic bounds & Theorems~\ref{th:growth}, \ref{thm:minus} and~\ref{thm:sharpminus}, and Corollary~\ref{cor:uniformfine} cover growth, support and the boundary limits; Theorems~\ref{th:vcon}, \ref{th:vexp} and~\ref{th:profilegap} cover concentration and the support profile.\\[3pt]
Exact law near zero sum & Theorem~\ref{th:zero-law}, with Theorems~\ref{th:window} and~\ref{th:exactprofile}, is proved analytically on an interval whose size the proof does not give.\\[3pt]
Count-weighted law and dimensions & Theorems~\ref{intro:weighted}, \ref{f5:weighted}, \ref{sc:fracthm}, \ref{gl:quant}, \ref{g5:th} and~\ref{f5:main} and Proposition~\ref{g5:center} are analytic; the convergence of Theorem~\ref{g5:th} and Proposition~\ref{g5:center} concerns the smoothed pressure, not the count.\\[3pt]
Identical payoffs & Theorem~\ref{ep:density}, Corollaries~\ref{ep:rate} and~\ref{ep:jump} and Proposition~\ref{ep:layer} are analytic.\\[3pt]
The correlation $-9/20$ & Propositions~\ref{prop:low5}, \ref{up:box} and~\ref{r5:ball} and Corollary~\ref{up:count} are computer assisted and partial; Theorem~\ref{fixed:rate} and Corollary~\ref{fixed:interval} identify the typical rate and support share at $-9/20$ and on an open interval about it, using the computer-assisted comparisons of \cite{exact}.\\[3pt]
Conditional rate & Theorems~\ref{th:main} and~\ref{th:strength} use hypothesis (H) and the computer-assisted scalar response of Theorem~\ref{thm:scalarresponse} near independence.\\[3pt]
Computer-assisted bounds & Theorem~\ref{thm:certpath} and Propositions~\ref{prop:obstruction}, \ref{dual:cert} and~\ref{prop:branchcenter} concern a stationary branch, determinant tests and local curvature; Proposition~\ref{prop:cap} and Theorem~\ref{th:totalcap} rest on rational certificates at identical payoffs.\\
\bottomrule
\end{tabular}
\end{center}
Appendix~\ref{sec:verification} connects the numerical assertions to the programs.

\partheading{Part I}{The mean and the two boundaries}
\section{The joint counting identity}\label{sec:joint}
We begin with a count for each support pair. The calculation uses only the Gaussian law and will also give the fixed-support upper bounds in Sections~\ref{sec:quality} and~\ref{sec:linear}.
We use the sphere parametrization of \cite[Section 3.1]{gaussian}. Almost surely
each player can tie at most $k$ actions against a strategy with $k$ positive
coordinates, by full rank of Gaussian differences. Applying this on both
sides gives a common support size, strict inequalities off support and at
most one equilibrium per support pair. This uses only the marginal laws,
including at $r=\pm1$.

\subsection{A conditional law on the two tangent spaces}
Take fixed supports of size $k$, positive unit directions $x,y$ on them,
and unscaled tie values $t,u$. Use the same letters for zero extensions.
Then $Ay,B^\top x$ have identity marginal covariances, with
\[
 \operatorname{Cov}((Ay)_i,(B^\top x)_j)
 =\sum_{h,l}y_h x_l\, r\mathbf 1_{i=l,h=j}=r x_i y_j.
\]
For $A/\sqrt n,B^\top/\sqrt n$ divide this expression by $n$ and use
marginal variances $\|y\|^2/n,\|x\|^2/n$ for arbitrary directions.
In the unscaled game the joint density relative to independent scores is
$R_r(x^\top Ay,y^\top B^\top x)$, where
\[
 R_r(z,w)=\frac{\exp\Psi_r(z,w)}{\sqrt{1-r^2}},\qquad
 \Psi_r(z,w)=\frac{rzw-r^2(z^2+w^2)/2}{1-r^2}.
\]
Indeed the remaining orthogonal score components are independent.
On the supports write $e=\mathbf 1/\sqrt k=ax+Xd=by+Yf$, where
$[x,X],[y,Y]$ are orthogonal, $a,b\in[k^{-1/2},1]$. Thus the density
factor on a tie is $\exp(k\Psi_r(at,bu))/\sqrt{1-r^2}$. For $at=bu=z$
the log contribution beyond the prefactor is $krz^2/(1+r)$.

Set $m=k-1$, $\sigma=\sqrt{1-r^2}$, and let $(G,H)$ be $m\times m$ matrices
of independent standard normal pairs with correlation $r$ across the two
entries of each pair. Let $\xi,\zeta$ be fresh independent standard normal
$m$-vectors, and write
\[
 w=r u\sqrt k f+\sigma\xi,\qquad z=r t\sqrt k d+\sigma\zeta.
\]
The conditional expectation of the product of the two absolute Jacobians is
\begin{equation}\label{eq:jacjoint}
 D_k=k ab\,\mathbb E\left|
 \det(G-dw^\top/a)\,\det(H-zf^\top/b)\right|.
\end{equation}
To verify this, transform both active payoff blocks to the bases $[x,X]$
and $[y,Y]$. Each transformed cell still has correlation $r$ with its
counterpart. The first column of the transformed $A$ and the first row of
the transformed $B$ are prescribed. The unprescribed row of $A$ and
column of $B$ have the laws above. The lower right blocks retain all
$m^2$ correlations. With $E$ a frame for $e^\perp$, the first absolute
Jacobian is $\sqrt k |\det E^\top A Y|$. Now
$E^\top x=-E^\top Xd/a$ and $|\det E^\top X|=a$. The transposed
calculation on the other side proves \eqref{eq:jacjoint}.

\begin{lemma}\label{lem:jacbounds}
For an absolute $c>0$, uniformly in the ties and directions,
\[
 c k ab\,m!/(m+1)^2\le D_k
 \le k m!\sqrt{(1+2t^2)(1+2u^2)}.
\]
At $r=0$, $D_k=k c_m^2$, where $c_m=\prod_{j=1}^m\mathbb E\chi_j$.
\end{lemma}
\begin{proof}
The case $m=0$ is immediate. Condition on $w,z$. By rotation the rank-one
shift in each marginal affects only the first row. Given the other rows,
the last factor in the volume is $|Z+h|$ for a standard normal $Z$ and a
fixed shift $h$. This stochastically dominates $|Z|$, by unimodality.
Jensen applied to the logarithm of the product gives a lower bound
$\exp(2\sum_{j=1}^m\mathbb E\log\chi_j)$ before the factor $kab$.
For $j>2$, $2\mathbb E\log\chi_j\ge-\log\mathbb E\chi_j^{-2}
=\log(j-2)$, giving the claim. For the upper bound, expanding the
determinant in the shifted row gives
\[
 \frac{a^2\mathbb E\det(G-dw^\top/a)^2}{m!}
 =a^2+(1-a^2)\left(1-r^2+\frac{kr^2u^2(1-b^2)}{m}\right).
\]
Apply Cauchy--Schwarz to this and its counterpart. For independent
payoffs, the projected tangents are two independent standard normal
matrices and Gram--Schmidt gives the asserted mean.
\end{proof}

\subsection{Exact integral and endpoint interpretation}
Write $Z_{n,k}$ for the count on supports of size $k$,
$S_k=2^{-k}|\mathbb S^{k-1}|$, and let $\mathbb E_{x,y}$ mean independent
uniform positive spherical directions. With $\varphi,\Phi$ the standard
normal density and distribution, for $|r|<1$ we obtain
\begin{align}
 \mathbb E Z_{n,k}
 &=\binom nk^2 S_k^2 (2\pi)^{-k}\,
 \mathbb E_{x,y}\int_{\mathbb R^2}
 [\Phi(t)\Phi(u)]^{n-k}
 \frac{e^{-k Q_r(t,u)/2}}{\sqrt{1-r^2}}D_k\,dt\,du,
 \label{eq:jointcount}\\
 Q_r(t,u)&=t^2+u^2-2\Psi_r(at,bu).\nonumber
\end{align}
Indeed the off-support scores use disjoint cells outside the active block.
The area formula on sphere charts and the two tie lines gives the joint
score density times the conditional Jacobian product. More explicitly,
locally select $2k$ Gaussian coordinates with invertible coefficient
matrix for the tie equations. Solve for these coordinates, apply the
area formula to the resulting map of the parameters, and integrate out
the remaining coordinates. Its Jacobian divides the parameter Jacobian
by the determinant modulus of the coefficient matrix. A countable
partition gives the formula for nonnegative marks as well. At $r=0$ the
formula is precisely the product of the two factors in \cite[Section 3.1]{gaussian}.

For $s=\pm1$ one takes the finite-$n$ limit $r\to s$. In the integral the
kernel with $dt\,du$ is then
\begin{equation}\label{eq:enddensity}
 \frac{\sqrt{2\pi/k}}{b}
 e^{-k(t^2+u^2-a^2t^2)/2}\,dt,\qquad u=s at/b,
\end{equation}
with \eqref{eq:jacjoint} evaluated at $r=s$.
In fact $Q_r=t^2+(1-b^2)u^2+(bu-rat)^2/(1-r^2)$.
Substitute $bu=rat+\sqrt{1-r^2}\,v$ and use Lemma~\ref{lem:jacbounds}
with the integrable Gaussian in $t,v$ for fixed $k$. Continuity of
the determinant expectation follows from the explicit Gaussian coupling.
The count itself is locally constant at almost every endpoint game.
Each candidate support solves nonsingular linear systems for the
probability vectors and tie values, with nonzero coordinates and strict
off-support comparisons almost surely by the marginal laws. There are
finitely many candidates, so bounded convergence identifies the limit.

\section{The exponent of the mean}\label{sec:anneal}
\subsection{The direction cost}\label{sec:direction}
Let $b_0=\sqrt{2/\pi}$ and
\[
 I(a)=\sup_{h\in\mathbb R,\ l>0}
 \left\{ha+\frac{1-l}{2}
 -\log\left(b_0\int_0^\infty e^{hv-lv^2/2}\,dv\right)\right\}.
\]
The law of $a$ has a large-deviation principle at speed $k$ on $[0,1]$
with rate $I$. Indeed, it is the ratio of the sample mean of $|Z|$ to
the root mean square for independent standard normals. Apply the
two-dimensional Cram\'er theorem to $(|Z|,Z^2)$. The joint rate at
$(a\sqrt w,w)$ for $w>0$ is $I(a)+(w-1-\log w)/2$ by a change of
scale. The lower tail as $w\downarrow0$ has arbitrarily high exponential
cost by the chi-square bound. This proves the assertion by contraction.

Here are details useful for global optimization. For $0<a\le 1/\sqrt2$,
\[
 I(a)=-\tfrac12-\log(b_0 a).
\]
Indeed the concave dual reaches its limiting maximum at $h=-1/a,l=0$,
where the exponential law has second moment $2a^2\le1$, making the
one-sided derivative in $l$ nonpositive. For $a>1/\sqrt2$ set
\[
 M(v)=\varphi(v)/\Phi(v),\quad m_v=v+M(v),\quad L_v=1+vm_v,
 \qquad a=m_v/\sqrt{L_v}.
\]
These are the first and second moments $m_v,L_v$ of a standard normal
shifted by $v$ and conditioned to be positive. The map to $a$ is continuous,
with limits $1/\sqrt2$ and $1$ at the two ends (scale by $|v|$ at
$-\infty$ to get an exponential law). It is injective since
$h=v\sqrt{L_v},\ l=L_v$ solve the strictly concave dual by matching both
moments. Thus
\begin{equation}\label{eq:directioncost}
 I(a)=\frac{L_v-1-v^2}{2}-\log\frac{2\Phi(v)}{\sqrt{L_v}},
 \qquad I'(a)=v\sqrt{L_v}.
\end{equation}
In particular $I(0)=I(1)=+\infty$, $I(b_0)=0$, and the one-sided
derivatives agree at $1/\sqrt2$. On the upper interval the inverse
function theorem applies to the moment map since its covariance matrix
is positive definite. The reciprocal of $I''(a)$ is the Schur complement
$\operatorname{Var}(V)-\operatorname{Cov}(V,V^2)^2/\operatorname{Var}(V^2)$
under the tilted positive law of second moment one and mean $a$.
Hence $I''\ge 1/(1-a^2)\ge2$ there, and $I''=1/a^2\ge2$ on
the lower interval. In particular $I$ is strongly convex across the join.
At $b_0$, $1/I''(b_0)=1-3b_0^2/2$.

\subsection{A compact variational problem}
Define $H(p)=-p\log p-(1-p)\log(1-p)$ by continuity and set
\begin{align*}
 g(p,t)&=H(p)-p\log 2+(1-p)\log\Phi(t)-pt^2/2,\\
 F_r(p,t,u,a,b)&=g(p,t)+g(p,u)
                  -p[I(a)+I(b)]+p\Psi_r(at,bu).
\end{align*}
At $r=s=\pm1$ restrict to $bu=s at$ and use $\Psi_s(at,bu)=(at)^2/2$.
\begin{theorem}\label{thm:annealed}
For every fixed $-1\le r\le1$,
\begin{align}
 \beta(r)&=\lim_{n\to\infty}\frac1n\log\mathbb E N_n(r)
 =\sup_{0<p\le1,\ t,u\in\mathbb R,\ 0<a,b<1}F_r(p,t,u,a,b)\nonumber\\
 &=2\log\sup_{t,u,a,b}\left\{
 \sqrt{\Phi(t)\Phi(u)}
 +\tfrac12 e^{-[I(a)+I(b)]/2-Q_r(t,u)/4}\right\}.
 \label{eq:annealed}
\end{align}
The same limit holds along $r_n\to r$, with endpoint constraints
applied to the limiting problem. For $k/n\to p>0$ the fixed-size
exponent is $\sup_{t,u,a,b}F_r(p,t,u,a,b)$. In particular
$\Pr\{n^{-1}\log N_n(r_n)>\beta(r)+\varepsilon\}
\le e^{-n(\varepsilon-o(1))}$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:jacbounds}, the prefactors outside the score and
direction costs have polynomial precision. Indeed
$S_k^2 (2\pi)^{-k} k c_m^2=4^{1-k} k/(2\pi)$ by the chi mean product,
and $c_m^2/m!$ is between an inverse polynomial and one.
Use the same change of variable $v=(bu-r_n at)/\sqrt{1-r_n^2}$ as
in \eqref{eq:enddensity}. At an endpoint retain the dummy Gaussian
integration in $v$. The transformed quadratic is
$t^2+v^2+(1-b^2)u^2$, where
$u=(r_n at+\sqrt{1-r_n^2}\,v)/b$.
The factor $1/b\le\sqrt k$ and $|u|\le\sqrt k(|t|+|v|)$ permit
a uniform Gaussian tail bound outside large compact $t,v$ sets.
On those sets the directions near 0 and 1 can be removed at arbitrarily
large exponential cost by their large-deviation upper bound.
On the remaining compact sets the exponents converge uniformly.
Applying the large-deviation upper bound on a finite cover and the lower
bound on an open neighborhood of each trial point, together with
Stirling's formula, proves the fixed-size statement. At an endpoint the
best $v$ is zero. For $k=o(n)$ the deterministic bound $\binom nk^2$
is subexponential. The trial $p=1/2$, $t=u=0$, $a=b=b_0$ gives zero.
Taking the largest summand and optimizing the binary entropy in $p$
gives \eqref{eq:annealed}. Markov's inequality gives the probability bound.
\end{proof}

\subsection{Symmetry, uniqueness and the response at independence}
\begin{theorem}\label{thm:anneal-symmetric}
For $-1<r\le1$, put $c=r/(1+r)$. The maximizer of
\eqref{eq:annealed} is unique and symmetric, with $u=t>0$, $b=a>1/\sqrt2$,
and
\begin{equation}\label{eq:meanV}
 \beta(r)=2\log V_r,\quad
 V_r=\max_{t,a}\left\{\Phi(t)+\tfrac12
 e^{-I(a)-(1-ca^2)t^2/2}\right\},\qquad
 p_{\rm pool}(r)=1-\Phi(t)/V_r .
\end{equation}
The pooled fraction of equilibria outside any fixed neighborhood of this
support share is exponentially small. The maximizing parameters and
rate are real analytic in the interior. Along this branch
$\beta'(r)=p_{\rm pool}(r)(at)^2/(1+r)^2>0$.
At zero, $t=a=b_0$, $V_0=\Phi(b_0)+e^{-b_0^2/2}/2$.
Writing $p_0=e^{-b_0^2/2}/(2V_0)$, we have
\begin{align*}
 \beta'(0)&=p_0 b_0^4,\qquad
 p_{\rm pool}'(0)=-p_0 b_0^4(1+p_0-b_0^2)/2,\\
 \beta''(0)&=p_0 b_0^4\{4b_0^2(1-b_0^2)-2-b_0^4(1+p_0-b_0^2)/2\}.
\end{align*}
\end{theorem}
\begin{proof}
For $0\le r\le1$ the expression in braces in \eqref{eq:annealed}
exceeds one at $t=u=b_0$, $a=b=b_0$, by the independent formula.
Thus the supremum is attained away from the boundary, by the compactness
argument above. For $0\le r<1$,
$\Psi_r(z,w)\le c(z^2+w^2)/2$, so bounding each side separately
at fixed $p$ gives the symmetric supremum. The same inequality is an
equality on the feasible set at $r=1$. Uniqueness below forces both
one-side maximizers to agree.

For $r=-\rho$, $0<\rho<1$, the analogous bound by two separate
one-side problems fails because the quadratic rewards differences of
the aligned scores. We give a stationary-point argument that retains
the difference term. A symmetric trial with $a=b=b_0$ and sufficiently
small $t=u>0$ gives a value strictly above one in \eqref{eq:annealed},
by the positive derivative at zero. Thus a maximizer exists by the
compactness argument above and is interior. Order the thresholds so
$t\ge u$. Write
\[
 d=\frac{1-p}{p},\quad m=at,\quad n'=bu,\quad
 L=-\partial_1\Psi_r(m,n'),\quad K=-\partial_2\Psi_r(m,n'),
 \quad C=\frac{\rho}{1+\rho}.
\]
The covariance identities and stationarity equations give
\begin{align}
 L&=\rho(K+n'),\qquad K=\rho(L+m),\qquad K-L=C(m-n'),\label{eq:antislope}\\
 t+La&=d M(t),\qquad u+Kb=d M(u),\qquad
 I'(a)=-Lt,\quad I'(b)=-Ku.\label{eq:antistat}
\end{align}
Here $t>0$ since otherwise $L\le0$, contradicting the first score
equation. If $u\ge0$, both $L,K$ are positive directly. If $u<0$, then
$K+n'=[d M(u)-(1-b^2)u]/b>0$, again giving $L,K>0$.

First $a>1/\sqrt2$. Otherwise $Lat=1$, whence
$dM(t)=t+1/t$. But $1-p=\sqrt{\Phi(t)\Phi(u)}/V_r<\Phi(t)$, where
here $V_r$ denotes the unrestricted maximum in \eqref{eq:annealed}.
It follows that $d M(t)<\varphi(t)/\Phi(-t)<t+1/t$ by the Gaussian
tail lower bound (integrate by parts), a contradiction.
Next $m\ge n'$. This is automatic if $u\le0$. If $u>0$, then
\[
 Lm-Kn'=(K-Cm)(m-n'),\qquad K-Cm>0.
\]
The function $-aI'(a)$ is constant on the lower interval and strictly
decreasing on the upper interval. Indeed $aI'(a)>-1$ there by
\eqref{eq:directioncost} and $a^2 I''(a)>1$.
Thus $m<n'$ would force $a>b$, inconsistent with $t\ge u>0$.
Consequently $K\ge L$, $Lm\ge Kn'$ and $b\ge a$.

To bound the slopes, the support equation from optimizing $p$ gives
\[
 d^2 M(t)M(u)=b_0^2\exp\{I(a)+I(b)+(Lm+Kn')/2\}.
\]
By \eqref{eq:directioncost} and \eqref{eq:antistat},
$b_0\exp(I(a)+Lm/2)=a+Lt(1-a^2)$, and likewise for $b$.
Set $q=t(1-a^2)/a$ and $z=u(1-b^2)/b$. Substitution yields
\[
 (K/\rho+q)(L/\rho+z)=(1+Lq)(1+Kz),
\]
or, equivalently,
\[
 (KL-\rho)(1-\rho qz)+\rho(1-\rho)(1+Lq)(1+Kz)=0.
\]
The second term is strictly positive by the exponential identities.
If $qz\le0$, this proves $KL<\rho$. If $qz>0$, then $Lq,Kz<1$
because $a,b>1/\sqrt2$ and $Lm,Kn'<1$. Thus $KL\ge\rho$ would imply
$\rho qz<1$, again impossible. In particular $L^2\le KL<\rho$.

Finally, if $t>u$, monotonicity of $M$ and strong convexity of $I$ imply
\[
 t-u<Kb-La=L(b-a)+Cb(at-bu)
 \le L(Lt-Ku)/2+Cb(at-bu).
\]
For $u\ge0$, the last member is at most $(L^2/2+Cab)(t-u)$.
For $u<0$, the coefficients of $t$ and $-u$ are respectively
$L^2/2+Cab$ and $LK/2+Cb^2$. All these coefficients are strictly
below one. This contradiction forces $t=u$ and then $a=b$.
Maximizing in $p$ now gives \eqref{eq:meanV}. Strict localization
follows from uniqueness, the fixed-size upper bounds and compactness,
using the subexponential bound for vanishing supports.

It remains to prove uniqueness in \eqref{eq:meanV}.
A maximizer has $t>0$ by reflection and the derivative at zero.
Stationarity in the direction gives $I'(a)=c a t^2$.
For $c=0$ the claim follows by differentiation. For $c>0$ we have
$a>b_0$, and the argument above proves $a>1/\sqrt2$ for $c<0$, since a maximizer of \eqref{eq:meanV} is a symmetric maximizer of \eqref{eq:annealed}.
At stationarity set $v\sqrt{L_v}=ca t^2$, so
$L_v=1+c a^2 t^2$. The $t$ derivative gives
\begin{equation}\label{eq:annealstation}
 t(1-ca^2)=\sqrt{L_v}M(v)=a-ca(1-a^2)t^2 .
\end{equation}

For $c>0$ we have $v>0$. Eliminating $t$ gives
\[
 \sqrt{c m_v/v}\,M(v)+c a(v)^2=1 .
\]
The left side decreases through one at every root. Indeed $m_v/v$ is
decreasing, $M'=-m_v M$, and
$a a'\le m_v m_v'/L_v=m_v(1-a^2)$ since $L_v$ is increasing there.
The derivative at a root is therefore at most
$-m_v(1-ca^2)+2cm_v(1-a^2)<0$ since $2c\le1$.
This proves uniqueness and simplicity.

For $c<0$ put $D=-c$. On the diagonal $L=K=Dat<1$ and
$-a I'(a)=L^2/D$. Thus $a$ is a strictly decreasing analytic function
of $L$ in the admissible interval, since $-aI'(a)$ decreases from one
to zero on $(1/\sqrt2,b_0)$. Equation \eqref{eq:annealstation} gives
\[
 \frac{D}{L}=\frac{1}{at}=\frac{1}{a^2}+\frac{L}{1-L}.
\]
The left side decreases strictly and the right side increases strictly,
with nonzero derivatives. This proves uniqueness and simplicity.

The analytic implicit function theorem now applies on both sides of
zero. At zero the two equations
$I'(a)-ca t^2=0$ and \eqref{eq:annealstation} in its polynomial form
have triangular Jacobian in $(a,t)$ with diagonal $I''(b_0),1$.
Differentiation gives $a'(0)=b_0^3(1-3b_0^2/2)$ and
$t'(0)=a'(0)+b_0^5$. Differentiating \eqref{eq:meanV} and using stationarity
yields all the stated responses. As $r\downarrow-1$, $D\to\infty$ and
the last display forces $L\to1$, hence $a\to b_0$, $t\to0$,
$p_{\rm pool}\to1/2$ and $\beta'(r)\to1/2$.
\end{proof}

\subsection{Strict concavity and decreasing pooled support}\label{sec:concavity}
\begin{proposition}\label{prop:concavity}
For every $-1<r<1$, $\beta''(r)<0$ and $p_{\rm pool}'(r)<0$.
\end{proposition}
\begin{proof}
Parametrize the preceding symmetric maximum by $L=-cat$, allowing
both signs. Use the abbreviations
\[
 m=at,\quad K=m+L=\frac{m}{1+r},\quad
 h=1-L,\quad Q=h+La^2,\quad d=\frac{a^2}{Q},\quad
 \ell=L_v=1-Lm.
\]
Here $L<1$ and $h,Q>0$. Equation \eqref{eq:annealstation} and the
direction equation give
\[
 m=hd,\qquad aI'(a)=-Lm=v m_v,\qquad r=-L/K.
\]

We record elementary bounds along this branch. At $v=-.4,.4$ the
values of $a(v)$ are respectively in $(.781,.782),(.817,.818)$ and
$v m_v$ is respectively below $-.26$ and above $.38$.
Also $.797<b_0<.798$ and $M(1.04)>.24$.
These loose bounds follow with $3.14159<\pi<3.14160$ by bracketing
$e^{-x^2/2}$ between the alternating Taylor sums through degrees 7
and 8 in $x^2/2$, and integrating the same polynomials for $\Phi$.
Starting at $r=0$ we stay inside
$-.4<v<.4$ and $-.42<L<1$. Indeed for $L\ge0$ we have
$Lm\le L(1-L)\le1/4$. For $-.42\le L\le0$ and $a\le.818$ we have
$m<.84$ and $t<1.04$ from the displayed formulas (both increase in
$a$ and decrease in $L$ here). Thus $-Lm<.36$, and at $L=-.42$
we would contradict $L\ge-m/2$. This first-exit argument gives
$.78<a<.818$ throughout.

Write $A=(a I'(a))'$ with derivative in $a$. From
$m_v'=\ell(1-a^2)$, differentiation of $a=m_v/\sqrt\ell$ yields
\[
 A=\frac{2\ell J}{a[\ell+1-(\ell+2)a^2]},
 \qquad J=a^2+(\ell-1)(1-a^2).
\]
Along the branch $A>0$, since $(aI'(a))'=I'(a)+aI''(a)>0$ on the upper interval (Section~\ref{sec:anneal}); hence the
denominator $\ell+1-(\ell+2)a^2=\ell(1-a^2)+1-2a^2$ is positive there, and $J=a^2+(\ell-1)(1-a^2)$ is bounded below
as follows. For $L\le0$ we have $1\le\ell<1.36$ and $.636<a^2<.67$, so the denominator is below $1.36(.364)+1-1.272<.224$
and $2\ell J\ge2a^2>1.272$, giving $A>1.272/(.818\cdot .224)>6.8$. For $L\ge0$ we have $.75\le\ell\le1$ and
$.608<a^2<.637$, so the denominator is below $.392+1-1.216=.176$ and $J>.608-.25(.392)=.51$, giving
$A>2(.75)(.51)/(.7982\cdot.176)>5$.

Let $m_a=2t^2/a$ be the partial derivative at fixed $L$.
Then $B=A+L m_a>0$ since for $L<0$ we have $m_a<2.8$.
Consequently $a$ is locally a smooth function of $L$. Dots denote
differentiation in $L$. Direct differentiation gives
\[
 B\dot a=L d^2-m,\qquad B\dot m=-A d^2-m_a m,\qquad
 B\dot K=A(1-d^2)+m_a(L-m).
\]
Here $d<1$ and $\dot K>0$. For $L<0$, use $d<.67$ and
$6.8(1-.67^2)>2.8(.42+.84)$. For $0\le L<m$ one has $L<1/2$
since $m\le1-L$, so $d\le 2a^2/(1+a^2)<.78$,
$m\le a^2$ and $m_a\le 2a$. Thus $5(1-.78^2)>1.6(.637)$.
The case $L\ge m$ is immediate. Since $\dot m<0$ we have
$K-L\dot K=m-L\dot m>0$ for $L\ge0$, and for $L<0$ this follows
from $\dot K>0$. Hence $\dot r<0$.

It remains to show that $p=p_{\rm pool}$ increases with $L$.
Put $W=h^2/a^2+L^2\ge1/2$. Differentiating
$(1-p)/p=2\Phi(t)\exp\{I(a)+(t^2+Lm)/2\}$ gives
\begin{align*}
 -2 B\frac{d}{dL}\log\frac{1-p}{p}
 &=\frac{A d^2}{a}\left(2M(t)+2t+La-\frac{hQ}{a}\right)\\
 &\quad+2t d^2\left(\frac{M(t)+t}{a}W+L(L^2-h^2/a^2)\right).
\end{align*}
For verification $-B\dot t=(A+tW)d^2/a$.
The second parenthesis is positive. For $L<0$ this follows from
$h^2/a^2>L^2$. For $L\ge0$, use
\[
 (t/a)W-Lh^2/a^2=\frac{h}{a^2 Q}(h^3+a^2 L^3)>0.
\]
In the first parenthesis, if $L\ge0$ then
$2t>hQ/a$ by $2a^2>1\ge Q^2$. If $L<0$ use $M(t)>.24$ and
\[
 .24+t+La/2-hQ/(2a)>0 .
\]
Indeed the left side increases with $L$ at fixed $a$ since its
derivative is $Q/a-a^3/Q^2>0$. It increases with $a$ at fixed
$L\in[-.42,0]$ since $t_a>0$ and
$L/2-hL+hQ/(2a^2)>0$. Its value at $L=-.42$, $a=.797$ exceeds $.02$.
This proves $\dot p>0$. Now $\beta'(r)=pK^2$, with both positive
factors increasing in $L$ and $\dot r<0$, proving both signs.
\end{proof}

\paragraph{Expansion at the zero-sum endpoint.}
With $\epsilon=1+r\downarrow0$,
\[
 \beta(r)=\epsilon/2-3\epsilon^2/16+O(\epsilon^3),\qquad
 p_{\rm pool}(r)=1/2-3\epsilon/8+O(\epsilon^2).
\]
Indeed set $\delta=\epsilon/(1-\epsilon)$. The equations
\[
 aI'(a)=-\delta L^2,\qquad
 1-L=\delta L\big((1-L)/a^2+L\big)
\]
have invertible Jacobian at $(a,L,\delta)=(b_0,1,0)$.
Hence $L=1-\delta+O(\delta^2)$ and
$a=b_0-\delta/(b_0 I''(b_0))+O(\delta^2)$.
Substituting $m=\delta L$, $t=m/a$ into
$V_r=\Phi(t)+\exp(-I(a)-(t^2+Lm)/2)/2$ gives
$V_r=1+\delta/4-5\delta^2/16+O(\delta^3)$ using
$1/I''(b_0)=1-3b_0^2/2$. The asserted expansions follow by taking
the logarithm and the activity fraction in \eqref{eq:meanV}.

\section{A uniform comparison with a zero-sum game}\label{sec:biased}
\begin{theorem}\label{thm:biased}
There are absolute constants $K,C$ such that, for $0<\rho\le1$,
\[
 \mathbb E Z_{n,k}(-\rho)\le K n^C \rho^{1-k}.
\]
Consequently $\beta(-\rho)\le -\log\rho$, and for every sequence
$r_n\to-1$ the normalized logarithm tends to zero in probability,
in every finite $L^p$, and almost surely under any coupling across sizes.
\end{theorem}
\begin{proof}
First take $0<\rho<1$ and $n\ge2$. Freeze $a,b$ downwards to positive
multiples $A_0,B_0$ of $n^{-3}$. There are at most $n^6$ cells, and
$1\le a/A_0,b/B_0\le 1+2n^{-5/2}$ by the lower bound on the direction
means. For each cell take a fresh standard Gaussian $n\times n$ matrix
$W$ and independent standard normal vectors $g,h$ of length $n$.
Consider the zero-sum payoff matrix
\[
 C_0=\sqrt\rho\, W+\sqrt{1-\rho}
 \left(\frac{g\mathbf1^\top}{\sqrt k B_0}
       -\frac{\mathbf1 h^\top}{\sqrt k A_0}\right).
\]
In each player's score discard the additive term common to all actions.
The resulting score vectors are
$\sqrt\rho W y+\sqrt{1-\rho}\,(b/B_0)g$ and
$-\sqrt\rho W^\top x+\sqrt{1-\rho}\,(a/A_0)h$.
The score covariance retains the cross block $-\rho xy^\top$.
The two marginal variances $s_b,s_a$ lie between $1$ and
$1+C_1(1-\rho)n^{-5/2}$ for an absolute $C_1$.

The active covariance before inflation has least eigenvalue $1-\rho$.
Hence its new value lies between the old matrix and
$(1+C_1n^{-5/2})$ times that matrix in the positive semidefinite order.
At every score the new active density is therefore at least a constant
times the old one, by determinant comparison in dimension $2k$ and
the inverse order of the precisions. The off-support factors also lose
at most a fixed constant in product. In fact $\Phi(t/\sqrt{s_b})$
increases with $s_b$ for negative $t$, and the log derivative for
$t\ge0$ is bounded in modulus by $\sup_{v\ge0}v\varphi(v)$ for $s_b\ge1$.

On the active block let $E,F$ be tangent frames to the two simplices,
orthogonal to $e$. Given the ties, the absolute Jacobian product in
the biased game is
\[
 \frac{k}{ab}\left|\det E^\top C_0 F\right|^2.
\]
Indeed $E^\top C_0 y=0$ and the change from the tangent at $y$ to
$e^\perp$ along $y$ has determinant modulus $1/b$
(the inverse is orthogonal projection from $e^\perp$ to $y^\perp$).
The other factor is $1/a$. The block $X^\top W Y$ is still independent
standard Gaussian after conditioning on both score vectors and the other
blocks. Its coefficient in the compressed matrix is represented by
$\sqrt\rho E^\top X$ on the left and $Y^\top F$ on the right.
The expected determinant square is at least
$\rho^m a^2 b^2 m!$ since the degree $m$ part is the centered Gaussian
block determinant times the two basis determinants and $\rho^{m/2}$,
orthogonal to every lower degree term (each permutation uses distinct
entries). Thus the conditional product is at least $k ab\rho^m m!$.

Use \eqref{eq:jointcount} also for the modified scores with their new
covariances and Jacobians. The area formula applies since the score
covariance is nonsingular. On $t^2+u^2\le 32 n$, Lemma~\ref{lem:jacbounds}
and $ab\ge1/k$ now bound the original integral by a polynomial times
$\rho^{-m}$ times the modified count on that cell. The latter is at most
one. Indeed $C_0$ has a density and a nondegenerate zero-sum game has
a finite equilibrium set, which is convex by minimax, hence a singleton.

For the omitted tail, use $v=(bu+\rho at)/\sqrt{1-\rho^2}$ as above.
The original $Q_{-\rho}$ dominates $t^2+v^2$ and also
$(t^2+u^2)/2$ by the largest covariance eigenvalue bound. Thus
$e^{-kQ_{-\rho}/2}\le e^{-4kn}e^{-k(t^2+v^2)/4}$
on the tail. All remaining factors after integration are bounded by
$4^n$ times a polynomial in $n$, uniformly in $\rho$. Summing over
cells proves the assertion. The endpoint follows by uniqueness or
continuity. For $r_n\to-1$ sum over $k$, use Markov with each fixed
positive exponent to get summable tails, then apply Borel--Cantelli
and the bound $0\le n^{-1}\log N_n\le\log4$.
\end{proof}

\subsection{A comparison independent of continuation}
\begin{corollary}\label{cor:sep}
For every fixed $-1\le r\le-.03434$,
\[
 \Pr\{L_n(r)\le .277248\}\longrightarrow1.
\]
For $r\le-.035$ the constant can be replaced by $.277164$. By Theorem 1 of \cite{gaussian} (proved there with computer assistance), these imply strict separation from the typical count at zero. In particular the gap in the second comparison exceeds $.000085$ with high probability under any joint coupling with the independent game. This conclusion does not require existence of a limit at the negative correlation.
\end{corollary}
\begin{proof}
The tangent at zero in Proposition~\ref{prop:concavity} gives
$\beta(r)\le\beta(0)+p_0b_0^4 r$. At the endpoint $-1$ use continuity. Direct rational enclosures give
\[
 .28164438<\beta(0)<.28164439,\qquad
 .12803588<p_0 b_0^4<.12803590.
\]
Substitution gives strict inequalities at the two cutoffs. Apply Theorem~\ref{thm:annealed} and the asserted independent limit for the comparison.

For detail, \texttt{separation.py} brackets $\pi$ by Machin's formula and successive arctangent partial sums of lengths 15 and 16. Integrating alternating exponential sums of lengths 11 and 12 brackets $\Phi$ on $[0,1]$. For $|x|<1$ the exponential bounds use degrees 13 and 14, adding twice the next term to the upper bound for positive arguments. Compare $V_0$ to exponentials of half the proposed rate endpoints. The same arithmetic bounds $-\beta''(0)>.15521$, so under (H), with the enclosure of Theorem~\ref{thm:scalarresponse}, the gap $\beta-s$ is itself strictly concave near zero.

For an independent check avoiding differentiation of the mean optimum, $I(a)\ge(a-b_0)^2$ by strong convexity. With $D=\rho/(1-\rho)$ this implies
\[
 I(a)+D a^2 t^2/2\ \ge\ d(t)=\frac{b_0^2Dt^2}{2+Dt^2}.
\]
In \eqref{eq:meanV} at $r=-\rho$ bound $d(t)$ below by its value at each left endpoint $l$ of 200 equal subintervals in $[0,1]$. Extend the last to infinity. The resulting upper function $\Phi(t)+\exp(-t^2/2-d(l))/2$ has maximum at $b_0 e^{d(l)}$ clipped to that subinterval, by differentiation. The unclipped value is below one for the tested parameters. The rational bounds give $\beta(-.035)<.2772$ and $\beta(-.04)<.277$ independently of concavity.
\end{proof}

\subsection{An unavoidable change in the retained region}\label{sec:oldbox}
The independent-case upper bound in Section~\ref{sec:correlated-upper} uses a fixed region of support sizes and tie scores. A portion of the negative half of the parameter range forces us to move that region. In fact for $-1\le r\le-5/6$, with probability tending to one \emph{no} equilibrium satisfies both $k/n\ge.26$ and both normalized ties at least $.63$.
For $r=-\rho>-1$ and $t,u\ge.63$, the inequality $(at)^2+(bu)^2\ge 2abtu$ gives
\[
 \Psi_r(at,bu)\le-\frac{\rho}{1-\rho}abtu\le-5(.63)^2ab .
\]
The boundary exponential trial in the direction cost gives $I(a)\ge-1/2-\log(b_0 a)$ for every $a$. Hence
\[
 -I(a)-I(b)+\Psi_r(at,bu)
 \le 1+\log(b_0^2ab)-5(.63)^2ab
 \le-\log(5(.63)^2\pi/2)<-1.13.
\]
The independent part $g(p,t)+g(p,u)$ is at most $\beta(0)<.282$. The restricted exponent is below $.282-.26(1.13)<-.01$ by the closed-set bound in Theorem~\ref{thm:annealed}. At $-1$ the tie constraint makes simultaneous positive ties impossible. This obstruction concerns the choice of retained region and does not depend on any choice of scalar solution.

\section{The zero-sum boundary and its critical window}\label{sec:minus}
\begingroup
\newcommand{\EEz}{\mathbb E}
\newcommand{\PPz}{\mathbb P}
\newcommand{\bdz}{b_{\rm G}}
\newcommand{\Mz}{\mathcal M}
\newcommand{\dz}{\mathcal D}
\newcommand{\Kz}{\mathcal K}
\newcommand{\xz}{\xi}
\newcommand{\yz}{\upsilon}
Here $\epsilon=1+r_n$ is the distance to zero sum. The notation $D_m$ below denotes a normalized square-matrix moment, distinct from the tie Jacobian in Section~\ref{sec:joint}. The apparent density singularity at $r=-1$ hides two scales. The number
of equilibria has a nontrivial \emph{mean} on a window of width $1/n$.
The strategy and payoff limits hold throughout any shrinking neighborhood.
This section requires no numerical or transfer hypothesis.

\begin{theorem}\label{thm:minus}
Let $\epsilon=1+r_n\to0$ with $\epsilon\ge0$, and write $L=n\epsilon$.
For $z>0$ put
\begin{equation}\label{eq:dlimit}
 \dz(z)=e^{-z}\operatorname{erfc}(\sqrt z)
              +\frac{1-e^{-2z}}{\sqrt{\pi z}},\qquad \dz(0)=1.
\end{equation}
Then, with $N=N_n(r_n)$,
\begin{align*}
 L\longrightarrow 2z<\infty &\quad\Longrightarrow\quad
       \EEz N\longrightarrow e^z\dz(z),\\
 L\longrightarrow\infty &\quad\Longrightarrow\quad
       \log\EEz N\sim L/2 .
\end{align*}
Here $e^z\dz(z)=\operatorname{erfc}(\sqrt z)+2\sinh(z)/\sqrt{\pi z}>1$
for every $z>0$, since $\int_0^{\sqrt z}e^{-v^2}\,dv<\sqrt z$.
Thus $L=o(1)$ implies uniqueness with high probability and bounded $L$
implies tightness. In every case $n^{-1}\log N\to0$ in probability,
in every finite $L^q$ and almost surely under any coupling across sizes.

With probability tending to one, \emph{all} equilibria have the following
limits, in the sense of convergence of the largest error in the game.
The support share tends to $1/2$, each $n\|\sigma\|_2^2$ tends to $\pi$,
and both payoffs multiplied by $\sqrt n$ tend to zero.
For either player, the empirical law over actions of the player's own
probability multiplied by $n$ and the pure action score against the opponent
multiplied by $\sqrt n$ converges in quadratic Wasserstein distance to
\[
 \tfrac12\,\mathcal L(\sqrt{2\pi}|G|,0)
 +\tfrac12\,\mathcal L(0,-\sqrt\pi|G|),\qquad G\sim N(0,1).
\]
\end{theorem}

A distributional consequence follows without any second moment. Since $N$ is an integer at least one, $\Pr(N>1)\le\EEz N-1$. Thus in the finite window
\[
 \liminf \Pr(N=1)\ge 2-e^z\dz(z).
\]
For example at $z=1$ the right side exceeds $.516$. This follows by integrating the alternating expansion of $e^{-x^2}$ through degree $18$ in $x$ on $[0,1]$ for a lower bound on $\operatorname{erf}(1)$, and summing the series for $\sinh(1)$ through $1/9!$ with remainder below $2/11!$. Thus one is eventually the unique median at this scaling.

The limit of the mean for $z>0$ does not imply a limit distribution or
a positive limiting probability of multiplicity. The second assertion
concerns $\log\EEz N$ for $L\to\infty$ and $\epsilon\to0$. The finer scale of $\log N$ within $o(n)$ remains open in that joint limit. Theorem~\ref{thm:sharpminus} takes the dimension limit first at fixed $\epsilon>0$.

\subsection{An absolute determinant calculation}
Let $G,H$ be $m\times m$ standard Gaussian matrices with independent
corresponding pairs of correlation $\rho\ge0$. Put
\[
 c_m=\EEz|\det G|,\qquad
 D_m(\rho)=\frac{\EEz|\det G\det H|}{m!}.
\]
We use $D_0=c_0=1$. Always $\rho^m\le D_m(\rho)\le1$ by the signed
moment and Cauchy--Schwarz. Write $\delta=1-\rho^2$ and
$\Psi(x)=\sqrt{1-x^2}+x\arcsin x$.

\begin{lemma}\label{lem:dwindow}
Write $I_x(a,b)$ for the regularized incomplete beta function.
For $m\ge1$, $0\le\rho<1$,
\begin{equation}\label{eq:dfinite}
 D_m(\rho)=a_m\frac{1-\rho^{2m}}{\sqrt{1-\rho^2}}+
       \rho^m I_{\rho^2}(m/2,1/2),\qquad
 a_m=\frac{c_m^2}{m!}=\frac{\Gamma((m+1)/2)}{\sqrt\pi\,\Gamma(1+m/2)}.
\end{equation}
For $m\to\infty$, $\rho=1-\epsilon\to1$, one has
\[
 D_m(\rho)\longrightarrow\dz(z)\ \text{if }m\epsilon\to z<\infty,
 \qquad D_m(\rho)\sim (\pi m\epsilon)^{-1/2}\ \text{if }m\epsilon\to\infty .
\]
\end{lemma}
\begin{proof}
For a standard normal pair with correlation $x$ the absolute product
moment is $(2/\pi)\Psi(x)$, by polar integration. This proves $m=1$.
For $\ell=m-1\ge1$, remove the last column in each matrix, leaving
volumes $V,V'$ and unit normals $h,h'$ with $s=h^\top h'$.
Conditional integration of the last columns gives
$VV'(2/\pi)\Psi(\rho s)$. Differentiating the Gaussian expectation
in $\rho$ gives a sum over entries of products of the two corresponding
partial derivatives of the absolute determinants. This follows by
differentiating the Gaussian density, which gives the sum of mixed
second derivatives in the paired entries, and integrating by parts.
The first weak derivatives suffice and are bounded by polynomials.
Each column gives the same derivative contribution. For the last
column, the conditional expectation of the dot product of the two
gradients is $VV's(2/\pi)\arcsin(\rho s)$ by the Gaussian sign formula
(again a polar angle computation). Thus
\[
 D_m-\frac{\rho}{m}D'_m=
       \frac{2}{\pi m!}\EEz\left[VV'\sqrt{1-\rho^2s^2}\right].
\]

Integrate the two normals on the spheres by the zero counting formula
for their orthogonality equations, counting both signs on each sphere.
Each Jacobian is a volume, so the conditional expectation now uses
$V^2(V')^2$. The density of the zero constraints relative to independent
matrices is $(1-\rho^2s^2)^{-\ell/2}$. In the common perpendicular space
the $\ell-1$ tangent rows have correlation $\rho$. In the remaining
tangent row the two variances are $\delta/(1-\rho^2s^2)$ and the
correlation has magnitude $\rho |s|$. This follows by conditioning
each column on its two zero normal projections, using the inverse of
the $2\times2$ correlation matrix with off-diagonal $\rho s$.
Thus the two squared volumes contribute the factor
$\delta^2/(1-\rho^2s^2)^2$ times the product of squared determinants
with standardized rows.

For two $\ell$-square matrices of this type the standardized squared
product moment divided by $(\ell!)^2$ is
\[
 P_\ell(\rho,s)=\sum_{j=0}^\ell (j+1)\rho^{2j}
        \left(1-\frac{j(1-s^2)}{\ell}\right).
\]
To verify it, the moment is symmetric and multiaffine in the squared
row correlations, by Wick's rule and determinant multilinearity.
With $d$ identical rows and all other pairs independent its value is
$\prod_{i=\ell-d+1}^{\ell}(1+2/i)$ by orthogonalization of the shared
rows followed by averaging the two completions. The coefficient of the
elementary symmetric polynomial of degree $j$ is
$(j+1)/\binom{\ell}{j}$, since
\[
 \sum_{j=0}^d\binom dj\frac{j+1}{\binom\ell j}
 =(\ell+1)(\ell+2)\int_0^1 u(1-u)^{\ell-d}\,du .
\]
Evaluation at $\ell-1$ values $\rho^2$ and one $\rho^2s^2$ gives the formula.

Under independence, the density of $s$ is
\[
 C_m(1-s^2)^{(m-3)/2},\qquad
 C_m=\frac{\Gamma(m/2)}{\sqrt\pi\,\Gamma((m-1)/2)} .
\]
Calibrating the
constant at $\rho=0$ and substituting $s=v/\sqrt{1+v^2}$ gives
\begin{align*}
 \frac{D_m-\rho D'_m/m}{a_m}
 &=C_m\delta^2\int_{\mathbb R}
    \frac{(1+v^2)P_\ell(\rho,s)}{(1+\delta v^2)^{(m+2)/2}}\,dv\\
 &=\frac{\sqrt\delta}{m}
 \sum_{j=0}^{m-1}(j+1)\rho^{2j}\big(1+\delta(m-1-j)\big)\\
 &=\delta^{-1/2}-\frac{(1-\rho^{2m})\rho^2}{m\delta^{3/2}} .
\end{align*}
The second line uses the beta integrals for the constant and quadratic
terms, with ratio $1/((m-1)\delta)$ of the latter integral to the former.
The last line follows by multiplying the finite sum by $\delta^2$
and collecting powers of $\rho^2$.
Direct differentiation of \eqref{eq:dfinite} gives this same equation
using $2/\mathrm B(m/2,1/2)=m a_m$. Both functions extend continuously
to one with value one, and their difference solves the homogeneous
equation, hence is a multiple of $\rho^m$ vanishing at one.
This proves the identity.

Finally $a_m\sim\sqrt{2/(\pi m)}$. If $X_m$ has the beta law with
parameters $m/2,1/2$ then $m(1-X_m)\Rightarrow\chi_1^2$ by the
independent chi-square ratio representation. Thus for $m\epsilon\to z>0$
finite, the beta term before multiplication by $\rho^m$ tends to
$\operatorname{erfc}(\sqrt z)$. For $m\epsilon\to\infty$ the entire
second term is at most $e^{-m\epsilon}$ and the first gives the stated
equivalent. The signed bound handles $m\epsilon\to0$.
\end{proof}

\subsection{A nonsingular comparison measure}
Use unit directions $x,y$ on the two positive support spheres, thresholds
$t,u$ for $Ay,B^\top x$, $p=k/n$, $m=k-1$,
$a=\mathbf1^\top x/\sqrt k$, $b=\mathbf1^\top y/\sqrt k$ and
$h=\sqrt{(1-a^2)(1-b^2)}$. Let $Z,W$ be independent standard normals,
independent of these uniform directions, and write
\[
 (\sqrt k\,a t,\sqrt k\,b u)
    =(\alpha Z+\omega W,-\alpha Z+\omega W),\quad
 \alpha=\sqrt{1-\epsilon/2},\quad\omega=\sqrt{\epsilon/2}.
\]
The counting measure of expected equilibria, keeping these integration
variables, is the sum over $k$ of the indicated product probability
measures multiplied by
\begin{align}
 B_{nk}\Kz_r\exp F(t,u),\qquad
 B_{nk}&=\binom nk^2 2^{2-2k}\frac{m!}{c_m^2},\label{eq:measureminus}\\
 F(t,u)&=-\tfrac{k}{2}\big[(1-a^2)t^2+(1-b^2)u^2\big]
       +(n-k)\log\big(\Phi(t)\Phi(u)\big).\nonumber
\end{align}
Here $\Kz_r$ is the conditional absolute Jacobian product divided by
$kab\,m!$. Indeed, the change from thresholds to the two scalar
projections has Jacobian $kab$ and absorbs the correlated density,
including its singular prefactor. The remaining directions give the
sphere constants as in Section 3.1 of \cite{gaussian}.

For clarity, after pulling out the factors $\sqrt k\,a,\sqrt k\,b$,
the two determinants have matrices
\[
 G-e_1\left(\frac{r\sqrt k\,h u}{a}e_1+
       \frac{\sqrt{1-r^2}\sqrt{1-a^2}}a\,\xz\right)^\top,\qquad
 H^\top-e_1\left(\frac{r\sqrt k\,h t}{b}e_1+
       \frac{\sqrt{1-r^2}\sqrt{1-b^2}}b\,\yz\right)^\top .
\]
Here the entry correlation of $G,H$ is $r$, and $\xz,\yz$ are fresh
independent standard Gaussian vectors. This uses tangent frames whose
first columns point toward the constant vector when the projection is
nonzero. For $k=1$ take $\Kz_r=1$. For $k>1$ the second moment of the first
determinant divided by $m!$ is
$1+(1-r^2)(1-a^2)/a^2+r^2 k h^2u^2/(ma^2)$,
and the second obeys the swapped formula. In particular,
\[
 \Kz_r\le C k(1+t^2+u^2),\qquad
 \Kz_{-1}=1+\frac{k h^2t^2}{m b^2}
 \quad\text{at }u=-at/b .
\]
At $r=-1$ the matrices are opposite transposes in determinant magnitude.
Formula \eqref{eq:measureminus} extends to this endpoint by dominated
convergence at fixed $n$. Indeed all supports have nonsingular tie
systems and strict unused inequalities almost surely whenever feasible,
by the marginal Gaussian general position conditions. Under continuous
coupling feasible supports persist and compactness excludes new supports
in the limit by strictness. Equilibrium existence and the product
structure of the zero-sum equilibrium set give uniqueness, since the
set is finite. Thus \eqref{eq:measureminus} at $\epsilon=0$ defines a
\emph{probability} $\Mz_0$ under which $W$ is still an independent normal.

On $a,b$ bounded below and $|t|+|u|\le1$,
\begin{equation}\label{eq:Kcontrol}
 |\Kz_r-D_m(|r|)|\le C(\sqrt\epsilon+|t|+|u|),\qquad
 \Kz_r\ge (1-C|tu|)D_m(|r|).
\end{equation}
For the first inequality apply Cauchy--Schwarz to the difference of
the products, using the preceding second moments with the leading
one removed for a determinant difference. For the second, Jensen's
inequality first removes both independent noises. Flipping the first
column of both $G,H$ and averaging inside the absolute value cancels
both single-shift terms. The double shift costs at most
$k h^2 |tu|\,\EEz|\det G_{11}\det H_{11}|/(ab\,m!)$, where subscripts
delete row and column one. In fact the absolute minor moment is at most
$\pi/(2m)$ times the full absolute moment. Condition on all but column
one. The full moment is at least $(2/\pi)\EEz VV'$, and the minor product
averages to at most $\EEz VV'/m$ by simultaneous rotational invariance
of the normals, since $|h_1h'_1|\le(h_1^2+(h'_1)^2)/2$ for those normals.
This proves \eqref{eq:Kcontrol}.

\subsection{Uniform localization, including small supports}\label{sec:locmin}
Write $\bdz=\sqrt{2/\pi}$ and $\Mz_\epsilon$ for the measure in
\eqref{eq:measureminus}. For any fixed small $\theta>0$ set
\[
 U_\theta=\{|p-1/2|,\ |a-\bdz|,\ |b-\bdz|,\ |Z|/\sqrt n
                  \ \text{all less than }\theta\}.
\]
We claim that, for all sufficiently small $\epsilon$,
\begin{equation}\label{eq:zmass}
 \Mz_\epsilon\big((U_\theta\cap\{|W|\le\theta\sqrt n\})^c\big)
 \le C e^{-c_\theta n}+C e^{-c/\epsilon},
\end{equation}
with the second term interpreted as zero at $\epsilon=0$.

First take $k\le n/100$. If either threshold is below one then
$\exp F\le\Phi(1)^{n-k}$, which wins exponentially over $B_{nk}$
since $2H(1/100)+0.99\log\Phi(1)<0$ for binary entropy $H$.
The factor $\Kz_r$ has polynomially bounded expectation because
$a,b\ge1/\sqrt k$. Two thresholds above one are impossible at
$\epsilon=0$. For $\epsilon>0$, return to $dt\,du$. On $t,u\ge1$ the normal
density together with $e^F$ is bounded, for $\epsilon\le1/4$, by
\[
 \frac{Ck}{\sqrt\epsilon}\,\big[\Phi(t)\Phi(u)\big]^{n-k}
 e^{-k(t^2+u^2)/2}\exp\{-k(a^2 t^2+b^2u^2)/(8\epsilon)\}.
\]
Indeed, the common Gaussian mode costs $k(at+bu)^2/(4\epsilon)$ in
the exponent before restoring the individual penalties.
The sphere satisfies $\PPz(a\le s)\le(Cs)^k$. Intersect with
the independent event that the generating normal vector has norm
at most $2\sqrt k$; since $a$ depends only on the direction, which is
independent of the norm, $\PPz(a\le s)=\PPz(a\le s\mid\|g\|\le2\sqrt k)$ for that
vector $g$. Then bound the probability of absolute coordinate
sum at most $2ks$ by the simplex volume times the maximum density.
Integration gives
$\EEz e^{-ka^2 t^2/(16\epsilon)}\le(C\sqrt\epsilon/t)^k$.
Use the remaining half of the penalty and $a,b\ge1/\sqrt k$ for an
integrable factor $e^{-(t^2+u^2)/(16\epsilon)}$. Since
$e^{-t^2/2}/t\le C(1-\Phi(t))$ for $t\ge1$ and
$\binom nk(1-\Phi(t))^k\Phi(t)^{n-k}\le1$, the contribution for each
$k$ is at most
$C k^3(C\epsilon)^k\epsilon^{-1/2}e^{-c/\epsilon}$. Summing proves the required
small-support estimate.

For $p\ge1/100$ one can discard $a$ or $b$ below a sufficiently small
fixed constant $d$, or $|Z|$ or $|W|$ above $M\sqrt n$ for sufficiently
large fixed $M$, at exponentially small cost. Use the same sphere
bound and Gaussian tails with $e^F\le1$ and $B_{nk}\le C\sqrt n\,4^n$.
On the remaining compact range $\Kz_r$ is bounded, by the second-moment formula with $a,b\ge d$ and bounded thresholds (the general bound $\Kz_r\le Ck(1+t^2+u^2)$ is not bounded), and
$|F(t,u)-F(t_0,u_0)|\le C\sqrt\epsilon\, n$, where $(t_0,u_0)$ denotes
the thresholds at $\epsilon=0$ for the same $Z$. Since $\Kz_{-1}\ge1$,
it suffices here to prove exponential localization under $\Mz_0$.

At zero sum both equilibrium strategies on this range have norm
$\le10/(d\sqrt n)$. Restrict both simplexes to this norm bound.
The resulting minimax value equals the original value on this event,
as the saddle remains feasible. As a function of the matrix the
restricted value has Lipschitz constant at most $100/(d^2 n)$ in
Frobenius norm and has mean zero by transposition and negation.
Gaussian concentration therefore bounds $|Z|>\gamma\sqrt n$
exponentially for each fixed $\gamma>0$, since the game value is
$Z/(kab)$. The $W$ tail is immediate. On $|Z|\le\gamma\sqrt n$,
\[
 B_{nk}e^{F(t_0,u_0)}\le C\sqrt n\,
  \exp\{2n[H(p)-\log 2]+C\gamma n\}.
\]
Under the product direction law, $a,b$ concentrate exponentially at
$\bdz$ by the representation as a mean absolute Gaussian divided by
a root mean square. Taking $\gamma$ small depending on $\theta$
proves \eqref{eq:zmass}.

\subsection{Completing the boundary proof}
On $U_\theta$, the derivative of $F$ in the common scalar shift
$(t,u)=(t_0,u_0)+s(1/a,1/b)/\sqrt k$ at zero, divided by $\sqrt n$, is
\[
 A=\frac{1-p}{\sqrt p}
 \left(\frac{\varphi(t_0)}{a\Phi(t_0)}
       +\frac{\varphi(u_0)}{b\Phi(u_0)}\right)
 -\sqrt p\left(\frac{(1-a^2)t_0}a+\frac{(1-b^2)u_0}b\right)
 =\sqrt2+O(\theta).
\]
The second derivatives in the two scalar projections are bounded
on this neighborhood. On $|W|\le\theta\sqrt n$, Taylor expansion and
$|1-\alpha|\le\epsilon$ give
\begin{equation}\label{eq:windowexp}
 F(t,u)-F(t_0,u_0)=\sqrt{L/2}\,A W+O(\theta L+\epsilon W^2).
\end{equation}
The shift $(t,u)-(t_0,u_0)$ is not exactly a common scalar shift: its part $(\alpha-1)Z(1/a,-1/b)/\sqrt k$ has opposite signs in the two coordinates. That part is $O(\epsilon|Z|/\sqrt k)$ and is covered by the $O(\theta L)$ term.
All constants here are uniform for small $\theta$. The ratio
$\Kz_r/\Kz_{-1}$ is bounded above and below by a constant and a
positive constant times $D_m(|r|)$, respectively, by \eqref{eq:Kcontrol}.
If $L\to2z<\infty$, this ratio converges in $\Mz_0$ probability to
$\dz(z)$ by Lemma~\ref{lem:dwindow} and localization.
The remainder in \eqref{eq:windowexp} vanishes in probability by
taking $\theta$ arbitrarily small. The exponential on any fixed small
neighborhood is dominated by $C\exp(C|W|+W^2/4)$ for bounded $L$.
Using the independent Gaussian $W$ and \eqref{eq:zmass} gives
$\EEz N\to\dz(z)\EEz e^{\sqrt{2z}W}=e^z\dz(z)$.

If $L\to\infty$, the lower ratio is at least $c/\sqrt L$ on this
neighborhood for all large $n$, by the same lemma uniformly for
$k/n$ near $1/2$ (or by taking subsequences).
Integrate \eqref{eq:windowexp} in $W$ with the error replaced by its
two signed bounds. The two Gaussian integrals have logarithms
$L(1/2+O(\theta+\epsilon))+o(1)$ by completing the square, since their
shifted means are $O(\sqrt L)=o(\sqrt n)$ and the cutoff loses a
vanishing fraction. Now $\Mz_0(U_\theta)\to1$. The loss $O(\log L)$
in the lower bound is negligible. Applying \eqref{eq:zmass} and then
letting $\theta\downarrow0$ proves the mean estimate. The normalized
logarithm conclusions follow by Markov's inequality, summability,
and the deterministic bounds $1\le N\le4^n$ almost surely.

Finally, \eqref{eq:zmass} and Markov's inequality localize all
equilibria. The empirical measures of the active $\sqrt k\,x_i$ and
$\sqrt k\,y_j$ concentrate at the half-normal law with exponentially
small error probability at each fixed bounded Lipschitz test and
tolerance under the product direction law. This follows by normalizing
independent absolute Gaussians, using concentration of their root mean
square and bounded-summand concentration. These errors remain negligible
in the counting measure by the last entropy bound in the localization
proof with sufficiently small $\gamma$, followed by sufficiently small
$\epsilon$. The unused unit scores conditionally have independent standard
normal laws truncated above at the corresponding threshold, since
they use disjoint cells outside the active block. Their bounded test
averages obey exponential concentration uniformly as $t,u\to0$,
and the mean count is subexponential. Active probabilities are scaled
by $n\sigma_i=\sqrt k\,x_i/(pa)$ for the row player, whose scaled
unit scores have multiplier $1/(\sqrt p\,b)$, and symmetrically for
the other player. These formulas and $n\|\sigma\|_2^2=1/(pa^2)$
give the stated limits. A countable convergence-determining family
of bounded Lipschitz tests, truncating a summably weighted metric
at any fixed accuracy, gives weak convergence simultaneously over
equilibria.

For the stronger metric, note that the square of a standard normal truncated above at a threshold in $[-1,1]$ has a uniformly bounded moment generating function at $1/4$. A Chernoff bound therefore gives exponential concentration of the empirical second moment on the unused actions around its conditional mean, which tends to one as the threshold tends to zero. Since $k/n\to1/2$ and the counting measure has mass $e^{o(n)}$, the estimate holds simultaneously over the equilibria with high probability. The active unit scores tend to zero. The scaled empirical second moment of the scores thus tends to $\pi/2$, using $1/(p b^2)\to\pi$ on the row side and the analogous factor on the column side. The strategy second moment tends to $\pi$ by the norm formula. These are exactly the second moments of the displayed law. The characterization of quadratic Wasserstein convergence by weak convergence and convergence of second moments now applies, also to any sequence chosen to maximize the distance. This proves Theorem~\ref{thm:minus}.
\endgroup

\section{The common-payoff boundary and pure equilibria}\label{sec:plus}
At $r=1$ both players maximize the same matrix. The equilibrium of highest common payoff is the almost surely unique largest entry. Other equilibria, including mixed ones, must still be counted. Formula \eqref{eq:enddensity} at $s=1$ forces $a t=b u$, and Theorem~\ref{thm:annealed} gives the mean exponent for every sequence tending to this end. To distinguish such sequences at the level of individual games, consider the pure count $K_n$. Dependence in pure-equilibrium counts was studied by Rinott and Scarsini \cite{rinott}; as summarized in \cite[Section~1.3]{mqs}, for a fixed correlation the pure count tends to zero under negative dependence, is asymptotically Poisson of mean one under independence and diverges under positive dependence. Berg and Weigt \cite{bw} found the mean exponent $2r/(1+r)$ and self-averaging for $r>0$ by a direct calculation. At identical payoffs only the ranking of the entries matters, so the mean $n^2/(2n-1)$ and the limit $K_n/n\to1/2$ are the identical-payoff case of Mimun, Quattropani and Scarsini \cite[Proposition~3.1 and Corollary~3.3]{mqs}. We give the Gaussian argument here to make the window $(1-r_n)\log n\to\lambda_+$ and its scope explicit.

\begin{proposition}\label{prop:pure}
For every $r_n\to1$, $K_n/\mathbb E K_n\to1$ in probability, with $\mathbb E K_n=n^{1-o(1)}$. If $(1-r_n)\log n\to\lambda_+\in[0,\infty]$ then
\[
 K_n/n\xrightarrow{\mathbb P}
 \mathbb E\frac{1}{1+\exp(2\lambda_+-2\sqrt{\lambda_+}\,Z)},
 \qquad Z\sim N(0,1),
\]
where the value for $\lambda_+=\infty$ is zero. At $r=1$, $\mathbb E K_n=n^2/(2n-1)$ and $K_n/n\to1/2$ in probability. For fixed $-1<r<1$,
$\mathbb E K_n=n^{2r/(1+r)+o(1)}$.
It concentrates relative to its mean for $r>0$ and vanishes in probability for $r<0$. At zero its distribution tends to Poisson of mean one.
\end{proposition}
\begin{proof}
Let $P_n=\mathbb E[\Phi(X)^{n-1}\Phi(Y)^{n-1}]$ for a standard normal pair of correlation $r$. This is the probability of one specified pure equilibrium, by the two disjoint sets of competitors. At $r=1$ integration gives the stated mean. For fixed $r$ use the thresholds $(1\pm\varepsilon)\sqrt{2\log n}$. Below the smaller one, either competitive factor costs $\exp(-n^{c_\varepsilon})$ for large $n$. The joint upper tail above a level $u$ is bounded by $\Pr(X+Y\ge2u)$, and integrating on $[u,u+1/u]^2$ gives the same leading log, $-u^2/(1+r)+o(u^2)$. Above the larger threshold the competitive factors tend to one. Let $\varepsilon\downarrow0$. For $r_n\to1$ the upper bound $P_n\le1/n$ suffices. For a lower bound make the common standard normal in the representation
$(X,Y)=\sqrt{(1+r_n)/2}(G,G)+\sqrt{(1-r_n)/2}(H,-H)$
large enough to put both variables above the larger threshold with $|H|\le1$. This yields $P_n=n^{-1-o(1)}$ by letting $\varepsilon\downarrow0$.

Two distinct pure equilibria cannot share a row or column. For disjoint pairs drop the two cross cells to bound the joint probability by $P_{n-1}^2$ with the same $r$. The ratio $P_{n-1}/P_n$ tends to one, since the region where either CDF is below $1-n^{-1/2}$ contributes superpolynomially little to either integral. Thus relative variance tends to zero whenever $n^2P_n\to\infty$. At $r=0$ the factorial moment of fixed order $j$ is $[(n)_j/n^j]^2$, with $(n)_j$ the falling factorial, by independence of rankings. This proves the Poisson assertion.

Finally, for $M_n$ the maximum of $n$ independent standard normals and $Z$ independent standard normal,
\[
 nP_n=\mathbb E\Phi(r_n M_n+\sqrt{1-r_n^2}\,Z)^{n-1}.
\]
Put $b_n=\Phi^{-1}(1-1/n)$. Mills' bounds give $b_n^2\sim2\log n$ and $\Phi(b_n+x/b_n)^n\to e^{-e^{-x}}$ locally uniformly. Hence $b_n(M_n-b_n)$ tends in law to a standard Gumbel $G_0$. In these coordinates the second score tends to $G_0-2\lambda_++2\sqrt{\lambda_+}Z$ for finite $\lambda_+$, and to $-\infty$ in probability for infinite $\lambda_+$. Since $e^{-G_0}$ is exponential of mean one, integration gives the formula.
\end{proof}

Even at identical payoffs, pure equilibria contribute at most $n$. The exponential contribution comes from mixed equilibria. Corollary~\ref{cor:uniformfine} locates such a contribution on small linear supports. Theorem~\ref{th:sparse} treats a separate sublinear range.

\paragraph{A separate check at size two.}
Write $Q(r)$ for the probability that the four differences
$A_{11}-A_{21},A_{22}-A_{12},B_{11}-B_{12},B_{22}-B_{21}$ are positive. Each pair within a player is independent, and all four cross-correlations are $r/2$. A generic game has three equilibria exactly when these signs are all positive or all negative. Indeed two pure equilibria require mutual best responses on a diagonal, and the interior tie then exists. If just one player has a dominant action only one equilibrium is possible, and if the best responses cycle only the interior tie exists. Thus $\mathbb E N_2=1+4Q(r)$. Differentiating the Gaussian orthant integral gives, with $z=r/2$,
\[
 Q(0)=1/16,\qquad
 Q'(r)=\frac{1}{\pi\sqrt{1-z^2}}\left\{\frac14+
 \frac1{2\pi}\arcsin\frac{z}{1-2z^2}\right\}.
\]
Each cross-covariance derivative is the mixed spatial derivative of the standardized density, by its Fourier transform. Integration pins the corresponding two coordinates at zero. The remaining conditional correlation is $z/(1-2z^2)$, so the bivariate quadrant probability follows by a polar-angle calculation. For comparison, the supplied program directly integrates the two tie differences on the two quarter circles, conditioning the two tangent derivatives by a Schur complement. It adds the pure expectation separately. The two evaluations agree at eleven test values, including both endpoints, within $10^{-10}$ in floating point.

\section{A strict gap below the mean exponent}
\label{sec:quality}

This section uses the mean calculation of Sections~\ref{sec:joint}--\ref{sec:anneal} and no local typical-count hypothesis. We treat the positive endpoint as well. The observable responsible for the improvement uses all entries in the game. Write $e=\mathbf1/\sqrt n$ and
\[
 Q_n=\|Ae\|^2+\|B^\top e\|^2-2n.
\]
The two sums separately have chi-square laws before centering. Thus $Q_n/n\to0$ in probability, with exponentially small tails at fixed positive tolerances, even at the endpoints. The two vectors are the row and column qualities used at independence in \cite{earlier}. A game sampled in proportion to its equilibrium count has systematically smaller squared qualities.

\begin{theorem}\label{th:quality}
For every $r_0\in(-1,1]$ there is $c(r_0)>0$ such that for every sequence $r_n\to r_0$,
\[
 \Pr\{L_n(r_n)>\beta(r_0)-c(r_0)\}\le e^{-c'(r_0)n}
\]
for all sufficiently large $n$. Here $\beta(r_0)$ is the limiting normalized log of the mean count. The gap may be chosen uniform on compact subsets of $(-1,1]$, using $\beta(r_n)$ as benchmark. Moreover for every $\varepsilon>0$ and all sufficiently small \emph{fixed} $\epsilon>0$, with probability tending to one,
\begin{equation}\label{eq:qualityedge}
 L_n(-1+\epsilon)\le \frac{\epsilon}{2}-
    \left(\frac3{16}+\frac{1}{8\pi^2}-\varepsilon\right)\epsilon^2 .
\end{equation}
\end{theorem}

\subsection{Conditional regression and a moving exterior bound}
Use the directions $x,y$ of unit Euclidean norm on two supports of size $k$, extended by zero. Write $p=k/n$, $q=e^\top x=\sqrt p\,a$, $h=e^\top y=\sqrt p\,b$. The scores $z=Ay$ and $w=B^\top x$ have tie levels $t,u$, respectively. For $r=\pm1$ the necessary constraint is $bu=r at$. For nondegenerate $r$ use the change of coordinates
\[
 v=\frac{bu-rat}{\sqrt{1-r^2}},\qquad
 u=\frac{rat+\sqrt{1-r^2}\,v}{b},
\]
retaining $v$ as a dummy Gaussian integration variable at the endpoints. The untilted objective from Theorem~\ref{thm:annealed}, including the density in $v$, is
\begin{equation}\label{eq:rawexterior}
 F= 2H(p)-2p\log2-p\{I(a)+I(b)\}
 +(1-p)\log(\Phi(t)\Phi(u))-\tfrac p2\{t^2+(1-b^2)u^2+v^2\}.
\end{equation}
Here $H$ is binary entropy, $I$ is the positive-sphere direction cost from Section~\ref{sec:direction}, and $\Phi,\varphi$ are the standard normal CDF and density. Maximization gives $\beta(r)$. The inactive entries of $z,w$ are independent upper-truncated normals at their respective thresholds. Conditional on these two score arrays, the means of the quality vectors are
\begin{align}
 g_1&=h z+r x(e^\top w-h\,y^\top w),&
 g_2&=q w+r y(e^\top z-q\,x^\top z).
 \label{eq:qmean}
\end{align}
Their joint residual covariance is
\begin{equation}\label{eq:qcov}
 C=\begin{pmatrix}
 (1-h^2)(I_n-r^2xx^\top)&r(P_x e)(P_y e)^\top\\
 r(P_y e)(P_x e)^\top&(1-q^2)(I_n-r^2yy^\top)
 \end{pmatrix},\qquad P_x=I_n-xx^\top .
\end{equation}
To verify this, choose the first row axis $x$ and first column axis $y$. The first column of $A$ and first row of $B$ are prescribed. The first row of $A$ off their intersection has conditional variance $1-r^2$ and mean $r$ times the prescribed row of $B$ there. The first column of $B$ has the corresponding law. The remaining block retains the original matched-entry correlations. This proves both identities also by direct substitution at $r=\pm1$. In particular $\|C\|\le2$.

Write $\lambda\ge0$ for a small tilt, independent of $r$. With $g=(g_1,g_2)$, Gaussian completion gives the conditional log weight per action
\begin{equation}\label{eq:qtilt}
 D_\lambda=-2\lambda-\frac1{2n}\log\det(I-2\lambda C)
       +\frac{\lambda}{n}g^\top(I-2\lambda C)^{-1}g .
\end{equation}
Its limiting expression $D_\lambda^\circ$ is obtained by replacing the log determinant term by
\[
 -\tfrac12\log(1-2\lambda(1-h^2))-
 \tfrac12\log(1-2\lambda(1-q^2)).
\]
The difference is $O(1/n)$ uniformly at small tilt by bounded rank. The quadratic term depends only on $(p,a,b,t,u)$ and the two inactive empirical moment pairs $m_1,m_2$ of score and squared score. Indeed $x^\top z/\sqrt n=qt$, $y^\top w/\sqrt n=hu$ and the other products with $e$ and squared norms are immediate from those moments. The inverse is a scalar on each orthogonal complement of the two corresponding axes. Equivalently its convergent Neumann series is a series of these Gram products. This gives a smooth formula even if two axes approach dependence.

Let $J_t(m)$ be the Cram\'er transform of $(Z,Z^2)$ for a standard normal $Z$ conditioned on $Z<t$. In particular its unique zero is
\[
 \bar m(t)=(-M(t),1-tM(t)),\qquad M(t)=\varphi(t)/\Phi(t).
\]
Define the following family of objectives over the four additional inactive moments,
\begin{equation}\label{eq:qualityobjective}
 F_\lambda=F-(1-p)\{J_t(m_1)+J_u(m_2)\}+D_\lambda^\circ .
\end{equation}
This gives a moving region for counts. For a proposed positive lower level $b_*$ at a fixed parameter, one may discard closed regions with supremum below $b_*$ at \emph{any} sufficiently small fixed tilt, including zero. A finite number of such exclusions can be intersected, with fixed slack in the threshold. In particular, the original tie and support box from independence is unnecessary for this step.

\begin{lemma}\label{lem:qpressure}
Fix $r_0\in[-1,1]$ and $p_0>0$ sufficiently small. For $r$ near $r_0$ and sufficiently small $\lambda\ge0$,
\[
 \Lambda(\lambda,r)=\lim_n n^{-1}\log\mathbb E\!\left[
 e^{\lambda Q_n}\sum_{k\ge p_0 n} Z_{n,k}(r)\right]
 =\max_{p\ge p_0} F_\lambda .
\]
Terms for inactive sites are omitted if $p=1$. The maximum may be taken in a compact neighborhood of the untilted optimizer at $r_0$. The same limiting value at $r$ holds along $r_n\to r$. A restriction to a closed part of this compact neighborhood admits the corresponding supremum as an upper bound. Regions outside the neighborhood have a strict deficit for sufficiently small tilts.
\end{lemma}

\begin{proof}
At zero tilt restrict first to $p\ge p_0$. The change from $u$ to $v$ cancels the singular prefactor in the active score density. The residual factor $1/b\le\sqrt k$ costs only a polynomial. At the two endpoints integrate the dummy normal of variance $1/k$. The tangent bounds of Lemma~\ref{lem:jacbounds} therefore give exponential tightness in $t,v$ uniformly, since the quadratic cost dominates $p_0(t^2+v^2)/2$ and $|u|\le\sqrt k(|t|+|v|)$. The spherical cost $I$ diverges at both ends. We can restrict $a,b$ away from them and then $u$ is bounded. The remaining objective is continuous in $r$. Its unique optimum for $r>-1$ is the one in Theorem~\ref{thm:anneal-symmetric}, with the endpoint convention in Section~\ref{sec:anneal}. At $-1$ it is
\[
 p=\tfrac12,\qquad a=b=b_0=\sqrt{2/\pi},\qquad t=u=v=0.
\]
Indeed, the exponential localization for $p\ge p_0$ in Section~\ref{sec:minus} excludes every fixed deviation at $-1$. The Laplace lower bound on any open box in these variables follows by the positive-sphere lower bound and the lower tangent estimate, so a second maximizer would contradict that localization. Alternatively at $-1$ the joint score formula with $u=-at/b$ gives the same constrained objective. Near each optimizer $p$ stays away from 1. The two inactive moment pairs then concentrate exponentially at the displayed means, uniformly for bounded thresholds, by exponential moments. These exclusions persist for small tilt. On any bad set use Cauchy--Schwarz on the measure counting equilibria, with second factor squared bounded by $4^n\mathbb E e^{2\lambda Q_n}$, and first factor squared given by the untilted bad-set mass. The latter loses a fixed exponential factor relative to the full count. More precisely, interpolate with a fixed positive tilt $\lambda_0<1/8$ using H\"older weights $1-\lambda/\lambda_0,\lambda/\lambda_0$ to preserve any given small deficit, since $n^{-1}\log\mathbb E e^{\lambda_0 Q_n}$ is bounded.

In this neighborhood the inactive moment rate is exact. The log moment generating function is smooth near the origin with positive definite Hessian, uniformly in the threshold on compact sets. Exponential tilting matches each nearby pair, and Chebyshev's inequality under the tilted law gives the open-set lower bound. A finite cover and exponential Markov give the closed-set upper bound. Combining with the spherical and tie integrals proves the formula provided weighting by the tangent determinants costs their usual factorial scale. For clarity we verify that point.

Let $m=k-1$. Given the scores, the product of absolute Jacobians divided by $k\,m!$ has fixed integer moments bounded by polynomials in $k$, uniformly on the compact set. Indeed each marginal determinant in Section~\ref{sec:joint} is an iid Gaussian determinant with one shifted row after rotation, times the projection factor $a$ or $b$. Conditional on the shift, use the chi volumes of the remaining rows and a last shifted one-dimensional normal. Each fixed even moment of the chi product divided by $\sqrt{m!}$ to that power is polynomially bounded by the gamma recurrence. The shift has polynomial moments. Cauchy--Schwarz handles their dependence. H\"older with integer exponent $j$ on this Jacobian product bounds the tilt contribution from above by $(1-1/j)D_{\lambda j/(j-1)}$ on the log scale, up to $o(1)$. Send $j\to\infty$ after $n$.

For the lower bound express the free Gaussian coordinates after the pins as a vector $U$ of independent standard normals. The quality pair is $g+TU$ for some $T$ with $TT^\top=C$. The positive tilt gives $U$ covariance $(I-2\lambda T^\top T)^{-1}\succeq I$. Thus the tilted coordinates are an independent copy of the original free variables plus an independent random shift including the new mean. Condition on this shift and on the unprescribed first row and column pieces in the tangent formula. Each marginal now has iid standard Gaussian bulk with an arbitrary additive matrix. Successive row distances dominate the central chi distances conditionally by Gaussian unimodality. Jensen on the log product yields the same inverse polynomial lower factor as in Lemma~\ref{lem:jacbounds}. This reasoning allows singular joint laws for the two matrices. The exact local Laplace formula follows. The argument applies to a closed restriction in the neighborhood and, for the upper bound on a compact set away from $p=1$, to arbitrary moments by the same finite-cover Chernoff argument. To exclude even a formal larger value outside the neighborhood, the ordinary iid Cram\'er lower bound applies to any open moment box for the two truncated normals. For nearby thresholds one may use the same compactly supported trial laws strictly below the threshold. Their entropy costs approach the Cram\'er bound on open boxes by convex duality and truncation. Indeed the convex conjugate of the infimum entropy at given moments over these trials is the log moment generating function, by exponential tilting on increasing compact sets. The biconjugate gives its lower semicontinuous envelope, which has the same infimum on any open box. At the endpoints the weighted area formula follows also by taking a fixed-$n$ limit from the interior. Generic support systems have locally constant labels, nearby larger tilts give uniform integrability and the transformed pin integral converges by Gaussian domination for small tilt.
\end{proof}

\subsection{The lost mass in a typical game}

At the symmetric untilted optimum for $r>-1$, use $q=h=\sqrt p\,a$, $c=r/(1+r)$ and $K=at/(1+r)$. The tie equation gives
\[
 (1-p)M(t)=p(1-ca^2)t,\qquad
 \frac{e^\top z}{\sqrt n}\ \longrightarrow\ c h^2t,\qquad
 \frac{\|z\|^2}n\ \longrightarrow\ 1-p+c h^2t^2
\]
when the moments are evaluated at their conditional means. The same holds for $w$. Thus $g_1=h z-\sqrt n\,c h^2 t x$ there. Its squared length per coordinate, plus the corresponding trace per coordinate in \eqref{eq:qcov}, tends to
\[
 1-\Delta,\qquad
 \Delta=p h^2+c(1-c)h^4t^2=p^2 a^2(1+rK^2).
\]
In particular $\Delta>0$. For $r=-\rho<0$ this uses $(\rho K)^2<\rho$ proved in Theorem~\ref{thm:anneal-symmetric}. It also follows from $D/L=1/a^2+L/(1-L)$ with $D=\rho/(1-\rho)$ and $L=\rho K\in(0,1)$, since the right side exceeds $1/(1-L)$, hence $L<\rho$.

Uniqueness, compactness and differentiation of the objective give
$\partial_{\lambda+}\Lambda(0,r)=-2\Delta$. For example, squeeze the difference quotient by evaluating the increment at the old and new maximizers. The maximizers at vanishing tilt must tend to the old one. Thus a fixed small positive tilt makes the log expectation strictly smaller than $\beta(r)$. On $Q_n\ge-\delta n$ its weight is at least $\exp(-\lambda\delta n)$. Taking $\delta$ sufficiently small gives the exponential probability bound by Markov. For $r_0>-1$, take $2H(p_0)<\beta(r_0)/2$ to handle discarded small supports by the deterministic support count. This proves the first assertion of Theorem~\ref{th:quality}, including its sequential version. A finite cover yields compact uniformity.

\subsection{Second order at zero sum}

At $r=-1$ there is a unique equilibrium almost surely. The omitted supports have exponentially small probability there for small fixed $p_0$ by Section~\ref{sec:minus}. Indeed one threshold must be nonpositive and its inactive CDF factor beats the support entropy. By Cauchy--Schwarz the omission does not change the small-tilt pressure. The covariance of the unconditioned qualities differs from the identity by a block of rank at most two. Consequently
\[
 \Lambda(\lambda,-1)=-2\lambda-\log(1-2\lambda)=2\lambda^2+O(\lambda^3).
\]
This determines the needed derivative even though the optimal inactive moments move with the tilt.

To justify using this curvature from the interior, put $h_0=\sqrt{1+r}$, replacing $\sqrt{1-r^2}$ by $h_0\sqrt{2-h_0^2}$ in the local objective. At $h_0=\lambda=0$ write $p=1/2+P_0$, $a=b_0+A_0$, $b=b_0+B_0$. The quadratic part in the five original variables is
\[
 -4P_0^2-\frac{I''(b_0)}4(A_0^2+B_0^2)
 -\frac{(A_0-B_0)t}2-\frac{2+b_0^2}4t^2-\frac{v^2}4 .
\]
Here $u=-at/b$ at $h_0=0$. This form is negative definite by $I''(b_0)\ge2$. In the variables $m_1-\bar m(t),m_2-\bar m(u)$ one adds two strictly negative covariance-inverse blocks. All expressions are analytic locally. The implicit function theorem and compact localization now give a smooth maximizing value. Reflection of $v$ makes the value even in $h_0$. These statements hold also on profiling at fixed nearby $p$.

Set $\epsilon=1+r$. By the stationary equations at the end of Section~\ref{sec:anneal}, $\rho K=1-\epsilon+O(\epsilon^2)$, $a=b_0+O(\epsilon)$ and $p_{\rm pool}=1/2-3\epsilon/8+O(\epsilon^2)$. Hence
\[
 \Delta=\frac{\epsilon}{2\pi}+O(\epsilon^2),\qquad
 \Lambda(\lambda,-1+\epsilon)=\frac{\epsilon}{2}-\frac{3\epsilon^2}{16}
  -\frac{\epsilon\lambda}{\pi}+2\lambda^2+O((\epsilon+|\lambda|)^3).
\]
Choose $\lambda=\epsilon/(4\pi)$ and apply the typical-event argument with a fixed tolerance small compared with $\varepsilon\epsilon$. For $k<p_0 n$ use Theorem~\ref{thm:biased}, giving upper exponent $-p_0\log(1-\epsilon)$, strictly smaller at small $\epsilon$. This proves \eqref{eq:qualityedge}.

\begin{corollary}\label{cor:sharpselection}
Let a game be drawn first and an equilibrium chosen uniformly within it. For every $\varepsilon>0$ and every sufficiently small fixed $\epsilon>0$, at $r=-1+\epsilon$ its support fraction lies in
\[
 \left[\frac12-\left(\frac12+\varepsilon\right)\epsilon,\quad
       \frac12-\left(\frac14+\frac{1}{2\pi^2}-\varepsilon\right)\epsilon\right]
\]
with probability tending to one. The fraction outside is exponentially small with high probability.
\end{corollary}
\begin{proof}
Let $d=p-p_{\rm pool}(r)$. Write $\Lambda_p$ for the fixed-$p$ local maximum. At $\epsilon=0$ and zero tilt the optimal ties are zero and directions $b_0$ also for nearby fixed $p$ by stationarity and the nonsingular Hessian. On either side the variance deficit from \eqref{eq:qmean} is then $p^2 b_0^2-(1-p)^2 b_0^2$. Thus $\partial_p\partial_\lambda\Lambda_p=-8/\pi$ at the base point, whereas $\partial_p^2\Lambda_p=-8$. Maximizing the quadratic in $p$ must give $2\lambda^2$ as its pure tilt term. This fixes the pure tilt term before maximization and yields
\[
 \Lambda_p=\beta(r)-4d^2-\frac8\pi(d+\epsilon/8)\lambda
       +(2-4/\pi^2)\lambda^2+O((|d|+\epsilon+|\lambda|)^3).
\]
For $d=O(\epsilon)$ minimize over nonnegative $\lambda$ in the quadratic. This gives, beyond $\beta(r)$, the loss
\[
 4d^2+\frac{8}{\pi^2-2}(d+\epsilon/8)_+^2 .
\]
The lower exponent in Theorem~\ref{thm:negative} is $\epsilon/2-\epsilon^2/4+O(\epsilon^3)$, within $\epsilon^2/16+O(\epsilon^3)$ of $\beta(r)$. The loss exceeds $\epsilon^2/16$ outside
$[-\epsilon/8,(1-4/\pi^2)\epsilon/8]$, with uniform slack after enlarging each end by $\varepsilon\epsilon/2$. For each fixed $\epsilon$ a finite cover uses fixed tilts with this slack. For $|d|\gg\epsilon$ near the base point use zero tilt and the strictly negative $p$ curvature. Compact exclusion and the small-support bound handle the rest. Dividing the resulting simultaneous upper counts by the typical lower count proves the claim.
\end{proof}

\clearpage
\begin{corollary}\label{cor:criticalcut}
There are constants $C,c>0$ such that for all sufficiently small fixed $\epsilon=1+r>0$, the number of equilibria violating
\[
 |k/n-1/2|+|t|+|u|+|a-b_0|+|b-b_0|\le C\epsilon
\]
is at most $\exp\{n[\epsilon/2-(1/4+c)\epsilon^2]\}$ with probability tending to one. Here $t,u$ use unit Euclidean directions. The violating fraction is at most $e^{-c\epsilon^2 n/2}$ with high probability.
\end{corollary}
\begin{proof}
By the negative Hessian at zero sum and its continuity, in a fixed neighborhood the loss in the untilted mean objective is at least a positive constant times squared distance from its maximizer in $(p,a,b,t,v)$. At that maximizer $|p-1/2|,|a-b_0|,|b-b_0|,|t|,|u|=O(\epsilon)$. The map to $u$ has bounded derivative in these variables there. Take $C$ large so that the quadratic loss more than covers the difference of the two exponents in Corollary~\ref{cor:negslope}. Outside this neighborhood the same proof as for \eqref{eq:qualityedge} gives a fixed gap for $p\ge p_0$ and a gap of order $\epsilon$ for $p<p_0$. Markov and Theorem~\ref{thm:negative} prove the two assertions.
\end{proof}

\partheading{Part II}{Concentration and changes in dimension}
\section{Concentration without a candidate rate}\label{sec:vcon}
We prove concentration for the exact count by perturbing one conditional Gaussian row through a small angle. The mean of this row may have large projections on the directions being tested. The argument charges those projections to the equilibria of the \emph{observed} game. Their squared sizes can then be summed over rows.

A mark assigns a deterministic measurable number in $[0,1]$ to a support pair, the two unit strategy directions and the two tie levels in unscaled payoff units against unit directions. It may depend on $n$. Let $N^w$ be the sum of the marks over exact equilibria. Thus the marks can impose arbitrary hard strategy or support restrictions.

\begin{theorem}[Self-averaging of the exact logarithm]\label{th:vcon}
Fix $r_*<1$. Uniformly over $|r|\le r_*$ and the marks above, for every $\gamma>0$, $\varepsilon>0$ and $1\le p<\infty$,
\begin{equation}\label{eq:vmom}
 \big\|\log(e^{\gamma n}+N^w)-\mathbb E\log(e^{\gamma n}+N^w)\big\|_{L^p}
 \ \le\ C_{r_*,\gamma,\varepsilon,p}\, n^{3/4+\varepsilon}.
\end{equation}
For every $a>0$ and $K<\infty$, the probability of a deviation of size $an$ from the mean of $\log(1+N^w)$ is $O_{a,K,r_*}(n^{-K})$. This also holds for $\log N_n(r)$ without the baseline. In particular
\[
 L_n(r_n)-\mathbb E L_n(r_n)\longrightarrow0
\]
almost surely under any coupling across sizes, and in every finite $L^p$, for every deterministic sequence $|r_n|\le r_*$. No assumed lower exponent or identification hypothesis is needed.
\end{theorem}

For independent payoffs, the concentration argument of our finite-variance text \cite{univ} uses a reference mass defined before a row is revealed. The independent law is essential there both to the bound on the projected shifts and to the martingale subtraction. Here the two row systems are $A$ and $B^\top$. Revealing all of $B^\top$ makes the conditional mean of row $i$ of $A$ equal to $r B_{i\cdot}$, a vector used in determining which labels survive. Its projection on a selected direction need not have a bounded second moment by conditioning alone. Our replacement is a comparison with a nearby conditional copy of the row. We include the geometric and analytic details of the row argument.

\subsection{Geometry after withholding a row}\label{sec:vgeom}

Write $Q=e^{\gamma n}+N^w$ and $F=\log Q$. We may assume $0<\gamma<1$, since for $\gamma\ge1$ the proof for smaller $\gamma$ applies by composing the logarithm with a $1$-Lipschitz function and centering, at a cost of at most a factor two. Choose $\delta>0$ so the number of support pairs of common size $k<\delta n$ is at most $e^{\gamma n/8}$ for all large $n$, by the binomial entropy bound. We call the rest large. Almost surely there is at most one equilibrium per support pair, and $N_n\le4^n$, by the Gaussian marginal rank tests.

Withhold row $i$ of $A$ and expose $A_{-i}$ and $B$. Conditionally, write
\[
 A_{i\cdot}=rB_{i\cdot}+\sigma G,\qquad \sigma=\sqrt{1-r^2},
\]
where $G$ is a fresh standard Gaussian vector. For a large label $(I,J)$, the other active rows in $I_0=I\setminus\{i\}$ give the direction space
\[
 V=\{y:\operatorname{supp} y\subset J,\quad A_{I_0}y=z\mathbf1\ \text{for some }z\}.
\]
We use $V$ also for an orthonormal frame. Its dimension is one for an inactive row and two for an active one. The matrix $B$ fixes the first player's strategy and its own score conditions, independently of $G$. For an inactive row there is at most one admissible positive unit $y$ and the remaining condition is $G\cdot y<b_y$, with
\[
 b_y=(z-rB_{i\cdot}\cdot y)/\sigma .
\]
Its mark is constant in this half-space. For an active row the admissible directions are on an arc $y=V e(\theta)$, $e(\theta)=(\cos\theta,\sin\theta)^\top$. Positivity and the other unused inequalities are homogeneous linear conditions after eliminating the common tie, so the admissible set is an arc; it has length at most $\pi/2$ by positivity, since two nonnegative unit vectors have a nonnegative inner product. Here $b_y=b\cdot e(\theta)$ is linear in $e(\theta)$, and the tie equation becomes
\[
 V^\top G=b+s e^\perp(\theta),\qquad s\in\mathbb R,\qquad
 e^\perp(\theta)=(-\sin\theta,\cos\theta)^\top .
\]
The map $(\theta,s)\mapsto V^\top G$ has Jacobian $|s|$ and is injective off the vertex. The mark is a function $a(\theta)\in[0,1]$, extended by zero to inadmissible angles. Zero marks and impossible tests contribute nothing.

We need the following properties, simultaneously for all large labels, with failure probability at most $e^{-cn}$. For constants $C<\infty$ and $\lambda>0$ the exposed operator norm and $\|B\|_{\rm op}$ are at most $C\sqrt n$, $|z|\le C$ on every unit direction of every frame, and for each frame there are at most $e^{\gamma n/3}$ other labels, counting itself as an exception, for which
\begin{equation}\label{eq:vsep}
 \|Vv+Ww\|\ge\lambda\sqrt{\|v\|^2+\|w\|^2}
\end{equation}
fails for some $v,w$. The analogous statements hold with the two payoff operators exchanged. These facts concern the original probability law, before conditioning.

Here is a direct Gaussian proof. The norm bounds follow from $1/4$-nets on the two spheres and scalar Gaussian tails. The tie bound follows on dividing by $\sqrt{|I_0|}$. Fix a sufficiently small $d>0$ relative to $\delta,\gamma$, and put $m=\lceil dn\rceil$. Every unit vector of each frame has norm at least $\xi>0$ on every subset of $m$ coordinates of $J$, with exponentially high probability. Indeed, row contrasts on $I_0$ give an iid Gaussian matrix on $J$, so its null space is Haar distributed. Take the frame measurable in the active submatrix alone. An independent Haar basis rotation in that space may be used to prove this basis-invariant assertion. At a fixed net coefficient the direction is uniform on the sphere in $\mathbb R^k$. Represent it by a standard Gaussian divided by its length. For length at most $C_1\sqrt n$ a violation with threshold $2\xi$ requires an $m$-dimensional Gaussian ball of radius $2\xi C_1\sqrt n$, of probability at most $(C_2\xi/\sqrt d)^m$ by the volume bound. Take $C_1$ sufficiently large for the complementary tail, then $\xi$ small, and use a mesh $\xi$ on the coefficient sphere of dimension at most one. This beats the $e^{O(n)}$ choices of labels and subsets.

In addition, for every set $R$ of $m$ exposed rows outside $I_0$, every unit $y$ in the frame has $\|P_{\mathbf1^\perp}A_R y\|\ge\xi'\sqrt n$, with $\xi'>0$ sufficiently small. Conditional on the frame the projected vector has the standard Gaussian law in dimension $m-1$ at a fixed coefficient. The same union bound applies with a coefficient mesh $\xi'/C$ using the operator norm bound. Both arguments use only exposed entries. Thus two sufficiently close unit vectors from two frames force each directional set difference in the column supports and the exposed row supports to be smaller than $m$. Indeed larger column differences violate the first bound, and larger row differences violate the second by closeness and the common tie. There are at most $2(\sum_{j\le m+1}\binom nj)^4\le e^{\gamma n/3}$ such neighbors for small $d$. Failure of \eqref{eq:vsep} for sufficiently small $\lambda$ forces such closeness, allowing either sign of the unit vectors. This proves the claimed geometry.

\subsection{Two Gaussian estimates}\label{sec:vgauss}

First take any measure $\mu$ on labeled unit directions in these frames, of mass $M\ge e^{3\gamma n/4}$ and mass at most two per label. For $n^\alpha\le u\le C_3\sqrt n$ with fixed $0<\alpha<1/2$, let $d_y$ be arbitrary labeled targets satisfying $|d_y|\le c_0\sqrt u$ for small enough fixed $c_0$. Then for a fresh standard Gaussian $Z$,
\begin{equation}\label{eq:vcross}
 \mu\{y:|y\cdot Z-d_y|\le\log u\}\ge M e^{-u/4}
\end{equation}
except with probability $O_K(u^{-K})$ for every fixed $K$. To prove it, sample $\lceil e^{u/8}\rceil$ iid labeled directions from $\mu/M$. The probability of any exceptional pair is $O(e^{u/4+\gamma n/3}/M)$, exponentially small. Orient each direction by the sign of the target, choosing positive sign at zero. Pairwise squared distances are at least $2\lambda^2$. The expected maximum of their Gaussian projections is at least that of equally many independent $N(0,\lambda^2)$ variables, hence at least $c\sqrt u$, by the Sudakov--Fernique inequality. For completeness, compare by interpolating the two Gaussian vectors with covariance weights $t$ and $1-t$. The derivative of the expected soft maximum $\beta^{-1}\log\sum_j e^{\beta x_j}$ is $\beta/4$ times the weighted sum of the differences of pairwise increment variances with weights $\pi_i\pi_j$ for normalized exponential weights $\pi$. This follows by Gaussian integration by parts. Send $\beta\to\infty$. The maximum is $1$-Lipschitz, so Gaussian concentration gives a lower tail $e^{-c'u}$ at half the mean. View $Z$ as standard Brownian motion at time one and stop at the first crossing of any oriented target. With the stated high probability there is such a crossing. The selected direction is measurable at this stopping time, so by the strong Markov property the remaining increment of its projection is centered Gaussian with variance $1-\tau\le1$, where $\tau$ is the stopping time. The chance its magnitude exceeds $\log u$ is at most $2e^{-(\log u)^2/2}$. If \eqref{eq:vcross} failed, conditional on $Z$ the sample would meet any of the target tolerances with probability at most $\lceil e^{u/8}\rceil e^{-u/4}$. This proves the bound.

Second, suppose $f(Z)=\sum_a w_a(V_a^\top Z)$, with one term per large label, measurable $0\le w_a\le1$ supported in the ball of radius $C_4\log u$, and $\sum_a\int w_a\ge e^{2\gamma n/3}$. Uniformly for $u_0\le u\le C_3\sqrt n$ with $u_0$ a sufficiently large constant,
\begin{equation}\label{eq:vsmall}
 \Pr\{f(Z)<e^{-u}\mathbb E f(Z)\}=O_K(u^{-K}).
\end{equation}
We give the argument in full, since the estimate applies to tests of arbitrarily small mass. Put $W=f/\mathbb E f$, so $\mathbb E f\ge e^{-C_5(\log u)^2}\sum_a\int w_a$ by the Gaussian density. For independent $Z,Z'$ put $X(s)=W(Z\cos s+Z'\sin s)$. The stationary second-moment kernel $\mathbb E X(0)X(s)$ has a holomorphic periodic approximant on a fixed complex strip, bounded by $e^A$, $A=C_6(\log u)^2$, with real error $e^{-cn}$. Indeed the exceptional pair terms cost at most $e^{\gamma n/3}/\mathbb E f$ on the real axis. The others use the Gaussian density in dimension at most four with identity diagonal blocks and off-diagonal block $\cos(s)V^\top W_0$ for the second frame $W_0$. Its real covariance has spectrum bounded below by \eqref{eq:vsep}, so in a fixed thin strip the inverse and inverse square-root determinant are analytic and uniformly bounded, and the modulus of the complex Gaussian exponential is at most one, since the real part of the inverse covariance stays positive definite. Integration over the two balls costs at most a constant times the product of the test masses; after division by $(\mathbb Ef)^2$ this gives the factor $e^{C(\log u)^2}$ and the claim.

Here are the analytic details of the small-value implication. For the degree-$n$ Fourier truncation $P$ of $X$, stationarity and a contour shift give, for some fixed $a,c'>0$,
\[
 \sup_{s\in\mathbb R}\mathbb E|X(s)-P(s)|^2\le e^{-c'n},\qquad
 \mathbb E\sup_{|\Im s|\le a}|P(s)|^2\le C e^A.
\]
The expected squared moduli of the Fourier coefficients equal the coefficients of the kernel, bounded by $e^{A-a_0|j|}+e^{-cn}$ for a fixed $a_0>0$. At a real angle subtract their retained sum from the kernel at zero and compare both with the approximant. For the strip bound use the triangle inequality in $L^2$ with factors $e^{a|j|}$, $2a<\min(c,a_0)$.

For any fixed $J>0$ the event
\[
 X(0)\ge1/4,\qquad
 (2\pi)^{-1}|\{s\in[0,2\pi]:X(s)\le e^{-u}\}|\ge e^{-J(\log u)^2}
\]
has probability $\le e^{-c''\sqrt u}$. Indeed outside this exception $\sup_{|\Im s|\le a}|P|\le e^{\sqrt u}$ and the error at zero and off a set of at most half the indicated fraction is below $e^{-u}$ by Markov. Partition the circle into equal intervals of fixed length $l<a/8$. On one interval $|P|\le e^{-u/2}$ on a fraction $q\ge e^{-J(\log u)^2}/2$. If $|P|\le e^{-b}$ on such a fraction, interpolate at $m=\lfloor b/(C_J(\log u)^2)\rfloor$ nodes separated by $lq/(3m)$. On that interval and the next, Lagrange interpolation and the derivative bound from Cauchy's formula give
\[
 |P|\le m(6m/q)^m e^{-b}+e^{\sqrt u}(2l/a)^m.
\]
For large enough $C_J$ and $u^{4/5}\le b\le u$ this is at most $\exp[-b/(2C_J(\log u)^2)]$. Iterating from $b=u/2$ through the fixed number of intervals forces $|P(0)|=o(1)$, a contradiction.

To conclude, draw $D=\lceil\exp(6A+6(K+1)\log u)\rceil$ independent standard Gaussian vectors $H_j$ and set $Y(x)=W(\sum_j x_j H_j)$ for $x$ uniform on the unit sphere in dimension $D$. Denote sphere averages by bars. By the Hermite expansion, $|\operatorname{Cov}(Y(x),Y(y))|\le |x\cdot y|\operatorname{Var}W$. Hence $\operatorname{Var}\bar Y\le 2e^A/\sqrt D$, and $\mathbb E\overline{Y^2}\le2e^A$. Outside probability $O_K(u^{-K})$, $\bar Y\ge1/2$ and $\overline{Y^2}\le2e^A u^{K+1}$, so the fraction with $Y\ge1/4$ is at least $e^{-A}u^{-K-1}/32$. If the low fraction with $Y\le e^{-u}$ is at least $u^{-K}$, draw a uniform orthonormal pair $(x,y)$. Given any $x$, the expected low fraction on $x\cos s+y\sin s$ is at least $c u^{-K}/\sqrt D$ since the uniform sphere's polar angle density is bounded by $C\sqrt D$ whereas $s$ is uniform. The chance of at least half this fraction is at least half that lower bound. Requiring also $Y(x)\ge1/4$ therefore gives conditional probability at least $e^{-C_K(\log u)^2}$. Unconditionally the circle has the law of $X$. The circle estimate just proved with sufficiently large $J$ excludes this case outside probability $O_K(u^{-K})$. Averaging the low fraction proves \eqref{eq:vsmall}.

\subsection{A nearby row and the observed count}\label{sec:vrecover}
For row $i$ define
\[
 D_i=Q^{-1}\sum_{\text{equilibria}}w\,|B_{i\cdot}\cdot y|^2,
 \qquad h=n^{-1/4},\qquad t=\sqrt{1-h^2}.
\]
Define the other $n$ energies by exchanging $A$ and $B^\top$, thus using $|A_{\cdot j}\cdot x|^2$. Deterministically,
\begin{equation}\label{eq:venergy}
 \sum_{a=1}^{2n}D_a\le\|B\|_{\rm op}^2+\|A\|_{\rm op}^2 .
\end{equation}
Let $F_i^+$ denote the new log count with baseline after replacing $G$ above by
$G^+=tG+h(Z+Z')/\sqrt2$, with independent fresh standard Gaussian vectors $Z,Z'$. Use the analogous replacement for the other rows. We claim that except with probability $O_K(n^{-K})$ for any fixed $K$, simultaneously
\begin{equation}\label{eq:vrow}
 (F-F_a^+)_+\le C_K(n^\alpha+h^2D_a),\qquad 1\le a\le 2n .
\end{equation}

To prove this, condition first on good exposed data. For a deterministic $R\ge1$ keep only directions with $|B_{i\cdot}\cdot y|^2\le R$ on large labels. Denote the actual count of their marks by $Q_R(G)$, without baseline. Put $\eta=n^{-2}$. Form a measure on labeled directions, keeping the actual marked atoms for inactive tests and replacing each active test by
\[
 a(\theta)\mathbf1_{\{|G\cdot y-b_y|\le2\eta\}}\,d\theta
\]
on its retained angles. Write $M_R(G)$ for its mass. We show
\begin{equation}\label{eq:vbroaden}
 \mathbb E_G\frac{\mathbf1_{\{\|G\|\le C\sqrt n\}}Q_R(G)}
 {e^{\gamma n}+M_R(G)}\le 1+C'\sqrt n/\eta .
\end{equation}
Inactive tests contribute at most one. In the integral for an actual active test use coordinates $(\theta,s,G_\perp)$, where $G_\perp$ is perpendicular to its frame. The density includes the Jacobian $|s|\le C'\sqrt n$ on the indicated ball since $\|b\|\le C'\sqrt n$. Insert an average over $v\in[-\eta,\eta]$ and change variables at fixed $\theta$ to
\[
 H=G+vy,\qquad V^\top H=b+s e^\perp(\theta)+v e(\theta).
\]
Then $ds\,dv\,dG_\perp=dH$ and the old Gaussian density is at most twice the new one. The old $M_R(G)$ dominates the sum $\widetilde M_R(H)$ of all retained active angular integrals at $H$ with width $\eta$ instead of $2\eta$, since every tested scalar changes by at most $\eta$. This denominator works for every label at once. Dropping the old ball restriction and summing the numerators over labels and angles gives exactly $\widetilde M_R(H)$ because $|v|\le\eta$. The resulting ratio is at most one, giving \eqref{eq:vbroaden}. In particular no continuity of the mark at the actual angle has been used.

By Markov's inequality, Gaussian norm tails and a union bound over dyadic $1\le R\le 16(1+C^2n)$,
\[
 Q_R(G)\le n^{K+6}\big(e^{\gamma n}+M_R(G)\big)
\]
simultaneously outside probability $O_K(n^{-K-1})$. If $Q\le\exp(\gamma n+n^\alpha)$, the baseline proves \eqref{eq:vrow}. Otherwise choose the least dyadic $R\ge\max(1,4D_i)$. The norm bound places it in the grid. Discarding the small labels and the high-energy portion leaves $Q_R\ge Q/2$ for all large $n$. Thus $M=M_R(G)\ge Q/(4 n^{K+6})\ge e^{3\gamma n/4}$.

Now fix the game. On this measure take targets
\[
 d_y=\sqrt2\,(b_y-tG\cdot y)/h
\]
for active tests, and the minimum of this expression and zero for inactive tests. In the inactive case $G\cdot y<b_y$. Since $1-t\le h^2$ and $|b_y|\le C'(1+\sqrt R)$, both types satisfy
\[
 |d_y|\le C'\big(\eta/h+h(1+\sqrt R)\big)\le c_0\sqrt u,
 \qquad u=C''(n^\alpha+h^2 D_i)
\]
for sufficiently large $C''$. This lies in the stated range of \eqref{eq:vcross} with a suitable $C_3$. The mass per label is at most two. Apply \eqref{eq:vcross} to $Z$ and retain the hits. For each such inactive test, use the interval
$[d_y-Z\cdot y-2,d_y-Z\cdot y-1]$ for $Z'\cdot y$ with its original weight. This implies the new inequality. In an active test write
\[
 b^+=\sqrt2(b-tV^\top G)/h-V^\top Z,\qquad
 m=-b^+\cdot e^\perp(\theta).
\]
The exact new line is $V^\top Z'=b^++s e^\perp(\theta)$. On each hit angle restrict $s$ to $m+\operatorname{sgn}_+(m)[1,2]$, where $\operatorname{sgn}_+(0)=1$ and otherwise the usual sign is used. This places the point at norm at most $\log u+2$ because $|b^+\cdot e(\theta)|\le\log u$. The planar test with weight $a(\theta)/|s|$ is bounded above by the new actual mark since $|s|\ge1$. Its integral is the retained angular mass, by the Jacobian. This construction also works for arbitrarily large perpendicular components of the new vertex.

Together these tests on $Z'$ have Lebesgue mass at least $M e^{-u/4}\ge e^{2\gamma n/3}$ and obey \eqref{eq:vsmall}. The new count with baseline is therefore at least
\[
 e^{-u-C(\log u)^2} M e^{-u/4}.
\]
The two Gaussian estimates have failure $O_K(n^{-K-1})$ by increasing their moment parameters since $u\ge n^\alpha$. Taking logarithms and a union bound over the two row systems proves \eqref{eq:vrow}.

\subsection{From rows to the whole game}\label{sec:vsum}

For every square-integrable game statistic $U$,
\begin{equation}\label{eq:vvar}
 (1-|r|)\operatorname{Var}U
 \le\mathbb E\operatorname{Var}(U\mid B)+\mathbb E\operatorname{Var}(U\mid A)
 \le\frac1{2(1-t)}\sum_{a=1}^{2n}\mathbb E(U-U_a^+)^2 .
\end{equation}
Indeed the conditional expectations onto the centered functions of $A$ and of $B$ are orthogonal projections $P_A,P_B$. The inner product between such functions is bounded by $|r|$ times the product of their norms, since conditional expectation between the two Gaussian systems multiplies degree-$d$ Hermite terms by $r^d$. Thus for centered $U$, $\|(P_A+P_B)U\|^2\le(1+|r|)(\|P_AU\|^2+\|P_BU\|^2)$. Taking the inner product against $U$ and applying Cauchy--Schwarz gives the left inequality. For the right, expand conditionally on $B$ in independent Gaussian residual rows. A nonconstant Hermite term of row degrees $d_i$ is charged $\sum_i(1-t^{d_i})\ge1-t$ times its squared norm in half the sum of squared differences. Repeat conditionally on $A$.

Write $X=F-\mathbb EF$ and $d_a=(F-F_a^+)_+$. By \eqref{eq:venergy}--\eqref{eq:vrow}, on an event of probability $1-O_K(n^{-K})$,
\[
 \sum_a d_a^2\le C_K(n^{1+2\alpha}+h^4n^2),\qquad
 \max_a d_a\le C_K\sqrt n .
\]
Apply \eqref{eq:vvar} to $U=X^j$ for $j=1,2,4,\dots$. Each pair is exchangeable, so the expectation of the squared difference is twice its contribution from $F>F_a^+$. There the squared difference is at most $C_j d_a^2(|X|^{2j-2}+d_a^{2j-2})$. Use the displayed bounds on the good event and the deterministic $O_j(n^{2j})$ bound on each difference squared elsewhere. As $(1-t)^{-1}\le2n^{1/2}$, taking $K>2j+3$ gives
\[
 \mathbb E|X|^{2j}\le(\mathbb E X^j)^2+
 C_j n^{3/2+2\alpha}\big(\mathbb E|X|^{2j-2}+n^{j-1}\big)+O_j(1).
\]
For $j=1$ the first term vanishes. Induction using H\"older's inequality to bound the $(2j-2)$-moment by $\|X\|_{2j}^{2j-2}$ gives $\|X\|_{2j}\le C'_j n^{3/4+\alpha}$. This proves \eqref{eq:vmom} by choosing $0<\alpha<\min(\varepsilon,1/4)$.

Finally, $\log(1+N^w)$ differs from $F$ by at most $\gamma n$. For deviations of size $an$ choose $\gamma<a/4$ and take a sufficiently high moment in \eqref{eq:vmom}. The full game has at least one equilibrium almost surely, so the further cost of removing the one is at most $\log 2$. Borel--Cantelli and boundedness after normalization prove the last assertions of Theorem~\ref{th:vcon}. If $\liminf_n n^{-1}\mathbb E\log N_n(r)>0$, the bound \eqref{eq:vmom} also holds directly for $\log N_n(r)$ at this $r$. Indeed, take $\gamma$ less than half this liminf. The discrepancy is exponentially small outside events of arbitrarily small polynomial probability.

\subsection{Changing the number of actions}\label{sec:vdim}

Let $f_\ell(q)=\mathbb E\log(q+N_\ell)$ at the same fixed $r$. For $0<\gamma<1$, $q=e^{\gamma n}$ and $n/2\le m<n$,
\begin{align}
 f_n(q)&\ge f_m(q)-C_\gamma(n-m)-O(e^{-c_\gamma n}),\qquad -1\le r\le1,\label{eq:vupsize}\\
 f_n(q)&\le f_{n-1}(q)+C_{\gamma,r_*,\varepsilon} n^{3/4+\varepsilon},\qquad |r|\le r_*<1.\label{eq:vdownsize}
\end{align}
In particular, at a fixed interior $r$ with $\liminf n^{-1}\mathbb E\log N_n>0$, put $a_n=\mathbb E L_n$. Then for every $\varepsilon>0$,
\begin{equation}\label{eq:vstep}
 -C_r/n\le a_n-a_{n-1}\le C_{r,\varepsilon} n^{-1/4+\varepsilon},
 \qquad \sum_{n\ge2}|a_n-a_{n-1}|^p<\infty\quad(p>1).
\end{equation}
The subsequential limits form a closed interval. These estimates allow a nondegenerate interval, so convergence of the centering still requires another argument.

\begin{proof}
Couple the $m$-game as the upper left subgame. Keep its large labels, now of size $k\ge\delta m$, and expose successively the $n-m$ new rows of $A$ on the old columns and the $n-m$ new columns of $B$ on the old rows. These are independent Gaussian vectors, even at the endpoints, since they concern disjoint sets of cells. Every surviving equilibrium must pass the corresponding outside inequality at each step. Conversely, passing all these inequalities suffices for the old equilibrium, extended by zero, to be an equilibrium of the larger game.

For the old subgame use the good geometry of Section~\ref{sec:vgeom} with all rows exposed and no withheld action. The frames are one-dimensional, with the same proof using $I_0=I$ on the first side and its counterpart on the second. The old ties are bounded. The cost of exceptional geometry in expectation is $O(ne^{-cm})$. At any stage let $S$ be the surviving number. If $S<q$ the possible loss in $\log(q+S)$ is at most $\log 2$. Otherwise the incoming outside test for each survivor is $Z\cdot y<z$ or its counterpart, with $|z|\le C$. Restrict to $[z-2,z-1]$ in the corresponding unit direction. The resulting sum has expectation at least $cS$ and total Lebesgue mass $S\ge e^{\gamma m}$. Conditionally on the subgame and the tests already made, \eqref{eq:vsmall} bounds the probability of a log loss larger than $u+C'$ by $O_K(u^{-K})$ for $u_0\le u\le\sqrt m$. Integrating gives a bounded expected loss, since the rest costs at most $O(n)$ times the failure probability at $\sqrt m$. Summing over all tests and including the negligible log cost of the discarded small labels proves \eqref{eq:vupsize}.

For \eqref{eq:vdownsize}, delete a uniform row and a uniform column independently of each other and of the game. By decreasing $\delta$, at most $e^{\gamma n/8}$ labels have $k>(1-\delta)n$. Each remaining equilibrium survives with probability at least $\delta^2$ since deleting unused actions preserves it. Conditional on the game, with probability bounded below by a constant,
\[
 \log(q+N_{n-1}^{\rm sub})\ge\log(q+N_n)-C_\gamma.
\]
Indeed the number preserved is bounded by $N_n$, and the baseline handles $N_n<q$. The random subgame has the ordinary law. Apply \eqref{eq:vmom} at both sizes, using the $1$-Lipschitz change from $e^{\gamma(n-1)}$ to $q$ in the smaller log count. With the constants in the two deviation thresholds sufficiently large the intersection with the preservation event has positive probability, proving \eqref{eq:vdownsize}.

Under the stated positive lower bound choose $\gamma$ less than one quarter of it. Theorem~\ref{th:vcon} makes the difference of $f_\ell(q)$ and $\mathbb E\log N_\ell$ smaller than any inverse power of $n$ uniformly for $n/2\le\ell\le n$. This proves the increment bounds in \eqref{eq:vstep}. Taking $\varepsilon=1/8$, put $b=(p-1)/8$. For a large enough $C$ the increments $\Delta_n=a_n-a_{n-1}$ satisfy
\[
 |\Delta_n|^p\le C_p n^{-b}(\Delta_n+2C/n).
\]
The right side is summable by summation by parts and boundedness of $a_n$. Vanishing increments give every intermediate limit between the liminf and the limsup.
\end{proof}

\section{Exponential upper tails and changes of scale}\label{sec:vexp}

We sharpen the upper deviation bound for marks depending only on the support pair. The key point is a bound on the cost of smoothing the logarithm under the \emph{joint} Gaussian law. All rows on both sides are smoothed at once. We use Section~\ref{sec:vcon} with no assumption on a limiting exponent.

\begin{theorem}\label{th:vexp}
For every $a>0$ and $r_*<1$, uniformly over $|r|\le r_*$ and support marks $w$,
\[
 \Pr\{\log(1+N^w)\ge\mathbb E\log(1+N^w)+an\}\le e^{-c_{a,r_*} n}
\]
for all sufficiently large $n$. This holds also for $\log N_n$. In particular if a lower bound $N^w\ge e^{bn}$ with $b>0$ has probability $e^{-o(n)}$ along a subsequence, then for every $\varepsilon>0$ the bound with $b-\varepsilon$ holds with probability tending to one there. For $m\le n$ with $m/n\to1$,
\begin{equation}\label{eq:vrel}
 \sup_{|r|\le r_*}|\mathbb E L_m(r)-\mathbb E L_n(r)|\to0 .
\end{equation}
\end{theorem}

\subsection{Joint smoothing and its derivative}

Fix a floor $q=e^{\gamma n}$ with $0<\gamma<1$. Discard the small labels of Section~\ref{sec:vgeom} at exponentially small log cost. Write $Q$ for the remaining marked count plus $q$. In independent standard Gaussian coordinates $X$ for the game let
\[
 Q_s(X)=\mathbb E_H Q(tX+sH),\qquad t=\sqrt{1-s^2},\qquad 0<s<1 .
\]
Thus $(A^+,B^+)=t(A,B)+s(\widehat A,\widehat B)$ uses an independent copy of the paired game. Gaussian integration by parts, or differentiation of the Gaussian density, gives
\begin{equation}\label{eq:vheat}
 \frac{d}{d\log s}\mathbb E\log Q_s
   =\frac{s^2}{t^2}\mathbb E\|\nabla_X\log Q_s\|^2 .
\end{equation}
Indeed the Ornstein--Uhlenbeck time is $-\log t$, and integrating the generator applied to $\log Q_s$ gives zero. Smoothness and integrability follow from the positive floor and boundedness for each $n$. We will prove, for every fixed $K$, uniformly for $e^{-100n}\le s\le s_*$ with a small fixed $s_*>0$,
\begin{equation}\label{eq:vfish}
 \frac{s^2}{t^2}\mathbb E\|\nabla_X\log Q_s\|^2
 \le C_K n\,[\min\{\log(1/s),n^{1/4}\}]^{-K}.
\end{equation}

For a row of $A$ hold $B$ fixed and write $G=(A_{i\cdot}-rB_{i\cdot})/\sigma$ as before. Condition on $B$ and the other original rows. In the smoothing integral call all noise except $H_i=(\widehat A_{i\cdot}-r\widehat B_{i\cdot})/\sigma$ the auxiliary data, including the entire $\widehat B$. The row to be tested has the form
\[
 A^+_{i\cdot}=rB^+_{i\cdot}+\sigma(tG+sH_i).
\]
The exposed frames, thresholds $b_y$ and marks now vary with the auxiliary data. For each original game put probability mass on the smoothing noise and surviving marked labels proportional to each mark times the Gaussian law, including a dummy label of weight $q$. Denote this measure by $\pi$. Then
\begin{equation}\label{eq:vscore}
 \ell_i=\frac{\sigma s}{t}\nabla_{A_{i\cdot}}\log Q_s
       =\mathbb E_\pi H_i .
\end{equation}
Use also the reversed row system. Since the transformation from $X$ to $(A,B)$ has squared operator norm at most two, $\|\nabla_Xf\|^2\le2\|\nabla_{(A,B)}f\|^2$. Also $\sum_{i=1}^{2n}\|\ell_i\|^2=\sigma^2s^2t^{-2}\|\nabla_{(A,B)}\log Q_s\|^2$, so $(s^2/t^2)\mathbb E\|\nabla_X\log Q_s\|^2\le2\sigma^{-2}\sum_{i=1}^{2n}\mathbb E\|\ell_i\|^2$, with $\sigma^{-2}\le(1-r_*^2)^{-1}$; this is one of the places where $|r|<1$ is used. It therefore suffices to bound $\sum_{i=1}^{2n}\mathbb E\|\ell_i\|^2$ as in \eqref{eq:vfish}.

For a surviving direction put $\lambda_y=(b_y-tG\cdot y)/s$ and
\[
 \omega=|\lambda_y|\quad\text{on active tests},\qquad
 \omega=(-\lambda_y)_+\quad\text{on inactive tests}.
\]
Set $\omega=b_y=0$ for the dummy. For any restriction on the data and direction independent of the remaining coordinates of $H_i$ once the active angle is fixed (and independent of $H_i$ on inactive tests), its contribution to the vector in \eqref{eq:vscore} has norm bounded by the integral of $C(1+\omega)$ over that restriction under $\pi$. Indeed the inactive Gaussian mean below a threshold has this bound by the normal tail inequalities. In active coordinates the projection on $y$ is $\lambda_y$. The perpendicular coordinate in the plane has standard Gaussian density tilted by $|x-l|$ for some $l$, by the angular Jacobian. Its absolute first moment is bounded uniformly since $\mathbb E|Z-l|\ge c(1+|l|)$ for a scalar standard normal. All orthogonal coordinates have mean zero. Also $\omega\le\|H_i\|$ on surviving tests. The bound $Q/q\le 1+4^n$ gives
\begin{equation}\label{eq:vener2}
 \mathbb E\int_{\omega>C_0\sqrt n}\omega^2\,d\pi\le e^{-cn},
 \qquad \sum_{i=1}^{2n}\mathbb E\int b_y^2\,d\pi\le Cn .
\end{equation}
For the first assertion choose $C_0$ sufficiently large. For the second, each exposed active tie has magnitude at most $\|A^+\|_{\rm op}/\sqrt{\delta n-1}$ and the squared projections of $B^+$ sum to at most $\|B^+\|_{\rm op}^2$ for each common equilibrium. Use also the reverse bounds. Under the original joint law the two smoothed matrices have standard Gaussian marginals, so their operator norm tails above a sufficiently large multiple of $\sqrt n$ absorb the factor $1+4^n$.

\subsection{A coarser Gaussian observation of one row}

Set
\[
\begin{gathered}
 a=\max\{\sqrt s,e^{-n^{1/4}/2}\},\quad \zeta=\sqrt{1-a^2},\quad
 G=\zeta T+aZ,\quad d=\sqrt{t^2 a^2+s^2},\\
 Y=\rho Z+\beta H_i,\qquad \rho=ta/d,\quad\beta=s/d .
\end{gathered}
\]
Here $T,Z$ are independent standard Gaussian vectors. Thus $tG+sH_i=t\zeta T+dY$. In particular $\rho$ is bounded below and $\beta^2\le C s$. After conditioning on $T$ the new thresholds in $Y$ are
\[
 D_y=(b_y-t\zeta T\cdot y)/d.
\]
On active tests $D_y=D\cdot e(\theta)$ for a planar vector $D$. We will restrict to \emph{near} tests at parameter $u$, meaning $|D_y|\le c_1\sqrt u$ for active angles and $D_y\ge-c_1\sqrt u$ for inactive tests. Here $c_1$ is a sufficiently small fixed constant. Include only auxiliary data satisfying the norm bounds of Section~\ref{sec:vgeom} for $A^+_{-i},B^+$. Use the following measure on near directions, averaging over the auxiliary Gaussian variables with their original law.
\[
 \text{inactive mass }w,\qquad
 \text{active mass }a(\theta)(1+|D\cdot e^\perp(\theta)|)\,d\theta .
\]
The function $a(\theta)$ here denotes the mark as in Section~\ref{sec:vgeom}. Write $M$ for the total mass and $g(Y)$ for the exact marked sum on these tests averaged over the same auxiliary variables, without the floor. Define $f(Z)=\mathbb E_{H_i}g(Y)$. Throughout, $Q_s\ge q+f$.

We record the geometry needed for this random family of frames. Except on a set of probability $e^{-c'n}$ in $T,B,A_{-i}$, one has $\|T\|\le C\sqrt n$ and the following bounds.
\begin{enumerate}
\item The auxiliary probability of failed norm bounds is at most $e^{-10n}$.
\item For two independent auxiliary choices, the sum over all ordered label pairs outside the combinatorial neighborhoods of Section~\ref{sec:vgeom} of the probabilities of failure of \eqref{eq:vsep} is at most $e^{-10n}$.
\end{enumerate}
To see this, take the constants in the geometric proof so that the original union bounds beat $e^{-30n}$, then apply Markov. For the second assertion the two smoothed exposed matrices have correlated matching entries, independently across cells. Both individual frame estimates hold as before. The cross test on $m$ rows of one matrix outside the exposed active rows of the other still projects independent standard Gaussian rows against that other frame. This is exactly the independence used in the separation proof. There are at most $16^n$ ordered pairs. On good auxiliary data and bounded $T$, the mass of each label is at most $C(1+\sqrt n/a)=e^{o(n)}$, uniformly even at the smallest $s$.

We claim that for $u_0\le u\le\tau n$, with a sufficiently large $u_0$ and small $\tau>0$, the following hold conditionally on these good original data, uniformly in $s$.
\begin{align}
 \mathbb E_Y g(Y)&\le C M,\label{eq:vnearmean}\\
 \Pr_Z\{Q_s< e^{-u}(q+M)\}&\le C_K u^{-K},\label{eq:vnearlow}\\
 \mathbb E_Z\|\beta\nabla_Z f\|^2&\le C\big(\beta^2+e^{-c'n}\big)(q+M)^2 .
 \label{eq:vnearder}
\end{align}
The first follows by integrating the Gaussian density along the active lines, where the integral of the Jacobian times the density is at most $C(1+|D\cdot e^\perp|)$, and by the trivial inactive bound.

For \eqref{eq:vnearlow} it suffices to treat $M>q$. Split $Y=(Y_1+Y_2)/\sqrt2$ with independent standard Gaussian vectors. Apply \eqref{eq:vcross} with parameter $v=u/8$, targets $\sqrt2D_y$ on active angles and $\min(0,\sqrt2D_y)$ on inactive tests. For a sufficiently large fixed $v_*$, the argument works for $v_*\le v\le\tau n$. The exceptional sample-pair probability is at most
\[
 C e^{v/4}\big(e^{\gamma n/3+o(n)}/M+e^{-10n+o(n)}/M^2\big).
\]
This follows by integrating first over one labeled direction for the combinatorial neighbors and using the second geometry bound for all other pairs. The resulting probability is exponentially small for sufficiently small $\tau$. Among the hits we may also drop active angles having $|Y_1\cdot Ve^\perp|>C\sqrt v$, losing at most $M e^{-v/4}/2$ except with probability $O(e^{-v})$ by Gaussian tails and Markov.

Use the interval and planar tests of Section~\ref{sec:vrecover} for $Y_2$ with vertex $\sqrt2D-V^\top Y_1$. This time keep the full mark in the planar test. The integral over the chosen unit interval in the radial coordinate is at least
\[
 c\,a(\theta)(1+|D\cdot e^\perp|)/(1+\sqrt v)
\]
per unit angle, since the Jacobian there is at least $1+|(\sqrt2D-V^\top Y_1)\cdot e^\perp|$. The tests have radius $O(\log v)$ and total mass at least $cM e^{-v/4}/(1+\sqrt v)\ge e^{2\gamma n/3}$. Estimate \eqref{eq:vsmall} applies to their auxiliary averages. Indeed the exceptional contribution to the unnormalized real kernel is at most $e^{\gamma n/3}$ times the mean plus $e^{-10n}$, since tests are bounded by one. The analytic estimate on all other pairs integrates unchanged. Its proof only requires $v\le\tau n$ with $\tau$ sufficiently small, so that $e^{-c'n}$ Fourier errors still absorb $e^{2v+O((\log v)^2)}$ in the circle argument. Here the strip and error constants can be fixed before decreasing $\tau$. Consequently $g(Y)\ge M e^{-u/2}$ except with probability $O_K(u^{-K})$. If $Q_s<e^{-u}(q+M)$, the conditional chance of this success given $Z$ is at most $2e^{-u/2}$. This proves \eqref{eq:vnearlow}.

For \eqref{eq:vnearder} write $K_g(x)=\mathbb E g(Y)g(Y')$ at scalar correlation $x$. On separated pairs the derivative of the joint density in $x\in[0,1]$ is bounded by $C e^{-c\|z\|^2}$ in dimension at most four by \eqref{eq:vsep}. Integrating the absolute derivative against the tests costs at most $CM^2$ in total by the same line integral as in \eqref{eq:vnearmean}. At each endpoint the exceptional contribution is at most $C e^{\gamma n/3}M+e^{-10n}$. In the Hermite expansion $K_g(x)=\sum_{j\ge0} c_j x^j$, $c_j\ge0$ are the squared norms of the degree components. Gaussian smoothing multiplies those components by $\rho^j$, and differentiation has squared norm factor $j$ summed over coordinates. Thus
\[
 \mathbb E\|\beta\nabla_Z f\|^2
 =\beta^2\sum_j j\rho^{2j}c_j
 \le K_g(1)-K_g(\rho^2).
\]
The asserted estimate follows. This argument needs no derivative estimate for exceptional pairs.

\subsection{Controlling the row score}

Use the coupling above also in reverse. Conditional on $G$, write $T=\zeta G+aW$ with $W$ standard Gaussian independent of the original game and the smoothing noise. In this coupling the distribution $\pi$ given the original game is independent of $W$. Substituting $tG\cdot y=b_y-s\lambda_y$ gives
\[
 D_y=(a^2 b_y+\zeta^2s\lambda_y-t\zeta aW\cdot y)/d .
\]
For active tests the magnitude of $D_y$, and for inactive tests its negative part, is bounded by
\begin{equation}\label{eq:vreverse}
 C\big(a|b_y|+a\omega+|W\cdot y|\big).
\end{equation}
We used $s\le a^2$. Thus while the conditional thresholds may be large, their contribution here has a small coefficient.

Choose a fixed $\kappa>0$ small enough that $u=\kappa v^2\le\tau n$ for $v\le C_0\sqrt n$, and take $s_*$ small enough that $2Ca\le c_1\sqrt\kappa/3$ for all large $n$. For large $v$ in this range, on the band $v\le\omega\le2v$, \eqref{eq:vreverse} implies that a test with good auxiliary norms can fail to be near only if
\[
 a^2 b_y^2\ge c_2 v^2\qquad\text{or}\qquad |W\cdot y|\ge c_3 v
\]
for fixed positive constants. The expected $\pi$-mass of the latter event is at most $2e^{-c_4 v^2}$ by the reverse coupling. Failed auxiliary norms cost $O(e^{-c'n})$ in expected $\pi$-mass since the unweighted probability on good original data is at most $e^{-10n}$ and $Q/q\le 1+4^n$. Bad original data themselves cost $O(e^{-c'n})$ since $\pi$ is a probability measure.

On the near tests consider the unnormalized $\pi$-mass with $\omega\ge v$. Its expectation over $Z$, conditionally on $T$ and the other exposed original data, is at most $C e^{-c_5v^2}M$. For inactive tests survival implies $H_i\cdot y\le-v$ in this case. For active tests condition on $Y$, so $H_i$ has law $\beta Y+\rho H'$ for an independent standard Gaussian $H'$. The direction is fixed by the test at $Y$ and $|Y\cdot y|=|D_y|\le c_1\sqrt\kappa\, v$. Since $\omega=|H_i\cdot y|$ on the active pin, the Gaussian tail and \eqref{eq:vnearmean} prove the assertion. The constant $c_5$ can be chosen absolute by taking $\kappa$ small, and we take $\kappa<c_5/2$ throughout. Dividing by $Q_s$ on the good event of \eqref{eq:vnearlow}, then bounding the exceptional mass by one, gives an expected normalized contribution of $O_K(v^{-K})$.

Consequently for any large $v_0\le C_0\sqrt n$,
\begin{equation}\label{eq:vband}
 \mathbb E\int_{\omega\ge v_0}\omega^2\,d\pi
 \le C_K v_0^{-K}+C a^2\mathbb E\int b_y^2\,d\pi+O(e^{-c'n}).
\end{equation}
Indeed sum over $v=2^j v_0\le C_0\sqrt n$, weighting each band by $4v^2$, increasing the power $K$ as needed. The terms with $a^2 b_y^2\ge c_2v^2$ cost at most $C a^2 b_y^2$ pointwise by the geometric sum. Use \eqref{eq:vener2} for the remaining tail.

Now take $v_0^2=\min\{\log(1/s),n^{1/4}\}$ and use the near tests with $u=\kappa v_0^2$. The same reverse calculation for $\omega<v_0$ bounds the expected integral of $1+\omega^2$ on tests outside this near set by
\[
 C_K v_0^{-K}+C a^2\mathbb E\int b_y^2\,d\pi+O(e^{-c'n}).
\]
For $\omega\ge v_0$ use \eqref{eq:vband}. Hence by the vector bound after \eqref{eq:vscore} and Cauchy--Schwarz, the expected squared norm of the contribution outside the near set satisfies this same bound. These statements concern actual tests, with the dummy contributing zero to the vector.

The near contribution itself equals $(\beta/\rho)\nabla_Z f/Q_s$ by differentiating the convolution in $Z$, holding $T$ fixed. On good original data and the success event of \eqref{eq:vnearlow}, \eqref{eq:vnearder} bounds its expected squared norm with this indicator by
\[
 C e^{2u}(\beta^2+e^{-c'n})\le C_K v_0^{-K}
\]
since $\kappa<1/4$. On the complementary event, use the vector bound again. For $\omega<v_0$ the squared norm costs at most $C(1+v_0^2)$ times the failure probability, and the rest is bounded by \eqref{eq:vband}. Summing over both row systems now proves \eqref{eq:vfish} using \eqref{eq:vener2}, with the moment parameter increased. Indeed $a^2=\exp(-v_0^2)$.

\subsection{Removing smoothing and comparing dimensions}

At $s_0=e^{-100n}$ we have
\[
 |\mathbb E\log Q_{s_0}-\mathbb E\log Q|\le e^{-c n}.
\]
Here we use the support-only restriction. To check it, with failure probability at most $e^{-10n}$ all large-label support decisions in the original and perturbed games coincide. For each side and each large support pair the $(k-1)\times k$ matrix of orthonormal active row contrasts has iid standard normal entries. Its least nonzero singular value exceeds $e^{-20n}$ except with probability at most $C k^{3/2}e^{-20n}$. Indeed a unit left coefficient vector has a coordinate at least $1/\sqrt k$ in magnitude, so failure forces one row within $\sqrt k e^{-20n}$ of the span of the others. Condition on those others and project onto one unit normal. The normalized null vector is uniform up to sign, so its smallest absolute coordinate exceeds $e^{-20n}$ outside probability $C k^{3/2}e^{-20n}$ by the sphere density near zero. Each unused row has a Gaussian projection independent of the active data, hence is separated from the active tie by $e^{-20n}$ outside probability $C e^{-20n}$. Union over both sides and at most $4^n$ labels. Take the operator norms of all original and noise matrices at most $C\sqrt n$ by a further exponentially small exception. The perturbed contrast changes by $O(\sqrt n e^{-100n})$, so its unit null vector, up to sign, changes by $O(\sqrt n e^{-80n})$ on projecting onto the old row span. This preserves every positivity and unused test. The expected absolute change of $Q$ is therefore exponentially small by its deterministic bound. Jensen's inequality for absolute differences and the floor prove the assertion.

Integrating \eqref{eq:vheat} and \eqref{eq:vfish} from $s_0$ to $s\le s_*$ at fixed $s$, and taking $K>5$, gives
\[
 0\le\limsup_n n^{-1}(\mathbb E\log Q_s-\mathbb E\log Q)
 \le C_K (\log(1/s))^{1-K}.
\]
The segment with $\log(1/s')\ge n^{1/4}$ costs at most $C_K n^{1-K/4}$ after normalization. All bounds are uniform in marks and on the stated correlation range.

At fixed $s$, $\log Q_s$ is $C_s\sqrt n$-Lipschitz. Indeed its gradient is $t/s$ times the mean of $H$ weighted by $Q(tX+sH)/Q_s(X)$. This density is at most $1+4^n$, so Jensen's inequality applied to exponentials of any unit projection, optimized over the exponent, bounds the norm of the mean by $\sqrt{2\log(1+4^n)}$. Gaussian concentration therefore gives exponential tails at linear scale. For any $b>0$, take $s$ small enough that $\mathbb E\log Q_s\le\mathbb E\log Q+bn/4$ for all large $n$. If $\log Q\ge\mathbb E\log Q+bn$ with probability $p>0$, its conditional probability in the perturbed game given $X$ is at least $p/2$ on a set of probability at least $p/2$, by equality of marginals. There $\log Q_s\ge\mathbb E\log Q+bn+\log(p/2)$. Either $p/2<e^{-bn/4}$ or the upper tail for $\log Q_s$ applies. Restoring the omitted small supports and taking $\gamma$ sufficiently small proves the stated upper bound, also with a fixed exponential floor. The probability upgrade follows from Theorem~\ref{th:vcon}.

Finally let $j=n-m=o(n)$. Delete uniform sets of $j$ rows and $j$ columns independently. Given the game, every equilibrium of size $k\le(1-\delta)n$ survives with probability at least $(\delta/2)^{2j}$ for all sufficiently large $n$. Take $\delta$ small enough that larger supports contribute at most $e^{\gamma n/8}$. For $q=e^{\gamma n}$ the same preservation argument as for \eqref{eq:vdownsize} gives
\[
 \log(q+N_m^{\rm sub})\ge\log(q+N_n)-C_\gamma(j+1)
\]
with conditional probability at least $e^{-C_\gamma(j+1)}$. By \eqref{eq:vmom} the larger log is at least its mean minus $\varepsilon n$ with probability tending to one. The resulting subgame event has probability $e^{-o(n)}$ or larger, so the exponential upper bound at size $m$ implies $f_m(q)\ge f_n(q)-2\varepsilon n-C_\gamma(j+1)$ for all large $n$. For the size-dependent floor here, a $1$-Lipschitz increasing change of log from $e^{\gamma m}$ to $q$ costs at most $\gamma(n-m)=o(n)$. Equation~\eqref{eq:vupsize} gives the reverse comparison. Sending $\varepsilon$ and then $\gamma$ to zero gives \eqref{eq:vrel}. This controls all asymptotically equal dimensions, leaving comparisons when the ratio stays away from one open.

\subsection{Continuity in correlation}\label{sec:vequi}

\begin{corollary}\label{cor:vequi}
The functions $r\mapsto\mathbb E L_n(r)$ are equicontinuous on every compact subinterval of $(-1,1)$. The same assertion holds for $n^{-1}\mathbb E\log(1+N^w)$ with support marks fixed as $r$ varies. In particular the upper and lower limiting mean rates are continuous there, and every sequence of dimensions tending to infinity admits a subsequence with a locally uniform deterministic limit of the means. Theorem~\ref{th:vcon} gives convergence in probability along that subsequence at any deterministic converging interior correlations.
\end{corollary}

\begin{proof}
Use $Q,q$ as in Section~\ref{sec:vexp}. Allow the original and smoothing games to have different correlations, $r$ and $p$, both in $[-r_*,r_*]$, and put
\[
 \Phi(r,p)=\mathbb E_r\log\mathbb E_p Q(tA+s\widehat A,tB+s\widehat B).
\]
For fixed $s>0$ we show $|\partial_r\Phi|+|\partial_p\Phi|\le C_{s,r_*} n$. Here $\pi$ again denotes the probability on smoothing data and marked labels, including the dummy, weighted by $Q$. Write $\sigma_u=\sqrt{1-u^2}$ and set
\[
 H=(\widehat B-p\widehat A)/\sigma_p,\qquad
 R=(A-rB)/\sigma_r,\qquad
 \widehat R=(\widehat A-p\widehat B)/\sigma_p.
\]
Using the Frobenius inner product,
\begin{align*}
 \partial_r\Phi&=\frac{t}{s\sigma_r\sigma_p}
    \mathbb E\int \langle H,R\rangle\,d\pi,\\
 \partial_p\Phi&=\frac1{\sigma_p^2}
    \mathbb E\int (\langle H,\widehat R\rangle+p n^2)\,d\pi .
\end{align*}
For the first identity realize $B=rA+\sigma_r E$ with fixed independent standard Gaussian $E$, giving $\partial_r B=R/\sigma_r$, and differentiate the convolution conditionally on $\widehat A$. The second identity differentiates the density of $\widehat B$ given $\widehat A$, using $\widehat R=\sigma_p\widehat A-p H$. The derivatives are integrable by boundedness of $Q$, its positive floor and Gaussian moments at each fixed dimension.

For a given label let $P_j$ be the projection onto the exposed frame for column $j$ of $B^+=tB+s\widehat B$, that is, the row frame for $(B^+)^\top$. Use $P_j=0$ on the dummy. In each column term we may replace all column vectors by their projections under $P_j$, and the constant $pn$ by $p\,\operatorname{rank}(P_j)$. Indeed, with the original game, $\widehat A$ and the other smoothing columns fixed, the label test depends only on $P_j H_{\cdot j}$. The perpendicular standard Gaussian integrates to zero in the first formula and cancels the discarded constant in the second. The denominator in $\pi$ is fixed by the original game.

For $U=R$ or $\widehat R$,
\[
 \mathbb E\int\sum_j\|P_j U_{\cdot j}\|^2\,d\pi\le Cn .
\]
Before weighting, $U$ is standard Gaussian independent of the entire $B^+$. For a fixed label the sum conditionally on $B^+$ has chi-square law of dimension at most $2n$. Its tail beyond a sufficiently large multiple of $n$ absorbs the sum over $4^n$ labels, even bounding each normalized weight by one. The same displayed bound holds for $U=H$ by a different argument. The components along the common unit direction $x$ sum in squares to at most $\|H\|_{\rm op}^2$, whose weighted expectation is $O(n)$ as in \eqref{eq:vener2}. On active tests the remaining planar coordinate has density proportional to $|z-l|$ times the standard normal density after fixing the angle, as in \eqref{eq:vscore}. Its second moment is uniformly bounded, since the numerator is at most $C(1+|l|)$ and the denominator at least $c(1+|l|)$. Summing these bounds proves the assertion for $H$. Cauchy--Schwarz now proves the derivative estimate.

On the diagonal $p=r$ the normalized $\Phi(r,r)$ approximates the normalized original mean with this floor to arbitrary accuracy for all sufficiently large $n$, by \eqref{eq:vheat}--\eqref{eq:vfish} and the removal of smoothing. First choose the floor exponent small and then $s$ small. The derivative estimate proves equicontinuity for the tail of the sequence at any given accuracy. Each remaining finite dimension has continuity by the Gaussian density and boundedness. Equicontinuity and the deterministic bound yield the conclusions by compactness and a diagonal subsequence.
\end{proof}

\subsection{Uniform growth and moving correlations}
The lower construction in Theorem~\ref{th:growth} is pointwise for negative correlations. Equicontinuity gives a uniform result there and also strengthens the mode of convergence in every interior region where the count is identified.

\begin{corollary}\label{cor:interior}
For any compact $K\subset(-1,1)$ there are $b_K,c_K>0$ such that, for every $D>0$,
\[
 \sup_{r\in K}\Pr\{ L_n(r)< b_K\ \text{or}\ L_n(r)>\beta(r)-c_K\}
    =O_{K,D}(n^{-D}).
\]
Suppose $r$ is interior and $L_n(r)\to s(r)$ in probability. Then for every deterministic $r_n\to r$, every $a>0$ and every $D>0$,
\[
 \Pr\{|L_n(r_n)-s(r)|>a\}=O(n^{-D}).
\]
In particular convergence holds almost surely under any coupling over dimensions and in every finite $L^p$. This applies throughout the interval of Theorem~\ref{th:zero-law}, and, under (H) and with the computer-assisted enclosure of Theorem~\ref{thm:scalarresponse}, throughout the interval of Theorem~\ref{th:main}.
\end{corollary}
\begin{proof}
Write $g_n(r)=\mathbb E L_n(r)$ and $g_*(r)=\liminf_n g_n(r)$. By Theorem~\ref{th:growth} and nonnegativity, $g_*(r)\ge b(r)>0$. For nonempty $K$ its minimum $d$ on $K$ is positive by Corollary~\ref{cor:vequi}. Eventually $\inf_K g_n\ge d/2$. Otherwise choose a violating sequence with $r_{n_j}\to r\in K$ along a subsequence and use equicontinuity to conclude $g_*(r)\le d/2$. Theorem~\ref{th:vcon} gives the lower estimate with $b_K=d/4$. For the upper estimate let $c_K$ be the gap of Theorem~\ref{th:quality} for the compact set $K$, with $\beta(r_n)$ as benchmark. If the upper estimate failed for some $D$, there would be $r_{n}\in K$ with $\Pr\{L_{n}(r_{n})>\beta(r_{n})-c_K\}\ge n^{-D}$ for infinitely many $n$. Pass to a subsequence along which $r_n\to r_0\in K$ and extend it to a full sequence converging to $r_0$. Theorem~\ref{th:quality} bounds the same probabilities by $e^{-c'(r_0)n}$ for all large $n$, a contradiction.

For the second claim, boundedness gives $g_n(r)\to s(r)$. By equicontinuity $g_n(r_n)-g_n(r)\to0$. Apply Theorem~\ref{th:vcon} on a compact interval containing the tail of the sequence, with tolerance $a/2$. The last assertions follow by summability and boundedness. This argument concerns the total count. A statement about a selected support or empirical law requires the corresponding marked bounds.
\end{proof}

\partheading{Part III}{Dimension comparisons and count-weighted games}
\section{Fractional moments and dimension comparisons}\label{sc:moment}
We write $a_n(r)=\mathbb E L_n(r)$, with $L_n=n^{-1}\log N_n$.
All constants below may depend on a compact interval $K\subset(-1,1)$.
The interior lower bound of Theorem~\ref{th:growth}, made uniform on $K$ by
Corollary~\ref{cor:vequi} as in the first paragraph of the proof of
Theorem~\ref{sc:fracthm}, allows us to use
the smoothing estimates of Sections~\ref{sec:vcon} and~\ref{sec:vexp}
with an exponentially large floor. We first quantify the accuracy of
small positive powers and then compare dimensions. Neither step
requires identifying a stationary law.

\subsection{A uniform approximation and a change of law}
For $0<t\le1$ put $b_n(t,r)=(nt)^{-1}\log\mathbb E N_n(r)^t$.
For $x\ge0$ define
\[
 \omega_M(x)=[\log(e+1/x)]^{-M}\quad(x>0),\qquad \omega_M(0)=0
\]
by continuity. Write $P_{n,r}$ for the original Gaussian game law.

\begin{theorem}\label{sc:fracthm}
For every $M>0$, uniformly in $r\in K$, $n\ge1$ and $0<t\le1$,
\begin{equation}\label{sc:mom}
 0\le b_n(t,r)-a_n(r)\le C_{K,M}\omega_M(t).
\end{equation}
For any law $Q$ of finite relative entropy $D=D_{\rm KL}(Q\Vert P_{n,r})$,
\begin{equation}\label{sc:entropy}
 \mathbb E_Q L_n(r)\le a_n(r)+C_{K,M} \omega_M(D/n).
\end{equation}
In particular, an expected log-count lower bound obtained under a change of
law costing $o(n)$ in relative entropy passes to the ordinary game to within
$o(1)$ after normalization. If $D/n\le C\exp[-c(\log n)^\alpha]$ for any
fixed $c,\alpha>0$, the normalized errors $C_{K,M}\,\omega_M(D/n)$ are summable along every
geometrically growing sequence once $M>1/\alpha$.
\end{theorem}

\begin{proof}
By Theorem~\ref{th:growth}, $\liminf_n a_n(r)>0$ at each interior point.
Equicontinuity from Corollary~\ref{cor:vequi} gives a common positive lower bound
for $a_n$ on $K$ for all sufficiently large $n$. Otherwise pass along a
violating sequence to a limiting correlation in $K$ and use
equicontinuity there. Choose $0<\gamma<1$ less than a quarter of the
bound. With $q=e^{\gamma n}$, write
\[
 U=q+N_n,\quad U_s(X)=\mathbb E_H U(\sqrt{1-s^2}\,X+sH),
 \qquad B_{n,s}=n^{-1}\mathbb E\log U_s .
\]
Here $X,H$ are independent standard Gaussian arrays of paired input
coordinates, each transformed to the same within-cell correlation $r$.
Theorem~\ref{th:vcon} gives $n^{-1}\mathbb E\log U-a_n=O_{K,A}(n^{-A})$
for every $A>0$ by splitting at $N_n=e^{2\gamma n}$. The small supports
removed in Section~\ref{sec:vexp} change both logarithms by at most $e^{-c_\gamma n}$,
since their deterministic count bound is $e^{\gamma n/8}$.

For $e^{-100n}\le s\le s_*$, with $s_*$ small enough, the finite-size
form of the smoothing estimate is
\begin{equation}\label{sc:smooth}
 0\le B_{n,s}-a_n\le C_{K,A}\big[\omega_A(s)+n^{-A}\big].
\end{equation}
Indeed, start at $e^{-100n}$ using the exponentially accurate support
comparison in the proof of Theorem~\ref{th:vexp}. On dividing \eqref{eq:vheat} and \eqref{eq:vfish}
by $n$ and integrating with $v=\log(1/s)$, the part up to $n^{1/4}$
costs at most $C_J[\log(1/s)]^{1-J}$, and the rest at most
$100C_J n^{1-J/4}$. Choose $J>4(A+1)$. The lower bound is Jensen's
inequality and invariance of the Gaussian law.

The map $\log U_s$ is $C\sqrt n/s$-Lipschitz in $X$. In fact, its
gradient is $\sqrt{1-s^2}/s$ times the mean noise under a density bounded
by $1+4^n$, and the Gaussian exponential moment in any unit direction
bounds the norm of that mean by $\sqrt{2\log(1+4^n)}$.
Conditional Jensen for the power $t$, followed by the Gaussian
exponential-moment inequality for Lipschitz functions, now gives
\[
 \mathbb E N_n^t\le\mathbb E U^t\le\mathbb E U_s^t
 \le\exp\{nt B_{n,s}+C n t^2/s^2\}.
\]
Use $s=t^{1/4}$ when $t$ is small and $t\ge e^{-n}$.
Then $n^{-M}\le C_M \omega_M(t)$, giving \eqref{sc:mom}. For $t<e^{-n}$
the bounded range $0\le\log N_n\le n\log4$ gives
$b_n-a_n\le Cnt\le Ct\log(1/t)$ by the bounded-variable exponential
moment inequality. The rest follows from boundedness and Jensen.
Finally, Jensen under $Q$ applied to the exponential divided by the
likelihood ratio gives
$\mathbb E_Q L_n\le b_n(t,r)+D/(nt)$.
Take $t=\sqrt{D/n}$ for $0<D<n$, and use equality at $D=0$ and
boundedness for $D\ge n$. This proves \eqref{sc:entropy}.
\end{proof}

\paragraph{An alternative limit test.}
Writing $\operatorname{osc}_n$ for the difference of limit superior and
limit inferior, \eqref{sc:mom} implies
\[
 \operatorname{osc}_n a_n(r)
   =\lim_{t\downarrow0}\operatorname{osc}_n b_n(t,r).
\]
Convergence for any fixed sequence of fractional powers tending to zero
would suffice. This does not follow from convergence at integer powers.

\subsection{Dimension and correlation in one modulus}
\begin{corollary}\label{sc:mod}
For $r,r'\in K$, $n/2\le m\le n$ and each $M>0$,
\[
 |a_m(r')-a_n(r)|\le C_{K,M}
 \omega_M\!\left(|r-r'|+\frac{n-m+1}{n}\right).
\]
\end{corollary}
\begin{proof}
First keep the correlation fixed and put $j=n-m$. With the
same floor $q$ at both dimensions, \eqref{eq:vupsize} gives
\[
 m a_m\le n a_n+C_K(j+1).
\]
Here removal of the floor in the larger game follows from the preceding
proof. This direction includes the cost of all new outside-action
inequalities.

For the other direction take an $n$-game with
$\log N_n\ge n a_n-1$. The probability of this event is at least
$(1+n\log4)^{-1}$ by boundedness and the mean. On this event, for large
$n$, at least half the count has support size $\le(1-\delta)n$, since
the other labels total at most $(n+1)\exp(2nH(\delta))$, where $H$ is
binary entropy and $\delta>0$ is sufficiently small depending on $K$.
Take $j\le\delta n/2$, as larger $j$ are trivial by boundedness.
Delete $j$ actions from each player, uniformly and independently.
Each retained label survives with probability at least
$(\delta/2)^{2j}$ by avoiding its supports. All unused comparisons in
the smaller game then hold automatically. The number preserved is
bounded by $N_n$, so, by the reverse Markov inequality, with conditional probability at least $p/4$, where $p=(\delta/2)^{2j}$, at least $pN_n/4$ labels survive. The smaller game
has marginal law $P_{m,r}$. Consequently the event
\[
 \log N_m\ge n a_n-C_K(j+1)
\]
has probability at least $\exp[-C_K(j+\log(en))]$. Apply
\eqref{sc:entropy} to this conditional law. The ratio of its entropy
to $m$ is at most $C_K x\log(e/x)$ with $x=(j+1)/n$, since
$x\log(e/x)$ is increasing up to one. As
$\omega_M(C_K x\log(e/x))\le C'_{K,M}\omega_M(x)$ on this range, this gives the
other direction.

To vary the correlation, the two partial derivatives in the proof of
Corollary~\ref{cor:vequi}, after normalization, have sum of absolute values
at most $C_K/s$. To spell out the dependence, the two coefficients
there are bounded by $C_K/s$ and $C_K$, respectively. In the inner
products one projects each column onto its label's one- or
two-dimensional frame. Each projected residual array whose
unprojected form is independent of the smoothed second payoff has
expected squared norm at most $Cn$ under the joint weighting, by the
chi-square bound over $4^n$ labels. For the remaining noise the component
along the common strategy is bounded in square sum by its squared
operator norm, of weighted expectation $O(n)$. Each active perpendicular
coordinate has normal density tilted by $|z-l|$ with uniformly bounded
second moment for every shift $l$. These estimates are uniform in $s$
and the projected trace term is at most $2n$ before its coefficient.
They apply to the truncated count with small labels removed. Its
normalized smoothed logarithm differs from $B_{n,s}$ by $O(e^{-cn})$.
Thus
\[
 |B_{n,s}(r')-B_{n,s}(r)|\le C_K |r-r'|/s+O(e^{-cn}).
\]
Apply \eqref{sc:smooth} at $s=(|r-r'|+1/n)^{1/4}$ when this is
sufficiently small, and use boundedness otherwise. Combining with the
dimension comparison proves the claim.
\end{proof}

\section{A sparse comparison with one signed error}\label{sc:walk}
Fix $r$ in the interior and abbreviate $a_n=a_n(r)$. The deterministic
argument needs only boundedness and
\begin{equation}\label{sc:low}
  a_n-a_{n-1}\ge-C/n,\qquad n\ge2,
\end{equation}
supplied by \eqref{eq:vstep}. Choose any deterministic $p_k$ satisfying
\[
 0\le p_k\le 1/(k+2),\qquad \sum_{k\ge0}p_k=\infty.
\]
Independently toss coins $\xi_k$ with success probabilities $p_k$. Set
$T_0=1$, $T_{k+1}=(2+\xi_k)T_k$, and use the filtration generated by
the first $k$ tosses. Expectations below refer to this walk, with the
game already averaged out. Its conditional expected loss is
\[
 D_k(n)=a_n-(1-p_k)a_{2n}-p_k a_{3n}.
\]

\begin{theorem}\label{sc:stop}
For every such walk,
\begin{equation}\label{sc:osc}
 \limsup_n a_n-\liminf_n a_n
  =\lim_{m\to\infty}\sup_{m\le\tau\le\sigma}
   \mathbb E\sum_{k=\tau}^{\sigma-1} D_k(T_k),
\end{equation}
where the supremum is over bounded stopping times, with the deterministic
bound allowed to vary with the pair. Consequently convergence follows if
\begin{equation}\label{sc:sum}
 \sum_{k\ge0}\mathbb E\big[(D_k(T_k))_+\big]<\infty .
\end{equation}
The same conclusion holds with the opposite sign.
\end{theorem}

\begin{proof}
Conditioning on the first $k$ coins gives the stopped sum in expectation
as $\mathbb E[a_{T_\tau}-a_{T_\sigma}]$. Since $T_k\ge2^k$, this
proves the required upper bound in the limit. We show that high and
low values can both be reached with arbitrarily high probability in
the desired order.

Write $H_k=\sum_{i<k}\xi_i$, $\theta=\log_2(3/2)$, so
$\log_2 T_k=k+\theta H_k$. Conditional on any fixed initial segment
of $b$ tosses, the phase $\theta H_J$ modulo one tends to uniform.
Indeed, for any nonzero integer $h$, the modulus of the corresponding
Fourier coefficient is at most
\[
 \exp\left[-(1-\cos(2\pi h\theta))
       \sum_{i=b}^{J-1}p_i(1-p_i)\right]\longrightarrow0 .
\]
Here $\theta$ is irrational by unique factorization. Approximation by
trigonometric polynomials gives weak convergence. Sandwiching arcs by
arcs with endpoints on a finite grid gives uniformity over moving arcs.

For $0<\delta<1$ and $x$ large, put $J=\lceil x+\delta\rceil+1$,
$M=\lceil\sqrt J\rceil$. With conditional probability tending to one,
$H_J\le\sqrt J/2$ and there are no successes on $[J-M,J)$, by
$\mathbb E H_J=O_b(\log J)$ and the $O(J^{-1/2})$ sum of the last
$M$ probabilities. On this event the last $M+1$ positions are
consecutive integer translates of $\theta H_J$, spanning
$[x,x+\delta]$. Thus the probability of a visit to this interval by
time $J$ is at least $\delta-o(1)$, uniformly over any fixed finite
collection of initial segments. The visits so obtained occur after
the given initial segment for all sufficiently large $x$.

Let $u=\limsup a_n$ and $l=\liminf a_n$. By \eqref{sc:low}, a value
$a_n>u-\varepsilon$ gives values at least $u-\varepsilon-C\delta\log2$ on
the log interval $[\log_2 n,\log_2 n+\delta]$. A value $a_n<l+\varepsilon$
gives values at most $l+\varepsilon+C\delta\log2$ on the interval to its
left, by summing $1/j$ in the reverse direction. Starting after $m$,
select finitely many successively later high intervals, each so far
out that, conditional on any history up to the preceding deterministic
cutoff, its visit probability by its own cutoff is at least $\delta/2$.
Choose enough intervals that the probability of missing them all is
less than $\varepsilon$. Follow these by a corresponding group of low
intervals. Stop first at a high visit and then at a low visit, using
the last cutoff of the respective group upon failure. These are
bounded stopping times. Boundedness gives an expected difference at
least $u-l-2C\delta\log2-O(\varepsilon)$. Sending $\varepsilon,\delta$ to
zero proves \eqref{sc:osc}. Reversing the order of the groups proves
the opposite-sign version. The sufficient test follows by taking a
tail of the series.
\end{proof}

\paragraph{Comparison with the uniform two-scale test.}
Suppose
\[
 d_j=\max_{2^j\le n<2^{j+1}}|a_{2n}-a_n|,\quad
 \sum_j d_j<\infty,\qquad
 e_k=\sup_{n\ge2^k}|a_{3n}-a_n|\longrightarrow0.
\]
Choose disjoint successive finite intervals of indices beginning after
$e_k\le2^{-i}$ on the $i$th tail. On each interval assign
$p_k=1/(k+2)$ up to total mass one, reducing the final weight as
necessary, and take zero elsewhere. Then $\sum_k p_k e_k<\infty$.
Along every path $\lfloor\log_2 T_k\rfloor$ is strictly increasing. Since
$D_k(n)=(a_n-a_{2n})+p_k(a_{2n}-a_n)+p_k(a_n-a_{3n})$ and $p_k\le1/2$,
\[
 \sum_k|D_k(T_k)|\le\tfrac32\sum_j d_j+\sum_k p_k e_k .
\]
This proves the implication to \eqref{sc:sum}. The usual floor adjustments are harmless.
For $q=\lfloor2^j x\rfloor$, $1\le x\le2$, $c=2,3$,
$0\le\lfloor c2^jx\rfloor-cq\le c-1$. The bound \eqref{eq:vstep} with exponent loss
$1/8$ bounds the resulting difference by $C_r2^{-j/8}$, and
Corollary~\ref{sc:mod} gives $C_{K,M}(1+j)^{-M}$ uniformly.

The implication is strict even for bounded Lipschitz profiles of
$\log_2 n$. Begin with a constant and add a triangular tent of slopes
$\pm1$ and height $1/[4(j+2)]$ on each odd unit interval $[j,j+1]$,
centered in its largest gap between the endpoints and the numbers
$\log_2(2^u3^v)$ for nonnegative integers $u,v$. There are at most
$j+1$ interior points, so each tent fits. All walk nodes see the
constant, whence $D_k(T_k)=0$. The mesh of the integer dimensions in
this interval is $O(2^{-j})$ on the log scale, so $d_j$ is bounded
below by a positive multiple of $1/j$ on large odd $j$. This sequence
satisfies \eqref{sc:low} and the tripling condition. For perspective,
$\sin(\log\log(n+2))$ satisfies \eqref{sc:low} and has both individual
scale differences tending to zero but fails to converge.

\paragraph{Use with the actual game.}
In \eqref{sc:osc} or \eqref{sc:sum}, any occurrence of $a_n$ in $D_k$
may be replaced by $b_n(t_n,r)$ or $B_{n,t_n}$ with
$t_n=\exp[-\sqrt{\log(n+1)}]$. Indeed \eqref{sc:mom} and
\eqref{sc:smooth} with $M=6$ give errors $O_K((1+k)^{-3})$ along
the walk. Corollary~\ref{sc:mod} allows relative dimension and absolute
correlation perturbations of this same size $t_n$, within the compact
interval, at summable cost. In particular a sufficient block comparison
is the following. At each reachable $n=T_k$, construct laws $Q_{c,n,k}$
for the full games of sizes $cn$ for $c=2,3$ satisfying
\[
 \frac{D_{\rm KL}(Q_{c,n,k}\Vert P_{cn,r})}{cn}
 \le C\exp[-c_0(\log n)^\alpha],\qquad c_0,\alpha>0,
\]
and
\[
 (1-p_k)\mathbb E_{Q_{2,n,k}}L_{2n}
 +p_k\mathbb E_{Q_{3,n,k}}L_{3n}
 \ge a_n-\eta_k(n),\qquad
 \sum_k\mathbb E[(\eta_k(T_k))_+]<\infty .
\]
Equation~\eqref{sc:entropy} with $M>1/\alpha$ gives \eqref{sc:sum}.
Conditioning on events of probability at least $\exp(-n^{1-\beta})$
for fixed $\beta>0$ meets the entropy requirement. The comparison must
count equilibria satisfying all outside inequalities. These laws and
the required bound on the counts remain to be constructed.

Finally, it suffices to prove the test on a dense set of correlations
in $K$, allowing a different walk at each point. Equicontinuity and
a finite net then give uniform convergence of the means on $K$. For
a nondegenerate interval, the integrated version
$\sum_k\int_K\mathbb E[(D_k(T_k))_+]\,dr<\infty$ with a common walk
suffices by Tonelli. Theorem~\ref{th:vcon} would then transfer convergence
to $L_n$ almost surely for each deterministic correlation sequence
in $K$ tending to a point, under every coupling over dimensions.

\section{The cost of the tangent Jacobians}\label{sec:det}
To apply the dimension tests to a smoothed game, we first replace the
conditional count by an integral over strategies and ties. We control the
effect of removing its two tangent determinants before comparing blocks.

\paragraph{Joint smoothing.}
\label{sec:r4det}

We permit separate base and fresh correlations $r,r'\in[-1,1]$.
Write $0<s\le1$, $t=\sqrt{1-s^2}$, and $(A^+,B^+)=t(A,B)+s(G,H)$,
where the fresh pair is a Gaussian game of correlation $r'$ independent of the original game of correlation $r$. Take deterministic support
weights $0\le w_{IJ}\le1$. Let $N^w$ be the marked count, optionally restricted to a deterministic interval for each of the two ties against Euclidean unit directions. Write $T_{t,r'} N^w$ for its conditional expectation in the perturbed game given $(A,B)$.

Fix $|I|=|J|=k$, $m=k-1$. Take independent uniform positive unit
directions $x,y$ on $I,J$, extended by zero, and put
$a=\mathbf 1^\top x/\sqrt k$, $b=\mathbf 1^\top y/\sqrt k$.
Write $U,V$ for orthonormal frames in the respective supports perpendicular
to $x,y$. For an integration variable $\alpha\in\mathbb R$ and an
independent standard normal $g$ set
\[
 \sqrt k b\,\beta=t x^\top B y+
  r'(\sqrt k a\,\alpha-t x^\top A y)+s\sqrt{1-(r')^2}\,g.
\]
Let $\varphi_{s,j}$ be the centered density with covariance $s^2 I_j$,
with value one in dimension zero. With matrix subscripts denoting
restrictions to the indicated supports, set
\begin{align*}
 W={}&\frac{
  \varphi_{s,k}(\alpha\mathbf1-t(Ay)_I)
  \varphi_{s,m}(V^\top(\beta\mathbf1-tB^\top x))}
      {\sqrt k b}\\
 &\quad{}\times
 \prod_{i\notin I}\Phi((\alpha-t(Ay)_i)/s)
 \prod_{j\notin J}\Phi((\beta-t(B^\top x)_j)/s).
\end{align*}
Here $V$ in the density is extended by zeros. If the ties are restricted, multiply $W$ by the indicator that $\alpha,\beta$ lie in the prescribed intervals. Write
$c_m=\prod_{j=1}^m\mathbb E\chi_j$ and
$C_k=2^{-k}|\mathbb S^{k-1}|\sqrt k\, c_m$.
Our integral without determinants is
\[
 Z_{n,s}^w=\sum_{k=1}^n C_k^2\!
   \sum_{|I|=|J|=k}w_{IJ}\,
   \mathbb E_{x,y,g}\int_{\mathbb R} W\,d\alpha .
\]

\begin{proposition}\label{prop:r4det}
For every deterministic $q\ge1$,
\[
 \mathbb E\left|\log(q+T_{t,r'} N^w)-\log(q+Z_{n,s}^w)\right|
 \le C\sqrt n\,\log(en/s)
\]
with an absolute constant $C$, uniformly in the weights, intervals and both correlations.
\end{proposition}

\begin{proof}
First take $|r'|<1$. The conditional area formula of Section~\ref{sec:joint},
applied to the fresh noises, gives $T_{t,r'}N^w$ by inserting a factor
$D$ under this integral. Indeed, given the original game, the two
active noise score vectors have covariance $s^2 I$ on each side
and cross covariance $s^2 r' x_I y_J^\top$. Conditional on the first
one, the second is independent standard noise at scale $s$ perpendicular
to $y$, with its remaining scalar component integrated by the displayed
substitution for $\beta$. This accounts for $1/(\sqrt k b)$.
The unused tests use disjoint cells, independent of these pins and
the active block.

Let $E,F$ be frames for the complements of the constant vectors on
$I,J$. In the following formulas the active blocks are understood.
Write $M_1=E^\top A^+V$, $M_2=F^\top(B^+)^\top U$.
Then $D$ is the conditional expectation of
$|\det M_1\det M_2|/c_m^2$ given the original game and the two
active score pins. It equals one at $m=0$.
Choose the first $m-1$ columns of $E$ perpendicular also to $x$, and
likewise for $F,y$. In each tangent separately the first $m-1$ rows
retain independent Gaussian noise at scale $s$. The last row is
independent of those rows given the pins and the original game. Its
conditional covariance on the first side is
\[
 s^2[1-(r')^2(1-a^2)]I_m\succeq (s^2/k) I_m ,
\]
and on the other side one uses $b$. Indeed the only regression of
$E^\top GV$ on the two pinned noise vectors is on
$V^\top H^\top x$, with coefficient $r' E^\top x$ of squared norm
$(r')^2(1-a^2)$. The second regression interchanges the sides.
No conditional independence between the two tangents is used.

For fixed directions, $\alpha,g$, sample the original game, then sample
the conditional tangent matrices as above. The first $m-1$ rows in
each marginal are now iid standard Gaussian. For an integer $p\ge1$
and $0\le l\le m$, let $V_{i,l}$ be the volume of the first $m-l$
rows of $M_i$ divided by $c_m/c_l$, with empty volume one.
For $l\ge1$ the law is a product of independent
$\chi_j/\mathbb E\chi_j$ for $l<j\le m$. Consequently
\begin{align*}
 \mathbb E V_{i,l}^{2p}&\le(en)^{C p^2} &&(l\ge1),\\
 \mathbb E V_{i,l}^{-2p}&\le(en)^{C p^2} &&(l\ge4p\ \text{or}\ l=m).
\end{align*}
For the first estimate use
$\mathbb E\chi_j^{2p}=\prod_{h=0}^{p-1}(j+2h)$ and
$j-1\le(\mathbb E\chi_j)^2\le j$, the lower bound following from
$\mathbb E\chi_j=(j-1)\mathbb E\chi_j^{-1}$ for $j>1$.
For the second use $\prod_{h=1}^p(j-2h)^{-1}$ for the negative moment.
In either case the log ratio per factor is at most $Cp^2/j$.

Let $\mathbb E_*$ denote expectation over the conditional tangents.
For any integer $h\ge1$ take $l=\min(m,4h)$. In each marginal complete
the last $l$ rows by Gram--Schmidt. Conditional on the preceding rows
and on the pins and game, each height stochastically dominates
$(s/\sqrt k)\chi_j$ in its remaining dimension $j$, since translating
an isotropic Gaussian decreases its mass in a centered ball.
Since $\mathbb E\log\chi_j\ge\log\mathbb E\chi_j-C$ uniformly
(by the inverse second moment for $j>2$), Jensen gives
\[
 \log D\ge \sum_{i=1}^2\mathbb E_*\log V_{i,l}
             -2l\log(C\sqrt k/s).
\]
Exponentiate after multiplying by $-h$ and use Jensen and
Cauchy--Schwarz. The negative moment estimate gives
$\mathbb E D^{-h}\le(en/s)^{C h^2}$.

For positive moments bound each determinant by the first $m-1$ row
volume times the last row norm. For $1\le h\le 8\lceil\sqrt n\rceil$,
the $L^{4h}$ norm of each last row norm is bounded by
$(en)^C(1+|\alpha|+|g|)$. In fact the regression on the
first side adds a vector of norm at most
$\sqrt k|\beta|+t\|B\|_{\rm F}$ to the projected original row,
and similarly on the other side. Use $\sqrt k b\ge1$ in the formula
for $\beta$, and the elementary Gaussian moment bounds on the original
entries and remaining noise. Thus Jensen and H\"older with four factors
give
\[
 \mathbb E D^h\le(en)^{C h^2}(1+|\alpha|+|g|)^{2h}.
\]

Finally $(\mathbb E W^2)^{1/2}\le(C/s)^{2k} e^{-k\alpha^2/4}$.
Keep the first active density and integrate its square over the
original Gaussian vector $(Ay)_I$, bounding the other factors by
their maxima. Take $p=\lceil\sqrt n\rceil$. By Cauchy--Schwarz
and the moment estimates, the expected integral with $W$ replaced by
$W(D^{p+1}+D^{-p})$ is at most $(en/s)^{C n}$ after summing all
labels. Here $C_k^2=k(\pi/2)^{k-1}$ and integrating the polynomial
in $|\alpha|,|g|$ costs at most $(en)^{C p}$. For
$u=C'\sqrt n\log(en/s)$ with sufficiently large $C'$,
the expected sum of discarded masses from $W$ and $WD$ on
$|\log D|>u$ is at most $e^{-n}$, by multiplying the last estimate
by $2e^{-pu}$. On the retained set the two integrals agree up to
factors $e^{\pm u}$. The floor bounds the additional absolute log
error by the discarded mass.

For $r'\to\pm1$ use a common Gaussian realization at fixed $n,s$.
The perturbed game has locally constant support decisions almost
surely at the endpoint by the marginal rank and slack tests.
Each candidate tie has zero probability of meeting a prescribed finite endpoint, since the active-row average is independent of the active contrasts in each marginal matrix. Conditional bounded convergence therefore applies to $T_{t,r'} N^w$.
At $r'=\pm1$ the substituted $\beta$ is affine in $\alpha$ with nonzero slope, so tie-cut boundaries have zero Lebesgue mass. The integral without determinants converges by its displayed formula,
dominated for each fixed original realization by a Gaussian tail in
$\alpha$ from the first active density. Fatou proves the bound at the
endpoints.
\end{proof}

For $r'=r$ in the interior and without tie restrictions, combining this result with Sections~\ref{sec:vcon} and~\ref{sec:vexp} gives
\[
 \lim_{s\downarrow0}\limsup_{n\to\infty}
 n^{-1}\mathbb E\left|\log(1+N^w)-\log(1+Z_{n,s}^w)\right|=0
\]
uniformly on compact interior correlation intervals and over support
marks. Indeed take $q=e^{\gamma n}$ first. The normalized means of
the exact and smoothed logs differ by a vanishing amount in this
order of limits. Their centered fluctuations divided by $n$ vanish
in $L^1$ by Theorem~\ref{th:vcon} and the fixed-$s$ Gaussian gradient
bound, respectively. Changing the floor costs at most $2\gamma$
in total, and $\gamma$ goes to zero last. At an endpoint the
proposition compares the two smoothed quantities only.

\section{A comparison at arbitrary integer multiples}\label{gl:section}
We compare $a_n(r)=\mathbb E L_n(r)$ to $a_{mn}(r)$ in one step,
uniformly in the multiplier $m$. The comparison leaves a signed
integral involving two independent samples from one random probability
measure. A one-sided estimate on that integral would suffice. We use
Proposition~\ref{prop:r4det} and the estimates of
Sections~\ref{sec:vcon} and~\ref{sec:vexp} without assuming any
particular value of the exponent.

\paragraph{Interpolation and the sign of the comparison.}
Recent work on nonconvex spin-glass interactions includes Ho \cite{ho} and Camilli, Contucci and Mingione \cite{ccm}. The dimension problem here also leads to a signed interpolation. The variables include directions of play and derivatives of the smoothed score probabilities. In \eqref{gl:J} their mixed terms survive the block average. Section~\ref{g5:sec} controls those terms through a conditional Poincar\'e inequality and states exactly where a small-noise extension would enter.

\subsection{Independent perturbations of the two payoffs}
Fix $|r|<1$. Write $t=\sqrt{1-s^2}$, $0<s<1$, and form
\[
 A^+=tA+sH,\qquad B^+=tB+sK,
\]
where $H,K$ are independent standard Gaussian matrices independent of
the original game. Write $N^+$ for its count and
$h_n(s)=n^{-1}\mathbb E\log\mathbb E[N^+\mid A,B]$.

\begin{lemma}\label{gl:noise}
Uniformly on compact subintervals of $(-1,1)$,
\[
 \lim_{s\downarrow0}\limsup_{n\to\infty}|h_n(s)-a_n(r)|=0.
\]
\end{lemma}
\begin{proof}
Let $C_p$ be the two by two correlation matrix with off-diagonal $p$.
The perturbed game has correlation $p=t^2r$. For a Gaussian sum
of independent signal and noise with fixed total covariance $C_p$ per
cell, the expected log conditional mean of a positive bounded count
is increasing in the noise covariance in positive semidefinite order.
Indeed split the larger noise into the smaller one and an independent
increment. Disclosing the increment as part of the signal decreases
the expected logarithm by conditional Jensen. Use this splitting
independently per cell.

For $v=s/\sqrt{1-|p|}<1$, the noise covariances satisfy
$0\preceq s^2 I\preceq v^2 C_p$. Thus $h_n(s)$ is at least $a_n(p)$
and at most the corresponding matched smoothing at $v$.
For the upper bound add $e^{\gamma n}$ to the count, $0<\gamma<1$.
Section~\ref{sec:vexp} bounds the normalized change of this floored mean
by $o_{v\downarrow0}(1)$ after the dimension limsup, uniformly in
$p$ on compact interior intervals. Its discarded small labels can be
restored at exponentially small log cost. The floor costs at most
$\gamma+n^{-1}\log2$ in the unsmoothed mean since $N_n\ge1$.
Apply Corollary~\ref{cor:vequi} and send $\gamma$ to zero.
\end{proof}

\subsection{The deterministic choice of support size and ties}\label{gl:choice}
Use a support cutoff $0<d<1/2$ and a tie cutoff $T=T(d)$ specified below.
For $\lceil dn\rceil\le k\le n$, select independently a uniform
$k$-subset $I_i$ of $[n]$ on each side $i=1,2$. On each support
select a uniform positive spherical vector $x_i$ of radius $\sqrt n$,
zero elsewhere. Denote this product probability by $\mu_{n,k}$.
For two real matrices $M_1,M_2$ and ties $u=(u_1,u_2)$ put
\begin{align*}
 z_i&=tM_i x_{3-i},\\
 \ell_1(u,z)&=\log\big[(2\pi s^2)^{-1/2}e^{-(u-z)^2/(2s^2)}\big],
 &\ell_0(u,z)&=\log\Phi((u-z)/s),\\
 H_u(x;M)&=\sum_{i=1}^2\sum_{a=1}^n
       \ell_{\mathbf1_{a\in I_i}}(u_i,z_{i,a}).
\end{align*}
Here $\Phi$ is the standard Gaussian distribution function. Every unused
strategy faces the score of the entire opposing vector.
Set $M=(A/\sqrt n,B^\top/\sqrt n)$ and define
\begin{align}
 c_{n,k}&=\binom nk^2 k(\pi/2)^{k-1},
 &W_{n,k,u}&=c_{n,k}\int e^{H_u(x;M)}\,d\mu_{n,k},\label{gl:Z}\\
 \mathfrak b_n&=\max\left\{0,\ \max_{k,\ u\in[-T,T]^2}
        n^{-1}\mathbb E\log W_{n,k,u}\right\}.\label{gl:b}
\end{align}
We write $\mathfrak b_n(s,d)$ when the cutoffs need to be explicit,
suppressing $r$ and $T$. Write
$h(p)=-p\log p-(1-p)\log(1-p)$ with continuous endpoint values.
Uniformly in $k$, Stirling's estimate gives
\begin{equation}\label{gl:stir}
 \log c_{n,k}=2nh(k/n)+k\log(\pi/2)+O(\log(2n)).
\end{equation}

\begin{proposition}\label{gl:pressure}
For each fixed $s,d$ and all sufficiently large $T=T(d)$,
\[
 \limsup_{n\to\infty}|h_n(s)-\mathfrak b_n|\le 2h(d).
\]
\end{proposition}
\begin{proof}
Adding a unit floor costs at most $\log 2$ before normalization.
The number of labels with $k<dn$ is bounded by $(n+1)e^{2nh(d)}$.
For $k\ge dn$ an active tie against a unit direction is bounded in
absolute value by the corresponding unscaled matrix operator norm
divided by $\sqrt{dn}$. Choose $T=C/\sqrt d$, with $C$ large enough
that either perturbed matrix norm exceeding $C\sqrt n$ has probability
at most $e^{-4n}$, by the Gaussian net bound. The expected lost
mass from the tie cutoff is then at most $4^ne^{-4n}$ and the unit
floor controls its log cost.

Proposition~\ref{prop:r4det}, with independent fresh payoffs, now gives
the normalized expected log of
\[
 1+\sum_{k\ge dn}\int_{[-T,T]^2} W_{n,k,u}\,du
\]
up to the preceding errors and $o(1)$. Indeed the scalar
substitution there is precisely integration of the remaining
independent Gaussian score density. The two spherical radii are
absorbed into $M$, and the support probabilities account for both
binomial coefficients.

Write $R=1+\|A\|_{\rm op}/\sqrt n+\|B\|_{\rm op}/\sqrt n$. The
normal tail inequalities give, for $|u|\le T$ and $j=0,1$,
\[
 |\ell_j(u,z)|\le C_{s,T}(1+z^2),\qquad
 |\partial_z\ell_j|+|\partial_u\ell_j|\le C_{s,T}(1+|z|).
\]
Thus $|\log W|\le C_{s,T}nR^2$ and the tie Lipschitz constant is
at most $C_{s,T}nR$. Replacing the integrated sum including the
floor by its largest term on a square tie grid of mesh at most
$1/n$ with $O_T(n^2)$ points, including a unit term, costs
$O_{s,T}(R+\log(2n))$ in log. For the lower comparison integrate a
square of side comparable to $1/n$ adjacent to a maximizing grid point.
For the upper comparison use nearest grid points and the volume.

On $R\le C'$ each grid logarithm is $O_{s,T,C'}(\sqrt n)$-Lipschitz
in independent standard Gaussian coordinates. This follows by the
score derivative bound and $\|x_i\|=\sqrt n$ on that convex set.
Extend with the same Lipschitz constant, for instance by composition
with Euclidean projection onto the set in those coordinates. For
large fixed $C'$ the expected maximum discrepancy from extension is
exponentially small by the bound on $|\log W|$ and Gaussian norm
tails. Gaussian concentration and the polynomial number of grid points
then exchange the maximum and expectation at cost
$O_{s,T}(\sqrt{n\log(2n)})$. Passing back to continuous ties in the
deterministic maximum uses the same Lipschitz estimate. This proves
the proposition.
\end{proof}

\subsection{Block interpolation, including the cross terms}
For $m\ge1$ put $D=mn$. Choose any maximizing $(k,u)$
in \eqref{gl:b} when $\mathfrak b_n>0$ and use $\mu_{n,k}^{\otimes m}$,
concatenating the blocks on each side. Each $I_i$ is now the union
of the chosen block supports. Keep $u$ fixed throughout.
For $0\le\lambda\le1$ take $D$ by $D$ Gaussian matrices with mutually
independent matched pairs
\[
 \big(M_{1,ab},M_{2,ba}\big)\sim
 N\!\left(0,\
 \left(\frac{1-\lambda}{n}\mathbf1_{j(a)=j(b)}
                     +\frac{\lambda}{D}\right) C_r\right),
\]
where $j(a)$ denotes the block of index $a$. In $H_u$ sum over
all $D$ sites per side. Put
\[
 P(\lambda)=\frac1D\mathbb E\log\left[c_{n,k}^m
       \int e^{H_u}\,d\mu_{n,k}^{\otimes m}\right].
\]
Given these matrices take two conditionally independent samples
labelled $1,2$ under the probability proportional to
$e^{H_u}d\mu_{n,k}^{\otimes m}$. Use brackets for this average.
For each sample put
$w_{i,a}=\partial_z\ell_{\mathbf1_{a\in I_i}}(u_i,z_{i,a})$.
Thus an active coordinate has $w=(u-z)/s^2$ and an unused one
has $w=-\phi((u-z)/s)/(s\Phi((u-z)/s))$, with $\phi$ the standard
normal density. Form block arrays with entries at block $j$ given by
\begin{align*}
 X_{i,j}&=n^{-1} x_{i,j}^{1}\cdot x_{i,j}^{2},
 &S_{i,j}&=n^{-1} w_{i,j}^{1}\cdot w_{i,j}^{2},\\
 U_{i,j}^{pq}&=n^{-1}w_{i,j}^{p}\cdot x_{i,j}^{q},
 &&p,q\in\{1,2\}.
\end{align*}
Here the second subscript in the block arrays denotes restriction
to all $n$ sites in the block. Define
$[F,G]_m=m^{-1}\sum_{j=1}^m F_jG_j-\bar F\bar G$ with bars denoting
block averages, and set
\begin{align}
 J_{n,m}(s,d)
 &=\frac{t^2}{2}\int_0^1\mathbb E\big\langle
       [S_1,X_2]_m+[X_1,S_2]_m \notag\\
 &\hspace{32mm}
 +2r\big([U_1^{12},U_2^{21}]_m-[U_1^{11},U_2^{11}]_m\big)
                          \big\rangle\,d\lambda .\label{gl:J}
\end{align}
If $\mathfrak b_n=0$, put $J_{n,m}=0$.

\begin{theorem}\label{gl:block}
For $\mathfrak b_n>0$, $P(1)-P(0)=J_{n,m}(s,d)$. For fixed $s,d,T$,
all sufficiently large $n$ and \emph{every} positive integer $m$,
\begin{equation}\label{gl:ineq}
 \mathfrak b_{mn}\ \ge\ \mathfrak b_n+J_{n,m}(s,d)-C_{s,d,T}\frac{\log(2n)}{n}.
\end{equation}
\end{theorem}
\begin{proof}
Assume $\mathfrak b_n>0$, since otherwise the inequality is automatic.
The diagonal endpoint factors, giving $P(0)=\mathfrak b_n$.
Write $D_{ab}=\mathbf1_{j(a)=j(b)}-1/m$. Covariance differentiation
of the Gaussian expectation gives the negative of
$1/(2nD)$ times the sum over $a,b$ of $D_{ab}$ times the expected
Hessian of the log integral contracted against $C_r$ at the two
matched entries. This follows directly by integration by parts for
$0<\lambda<1$. The score bounds above and the bounded second
derivatives of both $\ell$ functions justify differentiation and
endpoint integration at fixed sizes. For the unused term the latter
bound follows from the variance of a standard normal truncated above,
which lies in $[0,1]$.

The two first derivatives of $H_u$ at a cell, divided by $t$, are
$w_{1,a}x_{2,b}$ and $w_{2,b}x_{1,a}$. Its mixed derivative vanishes.
All pure second derivatives cancel after summation, since every block
has squared norm $n$ on either side and
$\sum_b D_{ab}x_{2,b}^2=\sum_a D_{ab}x_{1,a}^2=0$.
The same cancellation applies to squares of first derivatives in one
sample. The covariance in the Hessian of the log integral retains
the mixed product in the same sample and subtracts all products
between independent samples. In particular the mixed product
between samples factors at the two sites into
$w_{1,a}^1x_{1,a}^2$ and $x_{2,b}^1 w_{2,b}^2$.
Summation against $D_{ab}/(nD)$ and the overall minus sign give
exactly \eqref{gl:J}. The single-sample term with $U^{11}$ remains
even though the strategy norms are fixed.

At the full endpoint use support size $mk$ and ties $u$ in dimension
$D$. Restrict each support to have $k$ entries in each block.
This has probability $\binom nk^{2m}/\binom D{mk}^2$, which cancels
the corresponding binomial factors in \eqref{gl:Z}. The remaining
ratio $mk(\pi/2)^{mk-1}/[k(\pi/2)^{k-1}]^m$ has log bounded in
absolute value by $C m\log(2n)$.

Given these supports the full positive spherical law has independent
uniform positive block directions. Relative to radius $\sqrt n$
its block radii on each side are
$\rho_j=(mV_j/\sum_l V_l)^{1/2}$ for iid $\chi_k^2$ variables,
independent of those directions. Restrict all $2m$ variables to
$[k,k+1]$, an event of probability at least
$(c/\sqrt k)^{2m}$ by the chi-square density and Stirling.
Then $\max|\rho_j-1|\le C/k$ so the change in each concatenated
vector is at most $C\sqrt D/k$. At $\lambda=1$ the score derivative
bound and Cauchy--Schwarz bound the resulting change in $H_u$
uniformly by
\[
 C_{s,T}\frac Dk(1+\|M_1\|_{\rm op}^2+\|M_2\|_{\rm op}^2).
\]
The expected parenthesis is bounded independently of $D$.
The supports remain unchanged, including all unused tests.
Integration, taking logs, and division by $D$ now give
$\mathfrak b_D\ge P(1)-C_{s,d,T}\log(2n)/n$ as claimed.
\end{proof}

\subsection{How much of the signed integral is needed}
Write $v_-=\max(-v,0)$. For any fixed admissible $s,d,T=T(d)$ let
\[
 \Delta(s,d)=\limsup_{n\to\infty}\limsup_{m\to\infty}
           (J_{n,m}(s,d))_- ,
\]
for any fixed choice of the maximizing support size and ties in the definition of $J_{n,m}$.
\begin{corollary}\label{gl:osc}
The oscillation $\limsup_n a_n(r)-\liminf_n a_n(r)$ is at most
\[
 \Delta(s,d)+4h(d)+2\limsup_n |h_n(s)-a_n(r)|.
\]
In particular existence follows if $\Delta(s_j,d_j)\to0$ along
some $s_j,d_j\downarrow0$. This sign estimate is open.
\end{corollary}
\begin{proof}
For fixed $n$, Theorem~\ref{th:vexp} gives
$\liminf_m a_{mn}(r)=\liminf_l a_l(r)$, since
$0\le l-n\lfloor l/n\rfloor<n$ and the ratio of the two dimensions
tends to one. Apply \eqref{gl:ineq}, subtracting the two approximation
errors $|\mathfrak b_{mn}-a_{mn}|$ and $|\mathfrak b_n-a_n|$. Take the liminf over $m$
first and then the limsup on the right over $n$.
Proposition~\ref{gl:pressure} proves the assertion, and
Lemma~\ref{gl:noise} gives the stated sufficient condition.
\end{proof}

\subsection{A summable remainder for the exact expected logarithm}
The cutoff and smoothing errors in the block comparison also admit
a simultaneous choice. Here we use positivity from Theorem~\ref{th:growth},
in addition to the ingredients above.

\begin{theorem}\label{gl:quant}
On each compact interval $K\subset(-1,1)$ choose $d>0$ sufficiently
small, $T=C/\sqrt d$ as above and $s_n=n^{-1/10}$. Then for every
$M>0$, all large $n$, every integer $m\ge1$ and $r\in K$,
\[
 a_{mn}(r)\ \ge\ a_n(r)+J_{n,m}(s_n,d)
                 -C_{K,d,M}(\log n)^{-M}.
\]
\end{theorem}

\begin{proof}
Fix $n$ and apply the sandwich in Lemma~\ref{gl:noise} at dimensions
$l\ge n$ with the same $s=s_n$. The lower and upper comparisons
are with the mean at $p=t^2r$ and matched smoothing at $v=s/\sqrt{1-|p|}$.
Using \eqref{sc:smooth} with its exponential floor on the upper side
and Corollary~\ref{sc:mod} to compare $p$ and $r$ gives
$|h_l(s)-a_l(r)|\le C_{K,M}(\log n)^{-M}$
uniformly for $l\ge n$. Enlarge $K$ to contain zero if necessary.

Choose $\gamma>0$ so that $a_l(p)>3\gamma$ for all such $l,p$,
as in the proof of Theorem~\ref{sc:fracthm}. Then Theorem~\ref{th:vcon}
gives $\Pr(N^+<e^{2\gamma l})\le C_{K,A} l^{-A}$ for every $A>0$.
For $Y=\mathbb E[N^+\mid A,B]$,
\[
 \Pr(Y<e^{\gamma l})
 \le\Pr(N^+<e^{2\gamma l})+e^{-\gamma l}
\]
by conditional Markov. Choose $2h(d)<\gamma/2$. Removing the small
supports from $1+Y$ now costs $O_{K,A}(l^{-A})$ in normalized expected
log by the deterministic bound on their mass and the unit floor.

The remaining estimates of Proposition~\ref{gl:pressure} are uniform
at this smoothing scale. In its proof both the function and derivative
bounds on the two log likelihoods hold with $C_{s,T}\le C_T s^{-2}$
by the normal tail inequalities. Consequently the normalized grid and
concentration errors are $O_T(s^{-2}\sqrt{\log(2l)/l})$. The determinant
error is $O(l^{-1/2}\log(el/s))$ by Proposition~\ref{prop:r4det}.
These costs are bounded by $C_{K,d,M}(\log n)^{-M}$ for $l\ge n$.
The change of radii in Theorem~\ref{gl:block} uses the same first
derivative estimate, so the normalized cost in \eqref{gl:ineq}
is at most $C_{d,T}s^{-2}\log(2n)/n$. Apply that inequality with
$l=n,mn$ in the endpoint estimates to conclude.
\end{proof}

For example write $J_{n,m}^\circ=J_{n,m}(s_n,d)$ for large $n$ and set
it to zero at the finitely many smaller $n$. Two sufficient targets
now follow. The first is
$\limsup_n\limsup_m (J_{n,m}^\circ)_-=0$ by the fixed-$n$ floor
argument of Corollary~\ref{gl:osc}. The second uses just $m=2,3$ on
the walk of Theorem~\ref{sc:stop}. It suffices that
\[
 \sum_{k\ge0}\mathbb E\left[
 \left((1-p_k)J_{T_k,2}^\circ+p_k J_{T_k,3}^\circ\right)_-
 \right]<\infty .
\]
Indeed Theorem~\ref{gl:quant} bounds the positive part in
\eqref{sc:sum} by the corresponding negative part here plus a
summable $O((1+k)^{-2})$, since $T_k\ge2^k$. Both signed estimates
remain open.

\subsection{An obstruction to a pointwise sign argument}
Taking the sample average alone in \eqref{gl:J} cannot guarantee
the required sign. The following example uses the actual Gaussian
likelihood, including the unused tests. It works at every $|r|<1$
and every $0<s<1$.

Take $n=m=2$, $k=1$, arbitrary fixed ties and $0<\lambda<1$.
In each matrix choose every row constant across its four entries.
Then each score is fixed independently of the two supports, since
the sum of the opposite vector is $2\sqrt2$. Prescribe the four
values of $v=(u_i-z_i)/s$ on the two blocks as
\[
  (32,32)\mid(0,0)\quad\text{on side 1},\qquad
  (0,0)\mid(32,0)\quad\text{on side 2}.
\]
Indeed each entry in the row can be set to
$(u_i-sv)/(2\sqrt2\,t)$. The conditional samples factor over sides
and blocks. Within a block the active site is chosen with probabilities
proportional to $f(v)=\phi(v)/\Phi(v)$. Its scaled score derivative
$sw$ is $v$ when active and $-f(v)$ otherwise. Write
$c=f(0)<1$ and $q=f(32)/(c+f(32))\le e^{-512}<10^{-4}$.

Use $\delta F_i=\langle F_{i,1}-F_{i,2}\rangle$ for a first-block minus
second-block difference on a specified side. Independence between
sides turns four times the averaged bracket in \eqref{gl:J} into
the corresponding sum of products of $\delta$'s.
On side 1, $\delta X_1=0$ and
\[
 s^2\delta S_1=
 ((32-f(32))^2-c^2)/4>240,\qquad
 s|\delta U_1^{12}|\le 33/(2\sqrt2),\quad
 s|\delta U_1^{11}|=32/\sqrt2.
\]
On side 2,
$\delta X_2=1/2-(q^2+(1-q)^2)<-0.49$,
$s|\delta U_2^{11}|=32q/\sqrt2$, and
$s|\delta U_2^{21}|\le2/\sqrt2$.
For the last estimate, at each site of the second block the mean
of $sw$ lies in $[-1,1]$ since $32q<1$, and the independent
strategy has coordinate sum $\sqrt2$. Thus the mixed contribution
to the sum of products has absolute value at most
$(33+1024q)/s^2<34/s^2$ while the first product is below
$-117/s^2$. Interchanging the two blocks on side 1 reverses the
sign of the whole expression. Continuity and the full Gaussian
density give open events of positive probability for both signs.

This calculation concerns a fixed support size and ties. It does
not decide the disorder average, the choice of maximizer or the
asymptotic integral in Corollary~\ref{gl:osc}.

\subsection{A sufficient estimate using block fluctuations}
One can avoid testing the sign of each term in \eqref{gl:J}. For each
array $V$ in that formula write
\[
 D(V)^2=\int_0^1\mathbb E\langle [V,V]_m\rangle\,d\lambda .
\]
At any fixed $s,d,T$ the following estimate is uniform in the multiplier,
\[
 |J_{n,m}|\le\frac{t^2}{2}
 \left(D(S_1)D(X_2)+D(S_2)D(X_1)
 +2|r|\left[D(U_1^{12})D(U_2^{21})+D(U_1^{11})D(U_2^{11})\right]\right).
\]
This is Cauchy--Schwarz on the product of the block index, the two
samples, the matrices and the interpolation parameter. Moreover
$D(U_i^{pq})^2\le C_{s,T}$ uniformly in $m$, $n$ and $\lambda$. Indeed each block squared
overlap is at most its average squared score derivative. For bounded
ties the full average is bounded by a constant times
$1+\|M_i\|_{\rm op}^2$. For uniformity when $m$ is unbounded, use
the decomposition into a full Gaussian matrix and independent
diagonal blocks. On the block component bound the average squared
output by the \emph{average} of the squared operator norms of the
individual blocks, using the fixed squared input norm $n$ in each.
Both expectations are bounded by Gaussian nets.

Thus one possible route at fixed smoothing is vanishing of the two
products involving $D(S_i)$, together with vanishing of one factor
in each mixed product, in the successive limits of
Corollary~\ref{gl:osc}. No rate in $s$ is required on that route.
Symmetry of the blocks only equates their expected overlaps. It gives
no bound forcing the squared differences in $D$ to vanish.

\section{A signed comparison at positive smoothing}\label{g5:sec}

We now estimate the negative part of the signed integral
\eqref{gl:J}. We retain the independent perturbation, the pressure
$h_n(s)$ and the maximizing support size and ties of
Section~\ref{gl:section}, with $d,T$ fixed as there. For $0<s<1$,
$t=\sqrt{1-s^2}$ and $|r|<1$, set
\[
 \alpha=\frac{t^2(1+|r|)}{s^2},\qquad (v)_-=\max(0,-v).
\]
A direct comparison works for large noise. At smaller noise the same
argument yields a sufficient condition on a conditional Poincar\'e
constant, which may grow nearly as fast as $\sqrt n$.

\begin{theorem}\label{g5:th}
If $\alpha\le1$, then
\[
  \lim_{n\to\infty}\sup_{m\ge1}(J_{n,m}(s,d))_-=0 ,
  \qquad \lim_{n\to\infty}h_n(s)\ \text{exists}.
\]
($\alpha\le1$ means $s^2\ge(1+|r|)/(2+|r|)$, in particular $s^2\ge1/2$.)
For arbitrary fixed $0<s<1$ the first limit holds under
condition~\eqref{g5:pc} below. In particular, that condition along
$s_j,d_j\downarrow0$ would give convergence of $a_n(r)$ by Corollary~\ref{gl:osc}.
\end{theorem}

The proof of Theorem~\ref{g5:th} occupies the next six subsections.
Its plan follows Ho \cite[Sections~3--4]{ho}: a restriction to
balanced blocks of one common empirical type, centering of block
differences by an exchange of two blocks that fixes the configuration,
and a Brascamp--Lieb bound for the conditional law of the disorder
given a configuration. The field variables form a finite Gaussian
hierarchy as in Camilli, Contucci and Mingione
\cite[Appendix~A.3]{ccm}. Neither result applies verbatim. Here the
Hamiltonian is quadratic, not linear, in the underlying Gaussian game,
so the conditional law need not be log-concave, and the field
observables depend on the game. We give the argument in full to account
for both points, especially the single-sample cross term in
\eqref{gl:J}. No theorem of \cite{ho} or \cite{ccm} is used as a step.

\subsection{A restriction that costs little at the initial endpoint}\label{g5:restrict}

Put $D=mn$. Let $M_1,M_2$ be the score matrices, with
$M_2$ oriented to act on the first strategy. The pairs
$(M_{1,ab},M_{2,ba})$ are independent across cells with covariance
\[
 \left((1-\lambda)\mathbf1_{j(a)=j(b)}/n+\lambda/D\right)
 \begin{pmatrix}1&r\\r&1\end{pmatrix}
\]
where $j$ indexes the block. On each side and in each block the
support is uniform of size $k$ and $x_i$ is uniform on its positive
sphere of radius $\sqrt n$. Put $z_i=tM_i x_{3-i}$. Adjoin a slack
$a_{i,b}=0$ at each active site and integrate Lebesgue measure
$da_{i,b}$ on $[0,\infty)$ elsewhere. With $u_i$ the tie, use
\begin{equation}\label{g5:ham}
 H_0=-\frac1{2s^2}\sum_i\|u_i\mathbf1-a_i-z_i\|^2
          -D\log(2\pi s^2).
\end{equation}
Integrating $e^{H_0}$ in the slacks gives the likelihood of \eqref{gl:Z}.
Keep the factor $c_{n,k}^m$ throughout. The normalized expected
log integral $P(\lambda)$ satisfies $P(1)-P(0)=J_{n,m}$ when
the maximum in \eqref{gl:b} is positive. The other case is immediate.

Restrict each slack block to $\|a_{i,j}\|\le C_0\sqrt n$.
At $\lambda=0$ this costs $o(1)$ per site for sufficiently large fixed
$C_0=C_0(s,T)$. Indeed on a block with both operator norms bounded
by a large constant, the conditional unused slacks are independent
normals of variance $s^2$ and means $u_i-z_{i,b}$ truncated below
at zero. For nonpositive means they are stochastically dominated by
a half normal. For positive means their squared values are dominated
by $2(u_i-z_{i,b})^2+2s^2 Z^2$ for a standard normal $Z$, by the
upper tail of a normal conditioned above a nonpositive threshold.
Thus the loss in mass is exponentially small. On exceptional blocks
integrate just the unit slack cube for a lower bound. The absolute
log cost there is bounded by $Cn$ times one plus the two squared
operator norms, with exponentially small tail expectation after
division by $n$. At $\lambda=1$ the restriction decreases the integral,
which is the direction needed.

Round each positive strategy coordinate up and each free slack down
on mesh $n^{-1/8}$, then rescale the strategy block to radius
$\sqrt n$. Use the pushforward measure. The normalized expected log
error is $O(n^{-1/8})$ throughout. To see the uniformity in $m$, write
each matrix as a full Gaussian part plus a diagonal array of
independent Gaussian blocks with the appropriate square-root weights.
Let $R^2$ be one plus the sum over sides of the squared full
operator norms and the averages of the squared block operator norms,
all before these weights. It has bounded moments of every fixed
order uniformly in $n,m$. For inputs of block norm at most $b\sqrt n$
the output norms are at most $C b R\sqrt D$. Apply this first to the
inputs and then to the rounding errors, with $b=O(n^{-1/8})$
for the latter, in \eqref{g5:ham}.

On each side record the histogram of rounded active coordinates
before rescaling and of rounded unused slacks. There are at most
$\exp(Cn^{5/8}\log(2n))$ pairs of histograms since each site has
only one free coordinate. At dimension $n$ fix a deterministic pair
of positive mass maximizing the expected log of its contribution,
including its mass. This costs $o(1)$ per site. Indeed on a fixed
large operator norm ball every log contribution is
$C\sqrt n$-Lipschitz in the independent standard Gaussian entries,
as follows from \eqref{g5:ham} and the strategy norms. Extend by
projecting onto that convex ball in the input coordinates. The
error in each log relative to its deterministic log mass is bounded
by $CnR^2$ before extension and $Cn$ afterwards, so even the maximum
extension error has negligible expectation. Gaussian concentration
bounds the expected maximum centered extended log by
$C\sqrt{n\log(2\,\#\mathrm{types})}=o(n)$.
The log of the number of terms is also $o(n)$.

Use this same pair in every block. The resulting finite measure
$\mu$ is a constant times the uniform measure on a single orbit under
independent within-block permutations on each side. Write $P_*(\lambda)$
for the corresponding normalized expected log integral. Factorization
at zero and restriction at one yield
\begin{equation}\label{g5:one}
 J_{n,m}\ge P_*(1)-P_*(0)-o(1)
\end{equation}
uniformly in $m$. There is no assumption on the cost of forcing
balanced histograms at intermediate times.

\subsection{A finite hierarchy with score fields}

Write $g$ for the independent standard Gaussian coordinates generating
the game and $\tau$ for a rounded configuration. For fixed $\tau$ the
map $A_\tau:g\mapsto(z_1,z_2)$ has
$\|A_\tau\|^2_{\rm op}\le t^2(1+|r|)$. In fact the two marginal
covariances are $t^2 I$ by the fixed block norms, and the normalized
cross map is $r$ times a contraction by Cauchy--Schwarz on the cell
variances. Introduce the vector $p=p(g,\tau)$ consisting of
\[
 x_i,\qquad w_i=(u_i\mathbf1-a_i-z_i)/s^2,\qquad
 v_{i,j}=n^{-1/2}w_{i,j}\cdot x_{i,j}
      \quad (i=1,2,\ 1\le j\le m).
\]
It is affine in $g$, with $\|\partial_g p\|_{\rm op}\le C_s$ and
$\|p\|^2\le CDR^2$. The scalar $v$ fields will control the
single-sample quantities.

Let $L=D^2$, $0<\varepsilon<1$, $h=\varepsilon/L$ and
$b_l=(l-1)/L$ for $1\le l\le L$. For independent standard normal
vectors $Z_l$ of the dimension of $p$ set $Y_l=\sqrt h\sum_{a\le l}Z_a$.
Use the recursion
\begin{align*}
 F_L(g,y)&=\log\int\exp\{H_0(g,\tau)+y\cdot p(g,\tau)\}\,d\mu(\tau),\\
 F_{l-1}(g,y)&=b_l^{-1}\log\mathbb E_{Z_l}
              \exp\{b_l F_l(g,y+\sqrt h Z_l)\}
\end{align*}
with an ordinary expectation at $b_l=0$. Write $F_l$ without
arguments at $(g,Y_l)$. For $P_\varepsilon=D^{-1}\mathbb E_g F_0(g,0)$,
\begin{equation}\label{g5:cost}
 0\le P_\varepsilon-P_*\le C\varepsilon .
\end{equation}
Indeed Jensen gives the lower bound. Replacing all powers by one
gives an upper bound adding $\varepsilon\|p\|^2/2$ to $H_0$.

Sample $g$ from its original law and at step $l$ tilt the new
Gaussian by $\exp\{b_l(F_l-F_{l-1})\}$. Finally draw $\tau$ from
the terminal Gibbs law. Write $\mathbb E$ for this joint expectation.
Let $\mathcal F_l$ contain $g,Z_1,\ldots,Z_l$ and set
\[
 m_l=\nabla_y F_l=\mathbb E[p\mid\mathcal F_l],\qquad
 K_l=\nabla_y^2F_l,\qquad V_l=\operatorname{Cov}(p\mid\mathcal F_l).
\]
All derivatives below exist by Gaussian integration of a finite
sum with affine field dependence. At fixed dimensions derivatives
have polynomial growth by recursion, since the field Lipschitz
bound at fixed $g$ is $C\sqrt D R$ at every level and tilted
Gaussian increments therefore have polynomial moment bounds by
integration by parts.

For $l\ge1$ form two independent continuations given $\mathcal F_l$,
including their terminal samples, and denote this expectation by
$\mathbb E_l^{(2)}$. For block arrays use
$[V,W]_m=m^{-1}\sum_j V_jW_j-\bar V\bar W$.
Define $X_i=n^{-1}x_{i,j}^1\cdot x_{i,j}^2$,
$S_i=n^{-1}w_{i,j}^1\cdot w_{i,j}^2$ and
$U_i^{ab}=n^{-1}w_{i,j}^a\cdot x_{i,j}^b$ entrywise in $j$.
Then
\begin{align}
 P_\varepsilon'(\lambda)
 &=\frac{t^2}{2L}\sum_{l=1}^L\mathbb E_l^{(2)}\big\{
 [S_1,X_2]_m+[X_1,S_2]_m \notag\\
 &\hspace{27mm} +2r([U_1^{12},U_2^{21}]_m
              -[U_1^{11},U_2^{11}]_m)\big\}+O(\sqrt\varepsilon).
 \label{g5:der}
\end{align}
To verify it, differentiate twice in the matrix entries before
applying Gaussian covariance differentiation. For the terminal
exponent $H=H_0+Y_L\cdot p$, the expected Hessian of $F_0$ is
\[
 \mathbb E(\nabla^2 H+\nabla H\nabla H^\top)
   -L^{-1}\sum_{l=1}^L\mathbb E_l^{(2)}
               \nabla H^1(\nabla H^2)^\top .
\]
Indeed each recursion adds $b_l$ times a conditional covariance
of the next gradient, giving the displayed telescoping weights.
As in the proof of Theorem~\ref{gl:block}, the pure second derivatives and pure single-sample
squares cancel by the block norms. The score derivative is now
$w_{i,j}-s^{-2}(Y_{L,w_{i,j}}+Y_{L,v_{i,j}}x_{i,j}/\sqrt n)$.
The sum of expected squared corrections is $O(\varepsilon D)$.
In fact Gaussian integration by parts in the tilted step gives
$\mathbb E[Z_l\mid\mathcal F_{l-1}]=b_l\sqrt h\,m_{l-1}$
and $\mathbb E\|Z_l\|^2\le C D$ by
$\mathbb E\|m_l\|^2\le CD$ and Cauchy--Schwarz in the second moment
identity. Sum the centered increments by orthogonality and the
drifts by the triangle inequality to get
$\mathbb E\|Y_L\|^2\le C\varepsilon D$.
Since $|X_i|\le1$ and each $U$ is bounded by the corresponding
score norm divided by $\sqrt n$, Cauchy--Schwarz over blocks and
samples gives the stated error, with both mixed terms retained.

\subsection{Control of fluctuations inside one level}

Fix two distinct blocks and let $\Pi$ project onto their coordinates
in $p$, including the scalar fields. The following bound holds at
every fixed noise level, uniformly in $\lambda$ and $m\ge2$,
\begin{equation}\label{g5:trace}
  \frac1L\sum_{l=1}^L\mathbb E\operatorname{tr}(\Pi K_l^2)
       \le C n/\varepsilon,\qquad (l/L)V_l\preceq K_l\preceq V_l .
\end{equation}
For the matrix comparison, $K_L=V_L$ and the Hessian recursion
adds $b_{l+1}$ times the conditional covariance of $m_{l+1}$
to the conditional expectation of $K_{l+1}$. Apply total variance
backwards. For the trace bound, integration by parts in step $l+1$
conditional on $\mathcal F_l$ gives
\[
 \operatorname{Cov}(m_{l+1},Z_{l+1}\mid\mathcal F_l)=\sqrt h K_l,
 \qquad
 \operatorname{Cov}(Z_{l+1}\mid\mathcal F_l)=I+b_{l+1}h K_l.
\]
Linear regression therefore bounds the conditional covariance
of $m_{l+1}$ below by $h K_l^2(I+b_{l+1}hK_l)^{-1}$.
Since $\|K_l\|_{\rm op}\le CDR^2$, multiply by $1+ChDR^2$,
which is measurable at level zero, project and sum over $l<L$.
By martingale orthogonality given $g$ the resulting bound on
$h\sum_{l<L}\mathbb E\operatorname{tr}(\Pi K_l^2)$ is at most
\[
 \mathbb E(1+ChDR^2)\|\Pi p\|^2\le C n .
\]
Here $R$ is invariant under block permutations, so the expectation
is $2/m$ times the corresponding full norm expectation.
At level $L$, $\operatorname{tr}(K_L^2)\le C D^2R^4$ suffices
because $L=D^2$. This proves \eqref{g5:trace}.

\subsection{A conditional spectral gap criterion}

With $\zeta=(g,Z_1,\ldots,Z_L)$, the law of $\zeta$ given one
terminal configuration $\tau$ has density proportional to $e^{-V}$,
\begin{equation}\label{g5:pot}
 V=\tfrac12\|\zeta\|^2-H(g,Y_L,\tau)+L^{-1}\sum_{l=1}^L F_l(g,Y_l).
\end{equation}
This follows by multiplying the successive tilted densities and
the final Gibbs weight. By the single orbit, the optimal Poincar\'e
constant $C_P$ of this law is independent of $\tau$. Our sufficient
condition for fixed $s,d,T$ is that for every $\varepsilon$ in some sequence decreasing to zero the
selected types satisfy
\begin{equation}\label{g5:pc}
 c_n:=\sup_{m\ge2,\,0\le\lambda\le1} C_P=o(\sqrt n).
\end{equation}
Only sizes with $\mathfrak b_n>0$ need to be tested.

Write $B=I+L^{-1}\sum_l B_l$ with
\[
 B_l=\nabla_\zeta^2 F_l(g,Y_l)+C_s I .
\]
The constant $C_s$ can be chosen so $B_l\succeq0$ and
$B\preceq\nabla^2 V+C'_s I$. Indeed
$\nabla_g^2 H=-A_\tau^\top A_\tau/s^2$, and the only other
nonzero Hessian blocks of $H$ are the mixed game and field terms,
of norm $O_s(\sqrt\varepsilon)$ in $\zeta$ coordinates.
At each level, the Hessian in the already exposed coordinates
is an average of terminal Hessians plus positive semidefinite
covariances. In particular
\[
 \nabla_\zeta^2 F_l\succeq
       -(\alpha+C_s''\sqrt\varepsilon) I,\qquad
 \nabla^2 V\succeq(1-\alpha-2C_s''\sqrt\varepsilon)I .
\]
For $\alpha<1$ this proves \eqref{g5:pc} with bounded constants
for all sufficiently small $\varepsilon$, by Brascamp--Lieb.

We need a weighted form of the variance inequality. For the
conditional law $\nu$ in \eqref{g5:pot} and any smooth $f$ of
polynomial growth with derivatives of polynomial growth,
\begin{equation}\label{g5:bl}
 \operatorname{Var}_\nu f\le
 (1+C'_s C_P)\int\nabla f^\top B^{-1}\nabla f\,d\nu .
\end{equation}
To see it let $\mathcal L=\Delta-\nabla V\cdot\nabla$. For smooth
compactly supported $u$, two integrations by parts give
\[
 \int(\mathcal L u)^2\,d\nu=
 \int\big(\|\nabla^2 u\|_{\rm F}^2+
         \nabla u^\top\nabla^2 V\nabla u\big)\,d\nu.
\]
Also $\int|\nabla u|^2d\nu\le C_P\int(\mathcal L u)^2d\nu$ by
integration by parts, centering $u$ and using Poincar\'e. Thus
$\int\nabla u^\top B\nabla u\,d\nu\le
(1+C_s'C_P)\int(\mathcal L u)^2d\nu$. Apply weighted
Cauchy--Schwarz to $\int f\mathcal L u\,d\nu$. The range on these
tests is dense in centered $L^2(\nu)$. Indeed a vector orthogonal
to it is weakly harmonic for $\mathcal L$, hence smooth by local
elliptic regularity. Testing with itself times a squared cutoff
of radius $R_0$ and gradient bounded by $C/R_0$ makes its interior
gradient energy at most $C/R_0^2$ times its squared norm. It is
therefore constant. This proves \eqref{g5:bl}.

The same Hessian comparison in the variables $(\zeta,y')$ for
$F_l(g,Y_l+y')$, evaluated at $y'=0$, gives, on increasing $C_s$,
\begin{equation}\label{g5:joint}
  |a^\top(\partial_\zeta m_l)b|^2
  \le \big(a^\top(K_l+C_s I)a\big)(b^\top B_l b).
\end{equation}
Here the mixed $g,y'$ Hessian of the terminal exponent is bounded
independently of dimension by $\|\partial_g p\|_{\rm op}$. This is
why a fixed shift on the field Hessian is included.

We record the fourth moment bound
\begin{equation}\label{g5:four}
 \mathbb E\|\Pi p\|^4\le C n^2
\end{equation}
whenever $c_n\le n$. The conditional second moment given $\tau$ is
the same for every $\tau$, by transitivity and permutation invariance
of the projected norm. Thus it is at most $Cn$ by block symmetry and
the global second moment. With $\tau$ fixed, the squared projected
norm has gradient at most $C_s\|\Pi p\|$, so its conditional
variance is at most $C_s c_n n$. This proves \eqref{g5:four}.

\subsection{Differences across two blocks}

Let $\Delta_l$ be the first minus second block entry of any $X$ or
$U$ in \eqref{g5:der}. All pairs of distinct blocks have the same
law. Its conditional expectation $f_l$ given $\mathcal F_l$ is the
corresponding difference of products of the entries of $m_l$ divided
by $n$ and summed over a block, or, for $U^{11}$, the difference of
two scalar entries of $m_l$ divided by $\sqrt n$. We claim, for
$2/L\le\delta\le1/4$, that
\begin{equation}\label{g5:fluc}
 \frac1L\sum_l\mathbb E_l^{(2)}\Delta_l^2\le C
 \left(\delta+\frac{1+c_n}{\delta\sqrt{n\varepsilon}}\right)
 \qquad(c_n\le n).
\end{equation}

First bound the conditional variances. Levels $l<\delta L$ cost
$O(\delta)$ by the second moment bound and the fixed $x$ norms.
At larger levels, condition alternately on one of the independent
continuations and apply the variance inequality for a product
measure (or total variance and Jensen). Each linear coefficient in
the other continuation is supported on $\Pi$. Its conditional
expected squared norm is at most
$C(1+\mathbb E[\|\Pi p\|^2\mid\mathcal F_l]/n)/n$. This bound
also covers the scalar field for $U^{11}$. The restricted
covariance has operator norm at most
$\delta^{-1}\sqrt{\operatorname{tr}(\Pi K_l^2)}$ by
\eqref{g5:trace}. Cauchy--Schwarz using \eqref{g5:four} and
\eqref{g5:trace} gives an averaged variance at most
$C/(\delta\sqrt{n\varepsilon})$.

To handle $f_l$, partition the levels into consecutive intervals $I$
of length between $\delta L/2$ and $2\delta L$. Write
$\bar f_I=|I|^{-1}\sum_{l\in I} f_l$. These averages are centered
\emph{given $\tau$}. Indeed exchange the two blocks on both sides,
matching sites with identical rounded active or inactive values
on each side. The permutation fixes $\tau$ and preserves the law
\eqref{g5:pot}, including the field permutations. It takes each
$f_l$ to $-f_l$. Thus \eqref{g5:bl} controls the entire second
moment of $\bar f_I$.

Write $a_l=\nabla_{m_l} f_l$. It is supported on $\Pi$ and
$\|a_l\|^2\le C(1+\|\Pi m_l\|^2/n)/n$.
By \eqref{g5:joint} and Cauchy--Schwarz over $I$,
\[
 |b\cdot\nabla_\zeta \bar f_I|^2\le
 \frac{L}{|I|^2}(b^\top B b)
 \sum_{l\in I}a_l^\top (K_l+C_s I)a_l.
\]
Take $b=B^{-1}\nabla_\zeta\bar f_I$ and apply \eqref{g5:bl}.
Averaging with weights $|I|/L$, then using \eqref{g5:four},
conditional Jensen and \eqref{g5:trace} as for the variances, gives
\[
 \frac1L\sum_I |I|\mathbb E\bar f_I^2
      \le C\frac{1+c_n}{\delta\sqrt{n\varepsilon}}.
\]

For the cost of averaging let $q_l=\Pi m_l$. If $a\le l$,
expand products using the later $x$ and the earlier $w$ as
coefficients for the two differences. Since the $x$ block means
have norm at most $\sqrt n$,
\[
 |f_l-f_a|^2\le\frac Cn
       (1+\|q_a\|^2/n)\|q_l-q_a\|^2 .
\]
The $q_l$ form a martingale. The expected squared increment equals
the difference of the second moments. Moreover
\[
 2\mathbb E\|q_a\|^2\|q_l-q_a\|^2
       \le\mathbb E\|q_l\|^4-\mathbb E\|q_a\|^4
\]
by the tangent inequality for the square and conditional expectation.
Use the first level $a$ of each interval, bound the moment differences
by those across that interval and telescope, using \eqref{g5:four}.
The mean squared cost is $O(\delta)$, also for the best constant
$\bar f_I$ on each interval. This proves \eqref{g5:fluc}.

In \eqref{g5:der} each $S$ has bounded averaged second moment by
\eqref{g5:four}. Write the block covariances as half the average
products of pair differences. By Cauchy--Schwarz and
\eqref{g5:fluc}, uniformly over the multiplier,
\begin{equation}\label{g5:final}
 (J_{n,m})_-\le o(1)+C\left(\sqrt\varepsilon+
       \sqrt{\delta+\frac{1+c_n}{\delta\sqrt{n\varepsilon}}}\right).
\end{equation}
Here we used \eqref{g5:one} and \eqref{g5:cost} after integration.
For fixed $\varepsilon,\delta$, take $n$ to infinity under
\eqref{g5:pc}, then send $\delta$ and $\varepsilon$ to zero.
When $\alpha<1$ take $\delta=\varepsilon=n^{-1/8}$ instead.
The errors in \eqref{g5:one} are $O(n^{-1/8})$, so the resulting
bound is $O(n^{-1/16})$.
All estimates for $\alpha<1$ apply to any prescribed admissible $k,u$,
without maximization, to bound the negative part of $P(1)-P(0)$. The
resulting bound is uniform over $\lceil dn\rceil\le k\le n$ and
$u\in[-T,T]^2$, since every constant above depends only on $s,d,T$.
This difference is Lipschitz in $s$ on compact intervals of $(0,1)$,
uniformly in $n$, $m$, $k$ and $u$, by the likelihood derivative bounds
of Section~\ref{gl:choice} and the averaged operator norm estimate,
keeping $k,u$ fixed. Now let $\alpha=1$ at $s$ and take $s<s'<1$, so
that $\alpha<1$ at $s'$. Apply the bound at $s'$ with the maximizing
$k,u$ of dimension $n$ at $s$. Letting $n\to\infty$ first gives
$\limsup_n\sup_m(J_{n,m}(s,d))_-\le C|s'-s|$. Letting $s'\downarrow s$
includes $\alpha=1$.

\subsection{From the comparison to a limit}\label{g5:limit}

Fix $s$ with $\alpha\le1$. At $p_0=t^2r$ choose $\gamma>0$ with
$a_l(p_0)>3\gamma$ for all large $l$, by Theorem~\ref{th:growth}.
Theorem~\ref{th:vcon} gives
$\Pr\{N^+<e^{2\gamma l}\}=o(1)$ for the perturbed game.
Thus $Y=\mathbb E[N^+\mid A,B]$ satisfies
$\Pr\{Y<e^{\gamma l}\}=o(1)$ by conditional Markov.
For $d$ small enough that twice the binary entropy at $d$ is below
$\gamma/2$, the deterministic small-label bound then costs $o(1)$
in the normalized log with a unit floor. Proposition~\ref{gl:pressure} and
its proof now give $h_l(s)=\mathfrak b_l(s,d)+o(1)$. This works also at $d/2$ with a tie
cutoff at least as large. Jensen and positivity ensure the maxima
are positive for large $l$.

For fixed large $n$ write $l=D+j$, $D=mn$, $0\le j<n$. Theorem~\ref{gl:block} and the comparison just proved give
$\mathfrak b_D(s,d)\ge \mathfrak b_n(s,d)-e_n$ with $e_n\to0$ uniform in $m$.
In dimension $l$ keep the maximizing support size and ties of
dimension $D$, requiring all $j$ new sites on each side to be
inactive. This is admissible at cutoff $d/2$ for large $m$.
The support probabilities cancel the changes in the binomial
factors. The old likelihood is unchanged after rescaling the
spherical radii, since the scores use the matrices divided by
the radius. Given the old game and any old strategy pair, the
new unused scores have marginal law $N(0,t^2)$, independent of
the old game. Jensen under the old Gibbs law therefore charges
at most $C_{s,T}j$ in expected log, by the quadratic bound on
the log normal probability. Hence
\[
 \liminf_{l\to\infty} h_l(s)\ge \mathfrak b_n(s,d)-e_n .
\]
Taking the limsup over $n$ completes the proof of Theorem~\ref{g5:th}.\hfill$\square$

\subsection{What fails at small smoothing}

The lower Hessian bound for \eqref{g5:pot} can genuinely become
negative. At zero field strength the negative contribution from
the conditional average of the terminal Hessians has trace at
most $2Dt^2/s^2$, since each $A_\tau A_\tau^\top$ has diagonal
$t^2$. Thus at most $2Dt^2/s^2$ directions can have negative
curvature in the game coordinates, even though there are order
$D^2$ such coordinates. This count alone does not give \eqref{g5:pc}.

For a test within the balanced finite models, take $n$ even with
$\sqrt2\, n^{1/8}$ nonintegral and $k=n/2$. Use equal rounded
active coordinates, which after rescaling are $\sqrt2$, with
all rounded slacks zero and $u=0$. The type has positive mass
by a neighborhood of the equal vector and small slacks.
Choose $\tau'$ and $\tau$ with
complementary supports on each side in every block. Set
$\lambda=1$. Choose both score matrices to vanish on the columns
used by $\tau'$ and to have every other entry equal to $M>0$.
These matrices are realizable for $|r|<1$. As $M\to\infty$ the
zero-field Gibbs law concentrates on $\tau'$, with all other weights
exponentially small in $M^2$ at fixed size. Thus the Hessian of
the log integral tends to $-A_{\tau'}^\top A_{\tau'}/s^2$ since
the covariance of its gradients tends to zero.

In fact the off-diagonal covariance of the two scores at $\tau'$
equals $t^2r x'_1(x'_2)^\top/D$. For
$y=(x'_1,\operatorname{sgn}_+(r)x'_2)$, with sign $+1$ at zero,
$A_{\tau'}A_{\tau'}^\top y=t^2(1+|r|)y$. The unit direction
parallel to $A_{\tau'}^\top y$ is killed by $A_\tau$ since the
supports are disjoint. In this direction $\nabla^2 V$ tends to
$1-\alpha$ at $\varepsilon=0$. For $\alpha>1$ take finite large
$M$ and then sufficiently small positive $\varepsilon$, using
continuity of the finite recursion at zero at $Z_l=0$.
Negative curvature persists on an open set. This example concerns
a particular admissible type. It rules out a uniform convexity
argument over all types, leaving the spectral gap at the selected
types and the small-noise sign open.

\subsection{A strict extension by conditioning on row sums}\label{g5:ext}

One can reduce the curvature cost before applying the comparison.
This gives a range strictly beyond $\alpha=1$, though the argument
does not approach $s=0$.

\begin{proposition}\label{g5:center}
On any compact smoothing interval inside $(0,1)$ and for fixed
$d,T$, there exists $\beta=\beta(s_{\min},s_{\max},d,T)>0$
such that for $|r|<1$, $\lim_{n\to\infty}\sup_{m\ge1}(J_{n,m}(s,d))_-=0$ whenever
$\alpha(1-\beta^2)<1$. In particular $h_n(s)$ converges on an
open neighborhood of the high-noise threshold at each fixed
interior correlation.
\end{proposition}

\begin{proof}
Write $B=(1-\lambda)I+\lambda\mathbf1\mathbf1^\top/m$ and
$C_{ab}=B_{j(a)j(b)}/n$. Condition on the two vectors of row sums
$h_i=M_i\mathbf1$. Their marginal laws are standard Gaussian
and their cross covariance is $rC$. For configurations with the
same coordinate mean $\mu_i$ on every block of side $i$, put
$\xi_i=x_i-\mu_i\mathbf1$. The scores are conditionally
\[
 z_i=t\mu_{3-i}h_i+tr C(\xi_{3-i}\odot h_{3-i})+R_i(\xi_{3-i}),
\]
where $\odot$ denotes entrywise product. The residual maps $R_i$
are centered Gaussian, independent of $h$. Indeed
$tM_i\xi$ has zero covariance with $h_i$, and covariance
$trC\operatorname{diag}(\xi)$ with $h_{3-i}$. This latter map
kills all block-constant vectors, so no inverse correlation factor
is needed. Equivalently $R_i(\xi)=t M_i\xi-
tr C(\xi\odot M_{3-i}\mathbf1)$ in a fresh joint game.
Its linear map in standard Gaussian disorder has squared norm,
for the two outputs together at a fixed configuration, at most
$t^2(1+|r|)\max_i(1-\mu_i^2)$ by orthogonal projection and the
fixed centered norms. This is the improvement to the curvature bound.

We justify a deterministic replacement of $h$ before selecting
the histograms. At the initial endpoint discard strategies with a
mean less than $2\beta$ on either side of a block. For one side the
probability under the original spherical measure is at most
$(C\beta/\sqrt d)^k$. Indeed the corresponding sector of the
positive unit ball lies in the simplex of coordinate sum at most
$2\beta\sqrt n$ and contains the same fraction of the ball as of
the sphere. Compare the simplex volume to the volume of the
inscribed positive cube of side $1/\sqrt k$ and use
$k!\ge(k/e)^k$. On a fixed large operator norm ball all original
integrated likelihoods are between $e^{-An}$ and $e^{An}$,
uniformly on the compact interval. Choose $\beta$ so
$(C\beta/\sqrt d)^d<e^{-2A-1}$. Removal thus costs $o(1)$
in normalized expected log by the operator norm tails, using the
same quadratic likelihood bounds off the ball. Perform the slack
restriction and rounding above as well, so retained rounded means
are at least $\beta$ for large $n$. At the final endpoint only
restriction and a lower bound are needed.

In each block and side sort the row sums, permuting the sites
accordingly. Replace the sorted vector by a common deterministic
sorted template $h^*$ with $O(n^{1/8})$ distinct entries,
$\|h^*\|\le\sqrt n$ and expected squared error $o(n)$.
For instance use cell means of the normal quantile function on
$n$ equal intervals, clipped at $n^{1/16}$ and rounded towards
zero on mesh $n^{-1/16}$. To see the error, clip first at a fixed
level and use convergence of empirical quantiles at every interior
probability and bounded convergence. The tails in mean square are
uniformly small by Gaussian integrability. Cell means converge in
$L^2$ by approximation by continuous functions. This proves the
claim for each block regardless of the cross correlations.

The replacement costs $o(1)$ at either endpoint, even before common
means are imposed. For every fixed configuration the conditional
score mean as a linear function of all row sums has norm as an
operator at most $t\sqrt{(1+|r|)/(1-|r|)}$, by regression and the
least eigenvalue of the row-sum covariance. The independent residual
map is invariant in law under the sorting permutations, with its
inputs and outputs relabeled together. The score change is therefore
$o(\sqrt D)$ in root mean square uniformly over configurations,
including for the supremum, and \eqref{g5:ham} gives the claim.
The supremum of the old scores in norm has second moment $O(D)$
by the averaged operator bound. This comparison applies to the
restricted and rounded integral since the restrictions so far are
permutation invariant.

Now select the initial pair of histograms \emph{jointly} with the
template entries. There are at most $\exp(Cn^{3/4}\log(2n))$ choices.
The same concentration proof applies to the fresh Gaussian game.
For example in the residual representation above
$\|C(\xi\odot M_i\mathbf1)\|\le C'\sqrt D R$ by block
Cauchy--Schwarz and $\|B\|_{\rm op}=1$, and the template term
obeys the same bound. At the initial endpoint the blocks are
independent. Impose the selected histograms in every block, leaving
a single orbit under permutations preserving the template. All
comparisons at the two endpoints thus give \eqref{g5:one} for the
new restricted model. Its conditional mean score is independent of
$\lambda$ because the average of $\xi_i\odot h^*$ agrees in every
block. Exchange of blocks matching the template and the configuration
still preserves the conditional law in \eqref{g5:pot}.

Use the hierarchy with $\xi$ in place of $x$ in the fields and $v$,
and adjoin the scalar fields $n^{-1/2}\mathbf1^\top w_{i,j}$.
The earlier bounds on $\|p\|$ and $\|\partial_g p\|_{\rm op}$ still
hold. The curvature cost $\alpha$ is now at most
$\alpha(1-\beta^2)$, so \eqref{g5:fluc} applies, including to the
new scalar divided by $\sqrt n$ by the same linear estimate.

We check the change to \eqref{g5:der} explicitly. Put
$E_{aj}=\mathbf1_{j(a)=j}/\sqrt n$ and
$q_j=n^{-1}\xi_j^\top\xi'_j$ for two inputs on a given side.
For one output the residual covariance divided by $t^2$ is
\[
 \operatorname{diag}\big((Bq)_{j(a)}\big)_{a=1}^D
          -r^2 E B\operatorname{diag}(q)B E^\top .
\]
This follows by subtracting the covariance of the regressions.
For opposite outputs the original covariance with centered inputs
$r C_{ab}\xi_{1,a}\xi_{2,b}$ is unchanged after division by $t^2$,
since $C\operatorname{diag}(\xi_i) C=0$. Apply the same Gaussian
Hessian identity to the finite score array indexed by configurations.
The diagonal and opposite-output terms give exactly
\eqref{g5:der} with centered inputs, since each centered block
still has fixed squared norm and the additional scalar fields
contribute only $O(\sqrt\varepsilon)$ by the same norm estimate.

For the subtracted covariance, the derivative has rank at most $m$
and bounded operator norm, so contracting the direct second
derivative $-I/s^2$ costs $O(1/n)$ after normalization. For the
gradient products again replace the field-corrected derivatives by
$w$ at cost $O(\sqrt\varepsilon)$. Write
$e_j=n^{-1}\mathbf1^\top w_j$ and similarly $e'$ for the other
factor, which may be from the same sample. Up to bounded constants
the remaining normalized contractions are
\[
 m^{-1} e^\top B'\operatorname{diag}(q)B e',
 \qquad m^{-1}e^\top B\operatorname{diag}(q)B'e' .
\]
Here $|q_j|\le1$ and $B'$ is minus the projection off the constants.
Both terms tend to zero in averaged absolute value by
Cauchy--Schwarz, \eqref{g5:fluc} for the new scalar fields and
the bounded second moment of $\|e\|/\sqrt m$. This completes
the comparison with the same order of limits. To conclude for
$h_n(s)$ choose $d$ small as above uniformly near the threshold
using Theorem~\ref{th:growth} and Corollary~\ref{cor:vequi} (pointwise positivity, equicontinuity and a finite cover, as in the proof of Theorem~\ref{sc:fracthm}), and repeat the
extra-site argument of Section~\ref{g5:limit}.
\end{proof}

\subsection{The sparse test with exceptional interpolation parameters}
\label{g5:rare}

The uniformity in \eqref{g5:pc} can be relaxed. For a fixed $\lambda$
let $C_P(\lambda)$ denote the same constant at that parameter and the
current $m,\varepsilon$. Without \eqref{g5:pc},
$|P_\varepsilon'|\le C$ by \eqref{g5:der}, since $|X|\le1$ and
the averaged score second moment is bounded. Thus for every
$1\le K\le n$ we have
\begin{align*}
 (J_{n,m})_- \le C\bigg(
   n^{-1/8}+\sqrt\varepsilon+
   \sqrt{\delta+\frac{1+K}{\delta\sqrt{n\varepsilon}}}
   +\big|\{\lambda:C_P(\lambda)>K\}\big|\bigg)
\end{align*}
for the original uncentered construction. Here the last term is
Lebesgue measure. Apply \eqref{g5:fluc} on the complement only.
Measurability follows by taking the defining suprema of variance to
Dirichlet-energy ratios over a countable dense family of smooth
compactly supported tests.

In particular, fix $s$ and sufficiently small $d$. At just $m=2,3$
suppose some $0<\eta<1/2$ gives
\[
 \big|\{\lambda:C_P(\lambda)>n^{1/2-\eta}\}\big|
      =O((\log n)^{-2}),\qquad
      \varepsilon=n^{-\eta/2}.
\]
Then $h_n(s)$ converges. Indeed choose $\delta=n^{-\eta/2}$ to get
$(J_{n,m})_-=O((\log n)^{-2})$. At fixed $s$, the transfer
$h_n(s)=\mathfrak b_n(s,d)+O(n^{-1/2}\log(2n))$ follows from the explicit
errors in Proposition~\ref{gl:pressure}, since the low-count event of
Section~\ref{g5:limit}
has probability $O_A(n^{-A})$ by Theorem~\ref{th:vcon} for every fixed $A$. Hence
\[
 h_{mn}(s)\ge h_n(s)-C(\log n)^{-2}\qquad(m=2,3).
\]
The losses are summable on the walk of Theorem~\ref{sc:stop}. For its
interval-hitting argument the only other requirement is that near
a subsequential high or low an entire short one-sided log interval
remains close to that extreme. This holds since adding $j\le n$
unused sites to the optimizer in dimension $n$ as in
Section~\ref{g5:limit} gives
\[
 h_{n+j}(s)\ge h_n(s)-Cj/n-O(n^{-1/2}\log(2n))
\]
by using cutoff $d/2$ in the larger dimension. Use the inequality
forward from a high or backward to a low. This proves the assertion.
Even different exponents $\eta$ along a sequence $s\downarrow0$
would suffice for the exact means by Lemma~\ref{gl:noise}.

\section{Fractional powers and a threshold for the exact count}\label{f5:sec}

We return to the moment approximation of Theorem~\ref{sc:fracthm}
and extend its notation to powers above one. Write
\[
 b_n(\theta,r)=\frac1{n\theta}\log\mathbb E N_n(r)^\theta,
 \qquad f_n(\theta,r)=\theta b_n(\theta,r),\qquad 0<\theta\le3/2.
\]
For independent smoothing as in Section~\ref{gl:section}, write
$Y_n(s,r)=\mathbb E[N(tA+sG,tB+sH)\mid A,B]$,
$t=\sqrt{1-s^2}$, where $r$ is the signal correlation.
Thus the \emph{total} correlation is $t^2r$. Put
$B_n(\theta,s,r)=(n\theta)^{-1}\log\mathbb E Y_n(s,r)^\theta$.

\begin{theorem}\label{f5:main}
For fixed $0<s<1$, $|r|<1$, $0<\theta<1$, the sequence
$B_n(\theta,s,r)$ converges whenever
\begin{equation}\label{f5:cond}
 (1-\theta)(1+|r|)(1-s^2)<s^2.
\end{equation}
For the exact count at each fixed interior correlation $r$ and every
$M>0$,
\begin{equation}\label{f5:osc}
 \operatorname{osc}_n b_n(\theta,r)
 \le C_{r,M}(1-\theta)[\log(e+1/(1-\theta))]^{-M}
 \qquad(\theta\uparrow1).
\end{equation}
Here $\operatorname{osc}_n$ is the limsup minus the liminf.
\end{theorem}

An implication for the original game concerns the probability measure
$dP_n^\star=N_n\,dP/\mathbb E N_n$. Under this measure each game is
weighted by its number of exact equilibria.

\begin{corollary}\label{f5:threshold}
For $|r|<1$ there exists a number $c_\star(r)\in[0,\log4]$ such that
\[
 \begin{array}{ll}
 x<c_\star(r)&\displaystyle\Longrightarrow\
    \limsup_n n^{-1}\log P_n^\star(L_n\le x)<0,\\[2mm]
 x>c_\star(r)&\displaystyle\Longrightarrow\
    \lim_n n^{-1}\log P_n^\star(L_n\le x)=0.
 \end{array}
\]
In particular, for $x>c_\star(r)$ the games with $L_n\le x$ already
give the full exponent of the mean count.
\end{corollary}
\begin{proof}
Use $f_n(1,r)\to\beta(r)$ from Theorem~\ref{thm:annealed}. The secants
\[
 d_n(v)=\frac{f_n(1,r)-f_n(1-v,r)}{v}
       =-\frac1{nv}\log\mathbb E_{P_n^\star} e^{-nvL_n}
\]
increase as $v\downarrow0$ by convexity and belong to $[0,\log4]$.
By \eqref{f5:osc} the limits as $v\downarrow0$ of their dimension
limsup and liminf agree. Call the common value $c_\star(r)$.
For $x<c_\star(r)$ choose fixed $v$ with $\liminf_n d_n(v)>x$ and
apply Markov's inequality. If for $x>c_\star(r)$ a subsequence has
$P_n^\star(L_n\le x)\le e^{-cn}$, then on it
$e^{-nv d_n(v)}\le e^{-cn}+e^{-nvx}$. Every $v>0$ sufficiently
small would give $\limsup_n d_n(v)\ge x$, a contradiction.
\end{proof}

\subsection{A uniform smoothing bound under the power tilt}

We first sharpen the transfer of Section~\ref{sec:vexp}. Let
$N_s$ be the conditional mean under matched Gaussian smoothing of the
original game at correlation $r$. For each compact interior interval
$K$, every $M>0$ and sufficiently small $s>0$,
\begin{equation}\label{f5:smooth}
 \left|\frac1{n\theta}\log\mathbb E N_s^\theta-b_n(\theta,r)\right|
 \le C_{K,M}\left(|1-\theta|[\log(1/s)]^{-M}+n^{-M}\right)
\end{equation}
for $r\in K$, $e^{-100n}\le s$, $0<\theta\le3/2$ and all large $n$.
The factor $1-\theta$ matters in \eqref{f5:osc}.

\begin{proof}
Take the floor $q=e^{\gamma n}$, the support truncation and the
matched conditional mean $Q_s$ of Section~\ref{sec:vexp}, with $\gamma$
so small that $a_n(r)>4\gamma$ for large $n$ throughout $K$.
This uses Theorem~\ref{th:growth} and Corollary~\ref{cor:vequi} (pointwise positivity, equicontinuity and a finite cover, as in the proof of Theorem~\ref{sc:fracthm}).
Write $\mathbb E_\theta$ for expectation with the original game
tilted by $Q_s^\theta/\mathbb E Q_s^\theta$, retaining all previous
conditional laws given that game. The Gaussian generator gives
\[
 \frac{d}{d\log s}\frac1\theta\log\mathbb E Q_s^\theta
 =(1-\theta)\frac{s^2}{1-s^2}
 \mathbb E_\theta\|\nabla\log Q_s\|^2 .
\]
We verify that \eqref{eq:vfish} for this last Fisher term is unchanged,
uniformly in $\theta$. The following details use the row notation
of that proof.

The tilted density is at most $(1+4^n)^{3/2}$. The exceptional probabilities
for the original geometric data can be taken below $e^{-10n}$ by
the $e^{-30n}$ union bounds and Markov step in Section~\ref{sec:vexp}. Enlarge the norm
constants there as needed. Including both the tilt and the density
of the noise under $\pi$ costs at most $(1+4^n)^{5/2}$, so the
large-norm tails and the summed bound
$\sum_i\mathbb E_\theta\int b_y^2\,d\pi\le Cn$ still hold.
The reverse coupling $T=\zeta G+aW$ retains a fresh standard
normal $W$ independent of the game and sampled noise. Thus the
reverse bound on the mass of excluded tests is unchanged with every
expectation replaced by $\mathbb E_\theta$.

The conditional calculation in the residual row $Z$ needs separate
care. Fix good original data in the coarser observation of Section~\ref{sec:vexp},
let $M_0$ denote its near mass (called $M$ there), $u$ the near
parameter, and put $b=e^{-u}(q+M_0)$. In the following conditional
estimates $\mathbb E_Z$ is \emph{untilted}. The lower-tail bound \eqref{eq:vnearlow} gives $\Pr_Z(Q_s<b)\le C_J u^{-J}\le1/2$ for $u$ large.
Consequently
\[
 \mathbb E_Z Q_s^\theta\ge b^\theta/2,\qquad
 \Pr_\theta(Q_s<b\mid\text{coarser data})\le 2 C_J u^{-J}.
\]
For any nonnegative numerator $R_0$ and $j=1,2$ with $j\ge\theta$ this implies
\[
 \frac{\mathbb E_Z[\mathbf1_{Q_s\ge b} R_0 Q_s^{\theta-j}]}
      {\mathbb E_Z Q_s^\theta}\le 2 b^{-j}\mathbb E_Z R_0 .
\]
Use $j=1$ for the unnormalized near mass on $\omega\ge v$
and $j=2$ for $\|\beta\nabla_Z f\|^2$, where $f$ is the near
convolution in Section~\ref{sec:vexp}. The untilted bounds from the band estimate and \eqref{eq:vnearder} are respectively
$Ce^{-c_5v^2}M_0$ and $C(\beta^2+e^{-c'n})(q+M_0)^2$.
For $\theta\le1$ the first gives $Ce^{u-c_5v^2}$ with $u=\kappa v^2$.
For $1<\theta\le3/2$ use instead
\[
 \frac{\mathbb E_Z R_0 Q_s^{\theta-1}}{\mathbb E_Z Q_s^\theta}
 \le \frac{(\mathbb E_Z R_0^\theta)^{1/\theta}}
           {(\mathbb E_Z Q_s^\theta)^{1/\theta}}
 \le C e^{u-c_5v^2/3}.
\]
Indeed this near mass obeys $0\le R_0\le f$, since the near mass with $\omega\ge v$ is part of the unnormalized near mass $f$, and
$\mathbb E_Z f^2\le K_g(1)\le C(q+M_0)^2$ in the notation of Section~\ref{sec:vexp}.
The latter follows from the separated-pair density bound integrated
along the two tests and the exceptional contribution
$C e^{\gamma n/3}M_0+e^{-10n}$. Apply
$\mathbb E_Z R_0^\theta\le(\mathbb E_Z R_0)^{2-\theta}
(\mathbb E_Z R_0^2)^{\theta-1}$ and take $\kappa<c_5/6$.
The second gives $Ce^{2u}(\beta^2+e^{-c'n})$ with
$u=\kappa v_0^2$ and $v_0^2=\min(\log(1/s),n^{1/4})$.
These bounds recover the untilted estimates up to constants.
On failure the band mass is bounded by one, and the squared
contribution below $v_0$ by $C(1+v_0^2)$ using the row vector
bound there. The conditional failure estimate above therefore
permits the same dyadic summation and summation over the two
row systems. This proves
\[
 \frac{s^2}{1-s^2}\mathbb E_\theta\|\nabla\log Q_s\|^2
 \le C_{K,J} n[\min(\log(1/s),n^{1/4})]^{-J}.
\]
Integration as in the proof of Theorem~\ref{sc:fracthm} gives the asserted error for
the floored truncation. At $s=e^{-100n}$ use the exponentially
small expected absolute count error in Section~\ref{sec:vexp} and
$|x^\theta-y^\theta|\le\theta(2\cdot4^n)^{1/2}|x-y|$
for $1\le x,y\le2\cdot4^n$. The support comparison there fails with
probability at most $e^{-10n}$, enough for this extra factor.

Restoring small supports costs exponentially little relative to
the floor. To remove the floor let $U=N_n$ or $N_s$. Jensen gives
$\mathbb E U^\theta\ge e^{4\theta\gamma n}$ and
$\Pr(U<e^{2\gamma n})=O_{K,A}(n^{-A})$ for every $A$ by Theorem~\ref{th:vcon} and conditional Markov applied to the perturbed count.
Use
$(U+q)^\theta-U^\theta\le\theta (U+q)^\theta\log(1+q/U)$.
On the exceptional set the power is at most $3e^{2\theta\gamma n}$,
and off it the logarithm is at most $e^{-\gamma n}$. This gives
an arbitrarily small inverse power error after division by
$n\theta$ in the log moment. The sign of the change
is nonnegative for $\theta\le1$ and nonpositive for $\theta\ge1$
by conditional Jensen.
\end{proof}

\subsection{Two and three blocks under a positive power}

\begin{proof}[Proof of Theorem~\ref{f5:main}]
First fix $\theta,s,r$ in \eqref{f5:cond}. All constants in this
part may depend on them. We prove
\begin{equation}\label{f5:walk}
 B_{mn}(\theta,s,r)\ge B_n(\theta,s,r)-C n^{-1/16},
 \qquad m=2,3.
\end{equation}
Use a small fixed support cutoff $d$ and large fixed tie cutoff $T$.
At total correlation $t^2r$, the expected log of the count is at
least $c n$ for large $n$ by Theorem~\ref{th:growth}. Hence
$\mathbb E Y_n^\theta\ge e^{\theta cn}$. The omitted small supports
have deterministic count at most $(n+1)e^{2n h(d)}$, with $h$ binary
entropy and $2h(d)<c/2$. The larger supports omitted by the tie
cutoff have expected count at most $e^{-n}$ by the operator norm bound in the proof of Proposition~\ref{gl:pressure}. Subadditivity of the power and Jensen show that the retained
conditional mean $Y_n^0$ satisfies
$\mathbb E(Y_n^0)^\theta\ge(1-e^{-c'n})\mathbb E Y_n^\theta$.

For a nonnegative integral $Z$ in dimension $n$ use
$\mathcal P_n(Z)=(n\theta)^{-1}\log\mathbb E Z^\theta$.
In the notation of Section~\ref{gl:section}, we have
\begin{equation}\label{f5:grid}
 B_n=\max_{k\ge dn,\ |u_i|\le T}
       \mathcal P_n(W_{n,k,u})+O(n^{-1/2}\log(2n)).
\end{equation}
Indeed the proof of Proposition~\ref{prop:r4det} discards from the integrals
with and without determinants masses of expectation at most $e^{-n}$,
retaining a pointwise ratio between $e^{\pm C\sqrt n\log(2n)}$.
The discarded powers have expectation at most $e^{-\theta n}$.
The remaining sum and tie integral admit the mesh $1/n$ comparison in the proof of Proposition~\ref{gl:pressure}, with logarithmic error $O(\log(2n))$ on a fixed sufficiently
large operator norm ball. Each $W$ is bounded by $e^{C n}$ everywhere
by the maximum scalar density bound, so outside that ball even the
full sum and its grid maximum have exponentially small power
expectation. The power of the grid maximum has expectation between
the largest power expectation and the sum of the power expectations.
This proves \eqref{f5:grid}, including replacement by continuous ties
using the same derivative bound.

Use a maximizing pair and the restrictions leading to
\eqref{g5:one}. In dimension $D=mn$, replace expected log pressures
throughout by $\mathcal P_D$. Slack truncation at the initial endpoint
and rounding at both endpoints cost $O(n^{-1/8})$ or less.
For precision, divide any of the restricted integrals by its
deterministic total reference mass. Its normalized integral is
between $e^{-CDR^2}$ and $e^{CD}$, where $R$ is as in
Section~\ref{g5:restrict}. For $m=2,3$ the Gaussian net bound gives
$\Pr(R^2>v)\le C e^{-cDv}$ for all large $v$. Thus truncating at a
fixed sufficiently large $v$ costs exponentially little relative
to the power expectation. The same argument applies to untruncated
slacks after integration, using the bounds for $W$.
On the retained set use the pointwise comparison of that section.
Select the histogram pair maximizing its power expectation,
including its mass. The log cost per site is at most
$\log(\#\mathrm{types})/(n\theta)=O(n^{-3/8}\log(2n))$ by
subadditivity. The initial product still factors after taking
the power and expectation. At the full endpoint the block support
restriction and radius comparison in the proof of Theorem~\ref{gl:block} cost
$O(\log(2n)/n)$ on the same norm ball. This gives a lower bound
for the full pressure by the restricted one, as required.

For the finite hierarchy in Section~\ref{g5:sec} choose
\[
 b_l=\theta+(1-\theta)(l-1)/L,\qquad
 P_{\varepsilon,\theta}=\frac1{D\theta}\log\mathbb E_g e^{\theta F_0(g,0)} .
\]
Give $g$ the corresponding tilted law, then use the previous
conditional steps. The field error in \eqref{g5:cost} is still
$O(\varepsilon)$ up to exponentially small terms. Indeed the
increase of $F_0$ is between zero and $C\varepsilon DR^2$, so the
norm tail bound just used applies uniformly for small $\varepsilon$,
also giving bounded moments of $R$ of every fixed order under the
new law. The terminal Hessian identity for \eqref{g5:der} now has
pair weights $(1-\theta)/L$. The extra term
$\theta\nabla F_0\nabla F_0^\top$ from differentiating
$e^{\theta F_0}$ cancels the level-zero subtraction of weight
$b_1=\theta$. Thus in \eqref{g5:der} all two-sample terms acquire
$1-\theta$, while the $[U_1^{11},U_2^{11}]_m$ term keeps its original
coefficient. The derivative estimates continue to hold by the
tilted norm bounds.

In \eqref{g5:pot} replace the average of $F_l$ by $1-\theta$
times that average, by telescoping the density including the
$g$ tilt. Hence
\[
 \nabla^2 V \succeq (1-(1-\theta)\alpha-C_s\sqrt\varepsilon) I .
\]
This is uniformly positive for small $\varepsilon$ by
\eqref{f5:cond}. The matrix $B$ of \eqref{g5:bl} now satisfies
$(1-\theta)B\preceq\nabla^2V+C_s'I$. This suffices for the same
weighted variance bound with a constant depending on $\theta$.
Indeed ordinary Brascamp--Lieb applies and the displayed lower
curvature bound absorbs $C_s'I$. The conditional trace argument
\eqref{g5:trace} remains valid since
$b_{l+1}\ge l/L$ and $b_{l+1}\le1$. The orbit symmetry, conditional
martingale, and fourth moment bounds in \eqref{g5:four} are
unchanged, so \eqref{g5:fluc} holds with bounded $c_n$.
Taking $\delta=\varepsilon=n^{-1/8}$ in the estimate leading to
\eqref{g5:final}, the normalized restricted endpoint pressures
differ by $O(n^{-1/16})$. This proves \eqref{f5:walk}.

The sequence $B_n$ lies in $[0,\log4]$ and satisfies
$B_{n+1}\ge B_n-C/n$. To see this, in the enlarged game consider
only the retained labels of the smaller game surviving the two
new unused tests. Their conditional mean $V$ given all signals
obeys $0\le V\le Y_n^0$. Averaging over the new signal entries
conditionally on the old gives
$\mathbb E_{\rm new} V\ge\Phi(-T)^2 Y_n^0$ since each test faces
a fresh standard normal score against a unit direction and the
two sets of new cells are disjoint. Therefore
$\mathbb E_{\rm new} V^\theta\ge\Phi(-T)^2 (Y_n^0)^\theta$ by
$V^\theta\ge V(Y_n^0)^{\theta-1}$ when $Y_n^0>0$. This and the
retention estimate give the asserted drift bound.
Apply Theorem~\ref{sc:stop} to $B_n$ with tripling probabilities
$1/(k+2)$. By \eqref{f5:walk} the positive conditional losses
are bounded along the walk by $C2^{-k/16}$ for large $k$.
This proves convergence under \eqref{f5:cond}.

Finally fix the desired total correlation $r$. Put
$s^2=2(1-\theta)$ and $r_0=r/(1-s^2)$ for $\theta$ sufficiently
near one, so $|r_0|<1$ and \eqref{f5:cond} holds at $r_0$.
The fresh covariance $s^2 I$ lies between zero and
$z^2 C_r$, where $C_r$ is the two by two correlation matrix and
$z=s/\sqrt{1-|r|}$. Splitting Gaussian noise as in Lemma~\ref{gl:noise}
and using conditional Jensen for the concave power gives
\[
 b_n(\theta,r)\le B_n(\theta,s,r_0)
 \le \frac1{n\theta}\log\mathbb E N_z^\theta .
\]
Use \eqref{f5:smooth} and convergence of the middle term to obtain
\eqref{f5:osc}.
\end{proof}

To recover $a_n$ via Theorem~\ref{sc:fracthm}, we need $\theta\downarrow0$. With the total
correlation fixed, \eqref{f5:cond} instead requires
$s^2>(1-\theta)(1+|r|)/(2-\theta)$, bounded away from zero on
that approach. Neither the threshold under $P_n^\star$ nor the
one-sided walk bound at fixed admissible smoothing supplies the
missing low-power comparison for the ordinary count.

\subsection{Convergence under equilibrium-count weighting}

The lower threshold in Corollary~\ref{f5:threshold} is also the
limit under the weighted game law.

\begin{theorem}\label{f5:weighted}
For each $-1<r<1$ and $\delta>0$, for all sufficiently large $n$,
\[
 P_n^\star(|L_n-c_\star(r)|>\delta)\le e^{-c_{r,\delta}n},\qquad
 \lim_n\partial_\theta f_n(1,r)=c_\star(r)>\beta(r).
\]
In particular $n^{-1}D_{\rm KL}(P_n^\star\Vert P)\to
c_\star(r)-\beta(r)>0$. At this point the ordinary law satisfies
\begin{align*}
 \lim_{\delta\downarrow0}\limsup_n n^{-1}\log
 P(|L_n-c_\star(r)|\le\delta)
 &=\lim_{\delta\downarrow0}\liminf_n n^{-1}\log
 P(|L_n-c_\star(r)|\le\delta)\\
 &=\beta(r)-c_\star(r).
\end{align*}
\end{theorem}

\begin{proof}
Use matched smoothing. On the joint law of a standard input array
$G$ and its correlated copy $X=\sqrt{1-s^2}G+sH$ with independent
standard $H$, tilt by $N_n(X)/\mathbb E N_n$, writing $\mathbb P^\star$
for the joint tilted probability. The correlation within each
payoff pair is $r$ throughout. Put
$L_s=n^{-1}\log N_s(G)$, where $N_s$ is the ordinary conditional
mean as in \eqref{f5:smooth}. Thus the tilted marginal of $G$
has density $N_s/\mathbb E N_n$.

\paragraph{Concentration at fixed smoothing.}
For fixed $s>0$ there exist deterministic $c_{n,s}\in[0,\log4]$
such that for every fixed $\delta>0$ and all large $n$,
\begin{equation}\label{f5:plantconc}
 \mathbb P^\star(|L_s-c_{n,s}|>\delta)\le e^{-c_{s,r,\delta}n}.
\end{equation}
We supply the details because conditioning a Gaussian game on one
equilibrium includes a Jacobian weight.

Under the weighted law choose one equilibrium uniformly. The resulting
joint law is the marked version of \eqref{eq:jointcount} divided by
$\mathbb E N_n$. Write $x,y$ for the positive unit strategies extended
by zero, $k$ for their support size, $t_1,t_2$ for the ties and
$a,b$ for their cosines with the positive constant vectors on the
supports. By the compact upper bound and unique maximizer in Theorems~\ref{thm:annealed} and~\ref{thm:anneal-symmetric},
\[
 (k/n,t_1,t_2,a,b)\to(p_*,t_*,t_*,a_*,a_*),
 \qquad 0<p_*<1,\qquad a_*>1/\sqrt2,
\]
with exponentially small probability outside any fixed neighborhood.
This follows by restricting the upper bound on the mean integral
to the closed complement and using the strict gap there.

After separate action permutations order both strategies by decreasing
coordinates. There are deterministic unit vectors $x_n^0,y_n^0$
of support $k_n^0$ with $k_n^0/n\to p_*$ such that
$\|x-x_n^0\|+\|y-y_n^0\|$ exceeds any fixed positive tolerance with
exponentially small probability. To verify it take the positive law
$\nu_*$ with density proportional to $\exp(hz-lz^2/2)$ on $z>0$
matching moments $(a_*,1)$ in Section~\ref{sec:direction}. Here $l>0$ by the
strict inequality above. The empirical law of $k$ independent samples
from $\nu_*$ is exponentially concentrated in quadratic Wasserstein
distance about $\nu_*$. Indeed clip at a large fixed cutoff, bound the
mean squared clipping error by exponential Markov using an exponential
moment of $z^2$, and apply finite-bin frequency concentration on the
clipped interval.

For a uniform positive spherical direction write its entries as
independent half normals divided by their Euclidean norm. Their root
mean square is independent of the direction and lies within $\eta$
of one with probability at least $1/2$ for large $k$. On this event
and $|a-a_*|\le\eta$, the half-normal product density relative to
$\nu_*^{\otimes k}$ is at most
$\exp\{-k I(a_*)+O(k\eta)\}$ by the direction dual formula.
The empirical law of the rescaled direction $\sqrt k\,x$ on its
support is within $\eta$ of the original empirical law in quadratic
Wasserstein distance. Thus a fixed empirical discrepancy on this
neighborhood costs an additional $e^{-c k}$ in the direction upper
bound after taking $\eta$ small. Apply the same argument to the
other direction. The remaining continuous score exponent varies
by $O(n\eta)$ in the joint neighborhood and the Jacobian bound
is polynomial after normalization, so the extra loss survives
division by the mean count. Including the zeros and scaling to
$\sqrt n\,x$ now gives limiting law
$(1-p_*)\delta_0+p_*\operatorname{Law}(Z/\sqrt{p_*})$ for $Z\sim\nu_*$.
Take deterministic ordered approximations to this law, for example
by normalizing a fixed typical sequence from $\nu_*$ on
$k_n^0=\lfloor p_* n\rfloor$ active sites. The quadratic transport
distance between equally weighted empirical laws on the line is the
root mean square distance of their sorted lists. This proves the
claimed Euclidean approximation.

For the moment omit the Jacobian weight conditional on these
parameters and directions. Let $D=D_{x,y}$ map the independent
standard input of the game to the joint scores $(Ay,B^\top x)$.
The matrix $DD^\top$ has diagonal blocks $I$ and cross block
$rxy^\top$, so its eigenvalues lie in $[1-|r|,1+|r|]$.
With $R_D=D^\top(DD^\top)^{-1}$, a conditional input has the form
\[
 X=R_D z+(I-R_D D)W ,
\]
where $W$ is independent standard normal, and $z$ has the ties
on the active sites and independent upper-truncated standard normals
on the others. In fact the cross covariance vanishes at each
inactive site. Draw an inactive score at tie $u$ by
$z=\Phi^{-1}(\Phi(u)\Phi(Z))$ with $Z$ standard normal. This map
is $1$-Lipschitz in either argument separately, since the derivatives
are ratios of inverse Mills functions $\phi/\Phi$ at $Z$ or $u$
to that at $z\le\min(Z,u)$, and $\phi/\Phi$ decreases.
The signal $G$ is then obtained from $X$ by the reverse Gaussian
coupling with an independent standard array.

The map $G\mapsto L_s$ is $C_s/\sqrt n$-Lipschitz by the Gaussian
score bound in the proof of Theorem~\ref{sc:fracthm}, using $1\le N_n\le4^n$.
Consequently the preceding generation by independent Gaussians
gives exponential concentration about its conditional expectation.
That expectation differs from the one at the deterministic reference
directions and ties $t_*,t_*$ by at most
\[
 C_{s,r}\left(\|x-x_n^0\|+\|y-y_n^0\|
       +\sum_i|t_i-t_*|+\sqrt{|k-k_n^0|/n}\right)
\]
on the retained compact neighborhood. Indeed couple all generating
Gaussians identically. The operator norm change of $D$ is bounded
by a constant times the sum of the direction errors, and the same
holds for $R_D$ and $R_D D$ by the uniform inverse bound. The
difference of the projections has rank at most $4n$, so its action
on $W$ costs at most $\sqrt{4n}$ times that operator bound in root
mean square. The score vectors have second moments $O(n)$ in squared
norm, and only $2|k-k_n^0|$ sites change active status. These facts
give the displayed estimate. The separate sorting permutations do
not affect $L_s$, by invariance of the fresh Gaussian noise.

Finally reinsert the Jacobian weight. Conditional on the directions
and ties in this neighborhood, its second moment divided by the
square of its mean is polynomial in $n$. For the denominator use
Lemma~\ref{lem:jacbounds}. For the numerator use the two marginal fourth moments
by Cauchy--Schwarz. In each marginal of the tangent representation of Section~\ref{sec:joint}
a rank-one shift affects only one row after rotation. Its fourth
norm moment is polynomial on the neighborhood. The other rows
span a volume with fourth moment
$\prod_{j=2}^{k-1}j(j+2)$ by Gram--Schmidt, at most a polynomial
times $((k-1)!)^2$. Hence Cauchy--Schwarz preserves exponential
smallness of the exceptional probabilities. This proves
\eqref{f5:plantconc} with $c_{n,s}$ the deterministic reference
expectation before weighting.

\paragraph{Removing the smoothing.}
For either sign and $0<|v|<1/2$ use
\[
 d_{n,s}(v)=-(nv)^{-1}\log\mathbb E^\star e^{-nvL_s},
 \qquad d_n(v)=-(nv)^{-1}\log\mathbb E^\star e^{-nvL_n(X)} .
\]
For fixed $s$, \eqref{f5:plantconc} and boundedness give
$\lim_{v\to0}\limsup_n|d_{n,s}(v)-c_{n,s}|=0$.
Indeed the exceptional mass times $e^{n|v|\log4}$ is exponentially
negligible compared to $e^{-n|v|\log4}$ for small enough fixed $|v|$.
The tilted marginal of $G$ uses $N_s$ and $\mathbb E N_s=\mathbb E N_n$,
so \eqref{f5:smooth} with $\theta=1-v$ gives
\[
 \limsup_n |d_n(v)-d_{n,s}(v)|
       \le C_{r,M}[\log(1/s)]^{-M}
\]
for every such fixed $v$. First take $v\downarrow0$ from the positive
side. Corollary~\ref{f5:threshold} gives
$\limsup_n|c_{n,s}-c_\star(r)|\le C_{r,M}[\log(1/s)]^{-M}$.
Returning to both signs and sending $s$ down to zero proves
\[
 \lim_{v\to0}\limsup_n |d_n(v)-c_\star(r)|=0 .
\]
Exponential Markov at one small fixed $v$ of each sign gives the two
tails. The derivative limit follows from boundedness and
$\partial_\theta f_n(1,r)=\mathbb E_{P_n^\star} L_n$.
The relative entropy identity follows by taking the expectation
of the log density. On the displayed $\delta$-neighborhood in the
theorem, the inverse density lies between
$\exp\{n(f_n(1,r)-c_\star(r)\pm\delta)\}$. Its weighted probability
tends to one. This proves the claimed exponent under $P$.

For strictness, Theorem~\ref{th:quality} gives
$\Pr(L_n>\beta(r)-c)\le e^{-c'n}$ for some $c,c'>0$.
The weighted probability of $L_n\le\beta(r)-c$ is exponentially
small by the mean formula. On $\beta(r)-c<L_n\le\beta(r)+c'/2$
the weight is at most $e^{n(c'/2+o(1))}$, again giving exponentially
small weighted probability. Thus $c_\star(r)\ge\beta(r)+c'/2$.
\end{proof}

\begin{corollary}\label{f5:cont}
The function $c_\star$ is continuous in the interior. The exponential
concentration and the derivative limit in Theorem~\ref{f5:weighted}
are locally uniform in $r$.
\end{corollary}
\begin{proof}
Take any $r_n\to r\in(-1,1)$. For fixed $\theta=1-v$, $v>0$
sufficiently small, use $s^2=2v$ as in Theorem~\ref{f5:main}.
The independently smoothed pressures in the middle of the noise
sandwich there differ by $o(1)$ at signal correlations
$r_n/(1-s^2)$ and $r/(1-s^2)$. Indeed use \eqref{f5:grid} with common
cutoffs, couple the two signals by the same independent Gaussian
inputs and restrict these inputs to a fixed large normalized operator
norm ball. The score-vector change is bounded by
$C\sqrt n|r_n-r|$ uniformly in the strategies, so the change of each
log likelihood is at most $C_s n|r_n-r|$. The omitted power
expectations are exponentially small as in \eqref{f5:grid}.
All comparisons here are uniform in a compact neighborhood by Theorem~\ref{th:growth} and Corollary~\ref{cor:vequi} (pointwise positivity, equicontinuity and a finite cover, as in the proof of Theorem~\ref{sc:fracthm}). Since $f_n(1,r_n)\to\beta(r)$
by Theorem~\ref{thm:annealed}, the uniform smoothing estimate shows
\[
 \limsup_n |d_n(v,r_n)-d_n(v,r)|
 \le C_{r,M}[\log(1/v)]^{-M},
\]
where the correlation argument is now explicit. Hence the positive
$v$ secants still approach $c_\star(r)$ in the same successive limits.

The fixed-smoothing concentration proof \eqref{f5:plantconc} holds
along this sequence with the reference directions and ties for $r$
and the regression at $r_n$. Indeed the compact upper bound of Theorem~\ref{thm:annealed} holds
along varying correlations. On the retained compact set all score
exponents converge uniformly to those at $r$, so the same fixed
discrepancy costs apply. The regression and Lipschitz bounds are
uniform as $|r_n|$ stays away from one. The two-sign argument now gives
exponential concentration about $c_\star(r)$ along the sequence.
Continuity follows by a diagonal choice of sufficiently large
dimensions for any sequence of fixed correlations tending to $r$,
using convergence of the weighted expectations at each fixed
correlation. Compactness and the sequential statement then give
local uniformity.
\end{proof}

\partheading{Part IV}{Gaussian projections and the local law near independence}
\section{A coupled scalar branch and its response}\label{sec:scalarbranch}

We construct a candidate by imposing two requirements. The predicted mean scores must agree with the projected game. The score density must also account for the dependence between the players' fluctuations about those means. Both conditions are visible at one action. This section proves existence, local uniqueness after normalization, and derivative bounds for the resulting scalar equations. Identifying their solution with an equilibrium count requires separate probabilistic arguments.

\subsection{Fields, responses and the cost of alignment}

Use two independent copies, one per side, of a centered Gaussian pair $(c,h)$ with covariance
\[
 \begin{pmatrix} q&r\eta\\r\eta&\mu\end{pmatrix}.
\]
Require $q,\mu,D,\lambda,\nu>0$, $0<p<1$, and positive definiteness. Set $\theta=r\chi$, $\phi=\tfrac12\log p$. With $\gamma_{u,D}$ the $N(u,D)$ density, normalize the following two-ray measure by its total mass $K$ to get $\pi$.
\begin{align*}
 &{\bf1}_{x>0}\exp(\phi-\lambda x^2/2+hx)\gamma_{c+\theta x,D}(\nu)\,dx\,\delta_\nu(dy)\\
 &\hspace{32mm}+\delta_0(dx){\bf1}_{y<\nu}\gamma_{c,D}(y)\,dy .
\end{align*}
Expectations with subscript $\pi$ condition on the fields. Write
\[
 m=\mathbb E_\pi x=\partial_h\log K,\quad
 g=\mathbb E_\pi y,\quad
 \psi=\partial_c\log K=(g-c-\theta m)/D,\quad P=\pi(x>0).
\]
The outer expectation $\mathbb E$ is over $(c,h)$. The proposed equations are
\begin{equation}\label{eq:coupledscalar}
\begin{aligned}
 q&=\mathbb E m^2,& \mu&=\mathbb E\psi^2,& \eta&=\mathbb E m\psi,& p&=\mathbb E P,\\
 D&=\mathbb E m_h,& -\lambda&=\mathbb E\psi_c,&
 \chi&=\mathbb E m_c=\mathbb E\psi_h,&0&=\mathbb E\psi.
\end{aligned}
\end{equation}
The two mixed derivatives agree pointwise. Indeed
\[
 m_h=\operatorname{Var}_\pi x,\quad
 Dm_c=\operatorname{Cov}_\pi(x,y-\theta x),\quad
 D^2\psi_c=\operatorname{Var}_\pi(y-\theta x)-D .
\]
Thus the standardized residual mixed moment is
\[
 \zeta=D^{-1}\mathbb E\operatorname{Cov}_\pi(x,y)=\chi+\theta=(1+r)\chi .
\]

To see why the shift occurs, consider two residual strategy vectors of squared length $nD$ in a fresh pair of scaled matrices with within-cell correlation $r$. If both centered scores have standardized inner product $\sqrt n\,\zeta$ with their respective unit strategy directions, their joint density correction per $n$ is $r\zeta^2/(1+r)+o(1)$. For different moments $\zeta_1,\zeta_2$ it is
\[
 \frac{r\zeta_1\zeta_2-r^2(\zeta_1^2+\zeta_2^2)/2}{1-r^2}+o(1).
\]
The derivative in either argument at equality is $\theta$. On the two rays the corresponding tilt has the correct mixed coefficient $\theta xy/D$ in $\log\gamma_{c+\theta x,D}(y)$. In particular, at a solution,
\begin{align}
 \mathcal S
 &=2\mathbb E\mathbb E_\pi
 \log\frac{\gamma_{g,D}(y)}{\pi(x,y)}
       +\frac{r\zeta^2}{1+r}+p(\log p-1)\notag\\
 &=2\mathbb E\log K+\lambda(q+D)-D\mu-2r\chi\eta-r\chi^2-p .
 \label{eq:scalarfunctional}
\end{align}
Here $\pi(x,y)$ is a density with respect to length on the rays. In fact the expected log ratio of the two Gaussian densities with centers $g$ and $c+\theta x$ is $D\mu/2+\theta^2/2-\theta\zeta$. Gaussian integration by parts gives $\mathbb E hm=\mu D+r\eta\chi$. This calculation identifies the scalar cost. Its use for a conditioned game requires handling the remaining projected directions.

The population projections for $M_{ij}$ and its transpose are
\[
 M_{ij}m_j=g_i=c_i+D\psi_i+\theta m_i,\qquad
 M_{ij}^{\mathsf T}\psi_i=h_j-\lambda m_j+\theta\psi_j .
\]
Their shared scalar agrees since $\mathbb E\psi g=\mathbb E m(h-\lambda m+\theta\psi)=-q\lambda+\mu D+2\theta\eta$. At fixed input vectors the same-side covariance of $M_{ij}m_j$ and $M_{ji}^{\mathsf T}\psi_j$ is $r(m_j^{\mathsf T}\psi_j/n)I$, explaining the covariance in the field law. Population compatibility alone does not impose exact empirical compatibility.

\begin{proposition}[Stationary value]\label{prop:scalarstationary}
At every solution of \eqref{eq:coupledscalar} the second line of \eqref{eq:scalarfunctional} is stationary in $q,\mu,\eta,D,\lambda,\chi,\nu,p$. On any smooth solution branch,
\[
 \mathcal S=2\mathbb E\log K,\qquad
 \frac{d\mathcal S}{dr}=\chi^2+2\chi\eta .
\]
\end{proposition}
\begin{proof}
Partial derivatives in $q,\mu,\eta$ of $2\mathbb E\log K$ are $\mathbb E\psi_c,\mathbb E m_h,2r\mathbb E m_c$ by Gaussian differentiation. For the remaining derivatives use
\[
 2K_D=K_{cc},\quad K_\nu=-K_c,\quad
 (\log K)_\lambda=-\tfrac12\mathbb E_\pi x^2,\quad
 (\log K)_p=P/(2p),\quad
 (\log K)_\theta=m\psi+m_c .
\]
These identities cancel the other derivatives. Only the explicit $r$ derivative survives along a branch. It equals $2\eta\chi+2\chi(\eta+\chi)-2\chi\eta-\chi^2$.
Integrating the derivative of $x$ times the active density over its positive ray gives
\begin{equation}\label{eq:scalareuler}
 \lambda(q+D)=p+\mathbb E hm+\theta(\eta+\chi)
              =p+\mu D+2r\chi\eta+r\chi^2 .
\end{equation}
This gives the claimed value. Differentiation is valid locally to each fixed order. Completing squares gives truncated normals with variance bounded above and away from zero and location at most linear in independent normal coordinates. Their fixed moments have polynomial bounds, by domination by a half-normal for negative locations and by twice the unrestricted absolute moments for nonnegative locations. Log normalizers grow at most quadratically by integration on a unit segment and the full Gaussian integral. Differentiating the normalized densities, in coordinates $x$ or $\nu-y$ on the free ray, only introduces products of polynomial moments.
\end{proof}

\subsection{Nonsingularity, response and curvature}

\begin{theorem}[Scalar response, computer assisted]\label{thm:scalarresponse}
Fix $D=1$. On an open interval about zero there is a smooth solution of \eqref{eq:coupledscalar}, locally unique near the solution selected by \cite[Lemma~4 and (10)]{gaussian}. Its value at zero is the functional in \cite[(6)]{gaussian}, with $0.27724911574<\mathcal S(0)<0.27724911592$ and $0.30350612381<p(0)<0.30350612384$. The derivatives satisfy
\[
 0.12867233720<\mathcal S'(0)<0.12867233721,\qquad
 -0.03725103756<p'(0)<-0.03725103740 .
\]
In addition,
\[
 -0.154937669<\mathcal S''(0)<-0.154937667 .
\]
Consequently on a possibly smaller open interval $\mathcal S$ is strictly increasing and strictly concave while $p$ is strictly decreasing. These enclosures concern the scalar branch. Their calculation does not use the typical-count theorem of \cite{gaussian}.
\end{theorem}

\begin{proof}
Use the root coordinates $(s,t,v)$ of \cite[(10)]{gaussian}, unrelated to a rotation or an overlap. Let $X,Y$ be independent standard normals and write
\begin{align*}
 &q=s^2,\quad \mu=\lambda t^2,\quad \nu=v,\quad
 W=1+s^2-t^2,\quad p=\lambda W-r(2\chi\eta+\chi^2),\\
 &c=-sY,\qquad h=\sqrt{\lambda t^2-(r\eta/s)^2}\,X-r\eta Y/s .
\end{align*}
Put $B=v+sY$, $L=\sqrt{\lambda+\theta^2}$, $A=(h+\theta B)/L$, $\omega=\sqrt p/L$ and $J(u)=\int_0^\infty e^{-z^2/2+uz}\,dz$. With $a=Lm$, $b=v-g$,
\[
 K_*=\omega J(A)+J(B),\quad K=\gamma_{0,1}(B)K_*,\quad
 (P,a,b)=\frac{(\omega J(A),\omega J'(A),J'(B))}{K_*}.
\]
In particular $\psi=B-b-\theta a/L$. Solve the six equations
\begin{equation}\label{eq:scalarreduced}
\begin{aligned}
 0&=\mathbb E a^2-L^2s^2,\quad
 0=\mathbb E\psi^2-\lambda t^2,\quad
 0=\mathbb E b-v+\theta\mathbb E m,\\
 0&=p-\mathbb E P,\qquad
 0=\chi-\mathbb E m_c,\qquad 0=\eta-\mathbb E m\psi .
\end{aligned}
\end{equation}
Conversely, at such a zero let $U=\mathbb E m_h$. The same active integration as in \eqref{eq:scalareuler} gives $\lambda(q+U)=p+\mu U+2r\eta\chi+r\chi^2$. Hence $U=1$ since $\lambda\ne\mu$ locally. Integration on the slack ray gives $\mathbb E_\pi[(v-y)(y-\theta x-c)]=-(1-P)$. On averaging, the left side is
\[
 -q\mathbb E\psi_c-r\eta\chi-(1+\mathbb E\psi_c+\mu)-\theta(\eta+\chi).
\]
It follows that $\mathbb E\psi_c=-\lambda$. Thus the reduced equations suffice.

At $r=0$, $A=tX$, $\omega=\sqrt W$. The fourth equation solves for $\lambda=\mathbb E P/W$ with derivative $W>0$ in $\lambda$. The first three, after this substitution, are exactly (10) of \cite{gaussian}, with no dependence on $\chi,\eta$. The last two solve for $\chi,\eta$ with identity derivative in those variables. The three-dimensional Jacobian $J_0$ after eliminating $\lambda$ has determinant in $(-0.006721,-0.006720)$; \texttt{response.cpp} prints this enclosure, and the check below certifies $\|I-CJ_0\|_\infty\le2\cdot10^{-6}$, which by itself gives invertibility. This proves invertibility of the full reduced Jacobian before applying the implicit function theorem. The covariance determinant is positive at zero. Positivity of the parameters, $0<p<1/2$, and all strict inequalities at the root persist locally.

For reproducibility we give the differentiated equations used by the certificate. All quantities below are at zero. Then
\[
 \chi=\mathbb E(ab)/\sqrt\lambda,\qquad
 \eta=\mathbb E[a(B-b)]/\sqrt\lambda,\qquad d=\chi^2+2\chi\eta .
\]
For $f=P,b,a^2,(b-B)^2,a,ab$ define
\[
 R_f=-\frac{d}{2p}\mathbb E f_{\log\omega}
   +\mathbb E\left[\frac{\chi v+(\chi s-\eta/s)Y}{\sqrt\lambda} f_A\right],
 \qquad \Lambda=(R_P+d)/W .
\]
This is the field change at fixed $(s,t,v)$ since the $\lambda$ derivatives of $A,\omega$ vanish at zero. The partial change of $\lambda$ required by the fourth equation is $\Lambda$. With a dot denoting the total derivative at zero,
\[
 J_0\begin{pmatrix}\dot s\\\dot t\\\dot v\end{pmatrix}=
 \begin{pmatrix}
 -R_{a^2}+s^2\Lambda\\
 -R_{(b-B)^2}+2\chi\eta+t^2\Lambda\\
 -R_b-\chi\mathbb E m
 \end{pmatrix},\qquad
 \dot p=R_P+\nabla_{s,t,v}\mathbb E P\cdot(\dot s,\dot t,\dot v).
\]
The explicit term in the middle row comes from differentiating $-\theta m$ inside $\psi$. This term would be lost by changing the field covariance alone.

For curvature, the identities
\[
 (1+r)\chi=\mathbb E(ab)/L,\qquad
 \eta=\frac{v\mathbb E m}{1+r}-(1+s^2)\chi
\]
hold along the branch. In fact $\operatorname{Cov}_\pi(x,y)=m(v-g)$ by the ray support, and $\mathbb E mc=s^2\chi+r\eta$ by integration by parts. Substitute these into $\mathbb E m\psi$ to obtain the second identity. Write $M=\mathbb E m$ and set
\[
 T_f=R_f+\nabla_{s,t,v}\mathbb E f\cdot(\dot s,\dot t,\dot v)
 \quad(f=a,ab),\qquad
 \dot\lambda=\frac{\dot p+d-2\lambda(s\dot s-t\dot t)}{W}.
\]
At zero $\dot L/L=\dot\lambda/(2\lambda)$, giving
\begin{align*}
 \dot M&=T_a/\sqrt\lambda-M\dot\lambda/(2\lambda),\\
 \dot\chi&=T_{ab}/\sqrt\lambda-\chi(1+\dot\lambda/(2\lambda)),\\
 \dot\eta&=(\dot v-v)M+v\dot M-(1+s^2)\dot\chi-2s\dot s\chi .
\end{align*}
Proposition~\ref{prop:scalarstationary} now gives
$\mathcal S''(0)=2(\chi+\eta)\dot\chi+2\chi\dot\eta$. This computation needs only first derivatives of the moment equations.

\paragraph{Interval check.}
The included \texttt{response.cpp} adapts \texttt{rs\_root.cpp} of \cite{gaussian}. It repeats the preconditioned contraction on the closed binary64 cube of radius $5\cdot10^{-13}$ at the nearest binary64 representation of
\[
 (.603777635988475,\ .4010521641293752,\ .9702941684202102).
\]
The interval bounds on the preconditioned residual and on $\|I-CJ_0\|_\infty$ are $4\cdot10^{-13}$ and $2\cdot10^{-6}$, respectively, with the fixed preconditioner $C$ in the program. These bounds give a strict contraction into the cube and imply that $C$ is invertible. Evaluation on the cube and interval Cramer's rule give the asserted derivative bounds, with
\[
 .37754066491<\chi<.37754066493,\qquad
 -.01836175246<\eta<-.01836175245 .
\]

The quadrature error account of \cite[\S4.2]{gaussian} extends as follows. The additional integrands are $ab,a(B-b)$ and $f_A,Yf_A$ for the first four functions above. For $f=a,ab$ also include the six integrands
\[
 f_{\log\omega},\quad X f_A,\quad Y f_B,\quad f_B,\quad f_A,\quad Y f_A .
\]
The active derivatives are
\[
 P_A=a(1-P),\qquad a_A=P+Aa-a^2,\qquad b_A=-ab .
\]
On the real line $J'(x)/J(x)\le1+\max(0,x)$, by monotonicity up to zero and the conditional normal mean thereafter. Hence on the parameter cube the real integrands, including the original ones, are bounded by $10^4(1+|X|+|Y|)^6$ before Gaussian weighting. The integral outside $[-12,12]^2$ is below $10^{-17}$ by the Gaussian tail recurrence
$I_j=12^{j-1}\gamma_{0,1}(12)+(j-1)I_{j-2}$ for $I_j=\int_{12}^\infty x^j\gamma_{0,1}(x)\,dx$, with $I_0\le\gamma_{0,1}(12)/12$.

Use $16$ by $32$ equal panels with order $64$ on each axis. Extending one variable at a time to the Bernstein ellipse of parameter $\rho=33/20$ gives $|X|,|Y|<13$, $|\Re A|\le5$, $|\Im A|\le.161$, $|\Re B|\le8.4$, $|\Im B|\le.12$. The bound $\Re J(x+iy)\ge J(x)-y^2J''(x)/2$ gives $\Re K_*\ge .4(\omega J(\Re A)+J(\Re B))$ since $J''=J+xJ'$ on the real axis. Thus $|P|,|1-P|\le2.5$, $|a|,|b|\le24$ and $|a_A|,|b_A|<800$. Including the Gaussian densities all the added integrands have modulus below $10^6$. The original first derivatives obey the same bound using
\[
 (P,b,a)_{\log\omega}=(P(1-P),-Pb,a(1-P)),\quad
 (P,b,a)_B=(-Pb,1-P+Bb-b^2,-ab).
\]
For example, the product rule bounds $|Y(ab)_B|$ by $13\cdot24\cdot(24^2+800)$ before Gaussian weighting. The squared moments and principal logarithm are bounded as well, using the positive real part and $e^{-3/2}/(1+|x|)\le J(x)\le\sqrt{2\pi}e^{x^2/2}$ for real $x$. Truncating the Chebyshev series at degree $127$ in each successive one-variable error estimate and using positivity and exactness of Gauss--Legendre integration bounds the total quadrature error by
$8\cdot24^2\cdot10^6\rho^{-127}/(\rho-1)<2\cdot10^{-18}$. Each integral receives an extra $10^{-14}$ interval allowance. The integer and rational check \texttt{gauss\_check.py} brackets the nodes and bounds their weights. Elementary functions use directed MPFR endpoints, with outward binary64 arithmetic under the assumptions of \cite[\S12]{gaussian}.
\end{proof}

\section{Transfer with correlated projections}\label{sec:corrtransfer}
This section gives a sufficient condition for the direction of transfer needed
in both bounds. We extend the degree and two-copy determinant argument of
\cite[Section 5]{gaussian}. In particular, the matrix derivative has additional
off-diagonal terms even though every single-score cross covariance has rank one.

\subsection{The law and the two stability conditions}\label{sec:projlaw}
Write $M_{12}=A/\sqrt n$, $M_{21}=B^\top/\sqrt n$. Thus
$\operatorname{Cov}((M_{12})_{kh},(M_{21})_{h'k'})=
r\,\mathbf 1_{k=k',h=h'}/n$. Use $i=1,2$, $j=3-i$ for sides, and
$p,q\in\{1,2\}$ for channels, with $\bar p=3-p$. Fix $0<\kappa\le1$.
For $|\ell|<1$ put
\[
 Q=\begin{pmatrix}1&\ell\\\ell&1\end{pmatrix},\qquad
 T=\begin{pmatrix}1&r\kappa\ell\\r\kappa\ell&1\end{pmatrix}.
\]
Take a smooth map $o(F)=(v,u)^\top$ of $F=(z,w)^\top\sim N(0,T)$,
of at most linear growth, with first derivatives of at most quadratic growth
and second derivatives of polynomial growth. Assume $\mathbb E oo^\top=Q$.
Use independent such field pairs across sites and sides. Brackets denote
empirical averages on one side. Let $N_i$ be upper triangular with positive
diagonal satisfying $N_i\langle oo^\top\rangle_i N_i^\top=Q$.
This is Gram--Schmidt starting with $U_i=u_i/\sqrt{\langle u^2\rangle_i}$.
Write the normalized outputs as $O_i=(V_i,U_i)$, an $n\times 2$ matrix
with rows $(N_io)^\top$. Let $H=N_i\partial_F o$ site by site, and put
\[
 \overline H_i=\langle H\rangle_i=\begin{pmatrix}a_i&f_i\\e_i&d_i\end{pmatrix}.
\]
These definitions apply on a set of probability tending to one. Elsewhere
define the auxiliary law arbitrarily.

Given the fields, draw the matrices by jointly conditioning the ordinary
correlated Gaussian pair and independent standard Gaussian vectors $g'_j$ on
\begin{align}
 M_{ij}U_j &= z_i+\kappa d_jV_i+r e_jU_i,\label{eq:ctproj}\\
 \kappa M_{ij}^\top V_i+\sqrt{1-\kappa^2}\,g'_j
 &= w_j+\kappa a_iU_j+r\kappa^2 f_i V_j.\nonumber
\end{align}
For $\kappa=1$ impose the second line only perpendicular to $U_j$.
Its omitted component is forced by the first line. This convention gives
an exact compatible Gaussian prescription. For $\kappa<1$ the second
observation has independent noise in every direction.

Here are quantitative tests. With $A_0=\mathbb E v_z^2$,
$D_0=\mathbb E u_w^2$, $B_0=\mathbb E\max(v_w^2,u_z^2)$, choose $b>0$ and put
\[
 \sigma=\tfrac12(b^2 A_0+b^{-2}D_0)+B_0,\quad
 L=b(A_0+B_0)+b^{-1}(D_0+B_0),\quad J_*=A_0+D_0+2B_0.
\]
The determinant test is
\begin{equation}\label{eq:ctstab}
 \lambda_{\max}
 \begin{pmatrix}\sigma & \sqrt{|r|/2}\,L\\
 \sqrt{|r|/2}\,L& |r|J_*\end{pmatrix}<1 .
\end{equation}
When $\sigma<1$ and the denominator is positive, this requires
$|r|<(1-\sigma)/((1-\sigma)J_*+L^2/2)$ at the map being tested.
Equality exhausts this particular bound.

For the second test use matrices of size eight, with coordinates ordered by
side, channel, and two orthonormal axes on that side. Axes are columns of
$E_i=O_i Q^{-1/2}/\sqrt n$. Let $q_a=Q^{1/2}\mathbf e_a$ for standard basis
vectors $\mathbf e_a$. For $0\le t\le1$ define
\[
 G=t^2\begin{pmatrix}r&\kappa\\\kappa&r\kappa^2\end{pmatrix},\qquad
 S=\operatorname{diag}(T\otimes I_2,T\otimes I_2).
\]
Let $C$ have diagonal side blocks $T\otimes I_2$ and off-side blocks
$C_{ip,jq}=G_{pq}q_{\bar q}q_{\bar p}^\top$.
For an optional variance $\varepsilon\ge0$ add
$\varepsilon t^2q_2q_2^\top$ in each $i2,i2$ block. Write
$C_*=S^{-1/2}CS^{-1/2}$. Let $\Sigma$ be the covariance of two independent
copies of the matrix
\[
 Q^{-1/2}\big(o F^\top-(\partial_F o)T\big)T^{-1/2}
\]
stacked columnwise. Require, initially with $\varepsilon=0$,
\begin{equation}\label{eq:ctdens}
 \det\{I-(\Sigma-I)(C_*-I)\}\ne0\qquad(0\le t\le1).
\end{equation}
This test is well defined even at a singular $C$.

\begin{theorem}[One-way transfer]\label{th:ct}
Let $-1<r<1$. Under \eqref{eq:ctstab} and \eqref{eq:ctdens}, a Borel property of the fields
and matrices having probability tending to one in \eqref{eq:ctproj}
holds for some fields with probability tending to one under the ordinary
matrix law. For events of the matrices alone this is contiguity of the
ordinary law to the auxiliary law.
\end{theorem}
The constants in the proof depend on a lower bound for $1-|r|$. At $r=\pm1$ the matrix $C$ is singular at $t=1$ for every
$\kappa$ and $\varepsilon$, since $M_{21}=\pm M_{12}^\top$ and the scalar $U_1^\top M_{12}U_2$ is observed without noise in channel one on
both sides. Section~\ref{sec:linendpoint} adds channel-one noise for that case.

\paragraph{The density test follows from the determinant test.}
In fact put $\sigma_0=\sqrt{A_0D_0}+B_0$. We show that at $\varepsilon=0$
\[
 \operatorname{spr}((\Sigma-I)(C_*-I))\le (1+|r|)\sigma_0,
\]
where $\operatorname{spr}$ denotes spectral radius. This suffices since
$J_*\ge2\sigma_0$ and
$L\ge2\sqrt{(A_0+B_0)(D_0+B_0)}\ge2\sigma_0$.
By the Rayleigh quotient on the nonnegative vector $(1,\sqrt{2|r|})$, the eigenvector of
$\left(\begin{smallmatrix}1&\sqrt{2|r|}\\\sqrt{2|r|}&2|r|\end{smallmatrix}\right)$ with eigenvalue $1+2|r|$,
the eigenvalue in \eqref{eq:ctstab} is at least $(1+2|r|)\sigma_0$, using also $\sigma\ge\sigma_0$.

Here is the matrix reduction. Use indices $ap$ for the output row and
field column. With $H^0=\partial_F o$, define
\[
 K_{ap,ds}=\mathbb E H^0_{as}H^0_{dp},\qquad
 J_{ap,ds}=G_{ps}\mathbf1_{a=\bar s}\mathbf1_{d=\bar p}.
\]
For a standard Gaussian vector $g$, the covariance of
$u_a g_p-\partial_p u_a$ and $u_d g_s-\partial_s u_d$ is
$\mathbf1_{p=s}\mathbb E u_a u_d+\mathbb E(\partial_s u_a)(\partial_p u_d)$
by two integrations by parts. Apply this with $g=T^{-1/2}F$,
$u=Q^{-1/2}o$. With $R=T^{1/2}\otimes Q^{-1/2}$ the single-side
block of $\Sigma-I$ is $RKR$, and the cross-side block of $C_*-I$
is $R^{-1}JR^{-1}$. Thus it suffices to bound the spectral radius of
$KJ$.

In $K$ one may replace $H^0_{ap}$ by $d_a d_p H^0_{ap}$ with
$d_1d_2=1$ and both positive. This multiplies $K$ on both sides
by the diagonal matrix of $d_a d_p$, whose same action on $J$ leaves
$J$ unchanged, hence preserves the spectrum of the product.
Choose $d_1$ to equalize the diagonal second moments at
$\sqrt{A_0 D_0}$, by a limit if either moment vanishes.
In the grouping $(11,22)$ and $(12,21)$ each diagonal block of the
resulting $K$ has operator norm at most $\sigma_0$ by the absolute row
sums. Each off-diagonal block has norm at most
$2\sqrt{B_0\sqrt{A_0D_0}}\le\sigma_0$ by Cauchy--Schwarz.
Now $J=WJ_0W$ with $W=\operatorname{diag}(I_2,\sqrt{|r|}I_2)$
and $\|J_0\|_{\rm op}\le1$. Moving the last $W$ to the front
preserves the characteristic polynomial, and
$\|WKW\|_{\rm op}\le(1+|r|)\sigma_0$ by the two block norms.
This establishes the claim.

At independence the first test is feasible exactly when
$\sqrt{A_0D_0}+B_0<1$. Both tests therefore hold in a nonzero neighborhood of any such map for
which $|\ell|<1$, by continuity in the displayed moments, uniformly in
$t,\kappa\in[0,1]$ at the independent map. This argument requires continuity
of the moments for a proposed family. It uses no continuation of the
global upper-bound certificate.

\subsection{Deformation and density}
Set $t=\sin s$ for $0\le s\le\pi/2$. In channel order define a random
linear map $W$ with blocks $W_{i1,j2}=t M_{ij}$,
$W_{i2,j1}=\kappa t M_{ji}^\top$, zero elsewhere, acting on the stacked
outputs. Set
\[
 \Gamma_i[p,\bar q]=G_{pq}\overline H_j[\bar p,q].
\]
Choose $\varepsilon=0$ for fixed $\kappa<1$ and a sufficiently small fixed
$\varepsilon>0$ for $\kappa=1$. Let $\eta_i\sim N(0,\varepsilon)$ independently.
At each site take independent Gaussian noise pairs $g_i$ of covariance $T$,
and independent standard normals $h_i$, all independent of the other
randomness. The field equations, with $F_i$ also denoting the stacked
fields on side $i$, are
\begin{equation}\label{eq:ctpath}
 F_i+\Gamma_i O_i=(WO)_i+\cos(s)g_i+
 t\sqrt{1-\kappa^2}\,\mathbf e_2 h_i+
 t\eta_i\mathbf e_2 U_i/\sqrt n .
\end{equation}
Here channel matrices act at each site on column vectors. At zero this is
a translation equation with unique solution $g$. At the other end it
implements \eqref{eq:ctproj}, with the two redundant observations
regularized when necessary. For fixed field arguments the right hand side
has covariance $S$ on the axes before the cross terms and scalar noises,
and covariance $C$ there after their inclusion. On the orthogonal
complements it has covariance $T$ in each site direction and no cross-side
covariance. Indeed same-side covariance from the matrices alone has
diagonal $t^2,\kappa^2t^2$ and off-diagonal $r\kappa t^2\ell$.
The opposite-side covariance is
$G_{pq}O_i[:,\bar q]O_j[:,\bar p]^\top/n$. For $t<1$ the external fields
give full rank. At $t=1$ the pair of matrices has full Gaussian support
for $|r|<1$ and their two observations per matrix have just one redundancy
each before adding noise. Thus $C$ is positive definite uniformly on the
chosen path, by compactness.

Write $\mathcal F$ for the left minus right side of \eqref{eq:ctpath}.
On each side define $\beta_i=O_iQ^{-1}\overline H_i$, so
$O_i^\top\beta_i/n=\overline H_i$. Use $\beta$ also for the stacked
axial coordinates of this vector and $F_{\rm ax}$ for those of $F$.
Then $\Gamma O=(C-S-\Delta)\beta$ in these coordinates, where
$\Delta$ denotes the added variance involving $\varepsilon$. Put
\begin{align*}
 D_{\rm exp}
 &=n\sum_{p,q}G_{pq}\overline H_1[\bar q,p]\overline H_2[\bar p,q]
    -\sqrt n\,t\sum_i\eta_i d_i,\\
 X&=n^{-1/2}(S^{-1/2}F_{\rm ax}-S^{1/2}\beta).
\end{align*}
If $\phi_T$ is the product field density, direct Gaussian completion gives
\begin{equation}\label{eq:ctid}
 \frac{p_{\mathcal F}(0)}{\phi_T(F)}
 \mathbb E[e^{D_{\rm exp}}\mid\mathcal F=0]
 =(\det C_*)^{-1/2}
 \exp\{n X^\top(I-C_*^{-1})X/2\}.
\end{equation}
Indeed the tilt of $\eta_i$ changes its mean to
$-\sqrt n\,\varepsilon t d_i$. Its normalization adds
$\beta^\top\Delta\beta/2$ to the first term of $D_{\rm exp}$,
giving $\beta^\top(C-S)\beta/2$. The required centered observation
is now $F_{\rm ax}+(C-S)\beta$. Expansion proves the identity.

The right hand side has a uniform $L^{1+\delta}(\phi_T)$ bound
on a fixed sufficiently small neighborhood of typical averages.
In fact on side $i$ the matrix of $X$ is
\[
 Q^{-1/2}N_i\langle o F^\top-(\partial_F o)T\rangle_i T^{-1/2}.
\]
With $N_i$ replaced by $I$ this is an average $\overline X$ of centered
variables with covariance $\Sigma$ (stacking both sides), with exponential
moments about zero. For sufficiently small $\varepsilon$, \eqref{eq:ctdens}
continues to hold by compactness. The determinant of
$I-\Sigma^{1/2}(I-C_*^{-1})\Sigma^{1/2}$ is the left hand determinant of
\eqref{eq:ctdens} divided by $\det C_*$. Hence this symmetric matrix is
positive definite by continuation from $t=0$. For some $a,\delta>0$ and
$N_i$ close to $I$,
\[
 (1+\delta) X^\top(I-C_*^{-1})X
 \le (1-\delta)\|(\Sigma+aI)^{-1/2}\overline X\|^2 .
\]
The probability that the norm on the right exceeds $x$ is bounded by
$C_0\exp(-(1-\delta/2)nx^2/2)$ for $0<x<x_0$ with fixed small $x_0$.
This follows by a fixed sufficiently fine sphere net and Chernoff's
bound, since the log moment generating function of each normalized unit
projection is at most $h^2/2+O(|h|^3)$ near zero, uniformly in the
projection. Integration up to $x_0$ yields the asserted bound.

\subsection{Absolute determinant through the last point}\label{sec:pfaffian}
Let $P$ project both channels of each side off both axes of that side.
Write $H$ for the block diagonal site derivative defined above. In this
subsection $W$ uses fresh matrices of the original joint law. Set
$\Gamma'_i=\Gamma_i-t\eta_i\mathbf e_2\mathbf e_2^\top/\sqrt n$.
Assume $|\eta_i|\le K$, $\|H\|_{\rm op}=O(n^{1/10})$ and
$\|(I-P)H\|_{\rm F}+\|H(I-P)\|_{\rm F}=O(1)$.
Assume that the side averages of $H_{11}^2,H_{22}^2,
\max(H_{12}^2,H_{21}^2)$ have common upper bounds obeying
\eqref{eq:ctstab} in place of $A_0,D_0,B_0$ with a fixed strict margin.

\begin{lemma}\label{lem:ctdet}
For deterministic rank at most $k_0$ perturbations $R$,
\[
 \left(\mathbb E\left|\det(I+\Gamma'H-PWPH+R)\right|^2\right)^{1/2}
 \le C_K(1+\|R\|_{\rm op})^{k_0} e^{D_{\rm exp}}.
\]
The estimate is uniform in the path parameter including $t=1$.
One additional row and column of polynomial norm with zero corner
costs at most an extra polynomial.
\end{lemma}
\begin{proof}
As $P$ commutes with $\Gamma'$, one may replace $\Gamma'H$ by
$P\Gamma'PH$ at a cost of boundedly many bounded dyads.
Treat all rank terms as sums of unit dyads times scalar coefficients.
The determinant is multi-affine in the coefficients. Cauchy extraction
on unit circles and the triangle inequality reduce the bound to unit
phases, restoring the displayed factor for the original $R$.
The bordered determinant is minus the coefficient of a further dyad.

Use two sets of anticommuting variables $\bar\theta,\theta$, one for the
matrix and one for its conjugate. The coefficient of all ordered pairs
$\bar\theta_k\theta_k$ in the exponential of the two bilinear forms is the
squared determinant modulus by permutation expansion.
Write $l=P\bar\theta$, $m=PH\theta$ in each copy. At each coordinate
(side, site, channel) group these into a four-vector in the order
$(l^1,m^1,l^2,m^2)$. For one pair of sites, one on each side, put
$\alpha=(t,\kappa t)$ and let $X_1,X_2$ be the two paired entries of
variance $1/n$. The random bilinear form, apart from a common minus sign,
is
\[
 \sum_{p,a} X_p
 \left(\alpha_p l_{1p}^a m_{2\bar p}^a
       -\alpha_{\bar p}m_{1p}^a l_{2\bar p}^a\right),
 \quad a\in\{1,2\}.
\]
Gaussian averaging exponentiates half its variance as a formal polynomial.
Each of the two diagonal covariance terms gives six products of local
quadratic sums, and the mixed covariance gives sixteen. In particular,
the forward times reverse terms in the same copy are
\[
 -\frac{G_{pq}}n D^a_{1,p\bar q}D^a_{2,q\bar p},
 \qquad D^a_{i,pd}=\sum_k l^a_{ipk}m^a_{idk}.
\]
The sign follows by moving the last generator to the second position
and interchanging the two remaining generators of side two. The terms
from $\Gamma$ exactly center these products at
$n\overline H_1[\bar q,p]$ and $n\overline H_2[\bar p,q]$ and extract
the first term of $D_{\rm exp}$ once per copy.

Decouple each product by a fresh standard complex Gaussian
$Z$ with density $e^{-|Z|^2}/\pi$ using
$\mathbb E\exp(ZU+\overline ZV)=\exp(UV)$, obtained by matching powers
of commuting even elements. Scalar constants in the centered products
are allowed by Gaussian integrability. For a diagonal covariance use
$b Z/\sqrt n$ on the channel-one quadratic sum, placing the signed
coefficient of magnitude at most one times
$b^{-1}\overline Z/\sqrt n$ on the channel-two sum. For a mixed
covariance use $\sqrt{|r|}Z/\sqrt n$ on side one and
$\sqrt{|r|}\overline Z/\sqrt n$ times the remaining signed coefficient
of magnitude at most one on side two. Let $x,y$ be the two six-vector
norms, in order $X_1,X_2$, and $z_0$ the sixteen-vector norm. Write
$c=\sqrt{|r|}z_0$.

The resulting skew coefficient matrix $B$ of these quadratic forms,
including the $\eta$ terms, is block local by site with four-dimensional
channel groups. For each location $h$ let $b_h$ be an upper bound on
the sum of the Frobenius norms of the blocks in row $h$.
The bounds in channel order can be taken as
\begin{align*}
 (b_{11},b_{12})&=\sqrt{2/n}\,(b x+c,b^{-1}y+c)+(0,2K/\sqrt n),\\
 (b_{21},b_{22})&=\sqrt{2/n}\,(b y+c,b^{-1}x+c)+(0,2K/\sqrt n).
\end{align*}
Indeed the six terms give distinct generator pairs at either end and
the sixteen mixed terms occupy the distinct entries of a cross-channel
block. Each fixed dyad is included as an extra location with the two
pairs of linear forms from its vectors and a bounded skew block.

For clarity let $J_0$ be the identity bilinear form in skew notation,
$Q_0$ the map from generators to all these locations, and
$\mathcal K=Q_0 J_0^{-1}Q_0^\top$. The top coefficient has modulus
$|\det(I+\mathcal K B)|^{1/2}$ by the Pfaffian formula (expand the
exponential by pairings, then use $\operatorname{Pf}(D)^2=\det D$).
Its log modulus is bounded above by
\begin{equation}\label{eq:ctpf}
 \tfrac12\operatorname{Re}\operatorname{tr}(\mathcal K B)
  +\tfrac14\sum_{h,k} b_h b_k\|\mathcal K_{hk}\|_{\rm op}^2 .
\end{equation}
Indeed $\log|\det(I+Z)|\le\operatorname{Re}\operatorname{tr}Z+
\|Z\|_{\rm F}^2/2$ by triangularization. Conjugate by blocks
$\sqrt{b_h}I_4$, using limits for zero weights. The necessary estimate
for this step, allowing the new off-diagonal blocks, is
\[
 \Big\|\sum_k\mathcal K_{hk}B_{kg}\Big\|_{\rm F}^2
 \le b_g\sum_k\|\mathcal K_{hk}\|_{\rm op}^2\|B_{kg}\|_{\rm F}.
\]
It follows from Cauchy--Schwarz and skew symmetry. Multiplying by
$b_h/b_g$ and summing proves \eqref{eq:ctpf}.

Only same-copy $lm$ terms contribute to the trace, and their multipliers
are $(PHP)_{d k,p k}$ within each site for $l_{pk}m_{dk}$. This sign
also follows by differentiating the top coefficient at the identity.
Replacing $PHP$ by $H$ costs $O_K((1+x+y+z_0)/\sqrt n)$, since its
difference has bounded rank and Frobenius norm and the coefficients
are constant across sites. Thus the trace cancels the scalar centerings
and supplies $-2\sqrt n\,t\sum_i\eta_i d_i$ plus bounded dyad terms.
For ordinary locations,
$\|\mathcal K_{hk}\|_{\rm op}=\max(|(PHP)_{hk}|,|(PHP)_{kh}|)$.
Replacement by $H$ in the quadratic bound costs
$O_K(n^{-1/2}(1+x^2+y^2+z_0^2))$ by Cauchy--Schwarz and
$\|H\|_{\rm F}=O(\sqrt n)$. A dyad row or column against ordinary
locations has squared norm $O(1+\|H\|_{\rm op}^2)$, so their combined
effect is bounded by $O_K(1)+o(1)(x^2+y^2+z_0^2)$.

Apart from linear and constant terms the remaining quadratic is bounded by
\begin{align*}
 &\tfrac12 A_0\{(bx+c)^2+(by+c)^2\}
  +\tfrac12 D_0\{(b^{-1}x+c)^2+(b^{-1}y+c)^2\}\\
 &\qquad + B_0\{(bx+c)(b^{-1}y+c)+(by+c)(b^{-1}x+c)\}
\end{align*}
using the stated common upper bounds for the three moments.
As $2xy\le x^2+y^2$ and $x+y\le\sqrt{2(x^2+y^2)}$, this is bounded by
the form in \eqref{eq:ctstab} on $(\sqrt{x^2+y^2},z_0)$.
The strict margin absorbs linear errors and makes the complex Gaussian
integral uniformly finite. Taking a square root proves the lemma.
\end{proof}

\subsection{Localization and direction of transfer}\label{sec:marked}
\begin{proof}[Proof of Theorem~\ref{th:ct}]
Use a bounded open set of fields where the empirical Gram matrices,
the averages controlling \eqref{eq:ctid}, and the derivative moments
controlling \eqref{eq:ctstab} lie in sufficiently small fixed neighborhoods
of their limits. To deal with $N_i$, constrain all the raw derivative
second moments as well as the raw maximum in $B_0$.
A smooth upper approximation of $\max(x,y)$ is
$(x+y+\sqrt{(x-y)^2+a^2})/2$ for sufficiently small $a>0$.
Also bound $\langle(1+z^2+w^2)^m\rangle_i$ above by a constant larger
than its expectation for a sufficiently large fixed integer $m$,
and every coordinate in modulus by $2n^{1/30}$. Randomize each
one-sided tolerance from its mean and each coordinate cutoff by a fresh
uniform factor in $[1,2]$ applied to a smallest tolerance (coordinate
cutoff $n^{1/30}$). On the largest closure all the preceding bounds
apply. In particular the norm assumptions of Lemma~\ref{lem:ctdet}
follow from the growth conditions and high moment bound. Under the field
law the probability of reaching any smallest tolerance decays faster than
any inverse power, by the Gaussian tail and the expansion of arbitrary
even centered moments of the empirical sums.

First mark the event that the two matrix norms are at most a constant $K$,
all external vector norms at most $K\sqrt n$ and $|\eta_i|\le K$.
Its failure probability has limsup tending to zero as $K\to\infty$ by
Gaussian tails and a sphere net. Given fixed field arguments, condition
on all matrix observations along both axes of each side, in both
directions, and on the external randomness. The orthogonal blocks are
independent of these observations and have precisely the law of $PWP$
with fresh joint matrices, since a simultaneous orthogonal change of
row and column bases preserves the paired covariance. The observations
determine $\mathcal F$ and $\partial_s\mathcal F$.

The field derivative has the matrix form of Lemma~\ref{lem:ctdet}.
To see this, differentiating the output normalization adds to $H$ a
bounded-rank operator with range in the axes. Its rows of coefficients
are gradients of empirical Gram entries or smooth functions of them
with norm $O(n^{-1/2})$ before multiplication by vectors of norm
$O(\sqrt n)$. The same bounds hold for the gradients of
$\overline H_i$ by the high empirical moment bound. The remaining
terms from $W-PWP$ have bounded rank, are determined by the observations,
and have at most polynomial norm on the mark. In applying the lemma one
retains the implied bounds on the observations and drops the cap on
unobserved blocks. The $s$ derivative has norm $O_K(\sqrt n)$.

For each boundary equation append the normalized deviation minus its
random radius to $\mathcal F$, adding $s$ as variable.
The expected number of such zeros in the largest closure on the mark is
bounded by the integral of the density at zero times the conditional
absolute bordered determinant. Indeed the noise derivative is onto by
the positive covariance and independent radius. On each chart solve
for an invertible block of noise coordinates and apply the area formula
to their map from the field and path variables. The Jacobian is the
ratio of the absolute parameter determinant to the absolute noise-block
determinant. A countable partition suffices, and critical values are
null by Sard's theorem. The same argument gives regular zeros at fixed
endpoints almost surely, avoiding the randomized boundaries there.
The last row is polynomially bounded. By Lemma~\ref{lem:ctdet} and
\eqref{eq:ctid} each integral is at most a polynomial times the integral
of the right side of \eqref{eq:ctid} against the product field law and
$ds$ where a smallest tolerance is reached. H\"older's inequality and
the local moment bound make this smaller than any inverse polynomial.
There are only $O(n)$ boundary equations. Thus, except on the failure
of the mark and an event of vanishing probability, the initial zero
is inside and no zero reaches the boundary anywhere on the path.
Homotopy invariance of Brouwer degree gives at least one terminal zero.

At $t=1$, conditional on $\mathcal F=0$, the matrix law is exactly
\eqref{eq:ctproj}: for $\kappa<1$ there is no scalar noise, while for
$\kappa=1$ the omitted equation merely fixes each $\eta_i$ from the
fields, since the first projection already determines its axial matrix
observation. Explicitly for $\kappa=1$,
\[
 \eta_j/\sqrt n=\langle U_j,w_j+a_i U_j+r f_i V_j\rangle
       -\langle V_i,z_i+d_j V_i+r e_j U_i\rangle ,
\]
where the brackets include division by $n$. To bound the norm of the finite rank terms at this point
one needs more than the polynomial bound above. For fixed $\kappa,\varepsilon$
the covariance of the observations in the field equations has inverse
of bounded norm. Gaussian regression of all matrix images of output axes
and their transposes, using input axes of length $\sqrt n$, gives
vectors with covariance of bounded operator norm. Their means are
linear combinations of the fields and the axes with bounded coefficients.
Indeed, in the two orthogonal complements regression uses the same
finite covariance matrix at every coordinate. On the axes the regression
has bounded coefficients applied to finitely many observations of size
$O(\sqrt n)$. This remains true under the scalar tilt in
\eqref{eq:ctid}. The empirical moment bounds thus give bounded norms
after applying $H^\top$ to any such mean divided by $\sqrt n$.
For the centered part the expected squared norm is
$O(\|H\|_{\rm F}^2/n)=O(1)$, with all higher moments bounded by
Gaussianity. This controls each dyad coming from $W-PWP$, including
those involving derivatives of the normalization. Terms with explicit
$\eta_i$ outside the exponential are bounded using the mark.

Let $p_{\rm bad}(F)$ denote the conditional probability of a bad event
in the auxiliary law. Use Lemma~\ref{lem:ctdet} first over the fresh
orthogonal blocks with Cauchy--Schwarz on the bad mark. Then integrate
the scalar exponential by \eqref{eq:ctid} and use Cauchy--Schwarz over
the remaining observations under the tilted conditional law, with the
bounded moments just proved. The tilted conditional marginal of the
matrices is unchanged in both cases above. The expected number of marked
bad terminal zeros is bounded by
\[
 C_K\int_{\text{largest set}}\phi_T(F)\,
 (\det C_*)^{-1/2}e^{n X^\top(I-C_*^{-1})X/2}
 p_{\rm bad}(F)^{1/2}\,dF=o(1)
\]
by H\"older's inequality. Letting $K\to\infty$ and projecting away the
extra noise variables gives the claimed direction. The projection of
a Borel event is measurable in the completed probability space.
\end{proof}

\paragraph{Uniformity and the order of limits.}
For the unperturbed law with $\kappa<1$ one fixes the approximation,
then lets $n\to\infty$. The determinant margin is uniform up to one.
The inverse covariance for $\varepsilon=0$ need not stay bounded as
$\kappa\uparrow1$. When a uniform version is desired one may keep
a fixed small $\varepsilon>0$ throughout, under common growth bounds,
a compact range of $|r|,|\ell|<1$ and uniform strict margins in the
two tests. In that version add $\eta_j U_j/\sqrt n$ on the left of
the second line of \eqref{eq:ctproj}, with independent
$\eta_j\sim N(0,\varepsilon)$, and $\varepsilon d_j U_j$ on its right,
imposing the full equation. This is exactly the tilted conditional law
in \eqref{eq:ctid} after recentering the scalar noise. The proof now
has uniformly bounded regression constants and applies also to sequences
of these perturbed laws, since the compactness bounds and all empirical
tail estimates are uniform. This convention changes the auxiliary law
for $\kappa<1$ and has no effect on the matrix law at $\kappa=1$.
For fixed $\kappa<1$ and $\varepsilon=0$ the same uniformity holds along sequences $r_n\to r_0$ with $|r_0|<1$, since $C$ stays
uniformly positive definite on a compact range of $r$; this is the form used in Corollary~\ref{cor:uniformfine}.
No uniformity up to $|r|=1$ is claimed here; the endpoint $r\to1$ is treated in Section~\ref{sec:linendpoint}.

\paragraph{Balancing the determinant bound.}
There is a sharper sufficient condition for Theorem~\ref{th:ct} given by
\begin{equation}\label{eq:ctbalanced}
 (1+|r|)\big(\sqrt{A_0D_0}+B_0\big)<1.
\end{equation}
The density test already follows by the spectral radius estimate above.
For the determinant first sharpen the block estimate in
Lemma~\ref{lem:ctdet}. Each of the sixteen mixed terms occurs once
in the $4\times4$ cross-channel block, with its negative transpose
in the opposite block. In the block row sum one uses only the first of
these two blocks. Its Frobenius norm is at most $\sqrt{|r|/n}\,z_0$.
Thus $c=\sqrt{|r|/2}\,z_0$ suffices throughout the quadratic estimate,
replacing $|r|$ by $|r|/2$ in the matrix of \eqref{eq:ctstab} only.
In other words, Lemma~\ref{lem:ctdet} holds with $c=\sqrt{|r|/2}\,z_0$. The failures of the original test in Proposition~\ref{prop:obstruction} and in the scan of Section~\ref{sec:limits} are partly due to the factor $\sqrt2$ in the form used there.
The density and shift formulas retain their original $r$.

Next let $D_c=\operatorname{diag}(d_1,d_2)$ act on both
sides with $d_1d_2=1$ and both entries positive. Conjugating the matrix
in Lemma~\ref{lem:ctdet} by $D_c^{-1}$ on the left and $D_c$ on the
right replaces $H$ by $D_c H D_c$ and $\Gamma'$ by
$D_c^{-1}\Gamma'D_c^{-1}$. Indeed $P$ commutes with $D_c$, and
$D_c^{-1}WD_c^{-1}=W$ since only opposite channels interact.
The new shift is exactly the one computed from the new derivative
matrix, as $d_{\bar p}d_q=1/(d_p d_{\bar q})$, with $\eta_i$ replaced
by $\eta_i/d_2^2$. Thus $D_{\rm exp}$ is unchanged. All fixed norm
and rank bounds are preserved up to constants. Balance the two diagonal
second moments by $d_1^4A_0=d_2^4D_0=\sqrt{A_0D_0}$ and set $b=1$
in the sharpened \eqref{eq:ctstab}. Its largest eigenvalue is exactly the left side
of \eqref{eq:ctbalanced}. By strictness the same choice works with
sufficiently small tolerances on the empirical moments. A vanishing
diagonal moment is handled by sufficiently close positive upper bounds.
The earlier Rayleigh lower bound with $|r|/2$ in place of $|r|$
applies to every such balancing, so equality exhausts this family of determinant estimates.
It need not signal a change of regime for the count.

\section{Signed transfer and a single projection}\label{sec:transfer}
The separate norm bounds of Section~\ref{sec:corrtransfer} discard some of the covariance information. Keeping both tangent blocks together gives a stronger sufficient test. A second construction removes the reverse observation altogether. It will provide both a lower and an upper comparison near zero sum.
\subsection{Matching the absolute determinant bound to the field density}\label{sec:signed}
We sharpen the estimate of Section~\ref{sec:corrtransfer}. We keep its normalization, regularity, Gram and rank hypotheses. Write $H=\partial_{(z,w)}(v,u)$ for the limiting site derivative on either side, with output indexing the row. Let $S$ interchange the two channels and put
\[
 R=\begin{pmatrix}1&r\\r&1\end{pmatrix},\qquad
 \mathcal L(X)=S(R\circ X)S,\qquad
 \alpha=\operatorname{diag}(1,\kappa),\qquad
 \bar\alpha=S\alpha S
\]
where $\circ$ is entrywise multiplication. Use $\operatorname{spr}$ for spectral radius.

\begin{theorem}[Signed transfer test]\label{th:signed}
For $|r|<1$ and any $0<\kappa\le1$ a sufficient condition for one-way transfer as in Theorem~\ref{th:ct} is
\begin{equation}\label{eq:signedoptimal}
 \operatorname{spr}(\mathcal B)<1,\qquad
 \mathcal B(X)=\mathbb E[H\alpha\mathcal L(X)\alpha H^\top]
 \quad (X\in M_2).
\end{equation}
The absolute determinant estimate of Lemma~\ref{lem:ctdet} holds uniformly including the last point, replacing its three empirical derivative bounds by sufficiently close approximation on each side to all moments $\mathbb E H_{ap}H_{dq}$. The test is open in these moments and in $(r,\kappa)$.

When $\kappa=1$ and $H=H^\top$ a.s., \eqref{eq:signedoptimal} is equivalent to the unperturbed density requirement of \eqref{eq:ctdens}, for either sign of $r$. This equivalence concerns the projection argument only.
\end{theorem}

\begin{proof}
We use both copies of the determinant together. All operator norms on matrix spaces below are for the Frobenius inner product. In particular, a self-adjoint operator has norm equal to its spectral radius. We will use the following order argument. If a positive map $\mathcal A$ on complex matrices preserves adjoints and $\mathcal A(W)\le cW$ for some $W>0$, then its spectral radius is at most $c$. Indeed its iterates send the Hermitian interval $[-W,W]$ into $c^m[-W,W]$ at step $m$. The interval contains a neighborhood of zero in the Hermitian subspace, and every complex matrix is a sum of a Hermitian matrix and $i$ times another.

\paragraph{The joint quadratic terms.}
Group the eight anticommuting generators at each site in the order $(l^1,m^1,l^2,m^2)$, each letter with two channel coordinates. As in Section~\ref{sec:pfaffian}, $l=\Pi\bar\theta$, $m=\Pi H_{\rm emp}\theta$, with $\Pi$ the projection off both axes and $H_{\rm emp}$ the normalized site derivative. At paired sites the Gaussian bilinear form has coefficient $tA/\sqrt n$ up to the common sign. The local skew contraction without projections is $K$ up to sign. Both are direct sums of two identical four-dimensional blocks given by
\[
 A_0=\begin{pmatrix}0&\alpha D_X S\\-D_X S\alpha&0\end{pmatrix},\qquad
 K_0=\begin{pmatrix}0&-H^\top\\ H&0\end{pmatrix},
 \qquad D_X=\operatorname{diag}(X_1,X_2),\quad
 \mathbb E XX^\top=R .
\]
Here $X$ is the pair of standard Gaussian cell entries. The cell terms are
\[
 X_p(\alpha_{pp}l_{1p}m_{2\bar p}-\alpha_{\bar p\bar p}m_{1p}l_{2\bar p}),
\]
and contraction of $l_p m_d$ with coefficient $H_{dp}$.

Define maps on $M_8$ by
\[
 \mathcal C(Y)=\mathbb E[A Y A^\top],\qquad
 \mathcal D(Y)=\mathbb E[K Y K^\top].
\]
Both are positive, preserve adjoints and are self-adjoint, since $-A^\top$ has the law of $A$ by interchanging the cells, and $K^\top=-K$. On skew matrices use the real coordinates $i<j$, with inner product $\frac12\operatorname{tr}(B^\top B')$. The coupling after Gaussian averaging of the 28 local quadratic sums on each side is exactly $-t^2\mathcal C/n$ restricted to these coordinates. Indeed the coefficient with indices $i<j,k<l$ in units $t^2/n$ is the negative expected minor $\mathbb E[-A_{ik}A_{jl}+A_{il}A_{jk}]$ by moving the side-one generators together. Center the same-copy $lm$ sums at the corresponding entries of $n\overline H_i$ as in Section~\ref{sec:pfaffian}. Only same-copy $lm$ sums are coupled with them. This reproduces the deterministic shifts and extracts twice the first term of $D_{\rm exp}$ there, with the scalar jitter handled by the linear trace below.

\paragraph{Reduction to four dimensions.}
We claim
\begin{equation}\label{eq:signedreduce}
 \operatorname{spr}(\mathcal D\mathcal C)=\operatorname{spr}(\mathcal B).
\end{equation}
Indeed the product at a cell is conjugation by $KA$, averaged with independent $H,X$. Each $K_0 A_0$ is block diagonal with blocks $H^\top D_X S\alpha$ and $H\alpha D_X S$. On the diagonal $m,m$ sector of one copy this gives $\mathcal B$. On the $l,l$ sector it gives $\mathbb E[H^\top\mathcal L(\alpha Y\alpha)H]$, which has the same spectral radius by taking the adjoint of $\mathcal B$ and cyclically permuting factors. No other sector can increase the radius. In fact the norm of the $m$-th iterate of a positive map in the matrix operator norm is at most twice the norm of that iterate applied to $I$, by the order argument on real and imaginary Hermitian parts. Here iterating on $I$ uses only the diagonal sectors. Taking $m$-th roots proves \eqref{eq:signedreduce}.

The $m,l$ sector gives $Y\mapsto\mathbb E[H\alpha\mathcal L(Y)\bar\alpha H]$. In the indices $ap$ of Section~\ref{sec:projlaw}, this is exactly the density product there denoted $KJ$, at $t=1$. Indeed the two factors in those indices act by $Y\mapsto\mathbb E[H Y^\top H]$ and $Y\mapsto\bar\alpha\mathcal L(Y^\top)\alpha$. Denoting the sector by $\mathcal E$, the two-side unperturbed density determinant is $\det(I-t^4\mathcal E^2)$. Thus \eqref{eq:signedoptimal} implies the density requirement. For $\kappa=1$ and symmetric $H$, $\mathcal E=\mathcal B$. Its spectral radius is a nonnegative eigenvalue, by the positive regularization argument below or by applying that argument directly to $\mathcal B$. A radius at least one would give a zero along the path. This proves equivalence in the stated case.

\paragraph{Balancing the two positive maps.}
There is an invertible real matrix $U$ such that for
\[
 K'=U K U^\top,\qquad A'=U^{-\top} A U^{-1}
\]
the corresponding maps satisfy $\|\mathcal D'\|\le1$, $\|\mathcal C'\|<1$. To see this, put $\mathcal D_\varepsilon(Y)=\mathcal D(Y)+\varepsilon\operatorname{tr}(Y)I$ for $\varepsilon>0$. The map $\mathcal C\mathcal D_\varepsilon$ takes nonzero positive semidefinite matrices to positive definite matrices since $\mathcal C(I)>0$. Normalizing its output to trace one and applying Brouwer on the real positive semidefinite trace-one set gives $V>0$ with $\mathcal C\mathcal D_\varepsilon(V)=\lambda V$. By the order argument $\lambda$ is the spectral radius, hence less than one for small $\varepsilon$ by \eqref{eq:signedreduce} and continuity. In general, taking a convergent subsequence of the trace-one fixed points as the perturbation vanishes proves existence of a nonnegative eigenvalue equal to the original radius.

Set $D=V^{1/2}$, $P=D\mathcal D_\varepsilon(V)D$, $U=P^{-1/4} D$. Then
\[
 \mathcal D'(P^{1/2})\le P^{1/2},\qquad
 \mathcal C'(P^{1/2})=\lambda P^{1/2}.
\]
Indeed $U^\top P^{1/2}U=V$ and $U^{-1}P^{1/2}U^{-\top}=\mathcal D_\varepsilon(V)$. Both maps retain positivity and self-adjointness. The order argument gives the asserted Frobenius operator norm bounds. By using a slightly larger first bound these estimates retain a strict product margin for all sufficiently small perturbations in the finitely many moments, with $U$ fixed.

\paragraph{Decoupling.}
In the Pfaffian determinant of Section~\ref{sec:pfaffian}, conjugate the ordinary locations by $U$ on each site, replacing the full contraction $\mathcal K$ by its congruence and the skew coefficients by the inverse congruence. The product changes by similarity. On the 28 skew coordinates take a real singular value decomposition $\mathcal C'=U_1\Lambda U_2^\top$. For 28 independent standard complex normals in a column $Z$, use the transformed skew coefficients, before scaling by $1/\sqrt n$,
\[
 B_1=t U_1\Lambda^{1/2}Z,\qquad B_2=-t U_2\Lambda^{1/2}\overline Z.
\]
Their nonconjugated cross moment is $-t^2\mathcal C'$ and both same-side nonconjugated moments vanish. Undoing the congruence on coefficients gives exactly the original coupling by the complex Gaussian exponential identity of Section~\ref{sec:pfaffian}, including the constants in the centered products. As skew matrices,
\begin{equation}\label{eq:skewbound}
 \tfrac14\sum_i\|B_i\|_{\rm F}^2=t^2 Z^*\Lambda Z\le \lambda\|Z\|^2 .
\end{equation}

\paragraph{Taking the absolute determinant.}
Use $\log|\det(I+Y)|^{1/2}\le\operatorname{Re}\operatorname{tr}(Y)/2+\|Y\|_{\rm F}^2/4$. The linear term is unchanged by cyclic permutations. It cancels the scalar centerings up to $O_K((1+\|Z\|)/\sqrt n)$, supplies $-2\sqrt n\,t\sum_i\eta_i d_i$ from the bounded scalar jitter and costs $O(1)$ for the unit dyads. This is exactly the contraction calculation of Section~\ref{sec:pfaffian}, since $\Pi H_{\rm emp}\Pi-H_{\rm emp}$ has bounded rank and Frobenius norm and the coefficients are constant across sites on each side.

For the quadratic term include the jitter in $B_i$, obtaining $B_i^\circ=B_i+O_K(1)$ in the same units. Take a complex singular value decomposition $B_i^\circ=L_i\Sigma_i R_i^*$ and write $B_i^\circ=F_i G_i$ with $F_i=L_i\Sigma_i^{1/2}$ and $G_i=\Sigma_i^{1/2}R_i^*$. Use the factors $n^{-1/4}F_i,n^{-1/4}G_i$ at every ordinary location and bounded factors on the unit dyad locations. Writing the resulting block factors as $F,G$, apply the determinant inequality after cyclically moving $G$ to the front, with $Y=G\mathcal K' F$. This is valid for singular $B_i^\circ$ as well. On side $i$ the ordinary squared Frobenius contribution before projections is
\[
 \frac1n\sum_k\|G_i K'_{ik} F_i\|_{\rm F}^2
 =\operatorname{tr}\!\left(G_i^*G_i\,\mathcal D'_{i,\rm emp}(F_i F_i^*)\right)
 \le (1+\delta)\|B_i^\circ\|_{\rm F}^2 .
\]
Here $\mathcal D'_{i,\rm emp}$ uses the transformed site contractions and the empirical average, so its norm is at most $1+\delta$ for any prescribed small fixed $\delta$ on the stated moment neighborhood. Both positive matrices in the trace pairing have Frobenius norm $\|\Sigma_i\|_{\rm F}$. Thus the two factors retain the signed moment operator in the absolute bound.

The projection error in the squared norm is $O_K(n^{-1/2}(1+\|Z\|^2))$ by Cauchy--Schwarz and the projection bounds. Each rectangular block against the extra unit dyad locations costs $O_K(n^{-1/2}(1+\|H_{\rm emp}\|_{\rm op}^2)(1+\|Z\|))$ in squared Frobenius norm, since it contains one ordinary factor and a bounded number of columns or rows. The fixed-size extra block costs $O(1)$. With $\|H_{\rm emp}\|_{\rm op}=O(n^{1/10})$, these errors and the jitter terms are absorbed using \eqref{eq:skewbound} and $(1+\delta)\lambda<1$. Integrating against the density proportional to $\exp(-\|Z\|^2)$ gives the absolute determinant bound with the rank and border factors of Section~\ref{sec:pfaffian} by the same Cauchy coefficient argument. No inverse involving $1-t^2$ was used.

The degree and marked endpoint arguments of Section~\ref{sec:marked} now apply directly. At $\kappa=1$ the independent scalar jitter fixes the two redundancies. At $\kappa<1$ first fix the approximation, then take the dimension limit. The determinant margin persists uniformly near a strict test, though the inverse observation covariance without jitter need not stay bounded as $\kappa\uparrow1$.
\end{proof}

\paragraph{An explicit signed bound.}
For $\kappa=1$, $H=\left(\begin{smallmatrix}a&b\\ b&d\end{smallmatrix}\right)$ and positive diagonal second moments put
\[
 \sigma=\sqrt{\mathbb E a^2\,\mathbb E d^2}+\mathbb E b^2,\qquad
 s^4\mathbb E a^2=s^{-4}\mathbb E d^2,\qquad
 C=\mathbb E[b(s^2 a+s^{-2}d)] .
\]
Then
\begin{equation}\label{eq:signeddiag}
 \operatorname{spr}(\mathcal B)\le
 \begin{cases}
 \sigma,& -1<r\le0,\\[2mm]
 ((1+r)\sigma+\sqrt{(1-r)^2\sigma^2+4r C^2})/2,& 0\le r<1.
 \end{cases}
\end{equation}
In particular the second bound is at most $(1+r)\sigma$. Thus $(1+\max(r,0))\sigma<1$ suffices for both the density and the absolute determinant test. For the proof replace $H$ by
\[
 H_s=\operatorname{diag}(s,1/s)H\operatorname{diag}(s,1/s).
\]
This gives a similar product since the two reciprocal channel factors cancel in $\mathcal L$. Now $P_s=\mathbb E H_s^2=\sigma I+C S$, and $\mathcal H_s(X)=\mathbb E H_s X H_s$ lies between $-\mathcal Q$ and $\mathcal Q$ as self-adjoint operators, with $\mathcal Q(X)=(P_s X+X P_s)/2$. Indeed the two differences have quadratic forms $\frac12\mathbb E\|H_s X\mp X H_s\|_{\rm F}^2$. Factoring $\mathcal H_s$ through $\mathcal Q^{1/2}$ with a middle contraction and cyclically permuting gives
\[
 \operatorname{spr}(\mathcal B)\le\|\mathcal Q^{1/2}\mathcal L\mathcal Q^{1/2}\|.
\]
The singular case follows by adding $\delta I$ to $P_s$ and passing to the limit. On the basis
\[
 I,\quad S,\quad\operatorname{diag}(1,-1),\quad
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}
\]
the operator $\mathcal L$ has eigenvalues $1,r,-1,-r$. The operator $\mathcal Q$ has block $\left(\begin{smallmatrix}\sigma&C\\ C&\sigma\end{smallmatrix}\right)$ on the first pair and is $\sigma I$ on the second. Taking the largest absolute eigenvalue of $\mathcal Q\mathcal L$ gives \eqref{eq:signeddiag}, since $|C|\le\sigma$. A zero diagonal moment can be handled by continuity, using the simpler bounds $\sigma$ or $(1+r)\sigma$.

\paragraph{A deformation with unequal projection speeds.}
The terminal test can also be obtained along a path with different speeds for the two channels. Put $t=\sin s$, $w=\sin(s+\zeta\sin(2s))$, $0\le s\le\pi/2$, for sufficiently small nonzero $\zeta$. Replace $(t,\kappa t)$ in the matrix observations by $(t,\kappa w)$ and $G$ in the Onsager shift and axial covariance by
\[
 G=\begin{pmatrix}r t^2&\kappa t w\\ \kappa t w&r\kappa^2 w^2\end{pmatrix}.
\]
Retain the scalar jitter with coefficient $t$. The remaining independent external field pairs at each site should have variances $1-t^2$, $1-\kappa^2 w^2$ and covariance $r\kappa\ell(1-t w)$, where $\ell$ is the output overlap. To construct them, use a pair of standard normals with correlation
\[
 r\ell\,\frac{1-t w}{\cos s\cos(s+\zeta\sin(2s))},
\]
scaled by $\cos s$ and $\kappa\cos(s+\zeta\sin(2s))$, and add an independent normal of variance $1-\kappa^2$ to channel two. The ratio extends smoothly at the endpoint and tends uniformly to one as $\zeta\to0$. Indeed subtracting the denominator from the numerator gives $1-\cos(\zeta\sin(2s))$, vanishing to second order at $\pi/2$, while the denominator divided by $\cos^2 s$ tends uniformly to one. Thus the construction is smooth with a uniformly subunit absolute correlation. All density and determinant margins persist by compactness, using the same fixed $U$ and the corresponding covariance of the two-speed cell form. The marked derivative with respect to $s$ still costs $O(\sqrt n)$. This path leaves the terminal conditioned law unchanged. In particular, changing speeds alone cannot remedy a failed terminal test.

\subsection{A single forward projection}\label{sec:oneaxis}
Removing the transpose projection admits a simpler stability test. The sign of the payoff correlation survives in the centering term and in the two-dimensional field density.

\begin{theorem}[One-axis transfer]\label{th:oneaxis}
Let $|r|<1$. Take a smooth real map $u$ of at most linear growth, with $u'$ of at most quadratic growth and $u''$ of polynomial growth. For a standard normal $Z$ suppose
\[
 \mathbb E u(Z)^2=1,\qquad b=\mathbb E u'(Z)^2<1.
\]
On side $i=1,2$ independently draw vectors $z_i$ with independent standard normal entries. Write $\langle f\rangle_i=n^{-1}\sum_k f(z_{ik})$, $c_i=\langle u^2\rangle_i^{-1/2}$, $U_i=c_i u(z_i)$ and $e_i=c_i\langle u'\rangle_i$. Condition the ordinary paired matrices $M_{12}=A/\sqrt n,M_{21}=B^\top/\sqrt n$ jointly on
\[
 M_{ij}U_j=z_i+r e_j U_i,\qquad j=3-i .
\]
On the event of a zero denominator define the law arbitrarily. Every matrix property of probability tending to one under this auxiliary law has probability tending to one in the ordinary game. This applies separately to each fixed bounded approximation satisfying the strict test.
\end{theorem}
\begin{proof}
We give the specialization of the degree argument in Section~\ref{sec:corrtransfer}. Write $t=\sin s$, $0\le s\le\pi/2$. With independent external standard Gaussian vectors $g_i$ consider zeros, in the fields $z_i$, of
\[
 \mathcal F_i=z_i+r t^2 e_j U_i-t M_{ij}U_j-\cos(s)g_i .
\]
At fixed field arguments the covariance is identity except on the two axes $U_i/\sqrt n$, where it is $C=\left(\begin{smallmatrix}1&r t^2\\r t^2&1\end{smallmatrix}\right)$. It is uniformly positive even at $t=1$. Put $f_i=U_i^\top z_i/\sqrt n$, $x_i=f_i/\sqrt n-e_i$ and let $\phi$ be the ordinary product field density. Expansion on the two axes gives
\[
 \frac{p_{\mathcal F}(0)}{\phi(z)}\exp(nr t^2e_1e_2)
 =(\det C)^{-1/2}\exp\{n x^\top(I-C^{-1})x/2\}.
\]
Indeed the axial mean is $f+\sqrt n(C-I)e$. The variable $u(Z)Z-u'(Z)$ is centered with variance $1+b$ by Gaussian integration by parts, and has exponential moments near zero. The largest eigenvalue of $I-C^{-1}$ is at most $|r|/(1+|r|)$, whose product with $1+b$ is strictly below one. Hence the right side has bounded $L^{1+\delta}(\phi)$ norm on a sufficiently small fixed neighborhood of the limiting empirical averages, uniformly in $s$. To see this, $x_i=c_i\langle u z-u'\rangle_i$. On that neighborhood $c_i$ is arbitrarily close to one. For either unscaled empirical mean and arbitrarily small fixed $\xi>0$, Chernoff's bound at $0<v<v_0(\xi)$ is $2\exp(-nv^2/[2(1+b+\xi)])$ for absolute value above $v$. Integrate this estimate on the neighborhood and use independence.

Here is the required determinant estimate. Put $D_i=c_i\operatorname{diag}(u'(z_i))$, $P_i=I-U_iU_i^\top/n$. At fixed fields expose both axial images and transpose images of each matrix and the external vectors. The remaining blocks are $P_i M_{ij}P_j$ from a fresh paired game. The derivative with respect to $z$ is the block matrix with diagonal $I+r t^2 e_j D_i$, off-diagonal $-t P_i M_{ij}P_j D_j$, plus boundedly many dyads. Indeed derivatives of $c_i,e_i$ give rank-one terms and the exposed matrix blocks have bounded rank. The path derivative is also exposed. For a deterministic perturbation of rank $\le k_0$ and norm $L$ in place of those dyads, the square root of the second absolute determinant moment over the fresh game is at most
\begin{equation}\label{eq:oneaxisdet}
 C_0(1+L)^{k_0}\exp(n r t^2 e_1e_2).
\end{equation}
We use empirical bounds $n^{-1}\operatorname{tr}D_i^2<b'<1$, $\|D_i\|_{\rm op}=O(n^{1/10})$ and $\|(I-P_i)D_i\|_{\rm F}=O(1)$.

For detail, project the diagonal shifts onto the complements of the axes in the form $r t^2e_j P_i D_i$, absorbing the bounded rank difference in the dyads. In the anticommuting determinant expansion of Section~\ref{sec:pfaffian}, use the four entries $(l^a_i,m^a_i)_{a=1,2}$ at each site, $l_i^a=P_i\bar\theta_i^a$, $m_i^a=P_iD_i\theta_i^a$. In matching orientation the bilinear cell term is
$t\sum_a(X l_1^a m_2^a-Y m_1^a l_2^a)$ for the paired entries $X,Y$ of variance $1/n$. In half its Gaussian second moment, the alternating signs give six products of site sums. The two same-copy products are
$-r t^2(\sum_k l_{1k}^a m_{1k}^a)(\sum_h l_{2h}^a m_{2h}^a)/n$.
The shift terms center each sum at $n e_i$ and extract the exponent in \eqref{eq:oneaxisdet} once per copy. The other four coefficients in units $1/n$ have moduli $t^2,t^2,|r|t^2,|r|t^2$.
Decouple the six products with independent standard complex normals $Z_1,\ldots,Z_6$ by $\mathbb E\exp(ZU+\overline Z V)=\exp(UV)$ for commuting even elements. Use $Z/\sqrt n$ on side one and the signed coefficient times $\overline Z/\sqrt n$ on side two. The six generator pairs are distinct on each side. Thus the local skew matrices $B_i$ have $\|B_i\|_{\rm F}^2\le 2\|Z\|^2/n$.

In the Pfaffian bound of Section~\ref{sec:pfaffian} the linear term cancels the centerings up to $O(1+\|Z\|/\sqrt n)$, since $P_iD_iP_i-D_i$ has bounded rank and Frobenius norm. The quadratic term satisfies
\[
 \tfrac14\sum_i\|P_iD_iP_i\|_{\rm F}^2\|B_i\|_{\rm F}^2\le b'\|Z\|^2 .
\] To include the unit dyads after coefficient extraction, conjugate the ordinary locations in the Pfaffian determinant by $n^{-1/4}I$ and leave the additional locations unchanged. The off-diagonal rectangular blocks have Frobenius norms $O(n^{-1/4}(1+\|D\|_{\rm op})(1+\|Z\|))$ and the fixed-size dyad block is bounded. This costs $O(1)+o(1)\|Z\|^2$. The strict margin gives integrability against the density proportional to $e^{-\|Z\|^2}$. Cauchy extraction on the unit circles of the dyad coefficients restores the rank factor in \eqref{eq:oneaxisdet}. A border of polynomial norm costs a polynomial by extracting one more dyad.

For completeness, localize the fields by small fixed tolerances on the preceding averages, a fixed upper bound on a sufficiently high even empirical moment and the coordinate bound $2n^{1/30}$. Randomize the bounds independently over intervals between their half and full tolerances, with the smallest moment cap still above its expectation. Under $\phi$ reaching a smallest tolerance costs less than every inverse polynomial by Gaussian tails and high centered moments. Mark both matrix norms by a large constant and external vector norms by this constant times $\sqrt n$, at exponentially small failure cost. On that mark the exposed terms and the bordered derivatives have polynomial norm. The area formula for each randomized boundary equation together with $\mathcal F=0$ bounds the expected boundary count by the integrated density times the conditional absolute bordered determinant, as in Section~\ref{sec:marked}. The noise derivative is onto by $C>0$ and the independent boundary radius. Apply \eqref{eq:oneaxisdet}, the field-density identity and H\"older's inequality to obtain $o(1)$ after summing the $O(n)$ boundaries. The unique initial zero is inside with high probability. Brouwer degree therefore supplies a terminal zero.

At that endpoint conditioning on $\mathcal F=0$ gives exactly the stated law. The rank terms have bounded moments of every fixed order there on the field neighborhood. In fact the axial images $M_{ij}U_j$ are fixed, while $M_{ij}^\top U_i$ have conditional means in the span of $z_j,U_j$ with bounded coefficients and conditional covariance of bounded operator norm, by regression separately along and perpendicular to the axes. Their norms after applying $D_j/\sqrt n$ have bounded moments by the empirical moment bounds. The gradients of $c_i,e_i$ have norm $O(n^{-1/2})$. These bounds control all the dyads. For a bad matrix event apply Cauchy--Schwarz over the fresh blocks and then over the exposed observations. The expected number of marked bad terminal zeros is bounded by a constant times the integral against $\phi$ of the field-density ratio with the determinant exponential included, times the square root of the conditional bad probability. The local $L^{1+\delta}$ bound gives $o(1)$ whenever the auxiliary bad probability tends to zero. This proves the asserted direction of transfer.
\end{proof}

\paragraph{A limitation of a normal residual.}
For any conditional law on equilibrium rays, $x\ge0$, $y\le a$, $xy=ax$, put $m=\mathbb E_z x$, $g=\mathbb E_z y$, $D=\mathbb E\operatorname{Var}_z x>0$ and $X=(x-m)/\sqrt D$, $Y=(y-g)/\sqrt D$. Then $\zeta=\mathbb E XY=\mathbb E[m(a-g)]/D\ge0$. For $r\ge0$ the coefficient $\theta=r\zeta/(1+r)$ is nonnegative, giving
\[
 Y-\theta X\le(a-g+\theta m)/\sqrt D
\]
conditionally on each field value with finite means. Thus the standard normal conditional residual used in the negative-correlation construction is impossible at nonnegative correlations. This observation imposes no restriction on constructions using different residuals.

\section{Feasible centers and a uniform pair test}\label{sec:bounded}
We construct the bounded laws required for counting. Two independent changes of scale are relevant. The scalar equations allow a simultaneous rescaling of weights and scores. In the pair integral we will also vary the bandwidth in the score kernel, without changing those equations.

\subsection{Restoring exact centering}
Work at $D=1$, or rescale all quantities covariantly. Set
$B=\sqrt q,\ T=\sqrt\mu,\ c=Bz,\ h=Tw$, and $\rho_*=r\eta/(BT)$.
The input $(z,w)$ has standard Gaussian margins and correlation $\rho_*$. Write
\[
 m=\mathbb E_\pi x,\quad \bar y=\mathbb E_\pi y=c+D\psi+\theta m,\quad
 u=m/B,\quad v=\psi/T .
\]
The derivatives in the transfer calculation are \emph{partial} derivatives in the two arguments. Thus
$\mathbb E u_z=\chi,\ \mathbb E u_w=TD/B,\ 
\mathbb E v_z=-B\lambda/T,\ \mathbb E v_w=\chi$.
In particular the noiseless target projections, in empirical normalization in the limit, are
\begin{equation}\label{eq:projs}
 M_{ij}m_j=c_i+D\psi_i+\theta m_i,\qquad
 M_{ij}^{\top}\psi_i=h_j-\lambda m_j+\theta\psi_j .
\end{equation}
They are compatible in the population since Gaussian integration by parts gives
$\mathbb E c\psi=-q\lambda+r\eta\chi$ and
$\mathbb E h m=\mu D+r\eta\chi$. At finite $n$ one scalar equation per edge must be handled as in the transfer argument.

\begin{lemma}\label{lem:approx}
Assume (H)(1) and the branch of Theorem~\ref{thm:scalarresponse}. For all sufficiently small $|r|$ one can choose approximations indexed by a cutoff $b\to\infty$, with tie $\nu$ unchanged. Each site law $\pi_b$ has its two free coordinates $x$ and $\nu-y$ in compact subintervals of $(0,\infty)$ on their respective branches, bounded log densities there, and both label probabilities bounded below. Bounds can depend on $b$. Put
\[
 m_b=\mathbb E_{\pi_b} x,\quad y_b=\mathbb E_{\pi_b} y,\quad
 q_b=\mathbb E m_b^2,\quad p_b=\mathbb E\mathbb E_{\pi_b}J,\quad
 D_b=\mathbb E\operatorname{Var}_{\pi_b}x,\quad
 \zeta_b=\mathbb E\operatorname{Cov}_{\pi_b}(x,y)/D_b .
\]
There are smooth normalized maps $u_b=m_b/\sqrt{q_b},v_b$ and an input correlation $\rho_b$ satisfying, for some $0<\kappa<1$,
\begin{equation}\label{eq:centering}
 \rho_b=r\kappa\,\mathbb E u_b v_b,\qquad
 y_b=\sqrt{q_b}\big(z+\kappa\,\mathbb E(\partial_w u_b)v_b
                         +r\,\mathbb E(\partial_z u_b)u_b\big).
\end{equation}
All outer expectations here use $\rho_b$. The maps and their first derivatives converge in every fixed Gaussian $L^a$, $a<\infty$, in the common independent-normal representation. The transfer margins persist. Moreover $\kappa\to1$, $p_b\to p$ and
\begin{equation}\label{eq:sb}
 s_b=2\mathbb E\mathbb E_{\pi_b}\log\frac{\gamma_{y_b,D_b}(y)}{\pi_b(x,y)}
       +\frac{r}{1+r}\zeta_b^2+p_b(\log p_b-1)\longrightarrow\mathcal S(r).
\end{equation}
The density in the denominator uses length on the two rays.
\end{lemma}
\begin{proof}
For the moment let $\rho$ vary close to $\rho_*$. Use the scalar functions at $r$ without changing their parameters as $\rho$ varies. Saturate $z,w$ smoothly outside $[-b,b]$, making them constant past $b+1$ in absolute value, with uniformly bounded first and second derivatives. Truncate each free ray to $[e^{-b^4},b^2]$ and renormalize jointly. Before truncation the free Gaussian precisions are $\lambda+\theta^2/D$ and $1/D$, uniformly positive. Their locations are affine in the fields. Removing the value of the density at the origin leaves a ray integral bounded below by $c/(1+b)$ on the saturated range. The relative error of each fixed-order moment there is exponentially small in $b^4$, by integrating for the denominator on a short interval of length of order $(1+b)^{-1}$ and using Gaussian tails. Differentiation in the fields inserts polynomials. The untruncated moments and derivatives have polynomial bounds by truncated normal integration. Thus these changes cost $O(e^{-c_a b^2})$ in each fixed $L^a$, uniformly on a small compact parameter neighborhood. The same estimates hold for expectations of log densities. Differentiation of the outer density in $\rho$ costs only a polynomial times a Gaussian majorant.

For any such preliminary law form, with expectations at $\rho$,
\[
 G=y_b-\sqrt{q_b}z-r\,\mathbb E(\partial_z u_b)m_b,\qquad
 D_w=\mathbb E\partial_w m_b .
\]
For the exact law at $\rho_*$ these equal $D\psi$ and $DT$ respectively. With $G_*$ the preliminary $G$ at $\rho_*$, subtract $b^{-4}fG_*$ from the preliminary mean score, where $f$ is a fixed nonnegative smooth compactly supported function with $\mathbb E f(D\psi)^2>0$ at zero correlation. Implement this modification by multiplying the free slack by the ratio of new to old mean slack. This is positive and $1+O(b^{-4})$ in $C^2$ on the fixed compact set and one elsewhere. The weight law is unchanged. Recompute $G$ using this modified mean. At $\rho_*$, $\|G\|_2-D_w\le-c b^{-4}$ uniformly for small $|r|$ and all large $b$.

The required correlation is a fixed point of
\[
 \rho\ \longmapsto\ r\,\mathbb E(u_b G)/D_w .
\]
At $\rho_*$ the error is $O(|r| b^{-4})$ since the original law satisfies the equation. Derivatives on a fixed neighborhood are $O(|r|)$ by the preceding bounds and the positive lower bounds on $D_w,q_b$. Hence for $|r|$ sufficiently small the map contracts a closed interval there into itself, and $|\rho_b-\rho_*|\le C|r| b^{-4}$. This moves the norm difference by at most $C'|r| b^{-4}$. Reducing the correlation range once more gives \eqref{eq:centering} with $v_b=G/\|G\|_2$ and $\kappa=\|G\|_2/D_w<1$. This order of choices matters because an error in a conditional mean can be magnified by the dimension. The maps have at most linear growth, derivatives bounded by polynomials and the stated convergence. The Gram determinant stays positive since $m$ is strictly positive and $\psi$ has mean zero and nonzero variance.

For the cost limit, $\zeta_b\to(1+r)\chi$. The expectation of the log ratio of $\gamma_{\bar y,D}$ to $\gamma_{c+\theta x,D}$ is
\[
 D\mu/2-\theta(1+r)\chi+\theta^2/2 .
\]
This follows by subtracting the two mean squares at fixed fields. Adding the remaining terms from $\pi$, using $\mathbb E h m=\mu D+r\eta\chi$ and $2\phi=\log p$, gives
$2\mathbb E\log K+\lambda(q+D)-\mu D-2r\eta\chi-r\chi^2-p$,
as asserted.
\end{proof}

\subsection{Stability at both ends of the overlap range}
For centered coordinates $L=\sqrt\lambda(x-m_b)$ and
$V=\alpha(y-y_b)/\sqrt{D_b}$ write $R_u$ for the bivariate standard normal density of correlation $u$ divided by its marginal densities. For two independent draws at fixed fields define
\[
 Q(u,v)=\mathbb E_{\pi_b^{\otimes2}}
 (1-u^2)^{(2-J-J')/4}(1-v^2)^{(J+J')/4}
 R_u(L,L')R_v(V,V').
\]
The letters $u,v$ in this expression are correlations. For $|r|$ and $|\alpha-1|$ sufficiently small and $b$ sufficiently large,
\begin{equation}\label{eq:Quniform}
 \mathbb E\log Q(u,v)\le -10^{-3}(u^2+v^2),\qquad |u|,|v|<1.
\end{equation}
Here we use the scalar inequality $-0.00245(u^2+v^2)$ at $r=0$ from \cite[Theorem 5]{gaussian}. We give the stability argument since a bound on each fixed compact subinterval alone would leave a gap.

Mehler expansion with the identical pin weights on both draws gives sums of squares times powers of $u,v$, so taking absolute correlations can only increase $Q$. Convergence follows from the diagonal kernel bound by Cauchy--Schwarz. For nonnegative correlations the pin-pin term at $a$ including both weights is $\exp(ua^2/(1+u))$. A normalized free density $f$ relative to standard Gaussian measure $\gamma$ contributes $\langle f,T_u f\rangle$, where $T_u$ is the Gaussian averaging operator, bounded between $1$ and $\|f\|_2^2$. The mixed contribution uses $(1-u^2)^{1/4}T_u f(a)$, a functional of squared norm $(1+u^2)^{-1/2}\exp(u^2 a^2/(1+u^2))$. The same statements hold for $v$. The free Gaussian variances in scaled units stay in a compact subinterval of $(0,2)$, and locations and pins are $O(1+|z|+|w|)$. Squaring each density and dividing by the standard density thus leaves a strictly negative leading quadratic. Its log integral is bounded above by $C(1+z^2+w^2)$, including the normalization cost of truncation. The two same-label terms imply $Q\ge1/2$.

As $(r,\alpha,b^{-1})\to(0,1,0)$, at fixed underlying independent normals the pins converge and the free densities converge in $L^2(\gamma)$ by domination. All terms therefore converge uniformly up to correlation one. For the mixed functional, first approximate by a fixed polynomial in $L^2$ and use the norm bound above. On a polynomial the factor $(1-u^2)^{1/4}$ forces uniform convergence to zero at bounded pins as $u\uparrow1$. Dominated convergence now applies to the supremum difference of the logs. Near $(0,0)$ use convergence of two derivatives instead. Kernel derivatives through order three on a small square are bounded by a polynomial times $\exp(\delta(L^2+{L'}^2+V^2+{V'}^2))$ for arbitrarily small $\delta$ upon shrinking the square. Conditional exponential moments are bounded by a polynomial in the fields times $\exp(C\delta(1+z^2+w^2))$ by completing squares for positive locations and monotone comparison with the zero-location law for negative ones. For positive locations the upper truncation is well beyond the location for large $b$. These bounds, and $Q\ge1/2$, dominate the log derivatives on the nonnegative square. Exact centering kills both linear terms and $Q(0,0)=1$. Taylor's formula supplies \eqref{eq:Quniform} there and uniform log convergence supplies it elsewhere.

\section{A lower bound for exact equilibria under correlated projections}
\label{sec:paircorr}

We give a perturbative version of Theorem 8 of \cite{gaussian}. Two changes matter. Even after conditioning, the score density contains an alignment term of order $n$. Further, the small-overlap limit needs both cross-products of strategies and scores from different copies. Keeping only the two strategy overlaps would miss a factor even in the limiting density normalization.

\subsection{From the rotation kernel to a lower bound}\label{sec:rotation}

The same implication will be used for the local count, the negative-correlation projection and the small-support construction. We give it here in a form allowing analytic approximants, following the rotation principle of \cite[Lemma 3]{gaussian}.

\begin{lemma}[Gaussian rotation]\label{lem:rotation}
Let $W_n$ be a nonnegative, square-integrable function of a standard Gaussian array, of possibly changing dimension, with $\mathbb E W_n\to1$. Let $G,H$ be independent copies of the array and let
\[
 k_n(t)=\mathbb E W_n(G)W_n\big(tG+\sqrt{1-t^2}H\big),\qquad -1\le t\le1 .
\]
Assume there are holomorphic functions on a common complex neighborhood of $[-1,1]$, uniformly bounded there, approximating $k_n$ uniformly on the real interval with error $o(1)$. Then for every deterministic $\delta_n\downarrow0$,
$\Pr\{W_n\le\delta_n\}\to0$. The lemma also applies conditionally along any fixed sequence of fields satisfying these hypotheses.
\end{lemma}
\begin{proof}
The process $W_n(G\cos\theta+H\sin\theta)$ is stationary on the circle and has second-moment kernel $k_n(\cos(\theta-\theta'))$. On any subsequence Montel's theorem gives a further subsequence on which the approximants converge locally uniformly on a smaller complex neighborhood. The limiting angular kernel extends to a strip about the real axis. Thus its Fourier coefficients decay exponentially.

Normalize integration on the circle to have mass one. By stationarity and Fubini the second moment of the modulus of each process Fourier coefficient equals the corresponding Fourier coefficient of the angular kernel. Extract a joint subsequential limit of the random coefficients by tightness and diagonalization. The limiting second moments are bounded above by the respective limiting kernel coefficients. Consequently the random Fourier series of the limit is almost surely absolutely convergent and analytic in a smaller strip, by Cauchy--Schwarz and summation of expectations. At each fixed real angle the mean square truncation error for the original process equals its angular kernel at zero minus the sum of the kernel coefficients kept. In the subsequence limit this tends to zero with the truncation error of the limiting kernel. Thus finite-dimensional distributions converge along this subsequence to those of the analytic process.

The limiting marginals have mean one by the uniform second-moment bound. The values at $0$ and $\pi/2$ are independent, as they were at every finite $n$. By stationarity and Fubini the probability $a$ of a zero at angle zero equals the expected fraction of the circle on which the process vanishes. Isolation of zeros identifies this with the probability of vanishing identically. Hence $a\le a^2$ by independence, and the mean excludes $a=1$. Weak convergence at angle zero and then a decreasing sequence of fixed positive thresholds now give the claim along the extracted subsequence. This applies to every subsequence.
\end{proof}

\subsection{Counting with two projected directions}

\begin{theorem}\label{th:paircorr}
Assume (H)(1)--(2) and the branch of Theorem~\ref{thm:scalarresponse}. For $|r|$ small enough, let the bounded laws of Lemma~\ref{lem:approx} be given, with $\kappa<1$, $p_b<1/2$, $s_b>0$, the margins of \eqref{eq:ctstab} and \eqref{eq:ctdens} (so that Theorem~\ref{th:ct} applies to each of them) and the pair bound \eqref{eq:Quniform}. For all sufficiently small fixed $|r|$, every $\varepsilon>0$ and with probability tending to one, the ordinary game has at least $\exp(n(\mathcal S(r)-\varepsilon))$ exact equilibria of support fraction within $\varepsilon$ of $p(r)$. Here $\lim_b s_b=\mathcal S(r)$ and $p(r)=\lim_b p_b$ are the candidate values. The radius in $r$ is independent of $\varepsilon$.
\end{theorem}

\begin{proof}
We write the argument in stages. Fix one sufficiently accurate approximation, with $\kappa<1$, $p_b<1/2$, $s_b>0$. Constants may depend on it unless uniformity is specified. Inner products without angle brackets are ordinary Euclidean ones. Player indices are $i\in\{1,2\}$ and $j=3-i$ and copy indices are $a,c\in\{1,2\}$. The correlation of the two copies of the residual noise is $t$, with $t_{aa}=1$ and $t_{12}=t_{21}=t$. We start with $|t|<1$ and obtain bounds independent of $t$.

\subsection{Centering and the weighted count}

Condition on a typical sequence of the fields, using the auxiliary Gaussian law with the hard first projection and the noisy second one. Write $M^0_{ij}$ for its conditional mean and use
\[
 \bar x_i=\sqrt{q_b}U_i,\qquad
 \bar y_i=M^0_{ij}\bar x_j=\sqrt{q_b}(z_i+\kappa d_j V_i+r e_j U_i).
\]
These arrays differ from the respective site means $m_b,y_b$ by $o(1)$ uniformly. Indeed the empirical Gram and derivative averages have errors $O_{\mathbb P}(n^{-1/2})$, the normalizing map is smooth near the limiting Gram matrix, and the largest absolute field is $O_{\mathbb P}(\sqrt{\log n})$. Shift all activity probabilities on each side by a common $o(1)$ to make their sum $np_b$. Rescale each of the positive free coordinates $x$ and $\nu-y$ separately to realize the displayed means exactly. The factors are $1+o(1)$ uniformly, since the bounded approximation keeps both branch probabilities and both free means away from zero. Call the new site densities $\pi_{ik}$. They have uniformly bounded absolute log densities on their supports. Empirical averages of the kernels below and their derivatives on compact nonsingular parameter sets converge by finite nets, the law of large numbers and these uniform changes. One can take almost surely typical subsequences throughout.

Let $E$ denote equality of the two active counts under the independent site draws. Then $b_n=\Pr(E)\asymp n^{-1/2}$ by Fourier inversion. Indeed the centered product near frequency zero on the $1/\sqrt n$ scale tends to a nondegenerate Gaussian, and its modulus is bounded by $\exp(-cn\sin^2(\omega/2))$. For two copies even after a bounded positive tilt at each paired site, the probability of both equalities is $O(1/n)$ provided each pair of labels has probability bounded below. Compare the modulus squared against two independent draws differing in just one label to get the product of the two corresponding Gaussian bounds.

For the conditional Gaussian regression, introduce the two spaces
\[
 E_i^0=\operatorname{span}(U_i,V_i),\qquad F_i=\operatorname{span}(U_i,V_i,z_i,w_i).
\]
Write $P_i$ for projection onto $(E_i^0)^\perp$. The conditional mean $M^0_{ij}$ has column and row spaces contained in $F_i$ and $F_j$, respectively, and bounded operator norm. This follows by decomposing both matrices in bases adapted to $E_i^0,E_j^0$. Each pair of corresponding entries has covariance $n^{-1}\left(\begin{smallmatrix}1&r\\r&1\end{smallmatrix}\right)$ before regression. Off the axes the regression uses at most two scalar observations per coordinate, and on the axes a fixed-size system. The hard observations alone have covariance bounded below by $1-|r|$ in field units and the other observations have independent noise of variance $1-\kappa^2$. The right sides have norms $O(\sqrt n)$, and multiplying a unit axis in the matrix coordinates introduces the factor $1/\sqrt n$.

For a site array set
\[
 D_i=\|P_i x_i\|^2/n,\quad d_i^x=P_i x_i/\sqrt{nD_i},\qquad
 Z_i=(y_i-M^0_{ij}x_j)/\sqrt{D_j}.
\]
Use the following cuts, with all shrinking tolerances sufficiently slow. Keep the bounded site supports, common active fraction $p_b+o(1)$ and $D_i=D_b+o(1)$. Require the projections of $x_i-\bar x_i,y_i-\bar y_i$ on $F_i$ to have norms at most $C\log n$, and retain
\[
 \frac{\|x_i-\bar x_i\|^2}{n}=D_b+o(1),\qquad
 \frac{(d_i^x)^\top Z_i}{\sqrt n}=\zeta_b+o(1).
\]
All these cuts have probability $1-o(1)$ given $E$ by bounded-summand concentration, including in any orthonormal basis of $F_i$, and the polynomial cost of conditioning. In particular $Z_i-(y_i-\bar y_i)/\sqrt{D_j}$ belongs to $F_i$ and has norm $O(\log n)$.

Write $p(y\mid x)$ for the \emph{joint} score density at fixed strategies. With $j_b=p_b(\log p_b-1)/2$ add the cut
\begin{equation}\label{eq:paircut}
 \frac1n\log\frac{p(y\mid x)}{\prod_{i,k}\pi_{ik}(x_{ik},y_{ik})}
 +2j_b=s_b+o(1).
\end{equation}
To see why this is typical, decompose the Gaussian noise into the bulk block on $P_i,P_j$, the two rectangular blocks with one axis index, and the axis block. These four groups, each comprising entries of both matrices in matching orientation, are independent after regression since the observations split along the same coordinates. The bulk is untouched. For the score $Z_j$ the residual normalized input is
\[
 d_i^x+h_i f_i,\qquad
 h_i=\frac{f_i^\top x_i}{\sqrt{nD_i}},\qquad
 f_i\text{ a unit vector in }E_i^0\cap U_i^\perp,
\]
on the input side $i$ of the opposite matrix. Thus $|h_i|=O(\log n/\sqrt n)$. At $h=0$ the bulk score covariance is identity with cross block $r d_1^x(d_2^x)^\top$. The axis scores are independent of these and have bounded, positive definite covariances for fixed $\kappa<1$. Allowing $h$ changes the bulk diagonal variances by $O(\|h\|^2)$, and only bounded-rank parts by $O(\|h\|)$. This changes the log density by $o(n)$ on the cuts. The rank-one cross term divided by $n$ therefore contributes
\[
 \frac{r\zeta_b^2-r^2\zeta_b^2}{1-r^2}=\frac{r\zeta_b^2}{1+r}.
\]
The remaining terms converge by concentration to the independent centered Gaussian log ratios in $s_b$. This proves the claim about \eqref{eq:paircut}.

Scale each positive-payoff equilibrium so its two tied scores equal $\nu$ and use the resulting strategies and scores in the cuts. Write $I_i$ for the active sets and $J_i=|\det(M_{ij})_{I_i,I_j}|$. For sufficiently small fixed $\delta>0$ give a retained equilibrium weight
\[
 W=\frac{\prod_{i,k}\pi_{ik}(x_{ik},y_{ik})}
 {p(y\mid x)\prod_i\max(J_i,e^{n(j_b-\delta)})},
 \qquad W\le e^{-n(s_b-2\delta-o(1))},
\]
and all others weight zero. Let $Y$ be the sum. Each retained support pair permits at most one solution almost surely. Projection off $U_i$ is injective on those supports since the entries of $U_i$ are bounded below, and the noisy second observation preserves a density on the hard constraint space. The area formula of \cite[Section 3.1]{gaussian} gives
\[
 \mathbb EY/b_n=\mathbb E_{\rm sites\mid E}
 [\mathbf1_{\rm cuts}\,\mathbb E_{\rm reg}\mathcal D_1],
 \qquad \mathcal D_a=\prod_i\min(1,J_i^a e^{-n(j_b-\delta)}),
\]
where the inner law additionally conditions on all scores. The noise has full rank in the scores because $D_i>0$ and $|r|<1$. For two copies use $t$-correlated independent standard innovations for the \emph{joint} conditional Gaussian law, so the entire cross-copy covariance is $t$ times the one-copy covariance. Then
\begin{equation}\label{eq:pairweighted}
 \mathbb E YY'/b_n^2
 =\mathbb E_{2}[\mathbf1_{\rm both\ cuts}\,\mathcal R\,
   \mathbb E_{\rm reg}(\mathcal D_1\mathcal D_2)],
 \qquad \mathcal R=\frac{p_t(y^1,y^2\mid x^1,x^2)}
 {p(y^1\mid x^1)p(y^2\mid x^2)} ,
\end{equation}
where the two site arrays are independent, each conditioned on $E$.

\subsection{Determinants and the nearly parallel region}

For each determinant separately put $A'=M_{ij}$ and $B'=M_{ji}^\top$ in matching orientation. On the input space
\[
 \mathcal V_j=\operatorname{span}(U_j,V_j,x_j^1,x_j^2)
\]
expose the columns of \emph{both} matrices in both copies. Omit the second strategy for the one-copy argument. This includes the direction $V_j$ used in the opposite noisy observation $B'V_j$. In an orthonormal basis adapted to $\mathcal V_j$, the remaining observations constrain columns separately. Indeed the own hard and score observations and the opposite noisy input are confined to the exposed columns. What remains is the noisy transpose observation against $V_i$ in $A'$ and the inner products against $U_i,x_i^1,x_i^2$ in $B'$. Rotate the transpose-observation noise in the same basis.

The remaining column pairs are independent across basis directions and have a common conditional covariance. To bound from below the covariance of one copy of an $A'$ column, condition further on the entire matching $B'$ column in both copies. The residual has variance $(1-r^2)/n$ in every row direction with copy correlation $t$. The noisy observation has the same copy correlation in its independent noise. Whitening in the two copies before regression and undoing this afterwards shows that the single-copy covariance in units $1/n$ is at least
\[
 \frac{(1-r^2)(1-\kappa^2)}{1-\kappa^2+\kappa^2(1-r^2)} I .
\]
Without this last exposure it is at least as large, at most identity, and equals identity off the span of $V_i,U_i,x_i^1,x_i^2$. These bounds are uniform for $|t|<1$ at each fixed approximation.

Rotate the active input so its first column is the own strategy and project the active rows off the constant vector. The first column length $\nu\sqrt{|I_i|}/\|x_j\|$ is bounded below. On the remaining tangent the input covariance is the compression of projection away from $\mathcal V_j$. It is uniformly positive if the normalized Gram matrix of $U_j,V_j,x_j^2-\bar x_j$ restricted to the complement of the first support has a fixed positive lower bound. Indeed the distance of a tangent unit vector to the span can be small only if the coefficients of these three vectors divided by $\sqrt n$ in its approximation are small, by restriction to the complement. The remaining own strategy is orthogonal to the tangent. Use the swapped condition for the second copy, and just $U_j,V_j$ in the one-copy argument.

These Gram conditions fail with probability at most $e^{-cn}$ for the independent site draws, with $c>0$ depending on the fixed approximation, also after conditioning on the label equalities. To see this, restrict to sites with both fields bounded by a fixed large constant. Their population Gram for $(u_b,v_b)$ remains positive definite by convergence as the cutoff increases. Require the corresponding empirical bound on the fields, which costs a negligible probability by bounded-summand concentration and convergence of the normalizations. On this restriction all entries are bounded. Multiply each Gram summand by the indicator of inactivity of the first copy. Its conditional expectation has zero cross block with the other copy's centered coordinate, by independence and exact centering. Uniform lower bounds on inactivity probabilities and on positive variances give a strict lower eigenvalue bound for the expected average. Hoeffding's inequality and the polynomial conditioning cost prove the claim. The discarded sites can only increase the Gram matrix.

Each compression loses only bounded rank. Whitening, then successively projecting columns and using the centered Gaussian ball inequality, gives stochastic domination from below by
\[
 c n^{-(k-1)/2}\prod_{l=1}^{k-1}\chi_l,\qquad k=|I_i|,
\]
with independent chi variables. Stirling and the negative half moment as in \cite[Section 6.2]{gaussian} give failure probability $e^{-\Omega_\delta(n)}$ for each determinant cut on this event. In particular $\mathbb EY/b_n\to1$. The exceptional two-copy sets will be removed only on bounded rescaled overlaps below.

Put $u_i=(d_i^{x,1})^\top d_i^{x,2}$ and let $\widetilde u_i$ be the angle cosine using projection off $U_i$ alone. They differ by $O(\log^2 n/n)$ on the cuts. We first remove $\max_i|u_i|>1-\alpha$ for sufficiently small $\alpha>0$ depending on the fixed approximation. After hard conditioning, the joint covariance on the free matrices is at least $(1-|r|)/n$ times identity there, by the variational formula for a Schur complement. The noisy projections lower this by at most a constant factor for fixed $\kappa<1$. Tensor with the two-copy correlation matrix. Thus after integrating out all free scores the density on the pins is bounded by
\[
 e^{Cn}\prod_i(1-t^2\widetilde u_j^2)^{-a_i/2},
 \qquad a_i=|I_i^1\cap I_i^2|.
\]
Here we bounded the independent site score densities by constants and both one-copy Gaussian densities below by $e^{-Cn}$ on the cuts before integrating. The estimate follows by restricting the covariance lower bound to pinned coordinates, giving one singular factor per common pin.

Given labels with sizes $k,k'$ on each side, the input probability on the cuts that $1-|\widetilde u_i|<x$ is at most $e^{Cn}x^{(k+k'-a_i-1)/2}$. Indeed projection off $U_i$ is bounded below on the union of the two supports since $2p_b<1$. The original positive directions must then have squared angle $O(x)$. Their densities relative to the two uniform spheres are at most $e^{Cn}$ by bounded input densities and radii $O(\sqrt n)$. The first direction has squared mass $O(x)$ off the intersection, costing $x^{(k-a_i)/2}$ by the beta density, and the second lies in a cap costing $x^{(k'-1)/2}$, up to exponential constants. Empty intersection excludes small angles and a full first intersection requires no first cost. If either symmetric difference exceeds $\delta_0 n$, the exponent remaining on each side after the pin cost is at least $\delta_0 n/5$ for large $n$. Integrating the tails on the two sides therefore costs at most $e^{Cn}(2\alpha)^{\delta_0 n/5}$ up to polynomial factors. If both differences are smaller, use the actual weighted counts. For each first support pair the number of second pairs is at most $(\sum_{h\le\delta_0 n}\binom nh)^2$, each with weight at most $\sup W$. Multiply by $\mathbb EY/b_n^2$. Choosing $\delta_0$ small and then $\alpha$ small proves uniform exponential negligibility.

\subsection{Finite-dimensional Gaussian correction}\label{sec:correct}

We give the expansion on the remaining compact overlap set. In particular we keep errors that might otherwise cost powers of $n$ near zero. Abbreviate $d_i^{x,a}$ by $d_i^a$ in this calculation only. Define
\[
 G_i=\begin{pmatrix}1&u_i\\u_i&1\end{pmatrix},\qquad
 C_i^{ac}=t_{ac}(G_j^{ac}+\omega_i h_j^a h_j^c).
\]
Here $\omega_i$ is the residual variance in entry units of the $P_i$ by $f_j$ block. Denote the covariance in the $E_i^0$ by $P_j$ block by $A_i$ (a two-dimensional row covariance), and the corresponding cross-covariance with the reverse rectangular block along $f_i$ by $b_i$ (a two-vector). These come directly from conditioning the two matched Gaussian columns on the hard and noisy projections. Write $L_i^a$ for the two axis coordinates of $Z_i^a$, in any orthonormal basis of $E_i^0$. In the following covariance identities identity matrices act on the indicated bulk spaces. The block decomposition gives
\begin{align*}
 \operatorname{Cov}(P_i Z_i^a,P_i Z_i^c)&=C_i^{ac} I, &
 \operatorname{Cov}(P_i Z_i^a,P_j Z_j^c)&=r t_{ac} d_i^c(d_j^a)^\top,\\
 \operatorname{Cov}(P_i Z_i^a,L_i^c)&=0, &
 \operatorname{Cov}(P_i Z_i^a,L_j^c)&=t_{ac}h_j^a d_i^c b_j^\top,\\
 \operatorname{Cov}(L_i^a,L_i^c)&=t_{ac}G_j^{ac} A_i+O(\|h\|^2), &
 \operatorname{Cov}(L_i^a,L_j^c)&=O(\|h\|^2).
\end{align*}
In these covariance formulas $Z$ denotes the random standardized score with inputs fixed. The last remainders are quadratic polynomials from the axis block. All coefficients are bounded for fixed approximation. At $h=0$ the bulk covariance dominates $(1-|r|)$ times its block diagonal part by the independent-cell decomposition. Thus all inverses needed on $|u_i|\le1-\alpha$ are bounded for large $n$, including at $|t|=1$.

For a reference calculation make the two sides independent, with bulk covariance $C_i\otimes I$ and independent axis covariance $A_i$ in each copy. Relative to this reference, the likelihood correction uses only $L_i^a$ and the eight scalar projections
\[
 w_{ia l}= (d_i^l)^\top Z_i^a/\sqrt n,\quad
 s_{ia}=w_{iaa},\quad c_{ia}=w_{ia,3-a},\quad l_i^a=L_i^a/\sqrt n.
\]
Indeed the orthogonal complement of the two bulk directions on each side is independent and unchanged. In coordinates $\sqrt n(w,l)$ write $T,T_0$ for the true and reference covariance matrices, and $T_a,T_{0a}$ for the restrictions to observations of copy $a$ (including its projections on \emph{both} directions). Define
\[
 \begin{split}
 \mathcal L(T,T_0;v)
 &=-\tfrac12\log(\det T/\det T_0)
 -\tfrac n2 v^\top(T^{-1}-T_0^{-1})v,\\
 J+nF&=\mathcal L(T,T_0;(w,l))-
 \sum_a\mathcal L(T_a,T_{0a};(w,l)_a),
 \end{split}
\]
where $J$ collects logarithmic determinants and $F$ the quadratic terms after division by $n$. These are explicit fixed-size matrices. For example the true cross block between the projected coordinates $ia l$ and $jc m$ is $r t_{ac}G_i^{lc}G_j^{am}$ and the within-side block is $C_i^{ac}G_i^{lm}$. Thus $\log\mathcal R$ is the reference bulk log pair ratio plus $J+nF$.

Set $h=l=0$ in $F$ and write the resulting function as $F_r(u,c,s;t)$. It has no axis contribution. At $u=0$ the self projections $s$ form two one-copy pairs with correlation $r$, while the other four projections form two independent pairs of correlation $rt$. They are independent of the self projections. Consequently
\[
 F_r(0,0,s;t)=0,\qquad J\big|_{u=h=0}=-\log(1-r^2t^2).
\]
The linear terms of $F_r$ in $(u,c)$ vanish since changing signs of both directions and both scores in the second copy changes $(u,c)$ to $(-u,-c)$ and leaves the density contrast unchanged. The bulk correction vanishes identically for $r=0$. For a small fixed $u_0>0$, the inverse matrices defining $F_r$ at $h=l=0$ are uniformly bounded for $\|u\|\le u_0$, small $|r|$ and even complex $|t|\le 1+\varepsilon_0$ for some $\varepsilon_0>0$, by invertibility at $u=r=0$. For bounded $s,c$, Taylor's formula gives
\begin{equation}\label{eq:pairlocalf}
 |F_r(u,c,s;t)|\le C |r|(\|u\|^2+\|c\|^2).
\end{equation}
Here $C$ can be taken independent of the approximation. We may add cuts on squared score lengths converging to their integrated site expectations, which are uniformly bounded, so the required bound on $s,c$ is uniform.

The errors from the axes satisfy the sharper estimate
\begin{equation}\label{eq:pairaxis}
 F=F_r(u,c,s;t)+O\big(\Delta^2(\|u\|+\|c\|)+\Delta^3\big),
 \qquad \Delta=\|h\|+\|l\|=O(\log n/\sqrt n).
\end{equation}
Here and in this error bound constants can depend on the approximation. To prove it, note that $F$ is smooth and invariant under $(h,l)\mapsto(-h,-l)$ by the displayed covariance blocks. Its degree-two term in these variables vanishes at $u=c=0$. In detail, at $u=0$ the self projections in different copies have zero cross-covariance even for nonzero $h$, and their marginal log quadratic terms cancel. Given the self projections, the means of the axes are the same as in the respective single-copy laws, of order $O(\|h\|)$ in scaled coordinates. Their conditional covariances are the independent $A_i$ blocks plus $O(\|h\|^2)$, so the axis log quadratic difference divided by $n$ is $O(\Delta^4)$. The off-diagonal projections have covariance $O(\|h\|^2)$ with the self projections and $O(\|h\|)$ with the axes, by the orthogonality of the two directions. Given both, the off-diagonal means are $O(\Delta^2)$, while their observed values are zero. This costs $O(\Delta^4)$ in both laws. The same cancellation applies to the reference. This proves the asserted vanishing and hence \eqref{eq:pairaxis} by bounded derivatives. By the evenness in $(h,l)$ the last remainder there is in fact $O(\Delta^4)$; the weaker $O(\Delta^3)$ suffices since $n\Delta^3\to0$. In particular a standalone $O(\log^2 n)$ error is avoided at the central scale.

Write $V_i^a=(y_i^a-\bar y_i)/\sqrt{D_b}$ and $X_i^a=(x_i^a-\bar x_i)/\sqrt{D_b}$ in the remainder of the proof (these are centered site arrays, distinct from the earlier projection axes). Define the other six empirical cross-products
\[
 B_i=(V_i^1)^\top V_i^2/n,\qquad
 H_{ia}=(X_i^{3-a})^\top V_i^a/n,\qquad R=(B,H).
\]
On the cuts
\[
 c_{ia}=\frac{D_b H_{ia}}{\sqrt{D_i^{3-a}D_j^a}}+O(\log^2 n/n),
 \qquad
 \frac{(X_i^1)^\top X_i^2}{n}
 =u_i\frac{\sqrt{D_i^1D_i^2}}{D_b}+O(\log^2 n/n).
\]
For $|u_i|\le1-\alpha$ let
\[
 \mathcal P(a)=\prod_{i,k} R_{t u_j}(a V_{ik}^1,a V_{ik}^2)
\]
using the Gaussian density ratio of \cite[Section 4]{gaussian}. For small $\|u\|$ the reference log pair ratio equals $\log\mathcal P(1)$ up to
\begin{equation}\label{eq:pairref}
 o(n)(\|u\|^2+\|B\|^2)
 +O\big(\log^2 n(\|u\|+\|B\|)\big)+o(1).
\end{equation}
Indeed the bulk reference correlation is $C_i^{12}/\sqrt{C_i^{11}C_i^{22}}=tu_j+O(\Delta^2)$. Its normalization and squared-norm coefficients change by $O(\Delta^2\|u\|+\Delta^4)$ per coordinate. The mixed coefficient changes by $O(\Delta^2)$, multiplying an inner product $O(n|B_i|+\log^2 n)$. Reinstating the axis coordinates and changing the means use the projection cuts on both copies and cost $O(\|u\|\log^2 n)+o(1)$. The deterministic $1+o(1)$ bounds on the length rescalings give the first error in \eqref{eq:pairref}, by $2|u_jB_i|\le u_j^2+B_i^2$. Two missing dimensions in the bulk normalization cost $O(\|u\|^2)+o(1)$.

For the range $u_0\le\|u\|$, $|u_i|\le1-\alpha$, a different estimate keeps the needed choice of $r$ independent of $\alpha$. At fixed $\alpha$ we may drop $h,l$, replace $Z$ by $V$ and restore the missing dimensions in the reference at cost $o(n)$, uniformly in $t$. The true bulk covariance at $h=0$ is between $1-|r|$ and $1+|r|$ times the block diagonal bulk covariance, and their difference has bounded rank. Thus the joint density is bounded above by using the reference precision multiplied by $a^2=(1+|r|)^{-1}$, up to a bounded determinant factor. Each marginal precision is at most $(1-|r|)^{-1}$ times identity. Subtract the individual log densities and use the uniform score length cuts to obtain
\begin{equation}\label{eq:pairfar}
 \log\mathcal R\le \log\mathcal P(a)+C|r|n+o(n).
\end{equation}
Only the $o(n)$ term here needs constants depending on $\alpha$ or the approximation. In particular the coefficient of $n|r|$ has no inverse-angle loss.

\subsection{A summable bound for all eight cross-products}

Insert the usual pair marks of \cite[Section 4]{gaussian} into $\mathcal P(a)$. Explicitly, call the resulting product $\mathcal Q_a$ and multiply the factor at site $ik$ by
\[
 (1-u_i^2)^{(2-J^1-J^2)/4}
 (1-t^2 u_j^2)^{(J^1+J^2)/4}
 R_{u_i}(\sqrt{\lambda D_b} X_{ik}^1,\sqrt{\lambda D_b} X_{ik}^2),
\]
where $J^a$ denotes the site activity. The Gaussian exponent inserted, summed on side $i$, is $o(n)u_i^2+O_\alpha(|u_i|\log^2 n)$ by the inner-product identity above and the length cuts. The remaining normalizations multiply over the two sides to
$\prod_i[(1-t^2u_i^2)/(1-u_i^2)]^{(k+k')/4}\ge1$
by equality of support sizes. For deterministic arguments $u$, before either label equality, the strict averaged scalar tests give
\[
 \log\mathbb E_{\rm sites}\mathcal Q_a(u)\le -\xi_0 n\|u\|^2,
 \quad |u_i|\le1-\alpha,
\]
for a fixed $\xi_0>0$ independent of sufficiently accurate approximations (with the threshold in $n$ allowed to depend on them). Use uniform empirical convergence and convergence through second derivatives near zero. Exact centering gives zero constant and first derivatives. This applies both to $a=1$ and to $a$ of \eqref{eq:pairfar}.

For small $\|u\|$ we use the stronger estimate, for any sufficiently small tilt vector $v\in\mathbb R^6$,
\begin{equation}\label{eq:pairtilt}
 \log\mathbb E_{\rm sites}[\mathcal Q_1(u)e^{n v^\top R}]
 \le -\tfrac12\xi_0 n\|u\|^2+C_0 n\|v\|^2.
\end{equation}
Here the left side divided by $n$ has bounded second derivatives in $(u,v)$ on a fixed small box, uniformly for large approximation indices and small $|r|$. Indeed the absolute kernel derivatives through order two are bounded by a polynomial times $\exp(\delta'\sum_a((X^a)^2+(V^a)^2))$ with arbitrarily small $\delta'$ after shrinking the box, since each tilt multiplies a cross-product. Jensen bounds the reciprocal of the one-site integral by $C\exp(C\delta'(1+z^2+w^2))$ by the same estimate for the log kernel. The shifted and truncated normal bounds used for the scalar pair test therefore apply also to these log derivatives, with an integrable Gaussian envelope. Empirical convergence for each fixed approximation carries these bounds to the arrays. The $v$-gradient at the origin vanishes by independence and exact centering. Taylor in $v$, then the mixed-derivative bound and completion of squares prove \eqref{eq:pairtilt}. Shrink $u_0$ if necessary.

Put $\rho^2=\|u\|^2+\|R\|^2$. In the small range, \eqref{eq:pairlocalf}--\eqref{eq:pairref} imply on the cuts
\[
 \mathcal R\le C\mathcal Q_1(u)
 \exp\{(C_1|r|+o(1))n\rho^2+C_b\rho\log^2 n\}.
\]
The coefficient $C_1$ is independent of sufficiently accurate approximations. All six entries of $R$ are uniformly bounded by the length cuts. On a lattice cell of side $n^{-1/2}$ in $(u,R)$ with $R$-center $R_*$ take $v=\delta_1 R_*$ for a fixed small positive $\delta_1$. Then $-nv^\top R\le-\tfrac34 n\delta_1\|R_*\|^2+C$, and choose $\delta_1$ so that $C_0\delta_1<1/4$. Apply \eqref{eq:pairtilt} at the $u$ vertices. To justify this step, the log of $\mathcal Q_1$ for a fixed sample has pure second derivatives bounded by $C_b n$ on a slightly enlarged small box. Linear interpolation in each coordinate bounds its supremum by the largest vertex log plus a constant. Insert the tilt on the cell, use this interpolation, then drop the cell restriction. Keeping both label equalities costs at most a bounded factor after division by $b_n^2$ by the two-dimensional Fourier bound, since the tilted site label probabilities stay positive uniformly for a fixed approximation. Choose $|r|$ small so the positive quadratic error absorbs less than half the two negative margins. The linear error costs $o(1)$ after completing squares since $\log^4 n/n\to0$. Thus each cell contributes at most $C_b\exp(-c n\inf_{\rm cell}\rho^2)$.

On $\|u\|\ge u_0$ use only the $u$ lattice, \eqref{eq:pairfar} and the test for $\mathcal Q_a$. Choose $C|r|<\xi_0 u_0^2/4$ there, taking $n$ large after fixing $\alpha$. The total is exponentially small. Meshes may be subdivided at the cutoff boundaries, or one may use overlapping compact ranges with a small buffer. Together with the nearly parallel estimate, summing the lattice bounds proves uniform negligibility as $K\to\infty$ after $n\to\infty$ of all terms with $\sqrt n\rho>K$. None of the restrictions on the size of $r$ here depends on how close $\kappa$ must be to one.

\subsection{Analyticity of the limiting rotation kernel}

Under the conditioned site arrays, the eight cross-products $\sqrt n(u,B,H)$ on the cuts converge jointly to a centered Gaussian vector $G=(G_u,G_B,G_H)$. Indeed replace each $u_i$ by $(X_i^1)^\top X_i^2/n$ using the length and projection bounds and tightness of the replacement. For each side the four entries of the limit are the matrix of products in copy order, with covariance
\[
 \mathbb E[\mathcal C\otimes\mathcal C],\qquad
 \mathcal C=D_b^{-1}\operatorname{Cov}_{\pi_b}((x,y)^\top),
\]
in corresponding order. The sides are independent in the limit. Before conditioning, this is the bounded triangular-array central limit theorem. All covariances with the two label differences vanish by centering in the other copy. Fourier inversion preserves the limit, because the perturbation of each site phase is $O(1/\sqrt n)$ and $1-\cos(a+b)\ge(1-\cos a)/2-b^2$ retains the integrable Gaussian majorant on the two rescaled frequencies. The new label restrictions have no other effect on this calculation.

Let $b_{\rm v}=\mathbb E\operatorname{Var}_{\pi_b}(y)/D_b$, and define
\[
 A_t(G)=\sum_i\{tG_{u,j}G_{B,i}
   +t^2(1/2-b_{\rm v})G_{u,j}^2\}
 +\tfrac12\,\partial^2_{(u,c)} F_r(0,0,\zeta_b\mathbf1;t)
  [(G_u,G_H),(G_u,G_H)] .
\]
On fixed bounded $\sqrt n\rho$ the density ratios are bounded by a constant depending on $K,b$, by the expansion before the insertion of the marks. Hence the exceptional sets of the determinant argument have negligible contribution. Expanding $\log\mathcal P(1)$ to second order, using \eqref{eq:pairaxis} and \eqref{eq:pairref}, and then removing the cutoff by the lattice bound, gives along every $t_n\to t$ with $|t_n|<1$ the limit
\begin{equation}\label{eq:pairlimit}
 \mathbb E YY'/b_n^2\ \longrightarrow (1-r^2t^2)^{-1}\mathbb E e^{A_t(G)} .
\end{equation}
The Hessian is evaluated at the limiting self projections because the zeroth and first terms vanish there for \emph{every} $s$. Bounded cutoffs can use continuity radii of the Gaussian norm. In particular no independent-copy angle formula is assumed for the ordinary game.

For clarity, this limit has a bounded holomorphic extension to a disk of radius greater than one. Write $G=C_G^{1/2}g$ for a standard real Gaussian $g$, and $A_t(C_G^{1/2}g)=g^\top D(t)g/2$ with $D(t)$ complex symmetric. The limiting expression on the real interval is $(1-r^2t^2)^{-1}\det(I-D(t))^{-1/2}$, with the branch equal to one at zero. At $r=0$ and the untruncated independent scalar law the extra Hessian vanishes. With
\[
 a=\mathbb E\mathcal C_{11}^2,\quad b'=\mathbb E\mathcal C_{12}^2,
 \quad c'=\mathbb E\mathcal C_{22}^2,\quad
 H'=a(1-2b_{\rm v}+c'),
\]
Gaussian regression of $G_B$ on $G_u$ gives
$\det(I-D(t))=\prod_{\pm}(1-t^2(\sqrt{H'}\pm b')^2)$.
Indeed the residual two-dimensional precision has diagonal $1-t^2(H'-(b')^2)$ and off-diagonal $-2tb'$. By the independent strict stability condition $\sqrt{H'}+b'<1$. The determinant is therefore nonzero on some closed disk of radius greater than one. Take this disk inside the analytic neighborhood for the finite matrices above. By uniform convergence of the site moments to their independent values as $r\to0$ and as the approximation improves, and the analytic $O(|r|)$ Hessian bound, the same nonvanishing holds there for all sufficiently small $|r|$ and sufficiently accurate approximations. On the real interval the precision remains positive by continuity from zero. This proves the extension, using the square root on the disk. For each fixed $n$ the actual kernel is continuous up to $t=\pm1$ by $L^2$ continuity of Gaussian rotation and the finite bound on the count. Thus the sequential convergence also gives uniform approximation on the closed real interval.

Apply Lemma~\ref{lem:rotation} to $Y/b_n$ conditionally on the fields. It gives $Y\ge b_ne^{-n\delta}$ with probability tending to one. Dividing by the maximum weight yields at least $\exp(n(s_b-3\delta-o(1)))$ retained equilibria. Transfer this game-only count and support event from the auxiliary law to the ordinary law. Taking the approximation sufficiently accurate and $\delta$ sufficiently small proves the theorem.
\end{proof}

\section{A sharp upper bound under the two projections}
\label{sec:correlated-upper}
\begingroup
\newcommand{\upE}{\mathbb E}
\newcommand{\upR}{\mathbb R}
\newcommand{\upip}[2]{\langle #1,#2\rangle}
\newcommand{\upav}[1]{\langle #1\rangle}
\newcommand{\upM}{\mathsf M}
\newcommand{\upQ}{\mathsf Q}
\newcommand{\upA}{\mathcal A}
\newcommand{\upG}{\mathcal G}
\newcommand{\upF}{\mathcal F}
\newcommand{\upB}{\mathcal B}
\newcommand{\upD}{\mathcal D}

The four variables of \cite[Theorem 9]{gaussian} alone need not determine
the likelihood in a correlated game. We keep the extra moments in the
likelihood, then impose their values by exponential tilting. This gives
strict curvature in the new variables even at independence. In particular
the argument below never applies a box bound computed at zero to a box
at a different payoff correlation.

\paragraph{Normalization and hypotheses.}
Use $q+D=1$, $B=\sqrt q$, $T=\sqrt\mu$, $Z=c/B$, $H=h/T$,
$\upM=m/B$, $\upQ=-\psi/T$ and $\theta=r\chi$. Here $B$ is
a scalar, distinct from the payoff matrix. Use $p_*,\nu_*$ for the
activity and tie of the selected scalar law at the current $r$.
Thus $\phi=\tfrac12\log p_*$, and
\[
 g=c+D\psi+\theta m,\quad l=h-\lambda m+\theta\psi,\quad
 A=\upE Hm=TD+\theta\eta/T,\quad z_0=B+A .
\]
Expectations involving sampled $x,y$ include their scalar law.
All that is needed here from the scalar construction is continuity at
zero, the moment equations, and the stated two-ray density.
Write $S=2\upE\log K$ for this branch.
The field pairs on the two sides are independent, each with the
specified within-side covariance. Their empirical scalar products
use $\upip{a}{b}=a^\top b/n$ and $|a|_n^2=\upip{a}{a}$.
Write $P_a$ for the projection perpendicular to $a$.

We consider the law of $M_{12},M_{21}$ given the fields, obtained
by conditioning the ordinary, scaled Gaussian pair on
\begin{equation}\label{up:projections}
 M_{ij}m_j=g_i,\qquad M_{ij}^\top\psi_i=l_j,\qquad j=3-i .
\end{equation}
In this display the finite-sample vectors are understood to include
the normalizations and compatibility corrections of the auxiliary law at
full projection strength. In fact the proof allows any such compatible
vectors differing from the displayed site functions by $o(1)$ in
$|\cdot|_n$ on typical fields. The equalities are exact for the corrected
vectors. We may take $|m_i|_n=B$, $|\psi_i|_n=T$ by rescaling both
sides of each equality. The limit satisfies
$\upE\psi g=\upE ml$ by Gaussian integration by parts.

\begin{proposition}[Upper bound and localization]\label{up:prop}
Use the strict exterior comparisons and the local and global
inequalities proved, with computer assistance, in \cite[Sections 7.2, 7.4--7.6]{gaussian} for the selected
independent root, including the negative definite Hessian at the
center of \cite[Lemma~10]{gaussian}. For all sufficiently small $|r|$ the following
holds. In the law \eqref{up:projections}, the count retained by the
cuts below has normalized log at most $S+\varepsilon$ with probability
tending to one, for every $\varepsilon>0$. With the one-way transfer
for this law, the same bound holds in the ordinary game for the
\emph{total} count. Moreover the ordinary count outside any fixed
neighborhood of the target support fraction, either threshold, or
the target values of finitely many bounded, label-wise Lipschitz
empirical tests of $(J,x,y)$ is at most $\exp(n(S-c_0))$ with
probability tending to one, for some $c_0>0$.
\end{proposition}

\paragraph{Exterior and compactness.}
Use $|x_i|_n=1$, $y_i=M_{ij}x_j$, $\nu_i=\max y_i$ and
$P=k/n$ for the realized common support fraction. Retain
\[
 .26\le P\le.36,\qquad .63\le\nu_i\le.98,
 \qquad \upav{x_i}\le.492.
\]
For the ordinary law, the unconditioned joint counting identity
bounds the extra log density per site on the ties by
$C|r|P(\nu_1^2+\nu_2^2)+O(1/n)$ for $|r|\le1/2$,
since each unit direction has coordinate sum at most $\sqrt k$. Indeed the cross covariance of the two score vectors is $r x_1x_2^\top$, so inactive scores are independent of all others and only the $2k$ active scores carry a rank-one correlation.
The determinant bound costs $o(n)$ in log relative to independence
for bounded ties, uniformly in the directions. Indeed the conditional centered
tangent columns in each matrix have covariance bounded by the
identity. The conditional mean before row projection has rank
at most one with norm at most $C\sqrt k(|\nu_1|+|\nu_2|)$,
so expansion in that column costs only a polynomial in $n$ and
$1+|\nu_1|+|\nu_2|$ by the centered minor second moment and
Cauchy--Schwarz. For $k=1$ the tangent is empty.
Thus the estimates of \cite[Section 7.2]{gaussian} persist for small
$|r|$. To see uniformity first choose a fixed large $L$ and bound
the integral where either $|\nu_i|>L$ by keeping a Gaussian tail
$\exp(-k\nu_i^2/8)$ for integration and dropping the off-support
probabilities. The resulting exponential rate is bounded by
\[
 \sup_{0\le P\le1}\{2H_{\rm bin}(P)-P L^2/8\},
\]
which tends to zero as $L\to\infty$ ($H_{\rm bin}$ is binary entropy).
On the remaining compact interval the perturbation is $O_L(|r|)$.
The strict comparisons below $.27701$, $.27692$ and $.27627$ at
zero therefore give a discarded expected count below $e^{.2771 n}$
for sufficiently small $|r|$ and large $n$.

In the auxiliary law mark both operator norms by a sufficiently large
constant $C_1$. This costs $o(1)$ in probability. The conditional
mean matrices have bounded Frobenius norm by the projection calculation
below. Every centered bilinear form on Euclidean unit vectors has
variance at most $1/n$ by conditioning, so a fixed net gives the claim.
Define
\[
 b_i=\upip{\upM_i}{x_i},\quad a_i=\upip{H_i}{x_i},\quad
 d_i=1-b_i^2,\qquad s_i=(b_i+a_i-z_0)/2 .
\]
Here uncorrected positive $\upM_i$ can always be used for binning.
The corrected moments have the same limits uniformly on the cuts.
As in \cite[Section 7.3]{gaussian}, $\upE\upM>.847$ at zero with
strict slack, and $H$ is standard normal. Cauchy--Schwarz applied
after subtracting means, and the two half-normal second moments, give
$0\le b_i\le .88$, $|a_i|\le .71$, $-.71\le s_i\le .46$
on typical fields for sufficiently small $|r|$.
In particular $d_i$ is bounded below. We will repeatedly use the
compatibility relation
\begin{equation}\label{up:compat}
 \upip{\psi_i}{y_i}=\upip{l_j}{x_j}.
\end{equation}

\subsection{Gaussian cost with redundant observations removed}

All statements about smooth functions of moments in what follows
refer to limiting Gram entries. The same calculations apply at
finite $n$ with the actual corrected inputs. Define
$e_j=(x_j-b_j\upM_j)/\sqrt{d_j}$ for normalized $\upM_j$.
For each matrix $U$ take the list of observations
\[
 \upA_{ij}U=(U\upM_j,\ P_{\upM_j}U^\top\upQ_i,\
               P_{\upQ_i}Ue_j).
\]
Use the full space for the first block and the indicated perpendicular
spaces for the other two. The first two blocks comprise the base list.
With Frobenius metric on matrices and empirical metric on the vector
spaces, this map is a coisometry. Its adjoint sends $(u,v,w)$ to
$u\otimes\upM_j+\upQ_i\otimes v+w\otimes e_j$, where
$u\otimes v=uv^\top/n$. The three terms are orthogonal.
For the two lists together let $\upA$ be their direct sum and let
$\mathcal T$ swap the two matrices and transpose each. Write
\[
 C=I+r\upA\mathcal T\upA^*,\qquad
 C_b=I+r\upA_b\mathcal T\upA_b^* .
\]
These are the ordinary Euclidean observation covariances.
Their eigenvalues lie between $1-|r|$ and $1+|r|$, even if
$e_j$ belongs to the span of $m_j,\psi_j$. For the observed values
\[
 u_{ij}=\left(g_i/B,\ -P_{\upM_j}l_j/T,\
       P_{\upQ_i}(y_i-b_j g_i/B)/\sqrt{d_j}\right)
\]
use $u$ for the concatenation and $u_b$ for its base part. Define
\begin{equation}\label{up:cost}
 \upF=\tfrac12\upip{u}{C^{-1}u}
            -\tfrac12\upip{u_b}{C_b^{-1}u_b}.
\end{equation}
The two terms are the minimum Gaussian energies for the full and
base lists, respectively. The corresponding matrix minimizer is
$(I+r\mathcal T)\upA^*C^{-1}u$ and likewise for the base.

For the determinant in the conditional density put
\[
 d'_j=d_j\left(1-
 \frac{r^2\upip{e_j}{\upQ_j}^2}
      {1-r^2\upip{\upM_j}{\upQ_j}^2}\right).
\]
Choose an orthonormal basis of the subspace on side $i$ perpendicular to
$\{\upM_i,\upQ_i,e_i\}$. In each such direction the observations
$M_{ij}\upM_j$, $M_{ji}^\top\upQ_j$ and $M_{ij}e_j$
have covariance
\[
 \begin{pmatrix}1&r\upip{\upM_j}{\upQ_j}&0\\
 r\upip{\upM_j}{\upQ_j}&1&r\upip{e_j}{\upQ_j}\\
 0&r\upip{e_j}{\upQ_j}&1\end{pmatrix}
\]
per coordinate, independently of every other such triple and of the
remaining observations. Take the Schur complement of the first two
coordinates and restore the factor $d_j$. Only a bounded number of
coordinates remain and their conditional eigenvalues are bounded
above and away from zero. Hence, relative to Euclidean measure on
the two affine score hyperplanes \eqref{up:compat}, the conditional
log density divided by $n$ is
\begin{equation}\label{up:G}
 \upG=-\tfrac12\sum_j\log(2\pi d'_j)-\upF+O(1/n).
\end{equation}
We henceforth omit the $O(1/n)$ in the definition of $\upG$.

Besides $b_i,a_i$, keep the following seven moments on each side,
using the following averages of site functions.
\begin{equation}\label{up:extra}
 z_i=\upav{f_i},\qquad f=(Zx,\psi x,Zy,Hy,my,y^2,xy).
\end{equation}
Here $z_i$ denotes a vector of moments.
These data determine the Gram matrices of $(Z,H,m,\psi,x,y)$
by \eqref{up:compat} and $|x|_n=1$, after field-only moments are
replaced by their expectations. All entries lie in a fixed compact
set on the mark. Formula \eqref{up:cost} is smooth in these entries
for small $|r|$, with uniform convergence of two derivatives as
$r\to0$. One direct verification expands $C^{-1}$ in powers of
$-r\upA\mathcal T\upA^*$. On vectors expanded in the six listed
generators on each side, a single multiplication acts on their
coefficients by a matrix of fixed order built from inner products
and the bounded factors $d_j^{-1/2},B^{-1},T^{-1}$. Its norm and
two derivatives are uniformly bounded on a compact enlargement.
The power series and its first two derivatives converge uniformly
there for sufficiently small $|r|$. The argument uses no inverse of
a Gram matrix and supplies an extension to infeasible moments.
The same reasoning applies to $C_b$. It also shows that the
finite-sample corrections change the normalized cost by $o(1)$
uniformly. At $r=0$ the base observations drop out of the third
block, and \eqref{up:compat} gives
$\upip{\upQ_i}{y_i-b_j Z_i}=-a_j$. Consequently
\begin{equation}\label{up:ref}
 \upG_0=\sum_{ij}\left\{
 \upav{\log\gamma_{b_jZ_i,d_j}(y_i)}+\frac{a_j^2}{2d_j}\right\}
\end{equation}
equals $\upG$ there as an identity in the extended moments.
At nonzero $r$ use the same expression as a reference function
with the current field moments. The difference $\upG-\upG_0$
then tends to zero uniformly with two derivatives.

\subsection{A finite-dimensional upper test}

On the two rays put
\[
 C_*(x,y)=\frac{\theta}{D}x(y-c)-\frac{\theta^2}{2D}x^2,
 \qquad
 \Delta=\upG-\upG_0-\sum_i\upav{C_*(x_i,y_i)}.
\]
Use $w=b_j$, $a=a_j$, $s=s_i$, $d=1-w^2$, $v=\nu_i$ on side $i$.
Take real multipliers $R_i$, $\Lambda_i>0$ and $t_i\in\upR^7$.
The parameter $t_i$ is unrelated to any noise correlation. For each field pair
let $K_i'$ integrate the following density with respect to length
on the active and inactive rays $x>0,y=v$ and $x=0,y<v$.
\begin{equation}\label{up:tilt}
 \gamma_{wZ+dR_i\upQ,d}(y)
 \exp\left\{ C_*(x,y)-\Lambda_i x^2/2+
 [TH+s(\upM+H)]x+\tfrac12 J\log P+t_i\cdot f\right\}.
\end{equation}
For bounded multipliers with $\Lambda_i$ bounded away from zero,
small $|t_i|$ and small $|r|$ these are truncated Gaussian integrals
with uniformly positive precisions. Write
\[
 u_j'=\upip{\psi_j}{x_j}-b_j\eta/B.
\]
Integration by parts gives $\upE\psi Z=-B\lambda+\theta\eta/B$,
so \eqref{up:compat} implies
$\upip{\upQ_i}{y_i-b_jZ_i}=-a_j-\theta u_j'/T$
in limiting moments. Define
\begin{align}
 \upB={}&\Delta+\sum_{ij}\left\{
 \frac{\Lambda_i}2-s_i z_0-s_i^2-Ta_j
 -\frac{(b_j+a_j-z_0)^2}4
 +\frac{(a_j+d_jR_i)^2}{2d_j}\right.\notag\\
 &\hspace{26mm}\left.
 +R_i\theta u_j'/T-t_i\cdot z_i
 +\upE\log K_i'-P/2\right\}.\label{up:test}
\end{align}
For a closed subset of the compact moment and threshold region
the supremum of any continuous choice of this bound, or a pointwise
strict bound obtained with local choices, controls the conditional
log first moment divided by $n$ up to $o(1)$, in the latter case
with arbitrarily small fixed slack.

\begin{proof}[Derivation of the test]
For any active support there is an inactive coordinate on which
$|\upQ_i|$ is bounded away from zero and all the field variables
used in \eqref{up:tilt} are bounded. At independence a set of
probability strictly greater than $.36$ has this property because
$\psi$ is real analytic and nonzero almost everywhere. The property
persists by continuity and the law of large numbers, even with
$o(1)$ empirical-norm changes. The same argument using $m>0$
applies to each input support. On active rows and columns the
conditional matrices have a joint density, because the independent
Gaussian covariance restricted to the unfixed subspace is positive
definite there after compression. Explicitly the homogeneous
subspace consists of pairs of matrices
$P_{\psi_i}U_{ij}P_{m_j}$, and both endpoint projections are
surjective after restriction to the active coordinates, by the
inactive coordinates just found. The correlated precision is positive
definite on this same subspace. Thus the marked sphere counting
formula is valid. On each side solve \eqref{up:compat} for the
selected inactive score. The hyperplane measure changes by a factor
$O(\sqrt n)$. The omitted inactive integrand of \eqref{up:tilt}
is bounded above at every score, and its integral is bounded below
by a positive constant on the selected field range.

For completeness, conditional on all scores and projections, on
each side take the subspace spanned by $m_i,\psi_i,x_i$. The
blocks of the two matrices mapping between the two perpendicular
complements are independent of the observations and of all the
other blocks jointly, by Gaussian orthogonality. They remain
correlated with one another. Each marginal is a projected Gaussian
matrix with contraction covariances and variance scale $1/n$.
The omitted part on each edge has rank at most six and bounded
norm on the mark. Compressing to the sphere tangent and projecting
off the constant on the active rows preserves these bounds. Condition
on the omitted parts, drop the mark after keeping their norm bound,
and rotate each deterministic part to diagonal form. Expanding in
its boundedly many singular values uses centered minors of size $j'$
with second moments at most $j'!\, n^{-j'}$, by the determinants
of the two covariance contractions. The mean square bound for
each Jacobian, including its constant column, is thus at most
$n^{O(1)}k(k-1)!n^{-(k-1)}$. Cauchy--Schwarz bounds the absolute
product by $\exp\{nP(\log P-1)+o(n)\}$. Independence of the two
remaining blocks is unnecessary.

Now replace the log score density by \eqref{up:ref} plus
$\Delta+\sum_i\upav{C_*}$. The shift of the Gaussian center in
\eqref{up:tilt} costs $R_i(a_j+\theta u_j'/T)+d_jR_i^2/2$.
Restoring the strategy tilt costs
$\Lambda_i/2-Ta_i-s_i(b_i+a_i)$.
Adding and subtracting $Ta_i+(b_i+a_i-z_0)^2/4$ in the sum
gives the first line of \eqref{up:test}. The seven moment tilts cost
$-t_i\cdot z_i$. The factor $\sqrt P$ on each active coordinate
cancels the $P\log P$ part of the determinant exponent. Dropping
the support-size restriction in the remaining positive sum gives
the product of the site integrals.

More precisely, first partition the moment and threshold ranges
into bins of sufficiently small fixed mesh and freeze the parameters
in each bin. All restored costs vary by a modulus tending uniformly
to zero, using the mark and the preceding Gram formulas. The same
holds for the normalized sums of log integrands, by the quadratic
bounds on their coefficients and bounded empirical second moments.
For a changing tie, the active score is replaced by its binned
value and the inactive integrals can be extended to the top of
the bin. Their log changes are bounded per coordinate by the mesh
times $C(1+Z^2+H^2)$ by the normal Mills bound. After solving out
the inactive coordinate its factor is controlled as above. At fixed
active scores the remaining free strategy factors are independent
of the inactive scores. A radial thickening by a factor between
$1$ and $1+1/n$ changes the strategy exponent by $O(1)$, so the
sphere integral costs at most a polynomial times the positive
orthant integral. The fields in the site integrals are the
uncorrected site functions, with the corrections already absorbed
in the restored costs. Empirical log integrals converge uniformly
on compact admissible parameter sets by finite nets and polynomial
Gaussian envelopes for the first derivatives. Such envelopes,
also through order two, follow by writing the two ray integrals
as truncated normals with locations of at most linear growth and
precisions bounded above and away from zero. A finite subcover
suffices whenever the multipliers are chosen pointwise with a
strict margin. There are at most $n$ support sizes. These arguments
justify the claim after shrinking the mesh.
\end{proof}

\subsection{Why the correlated center is stationary}

At the target take both sides at the moments of the selected law,
so $b_i=B$, $a_i=A$, $s_i=0$, $\nu_i=\nu_*$,
$z_i=z_*:=\upE f$, $P=p_*$. Use $\Lambda_i=\lambda$,
$R_i=0$, $t_i=0$. The normalized density \eqref{up:tilt} is then
exactly $\pi$. In this subsection use population inner products.
Let $\delta=x-m$, $\xi=y-g$, $a^\circ=(\xi-\theta\delta)/D$.
These three vectors are orthogonal to every field function.
Direct differentiation of the ray integrals gives
\[
 \upE\delta^2=D,\quad \upE\delta a^\circ=\chi,\quad
 \upE(a^\circ)^2=1/D-\lambda.
\]
With $(\alpha,\beta)^\top=\operatorname{Cov}(c,h)^{-1}(c,h)^\top$,
the base energy minimizer on edge $ij$ is
\[
 L_{ij}=\alpha_i\otimes m_j+\psi_i\otimes\beta_j
      +r m_i\otimes\alpha_j+r\beta_i\otimes\psi_j .
\]
Indeed the four pairings of $\alpha,\beta$ with $m,\psi$ are
$\chi,-\lambda,D,\chi$ in that order by integration by parts.
They verify both constraints. The displayed pair of matrices belongs
to the covariance image of the constraint adjoint, which proves
minimality by strict convexity. For the full list add
\[
 W_{ij}=a_i^\circ\otimes\delta_j+r\delta_i\otimes a_j^\circ .
\]
This preserves both base projections and maps $\delta_j$ to
$\xi_i$ since $r\chi=\theta$. The adjoint criterion holds again
using $M_{ij}\delta_j=\xi_i$ as the extra constraint, with
multiplier $a_i^\circ$. Thus the additional energy per side is
$\upE\xi a^\circ/2=(1-D\lambda+\theta\chi)/2$, while
$d'_j=D$.

One can equivalently write \eqref{up:test} as
\begin{equation}\label{up:envelope}
 \upG+P(\log P-1)+
 \sum_i\left\{\upE\log K_i'-\upav{\log k_i'}\right\},
\end{equation}
where $k_i'$ is the unnormalized integrand in \eqref{up:tilt}
and its log average uses the prescribed moments and activity $P$.
At the target this value is $2\upE\log K=S$. Indeed the score
log density per side is
$-\tfrac12\log(2\pi D)-(1-D\lambda+\theta\chi)/2$,
and the constant terms after subtracting the site log density
and adding half the determinant exponent cancel by
$\lambda=p_*+D\mu+2\theta\eta+\theta\chi$.
This last identity follows by integrating the derivative of
$x k_i'$ on the active ray at the target.

For the first variation, all changes of integrand parameters cancel
between the last two terms of \eqref{up:envelope} at fixed moments,
by the log partition identity. The moving tie needs a separate
check. In the polynomial log integrand keep $y$ as a moment variable,
so there is no explicit tie term. The derivative of the log integral
with respect to its moving tie at the target is $-\psi$, whose
expectation is zero. This follows by translating the score on both
rays. The explicit activity derivative $-2\phi$ cancels $\log p_*$.
In particular all multiplier derivatives vanish.

To differentiate \eqref{up:G} in $x,y$ use tangent variations
preserving $|x_i|_n=1$ in population notation and \eqref{up:compat}.
The determinant term contributes $-\upip{\delta_i}{dx_i}/D$
on each side since $\upip{e_i}{\upQ_i}=0$ there. Differentiating
the minimum energy gives
$\sum_{ij}\upip{a_i^\circ}{dy_i-(L_{ij}+W_{ij})dx_j}$.
Indeed the base constraints are fixed and differentiation of the
last constraint gives this expression against its multiplier.
The minimizing matrices vary smoothly by the reduced observation
formula. Since
$(L_{ji}+W_{ji})^\top a_j^\circ=(1/D-\lambda)\delta_i+
\theta a_i^\circ$, the gradient pair of $\upG$ is
\[
 (-\lambda\delta_i+\theta a_i^\circ,\ -a_i^\circ).
\]
Subtracting the gradient of $\log k_i'$ at the target leaves precisely
$(-l_i,\psi_i)$. Summed over the two sides this vanishes on
\eqref{up:compat}.

This calculation tests all the moment directions, including those
which need not arise from a probability distribution on the rays.
Indeed $Z,H,m,\psi$ are linearly independent at zero. Hold $c$
fixed and let $h\to-\infty$ in a putative relation, valid everywhere
by continuity and full Gaussian support. The coefficient of $H$
vanishes since $m\to0$ and $\psi$ tends to the negative normal
density-to-CDF ratio divided by $\sqrt D$, a nonzero function
at $c=0$. Taking $c=0$ and then arbitrary $c$ eliminates the
coefficients of $\psi$ and $Z$, and $m>0$ finishes the argument.
This independence persists by continuity. The residual Gram matrix
of $\delta,\xi$ is positive definite since the conditional law
charges two nonparallel free rays. Thus near the target one can
realize arbitrary nearby moments in \eqref{up:extra} and $b_i,a_i$
by varying the projections of $x,y$ on the four field vectors,
then a smooth Cholesky factor on a fixed orthogonal two-plane,
using \eqref{up:compat} for the omitted moment. The polynomial
log average in \eqref{up:envelope} extends to these realizations.
This proves stationarity without an assumption about a Hessian
in redundant coordinates.

\subsection{Absorbing the extra moments and excluding the boundary}

At $r=0$, $t_i=0$, the two summands in \eqref{up:test} are the
fixed-support objectives of \cite[Section 7, Theorem 9]{gaussian} with the four
variables $(s_i,b_j,a_j,\nu_i)$. Here $\Delta=0$. At any
point of this box away from its designated center, the strict
independent upper bound supplies a choice of $\Lambda_i,R_i$.
Near the center choose the two affine multipliers of
\cite[Lemma 10]{gaussian}, translated to the current center.
For $X=(s_i,b_j-B,a_j-A,\nu_i-\nu_*)$ set
\begin{align*}
 \Lambda_i&=\lambda+(.98095937,-.04303935,.11294804,-.26443644)X^\top,\\
 R_i&=(.28955848,.74083061,-2.81498894,-.52359535)X^\top.
\end{align*}
At zero correlation the tangent in $\sqrt P$ of the log partition
at $p_*$ bounds each fixed-support expression above by
\[
 V(X)-\tfrac12\left(\sqrt P-\upE\Pi(X)/\sqrt{p_*}\right)^2.
\]
Here $V$ is the smooth quadratic relaxation in the proof of
\cite[Lemma 10]{gaussian}, and $\Pi(X)$ is the site activity at
$p_*$ for the chosen multipliers. This follows by completing
the square after using affinity of $K_i'$ in $\sqrt P$.
The upper bound touches at the target. Since the difference of the two sides has a local maximum at the center, the Hessian of the bound is at most that of the majorant there. The strict
negative Hessian of $V$, proved with computer assistance in \cite[Lemma~10]{gaussian} (part of (H)), there gives strict negative curvature
in all the old variables $b_i,a_i,\nu_i,\sqrt P$ jointly.
Indeed the two $X$ vectors recover both $b_i,a_i$ and both ties,
and when these increments vanish the negative square controls
the remaining support direction.

Now take $t_i=\varepsilon_0(z_i-z_*)$ with small \emph{positive}
$\varepsilon_0$. At zero correlation, writing $z$ for the concatenated
extra moments, the new diagonal Hessian block at the center equals
$-2\varepsilon_0 I+O(\varepsilon_0^2)$ and the mixed block is
$O(\varepsilon_0)$. The old block is unchanged. These facts follow by
differentiating $\sum_i(\upE\log K_i'-t_i\cdot z_i)$ since only
the tilt depends on $z$ at independence. The Schur complement is
therefore strictly negative for sufficiently small fixed
$\varepsilon_0$. All second derivatives are continuous near the center
by the finite-moment expansion and the truncated Gaussian bounds
above. Consequently there is a fixed neighborhood and some
$r_0>0$ on which the Hessian remains strictly negative about the
moving center for $|r|<r_0$. Stationarity and its exact value
give a strict local maximum $S$.

On the rest of the compact region argue first at $r=0$.
If either old tuple differs from its center, use the strict choice
above with $t_i=0$, using the central multipliers when appropriate
on the other side. If both are centered but $P\ne p_*$, use the
strict square. If all these variables are centered and
$z_i\ne z_*$ for some side, the derivative in $t_i$ at zero equals
$z_*-z_i$, so a small multiple of $z_i-z_*$ gives a strict decrease.
Each strict comparison persists for fixed multipliers in an open
neighborhood in the moments and in $r$. A finite subcover of the
complement of a smaller central neighborhood gives a uniform margin
for sufficiently small $|r|$. Equivalently, any escaping sequence
as $r\to0$ would have a subsequence converging to one of the
strictly excluded points. The argument gives an existence interval.
It supplies no numerical radius; in particular we do not bound the perturbation by any interpolation margin of \cite{gaussian}.

Conditional Markov and removal of the norm mark prove the auxiliary
bound. The retained count now depends only on the matrices, so
one-way transfer and the ordinary exterior estimate give the
total upper bound. Strictness on closed sets away from the center
already yields the asserted exponential support and threshold
localization. For a bounded test $F$ Lipschitz on each label, an
upper deviation of size $a>0$ on one side allows multiplication
of the restricted integrand by
$\exp\{u\sum_k(F_k-\upE F-a)\}$, $u>0$. The derivative of the
modified bound at $u=0$ at the center is $-a$. The modification
is continuous in a neighborhood, and the binning argument still
holds by boundedness and the Lipschitz property. Use this choice
near the center and the strict unmodified bound elsewhere. Replacing
$F$ by $-F$ handles the other tail, and finite unions preserve a
strict gap. This proves Proposition~\ref{up:prop}. A matching lower
bound converts the count estimate to an exponentially small fraction
within a typical game. No weighting of games is involved.
\paragraph{An explicit curvature obstruction for the chosen extra tilts.}
The size of the local argument depends on its multipliers. Keep the
affine choices above and fix the coefficient $\varepsilon_0$ in the
seven extra tilts. With all old variables centered, vary only the two
moments $\upip{x_i}{y_i}$ by $u$ and $\operatorname{sign}(r)u$,
respectively, for $r\ne0$. This direction is realizable by the Cholesky construction at the end of the stationarity argument above, so the failure concerns the bound on realizable moments, not only on formal ones. The residuals $\delta_i,\xi_i$ stay
perpendicular to the field vectors. The observations on the
perpendicular blocks therefore reduce to two correlated scores
of variance $D$. Their only varying contribution to $\upG$ is
\[
 \frac{r v_1v_2-r^2(v_1^2+v_2^2)/2}{1-r^2},
 \qquad v_i=\upip{\delta_i}{\xi_i}/D .
\]
The unperturbed reference and the subtracted Gaussian tilt are
constant or affine on this line. As $xy=\nu_* x$ on the two rays,
the averaged conditional variance of $xy$ is $\nu_*^2D$. It follows
that the second derivative of \eqref{up:test} at $u=0$ is exactly
\[
 \frac{2|r|}{(1+|r|)D^2}-4\varepsilon_0+2\varepsilon_0^2\nu_*^2 D .
\]
Since $D<1$, for $0<\varepsilon_0<1/4$ the local maximum test must
fail by $|r|=2\varepsilon_0/(1-2\varepsilon_0)$ if the branch extends
that far. For example $\varepsilon_0=1/100$ makes $1/49$ a ceiling
for this choice. This is a necessary restriction on a specific
upper bound. It gives neither a certified interval up to that
ceiling nor evidence of a transition of the typical exponent.

\endgroup

\section{Matching the bounds and interpreting the law}\label{sec:synthesis}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Work first at $D=1$ with the root supplied by Theorem~\ref{thm:scalarresponse}. A common multiplier $a>0$ sends $(x,y,c,\nu)$ to $a(x,y,c,\nu)$, $(h,\psi)$ to $(h,\psi)/a$, $(q,D)$ to $a^2(q,D)$ and $(\mu,\lambda)$ to $(\mu,\lambda)/a^2$. Both rays have one free differential so $K$ is unchanged, as are $p,\chi,\eta$. In particular one can use $a=(q+D)^{-1/2}$ for the upper bound. In all normalizations $u=m/\sqrt q$, $v=\psi/\sqrt\mu$, and the field correlation is $r\ell$ for $\ell=\eta/\sqrt{q\mu}$. The two outputs have linearly independent second moments since $m>0$, $\mathbb E\psi=0$ and $\mu>0$. The regularity in Theorem~\ref{th:ct} follows from the conditional moment estimates in Section~\ref{sec:scalarbranch}. First derivatives are combinations of second moments and constants.

At zero, both mixed entries of the map derivative equal $m_c$. Hence $\sqrt{A_0D_0}+B_0$ is the stability quantity of (11) in \cite{gaussian}, less than $.576$. For example at $D=1$ the two diagonal entries are $\sqrt{q/\mu}\,\psi_c$ and $\sqrt{\mu/q}\,m_h$, which cancel each other's units in the geometric mean. Continuity and the strict margin give \eqref{eq:ctbalanced} for the exact map at $\kappa=1$. With the triangular normalization of Section~\ref{sec:corrtransfer}, the right sides of \eqref{eq:ctproj} give \eqref{up:projections} after undoing the scales, up to empirical errors tending to zero. In particular the omitted component along $U_j$ is prescribed by the first constraint. Its difference from the nominal one divided by $\sqrt n$ tends to zero because $\mathbb E\psi g=\mathbb E ml$ and the empirical moments converge. This justifies use of Proposition~\ref{up:prop}.

For the lower bound Lemma~\ref{lem:approx} restores both centering identities and gives the correct covariance $r\kappa\ell$ at every fixed cutoff. It preserves the determinant and density margins in Theorem~\ref{th:ct}. The strict pair estimate \eqref{eq:Quniform} includes the small change of score scale in \eqref{eq:pairfar}. We can therefore intersect the neighborhoods of zero from the scalar construction, transfer, uniform pair bound, Theorem~\ref{th:paircorr} and Proposition~\ref{up:prop}. They contain a common open interval. In particular the angle cutoff, which may be arbitrarily small for a very accurate bounded approximation, does not determine the permissible $r$. This is the role of the uniform coefficient in \eqref{eq:pairfar}. The determinants at the two ends of the rotation are controlled before using analyticity.

Fix $r$ in this interval, then the desired error, then the bounded approximation and determinant slack, and only then let $n$ tend to infinity. Both bounds transfer from their respective auxiliary laws to the same ordinary law. They give
\[
 \Pr\{\mathcal S(r)-\varepsilon\le L_n\le \mathcal S(r)+\varepsilon\}\longrightarrow1 .
\]
An exceptional count bounded by $\exp(n(\mathcal S-c_0))$ divided by the lower count with $\varepsilon<c_0/2$ gives a fraction at most $e^{-nc_0/2}$. This proves the game-first assertion, using bounded Lipschitz tests on the two labels to characterize weak convergence. Smoothness and the first variations follow from Theorem~\ref{thm:scalarresponse} and Proposition~\ref{prop:scalarstationary}. At zero the two fields on each side decouple, $\theta=0$, and the scalar reduction is exactly (10) and (6) of \cite{gaussian}.
\end{proof}

\paragraph{Probability weights and payoffs.}
With $q+D=1$ let $\bar m=\mathbb E m$. At each equilibrium the empirical first moment $\langle x_i\rangle$ lost by cutting off at height $R$ is at most $1/R$ because $\langle x_i^2\rangle=1$. The target law has the same bound. Thus $\langle x_i\rangle\to\bar m>0$ with the same form of exponential localization at fixed tolerance. As $\sigma_i=x_i/(n\langle x_i\rangle)$, the game-first limits are
\[
 n\|\sigma_i\|_2^2\longrightarrow\bar m^{-2},\qquad
 \sqrt n\,\text{payoff}_i
     =\nu_i/\langle x_j\rangle\longrightarrow \nu_*/\bar m .
\]
At independence the two constants are approximately $5.20492091$ and $1.89503035$. This recovers the one-equilibrium predictions of Theorems 2 and 12 of \cite{gaussian}. The auxiliary pair integral reweights equilibria by likelihoods and truncated determinants. Its overlaps do not describe two uniform draws from the same realized game. That question from Section 11.3 of \cite{gaussian} remains open.

\section{Summable tails and almost sure convergence}
\label{sec:strength}
Corollary~\ref{cor:interior} already gives summable errors for the total under (H). Here we give a separate proof which also treats the empirical selection tests. The key is to approximate the rotation kernel
by a finite-$n$ analytic integral before taking its Gaussian limit.
A polynomial error in a central limit theorem would not suffice for
this argument.

\begin{theorem}[Summable tails, conditional on (H), computer assisted]\label{th:strength}
Assume (H), and let $\mathcal S$ be the branch of Theorem~\ref{thm:scalarresponse}. On a possibly
smaller fixed open interval about zero, for each fixed $r$ in that
interval, $a>0$ and $D'>0$,
\[
 \Pr\!\left(\left|n^{-1}\log N_n(r)-\mathcal S(r)\right|>a\right)
 =O_{r,a,D'}(n^{-D'}).
\]
Consequently the convergence holds almost surely under any coupling
across sizes and in every finite $L^p$. The same inverse-power failure
bounds hold for the exponential localization of each fixed finite set of
tests in Proposition~\ref{up:prop}, with a sufficiently small fixed
positive exponent gap for each fixed tolerance.
\end{theorem}

\begin{proof}
Call a failure probability negligible here if it is $O(n^{-D'})$ for
every fixed $D'>0$. All tolerances for the final count are fixed first,
including the bounded approximation and the determinant slack.

\paragraph{Empirical and transfer estimates.}
The empirical field events in the two proofs can be taken to have
negligible failure probabilities. For iid centered variables with all
moments finite the $2m$-th moment of the sample mean is $O_m(n^{-m})$,
by expanding and discarding singleton indices. Thus one can demand
accuracy $n^{-1/4}$ at polynomially many test points and bound all
Gaussian field maxima by $\log n$. In particular the normalization and
compatibility corrections are $O(n^{-1/4}\log n)$ in empirical norm,
and in the bounded approximation this bound also holds coordinatewise.
For compact families of kernels and their indicated derivatives use
nets of mesh $1/n$ and bound the empirical average of a Lipschitz
envelope by a fixed constant. The envelopes here have all moments.
For the upper bound these are the polynomial envelopes from the
truncated-normal formulas, with the inactive-coordinate availability
tested just by a fixed indicator. Include the fixed truncated field Gram bounds in the determinant argument of Section~\ref{sec:paircorr}. For the lower bound at fixed
approximation and fixed overlap cutoff the integrals are over bounded
coordinates, with probabilities bounded below and kernel derivatives
bounded, also after the finite-sample shifts and rescalings. These
changes are Lipschitz in the shifts and scale factors by using the
unmodified integration variables, including the log-density change by
the Jacobian. The lower site cuts may for example use tolerances
$n^{-1/10}$, with fixed constant enlargements if necessary. The
bounded-summand estimates on the centered arrays and their projections
then give the stated one-copy estimate uniformly on these field sets.
For fixed cuts and exponent gaps the upper first-moment proof gives
an exponentially small conditional failure probability by Markov, with
the operator norm cap also failing exponentially rarely by the sphere
net. The ordinary exterior comparison has the same property since
$\mathcal S(r)>.2771$ after shrinking the interval.

In Theorem~\ref{th:ct} negligible auxiliary failure implies negligible
ordinary failure. To check this, keep the matrix and external vector
norm caps fixed sufficiently large, with failure $O(e^{-cn})$. For
$\kappa<1$ there is no scalar jitter. For $\kappa=1$ and a desired
power $D'$ take the scalar cap $K_n=C_{D'}\sqrt{\log n}$ so the
probability of missing it is $O(n^{-D'-1})$. The prefactor in
Lemma~\ref{lem:ctdet}, after the exponential $e^{D_{\rm exp}}$
has been extracted, costs at most a polynomial for this choice.
Indeed with $R_0^2=x^2+y^2+z_0^2$ in its proof, the skew block weights
are bounded by $C(R_0+K_n)/\sqrt n$. The trace replacement error is
$O((R_0+K_n)/\sqrt n)$, the quadratic replacement error is
$O((R_0+K_n)^2/\sqrt n)$, and the extra dyad terms are at most
$C+C(1+n^{1/5})(R_0+K_n)/\sqrt n$. Apart from the strictly subcritical
quadratic in $R_0$, the main quadratic bound adds at most
$C(K_n R_0+K_n^2)$. Absorbing the linear terms in the strict margin
therefore costs at most $C\exp(C K_n^2)$. The field-derivative dyads
and any boundary row and column only need polynomial norm on the mark.
The scalar exponential itself is integrated by \eqref{eq:ctid}
with no cap after using these bounds. Cauchy--Schwarz on the bad
mark and H\"older with the same local density moment as in the transfer
proof now cost a polynomial times a fixed positive power of a negligible
probability. This applies also to boundary estimates. For each $D'$
one first fixes $C_{D'}$ and then uses the available arbitrary powers,
so the cap cost does not limit the conclusion.

\paragraph{A complex neighborhood at fixed dimension.}
For the lower bound fix the empirical field set above and normalize
$f_n=Y/\mathbb EY$, where expectations in the rest of the proof are
conditional on these fields. Write $k_n(t)=\mathbb E f_n(H)f_n(tH+\sqrt{1-t^2}H')$ for the rotation kernel, with $H,H'$ independent innovation arrays. We claim that $k_n$ has
uniformly bounded holomorphic approximants on a fixed complex
neighborhood of $[-1,1]$ with error $O(e^{-cn})$ on the real interval.
The constants may depend on the approximation and on $\rho_0,\delta_0,d$ chosen below. In \eqref{eq:pairweighted}
keep $\rho\le\rho_0$ for a small fixed $\rho_0>0$ and delete the
determinant cut factors. Multiply the resulting expectation by
$b_n^2/(\mathbb EY)^2$, which stays bounded. The discarded range
costs $O(e^{-cn})$ by the lattice estimates and the nearly parallel
estimate. On the retained range the bad complement-Gram events for
the determinants have probability $O(e^{-c_1 n})$ by bounded-summand
concentration at fixed tolerance and polynomial conditioning cost.
The unmodified score ratio there is at most
$C\exp(Cn\rho_0^2+C\rho_0\log^2 n)$ by the local expansion, with
$C$ independent of small $\rho_0$. Choose $C\rho_0^2<c_1/2$.
On the good events the uniform conditional determinant failure
probability is exponentially small, multiplied by a bounded total
score-ratio integral by the lattice estimate. Thus removing the
determinant factors costs only exponentially small error.

The remaining integrand is the Gaussian ratio $\mathcal R_t$ times
indicators independent of $t$. The finite covariances and the reference
bulk blocks in Section~\ref{sec:paircorr} have inverses of bounded norm
for $\rho\le\rho_0$ and $|t|\le1+\delta_0$ with some $\delta_0>0$.
Indeed at $u=h=0$ the only nonconstant correlation blocks have
off-diagonal $rt$, and $A_i$ is uniformly positive for this fixed
approximation. Take smaller $\rho_0,\delta_0$ as needed. Use analytic
logarithms of the nonzero determinants determined by the real values.
On a smaller complex neighborhood of $[-1,1]$ the local expansion gives
\[
 |\partial_t\log\mathcal R_t|
 \le C\big(1+n\rho^2+\rho\log^2 n\big).
\]
For detail, the reference mixed term is bounded by
$C(\|u\|+\Delta^2)(n\|B\|+\log^2 n)$, and its squared-norm and
normalizing terms by $Cn(\|u\|+\Delta^2)^2$. The finite correction
has bounded logarithmic determinant and its quadratic term is
$O(n\rho^2+\rho\log^2 n+1)$ by \eqref{eq:pairlocalf} and
\eqref{eq:pairaxis}. The latter cancellations are matrix identities
and Taylor estimates with bounded inverses, hence hold on the complex
disk as well. Cauchy's derivative bound gives the displayed estimate.

For $t$ within distance $d$ of a real $t_0\in[-1,1]$, the absolute
ratio is therefore bounded by the real ratio at $t_0$ times
$\exp(Cd(1+n\rho^2+\rho\log^2 n))$. Choose a fixed sufficiently small
$d>0$. This extra factor still leaves a summable lattice bound by the
strict quadratic margin, using completion of squares for the linear
term. For each $n$ the compact cuts permit integration of the analytic
function, and the lattice bound gives a uniform bound on the resulting
holomorphic approximants. Continuity of the actual rotation kernel
gives the same real error at the two endpoints.

\paragraph{Rotation and lower tails.}
For clarity we detail why the neighborhood just proved suffices for
the argument of \cite[Lemmas 3 and 14]{gaussian}. With two independent
standard Gaussian innovation arrays $H,H'$ write
$Z(s)=f_n(H\cos s+H'\sin s)$. Its covariance kernel before centering is
the rotation kernel evaluated at $\cos(s-s')$. The approximants
composed with cosine are uniformly bounded in a strip
$|\operatorname{Im}s|\le b$ for some $b>0$. Let $C_j$ be the Fourier
coefficients of $Z$, and $P(s)=\sum_{|j|\le n}C_j e^{ijs}$.
Stationarity gives $\mathbb E|C_j|^2$ equal to the $j$th Fourier
coefficient of the kernel. Contour shifting for the approximant gives
$\mathbb E|C_j|^2\le C e^{-b|j|}+C e^{-cn}$. Subtracting the partial
sum of kernel coefficients from its value at zero angle gives
\[
 \sup_{s\in\mathbb R}\mathbb E|Z(s)-P(s)|^2\le C e^{-c_2 n},\qquad
 \mathbb E\sup_{|\operatorname{Im}s|\le b'} |P(s)|^2\le C
\]
for some $c_2,b'>0$. The second estimate follows by summing
$e^{b'|j|}\|C_j\|_2$ up to $n$ with $2b'<\min(b,c)$.

Uniformly over the admissible fields, for small fixed
$0<\gamma<c_2/4$ put
$p(u)=\sup_{n\ge u/\gamma}\Pr(f_n\le e^{-u})$,
including all these fields in the supremum. Then $p(u)\to0$.
Indeed otherwise a violating sequence has a subsequential process
limit on the real circle through the bounded analytic polynomials
above. The strip bound and Montel give tightness on any smaller
open strip in the compact-open topology. At any fixed angle the
limit has the limiting marginal by the mean square approximation,
so these marginals agree, have mean one by uniform integrability,
and at $0,\pi/2$ are independent. The zero set of a nonzero analytic
function has measure zero on the circle. Fubini therefore gives
$\Pr(Z_\infty(0)=0)=\Pr(Z_\infty\equiv0)\le\Pr(Z_\infty(0)=0)^2$.
The mean excludes one, proving the assertion by weak convergence.

For any integer $K>1$, if $\sup_{|\operatorname{Im}s|\le b'}|P|\le
e^{\sqrt u}$ and $|P|\le2e^{-u}$ on a fraction at least $u^{-K}$ of
the circle, then $\sup_{\mathbb R}|P|\le e^{-2u^{3/4}}$ for all
large $u$. To see this, partition the circle into a fixed number of
equal intervals of length $h<b'/8$. On one interval the small-value
fraction is at least $u^{-K}$. Starting with $v=u/2$, choose
$m=\lfloor v/(100(K+1)\log u)\rfloor$ nodes where $|P|\le e^{-v}$,
separated by $hu^{-K}/(3m)$ by successive deletion. Real Lagrange
interpolation and Cauchy's derivative bound give on this and the next
interval
\[
 |P|\le m(6mu^K)^m e^{-v}+e^{\sqrt u}(2h/b')^m
 \le \exp[-v/(1000(K+1)\log u)]
\]
for $u^{4/5}\le v\le u$ and large $u$. Iterate with the smaller exponent
on the full next interval. The fixed number of steps keeps $v$ above
$u^{4/5}$ eventually.

The expected fraction where $Z\le e^{-u}$ equals the one-point
probability. Except with probability $O_K(u^{-K})$ the strip bound
holds, the fraction where $|Z-P|>e^{-u}$ is below $u^{-K}$, and
both errors at $0,\pi/2$ are below $e^{-u}$, by the two mean square
bounds for $u\le\gamma n$. If the small-value fraction for $Z$ exceeds
$2u^{-K}$ on this event, interpolation makes both independent endpoint
values at most $e^{-u^{3/4}}$. Thus
$p(u)\le C_Ku^{-K}+p(u^{3/4})^2$. Setting
$R(x)=-\log(2p(e^x))$, we get for sufficiently large $x$
\[
 R(x)\ge\min\{(K-1)x,2R(3x/4)\},\qquad R(x)\ge1 .
\]
Iterate to a fixed large interval. The linear terms increase by factors
of $3/2$ and the final term grows at least as a positive multiple of
$x^{\log 2/\log(4/3)}$. Thus $p(u)=O_K(u^{1-K})$. Taking
$u=\min(\gamma,\delta/2)n$, with $\delta$ the weight cutoff of Section~\ref{sec:paircorr}, proves
negligible lower-bound failure since $\mathbb EY/b_n\to1$ uniformly.

Apply the quantitative transfer to this count and to the upper
bounds. Borel--Cantelli at countably many tolerances gives the almost
sure assertion, and $1\le N_n\le4^n$ gives convergence in all finite
$L^p$.
\end{proof}

\partheading{Part V}{Support counts at negative correlations}
\section{A signed pair test at one noise correlation}\label{sec:hardpair}
We give a sufficient condition for a lower bound using the single exact projection. The argument has two separate tests. One uses only conditional second moments and controls the entire limiting rotation kernel. The other concerns couplings of two site laws at identical noise. It retains the sign of the payoff correlation. No smallness assumption on $|r|$ is used. The weighted count follows Section~\ref{sec:paircorr} (its counting steps, which do not use (H)). The last step uses Lemma~\ref{lem:rotation}.

\subsection{Test and hypotheses}
Fix $-1<r<1$. A standard normal field $z$ indexes a probability law $\pi_z$ on the two rays $x>0,y=\nu$ and $x=0,y<\nu$ with activity label $J=\mathbf1_{\{x>0\}}$, and density measured in the free coordinate on each ray. We assume $\nu\ne0$. Expectations average over the field unless conditioned. Write
\begin{align*}
 m(z)&=\mathbb E_z x,\quad g(z)=\mathbb E_z y,\quad
 \mathbb E m^2=1,\quad e=\mathbb E m',\quad g=z+r e m,\quad
 p=\mathbb E J\in(0,1/2),\\
 D&=\mathbb E(x-m)^2>0,\qquad X=(x-m)/\sqrt D,\qquad Y=(y-g)/\sqrt D,\\
 \zeta&=\mathbb E XY,\quad \chi=\zeta/(1+r),\quad
 \theta=r\chi,\qquad R=Y-\theta X .
\end{align*}
Thus $\mathbb E X^2=1$ and $\mathbb E XR=\chi$. With $\gamma_{g,D}$ the normal density of mean $g$ and variance $D$, put
\begin{equation}\label{eq:hardrate}
 S=2\mathbb E\log\frac{\gamma_{g,D}(y)}{\pi_z(x,y)}
   +\frac{r\zeta^2}{1+r}+p(\log p-1).
\end{equation}
Use the conditional variables
$A=\mathbb E_z X^2,\ C=\mathbb E_z XR,\ V=\mathbb E_z R^2-1$.
Define the matrix
\begin{equation}\label{eq:hardK}
 \mathcal K=\begin{pmatrix}
 \mathbb E C^2&2r\mathbb E AC&\mathbb E A^2\\
 \mathbb E CV&r\mathbb E(AV+C^2)&\mathbb E AC\\
 \mathbb E V^2&2r\mathbb E CV&\mathbb E C^2
 \end{pmatrix}
 \oplus \big[r\mathbb E(C^2-AV)\big].
\end{equation}
The scalar summand is the antisymmetric mode of the two cross-products. On the two-projection scalar law of Section~\ref{sec:scalarbranch}, after scaling to $D=1$, $A=m_h$, $C=m_c$, $V=\psi_c$. The matrix \eqref{eq:hardK} is the signed operator of Theorem~\ref{th:signed} written in coordinates.

\begin{lemma}\label{lem:Kspec}
Let $A,C,V$ have finite second moments, $-1<r<1$, $H=\left(\begin{smallmatrix}V&C\\ C&A\end{smallmatrix}\right)$, and let $\mathcal B$ be the map of \eqref{eq:signedoptimal} with $\kappa=1$. In the coordinates $\big(X_{22},(X_{12}+X_{21})/2,X_{11}\big)$ and $(X_{12}-X_{21})/2$ of $X\in M_2$ the matrix of $\mathcal B$ is \eqref{eq:hardK}. Hence $\operatorname{spr}(\mathcal K)=\operatorname{spr}(\mathcal B)$, and \eqref{eq:signeddiag} holds for $\mathcal K$ with $\sigma=\sqrt{\mathbb EA^2\,\mathbb EV^2}+\mathbb EC^2$. In particular $\operatorname{spr}(\mathcal K)\le\sigma$ for $r\le0$ and $\operatorname{spr}(\mathcal K)\le(1+r)\sigma$ for $r\ge0$.
\end{lemma}
\begin{proof}
Here $X\in M_2$, and $\mathcal L$ is the map of Section~\ref{sec:signed} (its matrices $R$ and $S$ are not the site variable and the rate of this section): $\mathcal L(X)=\left(\begin{smallmatrix}X_{22}&rX_{21}\\ rX_{12}&X_{11}\end{smallmatrix}\right)$. For a $2\times2$ matrix $Y$,
\[
\begin{aligned}
(HYH)_{11}&=V^2Y_{11}+VC(Y_{12}+Y_{21})+C^2Y_{22},\\
(HYH)_{22}&=C^2Y_{11}+AC(Y_{12}+Y_{21})+A^2Y_{22},\\
(HYH)_{12}&=VCY_{11}+AVY_{12}+C^2Y_{21}+ACY_{22},\\
(HYH)_{21}&=VCY_{11}+C^2Y_{12}+AVY_{21}+ACY_{22}.
\end{aligned}
\]
Insert $Y=\mathcal L(X)$ and take expectations. With $s=(X_{12}+X_{21})/2$ and $d=(X_{12}-X_{21})/2$,
\[
\begin{aligned}
\mathcal B(X)_{22}&=\mathbb EC^2X_{22}+2r\,\mathbb EAC\,s+\mathbb EA^2X_{11},\\
\tfrac12(\mathcal B(X)_{12}+\mathcal B(X)_{21})&=\mathbb ECV\,X_{22}+r\,\mathbb E(AV+C^2)\,s+\mathbb EAC\,X_{11},\\
\mathcal B(X)_{11}&=\mathbb EV^2X_{22}+2r\,\mathbb ECV\,s+\mathbb EC^2X_{11},\\
\tfrac12(\mathcal B(X)_{12}-\mathcal B(X)_{21})&=r\,\mathbb E(C^2-AV)\,d .
\end{aligned}
\]
These are the rows of \eqref{eq:hardK}. The bound is \eqref{eq:signeddiag}.
\end{proof}
The derivative used in the transfer test of Proposition~\ref{prop:branchcenter} is $\operatorname{diag}(\varsigma,\varsigma^{-1})H\operatorname{diag}(\varsigma,\varsigma^{-1})$ with $\varsigma^2=B/T$ in the notation of that proof. As in the proof of \eqref{eq:signeddiag}, this changes $\mathcal B$ only by a similarity. Thus the central kernel and the signed transfer test at $\kappa=1$ have the same spectral radius. This is a statement about the central calculation only.

For each side $i=1,2$ take a coupling $\Gamma_{i,z}$ of $\pi_z$ with itself conditional on the common field. Write $\mathcal I_i=\mathbb E_z^{\rm out} D_{\rm KL}(\Gamma_{i,z}\Vert\pi_z^{\otimes2})$, averaging over that field. For $j=3-i$ define
\[
 u_i=\mathbb E X_i^1 X_i^2,\qquad s_i=\sqrt{1-u_i^2},\qquad U_i=\mathbb E F_i W_i^\top ,
\]\[
 F_i=\begin{pmatrix} X_i^1\\ (X_i^2-u_i X_i^1)/s_i\end{pmatrix},\quad
 W_i=\begin{pmatrix} Y_i^1\\ (Y_i^2-u_j Y_i^1)/s_j\end{pmatrix}.
\]
Work with $|u_i|<1$. For matrices let
$\Psi_r(L,M)=(r\langle L,M\rangle_{\rm F}-r^2(\|L\|_{\rm F}^2+\|M\|_{\rm F}^2)/2)/(1-r^2)$.
The score gain per action is
\begin{equation}\label{eq:hardgain}
 \mathcal G=\sum_i\left[-\log s_j+
 \frac{2\mathbb E Y^2-\mathbb E\|W_i\|^2}{2}\right]
 +\Psi_r(U_1,U_2^\top)-\frac{2r\zeta^2}{1+r}.
\end{equation}

\paragraph{Regularization hypothesis.}
Assume $m>0$ almost surely and a sequence of laws $\pi_{b,z}$ with the same $\nu$ and the preceding mean and projection identities at each $b$. Require convergence of the joint law of the field and site with all fixed moments, local uniform convergence of the conditional laws in the weak topology with continuous dependence on $z$, convergence of the entropy $\mathbb E\log\pi_{b,z}$ and a uniform bound on
$\mathbb E\exp(c(z^2+x^2+y^2))$ for some $c>0$. Require positive definite conditional covariance on a positive measure set for the limiting law. At each fixed $b$, $m_b$ is smooth of at most linear growth with polynomially bounded first two derivatives. Both label probabilities and both means of $x$ and $\nu-y$ given the field are bounded below by a positive constant depending on $b$. The conditional supports are contained in $(0,C_b(1+|z|)]$ in free coordinates, and on them $|\log\pi_{b,z}|\le C_b(1+z^2)$. These conditions are verified below for the application.

\begin{theorem}[Hard-projection lower bound]\label{thm:hardpair}
Assume the regularization hypothesis, $S>0$, $\operatorname{spr}(\mathcal K)<1$ and the strict comparison
\begin{equation}\label{eq:hardstrict}
 \mathcal G<\mathcal I_1+\mathcal I_2
\end{equation}
for all pairs of couplings with $|u_i|<1$ such that for some side $i$ we have $\mathbb E (X_i^1,R_i^1)^\top(X_i^2,R_i^2)\ne0$. Suppose for each sufficiently accurate approximation the ordinary game inherits game-only high-probability events of the following auxiliary law. Sample independent fields on both sides and condition the scaled matrices jointly on
\begin{equation}\label{eq:hardprojection}
 M_{ij}\mathsf U_j=z_i+r e_j\mathsf U_i,\qquad
 \mathsf U_i=m_b(z_i)/\sqrt{\langle m_b^2\rangle_i},\quad
 e_j=\langle m_b'\rangle_j/\sqrt{\langle m_b^2\rangle_j}.
\end{equation}
Here brackets denote empirical averages on a side. Write $S_b,p_b$ for the rate and activity at the approximation. Then for every sufficiently large fixed $b$, every integer sequence $k_n/n\to p_b$ and every $\varepsilon>0$, with probability tending to one at least $\exp(n(S_b-\varepsilon))$ exact equilibria have both supports of size exactly $k_n$. In particular for $p_b=p$ throughout one obtains the lower exponent $S$ for every sequence $k_n/n\to p$.
\end{theorem}

\subsection{Counting and the central quadratic}
\begin{proof}[Proof of Theorem~\ref{thm:hardpair}]
Fix a sufficiently accurate approximation, suppress its index, and condition on typical fields. The constants including $p,S,\mathcal K$ in this proof refer to the approximation unless explicitly taken at the limit. They converge by the hypotheses, using conditional weak convergence on compact fields and uniform integrability. The empirical statements below hold along almost surely typical sequences, by using a common infinite array on each side. Gaussian maxima are $O(\sqrt{\log n})$. Empirical moments of each fixed order converge. The normalizers, activity averages and derivative averages may be taken within $n^{-1/4}$ of their limits by expanding high centered moments. As in Section~\ref{sec:paircorr}, adjust the probabilities of activity by a common shift on each side to make their sums $k_n$, and rescale the two free coordinates separately to fit exactly
\[
 \bar x_i=\mathsf U_i,\qquad \bar y_i=z_i+r e_j\mathsf U_i .
\]
The relative changes in free scales are $1+O_b(n^{-1/4}\sqrt{\log n}+|k_n/n-p_b|)=1+o(1)$ by the lower bounds. Denote the adjusted densities by $\pi_{ik}$. In this proof empirical residuals are centered at the adjusted means. All empirical expectations of bounded continuous tests and of polynomials in the site variables and the field retain their limits. This follows first on compact fields and then by the moment envelopes. For the log densities use the explicit change in probability and Jacobian.

Let $E$ be the event that both active counts equal $k_n$ under independent site draws. Then $b_n=\Pr(E)\asymp_b n^{-1}$. On each side the characteristic function of the centered count on the $n^{-1/2}$ frequency scale has a nondegenerate Gaussian limit by the triangular array CLT. Its modulus before rescaling is bounded by $e^{-c_b n\sin^2(\omega/2)}$. Fourier inversion gives the estimate since both counts are centered at the prescribed integer. For two copies the joint probability of all four specified counts is $O_b(n^{-2})$ even under independent sitewise pair tilts for which all four label pairs have probabilities bounded below on a positive proportion of sites on each side. Indeed, compare two independent draws differing in just one label in the squared modulus. This gives the product of two such Fourier bounds on each side.

Impose the one-copy cuts of empirical convergence of $(z,J,x,y)$ on each side, including moments through degree four, of normalized sums of log densities, and of support fractions. Use a countable determining family and sufficiently slow diagonal tolerances. Project $x_i-\bar x_i,y_i-\bar y_i$ onto $\operatorname{span}(\mathsf U_i,z_i)$ and require the projected lengths to be $O_b(\log^2 n)$. All these cuts hold with probability tending to one given $E$. For the empirical averages apply Hoeffding with the sum of squared ranges $O_b(n)$ by empirical moment bounds. For unit projections the maximum site range is $O_b(\sqrt{\log n})$, so the failure probability is superpolynomially small. The polynomial cost of conditioning is harmless.

Use the weights in Section~\ref{sec:paircorr}. More explicitly, rescale the strategies of equilibria of the appropriate payoff sign to have both ties $\nu$. For cuts as above write $J_i'$ for the absolute determinant of the scaled active payoff matrix and $P(y\mid x)$ for the joint score density under \eqref{eq:hardprojection}. Give each retained equilibrium weight
\[
 \frac{\prod_{i,k}\pi_{ik}(x_{ik},y_{ik})}
 {P(y\mid x)\prod_i\max\{J_i',e^{n(j_0-\delta)}\}},\qquad
 j_0=p(\log p-1)/2 ,
\]
for small fixed $\delta>0$. Write $Z$ for their sum. On the cuts each weight is at most $\exp[-n(S-2\delta-o(1))]$. To see this, put $P_i^\perp$ for projection off $\mathsf U_i$ and set
\[
 D_i=\|P_i^\perp x_i\|^2/n,\quad d_i=P_i^\perp x_i/\sqrt{nD_i},
 \qquad v_i=(y_i-M^0_{ij}x_j)/\sqrt{D_j}
\]
where $M^0$ is the conditional mean. Simultaneously rotating the two sides to put the axes first shows that $M^0$ has bounded norm, with row and column spaces in the two spans above. Consequently $D_i=D+o(1)$ and $v_i-(y_i-\bar y_i)/\sqrt{D_j}$ belongs to the field span with length $O_b(\log^2 n)$. The Gaussian law for $v_i$ at fixed inputs has variance $1-r^2$ on the unit axis, identity on its orthogonal complement and opposite-side covariance $r d_i d_j^\top$. This follows from independence of matched entries in the rotated bases, conditioning the first column of each matrix. The axis log costs are $o(n)$ and $d_i^\top v_i/\sqrt n=\zeta+o(1)$. This proves the weight estimate from \eqref{eq:hardrate}.

Rotate the joint residual innovations with copy correlation $t$. For $|t|<1$ the exact score area formulas are
\[
 \mathbb E Z/b_n=\mathbb E_{E}[\mathbf1_{\rm cuts}\,\mathbb E_{\rm reg}\mathcal D_1],
 \qquad
 \mathbb E ZZ'/b_n^2=\mathbb E_{E,E'}[\mathbf1_{\rm cuts,cuts'}\,\mathcal R_t
                   \mathbb E_{\rm reg}\mathcal D_1\mathcal D_2].
\]
Here $\mathcal R_t$ is the joint score density divided by the product of single-copy densities and $\mathcal D_a$ is the product of $\min(1,J_i'e^{-n(j_0-\delta)})$ in copy $a$. The outside expectations use independent site draws conditioned on the indicated counts, the inner expectations additionally condition the matrices on the scores. The formula follows by solving the active equations with fixed tie, whose Jacobian is the product of the two active determinants, then integrating the inactive scores. Each active submatrix has a density since projection off $\mathsf U_j$ is injective on the support, as a positive fraction of sites is inactive. This also gives at most one retained solution per support pair.

The determinant cuts succeed with exponentially high conditional probability on fixed good Gram events. For detail, expose both matrices in the same orientation on the input span of $\mathsf U_j,x_j^1,x_j^2$ for each determinant separately. Omit the second copy for a single count. The remaining column pairs are independent in an adapted basis because the opposite hard and score observations constrain each column separately. In units $1/n$ the marginal row covariance is at most identity and at least $(1-r^2)I$ by further exposing the opposite columns in both copies, uniformly in $t$. It equals identity off the span of $\mathsf U_i,x_i^1,x_i^2$. Compress the input to the first active tangent perpendicular to $x_j^1$. This compression of projection away from the exposed span is uniformly positive when the normalized Gram of $\mathsf U_j,x_j^2-\bar x_j$ on the complement of the first support has a fixed lower bound. This follows by restricting a putative approximation of a unit tangent vector by the span to the complement, then using orthogonality to $x_j^1$. The swapped condition and the one-copy version are identical with roles exchanged or the other strategy omitted. On a positive fraction of bounded-field sites the conditional variance of $x$ is bounded below by the label and free-mean bounds. The complement Gram therefore has the asserted bound except with exponentially small probability under the site arrays, by centering of the other copy, a positive inactivity probability and bounded-summand concentration restricted to those sites.

Both covariance compressions lose bounded rank. In the direction of the first strategy the active image has length $|\nu|\sqrt{k}/\|x_j^1\|$ bounded below. After removing this direction and whitening, projecting successive Gaussian columns and applying the centered Gaussian ball inequality gives a lower stochastic bound $c_b n^{-(k-1)/2}\prod_{l=1}^{k-1}\chi_l$ with independent chi variables. Its negative half moment and Stirling's formula give exponentially small failure for the fixed slack, as in Section~\ref{sec:paircorr}. In particular $\mathbb E Z/b_n\to1$.

\paragraph{Quadratic expansion and determinant identity.}
Put $\widehat u_i=(d_i^1)^\top d_i^2$. At fixed inputs let $C_a$ be the single-copy covariance of the two standardized score vectors, $a=1,2$. The joint covariance $C_t$ has diagonal blocks $C_1,C_2$ and cross block $tL$ with
\[
 L_{ii}=\widehat u_j\left(I-r^2\mathsf U_i\mathsf U_i^\top/n\right),
 \qquad L_{ij}=r d_i^2(d_j^1)^\top .
\]
On $|\widehat u_i|\le1-\alpha$ for fixed $\alpha>0$ these covariances have uniformly bounded inverses even for $|t|=1$. Indeed the paired entry covariance on the perpendicular bulk dominates $1-|r|$ times the independent-entry covariance. There the latter induces same-side correlations $t\widehat u_j$. The axes are separate with variance $1-r^2$. In particular, for a sequence of such inputs with empirical pair limits, $\log\mathcal R_t/n$ tends at $t\to1$ to \eqref{eq:hardgain}. To check this, whiten the two input directions by Gram--Schmidt. Subtract $\widehat u_j$ times the first score from the second score on side $i$ and divide by $\sqrt{1-\widehat u_j^2}$, obtaining the log Jacobian $-n\log s_j$ in the limit per $n$ before normalization. The joint standardized bulk images then have independent standard coordinates except for their projections on the two whitened output directions. Those four entries per side are matched normal pairs of correlation $r$ in transposed order. Their projections divided by $\sqrt n$ tend to $U_i$. The one-copy aligned cost is $r\zeta^2/(1+r)$ for each copy. The finite axial coordinates have $O_b(\log^2 n)$ lengths and cost $o(n)$ here. This also proves continuity along $t\to1$ by the inverse bounds and the finite-rank determinant reduction.

In the central range let $v=\mathbb E R^2$, and use actual centered empirical variables for the eight coordinates
\[
 a_i=\langle X_i^1 X_i^2\rangle,\quad b_i=\langle R_i^1 R_i^2\rangle,\quad
 c_{ia}=\langle X_i^{3-a}R_i^a\rangle .
\]
Denote the vector of all eight by $w$ and its Euclidean norm by $h$. Write $k_{ia}=\chi a_j+r c_{j,3-a}$. Uniformly for small $h$ and $|t|\le1$, the expansion is
\begin{align}
 \log\mathcal R_t&=-\log(1-r^2t^2)+n Q_t(w)
    +O_b(nh^3)+o(n)h^2+O_b(h\log^4 n)+o(1),\label{eq:hardexpand}\\
 Q_t(w)&=t\sum_i(a_j b_i+r c_{i1}c_{j2})
       +t^2(1/2-v+\chi^2)\sum_i a_i^2 \notag\\
 &\hspace{8mm}-\frac{t^2}{2(1-r^2t^2)}
     \sum_{i,a}( k_{ia}^2-rt\, k_{ia} k_{j,3-a}).\label{eq:hardquad}
\end{align}
For clarity the implied cubic coefficient may be chosen uniformly for all large $b$. The $o(n)$ and logarithmic errors need only hold at each fixed $b$.

To prove this, the cross-copy covariance divided by $t$ is the off-diagonal operator $\mathcal L$ with blocks $L,L^\top$. Let $q=(v_i^a)_{a,i}$ be the observed score vector and $w^0=C_0^{-1}q$. The exact quadratic difference by the resolvent identity is
\[
 t(w^0)^\top\mathcal Lw^0/2
      -t^2(\mathcal Lw^0)^\top C_t^{-1}\mathcal Lw^0/2.
\]
The standardized $w^0_i$ in copy $a$ is $v_i^a$ minus $\sqrt n(\theta+o(1))d_i^a$ off the axis, because the single-copy paired projections have limits $\zeta$. Its axial component is $O_b(\log^2 n)$. Also
$d_i^a=(x_i^a-\bar x_i)/\sqrt{n D_i^a}$ up to a field-span vector of size $O_b(\log^2 n/\sqrt n)$. Products between distinct copies divided by their normalizing factors therefore satisfy
\[
 \widehat u_i=a_i+o(1)h+O_b(\log^4 n/n),\qquad
 (d_i^{3-a})^\top(w^0)_i^a/\sqrt n=c_{ia}+o(1)h+O_b(\log^4 n/n),
\]
and the analogous estimate for the two $w^0$ vectors gives $b_i$. This follows by expansion into the four cross-products, with coefficients tending to the ones displayed, using the projection cuts on both copies. It proves the linear-in-$t$ contribution.

In the second quadratic form the scaled vector in block $ia$ is, up to axial errors and $o(h)+O_b(\log^4 n/n)$,
\[
 n^{-1/2}(\mathcal Lw^0)_i^a
       = a_j(w^0)_i^{3-a}/\sqrt n+r c_{j,3-a}d_i^{3-a}.
\]
Its projection on $d_i^{3-a}$ is $k_{ia}$ to first order, that on $d_i^a$ vanishes to first order, and the remaining squared norm to second order is $a_j^2(v-\chi^2)$. At zero overlaps the opposite-direction projections in blocks $ia$ and $j,3-a$ have correlation $rt$ and are independent of all remaining coordinates. The orthogonal bulk has identity covariance. Computing this inverse in Gram--Schmidt bases costs $O_b(h)$ perturbation plus $O_b(\log^4 n/n)$, which proves the last terms in \eqref{eq:hardquad}. The logarithmic determinant away from the two directions and the axis per side contributes
$-\tfrac{n-3}{2}\sum_i\log(1-t^2\widehat u_j^2)$. The remaining finite block at zero overlaps contributes $-\log(1-r^2t^2)$ by the two pairs just described, with all same-copy factors canceled. This proves \eqref{eq:hardexpand}. The bounded inverse estimates and the fixed scalar moment limits bound the leading Taylor coefficients uniformly in $b$.

Let $\Sigma$ be the covariance of the centered Gaussian limit of $\sqrt n\, w$ under independent site sampling. There is independence between sides, and each side block in product order is
\[
 \mathbb E\left[
 \begin{pmatrix}A&C\\ C&1+V\end{pmatrix}^{\otimes2}\right].
\]
This is positive definite by the conditional covariance hypothesis and remains so for all large $b$. Convergence for the regularizations follows by local weak convergence and uniform exponential tails. The CLT at fixed $b$ follows by the moment bounds on the triangular arrays. Conditioning on the four label counts leaves the limit unchanged. Indeed there is zero covariance with each label count by centering of the other copy. In the Fourier inversion the extra site phases are bounded by $C_b(1+z^2)/\sqrt n$ times a fixed test frequency. Their squares sum to $O_b(1)$, so $1-\cos(u+v')\ge(1-\cos u)/2-(v')^2$ preserves an integrable Gaussian bound after frequency rescaling.

For $H_t=Q_t''$ the cancellation is
\begin{equation}\label{eq:hardcancel}
 (1-r^2t^2)^2\det(I-\Sigma H_t)
     =\det(I-t^2\mathcal K^2).
\end{equation}
Here is an explicit verification. Diagonalize exchange of sides with sign $\sigma=\pm1$, set $s=\sigma t$, and in either side mode take the half-sum and half-difference of $c_1,c_2$. In coordinates $(a,(c_1+c_2)/2,b)$ the covariance and Hessian are
\[
 S_0=\mathbb E\begin{pmatrix}
 A^2&AC&C^2\\
 AC&(A(1+V)+C^2)/2&C(1+V)\\
 C^2&C(1+V)&(1+V)^2
 \end{pmatrix},
\]\[
 H_0=\begin{pmatrix}(1-2v)s^2&0&s\\0&0&0\\s&0&0\end{pmatrix}
       +\frac{2rs}{1+rs}dd^\top,\quad d=(\chi s,-1,0)^\top.
\]
In $S_0$ replace every $1+V$ by $V$ to obtain $S_1$. Expansion using $\mathbb E A=1$, $\mathbb E C=\chi$ gives
\[
 (1+rs)\det(I-S_0H_0)=
 \det\left(I-s S_1
 \begin{pmatrix}0&0&1\\0&2r&0\\1&0&0\end{pmatrix}\right).
\]
The product inside is the first block in \eqref{eq:hardK}. The half-difference contributes
$1+rs\,\mathbb E[A(1+V)-C^2]/(1-rs)$,
whose numerator after clearing the denominator is the remaining factor. Multiplying both side modes proves \eqref{eq:hardcancel}. Hence $\det(\Sigma^{-1}-H_t)=\det(I-t^2\mathcal K^2)/\{(1-r^2t^2)^2\det\Sigma\}$. When $\operatorname{spr}(\mathcal K)<1$ this is nonzero for real $|t|\le1$. Also $H_t=0$ at $t=0$, since every term of $Q_t$ has a factor $t$. The smallest eigenvalue of $\Sigma^{-1}-H_t$ is continuous in $t$, positive at $t=0$ and never zero, so it is positive on $[-1,1]$. By compactness it has a positive lower bound there. The moments entering $\Sigma$, $H_t$ and $\mathcal K$ converge with the approximation, so this lower bound holds also for all large $b$.

\subsection*{Local summation and competing couplings}
On a lattice of side $n^{-1/2}$ in $w$, the contribution from a cell of center $w_*$ with small $\|w_*\|$ is at most
$C_b e^{-c n\|w_*\|^2}$ uniformly for $|t|<1$. Indeed use the site tilt $\lambda=\Sigma^{-1}w_*$ on the eight cross-products, dropping the cuts after bounding the likelihood on the cell. Under unconditioned independent sites the normalized log moment generating function has expansion
\[
 \tfrac12\lambda^\top(\Sigma+o(1))\lambda+O(\|\lambda\|^3).
\]
At fixed $b$ the empirical Taylor bounds follow from polynomial envelopes in $z$. For uniformity over large $b$, the limiting averaged third derivatives on a small ball are bounded by the uniform exponential moment assumption. Jensen gives a denominator at least one by exact site centering. Each differentiated numerator is bounded by a conditional exponential moment of the two site squares, times a fixed polynomial. Products of up to three such moments are handled by conditional Jensen and a smaller ball. For each $b$, uniform empirical convergence of these derivatives follows by a finite net and the fourth derivative envelope. Thus the cubic coefficient is uniform for all sufficiently large $n$ depending on $b$. Under the tilt the four specified counts cost $O_b(n^{-2})$ by the positive fraction of bounded-field sites, canceling the conditioning factor. Together with \eqref{eq:hardexpand}, the total exponent is bounded by
\[
 -\tfrac n2 w_*^\top(\Sigma^{-1}-H_t)w_*+
 O(n\|w_*\|^3)+o(n)\|w_*\|^2+
 O_b(1+(\sqrt n+\log^4 n)\|w_*\|).
\]
The margin and completion of squares prove the bound on a fixed small ball independent of large $b$. Summation outside $\sqrt n h\le K$ within this ball is uniformly negligible as $K\to\infty$ for each fixed $b$.

We next prove that the part outside this ball is negligible along every $t_n\to1$ with $|t_n|<1$. First remove pairs with support symmetric differences at most $\delta_0 n$ on both sides. Given the first game and a first retained equilibrium, at most $(\sum_{l\le\delta_0 n}\binom nl)^2$ second equilibria qualify. Multiplying by the maximum weight and $\mathbb E Z/b_n^2$ gives exponential decay for small $\delta,\delta_0>0$ since the limiting $S$ is positive. The choices are uniform over large $b$.

For clarity, extreme angles can be removed in two steps. For fixed $b$, first discard $\max_i|\widehat u_i|>1-\alpha_b$ for sufficiently small $\alpha_b$. On the cuts the one-copy score densities are bounded below by $e^{-C_b n}$ by the single-copy covariance and length bounds. The products of site densities are bounded above by $e^{C_b n}$ by the log envelopes. Integrate the free inactive scores using the joint Gaussian density, leaving only the pins. Their density is at most
\[
 e^{C_b n}\prod_i(1-t^2\widehat u_j^2)^{-a_i'/2},
 \qquad a_i'=|I_i^1\cap I_i^2|,
\]
where $I_i^a$ is the active support. This follows by compressing the covariance lower bound by a fixed multiple of the independent-edge covariance. For fixed supports of sizes $k,k'$ the Lebesgue volume of allowed strategy pairs on side $i$ with $1-|\widehat u_i|\le x$ is bounded by
$e^{C_b n}x^{(k+k'-a_i'-1)/2}$. Indeed the radii are $O_b(\sqrt n)$ and $k,k'$ are proportional to $n$. Projection off $\mathsf U_i$ has minimum singular value bounded below on the union because $2p<1$ and the entries of $\mathsf U_i$ have a positive lower bound. Hence the original directions have squared sine $O_b(x)$, and are positive. The first direction must have squared mass $O_b(x)$ off the intersection, giving exponent $(k-a_i')/2$ by the beta density, and the second is in a cap with exponent $(k'-1)/2$. If the intersection is empty small angles are impossible, and a full first intersection needs no first factor. After the pin costs the exponent on either side is $(k+k'-a_1'-a_2'-1)/2$, at least $\delta_0 n/5$ for large $n$ on the remaining labels. Dyadic summation and the at most $16^n$ label choices give the asserted removal.

On the remaining compact angles at fixed $b$ the limiting upper exponent is bounded by the supremum of $\mathcal G-\mathcal I_1-\mathcal I_2$ on admissible limiting couplings, with all constants at $b$. Here is a direct proof. The one-copy empirical cuts force both limiting marginals with their common field to be the given laws. Fourth moments give uniform integrability of all second moments, so the Gaussian expression converges along empirical subsequences as proved above. For a bounded continuous pair test $f$ including the field, applying the exponential Markov bound before label conditioning costs the rate
\[
 \mathbb E_{\Gamma} f-
   \int \log\left(\int e^f d\pi_{b,z}^{\otimes2}\right)d\gamma(z),
\]
where $\gamma$ is the standard normal law. The conditional log average converges by the field law and the vanishing adjustments. A countable convergence-determining collection may be used, enlarged by a countable dense family of compactly supported tests. The supremum of the displayed cost is the conditional relative entropy. Indeed Jensen bounds the cost below by the ordinary entropy test using the log of the full integral. The reverse bound follows by the conditional entropy inequality. A finite subcover of the compact set of limits gives the desired estimate with arbitrary fixed slack, since any escaping sequence would have another admissible subsequential limit. Conditioning costs a polynomial.

The angle cutoff may now be made uniform over large $b$. If $\max|u_i|\to1$ along couplings, a limit $-1$ is impossible, since it would give $x^1+x^2=2m(z)$ almost surely in the limiting law. By hypothesis $m>0$ almost surely. There is probability at least $1-2p>0$ of two inactive labels. For a maximal overlap $u_j\to1$ we have $\mathbb E(X_j^1-X_j^2)^2\to0$. The probability of mixed labels on that side tends to zero, by weak convergence of the marked marginals and absence of active mass at $x=0$. On the other side it is at least $\delta_0$ in the limit by the retained label restriction. Therefore $\mathbb E(Y_i^1-Y_i^2)^2$ is bounded below by a positive constant, since the limiting inactive slack has no mass at zero. In particular $\mathbb E\|W_i\|^2\ge c/(1-u_j)$. The Gaussian quadratic cost gives
\[
 \mathcal G\le C-\sum_i\log s_i
           -\frac1{2(1+|r|)}\sum_i\mathbb E\|W_i\|^2 .
\]
Indeed $\|U_i\|_{\rm F}^2\le\mathbb E\|W_i\|^2$ by orthonormality of the components of $F_i$. The negative term dominates both logarithms by maximality. Thus the supremum outside a fixed compact angle range is strictly negative uniformly over large $b$. On this fixed compact range any sequence violating a strict gap away from the small ball has a subsequential limit with fixed limiting marginals and converging moments, by the uniform exponential bound. Lower semicontinuity of relative entropy in both laws and \eqref{eq:hardstrict} exclude this possibility. This proves the desired control along $t_n\to1$.

\subsection*{From identical noise to a uniform rotation limit}
For $|t|$ sufficiently small depending on $b$, the contribution outside the small ball is also negligible. Indeed the raw site probability there is exponentially small by bounded ranges with empirically bounded squared averages. The likelihood ratio on the cuts is at most $\exp(C_b n|t|)$ by the marginal inverse bound and the uniformly bounded cross block. The central estimate and the CLT now give, both for such $t$ and along any interior sequence $t_n\to1$,
\[
 \frac{\mathbb E ZZ'}{b_n^2}
 \ \longrightarrow\ 
 \frac{\det(I-\Sigma H_t)^{-1/2}}{1-r^2t^2}
 =\det(I-t^2\mathcal K^2)^{-1/2},
\]
using the limiting $t$ on the right. Indeed on bounded $\sqrt n h$ the ratio is bounded by \eqref{eq:hardexpand}, so the determinant exceptions cost $o(1)$. Then let the rescaled bound tend to infinity. The right side is holomorphic on a disk of radius greater than one by the spectral condition, using the branch equal to one at zero.

At each $n$ the kernel is continuous through the two endpoints and has the expansion $\sum_{l\ge0}a_{nl}t^l$ with $a_{nl}\ge0$ by the Hermite expansion of the square-integrable weighted count divided by $b_n$. In particular the value at $1$ tends to the displayed limit there, by choosing an interior sequence sufficiently close for each $n$. The sums of coefficients are thus bounded. Along any subsequence extract converging coefficients diagonally. Their power series on the unit disk agrees with the displayed expression near zero and hence throughout by uniqueness. Its coefficients sum to the limit at $1$ by the larger disk. Nonnegativity and convergence of the masses then give convergence in $\ell^1$, hence uniform convergence on $[-1,1]$ for the original sequence as well. Lemma~\ref{lem:rotation} gives $Z\ge b_ne^{-n\delta}$ with probability tending to one. The maximum weight bound gives at least $\exp(n(S-3\delta-o(1)))$ retained equilibria. Averaging over typical fields and transferring this game-only event proves the theorem. The required accuracy of the approximation does not depend on the final exponent slack. Indeed the central and compact comparison margins were chosen for all large $b$, and the removal of pairs with nearly coinciding supports works simultaneously for every sufficiently small fixed $\delta>0$. The determinant and weight estimates then apply with arbitrarily small fixed $\delta$ at each such $b$.
\end{proof}

\subsection{Regularizing the latent Gaussian law}
\begin{lemma}\label{lem:hardapprox}
Suppose $r=-\rho\in(-1,0)$ and the site law has the form
\[
 L=z-a+\sqrt\tau G,\qquad x=\ell L_+,\qquad y=a+\min(L,0),
\]
where $a,\tau,\ell>0$, $\nu=a$, and $G$ is an independent standard normal. Suppose the centering hypotheses of this section hold, so that $\rho e=1/\ell$. The regularization hypothesis holds with $e_b=e$, $\mathbb E(m_b')^2\to\mathbb E(m')^2$, and with densities converging uniformly on compact subsets of the field and the interior of either ray. One can require $p_b=p$.
\end{lemma}
\begin{proof}
Write $d(z)=a-g(z)=a-z+m(z)/\ell$ for the conditional mean slack. Both $m,d$ are strictly positive. With $\delta_b=\exp(-b^4)$ choose
\[
 m_b=m+\delta_b+\beta_1 f_1+\beta_2 f_2,\qquad
 d_b=a-z+m_b/\ell,
 \qquad \mathbb E m_b^2=1,\quad \mathbb E z m_b=e .
\]
Here $f_1,f_2$ are smooth compactly supported bumps chosen so the columns $(2\mathbb E m f_i,\mathbb E z f_i)^\top$ are linearly independent. Bumps near zero and a positive point suffice. The implicit function theorem gives $\beta_i=O(\delta_b)$ since $\mathbb E z m=e$ by integration by parts. Thus $m_b$ has the asserted derivative properties. Both means are bounded below by a positive multiple of $\delta_b$, by strict positivity on a fixed compact set and the explicit shift elsewhere.

On $|z|\le b$ restrict the law to free coordinates in $[\delta_b,b^2]$ on the two rays, normalizing jointly. Then multiply the free coordinate $x$ on the active ray and $a-y$ on the inactive ray by separate positive constants depending on $z$ to make their means exactly $m_b,d_b$. Both constants are $1+o(1)$ uniformly there. Indeed the changes by truncation in masses and first moments are $O(\exp(-c b^4))$ by the Gaussian tails and the bounded densities at the origin, whereas both original masses and means exceed $\exp(-C b^2)$ by integration over a fixed interior interval.

Beyond the endpoints keep the label probabilities at the closest endpoint. For $z>b$, translate the positive active coordinate at $b$ to the right by
$(m_b(z)-m_b(b))/\Pr_b(J=1)$, using the adjusted law at $b$ in the denominator. On the inactive ray shrink the free coordinate by the ratio $d_b(z)/d_b(b)$. For $z<-b$ translate the inactive free coordinate at $-b$ by $(d_b(z)-d_b(-b))/\Pr_{-b}(J=0)$ and shrink the active coordinate by $m_b(z)/m_b(-b)$. These operations have the asserted signs since outside the fixed bump region $0<m_b'<\ell$. The translations are at most $C(|z|-b)$ since the translated label has probability bounded below uniformly there. The shrinking factors are bounded below by $\exp(-C b^4)$ by the lower mean bounds. This construction preserves continuous dependence in the weak topology and achieves the two target means everywhere.

At fixed $b$ the support and log-density bounds follow from the truncated intervals, positive lower scale bounds and bounded Gaussian parameters on $[-b,b]$. The local uniform convergence of densities on the interiors follows from the uniformly small central rescaling. The joint exponential moment bound is uniform in $b$, since the central truncation has probability uniformly bounded below, the resulting coordinates are bounded by $C(1+|z|+|G|)$ also after the exterior translations, and the other exterior changes are contractions. For entropy, the original log densities evaluated before truncation at the clipped field are bounded by $C(1+z^2+G^2)$ in absolute value. The central log normalization and log scale changes tend uniformly to zero. Additional exterior log scale changes are bounded by $C b^4$ on $|z|>b$ and have vanishing integrated cost. Dominated convergence for the original log densities gives the required convergence.

Finally the resulting activity $p_b^0$ tends to $p$. If desired, add a smooth density bump on the active ray and subtract the same bump in the inactive free coordinate, both multiplied by $(p-p_b^0)\psi(z)$ where $\psi$ is smooth of compact support and field average one. Choose a signed bump of compact support in the positive interior with integral one and first and second moments zero. Three translates of one unit-mass smooth bump at distinct positive centers suffice by the Vandermonde determinant. The changes preserve all conditional moments through degree two and are admissible for large $b$ by uniform positivity on the chosen compact sets. This gives $p_b=p$ without affecting any other conclusions.
\end{proof}

\section{An exact support exponent for negative correlations}\label{sec:minusproof}

We use one hard projection to count equilibria in a moving support range. The resulting lower bound matches a support-specific upper bound. The match identifies a point of the support spectrum even when the total exponent is unknown. No scalar root continuation is used in this argument.

\begin{theorem}\label{thm:negative}
Fix $r=-\rho$ with $0<\rho<1$. Put $\epsilon=1-\rho$. Write $\varphi$ and $\Phi$ for the standard normal density and distribution. Define $a_*>0$ and $p$ by
\begin{equation}\label{eq:negativep}
 p=\Phi(-a_*),\qquad
 \mathbb E(Z-a_*)_+^2=\rho p,\qquad Z\sim N(0,1).
\end{equation}
For every integer sequence $k/n\to p$, if $Z_{n,k}$ counts all exact equilibria with $k$ actions per support and $\log 0=-\infty$, then
\[
 \frac1n\log Z_{n,k}(-\rho)\ \longrightarrow\ -p\log\rho>0
 \qquad\text{in probability}.
\]
The typical total count is thus at least exponential for each fixed negative interior correlation.
\end{theorem}

\paragraph{Choosing the latent variance.}
For $x\in\mathbb R$ use $x_+=\max(x,0)$ and $x_-=\min(x,0)$. The conditional law of $Z-a_*$ given $Z>a_*$ has density proportional to $e^{-a_*x-x^2/2}$ on the positive ray. Its second moment decreases strictly and continuously from one to zero as $a_*$ increases from zero to infinity, by the monotone likelihood ratio and rescaling. This proves uniqueness in \eqref{eq:negativep}. In particular $p<1/2$.

Set $P=\rho p$, $\ell=P^{-1/2}$. For $f(Z)=(Z-a_*)_+$ let $K_f(t)=\mathbb E f(Z)f(Z')$ for standard normals of correlation $t$. There is a unique $t_*\in(0,1)$ with
\[
 K_f(t_*)=P t_* .
\]
Indeed $K_f(0)>0$, $K_f(1)=P$ and $K_f'(1-)=p>P$. The derivative follows by Gaussian integration by parts for the Lipschitz function $f$, giving $K_f'(t)=\Pr(Z>a_*,Z'>a_*)$. This derivative increases strictly for $0<t<1$ since the derivative of the last probability equals the positive bivariate density at $(a_*,a_*)$, by differentiating the Gaussian density and integrating twice. Thus $K_f'(t_*)<P$. The parameter $t_*$ fixes a variance. It is unrelated to a rotation of the game.

Let $\tau=t_*^{-1}-1$, $a=a_*\sqrt{1+\tau}$ and take independent standard normals $z,G$. At fixed $z$ use the conditional law $\pi_z$ given by
\begin{equation}\label{eq:latent}
 L=z-a+\sqrt\tau\,G,\qquad x=\ell L_+,\qquad y=a+L_- .
\end{equation}
This law is supported on the two equilibrium rays with tie $a$. Write $\mathbb E_z$ for expectation conditional on $z$ and $p_z=\Pr(L>0\mid z)$. Two independent draws given $z$ have standardized pre-threshold normals of correlation $t_*$. Thus
\[
 \mathbb E(\mathbb E_z L_+)^2=P,\qquad
 \mathbb E L_+^2=(1+\tau)P,\qquad
 \mathbb E p_z^2=K_f'(t_*)<P .
\]
For $m=\mathbb E_z x$, $g=\mathbb E_z y$, set $e=\mathbb E m'(z)=\ell p$. Then
\[
 \mathbb E m^2=1,\qquad D=\mathbb E\operatorname{Var}_z x=\tau,\qquad
 g=z-\rho e m,\qquad \mathbb E(m')^2=\mathbb E p_z^2/P<1 .
\]
These are precisely the hard projection centering and transfer conditions of Theorem~\ref{th:oneaxis}. The function $m$ is positive, smooth and of at most linear growth. Its first derivative is bounded and all higher derivatives are bounded by constants depending on $\tau$.

\paragraph{The predicted exponent and central pair condition.}
Use the centered variables
\[
 \xi=(L_+-\mathbb E_z L_+)/\sqrt\tau,\qquad
 \omega=(L_--\mathbb E_z L_-)/\sqrt\tau .
\]
Then $\xi+\omega=G$, $X=(x-m)/\sqrt D=\xi/\sqrt P$, and $Y=(y-g)/\sqrt D=\omega$. Gaussian integration by parts gives $\mathbb E_z \xi G=p_z$, so
\[
 \mathbb E \xi^2=P,\qquad \mathbb E\xi\omega=p-P=\epsilon p,\qquad
 \mathbb E\omega^2=1-2p+P,\qquad
 \zeta=\mathbb E XY=\epsilon p/\sqrt P .
\]
Consequently $\theta=r\zeta/(1+r)=-\sqrt P$ and $R=Y-\theta X=G$ exactly. In the central test of Theorem~\ref{thm:hardpair} the site moments therefore satisfy
\[
 C=\mathbb E_z XR=p_z/\sqrt P,\qquad V=\mathbb E_z R^2-1=0.
\]
The eigenvalues of the central test matrix are $\mathbb E C^2$ times $1,1,r,r$, all of modulus strictly less than one. This is the same strict inequality as for the one-axis transfer.

The differential entropy of the two-ray law, integrated over $z$, is $\tfrac12\log(2\pi e_{\rm nat}\tau)+p\log\ell$ where $e_{\rm nat}=\exp(1)$. The factor $\ell$ appears only on the active ray. Using $\gamma_{g,D}$ for the normal density with mean $g$ and variance $D$, the exponent in the lower-bound construction equals
\begin{align}
 2\mathbb E\log\frac{\gamma_{g,D}(y)}{\pi_z(x,y)}
 +\frac{r\zeta^2}{1+r}+p(\log p-1)
 &=1-(1-2p+P)-p\log P-\epsilon p+p(\log p-1)\notag\\
 &=-p\log\rho>0 . \label{eq:negrate}
\end{align}

\subsection{The joint two-copy entropy inequality}\label{sec:negpair}
The following triangular change of variables handles the signed likelihood correction at all interior overlaps. On each side $i=1,2$, with $j=3-i$, couple two copies conditionally on $z$ with both marginals equal to $\pi_z$. Let $I_i$ be the relative entropy of this joint law from the conditionally independent law, averaged over $z$. The bijection in \eqref{eq:latent} identifies each copy with its Gaussian $G$. Finite $I_i$ will be assumed since infinite entropy gives the strict bound at interior overlaps automatically ($\mathcal G$ is finite for $|u_i|<1$).

Set $u_i=\mathbb E X_i^1 X_i^2$, $s_i=\sqrt{1-u_i^2}>0$. For a column of two coordinates let
\[
 F_i=\begin{pmatrix}X_i^1\\(X_i^2-u_i X_i^1)/s_i\end{pmatrix},
 \qquad
 W_i=\begin{pmatrix}Y_i^1\\(Y_i^2-u_j Y_i^1)/s_j\end{pmatrix},
 \qquad U_i=\mathbb E F_i W_i^\top .
\]
Then $\mathbb E F_i F_i^\top=I_2$ and $U_{i,11}=\zeta$. Write $H_i=\sqrt P F_i+W_i$. In particular $H_{i,1}=G_i^1$.
For $x_i'>0$ and $\alpha_i\in\mathbb R$ set
\[
 H'_{i,1}=H_{i,1},\qquad
 H'_{i,2}=\sqrt P x_i' F_{i,2}+W_{i,2}+\alpha_i F_{i,1}.
\]
Conditionally on $z$, the map $(G_i^1,G_i^2)\mapsto H'_i$ is a triangular bijection. In its second variable it is continuous, increasing and piecewise affine, of slope $x_i'/s_i$ when $L_i^2>0$ and $1/s_j$ when $L_i^2<0$. Therefore its mean log Jacobian is $p\log(x_i'/s_i)-(1-p)\log s_j$.

Let $I'_i$ be the averaged relative entropy of $H'_i$ from two independent standard normals conditional on $z$. By change of variables and a quadratic expansion,
\begin{align}
 I_i={}& I'_i+p\log(x_i'/s_i)-(1-p)\log s_j
  +\tfrac12\mathbb E(\|Y_i^{1:2}\|^2-\|W_i\|^2)
  +\sqrt P(2\zeta-\operatorname{tr} U_i) \notag\\
 &-(x_i'-1)a_i-\tfrac12P(x_i'-1)^2
       -\alpha_i U_{i,12}-\tfrac12\alpha_i^2,\qquad
 a_i=P+\sqrt P U_{i,22}. \label{eq:negKL}
\end{align}
Here $Y_i^{1:2}=(Y_i^1,Y_i^2)^\top$. For the expansion at $x_i'=1,\alpha_i=0$, the squared input contribution is $\mathbb E\|(G_i^1,G_i^2)\|^2$ with $G_i^h=\sqrt P X_i^h+Y_i^h$. This gives the first line because $\mathbb E\|F_i\|^2=2$ and $\mathbb E X_i^hY_i^h=\zeta$. The second line uses $\mathbb E F_{i,1}F_{i,2}=0$.

Let $\mathcal G$ denote the score gain of \eqref{eq:hardgain}. For $U=U_1$, $V=U_2^\top$, put
\[
 \Psi(U,V)=-\frac{\rho}{4(1-\rho)}\|U+V\|_{\rm F}^2+
              \frac{\rho}{4(1+\rho)}\|U-V\|_{\rm F}^2 .
\]
Thus
\[
 \mathcal G=\sum_i\left[-\log s_j+
 \tfrac12\mathbb E(\|Y_i^{1:2}\|^2-\|W_i\|^2)\right]
 +\Psi(U,V)+\frac{2\rho\zeta^2}{1-\rho}.
\]
In $\mathcal G-I_1-I_2$, the two linear trace terms in \eqref{eq:negKL} complete the negative square of $\Psi$ since $\rho\zeta/(1-\rho)=\sqrt P$. The matrix term becomes exactly $\Psi(U-\zeta I_2,V-\zeta I_2)$.
Take $\alpha_i=-U_{i,12}$, so the contribution to the cost from these two tilts is $\tfrac12\sum_i U_{i,12}^2$. It absorbs both off-diagonal entries by
\[
 \frac{u^2}2+\frac{\rho(u+v)^2}{4(1-\rho)}
       -\frac{\rho(u-v)^2}{4(1+\rho)}
 =\frac{(u+\rho v)^2}{2(1-\rho^2)}\ge0 ,
\]
first for $(u,v)=(U_{1,12},U_{2,21})$ and then with the sides swapped.

For the diagonal entries choose $x_1'=x$, $x_2'=1/x$ with $x>0$, so the logarithmic tilt costs cancel. Put $d=(x-1/x)/2$ and $c=(x+1/x)/2$. The remaining contribution to the cost from the second line of \eqref{eq:negKL} is
\begin{align*}
 &-d(a_1-a_2)-(c-1)(a_1+a_2)-P[d^2+(c-1)^2]\\
 &\qquad =-d(a_1-a_2)-(P+p)d^2+
 (c-1)(2p-a_1-a_2)+(p-P)(c-1)^2\\
 &\qquad \ge -d(a_1-a_2)-(P+p)d^2-\frac{(a_1+a_2-2p)^2}{4(p-P)} .
\end{align*}
Here $d^2=c^2-1$. Choose $d=-(a_1-a_2)/(2(P+p))$, possible for a unique $x>0$. Then the last line is
\[
 \frac{(a_1-a_2)^2}{4(P+p)}-\frac{(a_1+a_2-2p)^2}{4(p-P)} .
\]
Since $a_i-p=\sqrt P(U_{i,22}-\zeta)$ this exactly absorbs the remaining diagonal contribution of $\Psi$. We obtain
\begin{equation}\label{eq:negstrict}
 \mathcal G-I_1-I_2\le -I'_1-I'_2\le0 .
\end{equation}

\paragraph{The equality case.}
Equality requires that $H'_i$ be a standard normal pair given $z$. Fix almost any such $z$. Then
\[
 x_i'\xi_i^2/s_i+\omega_i^2/s_j
 = H'_{i,2}+(x_i'u_i/s_i-\alpha_i/\sqrt P)\xi_i^1
                +(u_j/s_j)\omega_i^1 .
\]
The right side is a sum of a standard normal and an independent random shift since $H'_{i,1}=G_i^1$. Its density is continuous and strictly positive. The left side is a continuous increasing piecewise affine transform of a standard normal with a finite breakpoint and slopes $x_i'/s_i,1/s_j$. Continuity of the density forces the two slopes to agree. Consequently the left side equals $G_i^2/s_j$. Deconvolution by the nonvanishing Gaussian characteristic function proves that the shift on the right is Gaussian, possibly constant. A continuous piecewise affine function of a standard normal with a single finite breakpoint can be Gaussian only when its slopes agree. A zero slope would give an atom unless constant, opposite signs would give one-sided support, and unequal slopes of the same sign give a density jump. Thus the shift equals $(u_j/s_j)G_i^1$ by centering, and
\[
 G_i^2=u_j G_i^1+s_j H'_{i,2}.
\]
This formula holds on both sides with the other side's overlap.

Let $T(v)$ be the average product $\mathbb E X^1 X^2$ obtained by coupling the two $G$ variables as jointly normal of correlation $v$ at fixed $z$. The conditional Hermite expansion gives $T(v)=\sum_{k\ge1}b_k v^k$ with $b_k\ge0$, $\sum b_k=1$, and $b_1=\mathbb E p_z^2/P<1$. There is no constant term by conditional centering. Hence $|T(v)|<|v|$ for $0<|v|<1$. Since $u_i=T(u_j)$ for both sides, only $u_1=u_2=0$ is possible. The Gaussian representation then gives conditional independence. This proves the required strict comparison for every coupled law other than the product. On a compact interior overlap range the comparison is uniform away from the product by tightness of couplings with fixed marginals, continuity of second moments by uniform integrability, and lower semicontinuity of relative entropy.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:negative}]
Both rays have positive continuous densities on their interiors at every finite field. Thus the conditional covariance of $(X,R)$ is positive definite. The tie $a$ is positive. Lemma~\ref{lem:hardapprox} supplies the regularizations with $p_b=p$ and $\mathbb E(m_b')^2\to\mathbb E(m')^2<1$, so Theorem~\ref{th:oneaxis} gives the stated direction of transfer at each sufficiently accurate regularization. The central test, \eqref{eq:negrate} and the strict comparison just proved verify the remaining hypotheses in Theorem~\ref{thm:hardpair}. This gives the lower estimate for every required sequence of support sizes. For the upper estimate, Theorem~\ref{thm:biased} gives
\[
 \mathbb E Z_{n,k}\le K n^C\rho^{1-k}
\]
for absolute constants $C,K$. Apply Markov's inequality.
\end{proof}

\subsection{Perturbing the support fraction}
The match at $p$ has a first-order extension, even though a positive linear gain rules out $p$ as the dominant support fraction.

\begin{corollary}\label{cor:negperturb}
For each fixed $0<\rho<1$ there are $C_\rho<\infty$, $v_0>0$ such that whenever $|v|<v_0$, $q=p+v$ and $k/n\to q$, for all fixed $\varepsilon>0$ with probability tending to one,
\[
 -q\log\rho-C_\rho v^2-\varepsilon
 \le\frac1n\log Z_{n,k}(-\rho)
 \le -q\log\rho+\varepsilon.
\]
In particular there exists $c_\rho>0$ such that with probability tending to one
\[
 \frac1n\log N_n(-\rho)>-p\log\rho+c_\rho,\qquad
 \frac{\sum_{k/n\le p+c_\rho}Z_{n,k}}{N_n(-\rho)}
 \le e^{-c_\rho n}.
\]
\end{corollary}

\begin{proof}
Choose a smooth function $\psi\ge0$ of compact support in $z$ with $\mathbb E\psi(z)=1$ and a smooth signed density $h$ of compact support in $(0,\infty)$ with
$\int h=1$, $\int xh(x)\,dx=\int x^2 h(x)\,dx=0$. Three translates of the same unit-mass smooth bump centered at three distinct positive numbers suffice by the Vandermonde determinant. On the active ray add $v\psi(z)h(x)$ to the site density and on the inactive ray subtract $v\psi(z)h(a-y)$. This gives a probability density $\pi_{v,z}$ for small $|v|$ because the original densities have a positive minimum on these compact sets. The active probability averaged over the field becomes $q$. All first and second moments of $(x,y)$ given $z$ stay fixed since $x$ and $a-y$ have zero product. Thus all projection and central tests are unchanged.

Let $D_v=\mathbb E D_{\rm KL}(\pi_{v,z}\Vert\pi_z)=O(v^2)$ by the bounded relative perturbation. Under the original law
\[
 \log\pi_z(x,y)=-\tfrac12\log(2\pi\tau)
 -\frac{(y+x/\ell-z)^2}{2\tau}-J\log\ell .
\]
The quadratic term has the same expectation under either law, as does $\log\gamma_{g,D}(y)$. Consequently the rate \eqref{eq:hardrate} at the perturbed law is
\[
 S(v)=-p\log\rho+2v\log\ell-2D_v
             +q(\log q-1)-p(\log p-1)
     =-q\log\rho-2D_v+q\log(q/p)-v .
\]

We detail the stability step for this use of Theorem~\ref{thm:hardpair}.
For the approximating densities of Lemma~\ref{lem:hardapprox} write $p_b$ for their mean activity. Make the same additive changes there with coefficient $q-p_b$. On the chosen compact field and ray sets those densities converge uniformly to the limiting positive densities, by the truncation and rescaling in that lemma. Thus these changes are admissible for large $b$ and small $|v|$. They preserve the regularized conditional moments, and in particular the transfer test. Their exponents converge to $S(v)$ for each fixed $v$ by bounded convergence on the compact sets and the original convergence elsewhere.

For all sufficiently large $b$ and sufficiently small $|v|$, Theorem~\ref{thm:hardpair} gives the conclusion at the actual perturbed approximation, with arbitrary exponent slack. Indeed if this failed one could choose $b_j\to\infty$, $v_j\to0$ on which the conclusion fails. Those laws form a regularizing sequence for the \emph{original} law. All convergence hypotheses persist under the vanishing compact perturbations, and the transfer tests are unchanged. The theorem therefore applies for every sufficiently large $j$, a contradiction. This argument uses strictness only at the original law. Taking $b$ large for the given $v$ and $\varepsilon$ proves the lower estimate. The upper estimate follows as before.

Finally $S'(0)=-\log\rho>0$. Fix $v>0$ sufficiently small for a strictly positive gain, take the error below a quarter of that gain and use the same mean bound on the entire range $k/n\le p+c_\rho$. Choosing $c_\rho$ sufficiently small proves both assertions.
\end{proof}

\subsection{A sharp typical slope and support bounds near zero sum}

\begin{corollary}\label{cor:negslope}
Let $\epsilon=1+r\downarrow0$ and recall $L_n(r)=n^{-1}\log N_n(r)$. For each fixed $\epsilon\in(0,1)$ and $\varepsilon>0$, with probability tending to one,
\[
 -p\log(1-\epsilon)-\varepsilon\ \le L_n(-1+\epsilon)
                    \le\beta(-1+\epsilon)+\varepsilon .
\]
The two deterministic bounds have expansions
\[
 -p\log(1-\epsilon)=\frac\epsilon2-\frac{\epsilon^2}{4}+O(\epsilon^3),
 \qquad
 \beta(-1+\epsilon)=\frac\epsilon2-\frac{3\epsilon^2}{16}+O(\epsilon^3).
\]
In particular for every finite $h\ge1$,
\[
 \lim_{\epsilon\downarrow0}\limsup_{n\to\infty}
 \mathbb E\left|\frac{L_n(-1+\epsilon)}{\epsilon}-\frac12\right|^h=0.
\]
For each $\delta>0$ and each sufficiently small fixed $\epsilon>0$, with probability tending to one, the fraction of equilibria outside
\[
 \left|\frac{k}{n}-\left(\frac12-\frac{3\epsilon}{8}\right)\right|
       \le (1/8+\delta)\epsilon
\]
is exponentially small in $n$. This last conclusion applies to a uniform equilibrium selected after sampling the game. The limits concern fixed interior correlations followed by $\epsilon\downarrow0$.
\end{corollary}

\begin{proof}
The lower estimate follows from Theorem~\ref{thm:negative} and the upper from Theorem~\ref{thm:annealed}. Using $b_0=\sqrt{2/\pi}$, equation \eqref{eq:negativep} becomes
\[
 \epsilon=a_*\,\frac{\varphi(a_*)}{\Phi(-a_*)}-a_*^2,\qquad
 a_*=\epsilon/b_0+O(\epsilon^2),\qquad
 p=\tfrac12-\epsilon/2+O(\epsilon^2).
\]
This proves the first expansion. The second and the expansion
$p_{\rm pool}(-1+\epsilon)=1/2-3\epsilon/8+O(\epsilon^2)$ are from Section~\ref{sec:concavity}. At fixed $\epsilon$ use $0\le L_n\le\log 4$ almost surely by existence and generic uniqueness on each support pair, then take the error to zero and finally send $\epsilon$ to zero. This proves the moment claim.

We give details of the support comparison. For $q=k/n$ tending to a fixed positive fraction, write $B(q,\epsilon)$ for the limiting normalized log mean at that fraction from Theorem~\ref{thm:annealed}. We will use
\begin{equation}\label{eq:negcurvature}
 B(q,\epsilon)=\beta(-1+\epsilon)
   -(4+o(1))(q-p_{\rm pool}(-1+\epsilon))^2
 \quad\text{as } (q,\epsilon)\to(1/2,0).
\end{equation}
Here is the local maximization proof. In this paragraph only, $a,b$ denote direction means and $t,u$ denote thresholds. With $m=(at+bu)/2$, $d=(at-bu)/2$, the objective for $B$ is
\begin{align*}
 F={}&2H(q)-2q\log2+(1-q)\log(\Phi(t)\Phi(u))-q(I(a)+I(b))\\
 &-\frac q2[(1-a^2)t^2+(1-b^2)u^2]
    -q\left(\frac{m^2}{\epsilon}+\frac{d^2}{2-\epsilon}\right),
\end{align*}
where $H$ is binary entropy and $I$ is the direction rate of Section~\ref{sec:direction}. At $\epsilon=0$ set $m=0$ and drop $m^2/\epsilon$.

For $q$ bounded away from zero the unique zero of the maximized endpoint problem is attained at $q=1/2,a=b=b_0,d=0$. Indeed the exponential localization at zero sum in Section~\ref{sec:locmin} excludes every fixed neighborhood disjoint from this point by the local lower bound of the same direction and Gaussian integral as in Theorem~\ref{thm:annealed}. At $\epsilon=0$ the matched scalar $Z$ there satisfies $Z/\sqrt n=\sqrt q\,d$. To see that this localization persists for near-optimal trials tending to the endpoint, $I$ diverges at $0,1$ and the last two quadratic costs bound $m/\sqrt\epsilon,d$ whenever $F$ is bounded below and $q$ is bounded away from zero. Thus any limit of trials with $\liminf F\ge0$ lies at the stated point by upper semicontinuity.

Near it the equation $\epsilon\partial_m F=0$ eliminates $m$ analytically since the derivative in $m$ of the extended equation is $-2q$ at $\epsilon=0$. Substitution gives an analytic objective through zero because $m=O(\epsilon)$. At $q=1/2,\epsilon=0$, put $A=a-b_0$, $B'=b-b_0$. Its second-degree terms in the remaining variables are
\[
 -\frac{I''(b_0)}4(A^2+(B')^2)
 +\frac{d(B'-A)}{2b_0}
 -\left(\frac1{2b_0^2}+\frac14\right)d^2 .
\]
The form is strictly negative definite, since $I''(b_0)>1$. Hence the maximizing triple near the endpoint is analytic and unique. For $q$ near $1/2$ at $\epsilon=0$ the triple stays $(b_0,b_0,0)$, with value $2(H(q)-\log2)$. Indeed this is a stationary triple and the local solution is unique. A maximizing sequence with $(q,\epsilon)\to(1/2,0)$ must enter this neighborhood by the trial at the endpoint triple with $m=0$ and the localization just proved. Thus $B_{qq}\to-8$. Taylor's theorem at the pooled optimum proves \eqref{eq:negcurvature}.

The gap between the two deterministic bounds is $\epsilon^2/16+O(\epsilon^3)$. For $q$ outside the claimed interval and sufficiently small $\epsilon$, \eqref{eq:negcurvature} therefore puts the fixed-size mean rate below $-p\log(1-\epsilon)$ by at least $c_\delta\epsilon^2$ in a neighborhood of $1/2$. The localization above excludes larger $q$ outside that neighborhood, and the entire range $q\le1/4$ is covered by Theorem~\ref{thm:biased}. The argument is uniform for the excluded fractions at fixed sufficiently small $\epsilon$ by subsequence compactness and the fixed-size formula along all sequences. Summing over $k$, applying Markov's inequality and using Theorem~\ref{thm:negative} for the denominator proves the assertion.
\end{proof}

Thus the possible difference between the log mean exponent and the typical lower bound is of second order at zero sum. The support interval depends on that second-order estimate. Neither step presupposes a limiting typical exponent at a fixed correlation.

\section{Counting under the negative-correlation projection}\label{sec:projected}
The support-specific exponent in Theorem~\ref{thm:negative} is a lower bound for the total. To quantify the possible improvement near zero sum we condition the upper calculation on the same single field. The resulting bounds will also localize the competitors in Section~\ref{sec:bridge}.
\subsection{An upper bound from the single hard projection}\label{sec:oneupper}

Use $r=-\rho\in(-1,0)$, the unregularized $m,g$ in
\eqref{eq:latent} and the auxiliary law of Theorem~\ref{th:oneaxis}
with $u=m$. In particular $\mathbb E m^2=1$, $m>0$,
$g=z-\sqrt P\,m$ and $m$ is of at most linear growth.
Use empirical norm $|x|_n^2=x^\top x/n$ and normalize each equilibrium
strategy to $|x_i|_n=1$. Write $y_i=M_{ij}x_j$ for the scores, $j=3-i$.
Both signs of the ties $\nu_i=\max y_i$ are allowed.

For each side let a standard normal $z$ index an arbitrary conditional
density on the rays $x_i>0,y_i=\nu_i$ and $x_i=0,y_i<\nu_i$,
measured in the free coordinate. Write $h_i$ for its average conditional
differential entropy on these rays, including the label entropy.
Use joint expectation over $z$ and the site on its side. Require
\[
 \Pr(x_i>0)=q,\quad \mathbb E x_i^2=1,\qquad
 c_i=\mathbb E m x_i,\quad s_i=(1-c_i^2)^{1/2}>0.
\]
Define
\[
 H_i=(x_i-c_i m)/s_i,\quad W_i=(y_i-c_jg)/s_j,\quad
 \zeta_i=\mathbb E H_iW_i,\quad a_i=\mathbb E mW_i,\quad
 b_i=\mathbb E zH_i .
\]

\begin{proposition}\label{prop:oneupper}
Fix a compact set of $(q,\nu_1,\nu_2)$ with $0<q<1$.
Count equilibria with $(k/n,\nu_1,\nu_2)$ in this set and both
matrix operator norms at most a fixed $B$. For any fixed $\varepsilon>0$,
the normalized log count is at most the supremum of
\begin{align}
 &q(\log q-1)+\Psi_{-\rho}(\zeta_1,\zeta_2)\notag\\
 &\quad+\sum_{i=1}^2
 \left[h_i-\tfrac12\log(2\pi s_j^2)-\tfrac12\mathbb E W_i^2
 +\tfrac12 a_i^2-\frac{(a_i+\rho b_j)^2}{2(1-\rho^2)}\right]
 \label{eq:oneupper}
\end{align}
plus $\varepsilon$ with probability tending to one in the ordinary game.
Take the supremum over this compact set and the above densities with
$\max(\mathbb E y_i^2,\mathbb E W_i^2)\le B^2+\varepsilon$. Here
$\Psi_r(a,b)=(rab-r^2(a^2+b^2)/2)/(1-r^2)$.
One may further restrict the two empirical strategy averages
$n^{-1}\sum_k x_{ik}$ to a closed set, requiring their population
counterparts $\mathbb E x_i$ in the supremum to be within $\varepsilon$
of this set. A sufficiently large absolute $B$ retains all equilibria with high
probability. The same proof bounds the marked conditional first moment
on typical fields at exponential scale.
\end{proposition}

\begin{proof}
Use $\langle x,y\rangle=x^\top y/n$, $x\otimes y=xy^\top/n$ for
the finite arrays. First condition on typical fields in the auxiliary
law. Put $U_i=m_i/|m_i|_n$ and $g_i^n=z_i-\rho e_j U_i$ with the
empirical $e_j$ in Theorem~\ref{th:oneaxis}. These differ from $m_i,g_i$
by $o(1)$ in empirical norm. Use empirical $c_i=\langle U_i,x_i\rangle$
and define $s_i,H_i,W_i$ accordingly with $U_i,g_i^n$ replacing $m,g$.
Uniformly over allowed supports $s_i$ is bounded below, since the
omitted set contains a fixed positive fraction of sites and $m>0$
almost surely. Indeed choose a lower cutoff on $m$ violated with
probability below half that fraction. The population version follows
in the same way. In the finite game $W_i=M_{ij}H_j$ exactly, so the mark
bounds both $|W_i|_n$ and $|y_i|_n$ by $B$.

Rotate the row and column bases to put the two $U$ directions first.
The conditional mean is
\[
 M^0_{ij}=g_i^n\otimes U_j-\rho U_i\otimes
  (g_j^n-\langle g_j^n,U_j\rangle U_j).
\]
This follows by conditioning each first column in its own orientation
and using matched-cell correlation on each first row off the crossing.
At fixed inputs $W_i$ therefore has mean $-\rho b_j U_i$, since
$\langle g_j^n,H_j\rangle=\langle z_j,H_j\rangle=b_j$.
Its covariance is $I-\rho^2 U_i\otimes U_i$ and its cross covariance
with $W_j$ is $-\rho H_i\otimes H_j$.
The displayed scalar product notation for $\otimes$ is used in these
ordinary coordinate covariances. On the two $H$ directions this is
just a correlated pair. The normalized log density of the full scores
is thus exactly the Gaussian terms in \eqref{eq:oneupper} with empirical
averages, up to $O_\rho(1/n)$ from the finite determinant factors.

For the counting step use the sphere and tie variables as in
Section~\ref{sec:correlated-upper}. The homogeneous conditional matrix space is
given by $M_{ij}U_j=0$ on each edge, with positive covariance there.
Restriction to active columns is onto by the omitted mass of $U_j$,
so active submatrices have joint densities. The same holds with an
extra tied row, giving the usual genericity. The incidence formula
integrates the score density on the ties and inactive scores, times
the conditional marked Jacobian product, over the two positive
support spheres and the two ties. The product costs at most
$\exp\{nq(\log q-1)+o(n)\}$. Indeed, after fixing all scores the
two blocks between complements of $\operatorname{span}(U_i,x_i)$
are independent of the revealed parts by Gaussian orthogonality,
and have projected Gaussian marginals of variance scale $1/n$.
The rest has bounded rank and bounded norm on the mark. Compress to
the active tangent and project the active rows off the constant.
The constant column for each tie contributes $\sqrt k$. Conditional
on the low rank parts, expand the determinants in their boundedly
many singular values, discarding the mark after using the norm bound.
Each remaining minor of order $l$ has second moment at most $l!n^{-l}$
by the two covariance contractions. Cauchy--Schwarz and Stirling
give the stated cost.

Here is a justification of the entropy bound that allows second
moments to escape in a weak limit. At a site write $J=\mathbf1_{x>0}$,
$Z=\nu-y$ and use the common free coordinate $v=x+Z>0$.
The reference measure is counting measure on $J$ times $dv$.
On each side keep empirical moments of
\[
 T=(J,x,Z,x^2,Z^2,mx,mZ,zx,zZ).
\]
They range in a compact box by the norm mark and field averages.
Since $xZ=0$ and $m,g$ depend only on the field, these moments,
the tie values and field-only averages determine the limiting
Gaussian cost continuously. Using the population field-only
averages and undoing finite corrections costs $o(1)$ uniformly.

For an exponential tilt $\lambda\cdot T$ with both squared-coordinate
coefficients negative set
\[
 A(\lambda)=\mathbb E_z^{\rm out}\log
    \sum_{J=0}^1\int_0^\infty e^{\lambda\cdot T}\,dv .
\]
On a small bin about the moment vector $w$, the normalized log volume
including the support sum is bounded by $A(\lambda)-\lambda\cdot w$
up to an error vanishing with the mesh and $n^{-1}$.
Indeed freeze the tilt, restore the moment cost, and drop the support
constraints after summing. To pass from the sphere to the free
positive orthant, thicken its radius by a factor in $[1,1+1/n]$.
The tilted exponent changes by $O(1)$ by Cauchy--Schwarz, and
the radial interval costs a polynomial. The free inactive variables
are exactly the slacks $Z$ for every tie. Empirical log normalizers
converge by a quadratic field envelope. Bounded tie intervals cost
only a constant. A finite subcover permits pointwise choices of tilts
with any fixed strict slack.

In fact
\[
 \inf_\lambda\{A(\lambda)-\lambda\cdot w\}
 =\lim_{\delta\downarrow0}\sup\{h:\|\mathbb ET-w\|<\delta\}
\]
over conditional densities with finite second moments, with $h$
their average conditional entropy. To verify this identity let the
exact-moment entropy supremum be $f(w)$, equal to $-\infty$ when
infeasible. It is concave by mixing, proper and bounded above by
an affine function by comparison with the tilt $-v^2$. Its concave
conjugate in the convention $\sup_w(f(w)+\lambda\cdot w)$ equals
$A(\lambda)$ for all real $\lambda$ with extended values. The
entropy inequality gives one direction. For the reverse use the
normalized tilt restricted to $0<v<N$ and pass to the limit by
monotone convergence after subtracting the integral's log at $N=1$.
Positive squared coefficients yield infinity. Zero coefficients may
be approached from below by the same monotone argument. Concave
biconjugation gives the stated upper semicontinuous closure.

At each limiting moment vector the approximating laws can be made
to have exactly the indicated activity and strategy second moment.
First mix in $o(1)$ mass of an independent bounded free-coordinate
law with activity zero or one as needed to hit $q$. This preserves
all moment limits and by concavity loses $o(1)$ entropy along any
sequence approaching a finite supremum. Then scale the active free
coordinate by $1+o(1)$ to give $\mathbb E x^2=1$, changing entropy by
$q\log(1+o(1))$. Both score second moments stay below $B^2+\varepsilon$.
Thus every limiting upper cost is covered by \eqref{eq:oneupper}.
This proves the conditional first moment bound. Apply Markov and
Theorem~\ref{th:oneaxis} to the resulting game-only event. The final
norm assertion follows by a fixed net for each ordinary Gaussian matrix.
\end{proof}

\subsection{Sharp second order at the negative endpoint}\label{sec:sharpminus}
We now use the same one-axis field for both bounds. The fields force the candidate strategies to approximate the projected strategies on a scale that determines the support shift.

\begin{theorem}\label{thm:sharpminus}
There are constants $C,c>0$ (not computed: the proof argues along sequences by compactness) such that for every sufficiently small fixed $\epsilon>0$, at $r=-1+\epsilon$ with probability tending to one,
\[
 \left|\frac1n\log N_n(r)-
       \left(\frac{\epsilon}{2}-\frac{\epsilon^2}{4}\right)\right|\le C\epsilon^3.
\]
In the same games the fraction of equilibria violating
\[
 \left|k/n-(1/2-\epsilon/2)\right|
 +\left|\nu_1-\epsilon/\sqrt{2/\pi}\right|
 +\left|\nu_2-\epsilon/\sqrt{2/\pi}\right|
 \le C\epsilon^2
\]
is at most $\exp(-c\epsilon^3 n)$. Here $\nu_i$ is the tie for Euclidean unit directions with unscaled payoff matrices.
These estimates localize the count before the exact identification at fixed correlation in Section~\ref{sec:identification}.
\end{theorem}

\begin{proof}
Retain the notation of Proposition~\ref{prop:oneupper}. Use $p,P,a_*,a,\tau,\ell$ from \eqref{eq:negativep}--\eqref{eq:latent}. In particular $p=1/2-\epsilon/2+O(\epsilon^2)$ and $a=O(\epsilon)$. We first record
\[
 \sqrt\tau\asymp\epsilon,\qquad
 V(z)=\sqrt P m(z)=(z-a)_++e(z),\qquad
 U(z)=a-g(z)=(a-z)_++e(z),
\]
where $0\le e(z)\le C\epsilon\exp(-c(z-a)^2/\epsilon^2)$ for numerical constants $C,c>0$. Indeed $t_*\to1$ by strict convexity of $K_f$ and the tangent at one in the limit $a_*=0$. Integrating the bivariate density derivative twice, with $\alpha=\arccos(t_*)$, gives
\[
 \epsilon p=\frac1{2\pi}\int_0^\alpha
   \frac{\cos u-\cos\alpha}{1-\cos\alpha}
             \exp\!\left(-\frac{a_*^2}{1+\cos u}\right)\,du .
\]
The right side is comparable to $\alpha$. The estimates on $e(z)$ follow from the conditional Gaussian positive and negative parts. In particular $\mathbb E U V=O(\epsilon^3)$.

Let $\mathcal U$ denote the objective in \eqref{eq:oneupper}. We show that along any sequence of trials as $\epsilon\downarrow0$ with
\begin{equation}\label{eq:sharpcomp}
 |q-1/2|+|\nu_1|+|\nu_2|=O(\epsilon),\qquad
 \mathcal U\ge -p\log\rho-\epsilon^3,
\end{equation}
one has $q=p+O(\epsilon^2)$. In this assertion the constraints of Proposition~\ref{prop:oneupper} are understood.

\paragraph{Entropy control.}
Use two reciprocal multipliers $\lambda_i>0$, $\lambda_1\lambda_2=1$, and put
\[
 K_i=\sqrt P\,\lambda_i,\qquad
 T_i=W_i-a_i m+K_i H_i,\qquad
 D_i=D_{\rm KL}(\mathcal L(z,T_i)\Vert\gamma\otimes\gamma)
\]
where $\gamma$ is standard normal. The map along the rays to $T_i$ at fixed $z$ is a bijection up to the breakpoint with slopes $K_i/s_i$ and $1/s_j$. Since $\mathbb E mH_i=0$ and $\mathbb E H_i^2=1$, the entropy change gives
\begin{align*}
 \mathcal U={}&q(\log(q/P)-1)+\Psi_{-\rho}(\zeta_1,\zeta_2)\\
 &+\sum_i\left(K_i^2/2+K_i\zeta_i-D_i-
          \frac{(a_i+\rho b_j)^2}{2(1-\rho^2)}\right).
\end{align*}
Set $A_i=P+\sqrt P\,\zeta_i$ and choose
$(\lambda_1-\lambda_2)/2=-(A_1-A_2)/(2(P+p))$.
Write $C_*=(\lambda_1+\lambda_2)/2$. The reciprocal-square calculation in Section~\ref{sec:negpair}, retaining the completed square, gives the exact identity
\begin{align}
 \mathcal U={}&-q\log\rho+q\log(q/p)+p-q
 -\frac{\left(\sqrt P(\zeta_1+\zeta_2)-2(p-P)C_*\right)^2}{4(p-P)}
 \notag\\[-1mm]
 &-\sum_i\left[D_i+\frac{(a_i+\rho b_j)^2}{2(1-\rho^2)}\right].
 \label{eq:sharpexact}
\end{align}
Thus \eqref{eq:sharpcomp} implies
\[
 D_i=O(\epsilon^2),\quad a_i+\rho b_j=O(\epsilon^{3/2}),\quad
 \sqrt P(\zeta_1+\zeta_2)=2(p-P)C_*+O(\epsilon^{3/2}).
\]
In particular $T_i$ has bounded second moment by the Gaussian entropy inequality. Since $\mathbb E H_iT_i=K_i+\zeta_i$, summing bounds $2p C_*/\sqrt P$ up to $O(\epsilon^{3/2})$. Thus $\lambda_i$ are bounded above and away from zero. The $a_i$ are bounded since $|b_i|\le1$, hence $\mathbb E W_i^2$ is bounded as well.

We use two simple consequences of the entropy bounds. Uniformly over tests bounded in absolute value by $C(1+z^2+T_i^2)$ the expectations under the actual law and under independent normals differ by $O_C(\epsilon)$. Apply the entropy inequality with tilt $\pm\epsilon$ to the centered test, whose log generating function under independent normals is $O_C(\epsilon^2)$ by its exponential envelope. In particular the squares of $T_i$ are uniformly integrable along the sequence. For bounded tests with reference variance $O(\epsilon)$ the difference is at most $D_i/u+C\epsilon u$ for any $0<u\le1$. Indeed the log generating function of the centered test at $\pm u$ is bounded by $C\epsilon u^2$ by the variance bound on the exponential remainder.

\paragraph{The overlaps approach one.}
Pass to subsequences on which the bounded scalar parameters converge. If both $s_i$ stay bounded below, then the limiting $b_i$ are strictly negative. In fact $b_i=\mathbb E gH_i$, since $\mathbb E mH_i=0$, and $g\to\min(z,0)$ while $m\to\sqrt2 z_+$. On $z<0$ the limiting $H_i$ is nonnegative, and strictly positive with positive probability because $T_i$ tends to an independent normal with unbounded upper tail. More explicitly
\[
 K_i H_i=\max\left(T_i+a_i m+(c_jg-\nu_i)/s_j,
                                      -K_i c_i m/s_i\right).
\]
This formula and the quadratic expectation bound justify the limit by dominated convergence under the reference normals. But $a_i=\mathbb E m W_i$ has nonpositive limit by $y_i\le\nu_i$ and $\mathbb E mg\to0$, contradicting $a_i+\rho b_j\to0$.

If only $s_i\to0$ and $s_j$ stays bounded below, then $x_i\to\sqrt2 z_+$ in mean square. Since $q\to1/2$, the active probability on $-2<z<-1$ tends to zero. On inactive sites there $H_i\le0$ and $T_i\le(\nu_i-c_jg)/s_j-a_i m$ is bounded above. This contradicts convergence to independent normals. Thus $s_1,s_2\to0$.

\paragraph{Controlling the two scales.}
Set $t_i=s_i/c_i$, $t=\max_i t_i$, and
$R_i=(\nu_i/c_j-a)/t_j$. Thus
\begin{equation}\label{eq:sharpmax}
 K_i H_i=\max\left(T_i+a_i m-R_i-U/t_j,-\lambda_i V/t_i\right),
 \qquad
 J_i=\mathbf1_{\{T_i>R_i-a_i m+U/t_j-\lambda_i V/t_i\}} .
\end{equation}
Here $J_i$ indicates activity. On each side
\[
 t_i\gtrsim \epsilon^{3/2}.
\]
Indeed choose a sufficiently large fixed $C$ so that $\Pr(z\ge-C\epsilon)-q\ge c\epsilon$ by \eqref{eq:sharpcomp}. On this field range $m\gtrsim\epsilon$ by the Gaussian smoothing scale. Inactivity on at least $c\epsilon$ of the sites there forces the bound by $\mathbb E(x_i-c_i m)^2=s_i^2$.

Consequently on $1<z<2$ we have $U/t_j\to0$ and $V/t_i\to\infty$ uniformly. Formula \eqref{eq:sharpmax} and the bounded second moments give bounded $R_i$, since a divergent subsequence in either direction would force $|H_i|\to\infty$ in probability on this interval. In fact
\begin{equation}\label{eq:sharpsmall}
 \lambda_i\to1,\qquad R_i,a_i\to0 .
\end{equation}
Take subsequential limits, denoted by bars, and restrict the second moment in \eqref{eq:sharpmax} to compact subintervals of $z>0$. There the maximum approaches its first term for bounded $T_i$. Passing to the limit on compact sets using the independent normal law, then increasing the sets, yields
\[
 \bar\lambda_i^2/2\ \ge\
 \int_{z>0}\big[1+(\bar a_i\sqrt2 z-\bar R_i)^2\big]\,d\gamma(z).
\]
The product of the two limiting multipliers is one, proving \eqref{eq:sharpsmall}.

Suppose along a subsequence that $t/\epsilon\to\infty$ and take $t_i=t$. Then $t_j\gtrsim t$. Indeed the threshold in \eqref{eq:sharpmax} is bounded below by a fixed negative constant on $a\le z\le a+t$. Thus the inactive mass there is at least $ct-O(\epsilon)$ by comparison with independent normals. On $z<a$ the threshold is at least $(a-z)/t_j-C$, since $V=O(\epsilon)$ there. Hence the active mass there is at most $C t_j+O(\epsilon)$ after integrating a Gaussian tail and using the bounded-test estimate. As $q=\Pr(z>a)+O(\epsilon)$, this proves comparability.

Moreover
\begin{equation}\label{eq:sharpRA}
 |a_i|+|R_i|=O(\epsilon)+o(t).
\end{equation}
To see this, write $b_i=\mathbb E (a-U)H_i$. On $H_i<0$ one has $|H_i|\le m/t_i$, so the $U$ term there costs $O(\epsilon^3/t_i)$. On $H_i>0$ one has $U\le C t_j(1+|T_i|+|z|)$ and $H_i\le C(1+|T_i|+|z|)$. The product $U(H_i)_+/t$ tends to zero in probability, since on fixed $z>a$ away from the breakpoint $U/t$ vanishes, and on fixed $z<a$ away from it $H_i>0$ becomes negligible. Uniform integrability of the quadratic envelope proves $\mathbb E U(H_i)_+=o(t)$. This gives the bound on $b_i$ and hence on $a_j$.

Now use $\mathbb E mH_i=0$ in \eqref{eq:sharpmax}. Replacing the maximum by its first term costs $o(t)+O(\epsilon^3/t_j)$ after multiplication by $m$ and integration. Indeed, writing $L=C(1+|T_i|+|z|)$ with a sufficiently large fixed constant, the discrepancy multiplied by $m$ is at most
\[
 m(L-K_i m/t_i)_++mU/t_j .
\]
The first term divided by $t$ is bounded by $C L^2$ and tends to zero in probability, using $m/t\to0$ for fixed $z<0$ and $m/t\to\infty$ for fixed $z>0$. The second term integrates to $O(\epsilon^3/t_j)$. Since $\mathbb E mT_i=O(\epsilon)$ by entropy comparison and $\mathbb E m$ stays bounded below, this proves \eqref{eq:sharpRA}.

We now compute the first correction to the second moment in \eqref{eq:sharpmax}, still assuming $t/\epsilon\to\infty$. It is
\begin{equation}\label{eq:sharpvariance}
 P\lambda_i^2=\tfrac12+
 \frac{\varphi(0)\mathbb E[(G_+)^3]}{3}
       \left(t_j-2t_i/\lambda_i\right)+o(t).
\end{equation}
Indeed, the square of the maximum is bounded by $C(1+T_i^2+z^2)$ since $\min(U,V)=O(\epsilon)$ and $t_i,t_j\asymp t$. Replace the input law by independent normals at cost $O(\epsilon)=o(t)$, and discard $a_i m-R_i$ at cost $o(t)$ by \eqref{eq:sharpRA}. Replace $U,V$ by the unsmoothed parts $(a-z)_+,(z-a)_+$. The pointwise change in the maximum is at most $Ce(z)/t$ and its integrated effect on the square is $O(\epsilon^2/t)=o(t)$ by the normal envelope. On $z>a$ the square is now $\max(G,-\lambda_i(z-a)/t_i)^2$. Relative to $G^2$ its integrated loss by the substitution $u=\lambda_i(z-a)/t_i$ is
\[
 \frac{t_i}{\lambda_i}\left[
  \varphi(0)\mathbb E\int_0^{(-G)_+}(G^2-u^2)\,du+o(1)\right].
\]
On $z<a$ the square is $(G-(a-z)/t_j)_+^2$, with integrated gain
\[
 t_j\left[
  \varphi(0)\mathbb E\int_0^{G_+}(G-u)^2\,du+o(1)\right].
\]
Dominated convergence applies by the finite third absolute moment. Since $\Pr(z>a)=1/2+O(\epsilon)$ these two expressions prove \eqref{eq:sharpvariance}.

Sum over the sides. By \eqref{eq:sharpsmall} the right side is
$1-\varphi(0)\mathbb E[(G_+)^3](t_1+t_2)/3+o(t)$, while the left is at least $2P=1+O(\epsilon)$. This is impossible when $t/\epsilon\to\infty$. We have proved $t=O(\epsilon)$.

\paragraph{Recovering the support shift.}
We reapply the estimates for \eqref{eq:sharpRA} with $t=O(\epsilon)$, now allowing unequal orders of the two scales. They yield
\[
 |a_i|+|R_i|=O(\epsilon),\qquad |\nu_i-a|=O(\epsilon^2).
\]
Indeed $\epsilon^3/t_i,\epsilon^3/t_j=O(\epsilon^{3/2})$ by the individual lower bounds. The two terms previously estimated by uniform integrability are bounded by $C t_j\mathbb E L^2$ and $C t_i\mathbb E L^2$ respectively, directly from the displayed inequalities. The tie estimate follows from the definition of $R_i$ and $1-c_j=O(\epsilon^2)$.

On a side with $\lambda_i t_j/t_i\le1$, formula \eqref{eq:sharpmax} and $U-V=a-z$ imply
\[
 J_i\le\mathbf1_{\{z+t_j(T_i+a_i m-R_i)>a\}}.
\]
On the other side the reverse inequality holds for its corresponding indicator, since the two ratios multiply to one. Both comparison indicators have expectation $p+O(\epsilon^2)$ under independent normals. In fact, first drop $a_i m-R_i$. The probability becomes $\Phi(-a/\sqrt{1+t_j^2})=p+O(\epsilon^3)$. For fixed $T_i$ the boundary in $z$ moves by at most $C t_j(|a_i|+|R_i|)(1+|T_i|)$ since $m$ has uniformly bounded derivative and at most linear growth. This costs $O(\epsilon^2)$. Each comparison indicator differs from $\mathbf1_{\{z>a\}}$ on reference probability $O(\epsilon)$ by the same argument.

Put $v=|q-p|=O(\epsilon)$. By \eqref{eq:sharpcomp} and \eqref{eq:sharpexact}, $D_i\le C\epsilon(v+\epsilon^2)$ since $q\log(q/p)+p-q=O(v^2)$. Apply the variance bound for the difference of indicators with $u=\sqrt{v+\epsilon^2}$. The field marginal stays unchanged, so the two opposite comparisons give
\[
 v\le C\epsilon^2+C\epsilon\sqrt{v+\epsilon^2}.
\]
Hence $q=p+O(\epsilon^2)$ and by \eqref{eq:sharpexact},
$\mathcal U\le-p\log\rho+O(\epsilon^3)$.

\paragraph{The mean strategy coordinate.}
For later use we record
\begin{equation}\label{eq:sharpmean}
 t_i\asymp\epsilon,\quad t_1/t_2\to1,\quad
 \mathbb E x_i=\mathbb E m+O(\epsilon^2)
   =\pi^{-1/2}\left[1+(1-\pi/2)\epsilon\right]+O(\epsilon^2).
\end{equation}
If $\lambda_i t_j/t_i\ge1+\delta$ along a subsequence for some fixed $\delta>0$, the actual activity indicator exceeds or equals the comparison indicator above. Indeed it adds $(\lambda_i t_j/t_i-1)V$ to the argument on the left of the comparison with $a$. On $|z-a|\le\epsilon$ this addition is at least $c_\delta\epsilon$. Take a fixed sufficiently small $d>0$ and restrict to $a-2d\epsilon<z<a-d\epsilon$ and $|T_i|\le d'$ for a sufficiently small fixed $d'>0$. Since $t_j=O(\epsilon)$ and $a_i,R_i=O(\epsilon)$ the indicators differ throughout this rectangle. Its reference probability is at least a constant times $\epsilon$, and the actual probability differs by $O(\epsilon^2)$ by the same variance argument. This contradicts $q=p+O(\epsilon^2)$ and the comparison indicator estimate. The product of the ratios is one, and $\lambda_i\to1$, proving the ratio assertion.

We also have $t_i\gtrsim\epsilon$. Otherwise both $t_i=o(\epsilon)$ on a further subsequence. On $z>a$ set $b=\lambda_i V/t_i$ and $h=a_i m-R_i-U/t_j$ so the square of the maximum in \eqref{eq:sharpmax} dominates $\min((T_i+h)^2,b^2)$. For $|h|\le4$ the latter is within our quadratic envelope. Its expectation in an independent normal $T_i$ at fixed $z$ is at least $\mathbb E\min(G^2,b^2)\ge1-C\exp(-c b^2)$ by Gaussian unimodality and the Gaussian tail bound. For $|h|>4$ use the smaller test $\mathbf1_{\{|T_i|\le2\}}\min(4,b^2)$, whose normal expectation satisfies the same lower bound after increasing $C$. Integrating over $z>a$ and using the entropy bound thus gives a contribution of at least $1/2-O(\epsilon)$ since $b\ge c(z-a)/t_i$. On $a-\epsilon<z<a$ with $|T_i|\le2$ both entries in the maximum are at most $-c\epsilon/t_i$ by comparability and the lower bounds on $U,V$ there. This set has actual probability at least $c'\epsilon$ by the variance estimate. Summing the two moment bounds over sides would give
\[
 P(\lambda_1^2+\lambda_2^2)\ge1-O(\epsilon)+c\epsilon^3/t^2 .
\]
Each individual bound gives $\lambda_i^2\ge1-O(\epsilon)$, hence $\lambda_i^2\le1+O(\epsilon)$ by reciprocity. This contradicts $t=o(\epsilon)$.

In the first moment of $K_i H_i$ in \eqref{eq:sharpmax} remove the shifts $a_i m-R_i$ and the smoothing $e(z)$ at total cost $O(\epsilon+\epsilon^2/t_i)$ by comparability and the unchanged field law. The remaining maximum is bounded in absolute value by $|T_i|$, so replacing the joint law by independent normals costs $O(\epsilon)$. Under that law the mean differs from that of $T_i\mathbf1_{\{z>a\}}$ by $O(t_i+t_j)$. Indeed for fixed $T_i$ the two integrands can differ only within distance $C(t_i+t_j)|T_i|$ of $a$, by at most $|T_i|$. Multiplication by $s_i$ gives $\mathbb E x_i=c_i\mathbb E m+O(\epsilon^2)$. Since $1-c_i=O(\epsilon^2)$, the claim follows by expanding
$\mathbb E m=\sqrt{1+\tau}\,[\varphi(a_*)-a_*p]/\sqrt P$.

\paragraph{From trials to games.}
Corollary~\ref{cor:criticalcut} permits restriction to
$|q-1/2|+|\nu_1|+|\nu_2|\le C_0\epsilon$ at an exponentially small cost relative to the lower bound. The thresholds with population norm one and scaled matrices coincide with those for Euclidean unit directions and unscaled matrices. The estimates just proved are uniform on trials satisfying \eqref{eq:sharpcomp} with this fixed $C_0$, since otherwise a violating sequence could be selected. Thus the supremum of \eqref{eq:oneupper} there is at most $-p\log\rho+C_1\epsilon^3$. On the closed subrange where $|q-p|+\sum_i|\nu_i-a|\ge C_2\epsilon^2$ for sufficiently large $C_2$, the supremum is at most $-p\log\rho-\epsilon^3$. Apply Proposition~\ref{prop:oneupper} with slack $\epsilon^3/4$ at each fixed $\epsilon$ and use Theorem~\ref{thm:negative} for the denominator with the same slack. The expansions in Corollary~\ref{cor:negslope} together with $a=\epsilon/\sqrt{2/\pi}+O(\epsilon^2)$ prove the result.
\end{proof}

\begin{corollary}[Concentration of equilibrium strategies]\label{cor:sharpcluster}
For some $C,c>0$, at each sufficiently small fixed $\epsilon>0$ with probability tending to one there is a subset containing at least $1-\exp(-c\epsilon^3 n)$ of the equilibria with the following properties.
For either player, the Euclidean unit directions of any two strategies in the subset differ in Euclidean norm by at most $C\epsilon$. For each equilibrium in the subset, write $\sigma_i$ for the probability vector and $u_i$ for the vector of pure action payoffs against $\sigma_j$. The empirical law of $(n\sigma_i,\sqrt n\,u_i)$ over actions is within $C\epsilon$ in quadratic Wasserstein distance of
\[
 \mathcal L(\sqrt{2\pi}\,Z_+,\sqrt\pi\,\min(Z,0)),
       \qquad Z\sim N(0,1).
\]
Moreover,
\[
 \left|\sqrt n\max u_i-\pi\epsilon/\sqrt2\right|
 +\left|n\|\sigma_i\|_2^2-\pi\left[1+(\pi-2)\epsilon\right]\right|
 \le C\epsilon^2.
\]
\end{corollary}

\begin{proof}
In the auxiliary law count only the equilibria satisfying the operator mark and
$|k/n-1/2|+|\nu_1|+|\nu_2|\le C_0\epsilon$ from the previous proof.
In the conditional first moment argument of Proposition~\ref{prop:oneupper} add the further restriction
\[
 \max_i s_i\ge 2C_3\epsilon\quad\text{or}\quad
 \max_i|\bar x_i-\mathbb E m|\ge 2C_3\epsilon^2 ,
\]
using the empirical overlaps with $U_i$ and coordinate means $\bar x_i=n^{-1}\sum_k x_{ik}$. The entropy upper bound still applies with the relaxed restriction replacing $2C_3$ by $C_3$ on the site laws. Indeed the two statistics are continuous functions of the retained moments including $\mathbb E mx_i$ and $\mathbb E x_i$, so the slack covers the final moment adjustments. For sufficiently large $C_3$ all such trials violate \eqref{eq:sharpcomp}, since $s_i\le t_i=O(\epsilon)$ there and \eqref{eq:sharpmean} applies. By Markov's inequality at most $\exp(n(-p\log\rho-\epsilon^3/2))$ of the marked equilibria satisfy this further restriction with probability tending to one.

For the remaining marked equilibria we have
\[
 |x_i-U_i|_n^2=2(1-c_i)\le2s_i^2,\qquad
 |y_i-g_i^n|_n\le B|x_j-U_j|_n.
\]
Consequently their unit directions $x_i/\sqrt n$ have the asserted diameter. Also $U_i,g_i^n$ differ by $o(1)$ in empirical norm from $m(z_i),g(z_i)$ on typical fields. These functions differ from $\sqrt2(z_i)_+,\min(z_i,0)$ by at most $C\epsilon(1+|z_i|)$ pointwise. The empirical law of the latter pair converges in quadratic Wasserstein distance by weak convergence and convergence of second moments. Coupling by the same action indices therefore gives a $C\epsilon$ bound for the corresponding empirical law of $(x_i,y_i)$ for large $n$. In particular $\bar x_i=1/\sqrt\pi+O(\epsilon)$. Since $(n\sigma_i,\sqrt n\,u_i)=(x_i/\bar x_i,y_i/\bar x_j)$, rescaling gives the stated bound for the probability vectors and payoffs.

The existence of a subset of the marked equilibria satisfying the diameter, empirical law and coordinate mean bounds with at most the stated absolute number of exceptions among the marked equilibria depends only on the game. It is measurable by enumerating the finitely many generic support solutions and their subsets. The field vectors no longer enter this event. Transfer it by Theorem~\ref{th:oneaxis}. Now in the ordinary game use the operator norm bound, Corollary~\ref{cor:criticalcut} and the denominator from Theorem~\ref{thm:negative} to convert the exceptions to the claimed fraction. Intersect with the subset satisfying the tie bounds of Theorem~\ref{thm:sharpminus}, decreasing $c$ as necessary. The last estimates follow from $\sqrt n\max u_i=\nu_i/\bar x_j$, $n\|\sigma_i\|_2^2=\bar x_i^{-2}$ and the expansion in \eqref{eq:sharpmean}.
\end{proof}

\subsection{A cubic upper correction and the scale of the projections}
\label{sec:third}
\begin{corollary}\label{cor:third}
For each $\varepsilon>0$ and sufficiently small fixed $\epsilon>0$, with
probability tending to one as $n\to\infty$,
\[
 \frac1n\log N_n(-1+\epsilon)
 \le -p\log\rho+\left(\frac3{16}+\varepsilon\right)\epsilon^3
 =\frac\epsilon2-\frac{\epsilon^2}4+
 \left(\frac{29}{48}-\frac\pi4+\varepsilon\right)\epsilon^3+O(\epsilon^4).
\]
Here $p$ is the support fraction in \eqref{eq:negativep}. Theorem~\ref{th:window} will match this upper correction by moving the support fraction.
In the same games the fraction of equilibria outside
\[
 p-\varepsilon\epsilon^2\le k/n\le p+(3/4+\varepsilon)\epsilon^2
\]
is at most $\exp(-c_\varepsilon\epsilon^3 n)$ for some $c_\varepsilon>0$.
\end{corollary}

\begin{proof}
Work throughout along trials satisfying \eqref{eq:sharpcomp}.
Use the definitions and conclusions through \eqref{eq:sharpmean},
in particular $q-p=O(\epsilon^2)$, $t_i=O(\epsilon)$,
$t_1/t_2\to1$, $\lambda_i\to1$, $|a_i|+|R_i|=O(\epsilon)$
and $D_i=O(\epsilon^3)$. Write $\mathbb E_0$ for expectation in which
$T_i$ is replaced by an independent standard normal $G$. A test
bounded by $C(1+z^2+T_i^2)$ has expectation error $O_C(\epsilon^{3/2})$,
by the entropy argument above with tilt $\pm\epsilon^{3/2}$.

In fact $a_i,R_i=o(\epsilon)$. To check this, $H_i$ converges in
distribution to $\sqrt2\,\mathbf1_{\{z>0\}}G$ by \eqref{eq:sharpmax}
away from zero, since $t_i\gtrsim\epsilon^{3/2}$ and the smaller of
$U,V$ decays exponentially there. Its first moment thus vanishes in
the limit by $\mathbb E H_i^2=1$. In the proof of \eqref{eq:sharpRA},
the uniform integrability estimates still give $o(t)$ on the two
comparable scales. Indeed for every fixed $z\ne0$ the same limiting
inequalities hold, and $\epsilon^3/t_i=O(\epsilon^{3/2})$. Hence
$b_i=a\mathbb E H_i-\mathbb E U H_i=o(\epsilon)$.
Use $a_j+\rho b_i=O(\epsilon^{3/2})$, then $\mathbb E m H_j=0$
as in that proof with $\mathbb E mT_j=O(\epsilon^{3/2})$.

\paragraph{A heat equation for the scale.}
The integral for $\epsilon p$ in the proof of Theorem~\ref{thm:sharpminus}
gives $\epsilon p\sim\arccos(t_*)/(3\pi)$ by scaling the integration
interval to $[0,1]$. Thus
\[
 \sqrt\tau/\epsilon\to u_0=\frac{3\pi}{2\sqrt2}.
\]
We show $t_i/\epsilon\to u_0$ on both sides. Write
$w_i=\lambda_i t_j/t_i$, so $w_i\to1$, $w_1 w_2=1$.
Multiplying the maximum in \eqref{eq:sharpmax} by $t_j$ gives
\begin{equation}\label{eq:thirdheat}
 P\lambda_i^2 t_j^2
 =\mathbb E_0\left[((z-a+t_jG)_+-V)^2\right]+o(\epsilon^3).
\end{equation}
Indeed the scaled maximum is bounded in absolute value by
$C\epsilon(1+|T_i|+|z|)$ since $\min(U,V)=O(\epsilon)$.
The entropy comparison on its square therefore costs $O(\epsilon^{7/2})$.
Dropping $t_j(a_i m-R_i)$ costs $o(\epsilon^3)$ in the second moment.
In $\max(t_jG-U,-w_i V)$ one can replace $w_i$ by one with cost
$O(|w_i-1|\epsilon^3)$. On $z<a$ the change is bounded by
$|w_i-1|e(z)$ before squaring. On $z\ge a$ it is zero unless
$z-a\le C\epsilon(1+|G|)$, and there it is at most
$C|w_i-1|\epsilon(1+|G|)$. The bounded field density and Gaussian
moments give the estimate. Now $U-V=a-z$ gives \eqref{eq:thirdheat}.

Let $F(h)=\mathbb E_0[((z-a+\sqrt h\,G)_+-V)^2]$. We have
$F(\tau)=P\tau$ by the latent conditional variance identity.
For $0<h\le C\epsilon^2$ normal convolution and differentiation give
\[
 F'(h)=\Phi(-a/\sqrt{1+h})
  -\int V(z)\varphi(z)\frac{\varphi((z-a)/\sqrt h)}{\sqrt h}\,dz
  =p-\frac{\sqrt{h+\tau}}{2\pi}+O(\epsilon^3).
\]
Indeed the heat operator applied to the squared positive part gives
the positive half-line indicator, and on the positive part it gives
half a point mass. In the integral replace $\varphi(z)$ by $\varphi(0)$
at cost $O(\epsilon^3)$ using $|\varphi(z)-\varphi(0)|\le C z^2$.
The remaining average of $V(a+\sqrt h\,G)$ equals
$\sqrt{h+\tau}/\sqrt{2\pi}$ by the latent law. Since $F(\tau)=P\tau$ and $p-P=\epsilon p$, the integrand below is $F'(h)-P$. Consequently
\[
 P(\lambda_i^2-1)t_j^2=
 \int_\tau^{t_j^2}\left[\epsilon p-\frac{\sqrt{h+\tau}}{2\pi}\right]dh
 +o(\epsilon^3).
\]
Since $u_0>\pi$, the integrand is at most $-c\epsilon$ throughout.
If a common subsequential limit of $t_1/\epsilon,t_2/\epsilon$ differed
from $u_0$, the two right sides would have the same strict sign.
This contradicts $\lambda_1\lambda_2=1$ and proves the assertion.

\paragraph{Entropy of the activity shift.}
Let $L_i(z)$ denote the reference probability of activity at fixed
$z$, using \eqref{eq:sharpmax} with $G$ replacing $T_i$.
Write $q_i^0=\mathbb E L_i(z)$ and $V_i^0=\mathbb E L_i(1-L_i)$.
Then
\[
 L_i(z)=\Phi\left(\frac{z-a+(w_i-1)V(z)}{t_j}+a_i m-R_i\right).
\]
Scaling $z=a+\epsilon y$ gives
\begin{align*}
 V_i^0&=\left(\frac34+o(1)\right)\epsilon,\\
 q_i^0&=p+o(\epsilon^2)+(w_i-1)\epsilon(c_*+o(1)),\\
 c_*&=\varphi(0)\int_{\mathbb R}
       \varphi(y/u_0)\,\mathbb E[(y+u_0G)_+]\,dy/u_0>0 .
\end{align*}
For the first limit use $\int\Phi(y)\Phi(-y)\,dy=1/\sqrt\pi$
by integrating the positive part of a difference of independent
normals. For the second start at $w_i=1$, where the boundary shift
argument after \eqref{eq:sharpRA} now costs $o(\epsilon^2)$ since
$|a_i|+|R_i|=o(\epsilon)$. Differentiate in $w_i$ holding other
parameters fixed and use the same rescaling along the segment from
one. The integrands after rescaling in both limits are dominated by
$C(1+|y|)e^{-c y^2}$, since $V(a+\epsilon y)\le C\epsilon(1+|y|)$ and
the derivative of $m$ is bounded.

At fixed $z$ apply the entropy inequality to
$J_i-L_i(z)$ with any signed tilt $h=O(\epsilon)$ and average. This gives
\[
 D_i\ge h(q-q_i^0)-h^2 V_i^0/2-O(|h|^3 V_i^0)
\]
by the bounded centered Bernoulli remainder.
Taking $h=\pm\epsilon$ gives $q_i^0-q=O(\epsilon^2)$, hence
$w_i-1=O(\epsilon)$ by $c_*>0$. The reciprocal relation now gives
$w_1+w_2-2=O(\epsilon^2)$, so $q_1^0+q_2^0=2p+o(\epsilon^2)$.
Taking $h=4(q-p)/(3\epsilon)=O(\epsilon)$ on both sides yields
\[
 D_1+D_2\ge\frac{4(q-p)^2}{3\epsilon}+o(\epsilon^3).
\]
Insert this in \eqref{eq:sharpexact} and use
$q\log(q/p)+p-q=O(\epsilon^4)$ to obtain
\[
 \mathcal S\le -p\log\rho+\frac{3\epsilon^3}{16}
 -\frac{4}{3\epsilon}\left(q-p-\frac{3\epsilon^2}{8}\right)^2+o(\epsilon^3).
\]
This bound is uniform on the competing trials \eqref{eq:sharpcomp}
with a fixed constant in the first condition, by the sequential proof.
Outside the stated support interval the loss from the square exceeds
$3\epsilon^3/16$ by at least $\varepsilon\epsilon^3$. Trials below the rate
cut in \eqref{eq:sharpcomp} already have a deficit of at least
$\epsilon^3$ from $-p\log\rho$. Apply the same transfer and exterior
argument as in Theorem~\ref{thm:sharpminus}, with sufficiently small
fixed slack relative to $\min(1,\varepsilon)\epsilon^3$. The expansion follows by
one more term in \eqref{eq:negativep}, which gives
$p=1/2-\epsilon/2+(1/2-\pi/4)\epsilon^2+O(\epsilon^3)$.
\end{proof}

The cubic upper coefficient and the support center
$p+3\epsilon^2/8$ agree through their indicated orders with the scalar
predictions in Theorem~\ref{thm:scalar-edge}. The support interval
and count bound above are obtained independently of the scalar branch.

\begin{corollary}\label{cor:secondnorm}
Set $m_*=(\varphi(a_*)-a_*p)/\sqrt P$, where $\rho=-r$, $P=\rho p$, and $p,a_*$ are given by \eqref{eq:negativep}. In the successive limits of Theorem~\ref{thm:sharpminus}, the game-first strategies and pure score vectors defined in Corollary~\ref{cor:sharpcluster} satisfy
\[
 n\|\sigma_i\|_2^2=m_*^{-2}+o_{\Pr}(\epsilon^2),\qquad
 \sqrt n\,\max u_i=a_*/m_*+o_{\Pr}(\epsilon^2).
\]
At each fixed error tolerance in units of $\epsilon^2$, the exceptional fraction is exponentially small in $n$ with high probability for all sufficiently small fixed $\epsilon$.
\end{corollary}
\begin{proof}
On competing trials we have $t_i/\sqrt\tau\to1$ and $R_i,a_i=o(\epsilon)$ by the preceding proof. Thus $\nu_i=a_*+o(\epsilon^2)$. In \eqref{eq:thirdheat} one may compare the first moments before squaring. The entropy error is $O(\epsilon^{5/2})$ by the scaled linear envelope and $D_i=O(\epsilon^3)$. The additive shifts cost $o(\epsilon^2)$. Replacing $w_i$ by one costs $O(|w_i-1|\epsilon^2)$ by the same split at $z=a$. Hence
\[
 t_j K_i\mathbb E H_i
 =\mathbb E_0(z-a+t_jG)_+-\mathbb E V+o(\epsilon^2)=o(\epsilon^2).
\]
For the last equality $\mathbb E V=\mathbb E_0(z-a+\sqrt\tau G)_+$ and the normal positive-part mean has bounded derivative with respect to the added variance near zero, since the input variance is already one. Thus $\mathbb E H_i=o(\epsilon)$ and
$\mathbb E x_i=c_i\mathbb E m+o(\epsilon^2)=m_*+o(\epsilon^2)$, using $c_i=(1+t_i^2)^{-1/2}$ and $\mathbb E m=\sqrt{1+\tau}\,m_*$. As in Corollary~\ref{cor:sharpcluster}, apply the conditional entropy upper bound to mean or tie deviations at any fixed positive tolerance times $\epsilon^2$, with half that tolerance after the moment adjustment. No competing trials remain there. Transfer and the same normalization of the probability vectors and scores prove the claim.
\end{proof}

\partheading{Part VI}{Nonnegative correlations and support-specific bounds}
\section{Small linear supports at nonnegative correlation}
\label{sec:linear}
Here we change the scalar law completely. We seek a sharp count at a
small prescribed support fraction. The entropy available at that scale
pays for high ties on both sides when the two payoffs are positively
correlated. Even at independence the Gaussian tail prefactor leaves a
diverging gain per supported strategy. Centering removes an otherwise order-$n$ cost for two
typical supports. We use the analytic transfer theorem and Gaussian counting reductions of Sections~\ref{sec:corrtransfer} and~\ref{sec:paircorr}, and the idea of the fixed-dimension analytic continuation of the pair kernel in the proof of Theorem~\ref{th:strength}; the steps are carried out below for the present law, and none of them uses (H). None of
the computer-assisted independent inequalities in (H), or any scalar
root, is needed for this result.

\begin{theorem}\label{th:linear}
For $0\le r<1$ and $0<p<1/e$ put
\[
 L=\log(1/p),\qquad R_p(r)=\frac{p}{1+r}(2rL+\log L).
\]
For every $\varepsilon>0$ there is $p_0(\varepsilon)>0$ such that
for each fixed $0<p<p_0$ and fixed $0\le r<1$, with
$k=\lfloor pn\rfloor$, with probability tending to one,
\[
 (1-\varepsilon)R_p(r)
 \ \le\ \frac1n\log Z_{n,k}(r)
 \ \le\ (1+\varepsilon)R_p(r).
\]
Here $\log 0=-\infty$. In particular there is an absolute
$b>0$ such that for every such fixed $r$,
$\Pr\{N_n(r)\ge e^{bn}\}\to1$.
\end{theorem}
Since $R_p(0)=p\log L$ differs from the order-$p$ exponent $p(\log L+\log\pi)$ by the relative amount $\log\pi/\log L$, Theorem~\ref{th:linear} is used here mainly through Theorem~\ref{th:growth}; for quantitative use at order $p$ see Theorem~\ref{th:sparsefine}.

The successive small-support limit in the theorem leaves the dominant
support and the limit for the total count undetermined. We first take $n$ to infinity at fixed $r<1$.
Section~\ref{sec:linendpoint} treats sequences tending to one,
and Corollary~\ref{cor:uniformfine} gives the uniform estimate.

\paragraph{Upper estimate.}
Write $T=\sqrt{2L-\log L}$. By the fixed-size mean formula
of Theorem~\ref{thm:annealed}, and since the score covariance
has norm at most $1+r$, the upper exponential rate is bounded by
\[
 2H(p)+2\sup_t\left\{(1-p)\log\Phi(t)-\frac{pt^2}{2(1+r)}\right\}.
\]
Here $H(p)$ is the binary entropy and we have dropped nonnegative
direction costs. The maximizer is positive and satisfies
$(1-p)\varphi(t)/\Phi(t)=pt/(1+r)$. Taking logarithms gives
$t^2=2L-2\log t+O(1)$, hence $t^2=T^2+O(1)$ uniformly in $r$.
The displayed bound is thus at most $R_p(r)+O(p)$. Apply Markov's
inequality and use $R_p(r)/p\ge(\log L)/2$ for large $L$.

\subsection{A sparse law with two exact means}
Use $M_{12}=A/\sqrt n,M_{21}=B^\top/\sqrt n$ and write
$\langle f,g\rangle=f^\top g/n$ for empirical scalar products.
All unsupported Euclidean norms below are unnormalized.
Fix a small design constant $d>0$, to be chosen independently of $p$.
Take independent standard normals $z,w$ on each site of each side and put
\[
 u(w)=\frac{1+d\tanh w}{\sqrt{\mathbb E(1+d\tanh w)^2}},
 \quad D_w=\mathbb E u'(w),\quad R=d^{-1/2}.
\]
Choose a smooth $h$ zero on $(-\infty,0]$, equal to the identity on
$[1,\infty)$ and between zero and the identity for positive arguments.
Set
\[
 f(z)=\operatorname{sgn}(z)R^{-1}h(R(|z|-R)),\quad
 \sigma_f=\|f\|_{L^2},\quad v=-f/\sigma_f,\quad
 \kappa=\sigma_f/D_w,\quad C(z)=z-f(z).
\]
Thus $|C|\le R+1$, $\mathbb E uv=0$, and $z+\kappa D_w v=C(z)$.
We have $D_w\asymp d$, $\sigma_f^2\asymp\varphi(R)/R^3$ and
$\mathbb E(f')^2=O(\varphi(R)/R)$ by substituting $z=R+s/R$ on
the positive tail. In particular $0<\kappa<1$. The determinant inputs
$(A_0,D_0,B_0)$ of Section~\ref{sec:corrtransfer} are
$(O(R^2),O(d^2),0)$. The original lower-right test entry can be large.
Use the channel conjugation of \eqref{eq:ctbalanced} first, equalizing
the diagonal moments at $\sqrt{A_0D_0}=O(\sqrt d)$. With $b=1$ in
the resulting test, all entries are $O(\sqrt d)$. The density test
follows there as well. Hence Theorem~\ref{th:ct} applies.

For the strategy law take a bounded random variable $W>0$ uniform
on $[1-d,1+d]$ and a Bernoulli label $J$ with probability $p$ of one,
independent of one another and the fields. Define
\[
 a=(\mathbb E W^2-p)^{-1/2},\qquad
 x=J a u(w)W/\sqrt p,\quad m=\sqrt p\,a u(w),\quad q=p a^2.
\]
Thus $\mathbb E \operatorname{Var}(x\mid z,w)=1$ and
$\mathbb E m^2=q$. Use the normalized output $U_i$ of $u$ and the
triangularly normalized $V_i$ of $v$ as in Section~\ref{sec:corrtransfer},
so the hard projection on side $i$, with $j=3-i$, is
$M_{ij}U_j=z_i+\kappa D_{w,j}V_i$, where $D_{w,j}$ is the normalized
empirical average derivative on side $j$. Use the noisy reverse
projection of the same theorem. Write $M^0$ for the resulting
conditional mean and use the \emph{exact} site means
\[
 \bar x_i=\sqrt q\,U_i,\qquad
 \bar y_i=M^0_{ij}\bar x_j=\sqrt q\,(z_i+\kappa D_{w,j}V_i).
\]
On typical fields these differ uniformly by $o(1)$ from $m$ and
$\sqrt q C(z)$, by the empirical moment bounds and Gaussian maximum
bound. Multiply the active $x$ law by the normalization for $U_i$.

We impose the same positive tie $T$ on each side, scaling each
strategy separately. Set $X=x-\bar x$, $V=y-\bar y$ on a site,
with the single letter $V$ in site integrals denoting the centered
score and not the projection axis. For $\tau=T-\bar y$ take
$V=\tau$ on the active label and on the inactive label use the density
\begin{equation}\label{eq:lininactive}
 f_\tau(v)=\frac{\varphi(v)e^{\lambda_\tau v}
 \mathbf1_{[-2T,\tau]}(v)}{\int_{-2T}^{\tau}\varphi(b)e^{\lambda_\tau b}\,db},
 \qquad \mathbb E_{f_\tau} V=-p\tau/(1-p).
\end{equation}
Thus the score mean is exact site by site. Uniformly for fixed $d$
and small $p$, $\tau=T+O_d(\sqrt p)+o_n(1)$, so
$|\lambda_\tau|\le C p T$. Indeed the untilted mean is $O(pT)$,
and the derivative in the tilt is the variance, bounded below near
zero. The relative entropy of $f_\tau$ with respect to $\varphi$
is $O(p)$ by completion of the square, since
$\varphi(\tau)=O(pT)$ and $1-\Phi(\tau)=O(p)$. All displayed big-O bounds
hereafter that are used as $d$ shrinks have absolute constants for
$p$ sufficiently small depending on $d$, since we can demand
$|\tau-T|\le1/T$ and $|u-1|\le 2d$. All limits in $n$ come first.

\subsection{Weight, centering and pair identity}
Write $\pi$ for the two-ray site density with respect to length.
Use the counting argument of Section~\ref{sec:paircorr}, replacing the
equal-size conditioning by the event that both sides have exactly
$k$ active coordinates. This costs a factor $b_n\asymp_p n^{-1}$,
by Stirling. Let $P(y\mid x)$ be the joint score density in the
auxiliary law. Conditional on the fields, with $j_p=p(\log p-1)/2$
and small fixed $\delta>0$, give a retained equilibrium weight
\[
 W_*=\frac{\prod_{i,l}\pi_{il}(x_{il},y_{il})}
 {P(y\mid x)\prod_i\max\{|\det(M_{ij})_{I_i,I_j}|,e^{n(j_p-\delta)}\}} .
\]
Here $I_i$ is the active set on side $i$. Require the cuts of
Section~\ref{sec:paircorr}, namely site support, the empirical
second moments and self products within $o(1)$ of their limiting
values, and the projections of $X_i,V_i^{\rm score}$ on
$\operatorname{span}(U_i,V_i,z_i,w_i)$ of norm $O(\log n)$. Also
require convergence to the limiting averages of the active Gaussian
log densities and the inactive log likelihoods
$\log(f_\tau(V)/\varphi(V))$. Use, for instance, shrinking tolerances
$n^{-1/10}$ with typical field errors $O(n^{-1/4}\log n)$.
For each fixed $p,d$ all the site variables in these cuts are bounded,
hence the cuts have probability tending to one even after the
polynomial cost of the support-size event.

Use expectations without empirical subscripts for the limiting
field and site law. The one-copy score calculation gives on the cuts
\[
 \frac1n\log\frac{P(y\mid x)}{\prod_{i,l}\pi_{il}(x_{il},y_{il})}
  +2j_p=S_p+o(1),\qquad
 S_p=2\mathbb E\log\frac{\varphi(V)}{\pi(x,y)}
        +\frac{r\zeta^2}{1+r}+2j_p,\quad \zeta=\mathbb E XV .
\]
Indeed outside the two axes the two standardized score vectors
have cross covariance $r$ times the outer product of their unit
input directions after projection. Their self projections in units
$\sqrt n$ both tend to $\zeta$, giving the stated gain. The axes
have bounded inverse covariance for each fixed $p,d,r$, and their
corrections are $o(n)$ in log density. This uses $|r|<1$ and
$\kappa<1$, with no smallness assumption on $r$.

By centering, $\zeta=\mathbb E m(T-\sqrt q C)=\sqrt p\,T(1+O(d))$.
The label entropy contributes $pL+O(p)$ per side and the active
strategy density contributes $pL/2+O_d(p)$. The active score
contributes $-pT^2/2+O_d(p)$ and the inactive cost is $O(p)$.
Together with $2j_p$ these terms give
\begin{equation}\label{eq:linSp}
 S_p=R_p(r)+O(r d pL)+O_d(p).
\end{equation}
In particular $W_*\le e^{-n(S_p-2\delta-o(1))}$.

Let $Y$ be the sum of retained weights, and $Y'$ its analogue using
correlation $t$ between two copies of the conditional Gaussian
innovations. The full two-matrix covariance is multiplied by $t$
between copies, preserving $r$ within each. For $|t|<1$ the affine
area formula gives
\begin{equation}\label{eq:linpair}
 \mathbb EY/b_n\longrightarrow1,\quad
 \mathbb E YY'/b_n^2=
 \mathbb E_2[\mathbf1_{\rm cuts}\,\mathcal R_t\,
              \mathbb E_{\rm reg}(\mathcal D_1\mathcal D_2)] ,
 \qquad \mathcal R_t=
 \frac{P_t(y^1,y^2\mid x^1,x^2)}
 {P(y^1\mid x^1)P(y^2\mid x^2)} .
\end{equation}
The measure $\mathbb E_2$ is the independent site law in two copies
each conditioned on its two support sizes. The factors $\mathcal D$
are products of the actual determinant moduli divided by the capped
ones in the weight. The conditional expectation further fixes all
scores. These claims are precisely the first-moment and regression
steps of Section~\ref{sec:paircorr}. We detail their applicability.
The conditional matrix law has a positive density on the space left by
the first projections, since $\kappa<1$. All retained support blocks
are nonsingular almost surely because $U_i$ has mass off each support.
For the determinant floor expose both matrices in matching orientation on
$\operatorname{span}(U_j,V_j,x_j^1,x_j^2)$, omitting the last
direction for one copy. Then the remaining column regressions are
independent across basis directions. Revealing the entire matching
opposite column as well leaves a covariance lower bound in units $1/n$
of $(1-r^2)(1-\kappa^2)/(1-r^2\kappa^2)$, uniform by whitening the
two-copy covariance first. Before this last exposure the marginal
covariance equals identity outside boundedly many directions.
Off the first support the empirical Gram of $(U_j,V_j,X_j^2)$ is
uniformly positive except on a set of site probability $O(e^{-c n})$.
Indeed restrict to a bounded field box on which the Gram of the two
axes is positive definite, multiply by the first inactivity indicator,
and use conditional centering and positive variance in the second copy.
Bounded-summand concentration and the polynomial conditioning cost
suffice. The swapped condition and the one-copy version follow in the
same way. Thus both the row and tangent input compressions lose
bounded rank with nonzero eigenvalues bounded away from zero.
Projecting successively and using Gaussian ball domination gives
the determinant lower comparison
$c n^{-(k-1)/2}\prod_{\ell=1}^{k-1}\chi_\ell$ with independent chi
variables, since the strategy column is pinned to a positive tie.
Its negative half moment and Stirling give exponentially small
failure of each floor on the good Gram sets, proving the first
assertion and allowing deletion of the pair factors once integrability
is established.

\subsection{Small overlaps with unrestricted payoff correlation}
For clarity write $V_i^a$ for the centered \emph{scores} in this
subsection, using $a=1,2$ for the two copies. Set
\[
 U_i^*=\langle X_i^1,X_i^2\rangle,\quad
 H_{ia}=\langle X_i^{3-a},V_i^a\rangle,\quad
 B_i^*=\langle V_i^1,V_i^2\rangle .
\]
Write $u_i^*$ for the cosine between the two strategies projected
off both field axes on side $i$. Denote the resulting two-vectors by
$U^*,u^*,B^*$ and the four-vector by $H$. On the cuts
$u_i^*=(1+o(1))U_i^*+O_p(\log^2 n/n)$, where the subscript $p$
on a bound permits dependence on fixed design parameters and $r$. Let
$R_s$ denote the standard bivariate normal density ratio to its
independent margins. For any fixed $0\le r<1$, for sufficiently small
absolute $u_0>0$ and $\|u^*\|\le u_0$, on the cuts and for all real $|t|<1$ we have
\begin{align}
 \mathcal R_t&\le C_p \mathcal P_t
 \exp\{n[.30\|H\|^2+C pT^2\|u^*\|^2+o_n(1)\|B^*\|^2]\},\label{eq:lincentral}\\
 \mathcal P_t&=\prod_{i,l}R_{t u_j^*}(V_{il}^1,V_{il}^2).\nonumber
\end{align}
The coefficient $C$ is independent of $r$ and small $d,p$.

Here is the needed refinement of the finite-dimensional Gaussian
calculation of Section~\ref{sec:paircorr}. In its notation set the
axis perturbations to zero and write $s$ for the four self projections
and $c$ for the four cross projections in units $\sqrt n$. The
finite-rank log correction divided by $n$, apart from log determinants,
is a quadratic form $F_r(u^*,c,s;t)$ in $(c,s)$ with coefficients
smooth near $u^*=0$ uniformly through $|t|=1$. At zero overlap the
self projections cancel exactly against the separate densities, and the
two cross pairs have correlations $rt$ with independent references.
Consequently
\[
 F_r(0,c,s;t)=
 \sum_{\rm two\ pairs}\frac{rt\,c_1c_2-(rt)^2(c_1^2+c_2^2)/2}{1-(rt)^2}
 \le \tfrac14\|c\|^2.
\]
For a bound uniform as $r\uparrow1$ avoid differentiating the
true precision. In the order $w=(s,c)$, let $K,K_0$ be the true and
reference covariances of $\sqrt n w$ in this calculation. At zero
overlap they are $\operatorname{diag}(S,D_t)$ and $I$, where $S$
pairs the self coordinates with correlation $r$ and $D_t$ the cross
coordinates with correlation $rt$. On $\|u^*\|\le1/10$, $K_0$
has eigenvalues bounded away from zero, since on each side it is a
tensor product of the two Gram matrices with off-diagonal entries
$u_i^*$ and $tu_j^*$. Also $K\succeq(1-r)K_0$ by the independent
cell-pair decomposition. The entries of $K$ are polynomials of bounded
degree and coefficients in the overlaps, $r,t$, by the projected
covariance formulas of Section~\ref{sec:paircorr}. Sign reversal in
the second copy shows that for both $K$ and $K_0^{-1}$ diagonal blocks
are even in $u^*$ and off-diagonal blocks odd. Thus changes in these
blocks from zero overlap are $O(\|u^*\|^2)$ and $O(\|u^*\|)$,
respectively, with absolute constants.

The one-copy quadratic corrections involve only the self projections,
even at nonzero overlap. Indeed the only change to one-copy score
covariance is the rank-one cross block along its two own directions.
Consequently
\[
 2F_r=w^\top(K_0^{-1}-K^{-1})w-s^\top(I-S^{-1})s.
\]
Use $w^\top K^{-1}w\ge 2g^\top w-g^\top Kg$ with
$g=(S^{-1}s,c/2)$. The cut $s=\zeta\mathbf1+o(1)$ implies
$\|S^{-1}s\|\le C\sqrt p\,T$ for large $n$ at each fixed $r$,
since $S^{-1}\mathbf1=\mathbf1/(1+r)$. At zero overlap the
self terms cancel and $D_t\preceq 2I$ gives the same $1/4$ upper
coefficient as above. The block bounds yield
\[
 F_r\le (\tfrac14+C\|u^*\|^2)\|c\|^2+
 C\sqrt p\,T\|u^*\|\|c\|+CpT^2\|u^*\|^2.
\]
Take $u_0$ small and absorb the mixed term in the slack above $1/4$.

Restoring the axes costs
$O_p(\log^2 n(\|u^*\|+\|c\|)+\log^3 n/\sqrt n)$ in log density,
by the quadratic cancellation in the axis expansion of that section.
The reference bulk replacement costs
$o(n)(\|u^*\|^2+\|B^*\|^2)+O_p(\log^2 n(\|u^*\|+\|B^*\|))+o(1)$.
As $c=(1+o(1))H+O_p(\log^2 n/n)$ componentwise, completion of squares
proves \eqref{eq:lincentral}. Here errors multiplying $\|u^*\|^2$
are taken small after fixing $p$. The same matrix calculation yields
for some fixed complex neighborhood of $[-1,1]$
\begin{equation}\label{eq:linderiv}
 |\partial_t\log\mathcal R_t|
 \le C_p\{1+n(\|u^*\|^2+\|H\|^2+\|B^*\|^2)\}.
\end{equation}
Indeed the real covariance bounds on the whole small-overlap
interval persist on a complex neighborhood by compactness, for
fixed $p,d,r$, taking $n$ large for the axes. The width of that
neighborhood may depend on $r$. The cancellations are algebraic, so the same order bounds
hold for the absolute values of the complex log corrections. The log
of the reference product is bounded by $C_p n(\|u^*\|^2+\|B^*\|^2)$
by its explicit formula. Cauchy's estimate on a slightly smaller
neighborhood gives \eqref{eq:linderiv}.

\paragraph{Condition on the labels and strategies.}
On each site let $b^a=\mathbb E[V^a\mid J^a]$, thus
$b^a=\tau(J^a-p)/(1-p)$. Conditional on the fixed fields the strategy
draw and the inactive score draw are independent given the label.
Use the vector $Z$ of four overlaps on each side
\begin{equation}\label{eq:linZ}
 U_i^*,\quad
 \frac{\langle X_i^1,b_i^2\rangle}{\sqrt p\,T},\quad
 \frac{\langle X_i^2,b_i^1\rangle}{\sqrt p\,T},\quad
 \frac{\langle b_i^1,b_i^2\rangle}{pT^2}.
\end{equation}
In this argument the entries are empirical averages. All coordinates of
$Z$ are determined before drawing inactive scores. The two active sets
of a side intersect in $\alpha_i k$ sites, with $0\le\alpha_i\le1$.
Positivity and the bounds $x=(1+O(d)+O(p)+o_n(1))/\sqrt p$ on the active
set and $\bar x=O(\sqrt p)$ imply
\begin{equation}\label{eq:linlabel}
 |Z|_\infty\le C(\max_i\alpha_i+p),\qquad
 \alpha_i\le C(|U_i^*|+p).
\end{equation}
In particular this norm is small in the present range.

Let the conditional score law be tilted by the product $\mathcal P_t$.
Its log normalizing factor obeys
\begin{equation}\label{eq:linnorm}
 \log\mathbb E[\mathcal P_t\mid X,J]
 \le n\sum_i t u_j^* \langle b_i^1,b_i^2\rangle
       +C n pT^2\|u^*\|^2 .
\end{equation}
For a site with argument $v=t u_j^*$ the derivative at zero is
$b^1 b^2$. If either label is active, the second derivative of the
log normalizer is $O(T^2)$ uniformly on $|v|\le u_0$. Indeed derivatives
of $\log R_v$ are quadratic with bounded coefficients, and the variance
of its first derivative is $O(T^2)$ by the Lipschitz bound on the
bounded score interval and bounded variance of a truncated Gaussian
of bounded parent variance. Such sites number at most $2k$ on each
side. When both labels are inactive the normalizer is
\[
 e^{\lambda_\tau^2 v}
 \frac{\Pr_{v,\lambda_\tau(1+v)}\{(V^1,V^2)\in[-2T,\tau]^2\}}
 {\Pr_{0,\lambda_\tau}\{(V^1,V^2)\in[-2T,\tau]^2\}} ,
\]
where both means equal the second subscript and the variances are one.
The first two derivatives of the rectangle probability are $O(pT^2)$.
For detail, write it by inclusion-exclusion using the four marginal
tails and four joint tails. Marginal derivatives are bounded by
$C(|\lambda_\tau|+T\lambda_\tau^2)pT$ by the normal density at the
boundary. Derivatives of a joint tail may be passed to its density on
a fixed rectangle complement corner. Up to order two the differentiated
density is bounded by a fixed polynomial in the two coordinates times
the original density. The joint tail integral with any such polynomial
is $O(p^{3/2})$ for $u_0\le1/10$, since both absolute coordinates
exceed $T-O(1/T)$ and the largest covariance eigenvalue is at most
$1.1$. The rectangle probability is bounded below by $1/2$. This
proves \eqref{eq:linnorm}.

Write $\widehat H,\widehat B$ for the conditional expectations of
$H,B^*$ under this tilt. Then
\begin{align}
 \|\widehat H\|&\le C\sqrt p\,T(|Z|_\infty+\|u^*\|),&
 \|\widehat B\|&\le C_p(|Z|_\infty+\|u^*\|).\label{eq:linmeans}
\end{align}
At zero tilt these follow from \eqref{eq:linZ}. The derivatives of
the means on sites with any active label are $O(T)$ by the same
variance estimate as above. For two inactive labels the derivative
of each mean is $O(pT^2)$. To see this, apply the same inclusion-exclusion
to the first moment. For a single excluded tail, condition on its
coordinate. The conditional mean of either coordinate is affine in
the observed value with coefficients and derivatives bounded. The
univariate tail moment and its derivative cost $O(pT^2)$ by direct
normal integration. Joint exclusions obey the polynomial bound above,
and the unrestricted mean has derivative $\lambda_\tau$. Thus the
root mean square of the derivatives over all sites is at most
$C\sqrt p T$. Use Cauchy--Schwarz against the bounded empirical
norms of $X$, which we retain as strategy-only cuts. The bound for
$\widehat B$ follows directly by bounded support for fixed $p$.

The centered vector $\sqrt n(H-\widehat H)$ is conditionally
subgaussian with variance proxy $(1+u_0)(1+o_n(1))I_4$.
Indeed each tilted score pair is a Gaussian restricted to a rectangle
or its section with a coordinate fixed. Its parent covariance is
bounded by $(1+u_0)I$. Completing squares gives the same centered
subgaussian bound after restriction, by concavity of the log probability
of a convex set as a function of Gaussian translation (the
Pr\'ekopa--Leindler inequality). The columns of coefficients of the
four linear forms on the full score arrays are orthogonal with squared
norms $1+o_n(1)$ under the indicated scaling. Consequently integration
against an independent four-dimensional standard Gaussian gives
\[
 \widehat{\mathbb E}e^{.38 n\|H\|^2}
 \le C\exp(C n\|\widehat H\|^2)
\]
since $2(.38)(1+u_0)<1$. Independently of this bound,
$\sqrt n(B^*-\widehat B)$ has subgaussian tails with a constant
depending on $p$, by bounded-summand concentration. H\"older's
inequality with exponent $6/5$ for the $H$ term, together with
\eqref{eq:lincentral}--\eqref{eq:linmeans}, gives for sufficiently
small $\gamma_p>0$ after conditional integration over scores the estimate
\begin{align}
 &\mathbb E\!\left[\mathbf1_{\rm cuts}\mathcal R_t
  e^{\gamma_p n(\|u^*\|^2+\|H\|^2+\|B^*\|^2)}\mid X,J\right]
 \le C_p\exp\{C n pT^2 |Z|_\infty^2\} .
 \label{eq:linintegrable}
\end{align}
This is used only for $\|u^*\|\le u_0$. The score cuts can be
dropped after applying \eqref{eq:lincentral}. The strategy cuts
remain. Choose $\gamma_p$ small enough to absorb the constant in
the second bound of \eqref{eq:linmeans} and take $n$ large at fixed
$p$. The right side uses $\|u^*\|\le C |Z|_\infty+O_p(\log^2 n/n)$.
The coefficient $C$ can be fixed before decreasing $u_0$ further.

\paragraph{A sparse concentration bound.}
Before conditioning on the four sizes, each coordinate of $Z$ is a
mean of independent centered summands bounded by $C/p$ in absolute
value with variance at most $C$. Both assertions use exact centering
and independence of the two draws. For $0\le w\le 1$,
\begin{equation}\label{eq:linbennett}
 \Pr_2\{|Z|_\infty>w\}\le C_p\exp\{-c n p w\log(1+w/p)\},
\end{equation}
with $c>0$ independent of small $p,d$. Indeed apply the exponential
tilt to one coordinate and one sign. For a summand $S$ with bound
$M=C/p$ and variance at most $C$, its log moment generating function
at $h\ge0$ is bounded by $C(e^{hM}-1-hM)/M^2$ by the power series.
Use $h=M^{-1}\log(1+Mw/C)$ to obtain the stated exponent, using
$(1+x)\log(1+x)-x\ge (x/2)\log(1+x)$. The tilted site measures
still assign each paired label probability at least a positive
constant depending on $p,d$, uniformly in $w$. Hence the probability
of the two prescribed counts per side is $O_p(1/n)$ under the tilt
by Fourier inversion. The squared modulus of each site's characteristic
function is bounded by $1-c_p(\sin^2(\omega_1/2)+
\sin^2(\omega_2/2))$ by comparing label vectors differing in one
coordinate. This cancels the polynomial cost of conditioning.
Summing the finitely many sign and coordinate bounds proves
\eqref{eq:linbennett}.

On our cuts $|Z|_\infty\le C'(u_0+p)$ by \eqref{eq:linlabel}.
For any small fixed $w_0>0$ and all $0<w\le w_0$,
$\log(1+w/p)/w\ge L/(2w_0)$ for sufficiently small $p$.
Choose $w_0$ first so this quadratic tail dominates twice the exponent
in \eqref{eq:linintegrable}, and then $u_0,p$ sufficiently small.
Tail integration now bounds the expectation of its right side on
the strategy cuts by a constant independent of $n,t$. This proves
a bounded integral with an exponential margin in all eight
products for the small-overlap integrand, also by continuous extension
as $|t|\uparrow1$.

\subsection{Distant overlaps by the cost of all active pins}
Suppose $\|u^*\|>u_0$. Then $\|U^*\|\ge\|u^*\|/2>u_0/2$ on the cuts, and the first inequality of \eqref{eq:linlabel} gives $\alpha_1+\alpha_2\ge c u_0$ for small $p$. First remove pairs with
$\alpha_1+\alpha_2>2-\eta$, where
$\eta=(\log L)/(32 L)$. Use the actual weighted counts. For each first support pair,
the number of such second pairs is bounded by
$(\sum_{h\le2\eta k}\binom nh)^2$, of log at most
$4\eta pnL+O(pn)+o(n)$. Each second weight is bounded by
$e^{-n(S_p-2\delta-o(1))}$. Multiplying by $\mathbb E Y/b_n^2$
gives an exponentially small contribution for small enough
$d$, then small $p$, then $\delta\ll R_p(r)$. We used
$\eta\log(1/\eta)=O(1)$ and $4\eta pL\le R_p(r)/4$.
This also handles exact strategy coincidence.

For the remaining pairs integrate out the inactive constraints.
On each single-copy cut, the ratio of the product of inactive
score densities to $P(y\mid x)$ is at most
\begin{equation}\label{eq:lincost1}
 \exp\{n[pT^2/(1+r)+O(r d pT^2)+O_d(p)+o(1)]\}.
\end{equation}
Indeed the inactive log likelihood relative to $\varphi(V)$ costs
$O(p)$ per $n$ by \eqref{eq:lininactive}, the inverse active Gaussian
densities cost $pT^2+O_d(p)$ for the two sides, and the alignment
term to subtract is $r\zeta^2/(1+r)$. After using this twice in
\eqref{eq:linpair}, the free score integrals extend to the entire
line, leaving the joint density of the $4k$ active scores at $T$.
We retain the strategy and projection cuts that depend only on inputs.

For this joint Gaussian density let $\mathcal C$ be the covariance
and $b$ the prescribed score vector minus its conditional mean.
Choose a subvector consisting of one pin for every distinct
side and index, selecting either copy when the pin is common.
Its length is $m=k(4-\alpha_1-\alpha_2)$. Let $v$ be the
indicator of these selected coordinates in the full vector.
Since $M^0_{ij}X_j$ has norm $O_p(\log n)$ on the strategy cuts,
$v^\top b=m(T+O_d(\sqrt p)+o_n(1))$. The covariance is bounded
above by its unconditioned version by Gaussian regression. This
holds for two copies as well, since the copy correlation matrix is
a tensor factor before and after conditioning. Before conditioning,
the paired cell covariance is at most $1+r$ times its value at
independence. At independence the selected scores have diagonal
covariance even with noise correlation $t$, because on each side
all their indices are distinct. Their variances are
$\|x_j^a\|^2/n=1+q+o(1)=1+O(p)+o(1)$ on the cuts. It follows that
\[
 \frac{b^\top\mathcal C^{-1}b}{2n}
 \ge\frac{(v^\top b)^2}{2n v^\top\mathcal C v}
 \ge\frac{(4-\alpha_1-\alpha_2)pT^2}{2(1+r)}
      -O_d(p)-o(1).
\]
This selection keeps the leading loss per shared pin small even
at $r=0$.

For the density prefactor use the cosines $\widetilde u_i$
of the two inputs projected off $U_i$ only. Let $\mathcal C_h$
denote the pin covariance after the hard constraints alone and
$\mathcal C_0$ its version at $r=0$, keeping $t$ unchanged. We have
$\mathcal C_h\succeq(1-r)\mathcal C_0$ by compression of the
precision on the homogeneous constraint space and tensoring with
the copy correlation matrix. Moreover
$\operatorname{rank}(\mathcal C_h-\mathcal C_0)\le C$ for an absolute
constant. To see this, use bases beginning with the two normalized
$U_i$. Outside the first row and column, the entry pairs stay
unchanged. On each first row or column the hard observation fixes one
member and leaves the other with variance $(1-r^2)/n$.
Thus the within-side change for each copy pair is supported on the
single output axis, and each cross-side covariance block is an
outer product of projected inputs. Restriction to pins preserves
these rank bounds.

Before tensoring, the hard conditional covariance on matrices has
operator norm at most $2/n$. Adding the noisy observations adds
precision at most $C_\kappa n$ on its space, so
$\mathcal C\succeq(1+2C_\kappa)^{-1}\mathcal C_h$ as well.
The projected input norms in units $\sqrt n$ are bounded below by
a fixed positive constant. Taking determinants relative to
$\mathcal C_0$, whose only couplings are the two copies of common
pins, gives
\[
 (\det\mathcal C)^{-1/2}\le
 (1-r)^{-C} e^{C_d k}
 \prod_i (1-t^2\widetilde u_i^2)^{-\alpha_j k/2}.
\]
The loss depending on $r$ is subexponential in $n$ for each fixed
$r<1$.

For clarity the integrals of the angle factors against the active
strategy laws at fixed supports are $e^{O_d(k)}$, uniformly
as $|t|\uparrow1$. Projection off $U_i$ is bounded below uniformly
on the union of the two supports, since $U_i$ is bounded and the
union has at most $2k$ sites. Thus
$1-\widetilde u_i^2\le x$ implies that the sine squared of the
unprojected angle is $O(x)$, by minimizing the distance to a scalar
multiple. The conditional direction densities relative to uniform
positive spheres cost at most $e^{C_d k}$, by radial integration of
the bounded densities of $\sqrt p\,x$ on the active sites, with radii
at most $C\sqrt k$. The first direction must have squared mass
$O(x)$ off the intersection, and the second must lie in a cap about
the normalized restriction of the first. For $0<x\le1$ this gives
\[
 \Pr\{1-\widetilde u_i^2\le x\mid\text{labels}\}
 \le e^{C_d k} x^{(2k-\alpha_i k-1)/2}
\]
by the beta law of spherical mass and the spherical cap area bound.
An empty intersection excludes small angles and a full intersection
omits the first mass cost. The exponent exceeds $\alpha_j k/2$ by
at least $(\eta k-1)/2$. For $n$ large at fixed $p$ this gap is
at least one. Integrating the power tail therefore costs at most
an extra factor $1+k$, independently of how small $\eta$ is. Independence
of the two sides at fixed labels allows both estimates together.

Finally the probability of these intersections under the uniform
size-$k$ support draws is bounded above by
$\exp(-(\alpha_1+\alpha_2)k L+O(k)+o(n))$, by choosing subsets of
the first supports and requiring their inclusion in the second.
Combining this with the two bounds \eqref{eq:lincost1} and the joint
density, the log contribution divided by $n$ is at most
\begin{align*}
 &-(\alpha_1+\alpha_2)pL+
 \frac{(\alpha_1+\alpha_2)pT^2}{2(1+r)}
 + O(r d pL)+O_d(p)+o_n(1)\\
 &\qquad =-\tfrac12(\alpha_1+\alpha_2)R_p(r)+
 O(r d pL)+O_d(p)+o_n(1).
\end{align*}
Recall $\alpha_1+\alpha_2\ge c u_0$. Choose $d$ sufficiently small
after $u_0$ and then $p$ small. Summing the polynomial number of
intersection sizes leaves exponential decay uniformly through both
noise endpoints.

\subsection{Analytic rotation and transfer}
In the small-overlap integral remove $\mathcal D_1\mathcal D_2$.
This costs $o(1)$ uniformly over real $|t|<1$. On the good
Gram events use the determinant failure estimate and the integral
bound \eqref{eq:linintegrable}. On their complements the probability
under the site draws alone is $e^{-cn}$ for fixed $p,d,r$.
On $\|u^*\|^2+\|H\|^2+\|B^*\|^2\le h^2$ the ratio is bounded by
$C_p e^{C_p n h^2}$ by the local formulas. Choose $h$ small.
Outside that ball use the exponential margin in
\eqref{eq:linintegrable}. The discarded distant part was already
estimated with the cuts in place.

The remaining integral of the score ratio over the fixed cuts and
$\|u^*\|\le u_0$ is holomorphic in a common neighborhood of
$[-1,1]$ and uniformly bounded there. Indeed
\eqref{eq:linderiv} compares the modulus at distance $a$ from a real
point to the positive real ratio times
$\exp\{C_p a(1+n(\|u^*\|^2+\|H\|^2+\|B^*\|^2))\}$.
Use $C_p a<\gamma_p$, and bounded integration for each fixed $n$.
Continuity in $L^2$ of rotation for each $n$ supplies the same
real approximation at $t=\pm1$. The absolute bound on $Y$ at fixed
$n$ follows from the weight cutoff and genericity.

The kernel in \eqref{eq:linpair} at $t=\cos(\theta-\theta')$
therefore meets the hypotheses of Lemma~\ref{lem:rotation}. Conditional
on any typical field sequence it gives $Y/b_n\ge e^{-n\delta}$ with
probability tending to one.

Divide by the maximum weight to obtain at least
$\exp(n(S_p-3\delta-o(1)))$ equilibria at the chosen support size.
This last event depends only on the matrices. Apply the one-way
transfer of Theorem~\ref{th:ct} from the auxiliary law to
the ordinary game. In order, choose the small-overlap radius,
$d$, then $p$ with the indicated cutoff $\eta$, and finally
$\delta$ so that \eqref{eq:linSp} gives the desired slack in
Theorem~\ref{th:linear}. These choices down to $p$ use only the
target error. Bounds for the determinants, the errors at
finite $n$, the complex neighborhood and the transfer still use the
fixed interior $r$. At $r=1$ the two self projections already satisfy
a deterministic relation, the score densities above become singular
and the regression argument for the determinant changes as well.
This completes the proof.

\section{The sparse exponent through order \texorpdfstring{$p$}{p}}\label{sec:sparsefine}
The direction cost in the mean formula also determines a correction to the typical count. The correction is uniform through the range where $r\log(1/p)$ is bounded. This gives a sharper comparison of the two counts than a relative error in the leading term.

\begin{theorem}\label{th:sparsefine}
Use $L=\log(1/p)$, $B=1/(1+r)$, $C=1-B$ and define
\begin{align*}
 T^2&=2L-\log L-\log(4\pi B^2),\qquad \Lambda=C T^2,\\
 D(\lambda)&=\sup_{0<a<1}\{-\lambda(1-a^2)-2I(a)\},\\
 A_p(r)&=p\{2L+2-2\log2-B(T^2+2)+D(\Lambda)\}.
\end{align*}
Here $T>0$ and $I$ is the positive-sphere direction cost of Section~\ref{sec:anneal}. For every $\varepsilon>0$ there exists $p_0>0$ such that for all fixed $0<p<p_0$ and all fixed $0\le r<1$, with $k=\lfloor pn\rfloor$, with probability tending to one,
\[
 \left|n^{-1}\log Z_{n,k}(r)-A_p(r)\right|\le\varepsilon p .
\]
The fixed-size exponent of the mean differs from $A_p(r)$ by at most $\varepsilon p$ as well. In particular
\begin{align*}
 A_p(0)/p &=\log L+\log\pi ,\\
 A_p(r)/p &=2CL-C\log L+1-2B+B\log(4\pi B^2)-\log(2C)+o(1)
\end{align*}
in the second line uniformly on $r_*\le r<1$ for every fixed $r_*>0$. These comparisons take $n$ to infinity first.
\end{theorem}

\begin{proof}
We first derive the upper estimate.
By the fixed-size formula of Theorem~\ref{thm:annealed}, dividing the mean exponent by $p$ gives
\[
 2H(p)/p-2\log 2+
 \sup_{0<a<1}\{G_p(B+C(1-a^2))-2I(a)\},
 \]\[
 G_p(b)=\sup_t\{2(1-p)p^{-1}\log\Phi(t)-b t^2\}.
\]
Indeed the alignment gain is at most $C$ times half the sum of the two squared projections. This is attained for identical ties and directions. Uniformly on $1/2\le b\le 1$ the maximizing tie has square $2L-\log L-\log(4\pi b^2)+o(1)$ by its equation in Section~\ref{sec:linear}. The normal tail ratio at this tie gives $2(1-p)p^{-1}\log\Phi(t)=-2b+o(1)$. Consequently for $x=C(1-a^2)$ we have
\[
 G_p(B+x)=-B(T^2+2)-xT^2+O(x)+o(1).
\]
For both the exact and approximate maxima the $O(x)$ is $o(1)$ at either optimizer. Indeed at either optimizer $x\le C(\log L)/L$, so $O(x)=O((\log L)/L)$ uniformly in $0\le r\le1$. To see this, recall the direction parametrization. For $a\ge\sqrt{2/\pi}$ there is a standard normal $G$ and a parameter $v\ge0$ giving
\[
 Y_v=(v+G)\mid\{G>-v\},\qquad
 Z_v=Y_v/\sqrt{\mathbb E Y_v^2},\qquad a=\mathbb E Z_v.
\]
The entropy $h$ of a real density obeys
\[
 I(a)=\tfrac12\log(2\pi e)-\log 2-h(Z_v),
 \qquad I'(a)=v\sqrt{\mathbb E Y_v^2}
\]
by integration of the normal density or the dual in Section~\ref{sec:anneal}. Values $a<\sqrt{2/\pi}$ cannot improve either supremum since $I$ vanishes at $\sqrt{2/\pi}$. Taking $v=\sqrt{1+L}$ shows that the losses in either maximization are at most $O(\log L)$, whence $x=O((\log L)/L)$ at either choice. This proves the claimed approximation to the mean, and Markov's inequality proves the probability upper estimate.

At a maximizer of $D(\lambda)$, the parameter satisfies $v\sqrt{\mathbb E Y_v^2}=\lambda a$. Thus $v^2\sim\lambda$ as $\lambda\to\infty$. Since $\operatorname{Var}Y_v\to1$ and $h(Y_v)\to\tfrac12\log(2\pi e)$, we obtain
\[
 D(\lambda)=-1-\log\lambda+2\log2+o(1).
\]
This proves the two simplified expressions, using $D(0)=0$ at independence.

\paragraph{A bounded active density.}
For each $p,r$ use a maximizer of $D(\Lambda)$. Restrict the shifted normal defining $Y_v$ further by $|G|\le M$ and $v+G\ge M^{-1}$, renormalize the law and then rescale to second moment one. Call the result $Z$, and set $a_M=\mathbb E Z$. We take $M\ge 3$ large, independently of $p,r$. Uniformly over $\Lambda\ge0$,
\begin{align}
 &2h(Z)-\log(2\pi e)+2\log2
    -\Lambda(1-a_M^2)=D(\Lambda)+o_M(1),\label{eq:boundedangle}\\
 &c_M\le Z\le C_M,\qquad
 \sup f_Z\le C_M(1+\sqrt\Lambda),\qquad
 \Lambda(1-a_M^2)\le C_M . \notag
\end{align}
Here $o_M(1)$ tends to zero as $M\to\infty$. Indeed the discarded Gaussian probability and the discarded first two absolute moments of $G$ approach zero uniformly, by the Gaussian tails and the interval of length $1/M$ at the lower boundary. Both normalizations of the truncated Gaussian have probability bounded below, and its entropy before rescaling is a constant plus half the conditional second moment of $G$ and the log normalization probability. The two squared scale factors are comparable to $1+v^2$ and their ratio tends uniformly to one. For the variance term use $1-a_M^2$ equal to the conditional variance of $G$ divided by the squared scale factor, and $\Lambda=O(1+v^2)$ by stationarity. The support and density bounds follow by first taking $v\le2M$, then $v>2M$ where the shifted support lies within $[v-M,v+M]$ before rescaling.

\paragraph{Weight calculation.}
In the proof of Theorem~\ref{th:linear} set the design constant $d=L^{-1}$, so $R=\sqrt L$, and use the present tie $T$. Keep the maps $u,v$ of that proof, where the projection map denoted by $v$ there is unrelated to the scalar normal shift above. In its strategy law use $W=Z/a_M$, independent of fields and labels. The active strategy is then
\[
 x=\frac{u(w) Z}{\sqrt p\sqrt{1-pa_M^2}},
 \qquad q=\frac{pa_M^2}{1-pa_M^2}.
\]
Make the same empirical normalization and add convergence of the active log densities to the cuts. These densities have bounded log on their support for fixed $p,r,M$, and their dependence on empirical normalization is just the log of a scale change when evaluated at the rescaled draw.

The inactive density \eqref{eq:lininactive} has relative entropy $Bp+o(p)$ from the standard normal, uniformly over the fields after the $n$ limit. Indeed $|\tau-T|=O(\sqrt{pL})$, so $\varphi(\tau)/T=Bp(1+o(1))$, and the lower discarded tail is $o(p)$. The additional exponential tilt costs $O(p^2T^2)$ by the bounded variance and $|\lambda_\tau|=O(pT)$. The log scale change from $u(w)/\sqrt{1-pa_M^2}$ is $o(1)$. The alignment term is
\[
 \frac{r\zeta^2}{1+r}=CpT^2a_M^2+o(p),
\]
since $\mathbb E u=1+O(d^2)$, $Ld^2=o(1)$ and the centered field contribution to the tie is $O(\sqrt{pL})$. Thus the one-copy weight rate of Section~\ref{sec:linear} satisfies
\begin{align*}
 S_p/p
 &=2H(p)/p+2h(Z)+L-\log(2\pi)-T^2-2B
       +C T^2 a_M^2-L-1+o(1)\\
 &=A_p(r)/p+o_M(1)+o(1)
\end{align*}
by \eqref{eq:boundedangle}. All the $o(1)$ estimates here are uniform in $r$ at fixed $M$ as $p\downarrow0$.

\paragraph{Uniformity of the pair estimates.}
We check which constants in Section~\ref{sec:linear} must stay controlled as the design varies. The transfer test improves with $d\to0$, and $\kappa\to0$. Normalizations of the field axes and the fixed-$p$ concentration and determinant estimates only require taking $n$ large at fixed design. In the small-overlap calculation all active values of $\sqrt p\,x$ lie between two strictly positive constants depending only on $M$. This proves both inequalities of \eqref{eq:linlabel} with such constants. The centered individual strategy variance is uniformly bounded and its average is one. Thus the bounds $O_M(1/p)$ and $O_M(1)$ on the absolute summands and variances for \eqref{eq:linbennett} are preserved. The inactive calculations use $\varphi(\tau)=O(pT)$, $|\lambda_\tau|=O(pT)$ and $T^2=2L-\log L+O(1)$, which still hold. For \eqref{eq:lincentral} the uniform bound on the self projections uses only $|\zeta|\le C_M\sqrt p\,T$. Consequently the exponent constant in \eqref{eq:linintegrable} and the inverse Bennett exponent constant can depend on $M$, and the same small-overlap radius works for all sufficiently small $p$ and all $0\le r<1$ at this $M$. The bounds with fixed-parameter constants used in the analytic rotation step need no uniformity.

In the distant region, with $\alpha_i$ as in that proof and $A=\alpha_1+\alpha_2$, we have $A\ge c_M'>0$. The almost identical supports are still removed with $\eta=(\log L)/(32L)$, since $S_p/p\ge \log L-O_M(1)$ for all sufficiently small $p$. Indeed $D(\Lambda)\ge -\Lambda(1-2/\pi)$ by taking the half-normal direction. The single-copy pin estimate \eqref{eq:lincost1} now has exponent per $n$
\[
 pT^2(1-Ca_M^2)+O_M(p)+o_n(1)=BpT^2+O_M(p)+o_n(1)
\]
by \eqref{eq:boundedangle}. The selected distinct pins give a joint cost at least $(4-A)BpT^2/2-O_M(p)-o_n(1)$ since the change in each tie due to its mean is $O(\sqrt{pL})$ up to the same empirical projection errors. The determinant prefactor is unchanged with an absolute exponential constant, as $\kappa\to0$ and the strategy lengths stay bounded below. The angular integrals now cost at most
$\exp\{O_M(k)(1+\log(1+\Lambda))\}$ by the density bound on $Z$ and the same radial integration, with radii $O_M(\sqrt k)$ for the scaled inputs. The power gap in the angular integral remains at least one for large $n$ at fixed design. Thus including the label probabilities gives a log contribution divided by $n$ at most
\[
 -A p\big(C L+\tfrac12 B\log L\big)
   + O_M\!\big(p[1+\log(1+\Lambda)]\big)+o_n(1).
\]
This is strictly negative for all sufficiently small $p$ at fixed $M$, uniformly in the choice of fixed $r$. In fact $\Lambda\le 2CL$ for large $L$, and $(1+\log(1+2CL))/(CL+\log L)\to0$ uniformly.

The analytic rotation and transfer of Section~\ref{sec:linear} now give the lower exponent $S_p$ up to any fixed slack. Choose $M$ large in terms of $\varepsilon$, then $p$ small, and use slack less than $\varepsilon p/3$ at each fixed design. This proves the theorem.
\end{proof}

\section{Linear supports up to identical payoffs}
\label{sec:linendpoint}
The following argument treats the singular limit at the scale of
linear supports. It uses scalar regularization only in the transfer.
In the count itself it keeps the self and cross Gaussian factors which
become concentrated near hyperplanes.

\begin{theorem}\label{th:linendpoint}
For every $\varepsilon>0$ there is $p_0(\varepsilon)>0$ with the following property. Fix $0<p<p_0$
and put $k=\lfloor pn\rfloor$. For every sequence $r_n\in[0,1]$ with $r_n\to1$, including
$r_n=1$, with probability tending to one,
\[
 (1-\varepsilon)R_p(1)\le\frac1n\log Z_{n,k}(r_n)\le(1+\varepsilon)R_p(1).
\]
Here $R_p(1)=p(L+\tfrac12\log L)$ by the formula of Theorem~\ref{th:linear}. The threshold $p_0$ does not depend on the sequence. In particular the total count in the
identical game is at least $e^{bn}$ with high probability for some $b>0$.
\end{theorem}

We prove this for $0<r_n<1$ tending to one. Couple the games as $B=rA+\sqrt{1-r^2}\,G$ with
$A,G$ independent. At $r=1$ the tie systems of every support pair are nonsingular and the
off-support comparisons are strict almost surely, since they involve disjoint blocks of $A$, as in
Section~\ref{sec:joint}. As there are finitely many support pairs, $Z_{n,k}(r)\to Z_{n,k}(1)$
almost surely as $r\uparrow1$ for each fixed $n$. Hence at an index with $r_n=1$ we may replace
$r_n$ by some $r_n'\in(1-1/n,1)$ with $\Pr\{Z_{n,k}(r_n')\ne Z_{n,k}(1)\}\le1/n$. We use the scalar law
of Section~\ref{sec:linear} with the design fixed before $n$; the design constant $d$ is chosen
before $p$ as there, and Corollary~\ref{cor:uniformfine} checks the bounds that change when
$d=L^{-1}$.

\subsection{Transfer and the exposed entries}
For the two-channel transfer add independent scalar noise
$\eta_i U_i/\sqrt n$ on the right of the first field equation,
$\eta_i\sim N(0,\varepsilon_0)$ with small fixed $\varepsilon_0>0$.
Use its conditional law given the fields and both equations. Thus the
actual first projections are $z_i+\kappa D_{w,j}V_i-\eta_iU_i/\sqrt n$.
One-way transfer still holds along the sequence. Here are the details
of the modification of Section~\ref{sec:corrtransfer}.

On the deformation path multiply the added noise by the path
parameter $t=\sin s$. It adds a variance $\varepsilon_0 t^2$ along the
$U_i$ axis of channel one on each side. At the terminal point the
noise in channel two already has variance $1-\kappa^2>0$ everywhere.
At $r=1$ the two opposite hard observations of a single matrix have
only their common scalar in duplicate, so this regularization gives
strict positivity. The finite covariance is uniformly invertible on
the whole path by compactness, including $r=1$.
Explicitly, with $\ell=0$ the axial covariance $C$ of Section~\ref{sec:corrtransfer} with this added
variance splits into four pairs of coordinates. The two channel-one $U$ coordinates are coupled by
$rt^2$ and have variances $1+\varepsilon_0t^2$. Two pairs are coupled by $\kappa t^2$. The two channel-two $V$
coordinates are coupled by $r\kappa^2t^2$. Hence
$\lambda_{\min}(C)\ge\min\{1-t^2+\varepsilon_0t^2,\,1-\kappa\}\ge\min\{\varepsilon_0,1-\kappa\}$ for all
$0\le r\le1$ and $0\le t\le1$. Every regression constant below depends on $r$ only through this bound.
The strict determinant
and density tests at zero added variance hold with uniform margin by
the bounds for our maps. The density test persists for sufficiently
small $\varepsilon_0$. In the density completion the new scalar would tilt
against the coefficient $e_i$ of $U_i$ in the first channel of the
regression vector $\beta_i$ of that proof. This coefficient is exactly
zero, since $U$ depends only on $w$. Thus there is no scalar tilt and
no change to the determinant exponential.

In the field derivative the extra local term is
$-t\eta_i\mathbf e_1\mathbf e_2^\top H/\sqrt n$ in the channel
notation there, plus the bounded-rank derivatives of normalization.
In the Pfaffian estimate of that proof this adds $O(K/\sqrt n)$ to
the local block row bounds on $|\eta_i|\le K$. The linear trace is
zero before bounded-rank corrections since $H_{21}=0$, and replacing
$H$ by $PHP$ costs $O(K/\sqrt n)$ there. The quadratic estimate thus
adds only $O_K(1+\|Z\|)$ in the Gaussian decoupling variables $Z$.
The strict margin absorbs it. This also holds after the fixed channel
conjugation. All remaining localization estimates in that proof use
uniform field moments, the strict test margins and the inverse of
the finite observation covariance. In particular the regression
bounds need only the forward observations and the noisy reverse ones,
whose covariance we have just bounded. The fresh orthogonal blocks
are integrated with the same determinant bound, without inverting the
cell-pair covariance. Hence the boundary count is still $o(1)$ on
the mark and the terminal bad-zero bound still tends to zero by the
local density moment and Cauchy--Schwarz. Sending $K$ to infinity gives
the asserted transfer.

Let $E_i$ have orthonormal columns $U_i/\sqrt n,V_i/\sqrt n$ and
$P_i=I-E_i E_i^\top$. After sampling the auxiliary law reveal
\[
 M^0_{ij}=M_{ij}-P_i M_{ij}P_j.
\]
The remaining blocks have the ordinary paired Gaussian law on their
subspaces, independent of what was revealed. Use $\bar x,\bar y$
as before with this $M^0$ and take the site law with exact means.
Condition throughout on typical revealed data. More precisely the
rows of each of $E_i,M^0_{ij}E_j,(M^0_{ji})^\top E_j$ are
$O_{p,d}(\log n/\sqrt n)$ in norm. Their empirical second moments
in units $1/\sqrt n$ are bounded and have uniformly negligible
tails as the truncation level tends to infinity. Also
$\bar y_i=\sqrt q\,C(z_i)+o(1)$ uniformly. These facts follow from
the regression just described. In the orthogonal complements the
images of the axes are bounded linear combinations of the fields
and axes plus projected Gaussian vectors of bounded coordinate
variance, in field units. On the finite axis block the conditional
means have size $O(\sqrt n)$ in field units and the covariance is
bounded. For the added scalar the conditional mean is $O_{\Pr}(1)$:
in the density completion the axial observation is $S\beta$
plus the covariance correction $(C-S)\beta$ and the centered axial
fluctuation of size $O_{\Pr}(1)$, with the notation of
Section~\ref{sec:corrtransfer}. Regression on the first two terms gives
zero because $e_i=0$. Thus $\eta_i=O_{\Pr}(1)$. The same estimates
follow by the law of large numbers, Gaussian maximum bounds and
bounded empirical fourth moments. In subsequent passes to
subsequences we may keep tight scalar errors bounded by any large
fixed constant with arbitrarily high probability.

\subsection{The count with Gaussian factors on the self differences}
Use $a=1,2$ for copies and again let $V_i^a$ in score formulas denote
$y_i^a-\bar y_i$. For each copy put
\[
 D_i^a=\|P_i x_i^a\|^2/n,\quad d_i^a=P_i x_i^a/\sqrt{nD_i^a},\quad
 Z_i^a=P_i(V_i^a-M^0_{ij}X_j^a)/\sqrt{D_j^a},\qquad
 A_i^a=E_i^\top(V_i^a-M^0_{ij}X_j^a).
\]
Write $s_{ia}=(d_i^a)^\top Z_i^a$ and
$c_{ia}=(d_i^{3-a})^\top Z_i^a$. Here these projections are in
ordinary units, without dividing by $\sqrt n$. Define
$s_a^\pm=(s_{1a}\pm s_{2a})/\sqrt2$. On $A_i^a=0$,
\begin{equation}\label{eq:enddiff}
 s_a^-=\frac{D_a^0}{\sqrt{D_1^aD_2^a}},\qquad
 D_a^0=\frac{T\mathbf1^\top(x_1^a-x_2^a)
 -(x_1^a)^\top(M^0_{12}-(M^0_{21})^\top)x_2^a}{\sqrt{2n}} .
\end{equation}
Use $g_\lambda(x)=\lambda^{-1/2}e^{-x^2/(2\lambda)}$ and
$\lambda=1-r$. In the weight of Section~\ref{sec:linear}, use the
score density on the bulk $P_i$ with its ordinary Euclidean volume
and multiply the weight by $g_\lambda(s_a^-)$. Require the same cuts
as before, enlarging the finite projection spaces to include the
exposed rows and columns. The inverse density times this new factor
has no singular dependence on $r$. Indeed the bulk self projections
have eigenvalues $1+r,\lambda$ in the sum and difference coordinates,
so the negative-mode density cancels exactly. The other coordinates
in the log density are unchanged up to $o(n)$ on the cuts. Since
$s_{ia}/\sqrt n\to\zeta$, the same maximum weight and the same
single-copy cost \eqref{eq:lincost1} apply, with this factor included.

In \eqref{eq:linpair} the new site integrals include
$\prod_{i,a}\delta_0(A_i^a)$, the bulk density ratio and the new
factors. For the first moment use just one copy and ratio one.
Here $\delta_0$ means integration at zero of the density in these
linear coordinates. This is the ordinary area formula, since the
orthogonal splitting into bulk and axes has Jacobian one. Equivalently
one can first integrate the active pins and then disintegrate the
inactive scores. On any union of two supports, $E_i$ has squared
operator norm $o_p(1)$ as $p\downarrow0$ for fixed $d$, by the
uniform tail bound. Hence the inactive coordinates span the axes and
the active pins have nonsingular covariance for $r<1, |t|<1$.
Here and below $o_p(1)$ in the small-$p$ argument means a deterministic
bound tending to zero as $p\downarrow0$.

For the determinant lower comparison expose on both sides all rows
and columns on the axes and the two input directions in both copies.
The remaining Gaussian block in either matrix of either copy is fresh,
irrespective of the correlations. The tangent compression on the input
side is as before. On the output side the tangent is perpendicular to
the constant on its support. Restriction outside the support and the
same good Gram condition leave only the own strategy to check.
Its cosine with the supported constant is bounded below by a positive
constant by the box law. Thus both tangent covariances are bounded
below and lose only bounded rank. The same determinant domination
holds uniformly. We justify deletion of the exceptional sets in the
central integrals below.

\subsection{Distant overlaps}
The near-identical support estimate uses only the maximum weight and
the bounded normalized first moment proved below. For the remaining
distant pairs integrate the inactive scores after the single-copy
cost bound as in Section~\ref{sec:linear}. This leaves the actual
active-pin density, since the axis deltas were retained. The dual
bound on the cost of the pins is unchanged. We can spend a small fixed fraction $\vartheta$ of this quadratic cost on an additional bound.
The standardized self differences \eqref{eq:enddiff} are linear forms of the centered active pins
with variance $\lambda$ each. Consequently the extra bound contributes the factor
$\exp(-c_\vartheta\sum_a (D_a^0)^2/\lambda)$ on the strategy cuts. The loss is at most $\vartheta$ times the
joint pin cost, that is $O(\vartheta pT^2)$ per $n$. Near $r=1$ the distant deficit is
$\tfrac12(\alpha_1+\alpha_2)R_p(r)\ge c u_0pL$, by $\alpha_1+\alpha_2\ge cu_0$ and $R_p(1)=p(L+\tfrac12\log L)$.
The loss is therefore permissible once $\vartheta\le cu_0/8$; $\vartheta$ is fixed before $p$.

Here is a determinant estimate for the active density which loses
only $\lambda^{-1}$, absorbed by those two Gaussian factors.
Let $\mathcal C_0$ be the active covariance at $r=0$ given the
exposed axes and let $h_i=\sin\angle(d_i^1,d_i^2)$.
Then, on $\alpha_1+\alpha_2\le2-\eta$,
\begin{equation}\label{eq:enddetpin}
 (\det\mathcal C)^{-1/2}\le
 \lambda^{-1} C_{p,d,\eta}(h_1h_2)^{-C}
 e^{C_d k}\prod_i h_i^{-\alpha_j k}.
\end{equation}
Indeed $\mathcal C_0$ has the angle determinant bound from before,
since projection off the axes is bounded below on the union of the
supports. To see this for both copies at once write the variance as
the squared norm of the linear combination of the two output test
vectors in the tensor product with their copy and input vectors.
Projection acts on the row factor on the union, hence lowers the
norm by at most a constant factor. Also $\mathcal C\succeq
\lambda\mathcal C_0$ and the difference has bounded rank.

We check that at most two eigenvalues relative to $\mathcal C_0$
can require this last lower bound. Work with test vectors
$l_{ia}\in P_i\mathbb R^{I_i^a}$, absorbing the projected input
lengths in their definitions. These transformations have bounded
condition numbers. It suffices to set $r=1,t=\sigma=\pm1$ by
convexity of the covariance in each parameter, provided the same
codimension-two restriction works in both signs. The variance then
equals the squared Frobenius norm of
\[
 \sum_{a=1,2}\sigma^{a-1}
 (l_{1a}\otimes d_2^a+d_1^a\otimes l_{2a}).
\]
Suppose $\alpha_1\le1-\eta/2$, interchanging sides otherwise, and
restrict $l_{1a}\perp d_1^a$. If the norm displayed is $b$, projection
off both $d_1^a$ shows that each $l_{1a}$ is within $C b/h_2$ of
their span. The distance of $d_1^{3-a}$ to
$P_1\mathbb R^{I_1^a}$ is at least $c\sqrt\eta$ by projection
on the union and the box law. Hence in that span approximation the
opposite coefficient is $O_\eta(b/h_2)$. Orthogonality bounds the
own coefficient likewise. Subtract the terms just estimated and
use the Gram matrix of the two $d_1^a$ to get
$\|l_{2a}\|\le C_\eta b/(h_1 h_2)$. This proves the claim by
min--max since $\mathcal C_0$ has bounded norm. Only boundedly many
generalized eigenvalues differ from one. This proves
\eqref{eq:enddetpin} away from zero angles, a null set of inputs.

In the radial integration of the four active strategies the two
factors $\lambda^{-1/2}\exp(-c_\vartheta (D_a^0)^2/\lambda)$ cost at most a
constant depending on $p,d$ per copy in addition to $e^{C_d k}$.
Indeed at fixed second strategy and first direction, $D_a^0$ is
affine in the first radius, with slope at least $cT\sqrt p$ wherever
the cuts are possible. The leading term follows from the cosine with
the constant. The contribution of the exposed matrices to the slope
is $O_d(p)+o(1)$, since each strategy has projection on their row and
column spaces of norm at most $\sqrt{nq}+O(\log n)$. Bound the radial
density by its supremum using the same box and sphere bounds as before.
The angle integral absorbs the extra fixed powers in
\eqref{eq:enddetpin} since $\eta k\to\infty$ for fixed $p$.
This completes the distant estimate.

\subsection{A bound at small overlaps}
Use the $K,K_0$ of Section~\ref{sec:linear} with $u=u^*$, now the
covariances of $w=(s,c)$ in the unscaled projection notation above.
Put $\sigma=\operatorname{sgn}t$, taking $+1$ at zero,
$\mu=1-r|t|$, and $c_a^\pm=(c_{1a}\pm\sigma c_{2,3-a})/\sqrt2$.
In these coordinates the diagonal entries of $K$ are
$1+r,\lambda,1+r|t|,\mu$ on the respective two-dimensional groups
$s^+,s^-,c^+,c^-$. Let $J$ divide $s^-$ by $\sqrt\lambda$ and $c^-$
by $\sqrt\mu$, leaving the rest unchanged. Then $JKJ$ and its inverse are bounded uniformly in $0\le r<1$, $|t|<1$ and $\|u\|\le u_0$, for an
absolute $u_0>0$. Indeed the covariance formulas of Section~\ref{sec:paircorr} give, for unit
directions and \emph{all} overlaps,
\[
 \operatorname{Var}s_{ia}=\operatorname{Var}c_{ia}=1,\qquad
 \operatorname{Cov}(s_{1a},s_{2a})=r,\qquad
 \operatorname{Cov}(c_{1a},c_{2,3-a})=rt,
\]
since these entries involve each direction only through its inner product with itself. Hence
$\operatorname{Var}s_a^-=\lambda$ and $\operatorname{Var}c_a^-=\mu$ identically in $u$. Thus all
diagonal entries of $JKJ$ lie in $[1,2]$, and all entries are bounded by $2$ on the whole box
$[-1,1]^2$ of overlaps, by Cauchy--Schwarz. Each entry is of the form $\alpha+\beta u_1+\gamma u_2+\delta u_1u_2$
with coefficients depending on $r,t$. Evaluating at the four corners shows that each coefficient is
at most $2$ in modulus. Hence every entry of $JKJ(u)-JKJ(0)$ is at most $6\|u\|_\infty$, uniformly in $r,t$.
At zero overlap $JKJ$ is diagonal with entries $1+r,1,1+r|t|,1$ on the groups $s^+,s^-,c^+,c^-$, so
$\lambda_{\min}(JKJ)\ge1-48\|u\|_\infty\ge\tfrac12$ for $\|u\|_\infty\le u_0=1/96$. The usual even and odd
block bounds hold for $JKJ$ with absolute constants.

After multiplying by the two $g_\lambda$, the finite-dimensional
correction to the bulk reference ratio is exactly
\begin{equation}\label{eq:endkernel}
 \frac{1+r}{\lambda\mu}
 \sqrt{\frac{\det K_0}{\det(JKJ)}}
 \exp\left\{\frac12\left[
 w^\top K_0^{-1}w-\|s\|^2+\frac{\|s^+\|^2}{1+r}
                   -w^\top K^{-1}w\right]\right\}.
\end{equation}
Use the dual test $g=(s^+/(1+r),0,c/2)$ in the order $s^+,s^-,c$.
The previous upper bound on the exponent remains valid and there is
the additional negative term $-\tfrac12\|J(w-Kg)\|_{(JKJ)^{-1}}^2$,
where $\|v\|_B^2=v^\top Bv$. At zero overlap the scaled residual in
the two minus groups equals $s^-/\sqrt\lambda$ and
$(1-\mu/2)c^-/\sqrt\mu$. Its change has norm at most
$C\|u\|(\|s\|+\|c\|)$ by the scaled block bounds. Thus the analogue
of \eqref{eq:lincentral} for the ratio times both new weights holds
with an extra factor
\begin{equation}\label{eq:endgauss}
 C_{p,d}\lambda^{-1}\mu^{-1}
 \exp\{-c\|D^0\|^2/\lambda-c\|c^-\|^2/\mu\}.
\end{equation}
Indeed take a sufficiently small absolute fraction of the residual
bound, absorbing its errors as before. The reference replacement
\eqref{eq:lincentral} now uses only projections and length
rescalings, since the exposed axes have been removed exactly.

We detail the integration with the deltas and these factors. We use the following elementary
density estimate.

\begin{lemma}\label{lem:enddensityobs}
Let $Y_1,\dots,Y_N$ be independent real variables. Assume each $Y_l$ has a density of total variation
at most $V_0$ which is at least $b_0$ on some interval of length $\ell_0$. Let $b_l$ be real numbers, and
let $\rho>0$. Suppose at least $c_0N$ indices satisfy $c_0\rho N^{-1/2}\le|b_l|\le C_0\rho N^{-1/2}$. Then
$|\mathbb E\exp(i\sum_lb_lY_l)|\le\Psi_N(\rho)$, where for constants $c,\varepsilon>0$ depending only on
$V_0,b_0,\ell_0,c_0,C_0$, and with $K=2V_0/c_0$,
\[
 \Psi_N(\rho)=\begin{cases} e^{-c\rho^2},&\rho\le\varepsilon\sqrt N,\\
 e^{-cN},&\varepsilon\sqrt N<\rho\le K\sqrt N,\\
 (K\sqrt N/(2\rho))^{c_0N},&\rho>K\sqrt N.\end{cases}
\]
For every fixed $m$, $\int_{\mathbb R^m}\Psi_N(\|\theta\|)\,d\theta$ is bounded uniformly in $N\ge(m+1)/c_0$.
The same holds for independent pairs $(Y_l,Y_l')$ whose conditional laws, given either coordinate,
satisfy the hypotheses, with $b_l$ the coefficient of a selected coordinate per pair.
\end{lemma}

\begin{proof}
Write $\phi_l(s)=\mathbb E e^{isY_l}$. Integration by parts gives $|\phi_l(s)|\le V_0/|s|$. Writing the law
of $Y_l$ as $b_0\ell_0$ times the uniform law on the interval plus a nonnegative remainder gives
$|\phi_l(s)|\le1-b_0\ell_0(1-|\operatorname{sinc}(s\ell_0/2)|)$, with $\operatorname{sinc}x=\sin x/x$. Since
$1-|\operatorname{sinc}x|\ge x^2/12$ for $|x|\le1$ and $\ge.15$ for $|x|\ge1$, we get
$|\phi_l(s)|\le\exp(-b_0\ell_0^3s^2/48)$ for $|s|\le2/\ell_0$ and $|\phi_l(s)|\le1-.15\,b_0\ell_0$ otherwise.
Bound all other factors by one. If $C_0\rho/\sqrt N\le2/\ell_0$, the $c_0N$ good factors give
$e^{-c\rho^2}$. If $\rho>\varepsilon\sqrt N$ with $\varepsilon=2/(\ell_0C_0)$, each good factor is at most
$\max\{e^{-b_0\ell_0^3c_0^2\varepsilon^2/48},1-.15b_0\ell_0\}<1$, which gives $e^{-cN}$. If
$\rho>K\sqrt N$, each good factor is at most $V_0\sqrt N/(c_0\rho)=K\sqrt N/(2\rho)$. The integral bound
follows from
$\int_{K\sqrt N}^\infty(K\sqrt N/(2\rho))^{c_0N}\rho^{m-1}d\rho=(K\sqrt N)^m2^{-c_0N}/(c_0N-m)$
and $e^{-cN}N^{m/2}\to0$. For pairs, $|\mathbb E e^{i(sY+s'Y')}|\le\sup_{y'}|\mathbb E[e^{isY}\mid Y'=y']|$
and symmetrically, so the selected coordinate may be used.
\end{proof}

Directional form: if rows $a_l\in\mathbb R^m$ satisfy $\|a_l\|\le C_0N^{-1/2}$ on a set $S$ of at most $N$ indices and
$\sum_{l\in S}a_la_l^\top\succeq\gamma_0I$, then for every unit $\theta$ at least
$\gamma_0N/(2C_0^2)$ indices of $S$ have $|\theta^\top a_l|\ge(\gamma_0/2N)^{1/2}$. Hence the lemma
applies to $\sum_la_lY_l$ in every direction. Thus a Gram lower bound, after discarding coefficient rows
longer than $C_0N^{-1/2}$, gives the hypothesis.

Given strategies and labels, use the tilt $\mathcal P_t$ as before.
For the linear score forms $(A,c^-)$, even $(A,c)$, the density
observation applies. Indeed on the inactive coordinates the axis
Gram stays bounded below. The other direction on each score array is
$P_i x_i^{3-a}/\sqrt n$ up to bounded scalings. Its mass removed by
the active set is small because $\alpha_i$ is small and the projection
of the input onto the axes is small. Its original squared norm is
near one. Trimming large axis rows preserves the Gram bound by
the tail estimates and the bounded strategy coordinates at fixed
$p$. The tilted score variables on their free intervals satisfy the
density hypotheses at fixed $p$. Hence integration of the deltas and
the two cross Gaussian factors costs a bounded constant.

To keep the exponential margin in \eqref{eq:linintegrable}, partition
the sites into a fixed large number $m$ of blocks, each retaining
a fixed positive fraction of the trimmed Gram lower bound. Such a
partition exists by independent coloring and concentration of the
bounded Gram entries. For the vector of the scaled $H,B^*$ terms
in the quadratic exponent, some sum omitting one block has norm at
least $(1-1/m)$ times the full norm, by averaging. Sum the bounds
over omissions. On the omitted block use the bounded density just
proved. For the remaining blocks apply the subgaussian estimates
of Section~\ref{sec:linear} to the \emph{centered} forms. More
precisely, decompose the vector as a sum of centered block vectors
plus its deterministic mean, and keep that full mean in the
averaging argument by distributing it equally. The inflation
$(1-1/m)^{-2}$ is absorbed by the strict slack between
$.30(6/5)$ and $.38$. Thus \eqref{eq:linintegrable} persists
with the two self Gaussian factors in \eqref{eq:endgauss}.

For \eqref{eq:linbennett}, after the Bennett tilt condition on all
labels and the second side strategies. On the strategy cuts, for
each copy $D_a^0$ has at least $c_p n$ active first-side coefficients
of magnitude between $c_p/\sqrt n$ and $C_p/\sqrt n$. Indeed
$\|(M^0_{12}-(M^0_{21})^\top)x_2^a\|\le C_d\sqrt{np}+O(\log n)$,
so fewer than $k/2$ coefficients can have the matrix part exceeding
$T/2$ before the division by $\sqrt{2n}$, for $p$ small. The tilted
conditional box distributions satisfy the same density hypotheses.
Integrating the self factors therefore costs a bounded constant even
under the tilt. The label probability estimate is unchanged.
This proves an exponential margin for the same eight central
products, uniformly in $r,t$ along the sequence. Both scaled minus
groups $s^-/\sqrt\lambda,c^-/\sqrt\mu$ enjoy an exponential margin
in their squared norms as well, by retaining half the damping.

\subsection{A mixed local limit for the site law}
Here we prove the convergence needed even when $\lambda$ or $\mu$ goes to zero arbitrarily fast. The
site law depends on $r$ only through the revealed data, so it suffices to prove a local limit theorem
whose constants depend only on $p$, the design, $\varepsilon_0$ and bounds on the revealed data. Write
\[
 \begin{gathered}
 \widetilde c_{ia}=\sqrt{D_i^{3-a}D_j^a}\,c_{ia}
 =\frac{(P_ix_i^{3-a})^\top P_i(V_i^a-M^0_{ij}X_j^a)}{\sqrt n},\\
 W_n=(A^1,D^0_1,A^2,D^0_2,\widetilde c)\in\mathbb R^{14},\qquad
 G_n'=\sqrt n(U^*,B^*)\in\mathbb R^4 .
 \end{gathered}
\]
The two denominators forming each $c_a^-$ are \emph{identical}, and so are those forming each $s_a^-$:
$c_a^-=\widetilde c_a^-/\sqrt{D_1^{3-a}D_2^a}$, and $s_a^-=D^0_a/\sqrt{D_1^aD_2^a}$ on $A=0$. This is
important for replacing them by their limits in a narrow Gaussian factor. Let $\mathbb E_2^{\mathcal R}$ be
the independent site law of two copies conditioned on the four support sizes, before inserting any
Gaussian ratios. Restrict it, without renormalizing, to the event $\mathcal R_n$ that
$\max_i\alpha_i\le\alpha_0$ and that the second-side strategies of both copies satisfy the projection
cuts. Here $\alpha_0$ is a small fixed number, as ensured on the central region by
\eqref{eq:linlabel}. The event $\mathcal R_n$ depends only on labels and second-side strategies, and its
probability tends to one even after the polynomial cost of the size conditioning. Expanding $D^0$ about
$\bar x$, its deterministic term is
\[
 m_n=\frac{\bar x_1^\top(T\mathbf1-\bar y_1)-\bar x_2^\top(T\mathbf1-\bar y_2)}{\sqrt{2n}} .
\]
It is tight: with $\bar x_i=\sqrt q\,U_i$ and $\bar y_i=\sqrt q(z_i+\kappa D_{w,j}V_i-\eta_iU_i/\sqrt n)$,
it equals $T\sqrt{q n/2}\,(\langle U_1,\mathbf1\rangle-\langle U_2,\mathbf1\rangle)$ plus
$q/\sqrt2$ times $\sqrt n(\langle U_2,z_2\rangle-\langle U_1,z_1\rangle)+\eta_1-\eta_2$. The latter vanishes at
$r=1$ and is tight in general.

\begin{lemma}\label{lem:endlocal}
Fix $p$ and the design. Take any subsequence of typical revealed data on which $m_n\to m$ and the
covariance matrices below converge. Along it:
\begin{enumerate}
\item[(i)] Under $\mathbb E_2^{\mathcal R}$, $(W_n,G_n')$ converges in law to $(\mathcal W^1,\mathcal W^2,G)$. The three
components are independent, $\mathcal W^a\sim N((0,m),\Sigma_W)$ with $\Sigma_W$ nonsingular, and
$G=(G_U,G_B,G_c)$ is a centered nonsingular Gaussian vector in $\mathbb R^8$.
\item[(ii)] For every $\xi\in\mathbb R^4$ the complex measure
$\mathbb E_2^{\mathcal R}[e^{i\xi^\top G_n'};W_n\in\cdot\,]$ has a continuous density $\rho_n(\cdot\,;\xi)$ with
$|\rho_n(\cdot\,;\xi)|\le\rho_n(\cdot\,;0)\le C$. Moreover $\sup_w|\rho_n(w;\xi)-\rho(w;\xi)|\to0$, where
$\rho(\cdot\,;\xi)$ is the density of
$\mathbb E[e^{i\xi^\top(G_U,G_B)};(\mathcal W^1,\mathcal W^2,G_c)\in\cdot\,]$.
\item[(iii)] The same holds for one copy and $(A,D^0)$ alone.
\item[(iv)] Let $\varkappa_n\ge0$ be functions of the coordinates of $W_n$ other than $A$, with
$\sup_n\int\varkappa_n<\infty$ and $\sup_n\int_{\|v\|>K}\varkappa_n\to0$ as $K\to\infty$. Let $\Phi$ be bounded and
continuous. Then the integral at $A=0$ of $\varkappa_n\,\Phi(\cdot,G_n')$ under $\mathbb E_2^{\mathcal R}$ differs from
its Gaussian counterpart by $o(1)$.
\end{enumerate}
The constant $C$ and all rates depend on $p$, the design, $\varepsilon_0$ and the bounds on the revealed
data, but not on $r$, $t$, $\lambda$ or $\mu$.
\end{lemma}

\begin{proof}
\emph{Affine structure.} Fix all site variables except the first-side strategies $x_1^a$ of one copy.
Then every coordinate of $(W_n,G_n')$ is an affine function of $x_1^a$:
\begin{itemize}
\item $D^0_a$ by \eqref{eq:enddiff};
\item $A_2^a$ and $\widetilde c_{2b}$ through $M^0_{21}X_1^a$;
\item $\widetilde c_{1,3-a}$ through the direction $P_1x_1^a$;
\item $U_1^*$.
\end{itemize}
The other coordinates do not involve $x_1^a$. Fix all strategies, all labels and the scores of one
copy. Then every coordinate is affine in the inactive scores of the other copy.

\emph{Coefficients.} On an active site $l$ of copy $a$ on side one, $x_{1l}^a$ is a fixed positive
multiple, between $c_p$ and $C_p$, of the free strategy variable. That variable has a density of bounded
variation, bounded below on an interval, also under the bounded tilts used above. The coefficient of
$x_{1l}^a$ in $D^0_a$ is $\gamma_l=(T-(Nx_2^a)_l)/\sqrt{2n}$, with $N=M^0_{12}-(M^0_{21})^\top$. On
$\mathcal R_n$ we have $\|Nx_2^a\|\le C_*\sqrt{nq}+O(\log n)$. Hence at most $8C_*^2qn/T^2<k/4$ active
sites have $|(Nx_2^a)_l|>T/2$ once $T^2>32C_*^2$ and $n$ is large. At least $3k/4$ active sites therefore
have $\gamma_l\in[T/(2\sqrt{2n}),\,3T/(2\sqrt{2n})]$.

The coefficient vectors of $x_1^a$ in the other coordinates are
\[
 E_2^\top M^0_{21},\qquad
 P_1(V_1^{3-a}-M^0_{12}X_2^{3-a})/\sqrt n,\qquad
 (M^0_{21})^\top P_2x_2^{3-b}/\sqrt n,\qquad
 X_1^{3-a}/\sqrt n .
\]
Each has Euclidean norm at most $C_p$, by bounded site variables and bounded revealed norms.

For the scores, the coefficient vectors of $(A_i^a,\widetilde c_{ia})$ on the inactive sites of copy $a$
are $U_i/\sqrt n$, $V_i/\sqrt n$ and $P_ix_i^{3-a}/\sqrt n$. After removing rows longer than
$C_p/\sqrt n$, their Gram matrix is at least $c_pI_3$ on $\mathcal R_n$:
\begin{itemize}
\item the axis Gram on the inactive sites is $I-o_p(1)$, by the bound on the axis mass of any union of
two supports;
\item $x_i^{3-a}$ keeps squared mass at least $c(1-\alpha_0)n$ on the sites inactive in copy $a$, by the
box law;
\item its empirical products with the axes are $o_p(1)$, by the same axis-mass bound.
\end{itemize}
Given the other copy, the phase $\xi_B^\top\sqrt nB^*$ adds the coefficient vector
$\xi_{B,i}V_i^{3-a}/\sqrt n$, of norm at most $C_p\|\xi\|$.

\emph{Domination.} Let $\theta=(\theta_A,\theta_D,\theta_c)$ and
$\chi_n(\theta;\xi)=\mathbb E_2^{\mathcal R}\exp\{i\theta^\top W_n+i\xi^\top G_n'\}$. Put $s=\|\theta_A\|+\|\theta_c\|+\|\xi\|$.

First suppose $\|\theta_D\|\ge K_0(1+s)$, and let $a$ be the copy with the larger $|\theta_{D,a}|$.
Condition on everything except $x_1^a$. The size event and $\mathcal R_n$ are then fixed. The phase has
coefficient $\theta_{D,a}\gamma_l+\pi_l$ on the active sites, with $\|\pi\|\le C_ps$. At most $k/4$ sites
have $|\pi_l|>4C_ps/\sqrt{pn}$. On the remaining good sites, at least $k/2$ in number, the coefficient
lies between $c_p'|\theta_D|/\sqrt n$ and $C_p'|\theta_D|/\sqrt n$, for $K_0$ large. Lemma~\ref{lem:enddensityobs}
then gives $|\chi_n|\le\Psi_{k/2}(c\|\theta_D\|)$.

Next suppose $\|\theta_D\|<K_0(1+s)$ and $\|\theta_A\|+\|\theta_c\|\ge K_1(1+\|\xi\|)$. Then
$\|\theta\|\le C(\|\theta_A\|+\|\theta_c\|)$. Choose the group $(i,a)$ whose three frequencies have the
largest norm, and condition on everything except the inactive scores of that group. The same
discarding argument and the Gram bound give $|\chi_n|\le\Psi_{c_pn}(c\|\theta\|)$.

In the remaining region $\|\theta\|\le K_2(1+\|\xi\|)$ we use $|\chi_n|\le1$. Altogether
\[
 |\chi_n(\theta;\xi)|\le\mathbf1\{\|\theta\|\le K_2(1+\|\xi\|)\}+\Psi_{c_pn}(c\|\theta\|),
\]
which is integrable over $\mathbb R^{14}$ uniformly in $n$, by Lemma~\ref{lem:enddensityobs}.

\emph{Pointwise limits.} By exact centering $\mathbb EX=\mathbb EV=0$ site by site. Before the size
conditioning, the vector of $W_n-(0,m_n,0,m_n,0)$, $G_n'$ and the centered size sums divided by
$\sqrt n$ is a sum over sites of independent bounded vectors, up to two kinds of $o_{\Pr}(1)$ terms:
\begin{itemize}
\item the bilinear centered part of $D^0$, which is $O(\log^2n/\sqrt n)$ by finite rank and the
projections;
\item the projection corrections in $\widetilde c$, which equal $\sqrt nH+o_{\Pr}(1)$.
\end{itemize}
Cross-copy products are sums over sites of products of independent centered copies. Lindeberg's
theorem gives a Gaussian limit along the subsequence. Cross products are uncorrelated with all
single-copy sums, so the limit factorizes as stated.

For the size conditioning, invert in the four lattice frequencies $\omega$ and rescale
$\omega=\omega'/\sqrt n$. Comparing label vectors that differ in one coordinate, and using
$1-\cos(a+b)\ge(1-\cos a)/2-b^2$, bounds each squared site modulus by
$1-c_p\sum\sin^2(\omega/2)+C\|\theta\|^2/n$. This dominates the integrand by
$C_\theta e^{-c\|\omega'\|^2}$, and dominated convergence gives
$\chi_n(\theta;\xi)\to\chi(\theta;\xi)$ for each $(\theta,\xi)$. The restriction to $\mathcal R_n$ costs $o(1)$.

\emph{Nonsingularity.} The site covariance of $(X,V)$ is uniformly positive at fixed $p$ and design:
given an active label $X$ varies with $V$ fixed, and given an inactive label $V$ varies with $X$ fixed.
Hence the covariance of the cross products, a Kronecker square, is nonsingular. For $\mathcal W^a$,
condition on the labels, which determine the size variables. For a nonzero $\nu=(\nu_A,\nu_D)$,
$\operatorname{Var}(\nu^\top\mathcal W^a)\ge\mathbb E\operatorname{Var}(\nu^\top\mathcal W^a\mid\text{labels})$, and the scores and the
strategies are conditionally independent. If $\nu_A\ne0$ the inactive scores give positive
variance. If $\nu_A=0$ the within-label variance of the active strategies gives
$\operatorname{Var}(D^0)\ge cT^2\operatorname{Var}(x\mid J=1,z,w)>0$, by the coefficient count above with $\bar x_2$ in place of $x_2$.

\emph{Inversion.} By Fourier inversion,
$\rho_n(w;\xi)=(2\pi)^{-14}\int e^{-i\theta^\top w}\chi_n(\theta;\xi)\,d\theta$. The domination gives
continuity, the uniform bound and, by dominated convergence, uniform convergence in $w$. As measures,
$|\mathbb E[e^{i\xi^\top G'};W\in dw]|\le\Pr\{W\in dw\}$, which gives $|\rho_n(\cdot\,;\xi)|\le\rho_n(\cdot\,;0)$.

\emph{Marks.} For (iv), first use the tails of $\varkappa_n$ to restrict to a compact set of $v$. On
$[-K,K]^{6}\times[-K,K]^4$, approximate $\Phi$ uniformly by finite sums $\sum_j\psi_j(v)\phi_j(g)$ with smooth
compactly supported $\phi_j$. For each term, write $\phi_j$ through its integrable Fourier transform and
use (ii) at $A=0$ with bounded convergence in $\xi$. The region $\|g\|>K$ is controlled by comparing
the unmarked density, which converges uniformly, with the density marked by a smooth cutoff of
$\{\|g\|\le K\}$. Their difference is the Gaussian mass of $\{\|g\|>K\}$ up to $o(1)$.
\end{proof}

\begin{lemma}\label{lem:enddelete}
Let $\varkappa_n\ge0$ be functions of $(D^0,\widetilde c^-)$ with $\sup_n\int\varkappa_n<\infty$. Let $S$ be any
of the cut statistics or Gram conditions of Section~\ref{sec:linear}, with the enlarged projection
spaces, and let $\bar S$ be its limiting value. The tolerance $\tau_n$ satisfies $n\tau_n^2\ge n^{1/2}$,
and the projection cuts are at level $C\log n$. Then the integral at $A=0$ of
$\varkappa_n\mathbf1\{|S-\bar S|>\tau_n\}$ under $\mathbb E_2^{\mathcal R}$ is at most $C_pn^2e^{-c_p\min(n\tau_n^2,\log^2n)}$.
Moreover the determinant exceptions satisfy
$1-\mathbb E_{\rm reg}(\mathcal D_1\mathcal D_2)\le e^{-c_pn}$ on the good Gram sets. The same holds for one copy.
\end{lemma}

\begin{proof}
A smooth function of finitely many statistics deviates only if one of them deviates by a fixed
multiple. So it suffices to treat normalized site sums $n^{-1}\sum_l\psi_l$ with $|\psi_l|\le B_p$, where
$\psi_l$ depends on the variables of site $l$ in both copies, and finite-dimensional projections
$n^{-1/2}\sum_le_l\psi_l$ with $\sum_le_l^2\le Cn$. The ratio, log-density and self cuts reduce to these.
For example, the standardized self and length cuts follow from cuts on
$\langle X_i,V_i^{\rm score}\rangle$ and $\langle X_i,X_i\rangle$. Let $\mathcal G_1$ be generated by all
labels and strategies, and $\mathcal G_2$ by all labels and the second-side strategies. Write
\[
 S-\bar S=(S-\mathbb E[S\mid\mathcal G_1])
 +(\mathbb E[S\mid\mathcal G_1]-\mathbb E[S\mid\mathcal G_2])
 +(\mathbb E[S\mid\mathcal G_2]-\bar S).
\]

\emph{Stage one: scores.} Given $\mathcal G_1$, choose a $\mathcal G_1$-measurable partition of the inactive
score sites into two halves, each satisfying the Gram condition of Lemma~\ref{lem:endlocal} with halved
constants. A random partition does so with probability $1-e^{-cn}$, so one exists. If
$|S-\mathbb E[S\mid\mathcal G_1]|>\tau_n/3$, one half deviates by $\tau_n/6$. Its conditional probability is at
most $e^{-c_pn\tau_n^2}$ by bounded-summand concentration, or $e^{-c\log^2n}$ for a projection. Given
$\mathcal G_1$ and the scores of that half, $(A,\widetilde c^-)$ is a fixed vector plus an affine function of
the other half. Its density is bounded by the domination in Lemma~\ref{lem:endlocal}, because the
characteristic function of $(A,\widetilde c^-)$ is that of $(A,\widetilde c)$ at an embedded frequency. Thus
the stage-one contribution is at most $C_pe^{-c_p n\tau_n^2}\int\varkappa_n(D^0,c)\,dc$. The bound is then
integrated over $D^0$ in stage two.

\emph{Stage two: first-side strategies.} The statistic $\mathbb E[S\mid\mathcal G_1]$ is a site sum of the
same type in the strategies, possibly with products across copies. Given $\mathcal G_2$, split the
first-side sites into two halves, each containing at least $k/8$ good $D^0$-coefficients in each copy.
This is possible because the labels are $\mathcal G_2$-measurable. Argue as in stage one, using the
bounded density of $D^0$ from the other half together with the bounded conditional density of
$(A,\widetilde c^-)$ given all strategies.

\emph{Stage three: labels and second side.} Given $\mathcal G_2$, the vector $(A,D^0,\widetilde c^-)$ has density
at most $C$, by the domination. The deviation of a $\mathcal G_2$-statistic has probability at most
$e^{-c_pn\tau_n^2}$ under the unconditioned site law, hence at most $C_pn^2e^{-c_pn\tau_n^2}$ under the size
conditioning. Fixed fractions of the tolerance are used at each stage.

The determinant exceptions: on the good Gram sets each block determinant falls below its cap with
probability at most $e^{-c_pn}$, by the fresh-block regression above, which does not use $r$. The
factors $\mathcal D$ lie in $[0,1]$.
\end{proof}

Since the remaining factors of the integrand are bounded on bounded scaled overlaps and bounded
scaled minus groups, Lemma~\ref{lem:enddelete} shows that the omitted cuts and determinant exceptions
cost $o(1)$ there.

In particular the normalized first moment tends to $\sqrt{2\pi}f_0(0)>0$. Here $f_0$ is the density of
$N((0,m),\Sigma_W)$ and $f_0(0)$ is its value at $(A,D^0)=(0,0)$; it is bounded below in terms of $|m|$
and $\Sigma_W$. Indeed, let $\varepsilon_n\to0$ be the tolerance of the length cuts, so that
$|D_1D_2-1|\le\varepsilon_n$ there. On the cuts,
\[
 \lambda^{-1/2}e^{-(D^0)^2/(2\lambda(1+\varepsilon_n))}\ \ge\ g_\lambda(s^-)\ \ge\
 \lambda^{-1/2}e^{-(D^0)^2/(2\lambda(1-\varepsilon_n))}.
\]
Both bounds are kernels in $D^0$ alone with integral $\sqrt{2\pi(1\pm\varepsilon_n)}$, uniformly in
$0<\lambda\le1$. Apply Lemma~\ref{lem:enddelete} to remove the cuts, and Lemma~\ref{lem:endlocal}(iii) at $A=0$.
The difference between $\int g\,f_n$ and $\int g\,f_0$ is at most $\sqrt{2\pi(1+\varepsilon_n)}\sup|f_n-f_0|\to0$.
Moreover $\int\lambda^{-1/2}e^{-d^2/(2\lambda(1\pm\varepsilon_n))}f_0(0,d)\,dd\to\sqrt{2\pi}f_0(0)$ as
$\lambda\to0$, by continuity. Without any preliminary score or first-side cuts, one inserts the damping
in the raw coordinates $D^0$, $\widetilde c^-$ first. The two common length factors in each difference
are bounded above and below by fixed constants on $\mathcal R_n$, by projection on the support union. So
the same deletion and tail estimates apply. The same sandwich applies in the two-copy limit to the two
narrow self factors and, when $|t_n|\to1$, to the two narrow cross factors, with the common length
factors $D_1^aD_2^a$ and $D_1^{3-a}D_2^a$.

\subsection{Taking the two-copy limit}
Normalize the pair moment by the square of the first moment.
Consider any sequence $|t_n|<1$ tending to $t\in[-1,1]$, with
fixed sign along a further subsequence. We give details at both
ends of this interval. Write $C_t$ for the covariance of the
four cross coordinates at $u=0,r=1$, pairing
$c_{1a},c_{2,3-a}$ with correlation $t$. For $|t|<1$ the limiting
normalized kernel has the form
\begin{equation}\label{eq:endlimit}
 \frac1{\sqrt{\det C_t}}\,
 \mathbb E\exp\left\{\frac12 Q_t(G)
 -\frac12\|G_c-L_t G_U\|_{C_t^{-1}}^2\right\}.
\end{equation}
Here $Q_t$ is a quadratic form and $L_t$ a linear map with coefficients
polynomial in $t$. We specify them by the following Taylor rules,
which also verify the limit.

In \eqref{eq:endkernel} complete the square using now
$g=(s^+/(1+r),0,0)$ only. The exponent becomes
\[
 \frac12\left[
 w^\top K_0^{-1}w-\|s\|^2+g^\top(K-K|_{u=0})g
 -\|J(w-Kg)\|_{(JKJ)^{-1}}^2\right].
\]
For the first three terms in the brackets set $u=G_U/\sqrt n$,
$c=G_c$, $s^+=\sqrt{2n}\,\zeta\mathbf1$, $s^-=0$, $r=1$ and
take the constant term in the expansion in $1/\sqrt n$.
Add twice the limiting bulk reference log ratio,
\[
 2\sum_i\left[t G_{U,j}G_{B,i}
       +t^2(1/2-\mathbb E(V^{\rm score})^2)G_{U,j}^2\right],
\]
to define $Q_t$. This expression follows from expanding the standard
bivariate density ratio, since removing the axes and exposed means
changes the inner products by $O_{p,d}(\log^2 n)$ and the length
rescalings tend to one. The reference covariance at zero overlap
is the identity, and its diagonal blocks and the true diagonal
blocks change by $O(\|u\|^2)$, the other blocks by $O(\|u\|)$.
Hence there are no uncanceled growing terms. The replacements are
valid uniformly on compact rescaled products and scaled minus groups,
using $s^+/\sqrt n\to\sqrt2\,\zeta\mathbf1$ and
$\sqrt n u-\sqrt n U^*=o(1)$ there.

For $L_t G_U$ take the constant term in $(Kg)_c$ by the same rule.
The regular self part of $J(w-Kg)$ tends to zero, and its singular
self part is $D^0/\sqrt\lambda+o(1)$ by the even block bound.
The metric $JKJ$ differs from its diagonal at zero overlap by $o(1)$.
When $|t|<1$, the cross residual thus gives exactly the last
quadratic cost in \eqref{eq:endlimit}. When $|t|=1$, the minus
cross residual in scaled units is
$\widetilde c^-/\sqrt\mu+o(1)$. Indeed the polynomial covariance
between the minus cross and regular self groups vanishes for every
$u$ at $r=1,t=\sigma$ by the zero variance there. It also vanishes
for $u=0$ at all parameters. Its size is therefore
$O(\mu\|u\|)$ since $1-r+1-|t_n|\le2\mu$. This removes any inverse
width loss. The plus cross residual has its ordinary limit with
variance two.

The determinant factor in \eqref{eq:endkernel} is
$(1+o(1))/[\lambda\mu(1+r|t_n|)]$ on these compact sets.
Apply the local limit using $D^0=\sqrt\lambda\,v$ in the two
self coordinates. The integrals over $v$ and the axis densities
cancel the squared first-moment normalization. For $|t|=1$
also substitute $\widetilde c^-=\sqrt\mu\,z^-$ in the two narrow
cross coordinates. The exponential margins above justify sending
all the compact truncations to infinity. In detail the Taylor
approximants on each compact set are continuous functions of the
displayed raw coordinates and $G_n'$, with uniform errors after
the cuts. In the raw site integral outside the cuts the deletion
estimate applies there with a constant depending on the compact
set. The central restriction is automatic on bounded $\sqrt n U^*$
by the length and projection cuts. This proves \eqref{eq:endlimit}
and its endpoint version with the zero-variance coordinates
evaluated at their constraints and the Gaussian integrals in $z^-$
retained.

For clarity these formulas define one analytic kernel. Write
$\Omega$ for the covariance of $G$. In the Gaussian integral make
the substitution
\[
 B_t(v,b,z)=(v,b,L_t v+C_t^{1/2}z).
\]
At $|t|<1$ the Jacobian cancels the determinant prefactor. At
$|t|=1$ the same expression follows from the scaled substitution
just proved, since the constrained component of $L_t v$ is zero.
Thus on the entire interval the integral is
\[
 \frac1{(2\pi)^4\sqrt{\det\Omega}}
 \int_{\mathbb R^8}
 \exp\left\{-\tfrac12\big[
 \|B_t(v,b,z)\|_{\Omega^{-1}}^2-Q_t(B_t(v,b,z))+\|z\|^2
 \big]\right\}\,dv\,db\,dz .
\]
It is finite everywhere by the uniform integral estimates. Hence
the precision inside the brackets is positive definite at every
point. Its determinant is polynomial in $t$. Indeed diagonalize
$C_t$ in the fixed sum and difference basis. The square roots of
$1\pm t$ multiply the corresponding rows and columns, except for
the added identity on $z$. Expansion in the entries of this identity
leaves only principal minors, each with the square roots paired.
The inverse square root of the determinant therefore extends
holomorphically to a neighborhood of the interval.

For each $n$ real continuity up to the endpoints follows from the
same bounded weights and Gaussian rotation as in
Section~\ref{sec:linear}. The sequential limit established for all
interior approximating sequences thus gives convergence on the
closed interval, including its ends. Apply Lemma~\ref{lem:rotation} to the count normalized by its first moment. Along
every typical subsequence with the tight quantities bounded, and
after extraction of their limits, this gives the desired high
probability lower bound. Removing those bounds by tightness proves
it in the auxiliary law. Transfer and the maximum weight prove
Theorem~\ref{th:linendpoint}, using the upper estimate from
Section~\ref{sec:linear}, or the uniform fixed-size mean upper bound
as follows. In the coordinates $bu=rat+\sqrt{1-r^2}\,v$ of
Section~\ref{sec:joint}, the density singularity cancels. The
Jacobian prefactors after removing $k!$ are polynomial in $k,t,v$,
since $b\ge1/\sqrt k$. Reserve an arbitrarily small fixed fraction
of the Gaussian cost, which controls $k(t^2+v^2)/2$, for integration.
Apply the scalar supremum bound of that section to the rest and
then send the reserved fraction to zero. This gives the same upper
rate for every convergent sequence considered here.

\subsection{Uniform comparison including identical payoffs}\label{sec:uniformfine}
\begin{corollary}\label{cor:uniformfine}
Extend $A_p$ of Theorem~\ref{th:sparsefine} to $r=1$ by its displayed formula. For every $\varepsilon>0$ and all sufficiently small fixed $p>0$, with $k=\lfloor pn\rfloor$,
\[
 \sup_{0\le r\le1}
 \Pr\!\left\{\left|n^{-1}\log Z_{n,k}(r)-A_p(r)\right|>\varepsilon p\right\}
 \ \longrightarrow\ 0 .
\]
Also $\limsup_n\sup_{0\le r\le1}|n^{-1}\log\mathbb E Z_{n,k}(r)-A_p(r)|\le\varepsilon p$. In particular $A_p(1)/p=L-\frac12\log L+\frac12\log\pi+o(1)$ as $p\downarrow0$.
\end{corollary}

\begin{proof}
By compactness it suffices to handle every sequence $r_n\to r_0\in[0,1]$. For the upper estimate the fixed-size mean formula of Theorem~\ref{thm:annealed} applies along this sequence. To see the continuity directly, write $a,b$ for the two direction cosines and use the coordinates $bu=rat+\sqrt{1-r^2}\,v$ of that theorem. After this substitution the density singularity cancels and the rate uses the continuous quadratic cost $t^2+v^2+(1-b^2)u^2$. The uniform Gaussian tail bound in $t,v$ and the direction large deviation bound localize the upper estimate on compact sets with $a,b$ away from zero and one. There the integrands on the exponential scale converge uniformly to those at $r_0$, and the polynomial prefactors do not affect the bound. At $r_0=1$ the constraint $bu=at$ allows the same symmetric maximizer used in Theorem~\ref{th:sparsefine}. Thus the same upper estimate holds, with $A_p(r_n)\to A_p(r_0)$ since $D$ is Lipschitz. The probability upper estimate follows by Markov, and the probability lower estimate below also gives the lower estimate for the mean.

Use the design of Theorem~\ref{th:sparsefine} at the \emph{limit} $r_0$, with $M$ fixed large in terms of $\varepsilon$ and $d=L^{-1}$.
The order of choices is as follows:
\begin{enumerate}
\item $M$ from $\varepsilon$;
\item the damping fraction $\vartheta=c_M/8$ of Section~\ref{sec:linendpoint}, and the small-overlap
radius $u_0\le1/96$, which depends only on $M$;
\item $p_0(\varepsilon,M)$;
\item for each fixed $p<p_0$: the design ($d=L^{-1}$, $R=\sqrt L$, $W=Z/a_M$), the channel conjugation of
\eqref{eq:ctbalanced}, the added scalar variance $\varepsilon_0$ and the slack $\delta<\varepsilon p/8$;
\item $n\to\infty$ along $r_n\to r_0$, with $\lambda_n=1-r_n$ arbitrary.
\end{enumerate}
In Section~\ref{sec:linendpoint}, the requirement that $d$ be fixed before $p$ is used only in the
bounds checked below. All other constants there are fixed-design constants.

For $r_0<1$ the proof in Section~\ref{sec:linear} applies on the sequence. Indeed the field law and maps remain fixed, all covariance inverses and the complex neighborhood used in the small-overlap bound are uniform on a compact subinterval of $[0,1)$ containing the tail of the sequence, and the strict transfer margins hold there.
For fixed $\kappa<1$, and without the optional variance of Theorem~\ref{th:ct} (its parameter $\varepsilon$ equal to zero, not the tolerance of the corollary), the transfer of Theorem~\ref{th:ct} applies along such a sequence.
Indeed the covariance $C$ is uniformly positive definite on a compact range of $r$ in $[0,1)$, and all
empirical tail estimates are uniform.
The single-copy rate and the pin estimates change by $o_n(1)$ by continuity at fixed design. All small-$p$ choices in the resulting lower bound are uniform by Theorem~\ref{th:sparsefine}.

For $r_0=1$ use the argument of Section~\ref{sec:linendpoint} with the modified active density and tie. As there, exact identical games can be approximated with vanishing count mismatch probability. We check the bounds affected by varying the design. The fourth moment of the projection map $v=-f/\sigma_f$ satisfies
\[
 \mathbb E v^4=O(R/\varphi(R))=O(\sqrt L/\sqrt p).
\]
Indeed $\mathbb E f^4=O(\varphi(R)/R^5)$ by the same tail integration as for $\sigma_f^2$. The squared axis norm on any union of at most $2k$ coordinates is therefore $o(1)$ in the small-$p$ limit. For the $v$ column the bound before normalization is $\sqrt{2p\,\mathbb E v^4}+o_n(1)$ by Cauchy--Schwarz, and the $u$ column is bounded in field units. The empirical normalization tends to the identity for each fixed $p$.

The revealed matrix norms can also be bounded by an absolute constant with probability tending to one at each fixed design. On the orthogonal complements the observation covariance at a site is identity, the matrix images of unit axes in field units have bounded marginal variances, and Gaussian regression bounds their means in empirical norm by the corresponding field norms. The residual empirical norms are bounded with high probability by Gaussian concentration. On the finite axis block the observed vector in field units is the axial covariance times $\beta$ plus $O_{\Pr}(1)$ for fixed design, as in Section~\ref{sec:linendpoint}. Regression thus gives the cross covariance times $\beta$ plus a tight error. The cross covariance has bounded norm by the marginal variance bounds. Moreover $\|\beta\|/\sqrt n$ is bounded in the limit by an absolute constant, since each mean derivative is bounded by one by Gaussian integration by parts and unit second moments. In particular $|\mathbb E v'|=|\mathbb E z v|\le1$ even though $\mathbb E(v')^2$ can grow with $L$. Tight errors in these field units disappear after division by $\sqrt n$. This argument allows the added scalar variance to be fixed separately for each design.
In particular, on the projection cuts for the second-side strategies,
$\|(M^0_{12}-(M^0_{21})^\top)x_2\|\le C_*\sqrt{nq}+O(\log n)$ with an absolute $C_*$. Indeed:
\begin{itemize}
\item $(I-P_2)x_2=\langle x_2,U_2\rangle U_2+\langle x_2,V_2\rangle V_2$, with
$\langle x_2,U_2\rangle=\sqrt q+O(\log n/\sqrt n)$ and $\langle x_2,V_2\rangle=O(\log n/\sqrt n)$;
\item the images of $U_2,V_2$ under $M_{12}$ and $M_{21}^\top$ have norms at most $C\sqrt n$;
\item $E_1^\top M_{12}x_2$ and $E_1^\top M_{21}^\top x_2$ are inner products of $x_2$ with revealed vectors,
divided by $\sqrt n$. On the enlarged projection cuts these are $O(\log n)$, apart from $\sqrt q$ times
a tight scalar.
\end{itemize}
Since $q\le p$ for small $p$, the coefficient count of Section~\ref{sec:linendpoint}, and the radial slope $cT\sqrt p$ of
$D^0_a$ in the first radius, hold as soon as $T^2>32C_*^2$, a condition on $p$ alone.

These estimates retain the radial slope and the supply of good active coefficients in the two density arguments of Section~\ref{sec:linendpoint}. The active $\sqrt p\,x$ is bounded above and below by positive constants depending only on $M$. Its truncated Gaussian density has bounded variation and a positive lower bound on an interior interval at fixed design, also under the bounded tilts used there. The same is true conditionally in either free coordinate after the paired strategy tilt. Thus the mixed local limit, the determinant comparison and the angular integration remain valid. In the latter integration the loss is $O_M(k[1+\log(1+\Lambda)])$ in the log by Theorem~\ref{th:sparsefine}. Bounds on the small-overlap radius and its exponential margin use only the same bounded active coordinates, the score estimates and fixed-design density constants. In particular the radius may be fixed in terms of $M$ before decreasing $p$.

Finally let $r_0=1$. By the distant estimate in the proof of Theorem~\ref{th:sparsefine} with $C=1/2$,
the distant-overlap exponent before the extra damping is at most
\[
 -Ap\big(\tfrac12L+\tfrac14\log L\big)+O_M\big(p[1+\log(1+L)]\big)+o_n(1)\le-c_MpL ,
\]
for $p<p_0$, with $A\ge c_M'$ and $c_M=c_M'/4$. The damping of Section~\ref{sec:linendpoint} spends the
fraction $\vartheta$ of the joint pin cost $(4-A)BpT^2/2\le pT^2\le2pL$. So it loses at most $2\vartheta pL$
per $n$. With $\vartheta=c_M/8$ the distant exponent stays below $-\tfrac34c_MpL$. The constant
$c_\vartheta$ in the factor $\exp\{-c_\vartheta\sum_a(D^0_a)^2/\lambda\}$ depends only on $M$. The radial
integration of that factor costs a constant depending on $p$ and $M$ per copy, since the slope of
$D^0_a$ is preserved by the bound on $C_*$ above. The angular loss $O_M(k[1+\log(1+\Lambda)])$ is $o(pL)$
per $n$, and all remaining fixed-design polynomial costs disappear in the $n$ limit. Thus the transfer
and rotation proof gives the lower estimate $S_p-3\delta$ at each design. Moreover
$S_p/p=A_p(r_n)/p+o_M(1)+o(1)$ uniformly in $0\le r_n<1$, and $A_p$ is continuous at $1$. Applying the
rate calculation of Theorem~\ref{th:sparsefine} with error less than $\varepsilon p/2$ proves the corollary.
\end{proof}

\section{A direct count on sublinear supports}\label{sec:sparse}

The preceding argument keeps the support fraction fixed as the dimension grows, even when the covariance degenerates. We now let $k/n$ tend to zero and derive a direct count that also permits singular covariance. It uses no field transfer, degree argument or rotation theorem. It retains both support entropy and the cost of mixed-strategy pins.

\begin{theorem}\label{th:sparse}
Let $k\to\infty$, $k=o(n)$, $L=\log(n/k)$, and $k^3 L/n^2\to0$. For every sequence $r_n\in[r_*,1]$ with $r_*>0$, including $r_n=1$ (treated by approximation at the end of the proof),
\[
 \frac{\log Z_{n,k}(r_n)}{k L}-\frac{2r_n}{1+r_n}\ \longrightarrow\ 0
 \quad\text{in probability}.
\]
In particular, at $r_n\to1$ one may take
$k=\lfloor 3n^{2/3}(\log n)^{-1/3}/g(n)\rfloor$
for any $g\to\infty$ with $\log g=o(\log n)$. With high probability the log of the total count is at least
$(1-o(1)) n^{2/3}(\log n)^{2/3}/g(n)$.
\end{theorem}

\begin{proof}
First assume $r=r_n<1$. All constants below are uniform up to $1$ unless indicated. Put $T=\sqrt{2L}$, $\sigma=\sqrt{1-r^2}$. Use the unscaled game and the notation of Section~\ref{sec:quality}. The mean formula in Section~\ref{sec:joint} directly gives the upper bound. Indeed $\log\binom nk=kL+O(k)$ and with $S_k=2^{-k}|\mathbb S^{k-1}|$ we have $S_k^2 k!=e^{O(k)}$ by Stirling. In the integration coordinates $t,v$ the remaining prefactors after removing $k!$ are bounded by a polynomial in $k,|t|,|v|$. At either tie below $(1-\delta)T$ the inactive CDF factor costs $\omega(kL)$ in the negative log by the Gaussian tail bound. Otherwise the Gaussian quadratic cost is at least $k(1-\delta)^2 T^2/(1+r)$ since the pin covariance has norm at most $1+r$. Keep a $\delta$ fraction of the cost, which dominates $\delta k(t^2+v^2)/2$, for integration. Markov and then $\delta\downarrow0$ prove the upper bound.

\subsection*{A weighted first moment}
Fix a small $d>0$. Choose the two supports independently uniformly and on each choose the uniform positive unit vector restricted to
$|\sqrt k\,x_i-1|\le d$ on its support, and likewise for $y$. The surface area on either support is at least $S_k e^{-C_d k}$ by normalizing independent half normals lying in a short interval about one. With $a,b$ as before choose the scalar coordinates
\[
 w=\sqrt k\,a t,\qquad h=(\sqrt k\,b u-rw)/\sigma
\]
uniformly and independently in unit intervals starting at $W=(1+3d)\sqrt k\,T$ and $(1-r)W/\sigma$, respectively. For all large $k$, both thresholds lie in $[T,(1+C d)T]$. Let $f$ be this joint density relative to counting measure on the labels, surface area and $dt\,du$. It includes $kab/\sigma$ from the scalar change of coordinates.

At a retained equilibrium let $P$ be the density of its $2k$ pins and $J_1,J_2$ its absolute tangent Jacobians (including the tie variables). Give it weight
\[
 \frac{f}{P[\Phi(t)\Phi(u)]^{n-k}
    \prod_{i=1}^2\max(J_i,e^{-C k}\sqrt{k!})}.
\]
All others get weight zero. For a fixed sufficiently large absolute $C$, the sum $Y$ has $\mathbb E Y=1-o(1)$ by the area formula. Indeed the inactive inequalities are independent of the active block. Given the pins, the two marginal determinants dominate the central chi product times $\sqrt k\,a$ and $\sqrt k\,b$, respectively, by Lemma~\ref{lem:jacbounds}. The lower tails below the floors tend to zero by Gram--Schmidt and, for instance, Markov applied to the negative half moment of the chi product. The gamma recurrence or Stirling bounds this moment by $((k-1)!)^{-1/4}e^{O(\log k)}$. No independence of the determinants is needed.

Write $A_c=(1,0)$ and $B_c=(r,\sigma)$ in the two independent Gaussian channels. For row and column sets $I,J$, the pin subspace is an orthogonal sum
\[
 \mathcal P=(\mathbb R^I\ominus x)\otimes y\otimes A_c
 \ \oplus\ x\otimes(\mathbb R^J\ominus y)\otimes B_c
 \ \oplus\ x\otimes y\otimes\mathbb R^2 ,
\]
where a lone vector in a tensor product denotes its span. The prescribed projection in this subspace is the vector
\begin{align*}
 H={}&t(\mathbf1_I-\sqrt k\,a x)\otimes y\otimes A_c
    +u x\otimes(\mathbf1_J-\sqrt k\,b y)\otimes B_c
    +x\otimes y\otimes(w,h).
\end{align*}
Thus $P=(2\pi)^{-k}\sigma^{-1}e^{-\|H\|^2/2}$. On every active cell
\[
 H_{ij}=\frac{T}{\sqrt k}
 \left[(1,(1-r)/\sigma)+O(d)+O(1/(\sqrt k T))\right],\qquad
 \|H\|^2=(1+O(d))D,\quad D=\frac{2kT^2}{1+r}.
\]
All channel errors are in Euclidean norm, including for $\sigma$ arbitrarily small. The density singularities cancel. Since $-n\log\Phi(T)=O(k)$, each weight is bounded by
\begin{equation}\label{eq:sparsemax}
 \exp\!\left[\left(-\frac{2r}{1+r}+O(d)\right)kL+O_d(k)\right].
\end{equation}

\subsection*{Comparing two support pairs}
Use primes for the second choice. Write $a_1=|I\cap I'|=\alpha k$, $a_2=|J\cap J'|=\beta_1 k$, $\ell=a_1+a_2$ and $\theta=\ell/k$. Choose a small fixed $\eta_0>0$ below $r_* /(1+r_*)$. The contribution to $\mathbb E Y^2$ with $\ell>(2-\eta_0)k$ tends to zero. For a first equilibrium there are at most $\exp(\eta_0 kL+O_{\eta_0}(k))$ possible neighboring label pairs by summing $\binom{k}{h}\binom{n-k}{h}$ on each side with total number of replacements below $\eta_0 k$. Use uniqueness per support pair, \eqref{eq:sparsemax} with $d$ small, and the first moment. This includes the diagonal.

For all other labels, the double area formula bounds the contribution by the integral under two independent choices from $f$ of the joint pin density ratio times the conditional probability of all inactive tests divided by the two ordinary inactive probabilities. Indeed the Jacobian-to-floor ratios are at most one. The rank condition for the double formula holds except possibly for coincident directions. Almost surely there is no such coincidence among distinct equilibria. Given the same direction the opponent's strict best-response set is prescribed, and the sets then determine the equilibrium. We also prove the rank bound directly below off the exceptional directions.

Let $R$ be the cross Gram matrix of orthonormal bases in the two pin subspaces. The density ratio has determinant factor $\det(I-RR^\top)^{-1/2}$. The exponential factor is at most
\begin{equation}\label{eq:sparsepins}
 \exp\left[\frac{D\,\alpha\beta_1}{1+\alpha\beta_1}+O(d)D\right],
 \qquad\text{and also at most}\qquad \exp(C\ell^2 L/k).
\end{equation}
In fact any compatible full vector has inner product $D_0=\|H\|^2+\|H'\|^2$ with $H+H'$, hence squared norm at least $D_0^2/(D_0+2\langle H,H'\rangle)$. Subtracting half this bound from $D_0/2$ and using the cell estimates on the shared rectangle proves both claims.

For clarity, when $\theta$ is small the restriction of any unit vector in either pin space to the shared rectangle has squared norm $O(\theta)$ by the displayed orthogonal sum and the coordinate bounds. Thus $\|R\|_{\rm op}\le C\theta$ and the log determinant factor is $O(k\theta^2)$. For larger $\theta$, assume by symmetry that $\alpha\le1-\eta_0/2$. Every vector of the first space can be written orthogonally as
\[
 q\otimes y\otimes A_c+x\otimes v,
 \quad q\in\mathbb R^I,\qquad
 v\in(\mathbb R^J\ominus y)\otimes B_c\ \oplus\ y\otimes A_c^\perp .
\]
Its distance to the second space controls $\|q_{I\setminus I'}\|+\|v\|$ up to a fixed constant by restriction to unshared rows. Projection off both $x'$ in the row space and $y'$ in the column space kills the second space. On shared rows the distance from $q_{I\cap I'}$ to the line of $x'$ is at least $c_{\eta_0}\|q_{I\cap I'}\|$ since $x'$ has mass off $I$. The projection therefore also controls $\sin\angle(y,y')\|q_{I\cap I'}\|$, by the triangle inequality and the preceding two controls. The squared distance form thus dominates a constant times the diagonal form with weight $\sin^2\angle(y,y')$ on the $a_1$ shared coordinates and one on the others. The Gram determinant factor is consequently at most $e^{C_{\eta_0}k}\sin^{-a_1}\angle(y,y')$. Its average under the caps is at most $e^{C_{d,\eta_0}k}$. To see this, project $y$ onto the support of $y'$ and normalize if nonzero, which can only increase the absolute cosine. For an unrestricted uniform unit $y'$ the squared sine has beta parameters $(k-1)/2,1/2$. Its negative $a_1/2$ moment is bounded by a ratio of beta functions with $k-1-a_1$ proportional to $k$. Conditioning on the cap costs at most $e^{C_d k}$. This argument proves full rank when the sine is nonzero. Swapping sides exchanges the channels, preserving the proof.

\subsection*{Inactive probabilities for small intersections}
For $\theta$ bounded away from zero we may drop the tests at cost $e^{O(k)}$. For $0\le\theta\le\delta_0$ with $\delta_0$ small, rows outside both supports give independent bivariate tests with correlation $y^\top y'\le C\theta$, and similarly for columns. They use disjoint cells from all pins and other tests. Their total log ratio is bounded by
\begin{equation}\label{eq:commonsparse}
 Cn\theta\exp[-T^2/(1+C\theta)]
\end{equation}
by differentiating the bivariate normal CDF in its correlation. For $\theta\le\delta_0$ this is $o(\ell)$ uniformly when $\ell>0$, choosing $C\delta_0<1$. For $\ell\le\sqrt k$ it is $o(1)$. Indeed the latter expression is at most $C\sqrt k\exp[-L(1-O(1/\sqrt k))]$, which tends to zero by the size hypothesis when $L\le\sqrt k$ and by exponential decay otherwise.

There remain at most $4k$ exceptional tests on rows or columns belonging to just one support. Dropping them costs $\exp(O(k^2/n))=\exp(o(\sqrt k))$. For $0\le\ell<\sqrt k$ we need a bound $1+o(1)$. Here are details of the conditional comparison. A test direction $v_0$ of norm one is orthogonal to its own pins. Its projection onto the other pin space has norm at most $C(\theta+\sqrt{\theta/k})$. For a row test, the first summand comes from the inner product of $y,y'$ and the second from the size of $x'_i$ times the norm of $y$ restricted to the shared columns. The two-channel intersection obeys the same bound. For a column test exchange the roles. The direct dot product with the other prescribed shift is $O(T\theta)$ by the shared cell count. The joint conditional mean differs from this by at most
\[
 C(\theta+\sqrt{\theta/k})\,\theta\sqrt k\,T
\]
using $\|R\|\le C\theta$ in the inverse block Gram matrix. Thus conditional means have modulus $O(T\theta)$. Conditional variances are between $1-C/k$ and one, and distinct covariances have modulus at most $C/k$. Indeed raw distinct row tests or column tests here have different indices, and opposite tests share at most one cell. The regression correction is bounded by $C(\theta+\sqrt{\theta/k})^2$. At $\ell=0$ the projection corrections vanish.

After standardization the thresholds can be bounded above by their original values plus $C T(\theta+1/k)$. Compare the correlation matrix entrywise from above by the equicorrelation $C'/k$. This increases the rectangular CDF, by Gaussian differentiation, including by continuity if the starting covariance is singular. Threshold increases in the independent product cost at most $CkT(\theta+1/k)e^{-T^2/2}$ on the log scale. The further log cost of correlation is at most $Ck e^{-T^2/(1+C'/k)}$. Indeed along the equicorrelation path the derivative of the CDF for each pair is its bivariate density at the thresholds times the conditional remaining CDF. That conditional CDF is bounded by a constant times the full CDF. Conditioning both coordinates to lie in $[-1,0]$ has probability bounded below and can only increase the remaining CDF since the two regression coefficients are nonnegative. Integrate the derivative of the log over a path of length $C'/k$ and sum over pairs. Both costs tend to zero uniformly by $k^3L/n^2\to0$ (if $L>k$, the second cost vanishes directly by exponential decay). This proves the required comparison.

\subsection*{Summing the intersections}
For $\delta_0\le\theta\le2-\eta_0$ the label probability for a given pair of intersection sizes is at most $\exp[-\theta kL+O(k)]$. Combine the large-angle integral estimate with \eqref{eq:sparsepins}. Since
\[
 \alpha+\beta_1\ge 2\sqrt{\alpha\beta_1}
            \ge\frac{4\alpha\beta_1}{1+\alpha\beta_1},
\]
the factor $1/(1+r)\le1/(1+r_*)$ leaves a uniform strict gap after choosing $d$ sufficiently small. Here and below choose $\delta_0$ first since the small-intersection constants are uniform for $d<1/10$.

For $1\le\ell\le\delta_0 k$, the probability is at most $(C k^2/(n\ell))^\ell$ by a union bound over specified included indices. The log cost on top of this probability is at most
$C\ell^2 L/k+o(\ell)$ uniformly. For $\ell\ge k/L$ the log probability is at most $-\ell(L-\log L-O(1))$, which wins for $\delta_0$ small. The sum in this range is $o(1)$. Below $k/L$ the extra cost is at most $C'\ell$. Choose a positive real $m_n$ with
\[
 k^2/n=o(m_n),\qquad m_n=o(\sqrt{k/L}),
\]
possible by hypothesis, for instance by taking the geometric mean of the two scales. For $m_n<\ell<k/L$ the geometric bound now sums to $o(1)$, including when $m_n<1$. For $0\le\ell\le m_n$ all factors are bounded by $1+o(1)$ uniformly, so the contribution is at most $1+o(1)$. Thus $\mathbb E Y^2\le1+o(1)$. The first moment and \eqref{eq:sparsemax} prove the lower bound with arbitrarily small loss.

Finally at each fixed $n$ the count is almost surely locally constant along the coupling as $r\uparrow1$. In the common-payoff matrix, each square support system is nonsingular and all candidate sign and exterior comparisons are strict almost surely, by marginal Gaussian genericity and finiteness. One may thus choose a deterministic interior approximation at each endpoint index with mismatch probability below $1/n$ and correlation error below $1/n$. This proves the full sequential statement.
\end{proof}

\section{Which support sizes attain the exponent of the mean?}
\label{sec:profilegap}

Write
$B_r(p)=\lim_{k/n\to p}n^{-1}\log\mathbb E Z_{n,k}$ for $0<p\le1$.
At every strictly negative interior correlation, Theorem~\ref{thm:negative} identified one support fraction where the normalized logarithm attains this mean exponent. The next result shows it is the only one. At every nonnegative correlation, in particular at identical payoffs, there is a strict gap at every linear support fraction.

For $r=-\rho$ with $0<\rho<1$, recall \eqref{eq:negativep} and write
\[
 p_-(r)=\Phi(-a_*),\qquad
 \mathbb E (Z-a_*)_+^2=\rho\Phi(-a_*),\qquad Z\sim N(0,1).
\]
The conditional second moment of the excess decreases strictly from one to zero as $a_*$ increases from zero to infinity, by monotone likelihood ratio. Put
$d_r(p)=p-p_-(r)$ if $r<0$ and $d_r(p)=1$ otherwise.

\begin{theorem}[Separation at fixed supports]\label{th:profilegap}
Fix compact sets $J\subset(0,1)$ and $K\subset(-1,1]$.
There exists $c>0$ such that for every $D>0$ there is a $C<\infty$ for which, for all sufficiently large $n$,
\[
 \sup_{r\in K}\Pr\left\{
 \exists k,\ k/n\in J:\quad Z_{n,k}>
 n^C\exp\big(n[B_r(k/n)-c\,d_r(k/n)^2]\big)
 \right\}\le n^{-D}.
\]
For fixed $-1<r<0$ and $k/n\to p_-(r)$ one has
\[
 n^{-1}\log Z_{n,k}\ \xrightarrow{\Pr}\ B_r(p_-(r))=-p_-(r)\log(-r).
\]
\end{theorem}

\begin{proof}
The equality assertion follows from Theorem~\ref{thm:negative} and the polynomial mean bound in Theorem~\ref{thm:biased}. We prove the upper estimate. In particular, no independent-game comparison hypothesis enters it.

\paragraph{An upper estimate that penalizes either sign of a quality discrepancy.}
Take $e=\mathbf1/\sqrt n$. Write $x,y$ for the positive Euclidean unit directions extended by zero and $t,u$ for the respective ties of $z=Ay,w=B^\top x$. Put
$q=e^\top x=\sqrt p\,a$, $h=e^\top y=\sqrt p\,b$, $p=k/n$.
Let $H$ be binary entropy, $I$ the positive-sphere cost of Section~\ref{sec:direction}, and $M=\varphi/\Phi$. The exact mean calculation in Sections~\ref{sec:joint}--\ref{sec:anneal} gives $B_r(p)=\max F$ with
\begin{align*}
 F={}&2H(p)-2p\log2-p[I(a)+I(b)]+(1-p)\log[\Phi(t)\Phi(u)]\\
     &\hspace{18mm}-\tfrac p2[t^2+v^2+(1-b^2)u^2],
 &bu&=rat+\sqrt{1-r^2}\,v .
\end{align*}
Here $0<a,b<1$ and $t,v$ are real. At $r=1$ retain $v$ as a dummy Gaussian variable, maximized at zero. The maximum is continuous in $(r,p)$ by uniform compact localization. Indeed $F\ge-2\log 2$ at $a=b=\sqrt{2/\pi},t=v=0$, $I$ diverges at both ends, and the quadratic cost dominates $p(t^2+v^2)/2$. The same localization works for the integral at an arbitrarily large fixed exponential cost outside a sufficiently large compact box. This follows from the spherical large deviation upper bound and the polynomial Jacobian estimates of Lemma~\ref{lem:jacbounds} after the change to $v$, with $1/b\le\sqrt k$.

Use the observable
$Q=\|Ae\|^2+\|B^\top e\|^2-2n$.
Condition on the scores. In the two orthonormal bases with first vectors $x,y$, the first column of $A$ and the first row of $B$ are revealed. Regression gives the means
\[
 g_1=h z+r x(e^\top w-hy^\top w),\qquad
 g_2=q w+r y(e^\top z-qx^\top z).
\]
The residual covariance has norm at most two, since conditioning decreases the original covariance, and trace $n(2-h^2-q^2)+O(1)$ by the same first-row and first-column decomposition. In the inactive coordinates the scores are independent upper-truncated normals before determinant weighting. Put
\[
 m_t=pt-(1-p)M(t),\qquad s_t=pt^2+(1-p)(1-tM(t)),
 \qquad j_u=m_u-h^2u .
\]
Define
\[
 D_1=h^2-h^2 s_t-2rhqt\,j_u-r^2 j_u^2,\qquad
 D_2=D_1\big|_{(q,h,t,u)\mapsto(h,q,u,t)},\qquad D_0=D_1+D_2 .
\]
These give the two deficits in expected squared norm per coordinate up to $O(1/n)$. In particular $D_0$ need not be positive.

Uniformly on the compact box, before determinant weighting, the conditional probability given the active ties and inactive inequalities satisfies
\[
 \Pr\{|Q|/n\le\delta\mid x,y,t,u,\text{score constraints}\}
 \le C_0\exp\{-c_0 n D_0^2+C_0n\delta^2\}.
\]
Indeed the inactive first and second empirical moments have tails $C\exp(-c n s^2)$ for errors $0<s\le1$ by a uniform exponential moment of the squares. The conditional means of the two squared norms per coordinate are locally Lipschitz functions of these moments, with uniform constants. On a bounded neighborhood the combined mean vector has squared length $O(n)$. Diagonalizing the residual covariance and completing squares bounds the centered log moment generating function of the remaining squared norm by $Cn\lambda^2$ for $|\lambda|\le1/8$. This gives the same tail on bounded error intervals, also for singular covariance. Apply the estimates with errors a sufficiently small multiple of $|D_0|$ when $|D_0|>2\delta+O(1/n)$, using boundedness of $D_0$ on the box. Otherwise enlarge $C_0$.

The two absolute tangent Jacobians have product with second moment at most $n^{C_1}(k!)^2$ under this conditioning. In each marginal, after rotations, only one row of the standard Gaussian determinant of order $k-1$ has a shift with polynomial fourth moment. Expanding the volume along that row and using $\mathbb E\chi_j^4=j(j+2)$ for the other rows proves the bound by Cauchy--Schwarz, including the tie and projection factors. Thus Cauchy--Schwarz with the quality event only halves the exponent in the probability estimate. This argument uses neither a sign assumption on the deficit nor a lower bound on a negatively tilted determinant. At $r=1$ the marked integral follows by the finite-$n$ limit of the interior formula. The mark boundary has probability zero in the ordinary game, support systems are almost surely locally constant, and the uniform bounds above pass to the limit in the $t,v$ coordinates. Equivalently one may pass to the limit in the upper bound itself.

Consequently, for some $c_2>0,C_2<\infty$,
\begin{equation}\label{eq:profgapmark}
 \mathbb E[Z_{n,k}\mathbf1_{\{|Q|\le n\delta\}}]
 \le n^{C_2}\exp\{n[\max (F-c_2D_0^2)+C_2\delta^2]\}+e^{-4n},
\end{equation}
where the maximum is over the retained compact box. For the polynomial accuracy, cover the two direction coordinates there by intervals of length $1/k$. Each interval about $a$ has mass at most $C\sqrt k\,e^{-k I(a)}$. Indeed, represent the direction by normalized absolute standard normals. Their independent radial root mean square lies in $[1,1+1/k]$ with probability at least $c/\sqrt k$ by the chi density. On this event the sample mean and second moment are within $O(1/k)$ of $a,1$. Use exponential Markov with the maximizing dual coordinates of $I(a)$, uniformly bounded on compact subintervals, including the exponential-law boundary $l=0$ of Section~\ref{sec:direction}. The identical estimate applies at $b$. All other exponent terms vary by $O(1/k)$ on such bins at fixed $t,v$. The factorial, orthant and support factors have polynomial Stirling errors. This proves \eqref{eq:profgapmark}.

\paragraph{Where can the penalty vanish?}
For $0\le r<1$ put $c_r=r/(1+r)$. In $t,u$ coordinates the last line of $F$ is
$-p(t^2+u^2)/2+p\Psi_r(at,bu)$, where
\[
 \Psi_r(m,l)=\frac{rml-r^2(m^2+l^2)/2}{1-r^2}
 \le c_r(m^2+l^2)/2 .
\]
The resulting two separate upper bounds are attained by repeating any one-side maximizer. At $r=1$ the same separation is exact on $at=bu$ with $v=0$. For $r>0$ equality requires $at=bu$. A one-side maximizing tie solves
$(1-p)M(t)=p(1-c_ra^2)t$, hence is positive and increases with $a$. Thus $at=bu$ forces $a=b,t=u$. At $r=0$ both direction costs are minimized at $\sqrt{2/\pi}$ and the maximizing tie is unique. Substitution yields
\[
 D_1=D_2=p^2a^2\big[1+r(at/(1+r))^2\big]>0 .
\]

Now let $r=-\rho<0$, $d=(1-p)/p$, $m=at$, $l=bu$ and
$L=-\partial_1\Psi_r(m,l)$, $K_0=-\partial_2\Psi_r(m,l)$.
Interior stationarity in the four variables gives
\begin{align}
 L&=\rho(K_0+l), & K_0&=\rho(L+m),&
 K_0-L&=C_*(m-l),\qquad C_*=\rho/(1+\rho),\notag\\
 t+La&=dM(t), & u+K_0 b&=dM(u),&
 I'(a)&=-Lt,\quad I'(b)=-K_0u .\label{eq:profstat}
\end{align}
In particular $m_t=-paL$, $s_t=1-p-pmL$ and $rj_u=pbL$. Thus
\[
 D_1=p^2 b^2(1-mL-L^2)=p^2 b^2(1-LK_0/\rho),
 \qquad D_2=p^2a^2(1-LK_0/\rho).
\]
To have $D_0=0$ requires $LK_0=\rho$. We show this forces $p=p_-(r)$ without optimizing over $p$.

Order $t\ge u$. Then $t>0$ since otherwise $L\le0$ contradicts the tie equation. Also $L,K_0>0$. This follows directly for $u\ge0$, and for $u<0$ use
$K_0+l=[dM(u)-(1-b^2)u]/b>0$.
Since $mL=1-L^2<1$ and $lK_0=1-K_0^2<1$, both $a,b>1/\sqrt2$ by the lower branch $I'(a)=-1/a$. On this upper interval $-a I'(a)$ decreases strictly, by $a I'(a)>-1$ and $I''(a)\ge2$. As
$mL-lK_0=(K_0-C_*m)(m-l)$ with $K_0-C_*m>0$, $m<l$ would force $a>b$, impossible. Hence $m\ge l$, $K_0\ge L$, $b\ge a$, and $L^2\le LK_0=\rho$.

If $t>u$, monotonicity of $M$ and $I''\ge2$ yield
\[
 t-u<K_0 b-La\le L(Lt-K_0u)/2+C_* b(at-bu).
\]
For $u\ge0$ the last expression is at most $(L^2/2+C_*ab)(t-u)$. For $u<0$ the coefficients of $t,-u$ are $L^2/2+C_*ab$ and $LK_0/2+C_* b^2$. All are below one. Therefore $t=u$, $a=b$, and $L=K_0=\sqrt\rho$.
In the upper-branch direction formula of Section~\ref{sec:direction} set $m_v=v+M(v)$, $R_v=1+vm_v$. Then $a=m_v/\sqrt{R_v}$, $I'(a)=v\sqrt{R_v}$. Since $aI'(a)=\rho-1$, one has $R_v=\rho$ and $v=-t$. Thus
$dM(t)=t+\sqrt\rho a=M(-t)$ and $p=\Phi(-t)$. The identity $R_{-t}=\rho$ is exactly the conditional excess second moment equation. This identifies the only possible zero at a maximizing tuple.

\paragraph{Quadratic size of the gap.}
We give the local estimate because strictness at each fixed support off this curve would not by itself give a quadratic bound. Near a zero just found, use variables $t,u,a,b,p$ at fixed $\rho$. The four stationarity residuals in \eqref{eq:profstat} are the derivatives of $F$ in $t,u,a,b$ divided by $-p$. Replacing $D_0$ by $LK_0-\rho$ in the list of five residuals preserves the rank of their derivative at the zero. Indeed substitution of the two tie equations in $D_0$ changes it by smooth multiples of their residuals, and the remaining factor is nonzero.

In a symmetric infinitesimal displacement the last residual forces $\delta L=\delta K_0=0$, hence $t\,\delta a+a\,\delta t=0$. The direction equation gives $I''(a)\delta a+L\delta t=0$. Since $a^2 I''(a)>1>aLt$, the displacement vanishes in these coordinates, and the tie equation gives $\delta p=0$. In an antisymmetric displacement $\delta p=0$, $\delta L=-C_*(a\,\delta t+t\,\delta a)$, and the residual matrix in $\delta t,\delta a$ is
\[
 \begin{pmatrix}
 1-dM'(t)-C_* a^2 & L-C_* at\\
 L-C_* at & I''(a)-C_* t^2
 \end{pmatrix}.
\]
Its determinant is at least
\[
 \frac1{1+\rho}\left(2-\frac{2(1-\rho)^2}{1+\rho}\right)
 -\frac{4\rho^3}{(1+\rho)^2}
 =\frac{2\rho(3-\rho-2\rho^2)}{(1+\rho)^2}>0 ,
\]
using $at=(1-\rho)/\sqrt\rho$, $a^2>1/2$. The derivative is therefore invertible. The inverse function theorem, with $\rho$ a parameter, bounds $|p-p_-(r)|$ by a constant times $|D_0|+\|\nabla_{t,u,a,b}F\|$ nearby. The zero for neighboring $\rho$ is given by the same explicit excess equation.

In these neighborhoods $B_r(p)-F\ge c_3\|\nabla_{t,u,a,b}F\|^2$ by taking a sufficiently small fixed step in the gradient direction and using bounded second derivatives. The step is in the unrestricted interior variables at fixed $p,r$. Compactness gives the desired lower bound $c_4d_r(p)^2$ for $B_r(p)-F+c_2D_0^2$ everywhere on the retained box. Indeed all its zeros lie inside these neighborhoods, which may be taken away from $r=0,-1$, since $p_-(r)\to0$ as $r\uparrow0$ and $K$ is compact in $(-1,1]$. On the remainder the continuous gap has a positive minimum.

Finally $\Pr\{|Q|>n\delta\}\le4\exp(-c_5 n\delta^2)$ for $0<\delta<1$ by the two marginal chi-square laws. Choose $\delta$ a sufficiently large multiple of $\sqrt{\log n/n}$. Apply \eqref{eq:profgapmark}, Markov's inequality and a union bound over $k$, reducing the gap constant if necessary. The additive tail $e^{-4n}$ is absorbed since $B_r(p)\ge-2\log 2$. This proves the theorem.
\end{proof}

\begin{corollary}[The upper edge of equilibrium supports]\label{cor:profedge}
For $-1<r\le1$ let $p_{\rm last}(r)=\max\{p\in(0,1]: B_r(p)\ge0\}$. For each such $r$ there is $\varepsilon_r>0$ such that with probability tending to one every equilibrium has
$k/n<p_{\rm last}(r)-\varepsilon_r$. Moreover there is an absolute $\varepsilon>0$ for which the probability of any equilibrium with
$k/n\ge p_{\rm last}(1)-\varepsilon$ tends to zero uniformly over $[-1,1]$.
\end{corollary}
\begin{proof}
The rate is positive somewhere by the positive total mean exponent and is $-2\log 2$ at $p=1$. Continuity gives an interior last zero. When $r<0$ its distance from $p_-(r)$ is positive, since $B_r(p_-(r))=-p_-(r)\log(-r)>0=B_r(p_{\rm last})$; Theorem~\ref{th:profilegap} is then used for the gap near $p_{\rm last}$. Apply the theorem on a small neighborhood of the zero. The right side of the simultaneous count bound is then below one, so the counts vanish. Above this neighborhood the ordinary first moment bound suffices by compactness through $p=1$.

For uniformity take any convergent sequence $r_n\to r_0$ in $[-1,1]$. For $|r|<1$ use
$\Psi_r(m,l)\le |r|(m^2+l^2)/(2(1+|r|))$.
Thus $B_r(p)\le B_1(p)$, with strict inequality for $0<p<1$ since the separated maximizing ties at $1$ must be positive. At $r=-1$ the same strictness holds because $at=-bu$ prevents two positive ties. The sequential mean estimate in Theorem~\ref{thm:annealed} gives a strict deficit near the last zero of $B_1$ if $r_0<1$. At $r_0=1$ use Theorem~\ref{th:profilegap} uniformly in a compact neighborhood of $1$. Compactness, or a contradiction sequence with $\varepsilon\downarrow0$, proves the last assertion.
\end{proof}

\subsection{An explicit support exclusion at common payoffs}\label{sec:cap}
\begin{proposition}[Dense support exclusion, computer assisted]\label{prop:cap}
Along any sequence $r_n\to1$, the probability that even one equilibrium uses at least $0.66n$ actions per player is exponentially small. In contrast $B_1(0.66)>0$.
\end{proposition}
\begin{proof}
We give a separate finite calculation to make the exclusion quantitative. Use the coordinates of the proof of Theorem~\ref{th:profilegap}. First consider $r=1$, $p\ge33/50$. Both ties have the same sign. Nonpositive ties give the untilted bound $F\le 2H(p)-2\log 2<0$ uniformly. It suffices to consider $t,u\ge0$. Set $\lambda=1/10$, $d_0=1-2\lambda$, $d_x=d_0+2\lambda p x^2$, $d_*=d_1$, $k_x=\lambda p x^2/d_x$.

We require both squared qualities to exceed $n(1-\delta)$, with small fixed $\delta>0$. The complement has exponentially small probability under the original game law. On the retained event each exponential
$\exp\{\lambda(\|Ae\|^2-n(1-\delta))\}$ and its analogue for $B^\top e$ is at least one. Bound the marked integral conditionally on the directions and ties by each of these two tilts separately, then take the geometric mean of the upper bounds. In applying a tilt we may remove the tangent product by H\"older with any large fixed integer exponent on the product, then let that integer tend to infinity. Its normalized moments cost only polynomials, by the shifted-row argument above with the corresponding higher chi moments. The tilt parameter used on the Gaussian factors converges to $\lambda$ from above.

At common payoffs, condition on both score arrays, including the inactive scores. With $P_x=I-xx^\top$, the two orthogonal components of $Ae$ have laws
\[
 P_x Ae=h P_x z+\sqrt{1-h^2}\,P_x G,\qquad
 x^\top Ae=e^\top w ,
\]
where $G$ is a fresh standard Gaussian vector. The normalized log tilt for the first quality, apart from $\lambda\delta$ and vanishing errors, is bounded above by
\[
 -\lambda-\tfrac12\log d_b
 +k_b p(1-a^2)t^2
 +\tfrac{1-p}2\log(d_b/d_0)
 +\lambda m_u^2/d_* .
\]
Indeed the perpendicular component gives the Gaussian determinant and the exponent $k_b\|P_x z\|^2$. Its active contribution uses $x^\top z=\sqrt{np}\,at$. For each inactive coordinate the conditional exponential moment is
\[
 \mathbb E[e^{k_b Z^2}\mid Z<t]
 =(d_b/d_0)^{1/2}\frac{\Phi(t\sqrt{d_0/d_b})}{\Phi(t)}
 \le (d_b/d_0)^{1/2}.
\]
The parallel component is independent of these inactive scores. Its mean is $\sqrt n\,m_u$ and its centered linear log moment generating function is bounded by $(1-p)s^2/2$ at any real $s$. This follows by completing the square in each truncated normal and using concavity of $\log\Phi$. Introducing an independent normal to linearize its quadratic exponential therefore bounds the moment by $d_*^{-1/2}\exp(n\lambda m_u^2/d_*)$.

Average the two log bounds. Use $k_b\le k_1$ on $p t^2$ and $a^2t^2=b^2u^2$ on the subtracted term $-k_b p a^2t^2$, and likewise on the other side. Since $I(a)\ge(a-\sqrt{2/\pi})^2$ by $I''\ge2$, the resulting exponent is at most $\lambda\delta$ plus the average of $U(p,a,t)$ and $U(p,b,u)$, where
\begin{align*}
 U(p,a,t)={}&2H(p)-2p\log2+2(1-p)\log\Phi(t)
       -2p(a-\sqrt{2/\pi})^2\\
 &+pt^2[-1+a^2/2+k_1-k_a a^2]
 -\lambda-\tfrac p2\log d_a-\tfrac{1-p}2\log d_0+\lambda m_t^2/d_* .
\end{align*}
This decreases with $p$ on $[.66,1]$. The derivative of the first three terms is at most $2\log(17/33)<-1$. The coefficient of $t^2$ has derivative at most $-1/2+\lambda+\lambda/d_0=-.275$. The derivative of the last term is at most $.215t(t+.8)$ since $d_*\ge.932$, $M(t)\le.8$, $m_t\le t$. The derivative of $-\tfrac p2\log d_a-\tfrac{1-p}2\log d_0$ is $-\tfrac12\log(d_a/d_0)-p\lambda a^2/d_a\le0$, and that of $-2p(a-\sqrt{2/\pi})^2$ is nonpositive. These estimates give a negative sum for every $t\ge0$.

At $p=.66$ the rational check in \texttt{cap.py} proves $U<-.004$. Here are its bounds and a way to reproduce every subdivision. At $v=.45$,
\[
 .79788<\sqrt{2/\pi}<.79789,\qquad
 .53518<M(v)<.53520,\qquad \Phi(v)<.67365,\qquad |m_v|<.116 ,
\]
where in this paragraph $m_v=pv-(1-p)M(v)$. Use the tangent to $\log\Phi$ at $v$ and $|m_t|\le.116+|t-v|$ from $-1\le M'\le0$ by the truncated-normal variance. For $t\ge0$ the tangent is at most $\log(.67365)-.53518v+.53520t$. Take the larger of the two squared linear functions $(.116\pm(t-v))^2$. Divide $0\le a\le1$ into 400 equal intervals. On each interval upper bound $a^2/2$ at its right endpoint, lower bound $a^4/d_a$ by the left numerator over the right denominator, lower bound $\log d_a$ at the left endpoint and use the distance to $[.79788,.79789]$ in the negative square. Each resulting quadratic $C+Bt-At^2$ has $A>0$ and $C+B^2/(4A)<-.004$. The check uses Machin's identity, alternating Taylor bounds for the normal integrals, and the logarithm series in $(x-1)/(x+1)$ with a geometric remainder. For comparison the untilted symmetric trial $a=b=\sqrt{2/\pi}$, $t=u=.42$ gives $F>.006$ at $p=.66$ by the same elementary bounds.

Finally the argument applies along $r_n\to1$. On the earlier compact box the perpendicular component has the same law, while the parallel component has mean $\sqrt n[hqt+r(m_u-h^2u)]$ and centered sub-Gaussian variance bound
$r^2(1-p)+(1-r^2)(1-h^2)$. This follows from the unobserved first row off the crossing. The bounds are continuous through $r=1$ before dropping the inactive CDF ratio. At a limiting nonpositive tie use the untilted estimate. At a limiting positive tie the bounds just proved apply. The compact argument also covers $p\to1$ by deleting the empty inactive factors. Outside the box discard the mark and use the untilted tail bounds. Thus the strict margin persists for large fixed H\"older exponent and small fixed $\delta$, and summing over all $k$ and using Markov proves the assertion.
\end{proof}

\subsection{An explicit upper bound on the total count at common payoffs}
\label{sec:totalcap}
\begin{theorem}[Total count at common payoffs, computer assisted]\label{th:totalcap}
Along every sequence $r_n\to1$, including constant common payoffs, there is an exponential probability bound
\[
 \Pr\{L_n(r_n)>.3608\}\le e^{-c n}
\]
for some $c>0$ and all sufficiently large $n$. The limiting log mean per action exceeds $.3615$. The same upper and mean comparisons hold when counting mixed equilibria alone.
\end{theorem}

\begin{proof}
We retain the inactive normal probability in the preceding tilt calculation and take $\lambda=3/100$ instead. Use the same $d_x,k_x,d_0,d_*$ with this new parameter. Consider first $r=1$. Nonpositive ties have $F\le 2H(p)-2\log 2\le0$. On $t,u\ge0$, concavity and $\sqrt{1-2k_b}\le1-k_b$ give
\[
 \log\frac{\Phi(t\sqrt{d_0/d_b})}{\Phi(t)}\le-k_b t M(t).
\]
Combining with the term $k_bpt^2$ leaves $k_b t m_t\le k_1 t(m_t)_+$, where $m_t=pt-(1-p)M(t)$. As before, the remaining active term uses $a^2t^2=b^2u^2$. Hence, apart from the small quality tolerance and the H\"older error, the exponent is at most the average at $(p,a,t)$ and $(p,b,u)$ of
\begin{align*}
 V(p,a,t)={}&2H(p)-2p\log 2+2(1-p)\log\Phi(t)-2p I(a)-p(1-a^2/2)t^2\\
 &-\lambda-\tfrac12\log d_0-\tfrac p2\log(d_a/d_0)
 +\frac{\lambda m_t^2}{d_*}+k_1 t(m_t)_+-k_a p a^2t^2 .
\end{align*}
The rational certificate in \texttt{total\_cap.py} gives a uniform upper bound strictly below $.3608$. The margin is thin: a floating-point search finds the maximum of $V$ to be about $.360765$, at $(p,a,t)\approx(.293,.815,1.024)$, only about $3.5\cdot10^{-5}$ below $.3608$; the printed $.360799999$ is the largest rational box bound rounded upwards, the value at which the bisection stops, not the maximum of $V$. We describe the complete majorization.

For $t\ge3$ use $m_t^2\le p^2 t^2+.64$, $m_t\le pt$, $I\ge0$ and $d_x\ge d_0$. Replace $H$ by its tangent at $1/16$. The resulting bound is the affine function of $p$
\[
 2[-p\log(1/16)-(1-p)\log(15/16)-p\log2]
 -9p(1/2-2\lambda/d_0)-\lambda-\tfrac12\log d_0+.64\lambda/d_0 .
\]
Its endpoint checks suffice.

On $[0,1]^2\times[0,3]$ subdivide boxes in $(p,a,t)$, with lower and upper endpoints denoted by subscripts $0,1$. For the first line of $V$ take the tangent of $H$ at the support midpoint and of $\log\Phi$ at $t_c=\min((t_0+t_1)/2,2t_0)$. Replace $t^2$ by its tangent there, which is nonnegative throughout the interval. For $v=i/64$, $0\le i\le128$, $R=1+v(v+M(v))$, the dual for $I$ gives the lower support
\[
 I(a)\ge v\sqrt R\,a + (1-R-v^2)/2-\log 2-\log\Phi(v)+\tfrac12\log R .
\]
Use the affine minorant giving the highest certified value at the midpoint in $a$. The upper expression is affine separately in $p$ and $t$ and convex in $a$, so only vertices are needed. With interval slopes for the normal tangent the maximum of the two affine bounds is still convex in $t$.

For the second line take $x=p_0a_0^2$, $z=2\lambda x/d_0$ and $m_0,m_1$ the lower and upper bounds for $m_t$ at the two opposite corners in $(p,t)$. Both arguments enter $m_t$ increasingly. An upper bound is
\[
 -\lambda-\tfrac12\log d_0-\tfrac{p_0}2(z-z^2/2)
 +\frac{\lambda\max(m_0^2,m_1^2)}{d_0+2\lambda p_0}
 +\frac{\lambda p_1 t_1 (m_1)_+}{d_0+2\lambda p_1}
 -\frac{\lambda x^2t_0^2}{d_0+2\lambda x}.
\]
This uses $\log(1+z)\ge z-z^2/2$ and monotonicity of the rational factors.

The verifier bisects the longest width after multiplying widths by $4,5,1$, respectively, until the strict bound holds. It closes 1,919 boxes. All arithmetic in the comparisons is rational, with outward truncation to a $2^{-36}$ grid for selected intermediate quantities. The normal density and its integral use the even and odd Taylor polynomials of orders 32 and 33 in $t^2/2$ for the decaying exponential, with the sign of the integral remainder. Logarithms use powers of two for reduction to $[1,2]$, then 12 terms of the inverse hyperbolic tangent series with a geometric tail. The verifier also evaluates the symmetric untilted trial $p=.30$, $t=u=1$, $a=b=(v+M(v))/\sqrt R$, $v=.36$, using the exact value of $I$ there. Its exponent exceeds $.3615$.

For sufficiently small support proportions the deterministic support bound gives a fixed gap below $.3608$. On the remaining range apply the same compact localization and sequential argument as in Proposition~\ref{prop:cap}. There are only finitely many strict certificate bounds, so a sufficiently small fixed tolerance and a sufficiently large fixed H\"older exponent preserve a strict gap. Summation and Markov's inequality prove the probability assertion. The positive linear support trial for the mean persists along $r_n\to1$ by Theorem~\ref{thm:annealed}. It uses mixed equilibria only.
\end{proof}

\partheading{Part VII}{Identical payoffs and concentration in dimension}
\paragraph{Relation to the concentration text.}
Our text \emph{Concentration of the Number of
Nash Equilibria in Gaussian Bimatrix Games Across the Full Correlation
Range}~\cite{concentration} proves concentration of $L_n(r)$ in every
dimension and uniformly in $-1\le r\le1$, with
$\operatorname{Var}L_n(1)=O(1/n)$ once the lower bound of
Theorem~\ref{th:growth} at $r=1$ is added; it therefore contains, in
stronger form, Theorem~\ref{ep:density}, Corollaries~\ref{ep:rate}
and~\ref{ep:jump} and Proposition~\ref{ep:layer} (its estimate in a thin
interval holds around every correlation and its means are
equicontinuous on $[-1,1]$), as well as Lemma~\ref{ep:smallval} (its
Lemma~2.1) and Theorem~\ref{ep:robust} (the case $r=1$ of its
Theorem~3.1), and the hypotheses of Corollary~\ref{rot:ob} and
Proposition~\ref{prop:pin}, already excluded by
Theorem~\ref{ep:density} and its proof, never hold.
Not contained there are the results on counts with a cap on a
normalized strategy, Theorem~\ref{rot:main} and
Proposition~\ref{rot:mass}, and the reduction of the convergence of
$a_n(1)$ to that of its Ces\`aro means in Section~\ref{sec:outlook};
the proofs in this part, by rotations of rows at identical payoffs, are
independent of the projection method of~\cite{concentration}.

\section{Rotating active actions at identical payoffs}\label{rot:sec}

At $r=1$, the computer-assisted Theorem~\ref{th:totalcap} bounds the upper tail of $L_n(1)$.
Write $a_n(r)=g_n(r)=\mathbb E L_n(r)$. Here we ask how far
$L_n(1)$ can stray from $a_n(1)$. We first restrict individual
strategy coordinates and then remove this restriction in
Theorem~\ref{ep:density}.
Both steps average over dimensions.

There is no independent noise left in a row of $A$ given $B$ at
$r=1$. Instead, rotate a group of rows of the common payoff matrix together.
A rotation fixing the constant vector preserves the row indifferences.
It preserves column incentives if the first player's strategy is
rotated along with the matrix. We use this operation only when the
selected actions are already active.

Write $x$ for the first player's direction normalized to Euclidean norm
one, padded by zeros. Let $H_{n,c}$ count the exact equilibria with
$\|x\|_\infty\le c$. There is no cap on the second player.
Set $Z_{n,c}=n^{-1}\log(1+H_{n,c})$.

\begin{theorem}[Concentration under a growing normalized cap]\label{rot:main}
Let $B_N\to\infty$ with $B_N=o(\log N)$. Then
\[
 \lim_{N\to\infty}\frac1N\sum_{n=N}^{2N}
 \operatorname{Var} Z_{n,B_N/\sqrt N}=0 .
\]
In particular, for the cutoff $c_n=B_{2^j}/\sqrt{2^j}$ on
$2^j\le n<2^{j+1}$, along a set of dimensions of natural density one,
$Z_{n,c_n}-\mathbb E Z_{n,c_n}\to0$ in every finite $L^p$.
The same assertions hold with the players exchanged.
\end{theorem}

The proof identifies a potential obstruction for the full count.
One action could carry a large weight in almost all equilibria.
Section~\ref{ep:rotation} will handle this case by a different rotation.
Throughout this section $G=A=B$ has independent standard normal entries.

\subsection{Regular dimensions and deletion}\label{rot:reg}
Use the interval $N\le n\le2N$ and fix $0<\gamma<1$.
Use the same floor $q=e^{\gamma N}$, divisor $N$,
and cutoff $B_N/\sqrt N$ throughout this interval, or omit the cutoff.
Put
\[
 F=N^{-1}\log(q+\text{number counted}),\qquad
 F_{-S}=N^{-1}\log(q+\text{number counted after deleting rows }S).
\]
The same conventions apply to rectangular games.
Abbreviate $F_{-\{i\}}$ by $F_{-i}$. These functions are uniformly bounded.

For each addition of one action on either side, with both dimensions
between $N/2$ and $2N$, the negative part of the change has $L^p$
norm $O_{\gamma,p}(N^{-1})$ for any fixed $p<\infty$. Indeed the
one-action comparison in the proof of \eqref{eq:vupsize} applies
to the retained subset. Extending by zero keeps the norm and the
cutoff unchanged. In rectangles the same net proof uses at most
$2^{4N}$ labels, ignores $k<\delta N$ at cost $e^{-\gamma N/2}$
in the logarithm and gives separated directions off exponentially
few neighbors with exponentially high probability. Choose $\delta$
small in terms of $\gamma$. Here $\delta$ and $d$ are chosen so that for both sides between $N/2$ and $2N$ at most $e^{\gamma N/3}$ frames per label are exceptional and the surviving mass exceeds $e^{2\gamma N/3}$, as \eqref{eq:vsmall} requires with the floor $q=e^{\gamma N}$; the net proof of Section~\ref{sec:vgeom} uses only that the two supports have equal size, which holds almost surely in rectangles. When at least $q$ large labels survive,
the fresh action is tested by one standard Gaussian vector. The
small-value estimate \eqref{eq:vsmall} on intervals $[z-2,z-1]$ below the bounded
ties gives tail $O_{\gamma,J}(u^{-J})$ for an unnormalized log loss
exceeding $C+u$, up to a fixed multiple of $\sqrt N$.
Beyond this use the deterministic $O(N)$ bound and choose $J>2p+2$.
Below the floor the loss costs at most $\log 2$ plus the discarded error.
This proves the moment assertion uniformly in the cutoff.

Write $\Delta_i=F-F_{-i}$ and $\Delta_T=F-F_{-T}$ for
$i\in T$, $|T|=m+2$ with $m=O(\log N)$ fixed on the block of
dimensions. The value of $m$ below depends only on $\gamma,B_N$.
Then
\begin{equation}\label{rot:sum}
 \sum_{n=N}^{2N}\mathbb E\big[|\Delta_i|+|\Delta_T|/(m+2)\big]\le C_\gamma .
\end{equation}
Indices are interchangeable. For $d$ deleted rows compare the
rectangular mean to that of the square of side $n-d$. Adding
$d$ columns costs $O_\gamma(d/N)$ in expectation in the adverse
direction. Sum the resulting differences of square means, which
telescope, and use the negative-part bound. Thus for any fixed $D$
all but $C_\gamma N/D$ dimensions satisfy
\begin{equation}\label{rot:good}
 \begin{split}
 &\mathbb E(|\Delta_i|+|\Delta_T|/(m+2))\le D/N,\\
 &\|(\Delta_i)_-\|_2+
 \|(F_{-T}-F_{-i})_+\|_2/(m+2)\le C_\gamma/N .
 \end{split}
\end{equation}
Call these dimensions regular. The second bound holds throughout.
We take limits first with $D$ and $\gamma$ fixed.

\subsection{A test depending on one row of the group}

Suppose that along regular dimensions $\operatorname{Var}F\ge v>0$.
Write $P_i$ for averaging out row $i$ and $P_U=\prod_{j\in U}P_j$. For a
fixed $0<\rho<1$ define
\[
 W_i=(1-P_i)\prod_{\ell\ne i}(\rho\,\mathrm{Id}+(1-\rho)P_\ell)F,
 \qquad U_i^S=(P_{S\setminus\{i\}}W_i)_+,\quad i\in S,\quad |S|=O(N^{1/4}\log N).
\]
Here $1-P_i$ denotes the identity minus the averaging operator.
The functions are uniformly bounded. In the orthogonal decomposition
$F=\sum_T F_T$ obtained by expanding
$\prod_\ell(P_\ell+(\mathrm{Id}-P_\ell))$, one has
\[
 \sum_T |T|\|F_T\|_2^2
 =\sum_i\|(\mathrm{Id}-P_i)F\|_2^2\le\sum_i\mathbb E\Delta_i^2=O_D(1).
\]
Thus at least $v/2$ of the squared norm lies on nonempty sets of bounded
size. By permutation symmetry and $P_i W_i=0$,
\[
 \mathbb E W_i\Delta_i=\frac1n\sum_{T\ne\varnothing}
 |T|\rho^{|T|-1}\|F_T\|_2^2\ge c/N .
\]
Also $\mathbb E|W_i|\le2\mathbb E|\Delta_i|=O_D(N^{-1})$, by
subtraction of $F_{-i}$ and contraction. For $j\ne i$,
\[
 \|W_i-P_jW_i\|_2^2=
 \sum_{|T|\ge2}\frac{|T|(|T|-1)\rho^{2(|T|-1)}}{n(n-1)}\|F_T\|_2^2
 =O_\rho(N^{-2}).
\]
By orthogonality the squared error on replacing $W_i$ by
$P_{S\setminus\{i\}}W_i$ is at most the sum of these estimates over
$j\in S\setminus\{i\}$. Thus the cost in the pairing is
$O(\sqrt{|S|}N^{-3/2})$. Dropping its negative part costs at most
$\|W_i\|_2\|(\Delta_i)_-\|_2=O(N^{-3/2})$.
For some fixed $\eta,c'>0$, using boundedness and
$\mathbb E U_i^S=O(N^{-1})$ gives
\begin{equation}\label{rot:rare}
 \mathbb E U_i^S\mathbf1_{\{\Delta_i\ge\eta\}}\ge c'/N .
\end{equation}

In fact the \emph{conditional} mass $a=P_i U_i^S$ is uniformly
$O(N^{-1/2})$. To see this, represent the product in $W_i$ by averaging
over sets of rows to be refreshed, and include $i$ in the set $R$.
Given the held rows, the first-order projections of $F$ as a function
of the $|R|$ fresh rows are orthogonal, of equal norm by symmetry.
Thus the $L^2$ norm of the $i$th projection is at most
$\|F\|_\infty/\sqrt{|R|}$. It is this projection, evaluated at the
original row $i$, that enters $W_i$. Average and use the binomial
tail for $|R|-1$, then apply $P_{S\setminus\{i\}}$.

\subsection{Comparing many rotations with the same deletion}\label{rot:many}

Take $L=\lfloor N^{1/4}\rfloor$ disjoint ordered groups of $m+1$
partners drawn without replacement from the other rows.
Their union with $i$ is denoted by $S$. Use $U_i^S$ excluding all
these partners. Let $T$ be the union of $i$ and one chosen group.
Outside an event of probability $e^{-c N}$, every equilibrium of
support size at least $\delta N$ has at least $\delta' N$ coordinates
of $x$ in $[l,L_0]/\sqrt N$ for positive fixed $l,L_0,\delta'$.
Indeed the Haar null-space estimate in Section~\ref{sec:vgeom} bounds from
below the norm on any $\lceil\delta N/4\rceil$ active coordinates.
Apply it to the column contrasts in the active submatrix. This
excludes that many coordinates below $l/\sqrt N$ for small $l$.
The unit norm bounds the number above $L_0/\sqrt N$ by $N/L_0^2$.
These are marginal bounds before any conditioning on equilibrium events.

\paragraph{Redistributing the weight of the distinguished action.}
Use the units $1/\sqrt N$ for the first strategy. Write
$B=B_N$ with $B_N\to\infty$, $B_N=O(\log N)$, and
$L=\lfloor N^{1/4}\rfloor$. Choose a fixed angle
$0<\beta<\min(1/10,l/(20L_0))$ and take
$m=\lceil 1+8\beta B/l\rceil$. For each of the $L$ disjoint groups, denote its companion
by $j$ and its set of $m$ donors by $D$. In that group use the
orthonormal pair
\[
 v=\frac{e_i-(e_j+\sum_{d\in D}e_d)/(m+1)}
         {\sqrt{1+1/(m+1)}},\qquad
 w=\frac{e_j-\sum_{d\in D}e_d/m}{\sqrt{1+1/m}} .
\]
For a uniform sign $\sigma\in\{-1,1\}$ let $R$ rotate $v$ to
$v\cos\beta+\sigma w\sin\beta$ and $w$ to
$w\cos\beta-\sigma v\sin\beta$, fixing their orthogonal complement.
The constant vector is fixed. For the inverse applied to the game,
the distinguished row has coefficient
\[
 b=\langle e_i,R^{-1}e_i\rangle
   =1-\frac{m+1}{m+2}(1-\cos\beta)
\]
on its old value. Two distinct groups share only $i$, hence the
correlation of their distinguished rows is $b^2$, independently of
the signs, and $1-b^2\ge c\beta^2$ with an absolute $c>0$ for
$0<\beta\le1$.

Suppose $0<a=\sqrt N x_i\le B$ and every group partner in the
selected group has scaled coordinate in $[l,L_0]$. Put
$A=\sqrt N\,v^\top x$ and $C=\sqrt N\,w^\top x$. Then
$-L_0\le A\le B$ and $|C|\le L_0$. In scaled units the displacement
is $vP+wQ$, where
\[
 P=(\cos\beta-1)A-\sigma\sin\beta\, C,\qquad
 Q=(\cos\beta-1)C+\sigma\sin\beta\, A .
\]
For large $N$ we have
\[
 |P|\le\beta^2 B/2+\beta L_0,\qquad
 |Q|\le\beta B+\beta^2L_0/2.
\]
Each donor moves by at most $(|P|+|Q|)/m\le2\beta B/m\le l/4$.
The companion changes by $-P/\sqrt{(m+1)(m+2)}+
Q/\sqrt{1+1/m}$, so it stays below $B$.

When $a<l/2$ choose the sign making $\sigma C\le0$. Then $A<0$ and
$P\ge0$, so $i$ stays positive. As $|A|\le L_0$ here, $|P|,|Q|\le
2\beta L_0$, so the companion stays positive and $i$ below $B$.
When $a\ge l/2$, require that $j$ has maximal coordinate among the
$m+1$ partners and choose $\sigma=+1$. Then $C\ge0$, and
$Q\ge-2\beta L_0$ and $|P|/(m+1)\le l/16$ keep the companion positive. The new distinguished
coordinate is at least $(1-\beta^2/2)a-\beta L_0>0$, since
$A\le a$. If $a\ge L_0$ then $A\ge0$, so $P\le0$ and the cap holds.
If $a<L_0$ then $|P|\le2\beta L_0$ and the same conclusion follows.
This argument uses no upper cutoff on the other coordinates if the
full count is being considered.

For a label having at least $\delta' N$ moderate coordinates, the
probability under the random permutation that the chosen group
consists of moderate partners is at least $(\delta'/4)^{m+1}$ for
all sufficiently large $N$. Given their unordered set, the companion
is maximal with probability at least $1/(m+1)$. Including the sign,
the probability of survival is at least
\[
 \frac{(\delta'/4)^{m+1}}{2(m+1)}
   \ge \exp[-C_0(1+\beta B)]
\]
with $C_0$ depending only on the moderate-coordinate constants.
The tied rows remain tied under $RG$, all other row scores persist,
and $(RG)^\top Rx=G^\top x$. Thus distinct surviving labels remain
distinct exact equilibria.

\paragraph{Decorrelation.}
Choose a group uniformly and a random sign independently. With
the parameters just given, we claim that for some fixed $\kappa>0$,
\begin{equation}\label{rot:upper}
 \mathbb E\,U_i^S(G)(\Delta_T(RG))_+=O(N^{-1-\kappa}).
\end{equation}
Fix the groups. Move each inverse rotation onto $U_i^S$ by invariance
and put $V_R(G)=U_i^S(R^{-1}G)$. First use $(\Delta_i)_+$ in
place of $(\Delta_T)_+$ in the transformed expectation. By
Cauchy--Schwarz this part is bounded by the $L^2$ norm of the
average of $V_R$ over choices and signs, times
$\|(\Delta_i)_+\|_2=O_D(N^{-1/2})$. Square the first norm using
two independent choices. The same-group terms cost $C/(LN)$
by contraction. For different groups, given rows outside $S$,
the two arguments of the test in row $i$ have scalar correlation
$z=b^2$. The partner rows do not enter the test directly.

We use the Gaussian inequality
$\mathbb E f(X)f(Y)\le\|f\|_{1+z}^2$ for standard normal vectors
with cross covariance $z\,\mathrm{Id}$ and $0\le z\le1$.
Indeed the left side equals $\|\mathcal T_{\sqrt z}f\|_2^2$
for the Gaussian noise operator. The contraction follows by
differentiating $\log\|\mathcal T_{e^{-u}}f\|_{1+ze^{2u}}$ and
applying the Gaussian logarithmic Sobolev inequality
$\operatorname{Ent}(g^2)\le2\mathbb E|\nabla g|^2$ to
$g=(\mathcal T_{e^{-u}}f)^{(1+ze^{2u})/2}$, then by approximation
for bounded nonnegative tests. The endpoints follow directly.
Thus the conditional product expectation is at most
$C a^{2/(1+z)}$ with $a=P_i U_i^S$. By the uniform bound on $a$
and $\mathbb E a=O(N^{-1})$, the unconditional expectation is
at most $C N^{-1-(1-z)/(2(1+z))}$ with $1-z$ bounded away from zero.

For the price of changing the deletion, use
$(\Delta_T)_+\le(\Delta_i)_++(F_{-i}-F_{-T})_+$.
The last term ignores row $i$ and has norm $O_D(\sqrt{(m+2)/N})$ by
regularity. Pair it with $P_i V_R$. To compute $\|P_i V_R\|_2^2$,
use two independent fresh copies of row $i$ with all other rows
shared. The two transformed arguments now have correlation
$1-b^2<1/2$, so the same Gaussian estimate gives
$\|P_i V_R\|_2^2=O(N^{-1-1/6})$. Since $m=O(\log N)$,
this proves \eqref{rot:upper}. The exponent $\kappa$ depends only
on the fixed angle and can be chosen below $1/16$.

\subsection{Survival and a necessary condition for the full count}

Fix a game with the stated geometry. Let $M$ be the count entering $F$.
Suppose $\Delta_i\ge\eta$. Then $q+M\ge q e^{\eta N}$ and at most
$(q+M)e^{-\eta N}$ of its equilibria avoid $i$, since these survive
deletion. In the capped case at least half of $M$ therefore have
large supports and $0<x_i\le B_N/\sqrt N$. More generally suppose
at least $M e^{-\eta N/4}$ equilibria satisfy the latter coordinate
bound, allowing the full count. At least half that many have large
supports, after decreasing $\eta$ below $\gamma/2$ if needed.
Write $p_N=\exp[-C_0(1+\beta B_N)]$. Applied to these labels, the
survival bound gives probability at least $p_N/2$ that at least a
$p_N/2$ fraction of them survive, by bounding the fraction by one
and using its mean. On that event
$F(RG)\ge F(G)-\eta/4-O((1+B_N)/N)$. The same $F_{-T}$ applies
before and after, so
\[
 \Delta_T(RG)\ge \eta/2-(F_{-T}-F_{-i})_+ .
\]

When averaging over partners replace $U_i^S$ in \eqref{rot:rare} by
$(W_i)_+$, which does not depend on their choice. The cost on
any subset of $\{\Delta_i\ge\eta\}$ is
$O(\sqrt{|S|}N^{-3/2})=O(N^{-4/3})$ by the mixed projection estimate
and $\Pr(\Delta_i\ge\eta)=O(N^{-1})$. Bad geometry costs exponentially
little. Hence in the capped case the weighted mass on the intersection
with survival is at least $c p_N/N$ and reverting to $U_i^S$ costs
$O(N^{-4/3})$. The last deletion error paired with $U_i^S$ costs
$O((m+2)N^{-3/2})$ by \eqref{rot:good}. Since $p_N=N^{-o(1)}$,
this contradicts \eqref{rot:upper} and proves vanishing variance
uniformly on the regular dimensions.

To finish Theorem~\ref{rot:main}, use boundedness on the exceptional
dimensions and send $D$ to infinity. Replacing $(N/n)F$ by $Z_{n,c}$
costs at most $\gamma$ in supremum norm. Let $\gamma\downarrow0$.
On dyadic blocks discard dimensions where the variance exceeds
the square root of its block average (discard none for a zero average).
The discarded fraction tends to zero, giving the density assertion
and, by boundedness, all the stated moments.

\begin{corollary}[An obstruction requiring a shared large coordinate]\label{rot:ob}
If $N^{-1}\sum_{n=N}^{2N}\operatorname{Var} L_n(1)$ fails to vanish,
there are constants $\eta_0,c_0>0$ and infinitely many dimensions $n$
in which, with probability at least $c_0$, there are at least
$e^{\eta_0 n}$ equilibria and some row $i$ satisfies
\[
 x_i>c_0(\log n)/\sqrt n
 \quad\text{in all but at most an }e^{-\eta_0 n}
 \text{ fraction of them}.
\]
The same statement holds separately for columns.
\end{corollary}
\begin{proof}
Choose $\gamma$ small enough to preserve a positive lower bound on
the block average variance with the floor, then choose $D$ sufficiently
large. Use $B_N=b_0\log N$ in the rotation and choice of $m$, with
$b_0>0$ so small that $C_0\beta b_0<\kappa/2$.
The average variance bound gives a subsequence of regular dimensions
with variance bounded below for the uncapped $F$. The same proof,
now with $p_N\ge cN^{-\kappa/2}$, shows that on $\Delta_i\ge\eta$
the event that at least $M e^{-\eta N/4}$ equilibria satisfy the
coordinate bound has $(W_i)_+$-weighted mass $o(1/N)$. Hence its
complement within $\{\Delta_i\ge\eta\}$ has mass at least $c/N$.
Restrict to $(W_i)_+\ge\lambda$ for a small fixed $\lambda>0$,
losing at most $\lambda D/(\eta N)$ per row.
For every original game,
\[
 \rho(1-\rho)\sum_i W_i(G)^2\le\|F\|_\infty^2 .
\]
Indeed independently retain each original row with probability $\rho$
and otherwise replace it by a fresh row. The two conditional means of
$F$ given the retention decision at $i$ differ by $W_i(G)$.
The centered single-decision projections are orthogonal under this
product law. Thus only boundedly many rows can exceed the threshold.
Summing the retained masses proves a positive probability for their
union, and $N\le n\le2N$ gives the claimed constants.
\end{proof}

This proof does not control a possible concentration of the count on
strategies with a shared large coordinate. At a triple close in
direction to $(1,0,0)$ the admissible angles can indeed shrink to
zero. An orthogonal transformation fixing the constant vector maps
$(1,0,0)$ into the closed positive orthant only at a coordinate vector,
by equality of its one- and two-norms. A rotation about each equilibrium's
own payoff generally gives a different game for each label.
Sections~\ref{ep:small} and~\ref{ep:rotation} handle this dependence
by quantifying the required payoff resolution and controlling a
maximum over displacements.

\subsection{How much of the count the cutoff retains}

\begin{proposition}\label{rot:mass}
At identical payoffs let $c_n\sqrt n\to\infty$. Then for some
absolute $b>0$,
\[
 \Pr\{H_{n,c_n}\ge e^{bn}\}\to1,\qquad
 \lim_{n\to\infty} n^{-1}\log\mathbb E H_{n,c_n}
 =\lim_{n\to\infty}n^{-1}\log\mathbb E N_n(1)>.3615 
\]
(the numerical bound is computer assisted, through Theorem~\ref{th:totalcap}).
The conclusions hold even if both directions are capped.
For some $c_*>0$, Theorem~\ref{rot:main} also holds when
$B_N\to\infty$ and $B_N\le c_*\log N$, including for the two-sided cap.
\end{proposition}
\begin{proof}
The first assertion follows by retaining the cuts in the proof of Theorem~\ref{th:linendpoint}. More explicitly, fix a small design width $d$ and then a
sufficiently small fixed support fraction $p>0$ giving a positive
exponent there. In Section~\ref{sec:linear}, each active coordinate before
Euclidean normalization is proportional to $u(w)W/\sqrt p$ with
$1-d\le W\le1+d$ and $u$ proportional to $1+d\tanh w$. The common
empirical normalization cancels. Thus the largest unit coordinate
is at most $C_d/\sqrt{\lfloor pn\rfloor}$ on either side. These are
cuts on the weighted count giving the lower bound. In the proof of Theorem~\ref{th:linendpoint} an index with $r_n=1$ is
replaced by some $r_n'\in(1-1/n,1)$ with
$\Pr\{Z_{n,k}(r_n')\ne Z_{n,k}(1)\}\le1/n$, under the coupling
$B=rA+\sqrt{1-r^2}\,G$. Choose $r_n'$ so close to $1$ that in addition,
with probability at least $1-1/n$, the two games have the same
equilibrium support pairs and every unit equilibrium direction changes
by less than $1/n$ in maximum norm. This is possible because at $r=1$
every tie system is nonsingular and every off-support comparison is
strict almost surely, so for fixed $n$ the finitely many solutions
depend continuously on $r$ near $1$.
The enlarged bound still lies below $c_n$. This argument invokes the
analytic small-support theorem, independently of the scalar comparison
near zero correlation.

For the expectation, Theorem~\ref{thm:anneal-symmetric} gives a symmetric maximizer
with support fraction $p_*>0$ and direction cosine $a>1/\sqrt2$.
Under the positive spherical law the cosine is the empirical mean
of iid half normals divided by the square root of their empirical
second moment. The entropy tilt of Section~\ref{sec:direction} has density
proportional to $\exp(hz-\ell z^2/2)$ on $z>0$ with $\ell>0$,
mean $a$, second moment one and divergence $I(a)$ from the
half normal. Condition this tilt on $z\le M$ for a fixed large
$M$. Its moments and divergence converge to these values as
$M\to\infty$ by Gaussian integrability. At $k=\lfloor p_*n\rfloor$,
the law of large numbers for the two moments and the log likelihood
ratio now supplies directions near $a$ at exponential probability
cost at most $k(I(a)+\varepsilon)$ on each side, for any prescribed
cosine tolerance and $\varepsilon>0$ by choosing $M$ first. These
directions have maximum at most $2M/\sqrt k$. Insert these events
in the exact integral of Section~\ref{sec:joint}, restricting the tie to a small interval
at its optimum and using $bu=at$ for the second tie with the two
actual cosines $a,b$. Its remaining exponent is continuous there,
and the uniform polynomial lower Jacobian bound of Lemma~\ref{lem:jacbounds}
applies. Sending the tolerances to zero gives the full exponent.
The reverse inequality is immediate and the strict numerical lower
bound follows from the computer-assisted Theorem~\ref{th:totalcap}.

Finally fix the floor exponent below half the first lower bound $b$.
The normalized floor error tends to zero in $L^2$ by boundedness,
uniformly within each block. The constants in the geometric and
decorrelation estimates are now fixed. Take $C_0\beta c_*<\kappa/2$
in the proof of Theorem~\ref{rot:main}. Then $p_N\ge cN^{-\kappa/2}$
there, which still gives the contradiction. A cutoff on the second
direction is unchanged by row rotation and by zero extension.
\end{proof}

Thus this restricted count has a positive typical lower bound and
retains the whole exponential rate of the mean. It still obeys the
upper tail bound at $.3608$ of the computer-assisted Theorem~\ref{th:totalcap} by inclusion. These
statements do not imply that removing the cutoff has negligible
cost in the expected logarithm.

\subsection{A finite obstruction to concentration at common payoffs}\label{sec:pin}
The deletion estimate has a second consequence for the full count.
We specify a regularity condition on dimensions used later in
Section~\ref{ep:rare} and show what a failure of concentration along
such dimensions would force in a fixed square submatrix.

Fix $\gamma\in(0,1)$, $r=1$, $F_n=\log(e^{\gamma n}+N_n)$ and $f=F_n/n$. For this subsection call a sequence of dimensions regular for fixed deletions if for every fixed $h\ge1$ the quantities $\mathbb EF_n-\mathbb EF_{n-h}$ are bounded above along the sequence. The bounds may depend on $h$. Regularity is available on sets of arbitrarily large lower density. Indeed, \eqref{eq:vupsize} bounds the one-step increments below by $-C_\gamma$, and the mean of the increments up to any dimension is bounded. After adding $C_\gamma$, remove the dimensions where the sum of the last $h$ increments exceeds $D h 2^h$ for any $h<n$. Markov's inequality gives an upper density at most $C_\gamma'/D$ for the removed set.

\begin{proposition}\label{prop:pin}
Along a regular sequence, if $\operatorname{Var}(f)$ stays bounded below by a positive constant, then there are $d,B<\infty$ and $c>0$ such that for every sufficiently large dimension in the sequence,
\[
 \operatorname*{ess\,sup}_{z\in[-B\sqrt{\log n},B\sqrt{\log n}]^{d\times d}}
 \big\{\mathbb E[f\mid A_{[d],[d]}=z]-\mathbb Ef\big\}>c.
\]
The conditional excess is bounded below by $-C_d/n$ almost everywhere on the entire block space. In particular if the displayed upper excess tends to zero for every fixed $d,B$ over all dimensions, then $\operatorname{Var}(f)$ tends to zero in natural density.
\end{proposition}

\begin{proof}
Delete $h$ rows and $h$ columns and write $g=F_{n-h}/n$ for the remaining game. For any subset $U$ of cells in the intersection of the deleted rows and columns,
\begin{equation}\label{eq:pinloss}
 \mathbb E[(g-f)_+\mid A_U]\le C_h/n.
\end{equation}
Indeed the proof of \eqref{eq:vupsize} bounds the expected positive loss by following the surviving old labels. Those labels use none of the conditioned cells, even in their outside tests. The smaller floor only decreases the loss. Regularity gives $\mathbb E|f-g|\le C_h/n$ and the asserted conditional lower bound. Resampling one entire row $i$ gives $f^{(i)}$ sharing such a deleted game with $f$, hence $\mathbb E|f-f^{(i)}|\le C_1'/n$, and similarly for columns.

Write $f=\sum_E f_E$ for its orthogonal product decomposition over cells. Each $f_E$ depends only on the cells in $E$ and integrates to zero in any one of them. Write $V(E)$ for the set of row and column indices touched, keeping the sides distinct, and $v(E)=|V(E)|$. By the row and column resampling estimates and boundedness,
\[
 \sum_E v(E)\|f_E\|_2^2\le C.
\]
Thus if the variance stays positive, some fixed $D$ captures a positive amount of variance on $0<v(E)\le D$. Put $H_i=\sum_{E:\,i\in V(E),\ v(E)\le D}f_E$, with $i$ a row. The captured variance is bounded by
\begin{align*}
 \sum_i\mathbb E[(f-f^{(i)})H_i]
 &\le \Big(\sum_i\mathbb E|f-f^{(i)}|^{4/3}\Big)^{3/4}
       \Big(\sum_i\mathbb E H_i^4\Big)^{1/4}
 \le C\Big(\sum_i\mathbb E H_i^4\Big)^{1/4}.
\end{align*}

Choose $d=D$ and $B$ sufficiently large depending on $D$. Suppose on a subsequence the displayed excess in the proposition is bounded above by $o(1)$. The same upper estimate holds for conditioning on any subset of a $D$ by $D$ block within the box by integrating the remaining entries, using boundedness off the box. For every nonempty $E$ with $v(E)\le D$ and $U\subseteq E$,
\begin{equation}\label{eq:pinbessel}
 \mathbb E[f_E^2\mid A_U]\le C_D n^{-v(E)+v(U)}
 \begin{cases} 1,& U=\varnothing,\\ o(1),&U\ne\varnothing,\end{cases}
\end{equation}
almost everywhere within the box. For empty $U$ this follows by symmetry, counting embeddings and orthogonality. Otherwise delete $D$ rows and columns covering $V(U)$. For any $W\subseteq U$, \eqref{eq:pinloss} and the conditional upper estimate give $\mathbb E[(f-g)^2\mid A_W]=o(1)$ there. With $A_U$ fixed, project $f-g$ onto the exact cell sets $E'\setminus U$ in the remaining product space, for distinct images $E'$ of $E$ under permutations fixing $V(U)$ pointwise. Applying the centering operators in all cells of $U$ to those projections gives $f_{E'}$, since $g$ ignores $U$. Expand the centering as at most $2^{|U|}$ terms. By Jensen's inequality and orthogonality the sum over $E'$ of the conditional squared norms is bounded by $2^{|U|}\sum_{W\subseteq U}\mathbb E[(f-g)^2\mid A_W]=o(1)$. There are at least $c_D n^{v(E)-v(U)}$ images with equal conditional norms, proving \eqref{eq:pinbessel}.

Expand $\sum_i\mathbb EH_i^4$ into quadruples $E_1,\ldots,E_4$ with a common distinguished row. A cell used just once gives zero. There are boundedly many incidence patterns, each with $O_D(n^v)$ embeddings for $v=|\bigcup_j V(E_j)|$. Let $T$ denote the cells used at least three times. Fix their values, then integrate the remaining cells. Each remaining variable occurs twice, so iterated Cauchy--Schwarz bounds the absolute integral by $\prod_{j=1}^4 G_j$ where $G_j^2=\mathbb E[f_{E_j}^2\mid A_{T\cap E_j}]$. If $T$ is empty this costs $O_D(n^{-\sum_j v(E_j)/2})=O_D(n^{-v-1})$ because the distinguished row occurs four times.

Otherwise restrict all cells of $T$ to the box. The discarded contribution is $o(n^{-v})$ by Gaussian tails and $|f_E|\le 2^{|E|}\|f\|_\infty$. Apply Cauchy--Schwarz between the pairs $(1,2)$ and $(3,4)$. For a pair $(j,k)$ let $U=T\cap E_j\cap E_k$. Conditional on $A_U$ the two factors $G_j^2,G_k^2$ are independent. Bound the conditional mean of the first by \eqref{eq:pinbessel}, then integrate the second unconditionally. This gives
\[
 \mathbb E[\mathbf1_{\rm box} G_j^2G_k^2]
 \le C_D n^{-v(E_j)-v(E_k)+v(U)}
 \begin{cases}1,&U=\varnothing,\\o(1),&U\ne\varnothing.\end{cases}
\]
At least one pair shares a cell of $T$. Every vertex touching $T$ occurs in both pairs, contributing at least one to each pair's exponent of decay. Every other vertex occurs at least twice without any deduction. Taking square roots gives $o(n^{-v})$ per embedding. Hence $\sum_i\mathbb EH_i^4=o(1)$, a contradiction. The density conclusion follows by restricting to regular sets of arbitrarily large lower density.
\end{proof}

\section{Small perturbations at identical payoffs}\label{ep:small}

Keep $G=A=B$. To remove the cutoff of Theorem~\ref{rot:main}, we
first bound the fraction of labels whose active equations or
incentive inequalities are sensitive to a small payoff perturbation.
We need a Gaussian estimate in which the number of tests per label
may grow with the dimension.

\begin{lemma}[Growing Gaussian tests]\label{ep:smallval}
Fix $\gamma,\lambda>0$. Let $Z$ be a standard Gaussian vector of
arbitrary finite dimension. Write $f(Z)=\sum_a w_a(V_a^\top Z)$
where each $V_a$ is an orthonormal frame and $0\le w_a\le1$ is
measurable. For each frame at most $e^{\gamma n/3}$ others, including
itself, may fail $\|V_a^\top V_b\|_{\rm op}\le1-\lambda$. Suppose
$\mathbb E f\ge e^{2\gamma n/3}$ and that the dimension of each frame
plus the squared radius of a ball centered at zero containing the
corresponding test is at most $n^{40\eta}$. For all sufficiently small
fixed $\eta>0$ depending on $\lambda,\gamma$ and all large $n$,
\[
 \Pr\{f<e^{-\sqrt n}\mathbb E f\}\le e^{-n^{16\eta}}.
\]
\end{lemma}

\begin{proof}
We adapt the circle argument for \eqref{eq:vsmall} to growing frames. Put $W=f/\mathbb E f$,
$X(s)=W(Z\cos s+Z'\sin s)$ for an independent copy $Z'$.
Delete exceptional pairs from the kernel $\mathbb EX(0)X(s)$. On
the real line this costs at most $e^{-\gamma n/3}$ since the second
test is at most one. For the other pairs, the joint normal density
has identity diagonal covariance blocks and off-diagonal block
$\cos(s)V_a^\top V_b$. On a fixed strip about the real line the
inverse has bounded norm and the absolute inverse square root of the
determinant is at most the exponential of a constant times the total
frame dimension. Choose the change from the real covariance smaller
than $\lambda/2$ and take the analytic branch positive on the real
line. The density divided by the two standard densities on the test
balls has absolute value at most $\exp(C_\lambda n^{40\eta})$.
Integration and summation give the same bound for the retained kernel.

Write $A=n^{41\eta}$ and $u=\sqrt n$. The Fourier truncation $P$ of
$X$ through degree $n$ obeys, on a smaller strip of half-width $a$,
\[
 \sup_{s\in\mathbb R}\mathbb E|X(s)-P(s)|^2\le e^{-c n},
 \qquad \mathbb E\sup_{|\Im s|\le a}|P(s)|^2\le e^A .
\]
Indeed stationarity identifies the expected squared Fourier
coefficients with those of the kernel. Shift the contour on the
retained kernel and use the real error on the first $2n+1$ coefficients.
For the first estimate subtract their sum from the kernel at zero.
For the second sum their square roots with weights $e^{a|j|}$,
taking $a$ small in terms of the strip and $\gamma$.

For any fixed $C_0$, the probability of $X(0)\ge1/4$ and a circle
fraction at least $e^{-C_0 A}$ with $X(s)\le e^{-u}$ is at most
$e^{-c n^{1/4}}$. Indeed outside an exception of that order the strip
supremum of $P$ is at most $\exp(n^{1/4})$ and its error is at most
$e^{-u}$ at zero and off a circle fraction $\tfrac12 e^{-C_0 A}$,
by Markov's inequality. Divide the circle into $J$ equal intervals
of length $l<a/8$, with $J$ fixed. In one of them $|P|\le e^{-u/2}$
on a fraction at least $q=\tfrac12 e^{-C_0 A}$. Whenever
$|P|\le e^{-b}$ on such a fraction, choose $m=\lfloor b/(C_1 A)\rfloor$
nodes separated by $lq/(3m)$ there by successive deletion.
Lagrange interpolation on that interval and its successor gives
\[
 |P|\le m(6m/q)^m e^{-b}+\exp(n^{1/4})(2l/a)^m
       \le \exp[-b/(2C_1 A)]
\]
for $C_1$ sufficiently large and $n^{1/3}\le b\le u$,
by Cauchy's derivative estimate and the real interpolation remainder.
Take $41\eta(J+2)<1/7$. Starting from $u/2$ the bound iterates
round the circle and contradicts $X(0)\ge1/4$.

Finally take $D=\lceil e^{10 A}\rceil$ independent copies $H_j$ of $Z$
and set $Y(x)=W(\sum_j x_j H_j)$ on the unit sphere in dimension $D$.
Write bars for normalized sphere averages. For fixed $x,y$ the Hermite
expansion bounds $|\operatorname{Cov}(Y(x),Y(y))|$ by
$|x\cdot y|\operatorname{Var}W$. Hence $\operatorname{Var}\bar Y
\le 2e^A/\sqrt D$ and $\mathbb E\overline{Y^2}\le 2 e^A$.
Outside probability $O(e^{-A})$, $\bar Y\ge1/2$ and
$\overline{Y^2}\le e^{3 A}$, so at least $e^{-4 A}$ of the sphere has
$Y\ge1/4$ by Cauchy--Schwarz. If a fraction at least $e^{-A}$
has $Y\le e^{-u}$, draw a uniform orthonormal pair $(x,y)$.
Given $x$, the expected low fraction on $x\cos s+y\sin s$ is
at least $c e^{-A}/\sqrt D$, by the bound $C\sqrt D$ on the sphere's
polar angle density. Thus the chance that the fraction is at least
half this bound is at least half the bound. Requiring also a high
starting point gives probability at least $e^{-12 A}$.
Unconditionally the circle has the law of $X$. The preceding estimate
with $C_0=8$ excludes this case outside probability
$e^{12 A-c n^{1/4}}$. Averaging the low fraction proves the assertion.
\end{proof}

\subsection{A relative margin bound in the identical-payoff game}\label{ep:margin}

Write $p,q$ for probability vectors, $v=p^\top Gq$, $I,J$ for their
supports of common size $k$ and $P$ for orthogonal projection off the
constant on either support. Set
\[
 C=P G_{IJ}P:\mathbf1_J^\perp\longrightarrow\mathbf1_I^\perp .
\]
An interior margin is a positive active probability on either side,
or the least singular value of $C$ on these contrast spaces. The
exterior margins are $v-G_{iJ}q$ and $v-p^\top G_{Ij}$ for unused
rows and columns respectively. In formulas on the supports, vectors
are restricted to their active entries.

\begin{theorem}[Relative robustness]\label{ep:robust}
Fix $\gamma>0$ and $\delta>0$, and put $Q=e^{\gamma n}+N_n(1)$.
There is $\eta_0>0$ depending on $\gamma,\delta$ such that for every
fixed $0<\eta\le\eta_0$ and every fixed $K>0$ there is $C$, depending
on $\gamma,\delta,\eta,K$, with the following property. For all
$n\ge1$, except with probability at most $Cn^{-K}$, the number of
equilibria of size $k\ge\delta n$ with any margin below
$\exp(-n^{1-\eta})$ is at most $Q\exp(-n^{1-\eta}/8)$.
There is no regular-dimension restriction.
\end{theorem}
This is the case $r=1$ of \cite[Theorem~3.1]{concentration}, which holds uniformly in $-1\le r\le1$ with failure probability $\exp(-\Omega(n^{9\eta}))$.

\begin{proof}
Write $a=n^{-\eta}$, $b=n^{-8\eta}$, $c=n^{-12\eta}$ and
$s=e^{-bn}$. Take $\eta<1/200$ sufficiently small for the Gaussian
small-value estimate used below. Throughout, high probability
means a complement of probability $O_K(n^{-K})$ for every fixed $K$.
Constants may depend on $\gamma,\delta$. We can decrease $\delta$
so that the number of support pairs below $\delta n$ is at most
$e^{\gamma n/4}$. We call the others large.

First, the number of large labels with an exterior margin below
$e^{-bn/2}$ is at most $Qe^{-bn/4}$ with high probability. Indeed,
after deleting one action, every equilibrium avoiding that action
is a label of the reduced game. Given this game the fresh score
against its opponent probability vector has Gaussian density at most
$\sqrt{n/(2\pi)}$. Divide the number in the specified interval by the
reduced count with the same floor, then use conditional expectation and
Markov's inequality. The reduced denominator is at most $Qe^{bn/16}$
simultaneously for all single deletions with high probability by the
moment bounds for the loss in the logarithm under a single addition
in Section~\ref{rot:reg}. Summing over the $2n$ actions gives the assertion.
For the final bound on exterior margins use the same argument with
$a$ in place of $b$. We refer to labels passing the first exterior
cutoff as eligible.

\paragraph{Uniform geometry.}
Use the singular decomposition on the two contrast spaces, and let
$U,V$ be the left and right frames for singular values at most
$e^{-cn}$, with diagonal matrix $\Sigma$. Write $m$ for their number
and $D_0$ for the inverse on the remaining singular spaces, extended
by zero on the weak space and the constants. Thus
\[
 C^{-1}=D_0+V\Sigma^{-1}U^\top,\qquad \|D_0\|\le e^{cn}.
\]
Let $X,Y$ be the active coordinates of $p,q$ respectively smaller
than $e^{-bn/2}$. With high probability, simultaneously on all large
equilibrium labels,
\begin{equation}\label{ep:geometry}
 \|G\|\le C_0\sqrt n,\quad m\le C_0 c^{-1/2},\quad
 |X|+|Y|\le C_0/b,\quad \|p\|+\|q\|\le C_0/\sqrt n .
\end{equation}
All geometric estimates below use unconditioned active submatrices
before applying the equilibrium tests.

Indeed in orthonormal contrast bases $C$ is an iid standard Gaussian
square. If it has $h$ singular values below the threshold, select $h$
rows of the corresponding right frame maximizing absolute minor.
The inverse of that minor has norm at most $n$ since expressing each
frame row in the selected rows uses coefficients bounded by one
(Cramer's rule). Project the selected $h$ columns of $C$ orthogonally
off all other columns. Their projected operator norm must then be at
most $n e^{-cn}$. For each fixed choice the projected matrix in
orthonormal coordinates is iid Gaussian of size $h$ by $h$. The
probability is at most $(C_1 n e^{-cn})^{h^2}$. Taking
$h=\lceil C_2 c^{-1/2}\rceil$ and summing over selections and
labels proves the assertion. Also, either unit strategy is marginally
a Haar line by the one-sided contrast equations. Represent it by
normalizing a Gaussian vector of length at most $C_2\sqrt n$ off
an exponentially small exception. A specified set of $h$ probabilities
below $e^{-bn/2}$ forces $h$ independent Gaussian entries below
$C_2 n e^{-bn/2}$ in absolute value. The same union bound with
$h=\lceil C_2/b\rceil$ works. The last bound in \eqref{ep:geometry}
follows by positivity and the spread property proved next.
The operator norm estimate follows from Gaussian sphere nets.

For any specified active index set $R\subset I$ of size at most
$t=\lceil n^{9\eta}\rceil$, consider the two spaces
\begin{align}
 \mathcal L&=\operatorname{span}\{p,U,D_0^\top e_j\ (j\in Y)\},\nonumber\\
 \mathcal R&=\operatorname{span}\{\mathbf1_J,q,V,D_0 e_i\ (i\in X\cup R)\}.
 \label{ep:frames}
\end{align}
Vectors in the right space are padded by zero outside $J$.
Fix $d>0$ small relative to $\delta,\gamma$. With high probability
every unit vector in either space has norm at least $\xi>0$ on
\emph{each} subset of $\lceil dn\rceil$ coordinates within its support
side. This holds for all labels, all sets of the indicated sizes and
all weak ranks in \eqref{ep:geometry}. To see this, prescribe $X,Y,R$
and use the $m$ least singular directions for each prescribed $m$.
The spaces, enlarged to include the corresponding constant, are
invariant in law under orthogonal changes fixing that constant, by
left and right invariance of the Gaussian matrix. Here $p,q$ before
positivity testing are the unique solutions of the tie equations
with coordinate sum one. The contrast part of each enlarged space
is therefore Haar given its dimension, which is $O(n^{9\eta})$.

For detail, fix a unit linear combination of the normalized constant
and a Haar orthonormal contrast frame. If its contrast coefficient
norm is below $\sqrt d/4$, the norm on any such subset is at least
$\sqrt d/2$. Otherwise its random part is a multiple of a standard
contrast Gaussian divided by its length. Discard lengths above
$C_3\sqrt n$ at arbitrarily large exponential rate. Project on the
contrasts within the subset, eliminating the constant. Failure at
threshold $2\xi$ requires a Gaussian ball of dimension
$\lceil dn\rceil-1$ and radius $8\xi C_3\sqrt{n/d}$, of probability
at most $(C_d\xi)^{\lceil dn\rceil-1}$. A net of mesh $\xi$ costs
$e^{o(n)}$. Choose $\xi$ sufficiently small and take the union bound.
In particular at least $k-\lceil dn\rceil$ coordinates of each unit
vector have magnitude at least $\xi/\sqrt n$, proving the probability
norm assertion above.

We will use separated Gaussian tests on the spaces $\mathcal R$.
Two large equilibrium labels with column supports differing by at
least $\lceil dn\rceil$ in either direction have cross projection
norm bounded away from one by the spread property. There is at most
one equilibrium per column support $J$ in a generic common-payoff game.
In fact such a pair is a saddle point for the row maximizer and
column minimizer on the game restricted to $J$. All saddle points of
that game can be crossed, by the two saddle inequalities. An optimal
row strategy paired with the first $q$ must use only the strictly
exposed active rows $I$, and must tie on every column of $J$ because
$q$ has full support there. Invertibility of $C$ forces the same
$p$. Then positivity on $I$ forces the same row ties and the same
$q$. Hence the number of unseparated neighbors per label is at most
$(\sum_{j\le\lceil dn\rceil}\binom nj)^2\le e^{\gamma n/4}$
for $d$ sufficiently small.

\paragraph{A random set of perturbed rows.}
Choose a uniform $t$-subset $T$ of the $n$ rows independently of $G$.
Use $R=T\cap I$, let $E$ insert coordinates from $R$ into $I$, and
write $p_R=E^\top p$, $U_R=E^\top U$. Call a label covered when
\begin{equation}\label{ep:cover}
 \|E^\top z\|\ge \frac{\xi}{2\sqrt n}\|z\|\qquad(z\in\mathcal L).
\end{equation}
Each large label fails coverage with probability at most
$e^{-\Omega(t)}$ given good $G$. Indeed, apply the last coordinate
bound to a net of mesh $\xi/(2\sqrt n)$, of size
$\exp(O(n^{8\eta}\log n))$, and sample without replacement. Thus
in any fixed collection determined before drawing $T$, at least
half are covered with high probability by Markov's inequality.

Refresh the rows in $T$ by
\[
 G'_{T}=\sqrt{1-s^2}\,G_T+sZ,\qquad
 H=Z-\frac{s}{1+\sqrt{1-s^2}}G_T,
\]
where $Z$ is independent standard Gaussian. Other rows stay unchanged.
Then $(G,G')$ is exchangeable and $G'-G$ equals $sH$ in those rows.
We show that for each covered eligible large label there is a
sufficient test for retaining its supports in $G'$, on the additional
event $\|H\|\le n^2$. Its conditional Gaussian probability is at least
$e^{-an/100}$ and it uses only the projections of the independent rows
of $Z$ onto $\mathcal R$, with combined projection norm at most
$n^{11\eta}$. The norm event itself has exponentially small failure
probability and is imposed only after counting tests.

\paragraph{Exact finite-dimensional equations.}
Temporarily write $H$ for $H_{R,J}$. Seek new strategies
$p+s f,q+s g$ with contrast increments $f,g$. Define
\[
 W=HV,\quad B=\mathrm{Id}+sHD_0E,\quad
 M=\Sigma+sU_R^\top B^{-1}W .
\]
When the indicated matrices are invertible, we obtain the exact equations
\begin{align}
 M w&=-U_R^\top B^{-1}Hq,&
 z&=B^{-1}(Hq+sWw),&g&=-D_0Ez+Vw,\nonumber\\
 M^\top h&=-W^\top B^{-\top}p_R,&
 u&=B^{-\top}(p_R+sU_R h),& f&=-D_0^\top H^\top u+Uh .
 \label{ep:woodbury}
\end{align}
Indeed $z=H(q+sg)$ and $u=E^\top(p+s f)$, and the projected
tie equations are $Cg=-PEz$ and $C^\top f=-PH^\top u$.
Resolving their strong and weak components gives
\eqref{ep:woodbury}, including the terms involving $B^{-1}$.
Empty weak blocks are omitted. This form retains the feedback of
the strong part into a weak equation even when $\|\Sigma^{-1}\|$
is arbitrarily large.

\paragraph{Building the test.}
Take $f_*=n^{-20}P\mathbf1_X$, $g_*=n^{-20}P\mathbf1_Y$,
$\bar h=U^\top f_*$, $\bar w=V^\top g_*$. By \eqref{ep:cover}
there is a vector $\bar z$ of norm at most $n^{-16}$ such that
\[
 \langle l,E\bar z\rangle=\langle l,-C g_*\rangle
       \quad(l\in\mathcal L).
\]
Indeed the map on the left onto the dual of $\mathcal L$ has a right
inverse of norm at most $2\sqrt n/\xi$. Thus
$U_R^\top\bar z=-\Sigma\bar w$ and
$-D_0 E\bar z+V\bar w$ agrees with $g_*$ on $Y$.
Also the matrix $[U_R,p_R]$ has least singular value at least
$n^{-2}$. Before restriction this follows with a bound of order
$n^{-1/2}$ from the component of $p$ on the normalized constant
and $\|p\|=O(n^{-1/2})$, then use \eqref{ep:cover}.
Consequently there exists $W_*$ of Frobenius norm at most $n^{-3}$
with
\[
 U_R^\top W_*=n^{-6}\mathrm{Id},\qquad p_R^\top W_*=0 .
\]
All constructions can use minimum-norm solutions.

We describe three successive restrictions on the Gaussian projections.
For estimating probability we may first take $H$ standard normal.
On the test ball the true conditional density ratio is $1+o(1)$
uniformly since the projected shift has norm at most $s n^2$.
The independent parts used are
$H_0=H(P-VV^\top)$, $W=HV$ and $H\mathbf1_J/\sqrt k$,
all projected within $\mathcal R$.
All vector tolerances below are Euclidean, and matrix tolerances
are Frobenius.
\begin{enumerate}
\item In the space $\mathcal A=\operatorname{span}\{D_0 e_i:i\in X\}$
require $H_0^\top p_R$ to agree after projection with
$-C^\top f_*$ to within $e^{-2cn}$. The standard deviation on this
space is $\|p_R\|\ge n^{-2}$ and the center after standardization
has norm at most one. Bound the norm of the whole tested projection
of $H_0$ by $n^{10\eta}$. This extra bound costs at most a factor
two since there are $O(n^{18\eta})$ independent coordinates before
the restriction and the remaining orthogonal directions stay
standard. The cost in negative log probability is at most
$2cn|X|+O(n^{18\eta}\log n)$. Now $B$ is fixed and
$\|B-\mathrm{Id}\|\le s n^2e^{cn}$.

\item Require
\[
 \|W-W_*\|\le n^{-12},\qquad
 \|W^\top B^{-\top}(p_R+sU_R\bar h)+\Sigma\bar h\|
            \le s n^{-100}.
\]
The vector multiplying $W^\top$ has norm at least $n^{-2}/2$.
The residual at $W_*$ is smaller than every inverse power of $n$,
since $\|\Sigma\|\le e^{-cn}$ and $s e^{cn}$ is superpolynomially
small. Thus a center within $n^{-13}$ of $W_*$ makes the residual zero.
Restricting $m$ orthogonal scalar projections with radius $s n^{-101}$
and the other coordinates in a ball of radius $n^{-14}$ around this
center costs at most $bnm+O(n^{18\eta}\log n)$ in negative log
probability. These radii refer to the combined norm in each subspace.
Now $\|M^{-1}\|\le 2n^6/s$ since
$\|U_R^\top B^{-1}W-n^{-6}\mathrm{Id}\|\le 2n^{-12}$ and
$\Sigma$ is nonnegative. Hence $\|h-\bar h\|\le 2n^{-94}$.

\item With $z_*=B^{-1}(Hq+sW\bar w)$ require
\[
 \|z_*-\bar z\|\le e^{-2cn},\qquad
 \|U_R^\top(z_*-\bar z)\|\le s n^{-100}.
\]
The free Gaussian vector $H\mathbf1_J/\sqrt k$ enters $Hq$ with
coefficient $1/\sqrt k$. Its center making $z_*=\bar z$ has norm
$O(n^{10\eta})$ by $\|q\|=O(n^{-1/2})$ and the preceding bounds.
In $z_*$ coordinates take radii $s n^{-101}$ on the span of $U_R$
and $e^{-2cn}/2$ on its orthogonal complement. The change of
variables to the free Gaussian has all singular values between
$\sqrt k/2$ and $2\sqrt k$. The negative log probability cost is at
most $bnm+2cnt+O(n^{20\eta}+n^{18\eta}\log n)$.
Equation~\eqref{ep:woodbury} now gives
$\|w-\bar w\|\le 2n^{-94}$ and $\|z-\bar z\|\le 2e^{-2cn}$.
\end{enumerate}

The cost bounds follow by multiplying ball volumes by the minimum
Gaussian densities there. Their sum is $o(an)$ because
$bm=O(n^{-2\eta})$ and $ct=O(n^{-3\eta})$.
If all rows of $T$ are used in the frame, bound the remaining
independent projections by $n^{10\eta}$ in combined norm at another
factor of at most two. This proves the stated test probability and
radius bounds. The dimension of the frame is $O(n^{18\eta})$.

To verify the test, we have
$\|u-p_R\|\le s n^4e^{cn}$, so on $\|H\|\le n^2$ the projection
restriction in the first step gives, for $i\in X$,
\[
 |f_i-(f_*)_i|
 \le 2n^{-94}+e^{-cn}+s n^6e^{2cn}.
\]
Here $D_0^\top C^\top$ projects onto the strong left space.
The analogous error on $Y$ for $g$ is at most $2n^{-94}+2e^{-cn}$.
Both target increments on their specified coordinates are at least
$n^{-20}/2$. Also $\|f\|+\|g\|\le n^5 e^{cn}$, so all remaining
active probabilities and all unused inequalities retain their
strict signs, since their margins are at least $e^{-bn/2}$ and
even a fixed polynomial times $s e^{cn}$ is smaller. The supports
therefore survive as exact equilibria.

\paragraph{Forward transfer and the reverse test.}
We make explicit a probability estimate used in the last union bound.
All the arguments thus far apply to rectangular subgames of dimensions
$n-O(1/b)$ by $n-O(1/b)$ with the same scales and floor, with
$\exp(-\Omega(n^{9\eta}))$ failure probability. For the single-deletion
estimate at the start of the proof this stronger version follows by
applying Lemma~\ref{ep:smallval} to the fresh outside inequalities.
Indeed if the reduced denominator exceeds $2e^{\gamma n}$ there
are at least a fixed fraction of it in large labels. Test the fresh
standard Gaussian projection on the unit opponent direction on a
unit interval lying between one and two below the tie against that
direction. These unit ties are bounded by $\|p\|\,\|G\|$ or $\|q\|\,\|G\|$,
hence by $C_0^2$ on \eqref{ep:geometry}. The frames are separated by the spread and uniqueness
argument above, exchanging sides as needed. The resulting mean
is at least a fixed fraction of the reduced denominator, so the log
loss is at most $\sqrt n+O(1)$ off an exception of probability
$e^{-n^{16\eta}}$ and bad geometry. Below the threshold the floor
suffices. This also proves that the denominator $Q_{\rm sub}$ after
any prescribed $O(1/b)$ deletions satisfies
\begin{equation}\label{ep:sub}
 Q_{\rm sub}\le Q\exp(O(\sqrt n/b))
\end{equation}
simultaneously for all such deletions, since their number and the
number of intermediate steps together are at most
$\exp(O(n^{8\eta}\log n))$.

For any collection of at least $e^{3\gamma n/4}$ eligible large
labels specified given $G$, half or more are covered except with
probability $e^{-\Omega(n^{9\eta})}$. Apply
Lemma~\ref{ep:smallval} conditionally on $G,T$ to their tests.
The frames are direct sums of copies of $\mathcal R$ on $T$,
preserving the cross projection bound. Their dimensions plus squared
radii are at most $n^{40\eta}$, and the sum of the test probabilities
is at least half the original collection size times $e^{-an/100}$.
Hence except with probability $e^{-\Omega(n^{9\eta})}$ at least an
$e^{-an/50}$ fraction of the original collection survive and are
covered. Here and below this assertion is for each specified
collection, with no union over arbitrary choices of it.

Put $Q'=e^{\gamma n}+N(G')$. Applying this result first to all
eligible large labels if $Q>2e^{\gamma n}$, and using the floor
otherwise, gives $Q'\ge Qe^{-an/40}$ with the same probability
guarantee. The exterior estimate ensures enough eligible labels.
Exchangeability therefore gives $Q'\le Qe^{an/40}$ with the same
guarantee. All these statements use the actual counts in the relevant
rectangle.

Condition on $G',T$ instead. Each perturbed row of $G$ now has
independent Gaussian noise with standard deviation $s$. For any
specified large support pair the probability that it was covered
in $G$, satisfied the geometric bounds and had an interior margin
below $e^{-an}$ as an equilibrium is at most
\begin{equation}\label{ep:reverse}
 n^{O(1)}e^{-an}/s .
\end{equation}
To see this, use the following three tests, taking a polynomial union
over choices of the indices. All linear equations below concern $G$.

\begin{enumerate}
\item If $C$ has such a small singular value then some unit left
singular vector in $U$ has a coordinate of magnitude at least $n^{-2}$
on a row $l\in R$, by coverage. Subtract a fixed active row outside
$R$ from all the other active rows and project these differences
off $\mathbf1_J$. The row difference at $l$ is within $n^2e^{-an}$
of the span of the other differences, by the singular relation and
the zero sum of the left singular vector. Project onto one unit
normal to those other differences in the column contrast space.
After conditioning on every other row the resulting scalar has
standard deviation $s$.

\item If $p_i<e^{-an}$, choose $l\in R$ with $p_l\ge n^{-3}$ by
coverage of $p$. Then $l\ne i$. Project the active rows onto column
contrasts and take a unit normal there to all rows except $l,i$.
Since the $p$-weighted sum vanishes, the projection of row $l$ is
at most $n^3 e^{-an}\|G\|$ in absolute value. The same conditional
test applies.

\item If $q_j<e^{-an}$, the vector $(C^{-1})^\top P e_j$ belongs
to $\mathcal L$, since $j\in Y$. It has norm at least
$\|P e_j\|/\|C\|$. Coverage therefore gives a coordinate of
magnitude at least $n^{-3}$ at some $l\in R$. Condition on all data
except the component of that row along $\mathbf1_J/\sqrt k$.
The contrast matrix $C$ stays fixed. The equation $P G_{IJ}q=0$
with $\mathbf1_J^\top q=1$ makes $q_j$ affine in this scalar, with
slope $-e_j^\top C^{-1}P e_l/\sqrt k$. The variance of the scalar
is $s^2$, giving \eqref{ep:reverse} by the bound on this slope.
\end{enumerate}

Apply \eqref{ep:reverse} only to the list of equilibria of $G'$.
By Markov's inequality the number on that list which were covered
large equilibria with the indicated small interior margin in good
$G$ is at most $Q'e^{-an/2}$ except with probability at most
$e^{-an/3}$ for large $n$. If more than $Qe^{-an/3}$ eligible
large labels of $G$ had such a margin, this collection would exceed
$e^{3\gamma n/4}$. Its forward transfer would put at least
$Qe^{-an/3-an/50}>Q'e^{-an/2}$ such labels on the list, a
contradiction on the simultaneous good event. This proves the
$Qe^{-an/3}$ bound in each rectangle off an exception of size
$e^{-\Omega(n^{9\eta})}$. The conclusion concerns the original game
alone, so integrating out the auxiliary randomization preserves the
failure bound.

\paragraph{Removing eligibility.}
Uniformly for all large equilibrium labels there are only $O(1/b)$
exterior margins below $e^{-bn/2}$, with exponentially high
probability. Given the active matrix these unused tests use disjoint
independent entries. The probability for $h$ specified tests is at
most $(C\sqrt n e^{-bn/2})^h$, so use $h=\lceil C_4/b\rceil$
with $C_4$ large and take the union bound. Delete those unused actions
for each label. Its interior margins persist, and all its remaining
exterior margins pass the cutoff. The bound in the preceding paragraph
holds in every such subgame by the union bound since
$n^{8\eta}\log n=o(n^{9\eta})$. Summing the bounds and using
\eqref{ep:sub} costs a factor
$\exp(O(n^{8\eta}\log n+\sqrt n/b))=e^{o(an)}$.
Adding the original exterior estimate at scale $a$ completes the
proof.
\end{proof}

\section{Removing the strategy cutoff in density}\label{ep:rotation}
To address the obstruction in Corollary~\ref{rot:ob}, we change the
center of rotation. A rotation about the payoff of a given equilibrium can split a
large weight among several actions. It gives a different game for
each payoff. We use the resolution in Theorem~\ref{ep:robust},
a maximal inequality in the row means and a test that sees only
the centered part of one row.

\begin{theorem}\label{ep:density}
At identical payoffs,
\[
 \lim_{N\to\infty}\frac1N\sum_{n=N}^{2N}
        \operatorname{Var} L_n(1)=0.
\]
Consequently $L_n(1)-a_n(1)\to0$ in all finite $L^p$ along one
set of dimensions of natural density one. The count includes
all equilibria, with no restriction on either strategy.
\end{theorem}

We first give two analytic estimates. Constants may depend
on a fixed dimension of rotation, never on $n$.

\subsection{A maximal bound for a payoff-dependent displacement}

Let $k\ge3$ be fixed, $\mathbf e\in\mathbb R^k$ the vector of ones
and $R$ Haar distributed on the orthogonal group $O(k)$. Let
$q_R=R^\top\mathbf e-\mathbf e$. For a measurable function $f(R,z)$
of finite squared integral in $dR\,dz$ set
$Af(z,v)=\int f(R,z+v q_R)\,dR$. Use Lebesgue measure
for $z,v$. Let $\psi$ be a nonnegative smooth density supported in
$[-1,1]$ and $\psi_b(v)=b^{-1}\psi(v/b)$ for $0<b<1/2$. Then
\begin{equation}\label{ep:max}
 \int_{\mathbb R^k}\sup_{|v|\le C}
   |(\psi_b *_v Af)(z,v)|^2\,dz
 \ \le\ C_{k,C,\psi}\log(2/b)\int |f(R,z)|^2\,dz\,dR .
\end{equation}
Indeed for fixed nonzero horizontal frequency $\xi$, the scalar
$q_R\cdot\xi$ has density bounded by $C_k/|\xi|$ and support in
$[-2\sqrt k|\xi|,2\sqrt k|\xi|]$ by spherical projection.
With Fourier convention $e^{-i z\cdot\xi}$, the horizontal transform
of $Af$ is $\int e^{iv q_R\cdot\xi}\widehat f(R,\xi)\,dR$.
Condition on this scalar projection and apply Jensen and Plancherel
in $v$. The integral of the squared joint transform times the
absolute vertical frequency is bounded by $C_k\int|f|^2$.
For vertical frequencies of modulus at least one apply Fourier
inversion and Cauchy--Schwarz, using
$\int_{|t|\ge1}|\widehat\psi(bt)|^2dt/|t|\le C'\log(2/b)$.
For the low frequencies use a smooth cutoff equal to one on
$[-1,1]$ and supported on $[-2,2]$. Its convolution kernel after
smoothing has an integrable majorant uniform over $b$ and translations
by $|v|\le C$. Apply the triangle inequality using
$\sup_v\|Af(\cdot,v)\|_2\le\|f\|_2$.
This proves \eqref{ep:max} first for smooth compactly supported
data and then by approximation, since the smoothed functions are
continuous in $v$ for almost every $z$ by local integrability.

\subsection{A rare event on a centered row}\label{ep:rare}

Fix a floor $Q=e^{\gamma n}+N_n$, $0<\gamma<1$, and put
$F=n^{-1}\log Q$. Keep the floor and divisor fixed when deleting
rows or columns. Use $F_{-T}$ for the resulting function and
$\Delta_T=F-F_{-T}$. We work first on any sequence of dimensions
regular for fixed deletions as in Section~\ref{sec:pin}. On it,
for any bounded number of deletions, also after a bounded number
of earlier deletions,
\begin{equation}\label{ep:reg}
 \mathbb E|\Delta_T|\le C_T/n,\qquad
 \|(\Delta_T)_-\|_2\le C_T/n .
\end{equation}
This follows by sandwiching the intermediate means between the
original and the smaller square means, with an $O(1/n)$ loss per
addition by Section~\ref{rot:reg}. The floor change in a smaller square
costs at most $\gamma|T|/n$ with $|T|$ counting all removed actions.

Suppose $\operatorname{Var} F\ge v_0>0$ along the sequence. Fix a row
$i$ and a uniformly random set $S$ of $\lfloor\alpha n\rfloor$
other rows, independent of the game. Let $P_D$ average over rows in
$D$, with $P_i=P_{\{i\}}$. Put
\[
 W=T_\beta P_S (1-P_i)
      \prod_{\ell\ne i}\big(\tfrac12\mathrm{Id}+\tfrac12 P_\ell\big)F ,
\]
where $T_\beta$ independently retains each cell of row $i$ with
probability $\beta$ and refreshes it otherwise, averaging the result.
Here $\alpha\in(0,1/4)$ and $\beta\in(0,1)$ are fixed.
The function ignores $S$. All estimates involving $S$ average over
its choice unless stated conditionally.

We have
\begin{equation}\label{ep:w}
 \mathbb E W\Delta_i\ge c/n,\qquad
 \mathbb E|W|\le C/n,\qquad P_i W^2\le C/n .
\end{equation}
Indeed write $F=\sum_E F_E$ in the orthogonal decomposition over
sets of cells. If $r_E,c_E$ count the touched rows and columns,
\eqref{ep:reg} and boundedness give
$\sum_E(r_E+c_E)\|F_E\|_2^2\le C$ by subtracting each one-action
deletion before projection. Thus some fixed $D$ captures variance
at least $v_0/2$ on $1\le r_E+c_E\le D$. Since $P_i W=0$ we may
pair with $F$. For each term touching $i$ the coefficient after
averaging $S$ is nonnegative and for those captured it is at least
$c_D\beta^D$ by the probability of avoiding the other touched rows.
Symmetry proves the first inequality. Subtract $F_{-i}$ for the
second. For the third, fix the rows outside $S\cup\{i\}$ and fix
the extra set refreshed by the product. Over the fresh rows
including $S$ and $i$, the centered first-order projections of $F$
have equal norm by symmetry. Their squared norms sum to at most
$\|F\|_\infty^2$. Average and use contraction on the distinguished
row. This last bound is uniform for each $S$ and the held rows,
and holds before applying $T_\beta$.

For a small fixed $h>0$, \eqref{ep:reg}--\eqref{ep:w} give
$\mathbb E W_+{\bf1}_{\{\Delta_i\ge h\}}\ge c'/n$.
We can use the signed test after a further averaging step. In fact
$W\ge -D_0-D_1$ where $D_0$ is the result of applying the refresh
operators other than $(1-P_i)$ to $(\Delta_i)_-$, and $D_1$ applies
those operators and $P_i$ to $(\Delta_i)_+$. Thus $\|D_0\|_2=O(1/n)$
and $D_1$ ignores $i$ with mean $O(1/n)$. For any event $E$ of
probability $O(1/n)$,
\begin{equation}\label{ep:minus}
 \mathbb E W_-{\bf1}_E=o(1/n).
\end{equation}
Indeed on $D_1\le n^{-1/4}$ use that bound and Cauchy--Schwarz
for $D_0$. On its complement use $P_i W^2\le C/n$ and Markov,
giving $O(n^{-5/4})$.

\paragraph{A rotation at angle $a/\sqrt n$.}
Split $S$ uniformly into two pools of comparable size. In the first
pool use a uniform ordered pair $j,l$ and rotate these two rows and
$i$ by angle $\pm a/\sqrt n$ about their constant direction, using
independent fair signs. Denote this matrix by $R_0$ and the triple by
$T_0$. We claim
\begin{equation}\label{ep:prelim}
 \mathbb E W(G){\bf1}_{\{\Delta_i(R_0G)\ge h/3\}}\ge c''/n .
\end{equation}
Here and below a deletion in a transformed game is computed in that
game. On $\Delta_i\ge h$ all but an exponentially small fraction
of the equilibria use $i$ and have support at least $\delta n$ for
sufficiently small $\delta>0$. This follows by deletion and the
support count. By Section~\ref{rot:many}, outside an exponentially unlikely
exception every such large label has at least $\delta'n$ coordinates
of the unit row strategy $x$ in $[l_0,L_0]/\sqrt n$ with $l_0>0$.
A uniformly chosen pool of linear size contains at least a fixed
positive proportion of these coordinates except with exponentially
small probability for each label. By averaging the \emph{fraction}
of bad labels and applying Markov we may require this property on at
least half the labels, at exponentially small probability cost.
This remains valid when the weight $W_+$ subsequently depends on $S$.

Choose $a$ small relative to $l_0$. For any such label both partners
are moderate with probability bounded below. Their coordinates stay
positive because the rotation moves the unit vector by at most
$a/\sqrt n$. The average of the two new $i$ coordinates is
$x_i\cos(a/\sqrt n)+(1-\cos(a/\sqrt n))(x_i+x_j+x_l)/3>0$.
At least one sign therefore works. The rotation fixes constants,
so these labels persist exactly under $R_0G$ with $x$ rotated,
by the incentive equations. With probability bounded below over
the triple rotation a fixed positive fraction persist, by averaging.
On this event $\Delta_{T_0}(R_0G)\ge h-O(1/n)-
(F_{-T_0}-F_{-i})_+$ since the triple deletion is unchanged. The last
term costs $O(n^{-3/2})$ when paired with $W_+$ by \eqref{ep:reg}.
Thus the pairing with the indicator for $\Delta_{T_0}(R_0G)\ge 2h/3$
is at least a constant times $1/n$.

To change this deletion, fix the rotation and move its inverse onto
$W_+$. The event $(F_{-i}-F_{-T_0})_+\ge h/3$ has probability
$O(1/n)$ and ignores row $i$. The $L^2$ norm of
$P_i[W_+(R_0^{-1}G)]$ is $O(n^{-3/4})$. Indeed, conditionally on rows
outside $S\cup\{i\}$, take two independent copies of the post-rotation
row $i$. The two inputs to the original test have scalar correlation
$1-b_0^2=O(1/n)$, with $b_0=(1+2\cos(a/\sqrt n))/3$. By Hermite
expansion their product expectation is at most the squared conditional
mean plus $(1-b_0^2)P_iW^2$. The squared conditional mean averaged
over the outside is at most $C n^{-1/2}\mathbb E|W|=O(n^{-3/2})$
by \eqref{ep:w}. This gives $o(1/n)$ after pairing. Use
\eqref{ep:minus} on the remaining event to prove \eqref{ep:prelim}.

Move the inverse onto the signed test and average the pair and sign.
This replaces $W$ by the ordinary Gaussian noise operator
$\widetilde W=\mathcal T_{b_0}W$ acting on row $i$, up to $O(1/n)$
in $L^2$. Indeed conditional on $G_i$ and all rows outside the first
pool the average has this mean. Two random pairs overlap with
probability $O(1/n)$ and disjoint pairs use independent partner rows.
The integrated squared error is thus at most $O(1/n)\mathbb E W^2$.
Paired with the event of probability $O(1/n)$ this costs $o(1/n)$.
By \eqref{ep:reg} we conclude, for some $\lambda_0,c_1>0$,
\begin{equation}\label{ep:smoothrare}
 \Pr\{\widetilde W\ge\lambda_0,\ \Delta_i\ge h/3\}\ge c_1/n.
\end{equation}

\paragraph{Removing the row mean.}
Let $e=n^{-1/2}\mathbf1$, $z_j=G_j e$ and $C_j=G_j-z_j e^\top$.
For any sufficiently small $\varepsilon>0$ take
$B=\sqrt{\varepsilon\log n}$, choosing $\beta>0$ sufficiently small
in terms of $\varepsilon$ from the beginning. Then
\begin{equation}\label{ep:center}
 U={\bf1}_{\{\sup_{|z|\le B}\widetilde W(C_i+ze^\top)\ge\lambda_0\}},
 \quad P_i U\le C n^{-1+\varepsilon},\qquad
 \Pr\{U=1,\ |z_i|\le B,\ \Delta_i\ge h/3\}\ge c_2/n .
\end{equation}
Other arguments of the function are suppressed. To see the last
assertion write $\widetilde W=T_\beta V$, commuting the normal noise
operator through the refresh, so $P_i V^2\le C/n$.
Condition on the retained cell set $D$. Except for an exponentially
unlikely choice $|D|\le2\beta n$. For $|z_i|>B$ either the part on
$D$ exceeds $B/2$ in modulus, of probability at most
$2\exp(-B^2/(16\beta))$, or the complementary part does. That part
is independent of the refreshed conditional mean given $D$ and the
retained entries. Jensen, boundedness and the conditional squared
bound therefore give $P_i[\widetilde W^2{\bf1}_{\{|z_i|>B\}}]=o(1/n)$.

For the first bound we have $P_i|\partial_e\widetilde W|^2\le C/n$
uniformly in held rows. In the orthonormal product Hermite basis
a coefficient of total degree $m$ on $j$ occupied cells has been
multiplied by $\beta^j b_0^m$. For derivative terms that retain
the cell support, at most $j$ terms reach each output index.
Cauchy--Schwarz thus costs at most
$j(m/n)\beta^{2j}b_0^{2m}\le C$ times each original squared coefficient.
When differentiation removes a cell, at most $n$ terms reach each
index and each removed degree is one. The cost is at most
$j\beta^{2j}b_0^{2m}\le C$. Sum and use the bound before refresh.
The one-dimensional Sobolev bound on $[-B,B]$, using intervals of
length one inside it and the normal density lower bound there, gives
$P_i U\le C e^{B^2/2}/n$. This proves \eqref{ep:center}.

\subsection{A diffuse inverse rotation}

Take a fixed even $k$, later sufficiently large. Let $T$ consist
of $i$ followed by $k-1$ distinct uniform ordered partners from the
second pool. For $R\in O(k)$ acting in these positions put
\[
 {\cal R}=\{R:\max_j |R_{j1}|< 2/\sqrt k\}.
\]
With Haar measure on the entire group we have
\begin{equation}\label{ep:decor}
 \mathbb E_{G,T,S}\int_{\mathcal R}
 U(G){\bf1}_{\{\Delta_T(RG)\ge h/6\}}\,dR
 \le C n^{-2+4\varepsilon}
\end{equation}
for $k$ sufficiently large depending on $\varepsilon$. We prove this
for each $R\in{\cal R}$. Change variables to the rotated Gaussian
game. The test now uses the centered part of
$\sum_{j=1}^k R_{j1}G_{T_j}$, together with the unchanged held rows.
If the total deletion exceeds $h/6$, some successive deletion
in the order $T_1,\ldots,T_k$ exceeds $h/(6k)$.

At a given step fix $S$, its pools, the preceding indices and
the index being deleted. The event for this step has probability
$O(1/n)$ by \eqref{ep:reg}. It ignores the values of the preceding
rows and the choice of subsequent indices. Average the transformed
test over both of these, denoting the resulting random variable
by $V$. For an integer $p>1/\varepsilon$ we claim
$\|V\|_p\le C n^{-1+3\varepsilon}$. Conditional on the held rows,
expand $V^p$ using independent earlier row values and independent
lists of subsequent indices. Keep a list if it does not intersect
any previous list of subsequent indices. Each discarded list costs
a factor $O_{k,p}(1/n)$ in probability by sequential sampling.
The product of the tests is bounded by the product for the kept
lists, since $0\le U\le1$. For any fixed such pattern with $j$
kept lists their Gaussian row arguments share only the index now
being deleted. Their common scalar correlation is
$z=R_{\mathrm{step},1}^2\le4/k$. Conditional on that common Gaussian
row the arguments are independent. The expected product is therefore
\[
 \|\mathcal T_{\sqrt z}U\|_j^j\le
 (P_i U)^{j/(1+(j-1)z)}
 \le C n^{-j(1-3\varepsilon)},
\]
using the Gaussian noise contraction of Section~\ref{rot:many} and
$4p/k\le\varepsilon$. For $j=1$ use just the mean.
Summing the finitely many patterns proves the claim. H\"older's
inequality with the one-deletion event proves \eqref{ep:decor}.
Averaging out the earlier rows is important. Keeping their realized
values across all copies would give too large a correlation.

\subsection{Survival at one common payoff resolution}

\begin{proof}[Proof of Theorem~\ref{ep:density}]
Take $\eta$ from Theorem~\ref{ep:robust} for this floor and a
sufficiently small lower support cutoff $\delta$. Now fix
$0<\varepsilon<\eta/20$, and the parameters above in that order.
Write $D=n^{1-\eta}$, $b=\exp(-6D)$. For a scalar $v$ define
the new game $G(R,v)$ by leaving rows outside $T$ alone and using
\[
 G(R,v)_T=R G_T+(\mathbf e-R\mathbf e)v e^\top .
\]
In centered row coordinates this is $(RC_T,R(z_T+q_R v))$.

Consider the event in \eqref{ep:center}. Except at a probability
cost $o(1/n)$, at least half of the equilibria use $i$, have support
size at least $\delta n$, satisfy the good bounds of
Theorem~\ref{ep:robust} and have a positive proportion of moderate
active row coordinates in the second pool. This uses the same
fraction argument as for the first pool. For a probability strategy
pair $(x,y)$ let $v_*=\sqrt n\,x^\top G y$. On the usual norm and
geometry event $|v_*|\le C$ since both unit strategies have
$\ell^1$ norm at least $c\sqrt n$ by the moderate-coordinate bound
and $\|G\|_{\rm op}\le C'\sqrt n$.
Select an interval of length $b$ containing at least $c b N_n$
of the indicated labels by partitioning this fixed payoff range.
Let $v_0$ be its center. This choice precedes the choice of $T,R$.

Each selected label has probability bounded below of having all
partners moderate. Conditional on this, a positive Haar fraction
of rotations in $\mathcal R$ sends $x_T$ into coordinates all at least
$\|x_T\|/(2\sqrt k)$. Indeed send $x_T/\|x_T\|$ to $\mathbf e/\sqrt k$.
If the first coordinate of that unit input is $d$, one can
simultaneously send the first basis vector to
$(d\mathbf e+\sqrt{1-d^2}\,\sigma)/\sqrt k$, where $\sigma$ has
equal numbers of signs $+1,-1$. This preserves the Gram matrix and
the entries are bounded by $\sqrt{2/k}$. A fixed small group ball
around this rotation works uniformly, including at $d=1$.

For each of these rotations at $v=v_*$, keep $y$ and replace $x$
by $Rx$ normalized to sum one, extending $R$ by the identity. Row
scores on $T$ remain exactly $v_*/\sqrt n$ and the other rows are
unchanged. Before renormalization the new column scores equal the
old scores plus the same scalar in every column. Thus both sets
of unused slacks and all positive probabilities are at least
$e^{-D}/\operatorname{poly}(n)$ after normalization. The same holds for
the least singular value of the new contrast matrix. To check this,
write $M=G_{IJ}$ on the original support and let $P$ project off
constants there. For $w\perp\mathbf1$ one has $Mw\perp x_I$ and
$\|Mw\|\ge\|PMw\|\ge e^{-D}\|w\|$. The shift has no effect on
$w$. On $(Rx_I)^\perp$ projection by $P$ has least gain at least
$1/\sqrt{|I|}$ because $Rx_I$ is positive. This proves the assertion.

For all $|v-v_0|\le b$ the change from that exact transformation
has norm $O_k(b)$. Solving the active indifferences on the two
sum-zero spaces changes the probabilities by at most
$\operatorname{poly}(n)e^D b$, by inversion of the two transposed
contrast systems. All scores change by at most the same bound
with another polynomial. These changes preserve positivity and
strict slacks. Thus every successful label persists over the whole
interval. Averaging shows that with probability bounded below over
$T,R$ with $R\in\mathcal R$, at least $c' b N_n$ distinct labels
persist simultaneously. Their loss in $F$ is $O(D/n)=o(1)$.
We may work throughout with the measurable count of regular labels,
which agrees almost surely with the full count.

The deletion $F_{-T}$ is unchanged. The event
$F_{-T}-F_{-i}>h/12$ has probability $O(n^{-2})$ by
\eqref{ep:reg}. Also $\|z_{T\setminus\{i\}}\|^2>6\varepsilon\log n$
together with $U=1$ has probability $o(1/n)$ by independence,
\eqref{ep:center} and the fixed-dimensional Gaussian tail.

For fixed $S,T$, centered rows and rows outside $T$, let $f(R,z)$
be the indicator that $R\in\mathcal R$, $\|z\|^2\le10\varepsilon\log n$
and the game with centered rows $RC_T$ and row means in the
normalized coordinates $Rz$ has $\Delta_T\ge h/6$.
Put $Z=\sup_{|v|\le C}|(\psi_b*_v Af)(z_T,v)|$.
For $\|z_T\|^2\le7\varepsilon\log n$ the cutoff causes no loss for
$|v|\le C+1$ and large $n$. Using $v_0$ in this supremum, the
survival and deletion estimates imply
\[
 \mathbb E U Z^2\ge c_3/n.
\]
Indeed on the initial event one has a fixed positive average over $T,R$ before the two negligible exceptions. Moreover $U=1$ on the initial event, of probability at least $c/n$, and there $\mathbb E_TZ^2\ge(\mathbb E_TZ)^2$ is bounded below by the survival estimate.

In applying \eqref{ep:max} the weight $U$ is independent of the
integration variable $z_T$. Bound the initial normal density by a
constant and restore the normal density on the right using the
cutoff. We get by \eqref{ep:decor}
\[
 \mathbb E U Z^2
 \le C'\log(2/b)n^{5\varepsilon}
   \mathbb E U(G)\int_{\mathcal R}
      {\bf1}_{\{\Delta_T(RG)\ge h/6\}}\,dR
 \le C'' n^{-1-\eta+9\varepsilon}=o(1/n).
\]
This contradiction proves vanishing variance on every sequence
regular for fixed deletions. The averaging argument preceding
Proposition~\ref{prop:pin} gives such sets of arbitrarily high lower density.
Boundedness and then $\gamma\downarrow0$ remove the exceptional
dimensions in the average and the floor. On dyadic blocks discard
dimensions of variance greater than the square root of the block
average. The discarded proportions tend to zero, which gives the
stated density-one conclusion.
\end{proof}

\begin{corollary}[Size of the exceptional set]\label{ep:rate}
For each fixed floor parameter $\gamma>0$,
\[
 \frac1N\sum_{n=N}^{2N}\operatorname{Var}
 \left[n^{-1}\log(e^{\gamma n}+N_n(1))\right]
 \le C_\gamma/\log N .
\]
Also $N^{-1}\sum_{n=N}^{2N}\operatorname{Var}L_n(1)=O(1/\log N)$.
In particular, for each fixed $\delta_0>0$, the number of $n\in[N,2N]$ with
$\operatorname{Var} L_n(1)\ge\delta_0$ is $O_{\delta_0}(N/\log N)$.
\end{corollary}
\begin{proof}
One may restrict to $\gamma<1$ by a Lipschitz change of the
logarithm. Fix $\eta$ as above, $\varepsilon<\eta/40$,
$\tau=\varepsilon/200$ and $k$ as in \eqref{ep:decor}. Let $F_j$
denote $F$ after deleting the first $j$ rows, retaining the
original divisor and floor. Put
\[
 M_n=1+n\sum_{j=0}^{k-1}\mathbb E|F_j-F_{j+1}|.
\]
Then $\sum_{n=N}^{2N}M_n=O_{\gamma,k}(N)$ by the negative-part
addition bound and telescoping the square log means. In detail, the
negative parts cost $O_{\gamma,k}(1)$ per dimension after multiplying
by $n$, and the remaining sum is bounded by
$\mathbb E\log(e^{\gamma n}+N_n)-\mathbb E\log(e^{\gamma(n-k)}+N_{n-k})
+O_{\gamma,k}(1)$ by comparison through $k$ added columns. Here
$N_j=N_j(1)$. Column deletions give identical bounds by symmetry.

We show $\operatorname{Var}F\le C_\gamma M_n/\log n$ for large $n$.
By boundedness it suffices to consider $M_n\le\log n$.
The spectral first moment in \eqref{ep:w} is at most $C M_n$.
If the desired bound fails with a sufficiently large constant, at
least half of the variance lies on sets with at most
$d=\lfloor c_0\log n\rfloor$ vertices for any chosen small fixed
$c_0>0$. In that proof the coefficient on such sets touching $i$ is
at least $(\beta/4)^d$, by successive sampling without replacement.
Choose $c_0$ small enough that this yields
$\mathbb E W\Delta_i\ge n^{-1-\tau}$. Here the variance under the
contrary assumption is at least a constant times $1/\log n$.

For clarity we give the changes in the power estimates.
Use $h=n^{-2\tau}$, $\lambda_0=n^{-5\tau}$. Each deletion
event in the preceding proof at a fixed multiple of $h$ has probability
$O(n^{-1+3\tau})$ by Markov. The expectation $\mathbb E|W|$ is
$O(n^{-1}\log n)$ and the uniform conditional square bound is
unchanged. The losses in \eqref{ep:minus} and the preliminary rotation
are $o(n^{-1-\tau})$. Indeed the term on $D_1\le n^{-1/4}$ costs
$O(n^{-5/4+3\tau})$ in addition to the $D_0$ bound, and the large
$D_1$ term and change of deletion cost
$O(n^{-5/4+3\tau}\log n)$. Truncating the test at $\lambda_0$ costs
$O(n^{-1-2\tau})$. With $\beta$ sufficiently small the discarded
tail in the conditional second moment for $|z_i|>B$ is
$O(n^{-1-\varepsilon/8})$, still negligible after multiplying by
$\lambda_0^{-2}$. Thus \eqref{ep:center} retains its upper bound
since $\varepsilon/2+10\tau<\varepsilon$, with lower probability
at least a constant times $n^{-1-\tau}$. The right side of
\eqref{ep:decor} increases by at most a factor $O(n^{3\tau})$ from
the deletion probability. The common-payoff transfer loses
$O(n^{-\eta})=o(h)$ in $F$, and the negative deletion exception costs
$O(n^{-2+4\tau})$. Consequently $\mathbb E U Z^2$ is at least a
constant times $n^{-1-5\tau}$ by Cauchy--Schwarz and at most
$O(n^{-1-\eta+9\varepsilon+3\tau})$ by the maximal inequality.
These contradict each other. Summation proves the first assertion.

By Theorem~\ref{th:linendpoint} at $r=1$, eventually
$\mathbb E L_n(1)\ge b_0>0$. Set $\gamma=b_0/4$.
Then $\mathbb E F\ge b_0$ and $F\le 2\gamma+(\log2)/n$
on $L_n(1)\le2\gamma$. Thus the latter event has probability at
most $C_{b_0}\operatorname{Var} F$ by Chebyshev's inequality.
On the complement $0\le F-L_n(1)\le e^{-\gamma n}/n$.
Boundedness gives
$\operatorname{Var} L_n(1)\le C'_{b_0}\operatorname{Var}F+O(e^{-\gamma n})$,
proving both remaining assertions.
\end{proof}


\subsection{A two-sided requirement on exceptional dimensions}

In this subsection put $a_n=a_n(1)$, $L_n=L_n(1)$.
Define $\bar a_-(n,h)$ and $\bar a_+(n,h)$ as the mean of
$a_{n-j}$ and $a_{n+j}$ respectively over $1\le j\le h$.

\begin{corollary}\label{ep:jump}
For $h=o(n)$ with $1\le h$,
\[
 \operatorname{Var}L_n\le C
 \left(\frac hn+\sqrt{\frac{n}{h\log n}}
  +\min\{(a_n-\bar a_-(n,h))_+,\,
         (\bar a_+(n,h)-a_n)_+\}\right).
\]
In particular convergence of $a_n$ would imply convergence of $L_n$
in every finite $L^p$ along \emph{all} dimensions. The same conclusion, $\operatorname{Var}L_n\to0$ along all dimensions,
holds if $a_n$ has vanishing oscillation on relative windows of width
$(\log n)^{-1/2}$.
\end{corollary}
\begin{proof}
Couple all games by upper-left restriction. For a small fixed
$\gamma>0$ let $F_l=l^{-1}\log(e^{\gamma l}+N_l(1))$.
For $m<l$ in this window, the proof of \eqref{eq:vupsize} and boundedness give
$\mathbb E(F_m-F_l)_+\le C(l-m)/n$. Indeed sum along successive
extensions, increasing the floor freely and charging the divisor
changes explicitly. Therefore
\[
 \mathbb E|F_m-F_l|
 \le \mathbb E F_l-\mathbb E F_m+2C(l-m)/n .
\]
With the choice of floor at the end of Corollary~\ref{ep:rate},
$\operatorname{Var}L_n\le C'\operatorname{Var}F_n+O(e^{-c n})$
and $0\le\mathbb EF_j-a_j\le C'\operatorname{Var}F_j+O(e^{-cj})$.
For the backward comparison one must avoid using this latter error
at the central index. Instead note the sharper lower-tail transfer
\[
 \mathbb E(F_n-L_n)\le C''\left(h/n+
                  \sqrt{n/(h\log n)}\right).
\]

Indeed $\mathbb EF_{n-j}\ge4\gamma$ eventually. On $L_n\le2\gamma$
either $F_{n-j}<3\gamma$ or $F_{n-j}-F_n\ge\gamma/2$. Average
Chebyshev and the one-sided bound over $j$ and use
Corollary~\ref{ep:rate} on comparable dyadic blocks. The resulting
probability bound is $O(h/n+n/(h\log n))$, also bounded by one.
Off this event the floor error is exponentially small.
Finally for every $m$ in the window,
\[
 \operatorname{Var} F_n \le C\mathbb E|F_n-F_m|
                              +2\operatorname{Var}F_m
\]
by boundedness. Average first on the left window, then on the
right, using the two preceding estimates. This proves the bound.
For either stated implication choose $h=\lfloor n/\sqrt{\log n}\rfloor$.
\end{proof}

By \cite[Theorem~1.1]{concentration}, $\operatorname{Var}L_n(1)\to0$ along all dimensions, so the conclusions of this corollary about all dimensions hold unconditionally; the remarks below concern only the argument of this part.

Within the argument of this part, a nonvanishing variance along a subsequence would require
a fixed upward change in the means on \emph{both} sides of those
dimensions, even for $h=\lceil C_0 n/\log n\rceil$ with a sufficiently
large constant depending on the variance. There is an unconditional
consequence at the extremes. Along any subsequence where $a_n$
approaches its liminf or limsup, $L_n-a_n$ tends to zero in every
finite $L^p$, by using the backward or forward comparison respectively
with $h=\lfloor n/\sqrt{\log n}\rfloor$. The one-sided addition bound
does not exclude a rapid upward transition in between.

In fact every $a\in[\liminf a_n,\limsup a_n]$ occurs as a
subsequential probability limit. Indeed the density-one set in
Theorem~\ref{ep:density} has consecutive ratios tending to one.
For $m<n$ with $m/n\to1$ the one-sided floor estimate gives
$a_n\ge a_m-o(1)$ by taking $\gamma$ arbitrarily small.
Bracket each dimension by members of the set to see that the
extremes there are unchanged. Each strictly intermediate value
is approached on descending crossings within that set since the
downward steps tend to zero. A further subsequence with summable
variances gives almost sure convergence to $a$ under any coupling.

\subsection{A shrinking interval at the endpoint}\label{ep:near}

The interior variance comparison in Section~\ref{sec:vsum} loses a factor
$(1-|r|)^{-1}$ in passing from conditional rows to the entire
game, before accounting for any further dependence of the constants.
We give a different bound in a thin interval next to $1$.
Concentration at all correlations, uniformly on $[-1,1]$, and equicontinuity of $a_n$ up to $r=1$ are proved in \cite[Theorems~1.1 and~1.2]{concentration}. The proposition below compares the counts themselves on a thin layer.

\begin{proposition}\label{ep:layer}
Fix $\gamma\in(0,1)$. There is $\eta_0>0$ such that for every fixed
$0<\eta\le\eta_0$, writing $D=n^{1-\eta}$, the following holds under
the coupling $A=G$, $B=rG+\sqrt{1-r^2}\,Y_0$ with independent standard
Gaussian matrices $G,Y_0$. For every fixed $K>0$ there is $C_K$ such
that for every deterministic $r$ with $1-e^{-12D}\le r\le1$, except
with probability at most $C_Kn^{-K}$,
\[
 |N_n(r)-N_n(1)|\le e^{-D/10}\big(e^{\gamma n}+N_n(1)\big),
\]
and the same bound holds for the size of the symmetric difference of
the two sets of support labels. If moreover $\gamma$ is so small that
$a_n(1)\ge4\gamma$ for all large $n$, then uniformly for these $r$,
$\mathbb E|L_n(r)-L_n(1)|^2\le C\operatorname{Var}L_n(1)+Cn^{-2}$,
and $\sup_{1-e^{-12D}\le r\le1}|a_n(r)-a_n(1)|\to0$.
\end{proposition}

\begin{proof}
On the event $\max(\|G\|,\|Y_0\|)\le 3\sqrt n$ we have
$\|B-G\|\le e^{-5D}$ for all sufficiently large $n$. Use the
same scales $a,b,c,s$ as in Theorem~\ref{ep:robust}, with $\eta$
decreased if necessary. We claim the relative margin estimate also
holds in the paired game, using the actual probabilities, each side's
own tie and slack, and the singular value of the contrast of $G$.
The contrast of $B$ is then controlled by distance.

The marginal geometry and exterior estimates are unchanged. In
$\mathcal L$ the vector $p$ now uses $B$. Invariance under simultaneous
left rotations of the pair fixing constants still gives a Haar
contrast subspace, just as right rotations do for $\mathcal R$.
Prescribe the small index sets before applying invariance. Unused
tests are still independent off the active matrix since they use
disjoint cells.

There may now be more than one label with column support $J$.
Uniformly the multiplicity is at most $\exp(O(n^{8\eta}\log n))$
outside an exponentially unlikely event. Indeed, for each label
$(p,q)$ let $v=p^\top Gq$. All row scores against $q$ are at most
$v$, and $p^\top G$ on $J$ differs from $v$ in each entry by at
most $2e^{-5D}$ since $p^\top B$ is constant there. For a second
label $(p',q')$ with the same $J$, the two crossed averages give
$|v-v'|\le2e^{-5D}$ and $v-p'^\top Gq\le4e^{-5D}$. Hence every
additional row in the second support either has first-label slack
below $e^{-bn/2}$ or second-label probability below that threshold,
as $4e^{-5D}<e^{-bn}$. The uniform marginal and exterior union
bounds limit their total number to $O(1/b)$. Interchange the labels
and count possible row sets. There is at most one label for a given
support pair. The transposed argument is identical. Thus each frame
has at most $e^{\gamma n/3}$ exceptional partners after absorbing
the multiplicity, also in rectangles. This argument precedes the
relative exterior bound and uses only the crude union bound on the
number of small entries per label.

Refresh $G_T$ as before holding $Y_0$ fixed. This is an exchangeable
move on the joint inputs. The change to $B_T$ is $rsH$. Use the
same Gaussian tests \eqref{ep:woodbury} with the actual $p,q$,
reserving $B$ in that display for its local matrix abbreviation.
Those equations solve the increment equations based on the contrast
of $G$ for both sides. They are exact on the $q$ side. On the $p$
side the actual increment $f'$ must satisfy
\[
 [P B_{IJ}P+rsPEHP]^\top f'=-rPH^\top p_R .
\]
Here $B$ is the second payoff. On the tests, the inverse of
$C+sPEHP$ on contrasts has norm at most $\operatorname{poly}(n)/s$.
Indeed for right side $y$ write the solution as $D_0(y-sEz)+Vw$,
where $z=B_0^{-1}(HD_0 y+Ww)$ and
$M w=U^\top y-sU_R^\top B_0^{-1}HD_0 y$, with
$B_0=\mathrm{Id}+sHD_0 E$. Use $\|M^{-1}\|\le2n^6/s$,
$\|B_0^{-1}\|\le2$ and $se^{cn}=o(1)$.

The perturbed inverse bound is therefore at most twice as large
by the norm comparison. Subtracting the two equations and using
$\|f\|\le n^5e^{cn}$ gives $\|f'-f\|\le e^{-3D}$ for large $n$.
This is negligible for the positive increments in the test.
No lower bound on the unperturbed least singular value is used.

In the reverse conditional calculation reveal $G',Y_0,T$.
The contrast of $G$ and the $q$ calculation use standard deviation
$s$ as before. For the $p$ calculation project rows of the second
payoff instead, with standard deviation $rs\ge s/2$ and the same
coverage of $p$. Thus \eqref{ep:reverse} and all the rectangular
estimates persist. This proves the claimed relative bound.

Now changing between the two games preserves any label passing the
margin tests by the ordinary inverse bound $2e^D$ on the two
contrast systems. The strategy and score errors are at most
$\operatorname{poly}(n)e^D e^{-5D}$, which preserves all signs.
The small supports are exponentially negligible relative to either
floor. Thus the number of labels lost in either direction is at
most $2e^{-D/8}$ times that side's floored count. Moving the second
count to the left gives the stated bound.

Take $\gamma$ so small that $a_n(1)\ge4\gamma$ eventually and
$\Pr(L_n(1)\le2\gamma)=o(1)$ by Theorem~\ref{th:linendpoint}. Off this latter
event the difference in normalized logs is exponentially small
in $D$ on the comparison event. Chebyshev gives the second-moment claim, and the stated $o(1)$
probability gives the mean claim, uniformly for deterministic $r$
in the interval.
\end{proof}

In particular, on the density-one set of Theorem~\ref{ep:density},
$L_n(r_n)-a_n(r_n)\to0$ in $L^2$ for every deterministic choice
of $r_n$ in this interval. This follows by the triangle inequality
and the uniform second-moment comparison. By \cite[Theorem~1.1]{concentration} the same convergence holds along all dimensions.

\partheading{Part VIII}{Stationary equations and global comparison tests}
\section{What the determinant tests detect}\label{sec:limits}
At a given stationary point the three sufficient estimates
\eqref{eq:ctstab}, \eqref{eq:ctbalanced} and \eqref{eq:signeddiag}
can give different answers. We first isolate the discrepancies by
interval arithmetic. We then connect the relevant roots in
Section~\ref{sec:certpath}.

\subsection{Certified scope of the determinant tests}
\label{sec:obstruction}

\begin{proposition}[Obstructions, computer assisted]\label{prop:obstruction}
At $r=-1/4$ and $r=2/5$ there are locally isolated solutions of \eqref{eq:coupledscalar} with $D=1$ for which the original left side of \eqref{eq:ctstab} exceeds $1.0597$ and $1.0586$, respectively, for \emph{every} choice of its positive balancing constant. In both cases the sharper left side of \eqref{eq:ctbalanced} is below $.80$. At $r=-9/20$ there is a locally isolated solution for which even the sharper test exceeds $1.0328$. These are computer-assisted statements about sufficient tests.
\end{proposition}
\begin{proof}
Write $A_0,D_0,B_0$ as in the transfer test. The arithmetic--geometric mean inequality, followed by monotonicity of the largest eigenvalue for entrywise nonnegative symmetric matrices, bounds that test from below by the largest eigenvalue of
\[
 \begin{pmatrix}
 \sqrt{A_0D_0}+B_0&\sqrt{2|r|(A_0+B_0)(D_0+B_0)}\\
 \sqrt{2|r|(A_0+B_0)(D_0+B_0)}&|r|(A_0+D_0+2B_0)
 \end{pmatrix}.
\]
We describe the enclosures computed by \texttt{obstruction.cpp}. In the coordinates $(s,t,v,\lambda,\chi,\eta)$ from \eqref{eq:scalarreduced} the three centers, shown rounded, are
\begin{align*}
 &(.658229643,.434811741,.870666747,.218398700,.448111285,-.025413111),\\
 &(.567303695,.371985520,1.080739186,.276138507,.301666242,-.012084576),\\
 &(.756895261,.483124081,.763047758,.169783878,.524135789,-.034652730).
\end{align*}
Use cubes of radius $10^{-7}$ at the binary64 centers in the code. Put $\delta=\theta/L$, $E=B-b-\delta a$, $V_a=P+Aa-a^2$, $V_b=1-P+Bb-b^2$, $R=ab-\delta V_a$. Here $a,b$ denote the two ray means of the scalar reduction, with the active coordinate multiplied by $L$. Integrate the six entries
\[
 H=(a^2,E^2,b+\delta a,P,R,aE).
\]
The last two expectations divided by $L$ give $\mathbb E m_c,\mathbb E m\psi$. The three stability inputs are
\[
 A_0=\frac{s^2}{\mu}\mathbb E(V_b-2\delta ab+\delta^2 V_a-1)^2,\quad
 D_0=\frac{\mu}{s^2 L^4}\mathbb E V_a^2,\quad
 B_0=\frac{\mathbb E R^2}{L^2}.
\]
Indeed $u=m/s$ and the other output is $\psi/\sqrt\mu$, so both mixed derivatives in the normalized fields are $m_c$.

For a convenient tensor rule write
\[
 a_0=\delta v,\quad a_1=(\theta s-r\eta/s)/L,\quad
 a_2=\sqrt{\mu-(r\eta/s)^2}/L,\quad \alpha=a_1/a_2 .
\]
Set $\beta=\sqrt{1+\alpha^2}$. Use $A=a_0+a_2\beta U,\ B=v+sY$, with density $\beta\varphi(\beta U-\alpha Y)\varphi(Y)$ where $\varphi$ is standard normal. Both $U,Y$ have standard normal margins. For derivatives, first hold $A,B$ fixed. In their joint density the five logarithmic derivatives with respect to $(a_0,a_1,a_2,v,s)$, with $X=\beta U-\alpha Y$, are
\[
 X/a_2,\quad XY/a_2,\quad (X^2-1)/a_2,\quad (Y-\alpha X)/s,\quad
 (Y^2-\alpha XY-1)/s .
\]
Thus one needs the integrals of $H$ times these five scores, and also the derivatives of $H$ in $\delta$ and $\log\omega$ at fixed $A,B$. The latter use $(P,a,b)_{\log\omega}=(P(1-P),a(1-P),-bP)$. The chain rule gives the full interval Jacobian of the six equations.

Here is the error allowance for all $51$ integrals. Throughout the cubes the code checks
\[
 \begin{gathered}
 |a_0|<.4,\quad .35<a_2<.425,\quad |\alpha|<1.01,\quad a_2\beta<.6,\\
 .56<s<.76,\qquad .76<v<1.10,\qquad |\delta|<.5 .
 \end{gathered}
\]
Outside $[-12,12]^2$ in $(U,Y)$, $R_0=\sqrt{X^2+Y^2}>12$.
The bound on $J'/J$ from Section~\ref{sec:scalarbranch} gives
$|a|,|b|\le 3(1+R_0)$, so the integrands before Gaussian weighting are bounded by $10^5(1+R_0)^4$ by the displayed formulas. Integration against $R_0e^{-R_0^2/2}$ above $12$ costs less than $10^{-15}$.
Use order $64$ with $32$ panels on each axis and ellipse parameter $\rho=13/8$. Now
\[
 |\Re A|<7.7,\quad |\Im A|<.114,\quad
 |\Re B|<10.26,\quad |\Im B|<.144 .
\]
For either argument $z=x+iy$ we have $\Re J(z)>.09J(x)$. Indeed for $x\le 5$ use the second-order bound on the real part from Section~\ref{sec:scalarbranch}. For $x>5$ use
$J(z)=\sqrt{2\pi}e^{z^2/2}-J(-z)$ and $|J(-z)|\le 1/x$. The ratio is at least
$e^{-.144^2/2}\cos(10.26\cdot .144)-1/(5\sqrt{2\pi}e^{25/2})>.09$.
Consequently $|a|,|b|<130$, $|P|,|1-P|<12$, and $|V_a|,|V_b|<19000$. The modulus of the joint Gaussian density is below one, since only one variable at a time has imaginary part, of modulus less than $.2$. Substitution bounds all integrands on these ellipses by $10^{11}$. For example $|X|<33$, every density score has modulus below $4000$, each component of $H$ below $50000$, and the modulus of $V_b-2\delta ab+\delta^2 V_a-1$ is below $41000$. The tensor error is below $2\cdot10^{-12}$ by the same Chebyshev estimate. The program adds $10^{-11}$ per integral. For the exponential of $\alpha\beta UY$ the argument is bounded by $256$ in real quadrature. After division by $2048$ the degree-ten Taylor remainder is at most $2/(8^{11}11!)<10^{-17}$, then eleven interval squarings recover the exponential.

A floating-point inverse of the midpoint Jacobian proposes a fixed matrix $C$ on each cube. Outward arithmetic checks the infinity norm of the preconditioned residual below $10^{-8}$ and the maximum row sum of $I-CF'$ below $.05$ for the reduced system $F$. Contraction therefore proves existence and uniqueness in each cube. The eigenvalue bounds hold on the entire cubes.
\end{proof}

The three cubes certify uniqueness within their respective neighborhoods. The failures of the original and balanced tests here, and the curvature bound of Proposition~\ref{dual:cert}, are certified only at $r=-9/20,-1/4,2/5$; between these points only the properties of the branch in Theorem~\ref{thm:certpath}, including the signed test, are certified.
Theorem~\ref{thm:certpath} connects the three roots to the independent solution.
The failures in Proposition~\ref{prop:obstruction} concern specific bounds on a
determinant moment. The signed test of Theorem~\ref{th:signed} holds along
the connected branch, including all three points.

\subsection{Numerical continuation and what it can test}
For diagnosis, the six scalar equations were solved afresh using tensor Gauss--Hermite rules of orders 64 and 96, eliminating $\lambda$ by the Euler equation. Each scan used a grid of spacing $.01$ through $|r|=.80$, proceeding from zero separately in each direction. The largest two-order differences in $\mathcal S,p$ were below $2\cdot10^{-11}$ and $1.1\cdot10^{-10}$, respectively. This measures agreement between finite rules. It supplies no rigorous error bound. The last three columns give the numerically minimized test in \eqref{eq:ctstab}, the balanced test in \eqref{eq:ctbalanced} and the signed sufficient bound $(1+\max(r,0))\sigma_0$ from \eqref{eq:signeddiag}. The column $\nu_*$ is the tie in the normalization $q+D=1$. Only values below one pass a given test.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$r$ & $\mathcal S$ & $p$ & $\nu_*$ & Original & Balanced & Signed\\
\midrule
$-0.80$ & 0.089165 & 0.410641 & 0.26446 & 3.33224 & 1.63232 & 0.90684\\
$-0.50$ & 0.185746 & 0.341265 & 0.57135 & 1.77015 & 1.10400 & 0.73600\\
$-0.45$ & 0.198127 & 0.334699 & 0.60842 & 1.60051 & 1.03295 & 0.71238\\
$-0.40$ & 0.209610 & 0.329043 & 0.64221 & 1.44752 & 0.96720 & 0.69086\\
$-0.20$ & 0.247997 & 0.313018 & 0.75116 & 0.95256 & 0.74741 & 0.62284\\
$0.00$ & 0.277249 & 0.303506 & 0.83063 & 0.57579 & 0.57579 & 0.57579\\
$0.20$ & 0.300219 & 0.297436 & 0.89150 & 0.82643 & 0.65003 & 0.65003\\
$0.40$ & 0.318746 & 0.293314 & 0.94001 & 1.07128 & 0.72215 & 0.72215\\
$0.80$ & 0.346858 & 0.288185 & 1.01334 & 1.55538 & 0.86204 & 0.86204\\ 
\bottomrule
\end{tabular}
\end{center}
The first sampled failures of the original estimate occurred at $-.23$ and $.35$. The balanced test first failed at $-.43$ on the negative grid and stayed below one on the positive grid. These are discretized observations. The scan alone certifies neither a path of nonsingular roots nor a radius for the count theorem. The proof in Section~\ref{sec:certpath} addresses the first question by a separate calculation. The curvature calculation in Section~\ref{sec:correlated-upper} can constrain the proof much earlier for a fixed choice of multipliers. These are distinct obstructions.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{signed_comparison.pdf}
\caption{Three sufficient determinant tests at the same numerical roots. At $r=-.45$, retaining the covariance sign lowers the bound from $1.033$ to $.712$. The shaded region is below one. Thin solid: original test; thick solid: signed bound; dashed: balanced test; dotted: the value one. Theorem~\ref{thm:certpath} verifies the signed criterion on $[-0.60,1]$ separately from this grid; as a transfer test it is used only for $r<1$, since Theorem~\ref{th:signed} assumes $|r|<1$.}\label{fig:signed}
\end{figure}

\section{A certified continuous scalar branch}\label{sec:certpath}

\begin{theorem}[Validated continuation, computer assisted]\label{thm:certpath}
In the normalization $D=1$ the independent solution from Theorem~\ref{thm:scalarresponse}
continues to a real analytic, locally unique solution on a neighborhood of
$[-3/5,1]$ of the scalar equations. The reduced Jacobian is invertible
throughout. This branch contains all three solutions of Proposition~\ref{prop:obstruction}
at $-9/20,-1/4,2/5$. Throughout the interval,
\[
 \begin{gathered}
 0<p<1/2,\qquad p'<-.003,\qquad
 .05<\mathcal S'<.31,\qquad \mathcal S''<-.036,\qquad \mathcal S>.091,\\
 (1+\max(r,0))\,\sigma_0<.96,\qquad
 \sigma_0=\sqrt{A_0D_0}+B_0 .
 \end{gathered}
\]
\end{theorem}

The theorem concerns a particular stationary solution. It does not
assert uniqueness among remote roots, prove optimality in a counting
problem, or extend a probabilistic theorem to either endpoint.
The analytic extension past $1$ is purely a property of the equations. The margins of the bounds $\mathcal S''<-.036$ and $\mathcal S'>.05$ are smallest near $r=1$, where floating-point values are about $-.037$ and $.0507$.

\subsection{Equations and normalization}

Here are the exact equations tested by the certificate.
Write $x=(s,t,v,\lambda,\chi,\eta)$, and put
\[
 \theta=r\chi,\quad \mu=\lambda t^2,\quad
 p=\lambda(1+s^2-t^2)-\theta(\chi+2\eta),\quad
 L=\sqrt{\lambda+\theta^2},\quad d=\theta/L,\quad \omega=\sqrt p/L.
\]
For independent standard normals $X,Y$, put
\[
 A=a_0+a_1Y+a_2X,\qquad B=v+sY,\qquad
 (a_0,a_1,a_2)=\left(dv,\frac{\theta s-r\eta/s}{L},
                       \frac{\sqrt{\mu-(r\eta/s)^2}}{L}\right).
\]
With $J(u)=\int_0^\infty e^{-w^2/2+uw}\,dw$ and $\varphi$ the standard
normal density, set
\[
 \begin{aligned}
 K_*&=\omega J(A)+J(B),& K&=\varphi(B)K_*,\\
 (P,a,b)&=(\omega J(A),\omega J'(A),J'(B))/K_*,&
 E&=B-b-da,\\
 V_a&=P+Aa-a^2,& V_b&=1-P+Bb-b^2,\qquad R=ab-dV_a .
 \end{aligned}
\]
Define $H=(a^2,E^2,b+da,P,R,aE)$, $h_i=\mathbb E H_i$, and
\[
 \begin{aligned}
 F(x,r)&=(h_1-L^2s^2,h_2-\mu,h_3-v,p-h_4,L\chi-h_5,L\eta-h_6),\\
 M&=\mathbb E\big((V_b-2dab+d^2V_a-1)^2,V_a^2,R^2\big),\\
 \sigma_0&=(\sqrt{M_1 M_2}+M_3)/L^2,\qquad
 \mathcal S=2\mathbb E\log K .
 \end{aligned}
\]
These are the reduction and the three stability moments of Section~\ref{sec:scalarbranch},
with the last two equations multiplied by $L$. In particular
$m=a/L$, $\psi=E$, $m_c=R/L$, $m_h=V_a/L^2$ and
$\psi_c=V_b-2dab+d^2V_a-1$. We use two identities from the reduction.
The active-ray integration by parts gives
$(\lambda-\mu)(\mathbb E m_h-1)=0$ at a zero of $F$.
Hence $t<1$ suffices to recover $\mathbb E m_h=1$, and slack-ray
integration gives $\mathbb E\psi_c=-\lambda$. The stationary value
identity gives
\[
 \mathcal S'=\chi(\chi+2\eta).
\]
It also follows by differentiating $2\mathbb E\log K$ along the zero
set. Gaussian covariance differentiation contributes
$-\lambda(s^2)'+\mu'+2\chi(r\eta)'$ and explicit differentiation
contributes $-(1+s^2)\lambda'+p'+2(\chi+\eta)(r\chi)'$.
Their sum simplifies to the displayed formula.

\subsection{Validation over a complex neighborhood}

This is a computer-assisted proof. The small residuals alone would
give no guarantee between the tabulated points. We first give the
bounds that make interpolation and differentiation rigorous, then
describe the independent integration checks at the nodes.

Use 83 consecutive intervals with respective widths
$.005,.010,.015,.025,.040$ on the five ranges delimited by
$-.60,-.45,-.35,-.20,0,1$. On one interval write $r=c+hz$ with
$-1\le z\le1$, $h>0$. For $N=24$ the nodes are
$z_i=\cos((2N-1-2i)\pi/(2N))$ for $0\le i<N$.
The file \texttt{all.dat} supplies an arbitrary real proposal $x_i$ for each node.
Form a degree-eight vector polynomial $\widehat x=\sum_{k=0}^8 b_k T_k$
using the binary64 midpoints of interval enclosures for the first nine
Chebyshev interpolation coefficients of the proposals. These midpoints
are treated as exact choices. In particular the proof checks the
deviations from the proposals afresh.

Write $\mathcal E_\rho$ for the filled Bernstein ellipse with parameter
$\rho$, and use the vector sup norm and its induced matrix norm.
We work on two sets
\[
 z\in\mathcal E_\rho,\quad \|x-\widehat x(z)\|_\infty\le\tau,\qquad
 (\rho,\tau)=(6,.0005),\ (1.02,.006).
\]
For each coordinate, a complex disk centered at $(b_0)_j$ of radius
$\tau+\sum_{k=1}^8 |(b_k)_j|(\rho^k+\rho^{-k})/2$ suffices.
The corresponding radius for $r$ about $c$ is $h(\rho+\rho^{-1})/2$.
The verifier uses disk arithmetic. For a positive center $u$ and radius
$e<u$, the reciprocal and square-root radii can be taken to be
$e/[u(u-e)]$ and $e/(\sqrt u+\sqrt{u-e})$, respectively.

For holomorphic continuation we keep the two arguments $A,B$ of
$J$ real. This avoids assuming a uniform strip for a ratio evaluated
at unbounded complex fields. Use a subscript $*$ for field coefficients
at $x=b_0,r=c$. For $u=(u_1,u_2)\in\mathbb R^2$ fix
$A=a_{0*}+a_{1*}u_2+a_{2*}u_1$ and $B=v_*+s_*u_2$. At the current
parameters the standardized coordinates $w=Tu+g$ are
\[
 w_2=(B-v)/s,\qquad w_1=(A-a_0-a_1 w_2)/a_2.
\]
Thus the density in $du$ is $(2\pi)^{-1}\det(T)e^{-w^{\mathsf T}w/2}$.
This formula holds first for real parameters and defines the continuation.
The disk bounds verify
\[
 \begin{gathered}
 a_T=\|T-I\|_F\le1/4,\qquad b_T=\|g\|_2\le1/4,\qquad
 \Re\omega>0,\qquad j=|\omega|/\Re\omega\le1.5,\qquad |d|<.86,\\
 .6<v_*<1.2,\qquad |a_{0*}|<.55,\qquad
 \sqrt{a_{1*}^2+a_{2*}^2}<s_*<.95 .
 \end{gathered}
\]
The checks use upper bounds for $a_T,b_T,j$. For $f=1+v_*+s_*|u|$
we have $|A|,|B|\le f-1$. The real tilted mean
$m_0(x)=J'(x)/J(x)$ is at most $1+\max(x,0)$, since
$m_0=x+1/J(x)$ and it is increasing. Thus
$|P|,|1-P|\le j$ and $|a|+|b|\le jf$.
It follows that $\|H\|_\infty\le(1+j)^2 f^2$. For instance,
$|V_a|,|V_b|\le j+(j+j^2) f^2$ and $|ab|\le j^2 f^2/4$.
The three integrands for $M$ are bounded by $100f^4$.
Indeed $|V_a|,|V_b|\le4.5 f^2$ and
$4.5(1+.86^2)+2(.86)(1.5)^2/4+1/1.6^2<10$.

Put $k=.9-2a_T\ge .4$. A lower bound for
$\Re(w^{\mathsf T}w)$ is
\[
 (1-2a_T)|u|^2-2b_T|u|-b_T^2
 \ \ge\ k|u|^2-11b_T^2 .
\]
For the first bound use $|\Re w|\ge\max(0,|u|-a_T|u|-b_T)$
and $|\Im w|\le a_T|u|+b_T$, splitting at
$a_T|u|+b_T=|u|$. Consequently we have Gaussian domination with
covariance $I/k$ and multiplier $D_*=(1+a_T)^2e^{5.5 b_T^2}/k<5.52$.
This proves holomorphy by dominated integration. On each set the
program checks the bound
\[
 \|F\|_\infty\le U=2+(1+j)^2D_*
 \left[(1+v_*)^2+2(1+v_*)s_*\sqrt{\frac{\pi}{2k}}
            +\frac{2s_*^2}{k}\right]<800.
\]
The algebraic terms outside the expectations are bounded by $2$
directly. Also $\|M\|_\infty<3\cdot10^5$ by integrating
$100(2.2+|u|)^4$ against this Gaussian majorant, whose normalized
radial moments are $(2/k)^{i/2}\Gamma(1+i/2)$.

Here and below $D_x$ differentiates only the six root coordinates.
On the larger ellipse, at the predictor, $\|D_xF\|\le800/.0005$.
On the smaller ellipse, within $10^{-9}$ of the predictor, let
$\tau_*=.99(.006)$ and take $U$ from that ellipse. Then
\[
 \|D_x^2 F\|\le H_*:=4U/\tau_*^2,\qquad
 \|D_x M\|\le 3\cdot10^5/\tau_*.
\]
These are Cauchy estimates along arbitrary unit directions, using a
bidisk of radii $\tau_*/2$ for the mixed second derivative.

\subsection{A contraction for every parameter in each ellipse}

Let $I_N$ denote interpolation at the $N$ nodes. For $1\le d_0<6$ use
\[
 J_{d_0}=\left(1+2\sum_{k=1}^{N-1} d_0^{2k}\right)^{1/2},\qquad
 A_{d_0}(B)=\frac{4B(d_0/6)^N}{1-d_0/6}.
\]
On $\mathcal E_{d_0}$, $I_N$ has norm at most $J_{d_0}$ from the sup
norm of its data. This follows from discrete cosine orthogonality and
Cauchy--Schwarz, or by bounding the sum of the absolute interpolation
weights the same way. For a function bounded by $B$ on
$\mathcal E_6$ and holomorphic there, the interpolation error is at
most $A_{d_0}(B)$. Indeed the Chebyshev coefficients have norms at most
$2B\,6^{-k}$ by the Laurent expansion under $z=(w+w^{-1})/2$.
At the nodes every omitted $T_k$ agrees with zero or with a signed
$T_\ell$, $\ell<N$, giving the stated tail after summation.

Write $F_i=F(x_i,r_i)$, $G_i=D_xF(x_i,r_i)$, $M_i=M(x_i,r_i)$,
$\delta_i=\widehat x(z_i)-x_i$ and $\Delta=\max_i\|\delta_i\|_\infty$.
The program checks $\Delta<10^{-12}$. The constant matrix $C$ for
the interval is the binary64 proposal obtained by inverting the midpoint
of the enclosure for $G_{12}$. No accuracy premise on this inverse
is needed. For $d_0=1.02$, an upper bound for
$\|CF(\widehat x(z),r)\|_\infty$ on $\mathcal E_{d_0}$ is
\[
 R_* = J_{d_0}\left(\max_i\|C(F_i+G_i\delta_i)\|_\infty
                  +\|C\| H_*\Delta^2/2\right)+\|C\|A_{d_0}(800).
\]
At the same points a bound on $\|I-CD_x F\|$ is
\[
 B_* = \|I_N(I-CG_i)\|_{\mathcal E_{d_0}}
       +\|C\|\left(H_*\Delta J_{d_0}+A_{d_0}(800/.0005)\right).
\]
In the first term every matrix entry uses the absolute sum of the
interpolating coefficients weighted by $d_0^k$, then the maximum
absolute row sum. Both estimates follow by Taylor expansion at the
node proposals and interpolation of the functions on the predictor.

Take $e=8\cdot10^{-11}$ to the left of $-.45$ and $2\cdot10^{-11}$
on the remaining intervals. The verified inequalities are
\[
 q_*=B_*+\|C\| H_* e<.55,\qquad R_*+q_*e<.98e.
\]
Thus $x\mapsto x-CF(x,r)$ contracts the closed ball of radius $e$
about $\widehat x(z)$ strictly into itself. Invertibility of $CD_xF$
implies that of both factors. The fixed point is a zero, is real on
the real interval by conjugation, and is holomorphic in the interior
of the ellipse by uniform iteration. The two predictors at each join
differ by less than $10^{-13}$ in sup norm. The fixed point in the
smaller ball is within $.98e$ of its center, hence belongs to the
larger ball as well. The roots therefore agree at the join and agree
locally by invertibility.

The four additional comparisons use exactly the centers listed in
\texttt{certify.cpp}. At $0$ the independent enclosure in
\texttt{results/foundation/response.txt} for $(s,t,v,\lambda,\chi,\eta)$ is
within $4\cdot10^{-12}$ of the listed center in the $D=1$ gauge.
The other centers are those of the radius $10^{-7}$ uniqueness cubes
in Proposition~\ref{prop:obstruction}. At each of the four parameters the
predictor lies within $10^{-12}$ of the respective center.
The independent root is thus inside the new ball at zero, and at the
other three points the new root is inside the earlier uniqueness cube.
This proves the asserted identifications.

On the real interval the radius $e$ bounds the predictor error, and
the derivative error in $r$ is bounded by
\[
 \frac{e}{h((d_0+d_0^{-1})/2-1)} .
\]
Indeed the denominator is the minimum distance from the real segment
to the ellipse boundary in the $r$ coordinate. Apply Cauchy's formula
to the difference of the true solution and the predictor. The
derivative of the predictor is bounded using $|T_k'|\le k^2$ on
$[-1,1]$, keeping the linear coefficient with its sign.
This gives interval bounds for $p'$ by differentiation of its formula
and for $\mathcal S''=2(\chi+\eta)\chi'+2\chi\eta'$.
For $M$ we use $I_N M_i$ on $[-1,1]$ with error at most
\[
 A_1(3\cdot10^5)+(e+J_1\Delta)\,3\cdot10^5/\tau_* .
\]
Direct substitution verifies the stated inequalities, together with
$s,v,\lambda>0$, $0<t<1$ and $\mu>(r\eta/s)^2$.
In fact $s^2\mu>\eta^2$ since $\mathbb E\psi=0$,
$\mathbb E m>0$ and $\mathbb E\psi^2>0$ rule out equality in
Cauchy--Schwarz for $m,\psi$. Finally $\mathcal S(0)>.2772$ by the earlier independent enclosure,
so the slope bounds give $\mathcal S>.2772-.60(.31)>.091$.

\subsection{Rigorous node quadrature and reproduction}

To evaluate $F_i,G_i,M_i$ we first differentiate the density at fixed
$A,B$. Set $\alpha=a_1/a_2$, $\beta=\sqrt{1+\alpha^2}$. Its five
scores in $(a_0,a_1,a_2,v,s)$ are
\[
 X/a_2,\quad XY/a_2,\quad (X^2-1)/a_2,\quad
 (Y-\alpha X)/s,\quad (Y^2-\alpha XY-1)/s .
\]
Integrate $H$, its products with these scores, its two partial
derivatives in $\log\omega,d$ at fixed $A,B$, and the three
integrands of $M$. This gives 51 scalar integrals. In particular,
$(P,a,b)_{\log\omega}=(P(1-P),a(1-P),-bP)$.
The chain rule supplies the full six by six Jacobian. For numerical
integration use coordinates $U=(X+\alpha Y)/\beta,Y$. Then
$A=a_0+a_2\beta U$ and $B=v+sY$ with joint density in $(U,Y)$
equal to $\beta\varphi(\beta U-\alpha Y)\varphi(Y)$.

At all nodes the code checks
\[
 |a_0|<.55,\quad a_2>.30,\quad |\alpha|<2.1,\quad
 a_2\beta<.83,\quad .54<s<.94,\quad .64<v<1.2,\quad |d|<.75 .
\]
For the real tails, $R_0=\sqrt{X^2+Y^2}\ge\max(|U|,|Y|)$.
Write $f_0=2.2+R_0$. The real tilted mean bound gives $a+b\le f_0$.
By substitution $\|H\|_\infty\le5 f_0^2$, and all other integrands
before Gaussian weighting have modulus below $10^4 f_0^4$.
Outside $[-10,10]^2$ we can use $f_0\le1.22 R_0$. Integration against
$R_0 e^{-R_0^2/2}$ above 10 costs less than $10^{-17}$ for $H$
and $10^{-13}$ for the others. The second and fourth radial tail
moments are $102e^{-50}$ and $10408e^{-50}$.

The panel boundaries are the integer arrays in \texttt{path.cpp}
divided by $100$. On each panel we use the 64-point Gauss--Legendre
rule. Extend one coordinate at a time to the scaled ellipse with
parameter $\rho=9/5$, semiaxes $53/45,28/45$ times the half-width.
For the one complex argument $x+iy$ the program checks
$|y|<.88$ and $(1+\max(0,x))|y|<1.96$. To control $K_*$ let $Z$
have the normalized positive-ray density proportional to
$e^{-Z^2/2+xZ}$, with mean $m_0(x)$. Its variance
$m_0'(x)=1-m_0(x)/J(x)$ is at most one. Rotating by
$-m_0(x)y/2$ gives
\[
 \Re\left(e^{-i m_0(x)y/2}\frac{J(x+iy)}{J(x)}\right)
 \ge\cos(m_0(x)y/2)-y^2/2>1/8 .
\]
Indeed expand $e^{iy(Z-m_0(x))}$ to first order in expectation and
bound its remainder by the second moment divided by two.
The same rotation keeps the real term in $K_*$ above $1/8$ of its
unrotated size. Thus there is no pole. Here $\beta<2.33$,
the real parts of the two grid variables have modulus below $11$
and the sole imaginary part has modulus below $1.25$.
The density has modulus below $50$, $|X|<55$, $|A|,|B|<13$,
$|P|,|1-P|\le8$, $|a|,|b|\le112$, $|V_a|,|V_b|<15000$.
The scores are bounded by $12000$, the entries of $H$ by $10^5$,
and the three moment integrands by $3\cdot10^9$ before weighting.
Substitution bounds every weighted integrand by $10^{12}$.
Truncating the Chebyshev series after degree $127$, then using
exactness and positive weights first in one variable and then the
other, gives total error at most
\[
 8\cdot20^2\cdot10^{12}\rho^{-127}/(\rho-1)<2\cdot10^{-17}.
\]
The code inflates the first six integral enclosures by $10^{-15}$,
and the others by $10^{-12}$, including tails.

Run \texttt{bash check.sh} in \texttt{code/branch}.
The script verifies the Gauss nodes and weights by integer and rational
arithmetic before compiling the verifier. Arithmetic uses IEEE
binary64 with outward expansion by one representable number,
MPFR directed transcendental endpoints at 96 bits, and no contraction
of floating-point operations. The cosine arguments are folded into
$[0,\pi]$, with the endpoints handled exactly. In the real tensor sum
the mixed exponential uses a directed table at $k/4$ and a degree-ten
Taylor polynomial on a residual of modulus below $.126$.
The error allowance $2\cdot10^{-17}$ exceeds
$2(.126)^{11}/11!$. The proposals in \texttt{all.dat} are
hexadecimal binary64 values, and no computations that created this
table are trusted. The final assertions cover all 1,992 nodes,
82 joins and four comparisons. Printed decimal diagnostics are
rounded for readability and are not inputs to the proof.
Comparisons with decimal thresholds use strict inequalities on
binary64 endpoints, so the adjacent representable numbers straddle
the exact decimal when rounding is needed. In the product $.98e$
the verifier multiplies the lower endpoint of the enclosure of $e$ by $.98$
with rounding to nearest; this is harmless, since the factor $.98$ is used only
for the joins, where any factor below $1-10^{-13}/e$ works.
The certificate has its smallest slack on the leftmost patch $[-.600,-.595]$: in the reference run (\texttt{results/branch.txt}) the residual
check there reaches $0.990$ of its threshold $.98e$, with $q=.531$ against $.55$; on every other patch the ratio is
below $0.85$. A replay with an interval library less sharp than MPFR can therefore fail on that patch.

\section{Optimizing the projected upper bound locally}\label{sec:upperdual}

The curvature failure in Section~\ref{sec:correlated-upper} can be removed at
each of the three nonzero test points in Proposition~\ref{prop:obstruction}.
The key changes are to fix the tie by scaling and to optimize the tilts of
\emph{all} the Gram entries. This section concerns a conditional first
moment. Passing to the ordinary law and controlling distant moments are
separate steps.

\subsection{A fixed tie and the full moment test}
Use the scalar equations of Section~\ref{sec:scalarbranch} at $D=1$,
$|r|<1$, $\nu>0$, $0<p<1$, $q\mu>\eta^2$, $\lambda>0$ and
$h_0=1-\lambda-\chi^2>0$. To specify notation, let
\[
 \Lambda=\begin{pmatrix}q&r\eta\\r\eta&\mu\end{pmatrix},
 \quad \Xi=(c,h)^\top\sim N(0,\Lambda),\qquad
 \theta=r\chi .
\]
The law $\pi$ has density
$K^{-1}p^{J/2}\exp(hx-\lambda x^2/2)\varphi(y-c-\theta x)$
relative to length on $x>0,y=\nu,J=1$ and $x=0,y<\nu,J=0$.
Here $\varphi$ is the standard normal density and $K$ normalizes the law.
Put $m=\mathbb E_\pi x$, $g=\mathbb E_\pi y$,
$\psi=g-c-\theta m$, $l=h-\lambda m+\theta\psi$,
$d=x-m$ and $a=y-g-\theta d$. With outer expectation over the
fields the equations and their immediate consequences give
\begin{align*}
 \mathbb E(m^2,m\psi,\psi^2,\psi)&=(q,\eta,\mu,0),&
 \mathbb E\mathbb E_\pi(d^2,da,a^2,J)&=(1,\chi,1-\lambda,p),\\
 \mathbb E\,\partial_{(c,h)}(m,\psi)&=
 \begin{pmatrix}\chi&1\\-\lambda&\chi\end{pmatrix},&
 \lambda(1+q)&=p+\mu+2\theta\eta+\theta\chi .
\end{align*}
Write $S=2\mathbb E\log K$. Use the two projected matrices with
$M_{ij}m_j=g_i$, $M_{ij}^{\top}\psi_i=l_j$ for $j=3-i$,
including the compatible finite-size corrections of
Sections~\ref{sec:corrtransfer} and~\ref{sec:correlated-upper}. The fields have the above law
independently across sites and sides.

For an equilibrium with both ties positive, scale each strategy vector
to make the \emph{opposite} score maximum exactly $\nu$. This is a
bijection, with inverse given by division by each coordinate sum.
Thus both tie levels in $y_i=M_{ij}x_j$ are fixed. There is no
constraint on $|x_i|_n$ or integration over the tie.
Use $\langle u,v\rangle=u^\top v/n$,
$u\otimes v=uv^\top/n$ and $\langle f\rangle$ for a site average.
On each side take the vector of statistics
\[
 V=(cd,hd,md,\psi d,ca,ha,ma,\psi a,d^2,da,a^2,J),
 \qquad \bar V=\mathbb E\mathbb E_\pi V .
\]
Write $z=\langle V\rangle-\bar V=(u_c,u_h,u_m,u_\psi,
v_c,v_h,v_m,v_\psi,\alpha,\beta,\gamma,\delta P)$.
In particular $u_f=\langle f,d\rangle$ and $v_f=\langle f,a\rangle$.
For the common realized activity $P$ the limiting constraints are
\begin{equation}\label{dual:compat}
 \delta P_i=P-p,\qquad
 v_{\psi i}+\theta u_{\psi i}=
 u_{h j}-\lambda u_{m j}+\theta u_{\psi j}.
\end{equation}
The second follows by pairing $y_i-g_i$ with $\psi_i$.

Here and below, when evaluating a limiting expression take all field-only
Gram entries at their expectations. Set
\[
 H(z)=\sup_\tau\{\tau^\top z-\mathbb E\log\mathbb E_\pi
  \exp(\tau^\top(V-\bar V))\},\qquad
 R=\mathbb E\operatorname{Cov}_\pi(V).
\]
Use all tilts keeping both ray precisions strictly positive. In particular
$R$ is the average \emph{conditional} covariance. If $R>0$,
the gradient of the log integral has a local inverse and by convexity
this gives the supremum near zero. Hence
$H(z)=z^\top R^{-1}z/2+o(|z|^2)$. Differentiation to any fixed order
locally uses the polynomial bounds for moments of truncated normals
as in Section~\ref{sec:scalarbranch}.

\paragraph{Covariance notation.}
For fixed input vectors, before conditioning, let $b_i=(M_{ij}m_j,
M_{ji}^\top\psi_j)$ and $t_i=M_{ij}d_j$. Denote the covariance
blocks of $(b,t)$ by $P_b,B,C_0$ in that order, with $B=\operatorname{Cov}(b,t)$.
These are ordinary coordinate covariances, acting also in the direct sum
of the empirical inner products. Put
\[
 D_i=1+\alpha_i,\qquad
 U_i=(u_{m i},r u_{\psi i})^\top,\qquad
 W_i=(r v_{m i},v_{\psi i})^\top,\qquad
 D_i'=D_i-U_i^\top\Lambda^{-1}U_i .
\]
Direct pairing gives
\[
 (C_0 a)_i=D_j a_i+r d_i\langle d_j,a_j\rangle,
 \quad (Ba)_i=U_j a_i+W_j d_i .
\]
$P_b$ has diagonal blocks $\Lambda\otimes I$ (ordinary block notation)
and cross blocks acting only on the spatial spans of $m,\psi$.
Let $(f_i,k_i)^\top=\Lambda^{-1}\Xi_i$. The conditional mean matrix is
\[
 L_{ij}=f_i\otimes m_j+\psi_i\otimes k_j+
        r m_i\otimes f_j+r k_i\otimes\psi_j.
\]
Indeed this is the covariance applied to the adjoint observation
with multipliers $(f,k)$. Pairing with the prescribed inputs and using
$\mathbb E(f,k)^\top(m,\psi)=
\left(\begin{smallmatrix}\chi&-\lambda\\1&\chi\end{smallmatrix}\right)$
by Gaussian integration by parts verifies the targets. Here the expectation
is of the outer product. Put
\[
 C=C_0-B^\top P_b^\dagger B,\qquad
 s_i=a_i+\theta d_i-L_{ij}d_j,\qquad
 \Delta=s-Ca ,
\]
with $\dagger$ the Moore--Penrose inverse. In particular
$s_i\perp\psi_i$. All these formulas for the cost are in limiting
Gram entries.

\begin{proposition}[Optimized upper test]\label{dual:prop}
On compact sets of compatible moment limits with $0<P<1$ and
$D_i-u_{m i}^2/q>0$, the conditional first moment of the number of equilibria with both ties positive, marked
by fixed upper bounds on both matrix norms, has exponential rate at most
the supremum of
\begin{equation}\label{dual:test}
 S+\mathcal E(z_1,z_2)-H(z_1)-H(z_2),
\end{equation}
on typical fields. Here
\begin{align}
 \mathcal E={}&P\log(P/p)-P+p+
 \tfrac12\sum_i[-\log D_i'+\alpha_i+\alpha_i\gamma_j]
 +r\beta_1\beta_2\notag\\
 &+\sum_i\langle a_i,L_{ij}d_j\rangle
 -\tfrac12\langle Ba,P_b^\dagger Ba\rangle
 -\tfrac12\langle\Delta,C^\dagger\Delta\rangle .\label{dual:energy}
\end{align}
\end{proposition}
\begin{proof}
The conditional score covariance is $C$. To handle redundancy one can
first keep $M_{ij}m_j/\sqrt q$, retain only the component of
$M_{ij}^\top\psi_i/\sqrt\mu$ perpendicular to $m_j$, then use the
unit empirical direction of $d_j$ perpendicularized against $m_j$
and project its score off $\psi_i$. These three observation blocks per
matrix have orthogonal isometric adjoints for the Frobenius metric.
Their joint covariance eigenvalues lie in $[1-|r|,1+|r|]$,
so all relevant inverses on the reduced spaces are uniformly bounded,
including after restoring the nonvanishing score scales. For $P_b$ the
deleted coordinates are fixed linear combinations of the retained ones
with bounded norm. Thus $C$ has kernel exactly the two $\psi$ directions.
On spatial coordinates perpendicular to $m_i,\psi_i,d_i$, conditioning
reduces the variance from $D_j$ to $D_j'$. The bounded number of remaining
coordinates costs $O(1/n)$ in normalized log determinant.
These calculations are continuous in feasible Gram entries, even when
generators coincide. For example represent the six generators on each
side by the rows of their positive semidefinite Gram square root, and
use the reduced-space bounds just proved. They also imply that the
$o(1)$ empirical-norm corrections to compatible data change the cost
by $o(1)$ uniformly.

For clarity, the counting step is the fixed-tie version of
Section~\ref{sec:correlated-upper}. There are inactive coordinates with $m$
bounded below and others with $|\psi|$ bounded below, all with bounded
fields, uniformly over the allowed supports. Indeed $m>0$ and $\psi$
is analytic and nonzero almost everywhere by $\mu>0$, so the field
ranges may be chosen with probabilities exceeding the maximal $P$.
This persists under the finite corrections. Hence the conditional
matrices have a density on the active blocks by compression of
$P_{\psi_i^\perp}M_{ij}P_{m_j^\perp}$ on the free subspace.
The same reasoning applies with one extra row, excluding unequal
supports and extra ties almost surely in this range. The incidence
formula for the active linear equations has Jacobian the absolute
product of the two active determinants. Solving each score hyperplane
for a selected inactive coordinate costs $O(\sqrt n)$ there, and
the omitted tilted inactive density divided by its site normalizer
is bounded on the chosen field range.

After fixing scores, the matrix blocks between complements of
$\operatorname{span}(m,\psi,d)$ remain jointly independent of all
other blocks, with projected Gaussian marginals of variance scale $1/n$.
The rest has bounded rank and bounded norm on the mark. Keeping this
norm bound and expanding in the singular values of the rest, a centered
minor of size $b$ has second moment at most $b!n^{-b}$ by the two
covariance contractions. Cauchy--Schwarz thus bounds the Jacobian cost
by $\exp\{nP(\log P-1)+o(n)\}$.

The resulting normalized log density cost, relative to the two products
of $\pi$, is
\[
 P(\log P-1)-\tfrac12\sum_i\log(2\pi D_i')
 -\tfrac12\langle s,C^\dagger s\rangle
 -\sum_i\langle\log\pi_i\rangle .
\]
Use $-\langle s,C^\dagger s\rangle/2=
-\langle a,s\rangle+\langle a,Ca\rangle/2-
\langle\Delta,C^\dagger\Delta\rangle/2$, which is valid since $s_i$ is perpendicular to $\psi_i$, so that $s$ lies in the range of $C$.
Since $y-c-\theta x=a+\psi$, the linear field terms cancel by
\eqref{dual:compat}, the linear $\beta$ terms by $\theta=r\chi$,
and the constant is $S$ by the scalar identities. This gives
$S+\mathcal E$. On each sufficiently fine bin tilt the product laws
by $\tau_i^\top(V_i-\bar V)$, restore the moment cost and drop the
remaining positive support and moment restrictions. The normalized log
product converges to the expectation in $H$ by a quadratic field envelope.
Fixed tilts working to any prescribed strict slack on neighborhoods
suffice by compactness. This proves \eqref{dual:test}.
\end{proof}

\subsection{The two curvature forms}
Suppose $R>0$. Then $c,h,m,\psi$ are linearly independent in $L^2$
by the first four coordinates. Since $h_0>0$, the central Gram matrix
including $d,a$ is positive definite and all costs are smooth nearby.
Split a compatible displacement into $(z,ez)$ with $e=1$ and $e=-1$,
using a separate $z$ in each mode. Mixed terms vanish by side symmetry.
In a single mode the restrictions are
\[
 v_\psi=e(u_h-\lambda u_m+\theta u_\psi)-\theta u_\psi,
 \qquad \delta P=0\ \text{if }e=-1 .
\]
Define $A=(u_c,u_h)^\top$, $F=(v_c,v_h)^\top$,
$U=(u_m,r u_\psi)^\top$, $W=(r v_m,v_\psi)^\top$ and
$\delta=u_c+\theta u_m+r^2u_\psi-e(\chi u_m+r v_m)$.
Then $\mathcal E(z,ez)=Q_e(z)+o(|z|^2)$ where
\begin{align}
 Q_e(z)={}&\frac{(\delta P)^2}{2p}
 +(\lambda-\tfrac12)\alpha^2+e\alpha\gamma+
 \frac{er}{1+er}(\beta-e\chi\alpha)^2\notag\\
 &+A^\top\Lambda^{-1}A+2e U^\top\Lambda^{-1}(F-\chi A)
 -h_0 U^\top\Lambda^{-1}U-\frac{\delta^2}{(1-r^2)q}.
 \label{dual:quad}
\end{align}
In particular the quadratic coefficient of \eqref{dual:test}
on the pair is $Q_e(z)-z^\top R^{-1}z$.

\begin{proof}
Use $\|u\|_*^2=u^\top\Lambda^{-1}u$. At the center $Ba=0$,
$L_{ij}d_j=0$ and $Ca=a+\theta d$. The log and linear terms in
\eqref{dual:energy} give $\alpha^2/2+\|U\|_*^2$ to second order.
The mean term sums to $2e(U^\top\Lambda^{-1}F+W^\top\Lambda^{-1}A)$.
Since $d,a$ are then perpendicular to the fields, the quadratic part
of $\langle Ba,P_b^\dagger Ba\rangle/2$ is
$h_0\|U\|_*^2+\|\chi U+W\|_*^2$.

For the last square put $M=(r m,\psi)^\top$ and
$w=\Lambda^{-1}[A-e(\chi U+W)]$. At first order $\Delta_1$ is
\[
 -e\{\alpha a+r\beta d+f_*\},\qquad
 f_*=\Xi^\top\Lambda^{-1}U+M^\top w ,
\]
and $\Delta_2$ is $e$ times this in the other copy.
Indeed $L_{12}d_2=e(\Xi^\top\Lambda^{-1}U+M^\top\Lambda^{-1}A)$
and $(B^\top P_b^\dagger Ba)_1$ contributes
$M^\top\Lambda^{-1}(\chi U+W)$ to first order.
The central covariance splits orthogonally. The $d$ direction has
mode variance $1+er$, while $a-\chi d$ has unit covariance and
squared length $h_0$. Their contribution to the half square is
$h_0\alpha^2+(\chi\alpha+r\beta)^2/(1+er)$.

On the field span the covariance maps $f$ to
$f-M^\top\Lambda^{-1}\langle M,f\rangle$ and has kernel $\psi$.
By compatibility $f_*\perp\psi$.
Since $\Lambda-\langle M,M^\top\rangle=
\operatorname{diag}((1-r^2)q,0)$, solving on the image gives
\[
 \langle f_*,C^\dagger f_*\rangle
 =\langle f_*,f_*\rangle+\frac{\langle r m,f_*\rangle^2}{(1-r^2)q}
 =\|U\|_*^2-w^\top\Lambda w+\frac{\delta^2}{(1-r^2)q}.
\]
For the last equality expand the square and use Gaussian integration
by parts to get
$\langle M,\Xi^\top\Lambda^{-1}U\rangle+\Lambda w=(\delta,0)^\top$.
Combining the displayed terms yields \eqref{dual:quad}.
\end{proof}

\begin{proposition}[Strict local curvature, computer assisted]\label{dual:cert}
At each of the scalar solutions of Proposition~\ref{prop:obstruction}
with $r=-9/20,-1/4,2/5$, the matrix $R$ is positive definite and
\[
 Q_e(z)<\tfrac{93}{100}z^\top R^{-1}z
 \quad\text{for both modes and every nonzero compatible } z .
\]
Consequently \eqref{dual:test} has a strict quadratic maximum at the
central moments on some neighborhood. The assertion supplies neither
a size for that neighborhood nor an upper bound on its complement.
\end{proposition}
\begin{proof}
The contraction in Proposition~\ref{prop:obstruction} puts each root in
the cube of radius $2\cdot10^{-8}$ at the same binary64 center, since
$10^{-8}/(1-.05)<2\cdot10^{-8}$. The files
\texttt{dual\_moments.cpp}, \texttt{dual\_check.py} and
\texttt{dual.sh} implement the following checks.

Let $Z=\nu-y$, $b=\mathbb E_\pi Z$ and $L=\sqrt{\lambda+\theta^2}$.
Use $A_*= (h+\theta(\nu-c))/L$, $B_*=\nu-c$,
$M_0=\mathbb E_\pi J$, $Z_0=1-M_0$.
For the positive moments $M_k=\mathbb E_\pi x^k$,
$Z_k=\mathbb E_\pi Z^k$ start with $M_1=m$, $Z_1=b$ and use
\[
 M_k=\frac{(k-1)M_{k-2}+A_*L M_{k-1}}{L^2},
 \quad Z_k=(k-1)Z_{k-2}+B_* Z_{k-1}
 \qquad (2\le k\le4).
\]
These follow by integration by parts. As $xZ=0$, they determine the
covariance of $(x,Z,x^2,Z^2,J)$. Transform it using
$d=x-m$, $a=b-Z-\theta d$ and integrate all 78 upper triangular
entries.

Use the same interval tensor rule and changes of variables as
Proposition~\ref{prop:obstruction}, order 64 on each of 32 equal panels
of $[-12,12]$ per axis. On the one-variable Bernstein ellipses of
parameter $13/8$, that proof gives $|M_0|,|Z_0|<12$,
$|Lm|,|b|<130$, $|A_*|<7.71$, $|B_*|<10.27$ and joint density
modulus below one. With $.47<L<.55$, $|\theta|<.26$ and
$|\theta/L|<.5$, this gives $|m|<277$, $|\psi|<206$ and
$|c|,|h|<12$. The recurrences bound each pair of second, third
and fourth moments respectively by $5400,110000,2300000$.
Each raw covariance entry thus has modulus below $3.2\cdot10^7$,
and the linear transformation to $V$ modulo constants has maximum
absolute row sum below $600$. The tensor error per entry is at most
\[
 8\cdot24^2\,(13/8)^{-127}(13/8-1)^{-1}\,2\cdot10^{13}
 <3\cdot10^{-10}.
\]
Outside the square the independent standard Gaussian radius $R_0$
exceeds $12$. With $t=1+R_0$, $|A_*|,|B_*|<2t$, the truncated
normal mean bound and recurrences give moment bounds
$7t,50t^2,300t^3,2000t^4$ respectively on both rays.
Thus $|\psi|<12t$ and by Cauchy--Schwarz each covariance entry is
bounded by $10^8 t^4$. Integration against $R_0 e^{-R_0^2/2}$
above $12$ costs less than $10^{-17}$. The code adds $10^{-8}$
per entry.

For a symmetric interval matrix use the midpoint plus or minus the
diagonal of row sums of radii as upper and lower bounds in quadratic
form order, by $2|xy|\le x^2+y^2$. Check positivity of the lower
bound on $R$ and invert the upper bound $R_+$. Eliminate $v_\psi$
and, for the odd mode, $\delta P$. Polarize
$.93 z^\top R_+^{-1}z-Q_e(z)$ in the remaining coordinates using
intervals, round outward to multiples of $2^{-60}$ and check the
lower matrix bound. All these final checks use rational arithmetic.
The following are strict lower bounds on the smallest successive
Schur pivots, in coordinate order.
\[
\begin{array}{c|ccc}
 r & R\text{ lower bound} & e=1 & e=-1\\\hline
 -9/20&.00465&.0993&.1898\\
 -1/4&.00520&.1473&.1977\\
 2/5&.00467&.2126&.2604
\end{array}
\]
As $R^{-1}\succeq R_+^{-1}$, these checks suffice.
\end{proof}

\section{A sufficient pair comparison for the stationary law}\label{sec:discussion}

There are three distinct obstructions. The estimates above resolve the transfer obstruction for the certified stationary branch at every fixed interior point of its interval. They also remove the centering difficulty and give the central rotation kernel on this branch, as detailed below. Global exclusion is a different matter, both for a pair of equilibria in the lower argument and for a single equilibrium in the projected upper bound.

\subsection{Exact centering without a small-correlation assumption}

\begin{proposition}\label{prop:branchcenter}
At a fixed $r\in[-0.60,1)$ on the branch of the computer-assisted Theorem~\ref{thm:certpath}, bounded approximations with all properties listed in Lemma~\ref{lem:approx} exist, with the input field correlation held at its population value. Their transfer tests are strict. The same conclusion holds for the separate solution of Theorem~\ref{thm:scalar-edge} for sufficiently small positive $1+r$.
\end{proposition}
\begin{proof}
Use the ray law and notation of Section~\ref{sec:upperdual}, with $B=\sqrt q$, $T=\sqrt\mu$, $c=Bz$, $h=Tw$ and $\rho_*=r\eta/(BT)$. Here $\eta$ is the scalar moment $\mathbb E m\psi$. At full strength set $u=m/B$, $v=\psi/T$. Their Gram matrix has positive determinant by $\mathbb E\psi=0$, $\mathbb E m>0$, $\mu>0$. Their derivative matrix has diagonal entries $B\psi_c/T,Tm_h/B$ and both off-diagonal entries $m_c$. Thus the $\sigma$ in the simple signed bound \eqref{eq:signeddiag} equals $\sigma_0$ in Theorem~\ref{thm:certpath}. The bound is strict in both stated ranges. The balanced form of the test in \eqref{eq:ctbalanced} is unnecessary.

Saturate the two inputs outside $[-b,b]$ and truncate the two positive free coordinates to $[e^{-b^4},b^2]$ as in the proof of Lemma~\ref{lem:approx}. This uses only fixed positive precisions and a nonsingular field law. Denote conditional means by $m_b,y_b$, set $q_b=\mathbb E m_b^2$, $u_b=m_b/\sqrt{q_b}$, and put
\[
 G_b=y_b-\sqrt{q_b}\,z-r\,\mathbb E(\partial_z u_b)m_b,\qquad
 d_b=\mathbb E\partial_w m_b,\qquad \ell_*=\eta/(BT).
\]
Before correction these converge to $\psi,T$ for $G_b,d_b$ respectively, with the moment and derivative convergence of that construction. In particular $\mathbb E u_bG_b\to\eta/B$. All expectations here use $\rho_*$.

Change $y_b$ additively by a linear combination of two smooth functions supported in a fixed compact set of fields, imposing
\[
 \mathbb E u_b G_b=\ell_* d_b,\qquad
 \mathbb E G_b^2=(1-b^{-4})^2d_b^2.
\]
The limiting linearization is the pair of integrals against $u$ and $2\psi$. Their linear independence allows two such test functions with invertible matrix, for instance by cutting off the two functions themselves in a sufficiently large ball. The residuals tend to zero and the second derivatives are bounded, so the inverse function theorem gives coefficients tending to zero. Scale the positive inactive slack by the ratio of the new to old conditional mean slack. This is a positive factor converging to one with derivatives on this compact set, since there the limiting mean slack is strictly positive. It leaves $m_b$ and both label probabilities unchanged. All required moment, entropy and derivative limits persist.

Now $v_b=G_b/\|G_b\|_2$ and $\kappa_b=1-b^{-4}$ give
\[
 r\kappa_b\mathbb E u_bv_b=\rho_*,
 \qquad
 y_b=\sqrt{q_b}\left(z+\kappa_b\mathbb E(\partial_w u_b)v_b+
                         r\mathbb E(\partial_z u_b)u_b\right).
\]
The Gram and transfer conditions persist by openness in Theorem~\ref{th:signed}, including for the nonsymmetric derivative after correction. The weight exponent tends to $\mathcal S$ by the two-ray entropy identity in Section~\ref{sec:bounded}. In particular the nonlinear fixed-point estimate there, which had required $|r|$ small, can be bypassed.
\end{proof}

\subsection{The remaining pair comparison is at identical noise}

\begin{proposition}[A sufficient global lower test]\label{prop:branchlower}
At any fixed point covered by Proposition~\ref{prop:branchcenter}, impose the following additional hypothesis. In \eqref{eq:hardgain} and \eqref{eq:hardstrict} take the field to be the \emph{pair} $(z,w)$, use the untruncated ray law of Section~\ref{sec:upperdual} and center by its two conditional means with $D=1$. Require the strict comparison \eqref{eq:hardstrict} on the indicated nonzero cross moments for all interior overlaps. Then for every deterministic integer sequence $k_n/n\to p$ and every $\delta>0$, with probability tending to one,
\[
  Z_{n,k_n}\ \ge\ e^{n(\mathcal S-\delta)} .
\]
No comparison at a second noise correlation is required.
\end{proposition}

\begin{proof}
We give the changes to the proof of Theorem~\ref{thm:hardpair}, since the reverse observations are now present. Work at fixed sufficiently large cutoff $b$, always with $\kappa_b<1$. Use the empirical correction of Section~\ref{sec:paircorr} for both conditional means and the two fixed activity counts $k_n$. First set $p_b=p$ by the signed bump at the end of Lemma~\ref{lem:hardapprox} using a compact bump of mean one in the two fields. This is possible by uniform positivity on compact subsets of each open ray and local density convergence. It leaves all conditional moments of order at most two unchanged. The corrections cost $o(1)$ uniformly at fixed $b$, as the means of the free coordinates and both label probabilities have positive lower bounds there. Enlarge the projection cuts to the span of both axes and both input fields. Compressing off this span for the good Gram estimate uses a bounded field box with positive definite Gram for the two axes and the centered second strategy on the first inactive set. Such a box exists by positive definiteness of the population axis Gram and strictly positive conditional variances and inactivity probabilities. The determinant floor argument in the proof of Theorem~\ref{th:linear} (exposing both matrices in matching orientation on $\operatorname{span}(U_j,V_j,x_j^1,x_j^2)$) then applies. For the finite angle comparison, hard conditioning projects the strategy off $U$ only. The noisy observation reduces the remaining covariance by at most a fixed factor for each fixed $b,r$, by the precision comparison preceding the angular integration in the proof of Theorem~\ref{th:linear} (the bound $\mathcal C\succeq(1+2C_\kappa)^{-1}\mathcal C_h$ there).

In the central calculation, use bulk directions projected off both axes. In the notation of Section~\ref{sec:correct}, the normalized input and score axis errors $h,l$ are $O_b(\log^2 n/\sqrt n)$. At zero axis errors the bulk has exactly the two-direction paired covariance in Section~\ref{sec:hardpair}. The axis block is independent of it. Its cross-copy covariance vanishes at zero overlaps. The expansion of the normalized log correction has error
\[
 O_b\big(\Delta^2(\|u\|+\|c\|)+\Delta^3\big),
 \qquad \Delta=\|h\|+\|l\|,
\]
where $u,c$ are the input overlaps and the crossed input-score products in that calculation. The cancellation of the degree-two terms in the axis errors holds for every self projection. It follows by expanding the inverse covariance at zero overlaps as in Section~\ref{sec:correct}. This expansion uses bounded inverse matrices, which hold at fixed $b,|r|<1$ on compact interior overlaps for $|t|\le1$ by the paired and noisy covariance lower bounds. The additional small-$|r|$ estimate in Section~\ref{sec:paircorr} concerned bounding the remaining bulk quadratic, which here is retained exactly. The reference product error on writing $h_*$ for the norm of the eight cross moments is $o(n)h_*^2+O_b(\log^4 n\,h_*)+o(1)$ by the length and projection cuts, as in the reference product estimate in that section. The axis error after multiplication by $n$ is $o(1)$ on the CLT scale and is absorbed by the lattice estimate of Section~\ref{sec:hardpair}. Axis changes to the log determinant are $o(1)$ at vanishing overlaps. Thus the central limit uses precisely \eqref{eq:hardcancel}.

For the limiting site law, $R=y-g-\theta(x-m)$, so the conditional moments $A,C,V$ in \eqref{eq:hardK} are $m_h,m_c,\psi_c$ respectively by differentiating the ray density. Consequently $\operatorname{spr}(\mathcal K)\le(1+\max(r,0))\sigma_0<1$ by Lemma~\ref{lem:Kspec}. Convergence of the approximations and the uniform exponential moments needed for the small ball follow from positive fixed Gaussian precisions and affine locations, with the compact slack corrections above. In particular the radius of that ball can be chosen before $b$. The central integral as $b\to\infty$ therefore has rotation kernel $\det(I-t^2\mathcal K^2)^{-1/2}$, conditional on excluding the noncentral part.

For that exclusion at fixed $b$ remove nearly identical supports by the weight bound, since $p<1/2$ and $\mathcal S>0$. For extreme angles use the pin density bound with projection off $U$ only given above and the original direction cap estimate in Section~\ref{sec:hardpair}. On the cuts the cosines after projection off either one or both axes differ by $o(1)$ because the centered deviations have small axis projections. Thus, after this removal, compact-angle estimates for the two bulk directions suffice. At fixed interior angles the normalized correction along $t_n\to1$ tends to \eqref{eq:hardgain}, since the two axis errors vanish. Conditional on the paired fields the coupling entropy upper bound and the passage $b\to\infty$ are exactly those of Section~\ref{sec:hardpair}. The limiting conditional mean of $x$ is strictly positive, the slack and active laws have no boundary atoms, and the label and score separation argument there excludes angles tending to the extremes as $b$ grows. The stated hypothesis handles the compact remainder. The near-zero noise estimate, Hermite argument and rotation conclusion then apply without change. Letting $b$ grow after the dimension limit gives the result.
\end{proof}

\paragraph{Scope of Propositions~\ref{prop:branchcenter} and~\ref{prop:branchlower}.} The two proofs use the law only through the following properties. These are: $-1<r<1$; the two-ray form with Gaussian free coordinates of strictly positive precisions and locations affine in the fields; a constant positive prefactor of the active ray; $0<p<1/2$; $\nu>0$; $m>0$ almost surely; $D=1$, $\mathbb EX^2=1$ and $\mathbb EXY=(1+r)\chi$ with $\theta=r\chi$; the centering identities \eqref{eq:projs}; a positive definite field covariance and Gram matrix of $m,\psi$; the symmetric field derivative with $\mathbb E\partial_{(c,h)}(m,\psi)=\left(\begin{smallmatrix}\chi&1\\-\lambda&\chi\end{smallmatrix}\right)$ and a strict signed test $(1+\max(r,0))\sigma_0<1$; $\mathcal S>0$, where $\mathcal S$ is the exponent \eqref{eq:hardrate} at $D=1$; and \eqref{eq:hardstrict}. Stationarity $\alpha^2=p$ is used only to identify \eqref{eq:hardrate} with the stationary value. For any law with these properties the conclusion of Proposition~\ref{prop:branchlower} holds with $\mathcal S$ given by \eqref{eq:hardrate}.

The test in Proposition~\ref{prop:branchlower} holds near zero sum by Section~\ref{sec:pair}. The proof allows the activity to change with a support constraint. Before studying that region, we describe what can be proved about the same test at an arbitrary fixed point of the certified segment.

\section{Boundary cost and the remaining entropy minimum}\label{sec:fixed}
\subsection{The sharp boundary cost at any fixed correlation}\label{sec:fixed-endpoint}

A second entropy identity uses separate Gaussian tests on the two rays. It applies to both signs of $r$ and gives the exact lowest limiting cost at extreme overlaps. Throughout this section we use the unscaled centered strategy $X=x-\mathbb E_z x$ with $\mathbb E X^2=1$, and $Y=y-\mathbb E_z y$. The marginal law $\pi_z$ has tie $\nu$, activity $J$, $\mathbb E J=p\in(0,1)$ and $\zeta=\mathbb E XY$. Let $\mathfrak h$ be its average conditional differential entropy with respect to length on the two rays, including the entropy of the label. The exponent in \eqref{eq:hardrate}, at $D=1$ is
\[
 S=2\mathfrak h-\log(2\pi)-\mathbb E Y^2
       +\frac{r\zeta^2}{1+r}+p(\log p-1).
\]

\begin{proposition}\label{prop:fixed-endpoint}
Fix $|r|<1$. Suppose $\pi_z$ has finite second moments, finite $\mathfrak h$ and continuous positive densities on both open rays for almost every field. For the gain and couplings of \eqref{eq:hardgain}--\eqref{eq:hardstrict}, with $|u_i|<1$,
\begin{equation}\label{eq:fixed-cost}
 \liminf_{\max_i |u_i|\to1}\big({\cal I}_1+{\cal I}_2-{\cal G}\big)= S .
\end{equation}
In particular, at each fixed point of the certified stationary segment $-0.60\le r<1$, including $-9/20$, there is a strict gap sufficiently close to the boundary since $S={\cal S}>.091$ by the computer-assisted Theorem~\ref{thm:certpath}.
\end{proposition}

\begin{proof}
Write $u_i=\mathbb E X^1 X^2$ on side $i$, $s_i=\sqrt{1-u_i^2}$, and $\gamma=N(0,1)$. For side $i$ and $j=3-i$, define
\[
 F_*=\frac{X^2-u_iX^1}{s_i},\qquad
 W=\frac{Y^2-u_jY^1}{s_j},\qquad
 U_i=\begin{pmatrix}\zeta&b_i\\ c_i&d_i\end{pmatrix}
 =\mathbb E\begin{pmatrix}X^1\\ F_*\end{pmatrix}(Y^1,W).
\]
Superscripts on the site variables denote copies. The two variables $X^1,F_*$ are orthonormal. Put $W_*=W-b_iX^1-d_iF_*$ and define
\[
 Z_i=\begin{cases}
  \sqrt p\,F_* &\text{if } J^2=1,\\
  W_* &\text{if } J^2=0 .
 \end{cases}
\]
Given the first copy and fields, $F_*$ is known on $J^2=0$, so the two affine changes of free coordinate have slopes $\sqrt p/s_i$ and $1/s_j$. Let $\mathfrak b_i$ denote the entropy of $J^2$ given the fields and the first copy, averaged over these data. Let $\mathfrak k_i$ be the relative entropy of $Z_i$ from $\gamma$ conditional on those data \emph{and} $J^2$, again averaged. At finite information the chain rule gives
\begin{align*}
 \mathfrak h-{\cal I}_i
 &=\mathfrak b_i+p\log(s_i/\sqrt p)+(1-p)\log s_j
   +\tfrac12\log(2\pi)+\tfrac12\mathbb E Z_i^2-\mathfrak k_i,\\
 \mathbb E Z_i^2
 &=p+\mathbb EW^2-b_i^2-d_i^2
  -\mathbb E\big[p F_*^2(1-J^2)+W_*^2 J^2\big].
\end{align*}
In the second line $J^2$ is the activity of copy two. Substitution in the gain of \eqref{eq:hardgain} gives the identity
\begin{align}
 {\cal I}_1+{\cal I}_2-{\cal G}
 &= S+\frac{d_1^2-2r d_1 d_2+d_2^2}{2(1-r^2)}
    +\sum_i\bigg[\mathfrak k_i-\mathfrak b_i+
       \frac{(b_i-r c_j)^2}{2(1-r^2)}\notag\\
 &\hspace{36mm}+\frac12\mathbb E\big[p F_*^2(1-J^2)+W_*^2 J^2\big]\bigg].
 \label{eq:ray-split}
\end{align}
Indeed the $(1,1)$ entry of $\Psi_r$ contributes $r\zeta^2/(1+r)$ to that function. For each of the other off-diagonal costs one uses
$b^2/2-\Psi_r(b,c)=(b-rc)^2/(2(1-r^2))$ in scalar notation.

Consider a sequence of couplings approaching the boundary along which the cost is bounded above. Since $\mathfrak b_i\le\log 2$ and $|c_i|\le\|Y\|_2$, the quantities $b_i,d_i,\mathfrak k_i$ stay bounded. Testing the latter entropy against $Z_i^2/4$ bounds $\mathbb E Z_i^2$. Hence $\mathbb EW^2$ is bounded by the second line of the chain rule calculation and \eqref{eq:ray-split}. Neither overlap can tend to $-1$, since
\[
 2(1+u_i)=\mathbb E(X^1+X^2)^2\ge
 \Pr(x^1>2\mathbb E_z x+1)>0.
\]
Pass to a subsequence where one overlap tends to one. On that side $x^2-x^1\to0$ in $L^2$, and on the other side $y^2-y^1\to0$ in $L^2$ by the bound on $W$. Thus on both sides $\Pr(J^1\ne J^2)\to0$. Indeed a disagreement requires that either the corresponding difference exceeds a fixed small tolerance in magnitude or the positive free amplitude on the relevant ray is at most that tolerance. The latter mass tends to zero as the tolerance decreases under the fixed marginals. Consequently $\mathfrak b_i\to0$ by the binary entropy bound on the disagreement indicator. This proves the lower bound in \eqref{eq:fixed-cost}.

\paragraph{Attaining the limit.}
Use the same coupling on the two sides. Keep the label fixed, and at fixed field and label let $A$ be the free coordinate ($x$ or $y$) of copy one. For $\delta>0$ form $A'=A+\sigma N$ with independent $N\sim\gamma$, using $\sigma=\delta/\sqrt p$ on the active ray and $\sigma=\delta$ otherwise. Take the second free coordinate $A''$ to be the increasing quantile transport of $A'$ back to the conditional law of $A$.

We have $\mathbb E|A''-A'|^2=o(\delta^2)$ including the average over fields and labels. In fact at an interior point $A$ the conditional distribution function $G$ is differentiable with strictly positive derivative. At $A+\sigma N$ its difference from the convolved distribution function is $o(\sigma)$ for each fixed $N$, by first-order expansion and the centered Gaussian increment. One can restrict the convolution to increments within a fixed small neighborhood, since the omitted Gaussian tail is $o(\sigma)$. Applying $G^{-1}$ gives $(A''-A')/\sigma\to0$ almost surely. Uniform integrability of the square follows from
$\mathbb E|A''-A'|^4\le3\sigma^4$ conditionally, since monotone transport minimizes every convex difference cost compared with the original coupling $(A,A')$. This last fact follows by uncrossing pairs on finite ordered sets and then taking quantile approximations.

Thus $\mathbb E(x^2-x^1)^2=\delta^2+o(\delta^2)$ and $\mathbb E(y^2-y^1)^2=(1-p)\delta^2+o(\delta^2)$. Both overlaps equal $u=1-\delta^2/2+o(\delta^2)$, so both $s_i\sim\delta$ and $\mathbb E W^2\to1-p$. The crossed strategy-score expectations both equal $\zeta$, since the labels coincide and $x^1(\nu-y^2)=x^2(\nu-y^1)=0$. Hence $b_i,c_i,d_i\to0$, and
\[
 {\cal G}=-2\log\delta+\mathbb E Y^2-(1-p)
             -\frac{r\zeta^2}{1+r}+o(1).
\]
At fixed field and label the second coordinate is a bijective function of $A'$ up to null sets. Its mutual information with the first equals $h(A')-h(\sigma N)$ in conditional differential entropy notation. Here $h(A')\to h(A)$ because convolution cannot decrease entropy and upper semicontinuity follows from lower semicontinuity of relative entropy to a normal and convergence of second moments. This limit averages over fields and labels by the lower bound $h(A)$ and the integrable upper bound from comparison with a standard normal. Adding the entropy of the common label gives
\[
 {\cal I}_i=\mathfrak h-\log\delta+\tfrac p2\log p
                  -\tfrac12\log(2\pi e)+o(1).
\]
Subtracting the gain proves sharpness.
\end{proof}

The identity \eqref{eq:ray-split} gives a necessary condition for failure at interior overlaps, namely $\mathfrak b_1+\mathfrak b_2\ge S$. The boundary result does not rule out such failures on compact interior sets at the fixed test correlations.

\subsection{An attained moment problem and its dual}
Fix a stationary solution covered by Proposition~\ref{prop:branchcenter} with $|r|<1$. On each side put $D=(X,Y-r\chi X)^\top$ and use the four raw cross moments $a=\mathbb E D^1(D^2)^\top$. The conditional mean of $D$ is zero. Write $\Pi$ for the joint field and two-site law with conditionally independent copies. Let $\mathcal C$ be the laws with the two field-site marginals fixed at the given ones. Define
\[
 I(a)=\inf_{\Gamma\in\mathcal C:\ \mathbb E_\Gamma D^1(D^2)^\top=a}
              D_{\rm KL}(\Gamma\Vert\Pi).
\]
This value is infinite if infeasible. The set of feasible $a$ is compact, and every finite infimum has a unique minimizer. Indeed fixed marginals give tightness, closedness and uniform integrability for the cross moments by the second-moment tails. With the sites realized in a closed space including their endpoints, all discontinuities at endpoints are marginal null. The conditional means are continuous in the fields. Relative entropy is lower semicontinuous and strictly convex at finite costs. This proves the assertions and also lower semicontinuity and convexity of $I$.

Here is a four-parameter outer dual, with an inner normalization that can be computed by finite matrix scaling and a limit. For a real $2$-by-$2$ matrix $L$ write
\[
 B(L)=\sup_{\Gamma\in\mathcal C}
       \{\mathbb E_\Gamma (D^1)^\top L D^2-D_{\rm KL}(\Gamma\Vert\Pi)\},
 \qquad I(a)=\sup_L\{\langle L,a\rangle_{\rm F}-B(L)\}.
\]
The second identity is closed convex biconjugation. For $B$ first replace each $D$ by a bounded finite-valued quantization with $L^2$ error tending to zero. The reward error is bounded uniformly on $\mathcal C$ by Cauchy--Schwarz. At fixed field $z$ let $v_b$ be the quantized values and $p_b$ their conditional probabilities, dropping zero probabilities. With $L_{bc}^*=v_b^\top L v_c$, the integrand giving $B$ for this quantization is
\[
 \min_{\alpha,\beta}\left\{
 \sum_b p_b(\alpha_b+\beta_b)
 +\sum_{b,c}p_b p_c\exp(L_{bc}^*-\alpha_b-\beta_c-1)\right\}.
\]
Indeed the maximizing probability table with both marginals $p_b$ exists by compactness, is positive by mixing toward the product if necessary, and has entries given by the summands in the second sum by Lagrange multipliers. Inside each cell take the original conditional distributions independently, minimizing entropy by the chain rule. The table is measurable in $z$ by uniqueness and continuity on every fixed positive support. Continuity follows by coupling nearby marginals with mismatch tending to zero and using these couplings on both indices to approximate any table. Equivalently the minimum can be taken as an infimum over rational potentials. Integration and passage to the quantization limit therefore give $B$ without a joint-density existence assumption on limiting optimizers. The outer supremum need not have finite multipliers at a boundary moment.

\paragraph{The test at $r=-9/20$.}
At this root and throughout the certified interior segment of the computer-assisted Theorem~\ref{thm:certpath} the comparison holds near zero cross moments. To see this let $\mathbf a$ stack both sets of four moments, with product order as in Section~\ref{sec:hardpair}. Under $\Pi$ the covariance on one side is $\mathbb E[(\mathbb E_z DD^\top)^{\otimes2}]$. The two-side block diagonal matrix $\Sigma$ is positive definite. The Gaussian ray bounds give a moment generating function near zero. Testing the entropy with the ordinary joint exponential tilt $\Sigma^{-1}\mathbf a$ gives a lower bound $\mathbf a^\top\Sigma^{-1}\mathbf a/2-O(|\mathbf a|^3)$. The gain \eqref{eq:hardgain} is a real-analytic function of $\mathbf a$ near zero, since $u_i$, $\mathbb E\|W_i\|^2$ and $U_i$ are rational in $\mathbf a$ and $s_1,s_2$ for fixed marginals. Its constant and linear terms vanish and its quadratic term is $Q_1$ of \eqref{eq:hardquad}, so $\mathcal G=Q_1(\mathbf a)+O(|\mathbf a|^3)$. Put $H_t=Q_t''$ for real $|t|\le1$. It is a rational function of $t$ without poles there, since $r^2t^2<1$, and $H_t=0$ at $t=0$ since every term of $Q_t$ carries a factor $t$. By \eqref{eq:hardcancel},
\[
 \det(\Sigma^{-1}-H_t)=\frac{\det(I-t^2\mathcal K^2)}{(1-r^2t^2)^2\det\Sigma}.
\]
On the certified segment Lemma~\ref{lem:Kspec} and Theorem~\ref{thm:certpath} give $\operatorname{spr}(\mathcal K)\le(1+\max(r,0))\sigma_0<.96$. So $\det(I-t^2\mathcal K^2)=\prod_l(1-t^2\kappa_l^2)\ne0$ for real $|t|\le1$, where $\kappa_l$ are the eigenvalues of $\mathcal K$. The smallest eigenvalue of the symmetric matrix $\Sigma^{-1}-H_t$ is continuous in $t$, positive at $t=0$ and never zero on $[0,1]$. Hence $\Sigma^{-1}-Q_1''>0$. Thus the gap is at least $c|\mathbf a|^2$ locally. Neither sign of $r$ is discarded.

By Proposition~\ref{prop:fixed-endpoint} the remaining lower test is the strict positivity of the attained minimum
\[
 \min\{I(a_1)+I(a_2)-{\cal G}(a_1,a_2):
   \ |\mathbf a|\ge d,\quad |u_i|\le1-d\}
\]
on feasible moments for a sufficiently small fixed $d>0$. The gain is a continuous function there since all input and score terms are given by the marginal and cross moments. The two matrices need not agree or be transposes. At $-9/20$ the upper Hessian check in Proposition~\ref{dual:cert} also requires a global argument. Neither comparison follows from the local checks; Section~\ref{fixed:sec} gives the identification that results from the two global comparisons proved with computer assistance in \cite{exact}.

\partheading{Part IX}{The matching lower bound near zero sum}
\section{A family of lower bounds indexed by support}\label{sec:tilts}
For the analysis near zero sum write $\epsilon=1+r$, $\rho=-r=1-\epsilon$. Let $p_1=\Phi(-a_1)$, where $a_1>0$ is determined by
\[
 \mathbb E(G-a_1)_+^2=\rho p_1,\qquad G\sim N(0,1).
\]
Thus $a_1=a_*$ in \eqref{eq:negativep}, and Theorem~\ref{thm:negative} gives the exact exponent $-p_1\log\rho$ at support share $p_1$. To compare adjacent shares we vary the weight of the active ray in the two-field law of Section~\ref{sec:scalarbranch}, keeping $D=1$. At fixed $\epsilon$ use $(c,h)$ jointly centered normal, of variances $q=s^2,\mu$ and covariance $r\eta$. Here $\eta$ is a field moment, distinct from the small parameter $\epsilon$. With $\chi>0$, set $k=\rho\chi$, $\theta=-k$, and take a real parameter $w$. The use of $k$ for the scale in this proof is local. Support sizes will be denoted by $k_n$.
At fields $z=(c,h)$ take the probability density
\begin{equation}\label{eq:tilted-ray}
 \pi_z(x,y)=K^{-1}\alpha^J
       \exp(hx-\lambda x^2/2)\varphi(y-c+kx),
 \qquad \alpha=k e^{\epsilon w},
\end{equation}
on $x>0,y=\nu,J=1$ and $x=0,y<\nu,J=0$, with respect to length in the free coordinate. The standard normal density is $\varphi$. Use the conditional means $m_x=\mathbb E_z x$, $g_y=\mathbb E_z y$, $\psi=g_y-c+k m_x$. The equations to be solved are
\begin{equation}\label{eq:tilted-system}
 \mathbb E (m_{x,h},m_x^2,m_{x,c},m_x\psi,\psi,\psi^2)
       =(1,q,\chi,\eta,0,\mu).
\end{equation}
Subscripts after a comma denote field derivatives holding the other field fixed. Define $p=\mathbb E J$ and the score
\begin{equation}\label{eq:tilted-score}
 {\cal S}_w=2\mathbb E\log K+p\log(p/\alpha^2).
\end{equation}
The choice $\alpha=\sqrt p$ recovers the stationary equations \eqref{eq:coupledscalar}, as the identities in the proof below show. For general $\alpha$ we must retain the logarithmic correction to the score. We require positive precision $k^2+\lambda$ on the active ray, which allows $\lambda$ itself to have either sign.

\begin{theorem}[Tilting the activity]\label{thm:tilt-branch}
Fix a compact interval $I_w$. There are $\epsilon_0>0$ and $C^\infty$ functions of $(\epsilon,w)\in(-\epsilon_0,\epsilon_0)\times I_w$ whose restrictions to $\epsilon>0$ are the six rescaled parameters ($u,b,C,\Lambda,N,H$ of the proof) of a branch of solutions with $L^2=k^2+\lambda>0$, and
\begin{align*}
 \epsilon s&=u_*+O(\epsilon),\qquad u_*=\frac4{3\sqrt2\pi},&
 \nu&=\frac2{3\sqrt\pi}+O(\epsilon),\\
 \chi&=\frac1{\sqrt2}-\frac{\pi/2-1}{2\sqrt2}\epsilon^2+O(\epsilon^3),&
 \lambda&=w\epsilon^3\big(u_*^{-2}+O(\epsilon)\big),\\
 \mu&=w^2\epsilon^2\big(3/4+O(\epsilon)\big),&
 \eta&=-w\epsilon\big(1/\sqrt2+O(\epsilon)\big).
\end{align*}
For $w\ne0$ the field covariance is positive definite. At $w=0$ use the limiting one-field law. On this branch
\begin{align}
 p&=p_1+\tfrac34w\epsilon^2+O(\epsilon^3),\label{eq:p-map}\\
 {\cal S}_w&=-p_1\log\rho+\tfrac34(w-w^2)\epsilon^3+O(\epsilon^4).\label{eq:score-map}
\end{align}
The errors are $\epsilon^3$, respectively $\epsilon^4$, times $C^\infty$ functions of $(\epsilon,w)$; in particular they hold under any fixed number of derivatives in $\epsilon$ and $w$. The activity $p$ and the score $\mathcal S_w$ are likewise restrictions to $\epsilon>0$ of $C^\infty$ functions of $(\epsilon,w)$, and \eqref{eq:p-map}--\eqref{eq:score-map} are their Taylor expansions in $\epsilon$. For $w\ne0$ the signed transfer test \eqref{eq:signedoptimal} and the spectral-radius test for \eqref{eq:hardK} are strict. The one-field tests hold at $w=0$.
\end{theorem}

\begin{proof}
For $R_*=y-c+kx$ one has $\partial_h\log K=m_x$, $\partial_c\log K=\psi$. In particular $m_{x,h}=\operatorname{Var}_z x$, $m_{x,c}=\operatorname{Cov}_z(x,R_*)$, $\psi_c=\operatorname{Var}_z R_*-1$. Write $X=x-m_x$, $Y=y-g_y$. The equations imply $\mathbb E X^2=1$ and $\mathbb E XY=(1+r)\chi=\zeta$. Integration of $\partial_x(x\pi_z)$ on the active ray gives
\[
 p=\lambda(1+q)-\mu-2\theta\eta-\theta\chi .
\]
Here $\mathbb E hx=\mu+r\eta\chi$ by Gaussian integration by parts. On the other ray $\mathbb E (y-\nu)R_*=1-p$ by integrating the derivative of $(y-\nu)\pi_z$. Using $\mathbb E c\psi=q\mathbb E\psi_c+r\eta\chi$ gives $\mathbb E\psi_c=-\lambda$. Hence $\mathbb E(Y+kX)^2=1-\lambda$.

\paragraph{A nonsingular parametrization.}
We rescale the equations so that the second field can vanish smoothly. Appendix~\ref{sec:scalar-edge} gives a separate calculation at the stationary weight. Put $d_0=\sqrt{\pi/2}$, $\varphi_0=\varphi(0)$ and
\[
 s=u/\epsilon,\quad \nu=u(d_0+b\epsilon),\quad
 \chi=1/\sqrt2+C\epsilon^2,\quad
 \lambda=w\Lambda\epsilon^3,\quad
 \mu=w^2 N\epsilon^2,\quad \eta=-wH\epsilon .
\]
Use independent standard normals $Y_0,Z$ and write
\[
 B=\nu-c=\nu+sY_0,\qquad
 h=w\epsilon\big(\sqrt{N-\epsilon^2\rho^2H^2/u^2}\,Z
                     -\epsilon\rho H Y_0/u\big).
\]
In particular this representation is smooth through $w=0$. Set
\[
 J_0(v)=\int_0^\infty e^{vt-t^2/2}\,dt,\quad
 A=(h-kB)/L,\quad
 K_* = J_0(B)+(\alpha/L)J_0(A),\quad
 p_z=(\alpha/L)J_0(A)/K_* .
\]
Direct integration gives $K=\varphi(B)K_*$ and
\[
 m_x=\frac{p_z(h-kB)+\alpha/K_*}{L^2},\qquad
 \psi=p_z\frac{\lambda B+kh}{L^2}
                  -\frac{1-k\alpha/L^2}{K_*}.
\]
At $w=0$ the last expression vanishes identically for all values of the rescaled parameters, as do its field-$c$ derivatives evaluated at $h=0$.

Put $\kappa=\varphi_0/(u\sqrt\pi)$ and $T_0=2\Lambda u-\sqrt2 H/u$. The rescaled left sides of \eqref{eq:tilted-system}, after subtracting their targets, extend smoothly to $\epsilon=0$ with limits
\begin{equation}\label{eq:limitw}
 \begin{pmatrix}
 (\mathbb E m_{x,h}-1)/\epsilon\\
 \mathbb E m_x^2-s^2\\
 (\mathbb E m_{x,c}-\chi)/\epsilon^2\\
 (\mathbb E m_x\psi-\eta)/(w\epsilon)\\
 \mathbb E\psi/(w\epsilon^2)\\
 (\mathbb E\psi^2-\mu)/(w^2\epsilon^3)
 \end{pmatrix}
 \ \longrightarrow\
 \begin{pmatrix}
 1-4\kappa/3\\
 u^2(d_0^2-1-2\sqrt2 C-4\varphi_0 b)\\
 -2C-\sqrt2\varphi_0 b\\
 2H-\sqrt2\Lambda u^2\\
 \varphi_0(1/u-T_0)\\
 N(1-2\kappa)+\kappa/2
 \end{pmatrix}.
\end{equation}
Here and at $w=0$ the quotients denote smooth extensions. To verify this, write $I=\mathbf1_{B<0}$. Replace $p_z,m_x,\psi,m_{x,h},m_{x,c},\psi_c$ in the bulk by
\[
 I,\quad I(h-kB)/L^2,\quad I(\lambda B+kh)/L^2,\quad
 I/L^2,\quad Ik/L^2,\quad -I\lambda/L^2
\]
respectively. Products use the products of the replacements. For each integrand $F$ with replacement $\bar F$ the correction is
\[
 \frac{\epsilon}{u}\int \mathbb E_Z(F-\bar F)(B,Z)
   \varphi\big(\epsilon(B-\nu)/u\big)\,dB ,
 \qquad Y_0=\epsilon(B-\nu)/u .
\]
For $|Z|\le|B|$ and $|B|$ large, $A,B$ have opposite signs and $|A|\ge|B|/4$. The identity $J_0(t)+J_0(-t)=1/\varphi(t)$ and bounded derivatives of $J_0$ on the negative half-line give a Gaussian tail for the difference, up to polynomial factors, also under each fixed number of parameter derivatives. On $|Z|>|B|$ polynomial bounds suffice by the $Z$ density. They follow by $0\le p_z\le1$, $J_0'=1+tJ_0$ and $J_0(B)\ge c/(1+|B|)$. Division of $\psi$ and its replacement by $w$ preserves the bounds by integrating the $w$ derivative. The bulk integrals are truncated Gaussian moments over $Y_0<-d_0\epsilon-b\epsilon^2$. These formulas give smooth extensions to both signs of $\epsilon$ after the indicated Taylor cancellations.

In detail, fix a compact neighborhood $\Theta$ of the limit point of $\vartheta=(u,b,C,\Lambda,N,H)$ on which $u$ and $N$ are bounded below, and the compact $w$ interval $I_w$. In the variable $B$ the field is $h=\tilde a_1Z+\tilde a_2(B-\nu)$, with $\tilde a_1=w\epsilon\sqrt{N-\epsilon^2\rho^2H^2/u^2}$ and $\tilde a_2=-w\epsilon^3\rho H/u^2$. The quantities $k,\lambda,L,\alpha,\nu,\tilde a_1,\tilde a_2$ are $C^\infty$ functions of $(\vartheta,\epsilon,w)$ on $\Theta\times[-\epsilon_1,\epsilon_1]\times I_w$. In this paragraph and the next two, $C$ and $C_\beta$ denote constants depending only on $\Theta$, $I_w$ and $\epsilon_1$, not the coordinate $C$ of $\vartheta$. For small $\epsilon_1$ we have $|\tilde a_1|+|\tilde a_2|\le C|\epsilon|$ and $1/2\le k/L\le2$.

Write $\ell=\log J_0$. Then $J_0=\Phi/\varphi$ and $\ell'(t)=t+1/J_0(t)$. Since $(1/J_0)'=-\ell'/J_0$, every derivative of $\ell'$ and of $1/J_0$ is a polynomial in $t$ and $1/J_0(t)$. Moreover $0<1/J_0(t)\le C(1+|t|)$ for all $t$; $1/J_0(t)\le2\varphi(t)$ and $\ell(t)\ge t^2/2-C$ for $t\ge0$; and $\ell(t)\le\log\sqrt{\pi/2}$ for $t\le0$. Put $\ell_A=\ell(A)+\log(\alpha/L)$. Then
\[
 p_z=\frac{e^{\ell_A}}{e^{\ell_A}+e^{\ell(B)}},\qquad
 \frac1{K_*}=\frac{1-p_z}{J_0(B)}=\frac{L\,p_z}{\alpha J_0(A)} .
\]
On the active ray $Lx$ is $N(A,1)$ conditioned to be positive. On the other ray $R_*$ is standard normal conditioned on $R_*<B$. Hence each integrand $F$ of \eqref{eq:tilted-system} is a polynomial in $p_z$, $1-p_z$, $1/J_0(A)$, $1/J_0(B)$, $A$, $B$, $h$ (write $\ell'(A)=A+1/J_0(A)$), with coefficients $C^\infty$ in the parameters. This includes the field derivatives $m_{x,h}=\operatorname{Var}_zx$, $m_{x,c}=\operatorname{Cov}_z(x,R_*)$ and $\psi_c=\operatorname{Var}_zR_*-1$, and products. The replacement $\bar F$ is the same polynomial evaluated at $p_z=1/J_0(B)=0$ where $B>0$, and at $1-p_z=1/J_0(A)=0$ where $B<0$. With this choice $\bar F$ is the bulk replacement listed above.

Let $\Omega_\pm=\{\pm B\ge R_0,\ |Z|\le|B|\}$. For $R_0$ large and $\epsilon_1$ small, $A$ has the sign of $-B$ on $\Omega_\pm$, and $|A|\ge|B|/4$. On $\Omega_+$ we have $p_z\le e^{\ell_A-\ell(B)}\le Ce^{-B^2/2}$ and $1/J_0(B)\le2\varphi(B)$. On $\Omega_-$ we have $1-p_z\le e^{\ell(B)-\ell_A}\le Ce^{-A^2/2}\le Ce^{-B^2/32}$ and $1/J_0(A)\le Ce^{-B^2/32}$. A derivative in $(\vartheta,\epsilon,w)$ of $p_z$, $1-p_z$ or $1/J_0(A)$ is that function times a polynomial in $A$, $B$, $Z$, $1/J_0(A)$, $1/J_0(B)$. Indeed $\partial p_z=p_z(1-p_z)\,\partial(\ell_A-\ell(B))$ and $\partial(1/J_0(A))=-\ell'(A)\,\partial A/J_0(A)$, while $B,Z$ are integration variables. Hence for every multi-index $\beta$, uniformly on $\Theta\times[-\epsilon_1,\epsilon_1]\times I_w$,
\[
 |\partial^\beta(F-\bar F)(B,Z)|\le C_\beta(1+|B|+|Z|)^{m_\beta}
 \big(e^{-B^2/32}\mathbf 1_{\Omega_+\cup\Omega_-}+\mathbf 1_{\{|B|<R_0\}}+\mathbf 1_{\{|Z|>|B|\}}\big).
\]
The derivatives of $\varphi(\epsilon(B-\nu)/u)$ are bounded by $C_\beta(1+|B|)^{m_\beta}$. The product of the right side with $\varphi(Z)$ is integrable in $(B,Z)$. Differentiation under the integral sign therefore shows that
\[
 G_F(\vartheta,\epsilon,w)=\int\mathbb E_Z(F-\bar F)(B,Z)\,\varphi\big(\epsilon(B-\nu)/u\big)\,dB
\]
is $C^\infty$ on $\Theta\times[-\epsilon_1,\epsilon_1]\times I_w$, and for $\epsilon>0$ the correction equals $(\epsilon/u)G_F$. At $w=0$ we have $\psi=\bar\psi=0$. The quotient $(\psi-\bar\psi)/w=\int_0^1\partial_w(\psi-\bar\psi)\,d\xi$, with $\partial_w$ evaluated at $\xi w$, obeys the same bound. The same argument covers $\psi/w$, $\psi_c/w$, $m_x\psi/w$ and $\psi^2/w^2$, using $\psi^2-\bar\psi^2=(\psi-\bar\psi)(\psi+\bar\psi)$.

Each bulk term is an integral of a polynomial in $B=\nu+uY_0/\epsilon$ and $Z$ over $Y_0<-\epsilon(d_0+b\epsilon)$, with coefficients rational in the parameters, against truncated Gaussian moments at that threshold. It is therefore a finite sum $\sum_j\epsilon^{-j}c_j$ with each $c_j$ a $C^\infty$ function of $(\vartheta,\epsilon,w)$. Hence each row of \eqref{eq:limitw} before division has the form $\epsilon^{-J}G$ with $G$ of class $C^\infty$, and $\psi=wG'$ with $G'$ of class $C^\infty$ since $\psi$ vanishes at $w=0$. The limits in \eqref{eq:limitw} exist for every value of the rescaled parameters, so the Taylor coefficients of $G$ in $\epsilon$ below the order of the divisor vanish identically, and the quotient is $C^\infty$ by Taylor's formula with integral remainder (Hadamard's lemma); the same applies to division by $w$ or $w^2$.

For details let $v=\Phi(-B)$, $U_0(B)=\varphi(B)-Bv$. At zero the conditional derivatives $m_{x,h},m_{x,c}$ in the correction are $2[v-U_0(B)U_0(-B)],\sqrt2 v$. Also
\[
 \frac{\psi}{w\epsilon}\to\sqrt{2N}Zv+\varphi(B),\qquad
 \frac{\psi_c}{w\epsilon}\to\varphi(B)(\sqrt{2N}Z+B).
\]
Use $\int(v-I)=0$, $\int v(1-v)=1/\sqrt\pi$ and
$\int U_0(B)U_0(-B)\,dB=2/(3\sqrt\pi)$, by integrating first over the interval between two independent normals. The bulk contribution to $\mathbb E m_{x,h}$ is $1+\epsilon+O(\epsilon^2)$. Its first correction is $-4\kappa\epsilon/3$. For the second row, putting $D_0=\nu/s$, use
\[
 \mathbb E B^2 I/s^2=\tfrac12-2\varphi_0 D_0+D_0^2/2+O(\epsilon^3),
 \quad k/L^2=\sqrt2[1+\epsilon+(1-\sqrt2 C)\epsilon^2]+O(\epsilon^3)
\]
and $\mathbb E BhI=O(\epsilon)$. For the third row use Gaussian integration by parts,
$\mathbb E m_{x,c}=-\mathbb E Y_0 m_x/s-r\eta\,\mathbb E m_{x,h}/s^2=(k/L^2)\Phi(-D_0)+O(\epsilon^3)$, since the correction to $\mathbb E Y_0m_x$ is $O(\epsilon^2)$. Finally the bulk expression for $\psi/w$ is
\[
 I[\epsilon\sqrt{2N} Z+\epsilon^2(\sqrt{2N}Z+T_0Y_0)]
          +O(\epsilon^3)(1+|Y_0|+|Z|).
\]
Its product with the bulk mean has expectation $-uT_0\epsilon/\sqrt2+O(\epsilon^2)$, and the correction is $O(\epsilon^2)$. Its expectation is $-\varphi_0 T_0\epsilon^2+O(\epsilon^3)$ with correction $\varphi_0\epsilon^2/u+O(\epsilon^3)$. Its second moment is $N\epsilon^2(1+\epsilon)+O(\epsilon^4)$ and the correction coefficient at order three is $(\varphi_0/u)\int[2N(v^2-I)+\varphi^2]=\kappa(1/2-2N)$. These computations prove \eqref{eq:limitw}.

The first row gives $\kappa=3/4$, the next two give $C=-(d_0^2-1)/(2\sqrt2)$ and $\varphi_0 b=-\sqrt2 C$. Rows four and five give $\Lambda u^2=1$, $H=1/\sqrt2$, and the last gives $N=3/4$. The block triangular derivative is invertible since $\kappa'(u)\ne0$ and the remaining linear blocks are nonsingular. The limit \eqref{eq:limitw} does not involve $w$, so the derivative of the rescaled system at $\epsilon=0$ is the same invertible matrix for every $w$, with determinant $16/(9\pi^3)$ in absolute value. The rescaled system is $C^\infty$ jointly in $\epsilon$, $w$ and the six unknowns on a neighborhood of $\{0\}\times I_w$, so the implicit function theorem, applied jointly in $(\epsilon,w)$ near each point of $\{0\}\times I_w$ (apply it on a slightly larger compact interval) and patched by local uniqueness, gives the six parameters as $C^\infty$ functions on $(-\epsilon_0,\epsilon_0)\times I_w$. This is the asserted family. The same representation of $p_z$ shows that $p=\mathbb Ep_z$ is $C^\infty$ in $(\epsilon,w)$. The root $a_1$ below is $C^\infty$ in $\epsilon$, by the implicit function theorem for $a\varphi(a)-(\epsilon+a^2)\Phi(-a)$ at $(0,0)$, whose $a$-derivative there is $\varphi(0)$. Hence ${\cal S}_w={\cal S}_0+\int_0^w\log(p/\alpha^2)\,\partial_wp\,dw'$, with ${\cal S}_0=-p_1\log\rho$ as shown below, is $C^\infty$ in $(\epsilon,w)$, and \eqref{eq:p-map}--\eqref{eq:score-map} are its Taylor expansions in $\epsilon$. In particular $\mathbb E m_{x,c}^2=1-\epsilon/2+O(\epsilon^2)$ by adding the correction $-2\kappa\epsilon$ to $(k/L^2)^2\Phi(-D_0)$. Also $\mathbb E m_{x,h}^2=2+O(\epsilon)$ and $\mathbb E\psi_c^2=\tfrac34w^2\epsilon^3+O(\epsilon^4)$ by the same expansion, since $\psi_c/(w\epsilon)\to\varphi(B)(\sqrt{2N}Z+B)$; thus $\sigma_0=1-\epsilon/2+|w|\sqrt{3/2}\,\epsilon^{3/2}+O(\epsilon^2)$, which at $w=1/2$ is the value in Theorem~\ref{thm:scalar-edge}. Thus the signed test $\sigma_0=\mathbb E m_{x,c}^2+\sqrt{\mathbb E m_{x,h}^2\,\mathbb E\psi_c^2}<1$ holds for all sufficiently small $\epsilon>0$. For $w\ne0$ the derivative is symmetric after balancing the fields as in Proposition~\ref{prop:branchcenter}. Thus \eqref{eq:signeddiag} applies, and Lemma~\ref{lem:Kspec} gives $\operatorname{spr}(\mathcal K)\le\sigma_0<1$ for the central pair calculation. The one-field case follows from the construction in Theorem~\ref{thm:negative} once we identify the law below.

\paragraph{Recovering the count exponent.}
In the correction for $p_z$ the constant term integrates to zero. At fixed $B$ the $Z$-average of the first derivative is $w v(1-v)$, as the linear perturbation of $A$ has mean zero. Hence $p=\Phi(-D_0)+\kappa w\epsilon^2+O(\epsilon^3)$. The equation for $a_1$ gives
\[
 a_1\varphi(a_1)=(\epsilon+a_1^2)\Phi(-a_1),\quad
 a_1=d_0\epsilon+d_0(d_0^2-1)\epsilon^2+O(\epsilon^3),
\]
which proves \eqref{eq:p-map}.

At $D=1$ the exponent \eqref{eq:hardrate} becomes
\[
 2\mathbb E\log\frac{\varphi(y-g_y)}{\pi_z(x,y)}
       +\frac{r\zeta^2}{1+r}+p(\log p-1).
\]
Substituting $\mathbb E R_*^2=1-\lambda+\mu$,
$\mathbb E Y^2=1-\lambda+2\theta\chi+\theta^2$ and the identity for $p$ reduces it to \eqref{eq:tilted-score}. At fixed $\epsilon$, Gaussian differentiation of the normalizer gives
\begin{align*}
 2\,d\mathbb E\log K
 &=2p\,d\log\alpha-(1+q)d\lambda+2(\eta+\chi)d\theta
        -\lambda\,dq+2r\chi\,d\eta+d\mu\\
 &=2p\,d\log\alpha-dp,\qquad
 d{\cal S}_w=\log(p/\alpha^2)\,dp .
\end{align*}
For example the field Hessian entries have expectations $-\lambda,\chi,1$, and the derivative in $\theta$ at fixed $\alpha$ is $\mathbb E xR_*$. Differentiation is justified by the polynomial moment bounds at each fixed positive $\epsilon$ and extends by continuity across $w=0$. There $\lambda=h=0$, $\alpha=k$, $K=1$, and $R_*$ is conditionally standard normal. Thus $p=\Phi(-\nu/\sqrt{1+q})$, $k^2=\rho p$ and $\mathbb E x^2=1+q$ show $p=p_1$ exactly and $\mathcal S_0=-p_1\log\rho$. More explicitly, $x=(c+R_*-\nu)_+/k$ and $y=\min(\nu,c+R_*)$. Dividing both coordinates by $s$ gives \eqref{eq:latent} at $z=c/s$, $G=R_*$ and $\tau=1/s^2$. Indeed, the threshold after division is $\nu/s=a_1\sqrt{1+\tau}$, and $\mathbb E(m_x/s)^2=1$ selects the unique variance in that construction. This recovers the strict one-field tests.

Now $\log(p/\alpha^2)=(1-2w)\epsilon+O(\epsilon^2)$ and $\partial_w p=3\epsilon^2/4+O(\epsilon^3)$. Integrating from zero proves \eqref{eq:score-map}, enlarging the compact interval if necessary. This avoids a fourth-order expansion of a singular integral.
\end{proof}

\begin{corollary}\label{cor:peak}
The member with $\alpha^2=p$ has $w=w_s=1/2+O(\epsilon)$ and coincides with the scalar solution of Theorem~\ref{thm:scalar-edge}. On each fixed compact interval containing $1/2$ in its interior, $\mathcal S_w$ is eventually strictly concave as a function of $p$, with maximum there at $p_s=p(w_s)$. Its derivative in $p$ is $\log(p/\alpha^2)$ and its second derivative is $-8/(3\epsilon)+O(1)$. The function $w_s$ is $C^\infty$ in $\epsilon$.
\end{corollary}
\begin{proof}
Divide $\log(p/\alpha^2)$ by $\epsilon$ and use the implicit function theorem at $1/2$. Since $\log(p/\alpha^2)$ is $C^\infty$ in $(\epsilon,w)$ and vanishes at $\epsilon=0$, the quotient is $C^\infty$, equal to $1-2w$ at $\epsilon=0$. Thus $w_s$ is a $C^\infty$ function of $\epsilon$ near $0$. In the variables of Appendix~\ref{sec:scalar-edge}, the three rescaled parameters for $\lambda,\mu,\eta$ are $w_s\Lambda,w_s^2N,w_sH$. Their limits are $9\pi^2/16,3/16,1/(2\sqrt2)$, respectively. The remaining limits agree by \eqref{eq:limitw}, so local uniqueness in Theorem~\ref{thm:scalar-edge} identifies the same solution. The derivative identities follow by division by $\partial_w p>0$. The concavity here concerns the family of lower bounds.
\end{proof}

\section{The two-copy inequality near zero sum}\label{sec:pair}
The lower bound in Proposition~\ref{prop:branchlower} requires the strict entropy comparison \eqref{eq:hardstrict} at identical noise. We prove this comparison for the entire family in Theorem~\ref{thm:tilt-branch}, uniformly for $w$ in a fixed compact interval as $\epsilon\downarrow0$. The argument separates vanishing overlaps from overlaps bounded away from zero and allows the two sides to have different couplings.

\subsection{The transition between the two rays}\label{sec:cubic-layer}
Write $\epsilon=1-\rho$, $k=\rho\chi$, $P=k^2$, $p_0=P/\rho$ and
$Q=p_0-P$. Here $p$ is the actual activity, which need not equal $p_0$.
We use $\alpha=k\exp(w\epsilon)$ with bounded $w$, so $k\to1/\sqrt2$ and $|\lambda|=O(\epsilon^3)$ by Theorem~\ref{thm:tilt-branch}. This includes $\alpha=\sqrt p$ by Corollary~\ref{cor:peak}.
Use $z$ for the pair of fields and $\mathbb E_z$ for conditional expectation.
Rescale the centered coordinates to $f=kX$, $g=Y$, $T=f+g$. Thus
\[
 \mathbb E f^2=P,\qquad \mathbb E fg=Q,\qquad
 \mathbb E fT=p_0,\qquad \mathbb E T^2=1-\lambda .
\]
Put $B=\nu-c$, $R_*=y+kx-c$, $\psi=\mathbb E_z R_*$ and
$\ell=B-\psi$. Then $T=R_*-\psi$ and
\[
 U=kx=(T-\ell)_+,\quad V=\nu-y=(\ell-T)_+,\quad
 f=U-m,\quad g=d-V,\qquad (m,d)=\mathbb E_z(U,V).
\]
In particular $\mathbb E_z fg=md$. We denote the conditional law of $T$
by $\nu_z$, the standard Gaussian by $\gamma$, and its density by $\varphi$.
Use $Z$ for the independent standard normal component in the regression of
$h$ on $c$. Then $|h|\le C(\epsilon|Z|+\epsilon^3(1+|B|))$ by
Theorem~\ref{thm:tilt-branch}. The density of $B$ is
$s^{-1}\varphi((B-\nu)/s)$ and, locally uniformly in $B$,
\begin{equation}\label{eq:cubic-mass}
 \frac{1}{\epsilon s}\varphi((B-\nu)/s)\longrightarrow
 \frac{3\sqrt\pi}{4}.
\end{equation}
The left side is uniformly bounded on the line.

\begin{lemma}[Estimates on the two rays]\label{lem:cubic-layer}
Let $A=\epsilon(1+|Z|)+\epsilon^3|B|$ and $L_z=d\nu_z/d\gamma$.
For some constants $b>0$, $C<\infty$, uniformly at small $\epsilon$,
\begin{align}
 |\psi|&\le C(1+A),\qquad
 \mathbb E_z e^{b(R_*^2+T^2+f^2+g^2)}\le C e^{CA^2},\label{eq:cubic-exp}\\
 \left(\int e^{b t^2}(L_z(t)-1)^2\,d\gamma(t)\right)^{1/2}
 &\le C\big(\epsilon^3+A e^{-bB^2+CA^2}\big).
 \label{eq:cubic-chi}
\end{align}
In particular $\mathbb E D_{\rm KL}(\nu_z\Vert\gamma)=O(\epsilon^3)$.
All fixed conditional moments of $U,V$ are bounded by polynomials in
$1+|B|+|Z|$. For $B\ge0$ take $M=U$, $\omega=f$, and for $B<0$ take
$M=V$, $\omega=g$. For each fixed $j\ge1$, with constants allowed to change,
\begin{equation}\label{eq:cubic-loc}
 \Pr_z(M>0)+\mathbb E_z(M^j+|\omega|^j)
 \le C_j e^{-b_jB^2+C_jA^2},\qquad b_j>0.
\end{equation}
On compact sets of $(B,Z)$ the conditional law of $(R_*,T,U,V)$ converges
uniformly in distribution with every fixed moment to the law of
$(N,N,(N-B)_+,(B-N)_+)$, $N\sim\gamma$.
\end{lemma}

\begin{proof}
The change of free coordinate to $R_*$ gives density relative to $\gamma$
proportional to $e^{W(r)}$, where
\[
 W(r)=\log(\alpha/k)\,\mathbf1_{r>B}
      +\beta(r-B)_+-\tfrac12\delta(r-B)_+^2,\qquad
 \beta=h/k,\quad\delta=\lambda/k^2.
\]
Here $|\log(\alpha/k)|=O(\epsilon)$ and $\delta=O(\epsilon^3)$.
Set $W_1(r)=W(r)-W(0)$ and
$W_0(r)=\mathbf1_{B<0}((\beta+\delta B)r-\delta r^2/2)$.
They agree for $|r|<|B|$ and are bounded in absolute value by
$C A(1+|r|)+C\epsilon^3 r^2$. Jensen's inequality bounds both
normalizers below by $e^{-CA}$, with a changed constant.
Completing the square gives $\mathbb E_z e^{bR_*^2}\le C e^{CA^2}$
for small fixed $b>0$. Hence $\mathbb E_z |R_*|\le C(1+A)$,
and integration of the tail bound
$\min(1,C e^{CA^2-bt^2})$ gives the polynomial moment bounds.
The Lipschitz property of both parts implies
$|f|,|g|\le |R_*|+\mathbb E_z|R_*|$. This proves
\eqref{eq:cubic-exp}. Since $M\le |R_*|\mathbf1_{|R_*|\ge |B|}$,
\eqref{eq:cubic-loc} follows. On compact sets the exponents tend to zero
on bounded intervals and the tails are uniformly integrable, proving
the asserted convergence.

For clarity, define $\|a\|_b^2=\int a(r)^2 e^{br^2}\,d\gamma(r)$.
For small $b$ the preceding growth estimates give
\[
 \|e^{W_1}-e^{W_0}\|_{2b}\le C A e^{-bB^2+CA^2}.
\]
Indeed the integrand vanishes for $|r|<|B|$, and the difference is at most
$CA(1+r^2)(e^{W_1}+e^{W_0})$ elsewhere. Dividing by the normalizers
preserves this estimate, by their lower bounds, the same estimate on
their difference, and $\|e^{W_0}\|_{2b}\le C e^{CA^2}$.
The normalized comparison law is Gaussian with mean $\psi_0$ and variance
$\sigma^2=(1+\delta\mathbf1_{B<0})^{-1}$. By Cauchy--Schwarz,
$|\psi-\psi_0|\le C A e^{-bB^2+CA^2}$.
Translating both laws by $-\psi$ preserves the density difference bound
in $\|\cdot\|_b$ with a changed $C$. In fact this translation sends a
relative density $a$ to $a(t+\psi)\varphi(t+\psi)/\varphi(t)$,
with norm at most $C e^{C\psi^2}\|a\|_{2b}$ by completing the square.
Finally the relative density of $N(\psi_0-\psi,\sigma^2)$ differs from
one in that norm by at most
$C|\delta|+C|\psi_0-\psi|e^{C(\psi_0-\psi)^2}$. To see this, integrate
the variance derivative at mean zero and then the mean derivative at
variance $\sigma^2$. Their norms are bounded by $C$ and $Ce^{Ca^2}$
at the intervening means $a$, respectively, by Gaussian integration.
Since $|\psi_0|\le CA$, this gives \eqref{eq:cubic-chi}, after decreasing
$b$ as necessary.
Use \eqref{eq:cubic-mass} to integrate the square of the right side.
The result is $O(\epsilon^3)$, which bounds the average relative entropy
by $\log x\le x-1$.
\end{proof}

\subsection{A residual identity for general marginals}\label{sec:residual}
On each side $i=1,2$ use a joint conditional law of $(T^1,T^2)$ with both marginals $\nu_z$. The superscripts on site variables index copies. Put
\[
 {\cal I}_i=\mathbb E_{\rm fields}
 D_{\rm KL}\big(\mathcal L(T^1,T^2\mid z)\Vert\nu_z^{\otimes2}\big),\quad
 u_i=\mathbb E f^1 f^2/P,\quad s_i=\sqrt{1-u_i^2}.
\]
For $j=3-i$, $a=u_i,b=u_j,s=s_i,t=s_j$, write
\[
 F=(f^2-a f^1)/s,\quad W=(g^2-b g^1)/t,\qquad
 B_i=\mathbb E f^1 W,\quad C_i=\mathbb E Fg^1,\quad D_i=\mathbb E FW .
\]
The letter $s$ here is local to this change of variables. With
$U_i=k^{-1}\left(\begin{smallmatrix}Q&B_i\\ C_i&D_i\end{smallmatrix}\right)$, $\zeta=Q/k$, set
\begin{align*}
 \Psi_r(L,M)&=\frac{r\langle L,M\rangle_{\rm F}
       -r^2(\|L\|_{\rm F}^2+\|M\|_{\rm F}^2)/2}{1-r^2},\\
 {\cal G}&=\sum_i\left[-\log s_j+\tfrac12\mathbb E\big((g^2)^2-W^2\big)\right]
       +\Psi_r(U_1,U_2^\top)-\frac{2r\zeta^2}{1+r}.
\end{align*}
The gain uses $g^2$ for the second copy of the centered score. Since $f=kX$, $g=Y$, this is \eqref{eq:hardgain} at $D=1$. The variable $T=Y+kX$ is the residual $R$ in Section~\ref{sec:hardpair}. Thus the required comparison is
\begin{equation}\label{eq:tilt-strict}
 {\cal G}<{\cal I}_1+{\cal I}_2
\end{equation}
for $|u_i|<1$ whenever at least one side has a nonzero entry in the matrix of cross moments of $(X^1,T^1)$ against $(X^2,T^2)$. Infinite cost is immediate.

Choose $x_1,x_2>0$ with product one, using
\[
 d_*=\frac{x_1-x_2}{2}=-\frac{D_1-D_2}{2(P+p_0)},\qquad
 c_*=\frac{x_1+x_2}{2}=\sqrt{1+d_*^2}.
\]
Set $H_i=x_i F+W-B_i f^1/P$ and denote the average entropy of its law conditional on $(T^1,z)$ relative to $\gamma$ by $K_i'$. Write $K_0'=\mathbb E_{\rm fields}D_{\rm KL}(\nu_z\Vert\gamma)$. Then
\begin{equation}\label{eq:square}
 {\cal G}-{\cal I}_1-{\cal I}_2
 =\sum_{i=1}^2\left[K_0'-K_i'-\frac{(B_i+\rho C_j)^2}{2P(1-\rho^2)}\right]
       -\frac{(D_1+D_2-2Q c_*)^2}{4Q}.
\end{equation}
Indeed $T^2\mapsto H_i$ is a continuous increasing piecewise affine bijection with slopes $x_i/s_i$ on the active ray and $1/s_j$ otherwise. Therefore
\[
 K_i'={\cal I}_i+K_0'-p\log(x_i/s_i)+(1-p)\log s_j
               +\tfrac12\mathbb E[H_i^2-(T^2)^2].
\]
On summing, the log Jacobians cancel the gain logarithms because the actual activity $p$ is common. For the square expansion use
\[
 \mathbb E H_i^2=P x_i^2+2x_iD_i+\mathbb EW^2-B_i^2/P,\qquad
 \mathbb E(T^2)^2=P+2Q+\mathbb E(g^2)^2 .
\]
The off-diagonal terms complete the first two squares. The remaining terms are
\[
 2P d_*^2+c_*(D_1+D_2)+d_*(D_1-D_2)-2Q
 -\frac{(D_1+D_2)^2}{4Q}+\frac{(D_1-D_2)^2}{4(P+p_0)}
 +Q .
\]
Using the specified $d_*$ and $p_0-P=Q$ gives the last square of \eqref{eq:square}. In particular the cost of a nonnormal first marginal appears explicitly. Its size alone would not control arbitrarily small overlaps.

\subsection{Vanishing overlaps}\label{sec:cubic-small}
The entropy error from Lemma~\ref{lem:cubic-layer} is too large at
arbitrarily small overlaps. We remove the constant term by comparing
with the actual product law and the linear term by conditional centering.

\begin{lemma}\label{lem:cubic-small}
There is no sequence of failures of \eqref{eq:tilt-strict} on its indicated
nonzero cross moments with $\epsilon\downarrow0$ and
$\max_i|u_i|\to0$.
\end{lemma}
\begin{proof}
Suppose there is such a sequence. Write
\[
 a_i=\mathbb E f^1g^2,\qquad b_i=\mathbb E f^2g^1,\qquad
 v_* =\max_{i=1,2}\{|u_i|,|a_i|,|b_i|\},
\]
where the copies in each expectation belong to side $i$. Conditional
Cauchy--Schwarz followed by \eqref{eq:cubic-exp}, \eqref{eq:cubic-loc}
and \eqref{eq:cubic-mass} gives $|a_i|+|b_i|=O(\epsilon)$ for
\emph{every} coupling. Thus $v_*\to0$. If $v_*=0$, the gain is zero
and the entropy sum is positive by the nonzero cross moment, so assume
$v_*>0$. On side $i$, let $a=u_i$, $b=u_j$, $s=s_i$, $t=s_j$. Then
\[
 B_i=\frac{a_i-bQ}{t},\qquad C_i=\frac{b_i-aQ}{s},\qquad
 D_i=\frac{(1+ab)Q-a a_i-b b_i}{st}=Q+O(v_*^2).
\]
In particular $x_i=1+O(v_*^2)$. Define
\[
 H_i=\frac{x_i}s f^2+\frac1t g^2-L_i,\qquad
 L_i=\left(\frac{a x_i}s+\frac{B_i}P\right)f^1+\frac bt g^1,
 \qquad
 R_i=\log\partial_{T^2}H_i+\frac{(T^2)^2-H_i^2}{2}.
\]
Superscripts on $T$ index the copies. For every fixed $(z,T^1)$,
$\int e^{R_i}\,d\gamma(T^2)=1$ by the increasing change of variable.

Let $\mathbb E_0$ denote expectation under the conditionally independent
copies, integrated over the fields. The innovation entropy on side $i$,
conditional on the fields and the first copy, is
$\mathcal I_i+\mathbb E D_{\rm KL}(\nu_z\Vert\gamma)-\mathbb E R_i$.
Consequently \eqref{eq:square} and the assumed failure give
\begin{equation}\label{eq:cubic-variational}
 \mathcal R+\sum_i\mathbb E J_i
 \le \sum_i\mathbb E_0(e^{R_i+J_i}-1),\qquad
 \mathcal R=\sum_i\frac{(B_i+\rho C_j)^2}{2P(1-\rho^2)} .
\end{equation}
Indeed $\mathcal R+\sum_i\mathcal I_i\le\sum_i\mathbb E R_i$.
Test each relative entropy against $R_i+J_i$ and use
$\log x\le x-1$. We use only tests with finite exponential integral.

With $A$ as in Lemma~\ref{lem:cubic-layer}, put
$N_*=1+A^2+(T^1)^2+(T^2)^2$. We have
$|f|+|g|\le C(1+A+|T|)$ conditional on the field. Since $x_i/s$ and
$1/t$ equal $1+O(v_*^2)$,
\[
 |R_i|\le C v_* N_*,\qquad
 |e^{R_i}-1-T^2 L_i|\le C v_*^2 N_*^2 e^{C v_* N_*}.
\]
Denote the last remainder, with sign, by $E_i^*$. Its integral over
$\gamma(T^2)$ vanishes for every $(z,T^1)$. Since
$\mathbb E_z L_i=0$, we get
\begin{align}
 \left|\mathbb E_0(e^{R_i}-1)\right|
 &=\left|\mathbb E\iint E_i^*(L_z(T^2)-1)
     \,d\nu_z(T^1)\,d\gamma(T^2)\right|\notag\\
 &\le C v_*^2\mathbb E\left[e^{CA^2}
    \big(\epsilon^3+A e^{-c_1 B^2+CA^2}\big)\right]
 =O(\epsilon^2 v_*^2),\label{eq:cubic-error}
\end{align}
for some $c_1>0$. This uses Cauchy--Schwarz in $T^2$,
\eqref{eq:cubic-exp} and \eqref{eq:cubic-chi}. The last estimate follows
by integrating the Gaussian $Z$ and using \eqref{eq:cubic-mass} for the
localized term. Taking $J_i=0$ on both sides now gives
\begin{equation}\label{eq:cubic-residual}
 |B_i+\rho C_j|=O(\epsilon^{3/2}v_*).
\end{equation}

Choose one side, and on it let $W_*$ be either $f^1g^2$ or $f^2g^1$.
For some $c_2>0$,
\[
 \mathbb E_0[(|W_*|+W_*^2)e^{c_2 N_*}]=O(\epsilon).
\]
Indeed conditional Cauchy--Schwarz and \eqref{eq:cubic-loc} supply a
factor $C e^{-c_3 B^2+CA^2}$ with $c_3>0$, since one of the factors
in $W_*$ is on the ray of small mass for each sign of $B$.
Use $J_i=\tau W_*$ on that side alone in \eqref{eq:cubic-variational},
with $\tau=\pm\sqrt\epsilon\, v_*$. Expanding to first order in
$\tau$ costs $O(\epsilon\tau^2)$, since $|W_*|\le C N_*$.
Dropping $\mathcal R\ge0$, dividing by $|\tau|$, and using both signs
yields
\begin{align*}
 \mathbb E W_*&=\mathbb E_0[W_* e^{R_i}]+O(\epsilon^{3/2} v_*)\\
 &=\mathbb E_0[W_* T^2 L_i]+O(\epsilon v_*^2+\epsilon^{3/2}v_*).
\end{align*}
The last line uses $\mathbb E_0 W_*=0$. It first implies
$|a_i|+|b_i|=O(\epsilon v_*)$, so that $v_*=\max_i|u_i|$ eventually
and $B_i=O(\epsilon v_*)$. We can therefore replace $L_i$ by
$a f^1+b g^1$ at cost $o(\epsilon v_*)$ in this expectation.

To evaluate the resulting coefficients let
$\pi_B=\Phi(-B)$ and $q_B=\mathbb E(N-B)_+\,\mathbb E(B-N)_+$
for $N\sim\gamma$. In the limiting conditional law,
$\mathbb E_z(fT,gT,fg)=(\pi_B,1-\pi_B,q_B)$ by Gaussian integration
by parts. In particular the coefficients of $a,b$ in
$\mathbb E_0 f^1 g^2 T^2(a f^1+b g^1)$ are the averages of
$\operatorname{Var}_z(f)\,\mathbb E_z(gT)$ and
$\mathbb E_z(fg)\,\mathbb E_z(gT)$, respectively.
After division by $\epsilon$ their limits are
\[
 \frac{3\sqrt\pi}{4}
 \int_{\mathbb R}\big((\pi_B-q_B)(1-\pi_B),\ q_B(1-\pi_B)\big)\,dB
 =\left(\frac12,\frac14\right).
\]
Dominated convergence follows from Lemma~\ref{lem:cubic-layer}, since
each product contains both $f$ and $g$. For the integral, $q_B$ is even,
$\int \pi_B(1-\pi_B)\,dB=1/\sqrt\pi$ and
$\int q_B\,dB=2/(3\sqrt\pi)$. Indeed for independent standard normals
$N_1,N_2$ these last two integrals are the expectations of
$(N_1-N_2)_+$ and $(N_1-N_2)_+^3/6$. Reflection $B\mapsto-B$
interchanges the coefficients for the reversed test. Thus
\[
 a_i=\epsilon(a/2+b/4)+o(\epsilon v_*),\qquad
 b_i=\epsilon(a/4+b/2)+o(\epsilon v_*).
\]
But $t(B_i+\rho C_j)=a_i+\rho b_j-(1+\rho)bQ$ and
$Q/\epsilon\to1/2$. By \eqref{eq:cubic-residual},
$u_i-u_j/2=o(v_*)$ for each of the two sides, impossible by the
definition of $v_*$. No sign or exchange symmetry of the couplings
was used.
\end{proof}

\subsection{Overlaps bounded away from zero}
\label{sec:faroverlap}

We prove that a failure of the two-field pair comparison forces \emph{both} overlaps to vanish in the zero-sum limit. The step at positive unit overlap uses a separate estimate. We use the ray laws of Lemma~\ref{lem:cubic-layer}, including the family with bounded $w$.

\begin{proposition}[Exclusion away from zero]\label{prop:faroverlap}
For these laws and every $\delta>0$ there exists $\epsilon_0>0$ such that for $0<\epsilon=1+r<\epsilon_0$, the strict comparison $\mathcal G<\mathcal I_1+\mathcal I_2$ holds for all pairs of conditional couplings with $|u_i|<1$ and $\max_i|u_i|\ge\delta$. This includes asymmetric couplings and overlaps of opposite signs.
\end{proposition}

\begin{proof}
Suppose there are failures along $\epsilon\downarrow0$. Write $r=-\rho$, $k=\rho\chi$, $P=k^2$, $p_0=P/\rho$ and $Q=p_0-P$. The ray equations imply
\[
  P=\tfrac12-\epsilon+O(\epsilon^2),\qquad
  p=\tfrac12-\epsilon/2+O(\epsilon^2),\qquad
  Q=\epsilon/2+O(\epsilon^2).
\]
Here $p$ is the actual mean activity. Let $f=kX$, $g=Y$, $T=f+g$ and use $U=kx$, $V=\nu-y$, $m=\mathbb E[U\mid\text{fields}]$, $d=\mathbb E[V\mid\text{fields}]$, so $f=U-m$ and $g=d-V$. Thus $\mathbb E f^2=P$, $\mathbb E fg=Q$ and $UV=0$. In this proof superscripts $1,2$ on site variables index copies. For side $i$ and the other side $j$ put
\[
 a=u_i,\quad b=u_j,\quad s=\sqrt{1-a^2},\quad t=\sqrt{1-b^2},\quad
 F=(f^2-af^1)/s,\qquad W=(g^2-bg^1)/t,
\]
\[
 B_i=\mathbb E f^1W,\qquad C_i=\mathbb E Fg^1,\qquad D_i=\mathbb E FW.
\]
In particular $\mathbb E F^2=P$ by the definition of $a$. Use the reciprocal positive scales $x_i$ from the completed squares and the corresponding innovation
\[
 H_i=x_i F+W-B_i f^1/P .
\]
At a failure the square identity \eqref{eq:square} and Lemma~\ref{lem:cubic-layer} give
\begin{align}
 B_i+\rho C_j&=O(\epsilon^2),&
 D_i&=p_0/x_i-P x_i+O(\epsilon^2),\label{eq:farresidual}\\
 \mathbb E D_{\rm KL}\big(\mathcal L(H_i\mid T^1,\text{fields})\,\Vert\,N(0,1)\big)&=O(\epsilon^3).\label{eq:farKL}
\end{align}
In \eqref{eq:farresidual} the second assertion follows by adding and subtracting the diagonal difference fixed by the choice of scales and the remaining diagonal sum estimate. No bound on the scales is needed for these implications.

\paragraph{Cross moments and the negative boundary.}
Define $d_{12,i}=Q-\mathbb E f^1g^2=\mathbb E U^1V^2\ge0$ and similarly $d_{21,i}$. The off-diagonal identity reads
\[
 d_{12,i}+\rho d_{21,j}=(1+\rho)(1-b)Q+O(\epsilon^2t).
\]
Consequently
\begin{align}
 d_{12,i}&\le C\big(\epsilon(1-b)+\epsilon^2 t\big),&
 d_{21,i}&\le C\big(\epsilon(1-a)+\epsilon^2 s\big),\nonumber\\
 |B_i|&\le C\big(\epsilon(1-b)/t+\epsilon^2\big),&
 D_i&=\frac{a d_{12,i}+b d_{21,i}+Q(1-a)(1-b)}{st} .
 \label{eq:farD}
\end{align}
The identity for $D_i$ uses the same joint coupling throughout and needs no copy symmetry.

We use the boundary coordinates $B=\nu-c$ and the independent normal component $Z$ of the second field. On compact sets of these coordinates the field density divided by $\epsilon$ tends to a strictly positive continuous density. The two raw coordinates converge conditionally to $(N-B)_+$ and $(B-N)_+$ with $N$ standard normal. In particular
\[
  1+a=\frac{\mathbb E(f^1+f^2)^2}{2P}\ \ge c_1\epsilon 
\]
for an absolute $c_1>0$. Indeed on $|B|,|Z|\le1$ the probability of $U^1>2m+1$ stays bounded below and $U^2\ge0$. The same estimate holds for $1+b$. Thus $B_i=O(\sqrt\epsilon)$ throughout. When $a<0$ we have $s\ge c_2\sqrt\epsilon$, and likewise for $b<0$. In \eqref{eq:farD} the negative term from $a<0$ divided by $st$ is bounded in absolute value by $C[\epsilon(1-b)/t+\epsilon^2]/s=O(1)$. The same applies to a negative $b$. We obtain $D_i\ge-C$, so \eqref{eq:farresidual} and reciprocity bound both scales above and away from zero. If both overlaps stay interior, \eqref{eq:farD} gives $D_i=O(\epsilon)$ and $x_i\to1$.

\paragraph{What the boundary layer forces.}
Pass to a subsequence on which both overlaps and both scales converge, and the ratio of $\alpha_*=x_i/s$ to $\beta_*=1/t$ converges in $[0,\infty]$. On every compact field rectangle, \eqref{eq:farKL} implies that the unweighted integral of the conditional divergence, already averaged over $T^1$ at fixed fields, is $O(\epsilon^2)$. Extract a further subsequence for which this divergence tends to zero for almost every fixed $(B,Z)$ on both sides. For each such field pair every conditional weak limit of $(T^1,T^2,H_i)$ has standard normal marginals and $H_i$ independent of $T^1$, by the conditional entropy estimate and Pinsker's inequality. These triples are tight. Their first two coordinates have convergent moments of every fixed order under their respective marginals. In the limit $f=f_B(T)$ is the centered version of $(T-B)_+$ and $g=g_B(T)$ is the centered version of $-(B-T)_+$. In particular $f_B+g_B$ is the identity. The exact identity to be passed to the limit is
\begin{equation}\label{eq:farlayer}
 \alpha_* f^2+\beta_* g^2=\alpha_* a f^1+\beta_* b g^1+(B_i/P)f^1+H_i .
\end{equation}
We denote limiting constants by the same letters when they are finite.

If both overlaps stay interior, the right side in the limit is a Gaussian convolution and has a continuous density. On the left, the image of the standard normal has one-sided density limits at the breakpoint differing by a factor $\alpha_*/\beta_*$. Thus $\alpha_*=\beta_*$. By Gaussian deconvolution the shift $a f_B(T^1)+b g_B(T^1)$ is Gaussian, possibly degenerate. A continuous piecewise affine function of a standard normal with a single finite breakpoint has this property only if the slopes agree. A single zero slope gives an atom, opposite signs give a one-sided range, and different nonzero slopes of the same sign give a density jump. Thus $a=b=u$ and the limiting pair is jointly normal with correlation $u$.

If at least one overlap tends to an endpoint, divide \eqref{eq:farlayer} by $\max(\alpha_*,\beta_*)\to\infty$. When the limiting ratio is positive and finite, both overlaps tend to endpoints. The left side in the divided identity has full real support, so the limiting signs must agree. For two negative signs the image on the left is symmetric about zero, forcing the two divided slopes to coincide. Indeed the increasing quantile map from the standard normal must be odd and its two tail slopes must agree. Hence $T^2=-T^1$ in the limit.

If the ratio tends to zero, the divided equation forces $g_B(T^2)=b g_B(T^1)$ with $|b|=1$. The variable $g_B$ is bounded above and unbounded below, so $b=1$. Conditional on the first copy being active, the second is then active almost surely in the limit, since the normal marginal has no threshold atom. On this event return to \eqref{eq:farlayer} before division. The term $\beta_*(g^2-bg^1)$ equals $(1-b)d/t\to0$ when both are active. If $\alpha_*$ stays bounded, we get $H_i=\alpha_*(f_B(T^2)-a f_B(T^1))$ on the first active event. This is bounded below conditionally on $T^1$, contradicting independence and Gaussianity. If $\alpha_*\to\infty$, divide instead by $\alpha_*$ on this event. Then $f_B(T^2)=a f_B(T^1)$ with $|a|=1$, which rules out $a=-1$ because the first active amplitude is unbounded. These event restrictions are valid by weak convergence, or by representing a converging subsequence almost surely and using that the limiting coordinates avoid the breakpoint. The reciprocal ratio case follows by exchanging sides since $x_i x_j=1$. Therefore, except when both overlaps tend to $+1$, the only possible limit is a common $u\in[-1,1)$ with the conditionally Gaussian pair just described.

\paragraph{The integrated discrepancy.}
For such a common $u$, including $-1$, the layer limit gives
\begin{equation}\label{eq:farintegral}
 \frac{d_{12,i}}{Q}\longrightarrow (1-u)^{3/2},
 \qquad
 \frac{d_{21,i}}{Q}\longrightarrow (1-u)^{3/2}.
\end{equation}
Indeed for independent copies at fixed fields the expectation of $U^1V^2$ equals $Q$ after averaging. In the limit the field density divided by $\epsilon$ is constant in $B$ and proportional to the standard normal density in $Z$. For joint normals $N_1,N_2$ of correlation $u$,
\[
 \int_{\mathbb R}\mathbb E (N_1-B)_+(B-N_2)_+\,dB
     =\frac16\mathbb E(N_1-N_2)_+^3
     =\frac{2(1-u)^{3/2}}{3\sqrt\pi}.
\]
The same calculation at $u=0$ gives the denominator. To justify integration here and below, the field density divided by $\epsilon$ is bounded by $C\varphi(Z)$. By conditional Cauchy--Schwarz, the integrand is bounded by the geometric mean of the second moments of $U,V$. The conditional moment and minority-ray estimates make this integrable uniformly, with a Gaussian tail in $B$ times a polynomial and an integrable Gaussian in $Z$. For each fixed field pair the limit is unique, so subsequences used for conditional weak limits do not change this calculation. Substitution in the off-diagonal identity gives $(1-u)^{3/2}=1-u$, impossible for $u\in[-1,1)$ with $|u|\ge\delta$.

\paragraph{Both overlaps tend to one.}
In this case $B_i=o(\epsilon)$ by \eqref{eq:farD}. For each member of the sequence choose the side with $x_i\le1$, taking a subsequence if necessary. We still have $x_i$ bounded away from zero. Couple $H_i$ to a standard normal $N$ independent of $(T^1,\text{fields})$ with
\[
 \|H_i-N\|_2=O(\epsilon^{3/2}).
\]
This follows from \eqref{eq:farKL} by conditional monotone rearrangement; it is Talagrand's transportation inequality $W_2^2\le2D_{\rm KL}$ for the standard Gaussian, applied conditionally. For clarity, if $\mathcal T$ transports the standard normal increasingly to a smooth strictly positive density, integration by parts gives the relative entropy as
$\mathbb E[(\mathcal T(N)-N)^2/2+\mathcal T'(N)-1-\log\mathcal T'(N)]$. The last three terms have nonnegative sum. One may first truncate the integration interval and then take endpoints along which the normal density times $|\mathcal T|$ tends to zero, using the finite second moment. For a general law of finite entropy, mix the variable with a small independent Gaussian by the normal-preserving rotation. Relative entropy cannot increase under this kernel, and the resulting variables converge in second moment. Monotone coupling minimizes squared distance by the rearrangement inequality, so the bound passes to the limit. The conditional quantile coupling is measurable.

Write $J_1=\mathbf1_{\{U^1>0\}}$. From the two rays we have the identity
\[
 x_i F=\max\left\{-\frac{x_i((1-a)m+aU^1)}s,\
 H_i+\frac{B_i}{P}f^1-\frac{(1-b)d+b V^1}{t}\right\}.
\]
Indeed the first entry is attained if $U^2=0$ and the second if $V^2=0$. Replacing $H_i+(B_i/P)f^1$ by $N$ changes the right side in $L^2$ by $o(\epsilon)$, hence its expected square on $J_1=1$ by $o(\epsilon)$ since $\|x_iF\|_2$ is bounded. On that event $V^1=0$. Suppressing $(1-b)d/t$ then changes the expected square by at most
\[
 C t\,\mathbb E[J_1 d |N|]+ C t^2 \mathbb E[J_1 d^2]=o(\epsilon)
\]
because the two field averages are $O(\epsilon)$ by the same minority-ray estimates. Here the clipping threshold is nonpositive, so the absolute value of the clipped variable cannot exceed that of its unclipped argument.

The remaining loss relative to $\mathbb E J_1N^2=p$ is at most
\[
 \mathbb E\big[N^2\mathbf1_{\{0<U^1\le C s|N|\}}\big]=o(\epsilon).
\]
Indeed at fixed $B,Z$ the conditional expectation tends to zero by convergence of the continuous raw residual at the threshold. For $B>0$ use the minority-ray estimate for activity. For $B<0$, either $0<U^1\le |B|/2$ or $C|N|\ge |B|/2$. The former implies $|R_*^1|=|U^1+B|\ge |B|/2$. Thus \eqref{eq:cubic-exp} and the Gaussian bound for $N$ supply a dominating function for the divided expectation.

Consequently $P\ge x_i^2P=\mathbb E(x_iF)^2\ge p-o(\epsilon)$, contradicting $p-P=\epsilon/2+O(\epsilon^2)$. This excludes the last case and proves the proposition.
\end{proof}

\section{From the inequality to exact equilibrium counts}\label{sec:count}

\begin{theorem}[Lower bound along the whole tilted family]\label{th:count}
For every bounded closed $w$ interval, for all sufficiently small fixed $\epsilon>0$ and each $w$ in that interval, let $p(w)$ and $\mathcal S_w$ be as in Theorem~\ref{thm:tilt-branch}. Then for every sequence $k_n/n\to p(w)$ and every $\delta>0$,
\[
 \Pr\!\left\{n^{-1}\log Z_{n,k_n}(-1+\epsilon)
         \ge \mathcal S_w-\delta\right\}\longrightarrow1.
\]
In particular, at $w=w_s$ this gives the stationary value itself as a lower bound.
\end{theorem}
\begin{proof}
If \eqref{eq:tilt-strict} failed for arbitrarily small $\epsilon$, take a sequence of failures. Either the maximum absolute overlap has a subsequence bounded below by a positive constant, contradicting Proposition~\ref{prop:faroverlap}, or it tends to zero, contradicting Lemma~\ref{lem:cubic-small}. This argument covers every interior coupling, with angles allowed to depend on $\epsilon$. At fixed $\epsilon,w$, on compact interior angle sets separated in cross moments from zero the inequality has a uniform margin. Indeed the two fixed field-site marginals give tightness and uniform integrability of second moments, and conditional relative entropy is the ordinary lower semicontinuous relative entropy with the fixed field marginal included.

At $w=0$, Theorem~\ref{thm:negative} gives the result directly. For $w\ne0$ we verify the properties listed after Proposition~\ref{prop:branchlower}: Propositions~\ref{prop:branchcenter} and~\ref{prop:branchlower} are stated for stationary laws, but their proofs use the law only through those properties, which hold on the tilted branch. (Here $w$ is the tilt; the standardized reverse field, written $w$ in Sections~\ref{sec:bounded} and~\ref{sec:discussion}, is $h/\sqrt\mu$.) Here $0<p<1/2$, $\nu>0$, the field covariance and the Gram matrix of $m_x,\psi$ are positive definite, and $\mathcal S_w>0$. Also $m_x>0$ almost surely, and the inactive slack has a continuous positive density on $(0,\infty)$ given the fields, by \eqref{eq:tilted-ray}. The centering identities \eqref{eq:projs} follow from the first, third and fifth equations of \eqref{eq:tilted-system} and $\mathbb E\psi_c=-\lambda$. The Gram assertion also follows from $\mathbb E\psi=0$, $\mathbb E m_x>0$ and $\mu>0$. The derivative matrix in the signed transfer test is obtained from the same field derivatives $m_{x,h},m_{x,c},\psi_c$, by \eqref{eq:tilted-system}. The signed margin established above controls both the path test and the central kernel. The transfer proof standardizes the reverse field as $h/\sqrt\mu$ at each fixed nonzero $w$, also for negative $w$.

For approximation, saturate both standardized fields and truncate the free rays as in Lemma~\ref{lem:approx}. The two precisions needed there are $L^2$ and $1$, strictly positive even for negative $w$. The prefactor $\alpha$ is a fixed positive constant. Hence the Gaussian tail estimates, convergence of derivatives in each fixed Gaussian $L^a$, and convergence of entropy hold as in that proof. The two compactly supported adjustments of the mean slack in Proposition~\ref{prop:branchcenter} have independent limiting differentials given by integration against $m_x/s$ and $2\psi$. They impose exact centering in the regularized model at the fixed population field correlation. The support adjustment in Proposition~\ref{prop:branchlower} preserves conditional moments through degree two. It applies because the open rays have positive continuous densities on compact sets of fields and positive lengths. These observations also give the conditional covariance and label nondegeneracy used for the projection cuts. The limit of the logarithmic weight exponent is now \eqref{eq:tilted-score}, as computed above.

For clarity, the remaining inputs of the proof of Proposition~\ref{prop:branchlower} are the signed transfer with the bounded reverse regularization, the finite-dimensional central correction, the equal-noise coupling test, and the control through coincident noise. The central correction uses $\mathbb E X^2=1$, $\mathbb E XY=\zeta$ and the covariance matrix of the centered site products. It does not use an optimal choice of activity. The rotation determinant is controlled by the strict signed margin. Removal of pairs with almost equal supports uses positive weight exponent and $p<1/2$, and the cap and compactness estimates use only the above regularization and moment conditions. Consequently \eqref{eq:tilt-strict} and Lemma~\ref{lem:rotation} complete the lower bound independently of hypothesis (H). The cutoff is sent to infinity after taking the dimension limit at fixed parameters. No estimate uniform in the cutoff, $\epsilon$, and dimension together is being used.
\end{proof}

\subsection{A two-sided support profile}\label{sec:two-sided}
\begin{theorem}\label{th:window}
In this statement $k$ denotes the integer support size. Fix $M<\infty$ positive and write $l_\epsilon=-p_1\log\rho$, $x_k=(k/n-p_1)/\epsilon^2$, and $J(x)=x-4x^2/3$. For each $\delta>0$ and all sufficiently small fixed $\epsilon>0$, with probability tending to one,
\begin{equation}\label{eq:window}
 \max_{k:\, |x_k|\le M}\left|
 \frac{n^{-1}\log Z_{n,k}(-1+\epsilon)-l_\epsilon}{\epsilon^3}
         -J(x_k)\right|\le\delta .
\end{equation}
In the same order of limits
\begin{align}
 L_n(-1+\epsilon)
 &=l_\epsilon+\tfrac3{16}\epsilon^3+o_{\Pr}(\epsilon^3)\notag\\
 &=\tfrac12\epsilon-\tfrac14\epsilon^2+
       (\tfrac{29}{48}-\tfrac\pi4)\epsilon^3+o_{\Pr}(\epsilon^3).
 \label{eq:cubic}
\end{align}
Here $o_{\Pr}(\epsilon^3)$ means: for every $\delta>0$ and all sufficiently small fixed $\epsilon>0$, with probability tending to one the error is at most $\delta\epsilon^3$.
For each $d>0$, except for a fraction of equilibria bounded by $\exp(-c_d\epsilon^3 n)$ with high probability, $|x_k-3/8|<d$.
\end{theorem}
\begin{proof}
The range of $p(w)$ covers the window by \eqref{eq:p-map} on a sufficiently large fixed compact interval. Its inverse there satisfies $w=4x/3+O_M(\epsilon)$. Theorem~\ref{th:count} gives the lower half along every sequence converging to any fraction in this window, since \eqref{eq:score-map} gives $l_\epsilon+\epsilon^3 J(x)+O_M(\epsilon^4)$.

For the upper bound use Corollary~\ref{cor:criticalcut} to discard strategies with support or unit ties outside its $C\epsilon$ restriction. The cost is exponentially negligible even relative to $l_\epsilon-C_M\epsilon^3$ for any fixed $C_M$. Apply Proposition~\ref{prop:oneupper} and retain the support variable in the proof of Corollary~\ref{cor:third} up to the final maximization. In detail, the cutoff \eqref{eq:sharpcomp} in the proof of Theorem~\ref{thm:sharpminus} may be replaced by $l_\epsilon-C_M\epsilon^3$. The entropy and square estimates there use this cutoff only as an additive $O_M(\epsilon^3)$ error. They first give $O_M(\epsilon^2)$ entropy and then, after $q-p_1=O_M(\epsilon^2)$ for trial support $q$, give $O_M(\epsilon^3)$ entropy. The scale argument and the conditional Bernoulli tilt in Corollary~\ref{cor:third} thus give the same uniform upper objective
\[
 l_\epsilon+\tfrac3{16}\epsilon^3
 -\frac4{3\epsilon}(q-p_1-3\epsilon^2/8)^2+o_M(\epsilon^3).
\]
Choose $C_M>2+\max_{|x|\le M}|J(x)|$. At fixed $\epsilon$ take arbitrarily small closed support intervals and slack, using continuity of the displayed polynomial. This gives the upper assertion along each converging sequence. The unrestricted maximum also proves the upper half of \eqref{eq:cubic} and the stated loss outside $|x_k-3/8|<d$, by keeping the square for all competing trials and taking a smaller positive loss if necessary for the discarded ones. Use Theorem~\ref{th:count} at $w_s$ for the denominator. Finally
$p_1=1/2-\epsilon/2+(1/2-\pi/4)\epsilon^2+O(\epsilon^3)$ gives the second line of \eqref{eq:cubic}.

To make \eqref{eq:window} simultaneous, use Theorem~\ref{th:vcon} for the mark of a single support size. For fixed small $\epsilon$ the proposed rates are positive uniformly in the window. The preceding sequential bounds with a smaller tolerance and $0\le n^{-1}\log(1+Z_{n,k})\le\log 4+o(1)$ give the corresponding bounds on expectations uniformly in $k$. Otherwise a violating sequence would have a converging subsequence in the window. Apply the polynomial tail estimate with power greater than one and take a union bound over the at most $n+1$ sizes. The positive lower bound allows removal of the added one simultaneously. This last strengthening is the only use of the row concentration theorem in this proof.
\end{proof}

\partheading{Part X}{Successive projections and the exact law near zero sum}
\section{An upper bound from iterated Gaussian conditioning}\label{sec:tower}

Proposition~\ref{dual:prop} bounds a conditional count using twelve
moments per side. We now condition successively on more matrix images
and derive an upper bound directly under the original game law.
The number of images is fixed during each large-$n$ estimate.
Taking all these estimates together leaves a simple restriction on the
\emph{conditional means}.
There is no hypothesis on a change of measure or on a stationary point.
We give the endpoint $r=1$ in the same notation, with a separate
compatibility constraint in the proof.

\subsection{The variational problem}

Write $i=1,2$, $j=3-i$. On each of two copies $\Omega_i$ of a Gaussian
probability space take a sequence of independent pairs
$(Z_{i,1,k},Z_{i,2,k})$, $k\ge1$, each with standard normal marginals
and correlation $r$. For $r=1$ the two entries are identical. Choose
an orthonormal basis $(e_{i,k})$ of $L^2(\Omega_i)$ of polynomials,
starting with $1$, so $e_{i,k}$ uses only pairs of index $<k$.
For example, enumerate tensor Hermite polynomials of independent
coordinates in order of total degree plus largest index, breaking ties
in a fixed order. The constants and the linear functions of the first
$k-1$ coordinates precede any polynomial first using index $k$,
with ties put in increasing order of largest index.
Define isometries $C_{i,a}:L^2(\Omega_j)\to L^2(\Omega_i)$ and operators
$T_{ij}$ by
\[
 C_{i,a}e_{j,k}=Z_{i,a,k},\qquad
 T_{ij}=C_{i,1}+C_{j,2}^*,\qquad \|T_{ij}\|\le 2 .
\]
In particular $T_{12}=T_{21}^*$ at $r=1$.

On side $i$, given $\omega\in\Omega_i$, take a probability density
$Q_i$ on two rays with respect to counting measure on $J\in\{0,1\}$
times $dv$ on $v>0$. Write
\[
 x_i=Jv,\qquad y_i=b_i-(1-J)v,\qquad
 m_i=\mathbb E[x_i\mid\omega],\qquad g_i=\mathbb E[y_i\mid\omega].
\]
The $b_i$ are real constants of either sign. Use finite second moments,
and write $\mathfrak h_i=-\mathbb E\log Q_i(J,v\mid\omega)$ for
the average conditional entropy. Impose
\begin{equation}\label{tow:class}
 \mathbb E_i J=P\in(0,1),\qquad
 g_i=T_{ij}m_j,\qquad V_i=\mathbb E(x_i-m_i)^2\le1 .
\end{equation}
Set $Y_i=\mathbb E(y_i-g_i)^2$ and
$z_i=\mathbb E[(x_i-m_i)(y_i-g_i)]=\mathbb E[m_i(b_i-g_i)]$.
Let
\[
 \mathcal A_r(z)=
 \begin{cases}
 [r z_1z_2-r^2(z_1^2+z_2^2)/2]/(1-r^2),& |r|<1,\\
 z_1^2/2,&r=1,\ z_1=z_2 .
 \end{cases}
\]
For $r=1$ require $z_1=z_2$, equivalently
$b_1\mathbb E x_1=b_2\mathbb E x_2$. Define
\begin{equation}\label{tow:F}
 \mathcal F_r(Q)=P(\log P-1)
 +\sum_{i=1}^2\left(\mathfrak h_i-\tfrac12\log(2\pi)-Y_i/2\right)
 +\mathcal A_r(z).
\end{equation}
The tie in the original \emph{unit empirical norm} convention is
$t_i=b_i/(1+\|m_j\|_2^2)^{1/2}$.
The denominator retains the full strategy second moment, including
any deficit $1-V_j$. For $|r|<1$ the correction $\mathcal A_r$ equals
$\Psi_r$ in Proposition~\ref{prop:oneupper}. We call a pair of these
laws a tower competitor, referring to the successive Gaussian
observations below.

\begin{theorem}[Upper bound from all finite projections]\label{th:tower}
Fix $-1<r\le1$. Let $D_n$ be deterministic Borel restrictions on
$(k/n,t_1,t_2)$, with $k$ the common support size and $t_i$ the maximum
of $M_{ij}x_j$ when $\|x_j\|_n=1$, for
$M_{12}=A/\sqrt n$, $M_{21}=B^\top/\sqrt n$.
Put $D=\bigcap_{l\ge1}\overline{\bigcup_{n\ge l}D_n}$.
If along a subsequence the probability of at least $\exp(nu)$ exact
equilibria in $D_n$ stays bounded away from zero, for some $u>0$, there are
laws \eqref{tow:class} with $(P,t_1,t_2)\in D$ and
$\mathcal F_r(Q)\ge u$. Consequently
\[
 \frac1n\log(1+N_n(D_n))
 \le \max\left(0,\sup_{(P,t_1,t_2)\in D}\mathcal F_r(Q)\right)
     +o_{\mathbb P}(1),
\]
where the supremum uses the class above. The two laws need not coincide.
\end{theorem}

The bound is finite. In fact $\mathcal F_r(Q)\le\sum_i H_i$, where
$H_i$ is the average conditional binary entropy of $J$.
Let $A_i',B_i'$ be the averaged conditional variances of $x_i,y_i$
given $(\omega,J)$. The within-label covariance is zero. Hence
$z_i^2\le(V_i-A_i')(Y_i-B_i')\le Y_i-B_i'$.
Since $\mathcal A_r(z)\le\sum_i z_i^2/4$, we can replace $Y_i$ by
$B_i'$ and drop $\mathcal A_r$ for an upper bound. The two conditional
entropy terms on each side, besides $H_i$, are at most
\[
 \frac P2\log\frac{2\pi e A_i'}P+
 \frac{1-P}2\log\frac{2\pi e B_i'}{1-P}.
\]
Maximizing at $A_i'=1$, $B_i'=1-P$ gives the claim.

\subsection{Proof of Theorem~\ref{th:tower}}

Use $\langle f,g\rangle=f^\top g/n$ for vectors and the probability
inner product for functions. We work on the mark $\|M_{ij}\|\le B$
for a sufficiently large fixed $B$, which holds with high probability
by a Gaussian net bound. Almost surely the games are generic in the
following sense. Supports have equal sizes, there is at most one
solution per support pair, and there are no extra ties. This follows
by ordinary full-rank tests on either marginal, including one extra
row in the tie equations. The union of sizes outside $[\varepsilon n,
(1-\varepsilon)n]$ therefore contributes at most
$2(n+1)\exp(2n H_{\rm bin}(\varepsilon))$, where $H_{\rm bin}$ denotes
binary entropy. Take $\varepsilon>0$ small enough to make this negligible
compared with $\exp(nu)$. All ties now have $|t_i|\le B/\sqrt\varepsilon$.
Until the final rescaling denote the strategies, scores and free
coordinate by $X_i,Y_i^{\rm raw},v_i$ with
\[
 \|X_i\|_n=1,\qquad Y_i^{\rm raw}=M_{ij}X_j,\qquad
 X_i=Jv_i,\qquad Y_i^{\rm raw}=t_i-(1-J)v_i .
\]
The empirical second moments of the free coordinates are bounded by
a constant depending only on $B,\varepsilon$.

\paragraph{Sequential observations.}
Generate the game and auxiliary fields jointly. At step $k$ on each
side, orthonormalize the site evaluations of $e_{i,k}$ against the
preceding axes, using the empirical inner product. Call the resulting
unit axis $e_{i,k}^n$. On exceptional rank failures use any measurable
orthogonal completion. Reveal both images of the new opposite axis
under $M_{ij}$ and $M_{ji}^{\top}$ on side $i$, simultaneously for
both sides. Write $P_i^K$ for projection onto the first $K$ empirical
axes. Conditional on the history, the unobserved rectangular block
between the two complements is a fresh Gaussian pair in orthonormal
coordinates, with the original variance and correlation. Indeed in
the two aligned matrix orientations an orthogonal change on either
index preserves the independent pairs. Within the remaining block at
step $k$ the new row, new column and crossing entry use disjoint pairs.
Their projections off the first $k$ axes on side $i$ can be generated
as $(I-P_i^k)Z_{i,a,k}^n$, with $a=1,2$ for the two images and the
$Z^n$ arrays independent samples at the sites of the indicated pairs.
The crossing entry in the empirical basis has scale $n^{-1/2}$.
This construction proves the assertion by induction, including when
the two matrices are transposes. Extend the arrays by unused independent
pairs as necessary.

For fixed $K$ all empirical polynomial inner products used here converge
in probability to the corresponding population ones. The orthonormalized
axes are $o_{\mathbb P}(1)$ in empirical norm from the evaluations of
$e_{i,k}$, $k\le K$. The same approximation holds for the images by
$M_{ij}$ with functions $T_{ij}e_{j,k}$, and by $M_{ji}^\top$ with
$T_{ji}^*e_{j,k}$. To see this, the fresh image off the axes differs
from $Z^n_{i,a,k}$ by a projection of vanishing norm. Its coefficients
along earlier axes are the inner products with the earlier transposed
images. For the first image the limiting coefficient at $l<k$ is
$\langle e_{j,k},Z_{j,2,l}\rangle$, since the earlier correction is
in the span of still earlier axes. For $l\ge k$ that inner product
is zero by independence and centering. This gives exactly the adjoint
term. The second image follows by interchanging the channels.

\paragraph{Nondegeneracy at a fixed stage.}
For each fixed $K$ there is a $c_K>0$ such that, with high probability,
restriction of the first $K$ axes to \emph{any} inactive set of at least
$\varepsilon n$ sites has least singular value at least $c_K$ in empirical
norm. The same holds restricting further to sites with bounded first
$K$ fields, for a sufficiently large bound. Indeed any unit combination
is a nonzero polynomial of independent normals and has no atom at zero.
By compactness of the coefficient sphere the small-ball probabilities
are uniformly small. Remove tails of the fields and use a finite net
on the bounded range, then the law of large numbers and Gram convergence.
Thus
\[
 d_i^K=(I-P_i^K)X_i,\qquad s_i^K=\|d_i^K\|_n
\]
have $s_i^K$ bounded below for this $K$ (use the norm of the projection
from the active coordinates onto the axes). Also, by Cauchy--Binet
there are $K$ inactive pivot sites with bounded fields where the
$K$-by-$K$ matrix of axis values has determinant bounded away from zero.
These facts are uniform in the supports. For $K=0$ the projections
are zero and $s_i^0=1$.

\paragraph{Conditional density.}
Freeze the observations up to $K$. For given strategies the scores
satisfy the affine conditions
\begin{equation}\label{tow:aff}
 \langle e_{i,l}^n,Y_i^{\rm raw}\rangle
  =\langle M_{ij}^{\top}e_{i,l}^n,X_j\rangle\quad (l\le K).
\end{equation}
Put $H_i^K=d_i^K/s_i^K$ and
\[
 W_i^K=\frac{Y_i^{\rm raw}-M_{ij}P_j^K X_j-
                   P_i^K M_{ij}d_j^K}{s_j^K},
 \qquad z_i^K=\langle H_i^K,W_i^K\rangle .
\]
On the complements the $W_i^K$ have standard Gaussian marginals,
with cross covariance $r H_1^K(H_2^K)^\top/n$ in ordinary coordinates.
For $r=1$ this imposes $z_1^K=z_2^K$, or equivalently
$\langle X_1,Y_1^{\rm raw}\rangle=\langle X_2,Y_2^{\rm raw}\rangle$,
because all observed blocks obey transposition. With density relative
to Euclidean volume on the affine score space, the normalized log
cost is
\begin{equation}\label{tow:cost}
 -\tfrac12\sum_i\left[\log(2\pi(s_j^K)^2)+\|W_i^K\|_n^2\right]
 +\mathcal A_r(z^K)+o(1).
\end{equation}
Indeed in the two exceptional directions the coordinates are
$\sqrt n\, z_i^K$. At $r=1$ they arise from one normal, giving the
correction $(z_1^K)^2/2$. All volume factors on these finitely many
directions cost $o(1)$ at fixed $K$.

\paragraph{Counting on the affine space.}
For clarity, the incidence formula used here follows by imposing
$Y_{i,a}^{\rm raw}-t_i=0$ on each active site $a$ and integrating over
the two active positive spheres of radius $\sqrt n$ and the ties.
At a simple root the change of variables in these parameters has
absolute Jacobian the product of the two bordered determinants, each
with columns the active matrix on the opposite tangent space and a
constant column. The coarea formula therefore integrates this product
against the score density and the active equalities. Equivalently
one may apply change of variables on simple-root charts in the joint
space of remaining Gaussian entries and parameters, then integrate
first in the Gaussian entries. Singular roots are null by genericity
and conditioning. For fixed strategies use the score density above.
Solving \eqref{tow:aff} for the inactive pivots costs at most a
polynomial in $n$, by the minor bound. At $r=1$ solve in addition
$t_1\langle X_1,1\rangle=t_2\langle X_2,1\rangle$ for $t_2$.
The derivative in absolute value is at least $n^{-1/2}$ by positivity
and the sphere constraint. These eliminations have full rank jointly
with the active equalities. More explicitly the affine equations in
the scores have row norms $O(n^{-1/2})$ in the displayed normalization,
so their Euclidean coarea numerator is polynomially bounded too.
The extra equation has no inactive terms. Thus even in the singular
case the remaining integrations are just in free inactive coordinates,
sphere variables and at most two bounded ties, up to polynomial factors.

After fixing the scores, the blocks between the complements of the
axes and $H_i^K$ are fresh paired Gaussian blocks. All other terms in
each matrix have rank $O(K+1)$ and bounded norm on the mark. Conditional
on those terms, project the active rows off the constant and keep the
constant-column factors $\sqrt k$. Expand each remaining determinant
in the singular vectors of its bounded-rank part. A centered minor of
order $l$ has second moment at most $l!n^{-l}$, by writing its Gaussian
matrix as an iid one between two covariance contractions. The norm
bound is needed only on the bounded-rank part, so we may discard the
rest of the mark for this estimate. Cauchy--Schwarz, including for
identical matrices, and Stirling give the upper cost
$P(\log P-1)+o(1)$ with $P=k/n$. This proves the required conditional
first-moment estimate up to the free-coordinate volumes.

\paragraph{A simultaneous entropy bound.}
For each fixed $K$ and side use tilts
\[
 L=f(\omega_{\le K},J,v)-a v^2,\qquad
 R(\omega_{\le K})=\log\sum_J\int_0^\infty e^L\,dv ,
\]
with $a>0$ rational and $f$ in a countable uniformly dense family of
Lipschitz functions of compact support on the finite field and ray
space (including $v=0$). For a specified tilt on each side, with high
probability the marked counts obey
\begin{equation}\label{tow:sum}
 \sum_{\rm marked}
 \exp\left\{-n\left[P(\log P-1)+
  \text{cost in \eqref{tow:cost} without }o(1)
     +\sum_i\langle R_i-L_i\rangle\right]\right\}
 \le \exp(o(n)).
\end{equation}
Here and in this display only the interior range of sizes is summed.
Indeed on the good observation event the conditional expectation is
bounded by a polynomial. After the preceding cancellations the integrand
is bounded by a polynomial times the product of normalized tilted
densities. Since $f$ is bounded, each omitted inactive pivot factor
is bounded above and its inactive probability bounded below. Thus
restoring the missing label probabilities costs only a constant.
For fixed supports thicken each strategy radius by a
factor in $[1,1+1/n]$ after removing those factors. This costs only a
polynomial since the sum of all changes of log densities is $O(1)$
by the norm constraint and Lipschitz bound. Integrate over the free
coordinates and sum the support probabilities, bounded by one. The
bounded tie intervals cause no problem as the tilted densities use
only the free coordinate. Markov's inequality gives \eqref{tow:sum},
for instance with right side $\exp(\sqrt n)$ for each fixed test.

Choose a deterministic sequence of realizations with at least
$\exp(nu-o(n))$ such roots satisfying the mark, and all the convergence
properties and bounds above in the diagonal sense. This is possible
on the assumed subsequence by taking the first finitely many tests
and stages at a time and increasing their number sufficiently slowly.
Include empirical weak convergence of the field arrays, with convergence
of every fixed polynomial moment. Consider as records of individual
roots the two ties, both empirical second moments of $v_i$, and the
two empirical laws of $(\omega,J,v_i)$ including the full countable
arrays. These records lie in a common compact set after taking closure
in the usual product and weak topologies. Indeed the field marginals
are tight, the labels finite and the second moments bounded. One can
take the fields beyond $n$ equal to zero in making this selection.
There is a limiting record every neighborhood of which contains
$\exp(nu-o(n))$ or more roots along a common further subsequence.
For example pass to a weak limit of the normalized counting measures
on records and take a point of its support. Second moments stored in
the record can exceed those of the limiting law. Pairings of $X_i$ or
$Y_i^{\rm raw}$ with any fixed polynomial pass to the limit by the
second moment bound, truncation and field moment convergence.

Now \eqref{tow:sum} implies that the expression in brackets evaluated
at the record is at least $u$, for each fixed test and stage. Indeed
a strict violation persists on a small neighborhood for large $n$.
All terms in the cost pass to this limit, using stored second moments
and $X_iY_i^{\rm raw}=t_iX_i$. In particular the approximations for
the matrix images need only hold in empirical norm.
Taking the infimum in the tilts replaces each
$\langle R_i-L_i\rangle$ by the entropy conditional on the first $K$
pairs. To check this, at fixed $a$ use the reference density proportional
to $e^{-av^2}$ and the relative entropy variational formula. The
conditional log normalizer gives the same supremum for relative
entropy as the ordinary formula with the field marginal fixed,
by Jensen in one direction and the conditional entropy inequality
in the other. Bounded continuous compactly supported tests suffice
by truncation and approximation for the two finite measures, also
in the singular case. The stored second moment adds only $a$ times
the escaped mass in that moment. Let $a$ decrease to zero.
In particular at $K=0$ both limiting ray marginals have densities,
and neither has mass at the origin.

\paragraph{Passing to all observations.}
Write $m_i^0,g_i^0$ for the conditional means of $X_i,Y_i^{\rm raw}$
given the entire field in the limiting records, and $E_i^K$ for the
population projection onto the first $K$ axes. From \eqref{tow:aff}
for every index we obtain $g_i^0=T_{ij}m_j^0$.
The limiting squared lengths $(s_i^K)^2$ are
$1-\|E_i^K m_i^0\|_2^2$ and decrease to
$s_i^2=1-\|m_i^0\|_2^2$. In the numerator of $W_i^K$ the subtracted
terms converge at fixed $K$ to the function
\[
 G_i^K=T_{ij} E_j^K m_j^0+
 E_i^K T_{ij}(I-E_j^K)m_j^0 .
\]
Here convergence means empirical-norm approximation by its site
evaluations along records tending to the chosen point. This formula
uses the two image approximations and is a finite polynomial for each
$K$. Thus $G_i^K\to g_i^0$ in $L^2$. By the mark the empirical norm of
the numerator is at most $B s_j^K$.

If $s_j=0$, then $X_j=m_j^0$ almost surely, since the limiting second
moment is at most one. The last norm bound and convergence of $G_i^K$
also force $Y_i^{\rm raw}=g_i^0$ almost surely. Thus both support labels
are determined by their own fields, using $X_j>0$ and
$Y_i^{\rm raw}=t_i$ respectively, since $v>0$ almost surely. Approximate
the two field events in probability to within $\delta$ by fixed finite
cylinder sets with null boundaries. Their label disagreements are
then below $2\delta$ on a neighborhood of the record. In each game
the two cylinder tests give fixed predicted supports, so at most
$(n+1)^2\exp(2n H_{\rm bin}(2\delta))$ support pairs occur there.
This contradicts $u>0$ for small $\delta$. This argument excludes
collapse even on just one side. It does not require any lower bound
on $c_K$ as $K\to\infty$.

Both $s_i$ are therefore positive. Conditional entropies decrease to
the full conditional entropies, by increasing relative entropy with
respect to the Gaussian ray reference (or by the variational formula
on cylinder functions). In the limiting negative squared costs,
discarding any escaped second moment of the scores gives an upper
bound. In the cross terms there is no loss, since $X_iY_i^{\rm raw}
=t_iX_i$. Finally set
\[
 x_i=X_i/s_i,\qquad y_i=Y_i^{\rm raw}/s_j,\qquad b_i=t_i/s_j .
\]
The new laws satisfy \eqref{tow:class}, with $V_i\le1$ precisely
because the original second moment was at most one. The sum of
their entropies is the old sum minus $\sum_i\log s_i$, absorbing
the logarithms of the two scales. We have $z_i^K\to z_i$ in the
successive limits, and the compatibility for $r=1$ persists.
This proves \eqref{tow:F} is at least $u$ and completes the proof.
\hfill$\square$

\subsection{Monotonicity and existence of an optimizer}\label{sec:towmono}

The infinite-dimensional supremum in Theorem~\ref{th:tower} has
a useful compactness property. The main point is an information
inequality for a single additional observation.

\begin{proposition}\label{prop:towmax}
For any closed restriction on $(P,t_1,t_2)$ the supremum in
Theorem~\ref{th:tower}, if positive, is attained. In particular, if
all unrestricted maximizers at a positive value have the same triple,
every closed set excluding that triple has a strict gap.
\end{proposition}

\begin{proof}
Return a competing law to the raw coordinates by setting
$s_i=(1+\|m_i\|_2^2)^{-1/2}$,
$X_i=s_i x_i$, $Y_i^{\rm raw}=s_j y_i$ and $t_i=s_j b_i$.
Its strategy second moments are at most one. Denote the field means
again by $m_i^0,g_i^0=T_{ij}m_j^0$ and use the functions $G_i^K$
and lengths $s_i^K$ from the proof above. In the population space put
\[
 H_i^K=(X_i-E_i^K m_i^0)/s_i^K,\qquad
 W_i^K=(Y_i^{\rm raw}-G_i^K)/s_j^K,\qquad
 z_i^K=\mathbb E H_i^K W_i^K.
\]
Thus $\mathbb E (H_i^K)^2\le1$. For $r=1$ the two $z_i^K$ agree
by transposition and the raw tie constraint.
Let $F_K$ denote the right side of \eqref{tow:F} with
$\mathfrak h_i$ replaced by the raw conditional entropy given the
first $K$ pairs minus $\log s_i^K$, $Y_i$ by
$\mathbb E(W_i^K)^2$ and $z_i$ by $z_i^K$.
As before $F_K\to\mathcal F_r$. We claim
\begin{equation}\label{tow:dec}
 F_{K+1}\le F_K .
\end{equation}
It suffices to prove this for laws of finite entropy.

\paragraph{One step.}
Suppress $K$ and use primes for the next step. Write $a_i=e_{i,K+1}$,
$Z_{i,d}=Z_{i,d,K+1}$, and put
\[
 \alpha_i=\mathbb E a_iH_i,\quad
 R_i=(1-\alpha_i^2)^{1/2}=s_i^{K+1}/s_i^K,\quad
 \beta_i=\mathbb E a_iW_i=\mathbb E Z_{j,2}H_j .
\]
The last equality uses $(I-E_j^K)T_{ij}^*a_i=Z_{j,2}$.
The update of the two projections is exactly
\[
 H_i'=(H_i-\alpha_i a_i)/R_i,\qquad
 W_i'=(W_i-\alpha_j Z_{i,1}-\beta_i a_i)/R_j .
\]
Define $w_i=\mathbb E H_i'W_i$, $\gamma_i=\mathbb E H_i'Z_{i,1}$
and $\delta_i=\mathbb E H_i'Z_{i,2}=\beta_j/R_i$. Then
$w_i=R_j z_i'+\alpha_j\gamma_i$.

The loss of raw conditional entropy is the conditional mutual
information $I_i$ between the free ray variables and the fresh pair
given the old fields. It obeys
\begin{align}
 2I_i\ \ge\ &-2\log R_j+\mathbb E W_i^2-\mathbb E(W_i')^2
 -\beta_i^2 +\frac{(\gamma_i-\alpha_j w_i)^2}{R_j^2}
 +\frac{(\delta_i-r\gamma_i)^2}{1-r^2} .\label{tow:mi}
\end{align}
At $r=1$ omit the last term. To verify this, in the posterior entropy
inequality for the fresh pair use a Gaussian reference with the first
coordinate $N(\alpha_j W_i,R_j^2)$ and the independent standardized
second innovation unchanged. Its expected log likelihood relative
to the prior, doubled, is
\[
 -2\log R_j+\mathbb E W_i^2-
   \mathbb E(W_i-\alpha_j Z_{i,1})^2/R_j^2 .
\]
The last square after division equals
$\mathbb E(W_i')^2+\beta_i^2/R_j^2$, since $W_i'$ is orthogonal to
$a_i$. The residual relative entropy pays at least half the squared
norms of the posterior conditional means of the standardized innovations
about this new reference. Project the first such mean on $a_i,H_i'$,
orthogonal with norms one and at most one. Both are functions of the
old fields and the ray variable. The two inner products are
$-\alpha_j\beta_i/R_j$ and $(\gamma_i-\alpha_j w_i)/R_j$.
For the second innovation project on $H_i'$ alone. This proves
\eqref{tow:mi}.

For a pair of real matrices define
\[
 \mathcal N_r(D)=\sum_{a,b}
 \big[D_{1,ab}^2+D_{2,ba}^2-2\mathcal A_r(D_{1,ab},D_{2,ba})\big].
\]
Use the two-by-two matrices and unit vectors
\[
 D_i=\begin{pmatrix}0&\delta_j\\ \gamma_i&z_i'\end{pmatrix},
 \qquad u_i=(\alpha_i,R_i)^\top .
\]
At $r=1$ the matrices are transposes. In all cases
$D_i u_j=(\beta_i,w_i)^\top$ and $u_i^\top D_i u_j=z_i$.
Since $(\gamma_i-\alpha_j w_i)^2/R_j^2=
\gamma_i^2+(z_i')^2-w_i^2$, substitution gives
\begin{equation}\label{tow:rot}
 2(F_K-F_{K+1})\ \ge\
 \mathcal N_r(D)-\sum_i\|D_i u_j\|^2+2\mathcal A_r(z)
 \ \ge\ 0 .
\end{equation}
For the last inequality take orthonormal bases starting with $u_i$.
The quadratic form is unchanged by these two basis changes.
At the first crossing the terms cancel. Elsewhere at most one
entry of any matched pair is subtracted in square, and the paired
quadratic form dominates either square, including at $r=1$.
This proves \eqref{tow:dec}.

\paragraph{Compactness.}
The entropy estimate following Theorem~\ref{th:tower} applies to $F_K$
using $H_i^K,W_i^K$ and conditioning on the first $K$ pairs and $J$.
Indeed only one variable can fluctuate at fixed label, and their
conditional shifts are known at this stage. The entropy changes from
the two rescalings sum to $-\sum_i\log s_i^K$. Cauchy--Schwarz applies
to the conditional means whether centered or not. More precisely,
writing $B_i'$ for the averaged within-label conditional variance of
$W_i^K$, one gets
\[
 F_K\le 2H_{\rm bin}(P)-
 \sum_i\left[\tfrac14(\mathbb E(W_i^K)^2-B_i')
 +\tfrac12\left(B_i'-(1-P)-(1-P)\log\frac{B_i'}{1-P}\right)\right].
\]
Along a sequence of profiles with $\mathcal F_r$ bounded below by a
positive constant, \eqref{tow:dec} thus gives an interior range of $P$
and a uniform second moment bound for every $W_i^K$. At $K=0$
this bounds both raw scores, hence the ties and raw free-coordinate
second moments.

Pass to a weak limit of the raw laws, keeping the ties. All field
pairings pass to this limit as before, and $g_i^0=T_{ij}m_j^0$
persists. Every fixed $s_i^K$ remains positive, since a unit
polynomial cannot vanish on the inactive mass. For fixed $K$,
$F_K$ is upper semicontinuous in this passage. The first-moment
pairings in the updates are continuous, the squared score cost
has the correct sign by lower semicontinuity, and the conditional
entropy bound follows by the same bounded tests and $a\downarrow0$
as in \eqref{tow:sum}. Thus each $F_K$ at the limit is at least
the limiting supremum along a maximizing sequence. In particular
the raw rays have densities at $K=0$. If either $s_i$ collapsed,
the uniform bound on $\mathbb E(W_j^K)^2$ would again force both
labels to be functions of their fields. Their conditional binary
entropies would tend to zero, contradicting the bound by the sum
of those entropies. With positive $s_i$ we may rescale, and
$\lim_K F_K=\mathcal F_r$ proves attainment. The same argument also
preserves existence of full conditional densities, since otherwise
the conditional entropies decrease to $-\infty$ while the scales
stay bounded below. The gap statement follows by applying attainment
to the restricted supremum.
\end{proof}

\subsection{Embedding the stationary value and isolating the gap}

We now relate this independent upper bound to the scalar branch.
Write $\varphi$ for the standard normal density. Use the scalar
parameters and identities of Sections~\ref{sec:certpath}
and~\ref{sec:upperdual}. For use on both Gaussian spaces we write them as
follows. With $(c,h)$ centered normal of covariance
$\Lambda=\left(\begin{smallmatrix}q&r\eta\\r\eta&\mu\end{smallmatrix}\right)$,
let
\[
 \pi_{c,h}(J,v)=K(c,h)^{-1}p^{J/2}
    e^{hx-\lambda x^2/2}\varphi(y-c-\theta x),
 \quad x=Jv,\quad y=\nu-(1-J)v,\quad \theta=r\chi.
\]
Write $m=\mathbb E_\pi x$, $g=\mathbb E_\pi y$,
$\psi=g-c-\theta m$, $l=h-\lambda m+\theta\psi$.
Here we use
\begin{align*}
 \mathbb E(m^2,m\psi,\psi^2,\psi)&=(q,\eta,\mu,0),&
 \mathbb E\mathbb E_\pi J&=p,\\
 \mathbb E\,\partial_{(c,h)}(m,\psi)
 &=\begin{pmatrix}\chi&1\\-\lambda&\chi\end{pmatrix},&
 \lambda(1+q)&=p+\mu+2\theta\eta+\theta\chi .
\end{align*}
Take $p\in(0,1)$, $\lambda>0$, $\Lambda>0$. Put $f=(\psi,m)^\top$,
$H=\partial_{(c,h)}f$, and define on symmetric matrices
\[
 \mathcal L(X)=
 \begin{pmatrix}X_{22}&r X_{12}\\ r X_{12}&X_{11}\end{pmatrix},
 \qquad \mathcal B(X)=\mathbb E[H\mathcal L(X)H^\top].
\]

\begin{proposition}[Exact comparison]\label{pr:towcomp}
Assume $\operatorname{spr}(\mathcal B)<1$. There are versions
$(c_i,h_i)$ on $\Omega_i$ with the specified Gaussian law such that
the kernels $\pi_i=\pi_{c_i,h_i}$ are admissible in \eqref{tow:class}
and have $\mathcal F_r(\pi)=\mathcal S=2\mathbb E\log K$.
Use stars on their means $m_i^*,g_i^*$.
For any competing kernels $Q_i$ set
\[
 U_i=m_i-m_i^*,\quad D_i=T_{ij}U_j-(b_i-\nu),\quad
 z_*=(1+r)\chi,\qquad
 \mathrm{KL}_i=\mathbb E_\omega D_{\rm KL}(Q_i\Vert\pi_i),
\]
comparing the densities on the \emph{same} $(J,v)$ coordinates.
Then
\begin{align}
 \mathcal F_r(Q)-\mathcal S={}&P\log(P/p)-P+p
    +\mathcal A_r(z_1-z_*,z_2-z_*)-\sum_i\mathrm{KL}_i
 \notag\\
 &+\tfrac12\sum_i\left[
 \|D_i-\theta U_i\|_2^2+\lambda\|U_i\|_2^2
 -(\lambda+\theta^2)(1-V_i)\right].\label{tow:gap}
\end{align}
\end{proposition}

\begin{proof}
We first realize the equations on the two probability spaces.
Initialize $f_i^{(0)}=\mathbb E f$ and, for $d\ge0$, put
\[
 \xi_i^{(d+1)}=(C_{i,1}m_j^{(d)},C_{i,2}\psi_j^{(d)})^\top,\qquad
 f_i^{(d+1)}=\mathbb E_G f(\xi_i^{(d+1)}+G),\qquad
 G\sim N(0,\mathcal L(R_d)),
\]
where $f_i^{(d)}=(\psi_i^{(d)},m_i^{(d)})^\top$ and
$R_d=\mathbb E ff^\top-\mathbb E f_i^{(d)}(f_i^{(d)})^\top$.
The expectation over $G$ is independent smoothing. The construction
is symmetric in the sides. Put $\xi_i^{(0)}=0$.
The increments of $\xi_i^{(d)}$ are independent Gaussian vectors and
$f_i^{(d)}$ is a martingale for the successive $\xi_i$ observations.
Indeed the first Gaussian vector has covariance
$\Lambda-\mathcal L(R_0)$. Given the martingale property through step
$d$, the next Gaussian increment is orthogonal to the previous vectors
because all channel pairings of the new function increment with the
old functions vanish. The $C$ images are jointly Gaussian as linear
series with deterministic coefficients. The increment covariance is
$\mathcal L(R_{d-1}-R_d)$ for $d\ge1$, so smoothing gives the next
martingale identity. At each stage $R_d$ is the averaged conditional
covariance of the completed function, hence positive semidefinite.
This proves the induction.

The Gaussian Poincar\'e inequality on the independent completion,
applied to each linear combination of $f$, gives
$0\preceq R_{d+1}\preceq\mathcal B(R_d)$.
The full input after completion has law $N(0,\Lambda)$, as required
in this inequality. The needed integrability follows by truncated
Gaussian moment bounds on the two rays. Positivity and stability give
$R_d\to0$. Taking $L^2$ limits (the functions have at most linear
growth and are continuous) yields Gaussian fields
\[
 (c_i,h_i)=(C_{i,1}m_j^*, C_{i,2}\psi_j^*),\qquad
 (\psi_i^*,m_i^*)=f(c_i,h_i).
\]
Gaussian integration by parts against each basis coordinate gives
\[
 C_{j,2}^*m_j^*=\theta m_i^*+\psi_i^*,\qquad
 C_{j,1}^*\psi_j^*=-\lambda m_i^*+\theta\psi_i^* .
\]
Consequently $T_{ij}m_j^*=g_i^*$ and $T_{ij}^*\psi_i^*=l_j^*$.
Differentiation of the ray law gives
$\mathbb E\operatorname{Var}_\pi x=\mathbb E m_h=1$ and
$\mathbb E\operatorname{Cov}_\pi(x,y)=\mathbb E(m_c+\theta m_h)=z_*$.
This proves admissibility.

For the identity, substitute
$\mathfrak h_i=-\mathbb E_{Q_i}\log\pi_i-\mathrm{KL}_i$
in \eqref{tow:F}. In the reference density the score is
$y_i-(b_i-\nu)$. The difference of the squared-score contribution
and $Y_i$ is
\[
 \|\psi_i^*+D_i-\theta U_i\|_2^2+\theta^2 V_i-2\theta z_i .
\]
The linear terms in the means cancel by the adjoint equation and
$\mathbb E\psi=0$. The derivative of $\mathcal A_r$ at the symmetric
point is $(\theta,\theta)$ on admissible displacements, also on the
diagonal at $r=1$. The remaining constant uses
$\mathbb E hm=\mu+\theta\eta$ by integration by parts and the displayed
identity for $\lambda(1+q)$. This gives \eqref{tow:gap}, including
the value at $Q=\pi$.
\end{proof}

For the branch of the computer-assisted Theorem~\ref{thm:certpath}, the stability check in
Proposition~\ref{pr:towcomp} follows from its bound on $(1+\max(r,0))\sigma_0$ and the
signed matrix estimate~\eqref{eq:signeddiag}. At $r=1$, where \eqref{eq:signeddiag} is
not stated, we use its second bound $\operatorname{spr}(\mathcal B)\le(1+r)\sigma_0$,
which extends to $r=1$ by continuity of both sides in $r$ along the branch. The upper theorem itself does not require
this check. In particular, at $r=-9/20$ the scalar value is attained
by a feasible pair in this upper variational problem. Proving that
the right side of \eqref{tow:gap} is nonpositive for every feasible
pair would give the desired count upper bound, including wrong-sign
ties. The negative variance-deficit term and the two conditional
relative entropies must control deviations of the entire mean
functions, including their components orthogonal to the scalar
fields. This sufficient upper test leaves open the unrestricted
comparison $\mathcal E\le H(z_1)+H(z_2)$ in \eqref{dual:test}.
A lower bound on actual counts requires a separate argument.
\subsection{Comparison with the one-field and two-field bounds}\label{sec:towcoarse}

We apply Propositions~\ref{prop:oneupper} and~\ref{dual:prop} at the
level of their objective functions to the \emph{same} competitor in
\eqref{tow:class}. This permits localization with one
test and a subsequent estimate with the other.

\paragraph{Starting with a prescribed subspace.}
Let $E_i\subset L^2(\Omega_i)$ be finite dimensional and let
$\mathcal G_i$ be generated by $C_{i,a}E_j$ for $a=1,2$.
Suppose the elements of $E_i$ are $\mathcal G_i$-measurable.
Write $F_E$ for $F_K$ with projections onto $E_i$ and conditioning
on $\mathcal G_i$. Then
\begin{equation}\label{tow:subspace}
 \mathcal F_r\le F_E .
\end{equation}
Indeed $C_{i,a}^*E_i\subset E_j$ by independence of $C_{i,a}E_j^\perp$
from $\mathcal G_i$. Append the original basis in order, orthogonalizing
against the current spaces. Each new axis is measurable with respect
to the current fields, as the earlier basis vectors have already been
included. Each new Gaussian pair is independent of its old fields.
This is all that \eqref{tow:mi}--\eqref{tow:rot} require. If a residual
is zero, skip that axis, using $a_i=0$, $\alpha_i=\beta_i=0$ in
the update and an unused independent dummy pair on the opposite
side. The corresponding projections on zero are omitted. The union
is dense, so the limiting assertion follows as before. In particular
one can start with either of the following spaces, or their sum.
\begin{itemize}
\item For the law~\eqref{eq:latent}, let $u$ be the smooth positive
conditional mean of $x$ given the standard normal $z$,
with
$\mathbb E u^2=1$ and $\mathbb E(u')^2<1$. On the same spaces we can
take $U_i=u(\xi_i)$, $\xi_i=C_{i,1}U_j$. This follows by the scalar
version of the smoothing construction in Proposition~\ref{pr:towcomp},
where the residual variance contracts by $\mathbb E(u')^2$.
Then $E_i=\operatorname{span}(U_i)$ and
$T_{ij}U_j=\xi_i+r(\mathbb E u')U_i$ by Gaussian integration by parts.
\item For Proposition~\ref{pr:towcomp} take
$E_i=\operatorname{span}(m_i^*,\psi_i^*)$, measurable already with
respect to $\xi_i=(c_i,h_i)$.
\end{itemize}
In both cases $\xi_i$ consists of observed linear Gaussian combinations
from $\mathcal G_i$. We give the comparison after forgetting the
other Gaussian coordinates, for $|r|<1$.

\paragraph{The cost of forgetting fields.}
Use arbitrary positive scales $d_i$, put $X_i=d_i x_i$,
$Y_i^{\rm raw}=d_j y_i$ and store the strategy second moment
$k_i=d_i^2(1+\|m_i\|^2)$.
Throughout this comparison only, allow each strategy a formal
orthogonal component of length $(k_i-\mathbb E X_i^2)^{1/2}$ to
account for a deficit. All actual field and ray functions are
orthogonal to this component. Extend the field operators by zero on
this component and on the orthogonal complement of field functions
in the space carrying both fields and rays. Thus a field operator
applied to a raw ray variable first takes its conditional mean. Write $P_i$ for projection onto $E_i$,
$Q_i^0=P_i X_i$, $s_i^2=k_i-\|Q_i^0\|^2$, $H_i=(X_i-Q_i^0)/s_i$,
and use $W_i,z_i^E$ defined as for $F_K$ with these projections,
lengths and raw variables. The value $F_E$ is unchanged by the
scales, since the changes in the sum of raw entropies and the sum
of log lengths agree.

Decompose the Gaussian images for $u\in E_j$ as
\[
 C_{i,a}u=\bar C_{i,a}u+Z_i^\top R_{i,a}u,\qquad
 \bar C_{i,a}u=\mathbb E[C_{i,a}u\mid\xi_i].
\]
Here $Z_i$ is a vector of independent standard normals independent
of $\xi_i$, chosen to span the residual Gaussian space, and $R_{i,a}$
is a deterministic coefficient map. Extend $\bar C_{i,a}$ by zero on
$E_j^\perp$. Set
\[
 L_{ij}=\bar C_{i,1}+\bar C_{j,2}^*,\quad
 B_i=Y_i^{\rm raw}-L_{ij}X_j,\quad
 t_i'=R_{i,1}Q_j^0,\quad \tau_i^2=s_j^2+\|t_i'\|^2 .
\]
The conditional-mean identities imply
\begin{equation}\label{tow:split}
 P_i B_i=s_j R_{j,2}^*\,\mathbb E[Z_j H_j],\qquad
 B_i^\perp=(I-P_i)B_i=s_j W_i+Z_i^\top t_i' .
\end{equation}
Indeed $C_{j,2}^*Q_j^0=\bar C_{j,2}^*Q_j^0$ since $E_j$ is
measurable in $\xi_j$, and $C_{i,1}E_j^\perp$ is orthogonal to $E_i$.
In products with a field the orthogonal deficit never contributes.

Denote by $\widehat Z_i$ the posterior mean given the observed
$\xi_i$ and the ray variable. The conditional mutual information
$I_i$ between the ray and $Z_i$ given $\xi_i$ satisfies
\begin{equation}\label{tow:post}
 2 I_i\ge\log(\tau_i^2/s_j^2)-\mathbb E W_i^2+
 \|\widehat Z_i\|_2^2+\|\widehat W_i\|_2^2,\qquad
 \widehat W_i=(B_i^\perp-\widehat Z_i^\top t_i')/s_j .
\end{equation}
To see this, use in the posterior relative entropy the reference
Gaussian tilted from the prior by
$\exp(-(B_i^\perp-Z_i^\top t_i')^2/(2s_j^2))$. Its normalizer is
$(s_j/\tau_i)\exp(-(B_i^\perp)^2/(2\tau_i^2))$.
The remaining relative entropy bounds half the squared distance of
means in the precision metric of the tilted Gaussian. Completing
the square gives \eqref{tow:post}. In particular
$\langle H_i,\widehat W_i\rangle=z_i^E$ and $\widehat W_i\perp E_i$.
Writing $\bar h_i$ for raw entropy given just $\xi_i$, this gives
\begin{align}
 F_E\le{}&P(\log P-1)+\sum_i[\bar h_i-\tfrac12\log(2\pi\tau_i^2)]
  -\mathcal D/2,\notag\\
 \mathcal D={}&\sum_i(\|\widehat Z_i\|_2^2+\|\widehat W_i\|_2^2)
             -2\mathcal A_r(z^E).\label{tow:partial}
\end{align}

\paragraph{One forward image.}
Choose raw unit normalization $k_i=1$ and $E_i=\operatorname{span}(U_i)$.
Write $G_i=T_{ij}U_j$,
$c_i'=\langle U_i,X_i\rangle$,
$W_i^{\rm old}=(Y_i^{\rm raw}-c_j' G_i)/s_j$,
$a_i'=\langle U_i,W_i^{\rm old}\rangle$ and
$b_i'=\langle \xi_i,H_i\rangle$.
Here $t_i'=0$, $\tau_i=s_j$ and
$\widehat W_i=W_i^{\rm old}-a_i'U_i$.
Equation~\eqref{tow:split} gives
$a_i'-r b_j'=\sqrt{1-r^2}\,\mathbb E[\widehat Z_j H_j]$
using a scalar standard residual in the second image.
Thus $\|\widehat Z_j\|_2^2\ge(a_i'-r b_j')^2/(1-r^2)$.
Substitution into \eqref{tow:partial} is precisely the upper
objective~\eqref{eq:oneupper} of Proposition~\ref{prop:oneupper}, evaluated at the law
conditioned only on $\xi_i$, with the second moment convention above.
At nonnegative $\mathcal F_r$ the raw score and $W_i^{\rm old}$
second moments are uniformly bounded by the entropy estimate for
$F_0,F_E$ and $|a_i'|\le |r|+\sqrt{1-r^2}$. Thus the mark in that
test can be chosen sufficiently large.

\paragraph{One forward and one transpose image.}
Take $E_i=\operatorname{span}(m_i^*,\psi_i^*)$ and assume
$b_1,b_2,\nu>0$. Put $d_j=\nu/b_i$ to fix the raw ties at $\nu$.
Now $L_{ij}$ is exactly the regression in Section~\ref{sec:upperdual}.
Indeed Gaussian regression of the two image families onto $(c_i,h_i)$
gives the four dyads displayed there. Similarly $\tau_i^2=D_j'$ of
Proposition~\ref{dual:prop}, since the variance of $C_{i,1}Q_j^0$ unexplained by
$(c_i,h_i)$ adds to $s_j^2$ and $C_{i,1}m_j^*=c_i$.
With $d_j^{\rm old}=X_j-m_j^*$ the conditional score residual in that
test equals $B_i$, since $L_{ij}m_j^*=g_i^*$. The required transpose
compatibility holds by $T_{ij}^*\psi_i^*=l_j^*$.

We verify that $\mathcal D\ge\langle B,C^\dagger B\rangle$ for
the residual covariance $C$ in that test. Work in the finite spans
of all functions used below, including the orthogonal deficit.
The precision cost is the minimum paired Gaussian quadratic norm
$\mathcal N_r$ of matrix shifts giving the prescribed score residuals
and zero on the conditioned images. This is least squares after
whitening, or the Schur complement formula. We exhibit shifts.
\begin{itemize}
\item Take zero on $E_i$-by-$E_j$. On the mixed blocks prescribe
the images of $u\in E_j$ by the forward and reverse-transpose shifts
as $\widehat Z_i^\top R_{i,1}u$ and $\widehat Z_i^\top R_{i,2}u$.
They are orthogonal to $E_i$ since $\mathbb E[\widehat Z_i\mid\xi_i]=0$.
They vanish on the respective conditioned input directions.
Their total paired cost on this block is $\|\widehat Z_i\|_2^2$.
Indeed $R$ is the residual Gaussian factor after conditioning the two
isometric image families on the observed combinations. In a square
root of the original paired covariance the columns for these residual
innovations are orthonormal before applying the square root.
\item On the complementary blocks prescribe the image of $H_j$ to be
$\widehat W_i$. Their minimum paired cost is
$\sum_i\|\widehat W_i\|^2-2\mathcal A_r(z^E)$.
In bases starting with $H_i$ the crossing costs the paired quadratic
form and the other single entries cost their squares, by minimizing
over their unobserved partners.
\end{itemize}
By \eqref{tow:split} and $\mathbb E[H_j\widehat Z_j]=\mathbb E[H_j Z_j]$
the combined shifts send $X_j$ to $B_i$, as required. This proves
the precision bound. Hence the right side of \eqref{tow:partial}
is at most the unoptimized conditional entropy expression in the
proof of Proposition~\ref{dual:prop}. Substituting its scalar density and applying the
moment tilt inequality there gives, in that proposition's moment
notation,
\begin{equation}\label{tow:old}
 \mathcal F_r\le F_E\le
 \mathcal S+\mathcal E(z_1,z_2)-H(z_1)-H(z_2).
\end{equation}
The strict residual-length condition holds since $s_i>0$.

For either comparison any missing active second moment can be
realized in the limit by replacing the active coordinate, with
probability $\delta$ conditional on activity, by an independent
uniform variable on $[0,L_\delta]$. Choose $L_\delta=O(\delta^{-1/2})$
to supply the specified moment. This preserves activity and all scores,
changes linear field pairings by $o(1)$ and loses at most $o(1)$ entropy
by concavity. For \eqref{tow:old} use this only in the site entropy
inequality with a fixed tilt and then pass to the limit before taking
the supremum over tilts. Compatibility and the matrix cost are imposed
directly on the limiting moments. Thus no compatibility of the
approximating laws is needed.

\section{Curvature of the projected first moment near zero sum}
\label{r3:edge}

The conditional first moment has three directions of vanishing
curvature in each symmetry class at the singular limit. We compute
their first variations. In the symmetric class the regular part of the
test alone gives zero to first order in all three directions. Keeping
the score constraint and both negative squares resolves this degeneracy.

\begin{theorem}\label{r3:edge-curv}
Let $t=\epsilon=1+r$ and take the stationary solution of
Corollary~\ref{cor:peak}, equivalently Theorem~\ref{thm:scalar-edge}.
There are $b>0$ and $t_0>0$ such that for $0<t<t_0$ the conditional
covariance $R$ of Section~\ref{sec:upperdual} is positive definite and
\[
 Q_e(z)\le (1-bt)z^\top R^{-1}z
 \qquad(e=\pm1)
\]
on both compatible subspaces of that section. Thus for each such
fixed $t$ the upper objective in \eqref{dual:test} has a strict quadratic
maximum at the central moments in a neighborhood of those moments.
\end{theorem}

The proof is analytic. The independent symbolic check in
\texttt{edge\_check.py} verifies the finite algebra. No numerical
continuation or assumptions on passage to ordinary games enter here.
The neighborhood may depend on $t$.

\subsection{Coordinates and elimination of the squares}
Write $s=\sqrt q$, $T=\sqrt\mu$, $\theta=r\chi$, $a_*=-\theta$ and
$h_0=1-\lambda-\chi^2$. Use the Gaussian fields $(c,h)$ with variances
$s^2,T^2$ and covariance $r\eta$. The symbol $\eta$ here denotes the
scalar cross moment. On $x>0,y=\nu,J=1$ and $x=0,y<\nu,J=0$, take the
law $\pi$ proportional to
$p^{J/2}e^{hx-\lambda x^2/2}\varphi(y-c-\theta x)$ relative to length.
Put
\[
 m=\mathbb E_\pi x,\quad \psi=\mathbb E_\pi(y-c-\theta x),\quad
 d=x-m,\quad a=y-c-\theta x-\psi.
\]
The normal density and distribution function are $\varphi,\Phi$.
Use fields $Z=c/s$, $H=h/T$, $M=m/s$, $V=\psi/T$ and scale the
12 statistics by writing them in the order
\[
 (Zd,Hd,Md,Vd,Za,Ha,Ma,Va,d^2,da,a^2,J).
\]
In this section and the next, $w$ denotes a vector of moment
displacements. The scalar activity tilt is fixed at $w_s$. In the
scaled coordinates the displacement is
\[
 w=(A_1,A_2,B_1,B_2,F_1,F_2,N_1,N_2,\alpha,\beta,\gamma,j)^\top.
\]
Let $R_t$ be the average of the conditional covariance matrices of
these statistics. Thus $w^\top R_t^{-1}w=z^\top R^{-1}z$.

For each $t$ sufficiently small and positive, the functions
$1,c,h,m,\psi$ are linearly independent. Indeed, as $c\to-\infty$
with $h$ fixed, $m,\psi\to0$ by the ray integrals. Continuity and
full field support therefore eliminate the first three coefficients
of any relation. The last two vanish by $q\mu>\eta^2$.
A linear combination of the statistics with zero conditional variance
would have the form
\[
 u d+v a+\alpha d^2+\beta da+\gamma a^2+jJ
\]
constant on both rays, with $u,v$ linear in the four scaled fields.
Comparing the quadratic and linear coefficients on the inactive and
active rays gives successively $\gamma=0$, $v=\beta m$,
$\alpha=-a_*\beta$ and $u+\beta(\nu-c-\psi)=0$.
Since $\nu>0$, independence gives $\beta=u=v=0$, and the constants
on the two rays force $j=0$. This proves $R_t>0$.

Write $U=(B_1,rB_2)^\top$, $A=(A_1,A_2)^\top$, $F=(F_1,F_2)^\top$,
and $D=\operatorname{Cov}(Z,H)_{\rm mat}^{-1}$ for the inverse
of their two-by-two covariance matrix. Define a regular symmetric
matrix $Q_t$ by its form
\begin{align*}
 w^\top Q_t w={}&\frac{j^2}{2p}+(\lambda-1/2)\alpha^2+e\alpha\gamma
 +{\bf1}_{e=-1}\frac{-r}{1-r}(\beta+\chi\alpha)^2\\
 &+A^\top DA+2eU^\top D(F-\chi A)-h_0 U^\top DU .
\end{align*}
Define rows of $K_t$ by
\begin{align*}
 k_1 w&=A_1+(\theta-e\chi)B_1+r^2(T/s)B_2-erN_1,\\
 k_2 w&=e(A_2-\lambda s B_1/T)+(e-1)\theta B_2-N_2,\\
 k_3 w&=\beta-\chi\alpha\qquad(e=1\text{ only}).
\end{align*}
Take $D_t=\operatorname{diag}(1-r^2,t,-(1+r)/r)$, dropping the last
entry when $e=-1$. On compatible displacements $k_2w=0$, so the
formula~\eqref{dual:quad} for $Q_e$ gives exactly
\[
 Q_e(z)=w^\top Q_t w-(K_t w)^\top D_t^{-1} K_t w.
\]
We may disregard $j=0$ in the odd class. Inserting the extra square
for $k_2$ permits an unconstrained test. It suffices to bound the
largest eigenvalue of $C_t Q_t$ by $1-bt$, where
\begin{align*}
 C_t&=(R_t^{-1}+K_t^\top D_t^{-1}K_t)^{-1}\\
 &=R_t-R_t K_t^\top(K_t R_t K_t^\top+D_t)^{-1}K_t R_t .
\end{align*}
Indeed $C_t Q_t$ is similar to the symmetric matrix
$C_t^{1/2} Q_t C_t^{1/2}$, and subtracting the extra squares after
the bound only improves the claimed inequality.

\subsection{First variation at a singular covariance}
Use independent standard normals $Z,X$ to generate the fields and a
third such normal $G$ for within-site fluctuations. Put
\[
 c_0=1/\sqrt2,\quad u_0=4/(3\sqrt2\,\pi),\quad
 \varrho=\sqrt{\pi/2},\quad e_0=\pi\sqrt3/2 .
\]
The scalar asymptotics give
$H=X+e_0tZ+O(t^2)(|X|+|Z|)$, $\lambda s/T=\sqrt2 e_0t+O(t^2)$,
$T/s=O(t^2)$, $\chi=c_0+O(t^2)$ and $\nu/s=\varrho t+O(t^2)$.
Compute $R_t=R_0+t(R_b+R_\ell)+o(t)$ by separating the Gaussian
integral as in the proof of Theorem~\ref{thm:scalar-edge}. We detail the
two contributions here.

\paragraph{Bulk.}
Take $I={\bf1}_{Z>\nu/s}$ and $L=(\lambda+a_*^2)^{1/2}$.
For the comparison law use $J=I$ and
\[
 M=I\frac{h-a_*(\nu-c)}{s L^2},\quad
 V=I\frac{\lambda(\nu-c)+a_*h}{T L^2},\quad
 d=I G/L,\quad a=(1-I+I a_*/L)G .
\]
Then to first order
\[
 M=\sqrt2 I[Z+t(Z-\varrho)],\quad
 V=\sqrt2 I[X+t(X-e_0 Z)],\quad d=\sqrt2 I(1+t)G,\quad a=G .
\]
The omitted terms are $O(t^2)$ times polynomial envelopes. The
constant and linear coefficients of the averaged conditional covariance
are $R_0$ and $R_b$. Moving the cut contributes $-1/2$ times the
active minus inactive covariance at $Z=0$, averaged over $X$.

\paragraph{Layer.}
Set $B=\nu-c$, $q_B=\Phi(-B)$, $g_B=\varphi(B)$,
$U_B=g_B-Bq_B$, $Y=(G-B)_+-U_B$. At fixed $B,X$ use
\[
 Z=M=0,\qquad H=X,\qquad V=\sqrt2 Xq_B+2g_B/\sqrt3,
 \quad d=\sqrt2 Y,\quad a=G,\quad J={\bf1}_{G>B}.
\]
Indeed the two limiting ray integrals join into a single normal law
under $y-c+a_* x=G$. The displayed $V$ follows by dividing the
first-order formula for $\psi$ in Appendix~\ref{sec:scalar-edge} by $T$.
For $R_\ell$ subtract the bulk covariance at $t=Z=0$ with
$I={\bf1}_{B<0}$ from the layer covariance, then average over $X$ and
integrate in $B$ with weight $\varphi(0)/u_0=3\sqrt\pi/4$.
Throughout, covariance is taken over $G$ before averaging.

For validity of this expansion one needs only dominated convergence
for the layer difference. Conditional moments up to order four are
polynomials in the field parameters, the active probability and the
inverse ray normalizer $1/K_*$ of Appendix~\ref{sec:scalar-edge}, with denominators
powers of $L$. This follows by integrating by parts on each ray, using
$x(\nu-y)=0$. The only further small denominator is in $V$.
It cancels in the identity
\[
 V=\mathbb E_\pi J\,\frac{\lambda B+a_*h}{T L^2}
     +\frac{a_*\sqrt p/L^2-1}{T K_*}.
\]
Both coefficients are polynomially bounded in $B,X$ since
$a_*\sqrt p/L^2-1=O(t)$. For $|X|\le |B|$ and large $|B|$, the two
arguments $B,(h-a_*B)/L$ have opposite signs and the second has
modulus at least $|B|/2$. Factoring out the dominant Gaussian
exponential gives exponentially small errors in $B^2$ times
polynomials on replacing $\mathbb E_\pi J$ by $I$ and $1/K_*$ by
zero. These substitutions give precisely the bulk moments. For
$|X|>|B|$ the polynomial bounds suffice against $\varphi(X)$.
This justifies the expansion also for products of conditional moments.

\paragraph{Neutral space.}
At zero $K_0R_0=0$, directly from the bulk law.
To see the spectral structure, the random vector of centered statistics
in the bulk at zero is a linear combination of the following six
orthonormal variables, ordered in three pairs,
\[
 (\sqrt2 I ZG,\sqrt2(1-I)ZG),\quad
 (\sqrt2 I XG,\sqrt2(1-I)XG),\quad
 (I(G^2-1),(1-I)(G^2-1)).
\]
If $B_0$ is the matrix of their coefficients then $R_0=B_0B_0^\top$.
Direct substitution gives $B_0^\top Q_0 B_0$ with blocks
$eJ_2,-eJ_2,eJ_2$, where $J_2$ interchanges the two coordinates.
The eigenvalue $1$ of $R_0Q_0$ is therefore semisimple of multiplicity
three. Orthonormal sums in the three positive eigendirections give
right eigenvectors, the columns of $P_0$ defined by
\[
 P_0^\top=
\setcounter{MaxMatrixCols}{12}%
 \begin{pmatrix}
 c_0&0&1&0&(1+e)/2&0&c_0&0&0&0&0&0\\
 0&c_0&0&1&0&(1-e)/2&0&c_0&0&0&0&0\\
 0&0&0&0&0&0&0&0&\sqrt2&1&(1+e)c_0&0
 \end{pmatrix}.
\]
Set $L_0=Q_0P_0$. Then $L_0^\top$ is a left eigenbasis and
$L_0^\top P_0=I_3$.

With $R'=R_b+R_\ell$ write
\[
 W=K_0 R' K_0^\top +D'_0,\quad
 J_* = K'_0 P_0+K_0 R'L_0,\quad
 E_* = P_0^\top Q'_0 P_0+L_0^\top R'L_0 .
\]
Here $W>0$ because the derivative of $K_tR_t K_t^\top$ at zero
is positive semidefinite and $D'_0$ is positive definite.
The inverse in the correction to $C_t$ equals $t^{-1}(W^{-1}+o(1))$,
while $K_t R_t=O(t)$. Thus $C_t\to R_0$ and the first-order
matrix on the eigenvalue-one subspace of $C_t Q_t$ is
\begin{equation}\label{r3:edge-shift}
 E_*-J_*^\top W^{-1}J_* .
\end{equation}
Indeed, sandwich the derivative of $C_t Q_t$ between $L_0^\top$
and $P_0$. In the splitting by this eigenspace and the invariant
complement, the off-diagonal blocks are $O(t)$ and the complementary
resolvent near one stays bounded. Their Schur correction is $O(t^2)$.

\subsection{Evaluation and signs}
For $e=1,-1$ respectively the needed entries are
\[
 \begin{array}{c|cc}
  & + & - \\ \hline
 P_0^\top Q'_0P_0 &0&\operatorname{diag}(0,0,-1)\\
 L_0^\top R_b L_0&\operatorname{diag}(0,2,0)&\operatorname{diag}(2,0,2)\\
 L_0^\top R_\ell L_0&\operatorname{diag}(0,-2,0)&\operatorname{diag}(0,0,-5/2)
 \end{array}
\]
and
\[
 J_{*,+}=\begin{pmatrix}-c_0&0&0\\0&c_0&*\\0&0&1/2\end{pmatrix},
 \qquad
 J_{*,-}=\begin{pmatrix}3c_0&0&0\\0&-3c_0&*\end{pmatrix}.
\]
Asterisks need no evaluation. The first row of $W$ is $(2,0,\ldots)$
in both cases, since $k_1$ vanishes pointwise on centered statistics
in the zeroth-order bulk and layer.

Here are calculation details. The columns of $L_0$ applied to the
statistics, modulo conditional constants, are
\[
 \begin{array}{c|ccc}
 +& Za&H(\sqrt2 d-a)&a^2/\sqrt2\\
 -& Z(\sqrt2 d-a)&Ha&da-a^2/\sqrt2 .
 \end{array}
\]
For the regular form differentiate with
$D'_\mathrm{field}=-e_0J_2$, the derivative of $D$ at zero, and
$r'=1$. Substitution of $P_0$ gives the first row of the table.
In the active bulk $\sqrt2 d-a=(1+2t)G+O(t^2)G$, and in the
inactive bulk this expression is $-G$. These identities give the
second row, since $\mathbb E Z^2 I=\mathbb E X^2 I=1/2$ at zero,
and the terms linear in $e_0$ cancel between half-lines.
For $J_*$ the first-order bulk $k_1$ statistic is
$\sqrt2 t(\varrho-2e Z)IG$.
The second row vanishes exactly in the bulk by
$T V=I(h-\lambda sM)/a_*$ and $I a=a_* d$.
The third row in the even class is $-c_0t d^2$ to first order.
Thus the bulk entries, including $K'_0P_0$, on the corresponding
diagonal are $(1-2e)c_0,0,-1$ with the last entry only for $e=1$.

For the layer write $q=q_B$, $g=g_B$, $U=U_B$, $U'=U_{-B}=U+B$
locally. Gaussian integration by parts gives
\begin{align*}
 \mathbb E YG&=q,& \mathbb E Y^2&=q-UU',&
 \mathbb E YG^3&=3q+Bg,\\
 \operatorname{Cov}(Y^2,G^2)&=2(q-Ug),&
 \operatorname{Cov}(YG,G^2)&=2q+Bg .
\end{align*}
For the fourth identity the derivative of the truncated linear
function jumps by one at $B$, so the second derivative of its
centered square has a point mass $-2U$ there.
After averaging over $X$, the only nonzero layer variance changes
in the two classes are respectively
\[
 -4UU',\qquad
 2\big[q(1-q)-UU'-g(U+U')\big].
\]
The $k_2$ covariances with the second column of $L_0$ are respectively
$2\sqrt2[q(1-q)-UU']$ and $-2\sqrt2 q(1-q)$.
The even $k_3$ covariance with the third column is $g(U+U')$
and its covariance with the second vanishes by centering $X$.
The integrals of $q(1-q),UU',g(U+U')$ over $B$ are respectively
$1/\sqrt\pi,2/(3\sqrt\pi),2/\sqrt\pi$. The first two follow
by integrating the interval between two independent normal draws as
in Appendix~\ref{sec:scalar-edge}. The third follows by taking their expected
absolute difference. Multiplication by $3\sqrt\pi/4$ proves the table.

For $e=1$, $E_*=0$ and $J_*$ is invertible, hence
\eqref{r3:edge-shift} is negative definite. For $e=-1$,
$E_*=\operatorname{diag}(2,0,-3/2)$ and the first row of $J_*$
subtracts $9/4$ in direction one. The second row contributes a
negative square nonzero in direction two. This gives negative
definiteness in both classes. The other eigenvalues stay bounded
away from one, proving Theorem~\ref{r3:edge-curv}.
\hfill$\square$

\section{A neighborhood of fixed size in the scaled coordinates}
\label{r3:uniform}

The shrinking eigenvalue gap in Theorem~\ref{r3:edge-curv} does not
force a shrinking neighborhood in the scaled moments. We retain the
notation of that theorem and now use $w=(w_1,w_2)$ for the full
pair of displacements. Write $\mathcal E_t(w)$ for the energy in
\eqref{dual:energy}, and $\mathcal H_t(w)$ for the sum of its two entropy
costs, both in these coordinates.

\begin{theorem}\label{r3:uniform-theorem}
There are constants $b_1,\delta,t_1>0$ such that for $0<t<t_1$
on the same branch, every compatible displacement with $|w|\le\delta$
satisfies
\[
 \mathcal E_t(w)-\mathcal H_t(w)\le -b_1 t |w|^2 .
\]
\end{theorem}

Here $|\cdot|$ is the Euclidean norm. The theorem covers both signs
of a displacement and arbitrary asymmetry of the two sides. It requires
the positive fixed tie used in \eqref{dual:test}. Its uniformity refers to the
limiting objective, with dimension sent to infinity first.

\subsection{Regular coordinates for the entropy}

Let $\mathcal R_t=R_t\oplus R_t$. Use the fixed orthogonal splitting
into $\mathcal B=\operatorname{range}(\mathcal R_0)$ and its complement
$\mathcal W$, and write $w=(x,v)$ in this splitting. Both spaces have
dimension twelve. The letter $x$ here denotes a vector of moment
coordinates. In the cumulant function $\Phi_t(u,h)$ dual to
$\mathcal H_t$, the variables $u,h$ pair with $x,v$ respectively.
More precisely it is the sum of the two field averages of the log
conditional moment generating functions for statistics centered at
their overall means. It has the following properties in a fixed
neighborhood of $(t,u,h)=0$.
\begin{equation}\label{r3:uniform-phi}
 \Phi_t\text{ is smooth up to }t=0,\qquad
 \Phi_0(u,h)=\Phi_0(u,0),\qquad
 \Phi_{0,uu}(0,0)>0 .
\end{equation}
In particular $\Phi_{t,h}/t$ extends smoothly to zero, and
$\Phi_{t,hh}=O(t)$ uniformly there.

We justify smoothness for nonzero tilts because a bound only on
ordinary moments would be insufficient. In the bulk comparison of
Section~\ref{r3:edge}, the tilted logarithm for either value of $I$
is a Gaussian log integral with positive precision uniformly near
the origin. Its expectation over the moving half-lines is smooth.
For the correction at fixed $B,X$, all field factors are smooth,
using the displayed formula there for $V$. On either ray the added
exponent is quadratic in the free variable with quadratic coefficient
$O(\|(u,h)\|)$, linear coefficient bounded by
$C\|(u,h)\|(1+|B|+|X|)$ and constant bounded by
$C\|(u,h)\|(1+B^2+X^2)$. These bounds use $Z=(\nu-B)/s$.
All fixed-order parameter derivatives have polynomial bounds on
the coefficients. On $|X|>|B|$ the logarithm and each fixed-order
derivative have polynomial bounds by the positive precisions and
truncated normal moments. For instance the logarithm is bounded
above by the full Gaussian integrals after completing squares and
below by restricting a ray to a unit interval, with the same bounds
for the untilted normalizer. Derivatives use normalized moments.

On $|X|\le |B|$ for large $|B|$, the dominant untruncated Gaussian
has its mean a distance at least $c|B|$ inside the corresponding ray.
Before tilting, the missing tail and the opposite ray, relative to
this full integral, have Gaussian decay in $B^2$. This decay persists
for small fixed tilts. In fact, in the normal coordinate about either
untruncated mean the absolute tilt is bounded by
$C\|(u,h)\|(1+B^2+G^2)$. In the opposite ray the untruncated mean
lies outside the ray and the ratio of the full integrals is
$\exp(O(t)B^2+O(1))$, since the two arguments are $B$ and
$-B+O(t)(1+|B|)$. Integrating the tail with this extra exponent
and using $|G|\le1$ for a lower bound on the dominant integral
preserves exponential decay. Replacing $m,\psi$ by their bulk
expressions also costs a Gaussian tail times a polynomial. The
same estimates apply after differentiating to any fixed order, by
differentiating the ray integrals in their original coordinates.
The correction thus has the differentiable integral representation
with prefactor $1/s$ used in Section~\ref{r3:edge}. This proves
smoothness, including smoothness of $\mathcal R_t$. At $t=0$ any
tilt in $\mathcal W$ is conditionally constant, with overall mean
zero. This proves the remaining assertions of
\eqref{r3:uniform-phi}.

Let $A_t w=0$ consist of the two compatibility rows $k_2$ in the
even and odd classes and the activity difference in the odd class.
The projection
\[
 \Pi_t=I-\mathcal R_t A_t^\top
             (A_t\mathcal R_t A_t^\top)^{-1} A_t
\]
extends smoothly to $t=0$ and fixes $\mathcal B$ there.
Indeed $A_0\mathcal R_0=0$, and
$t^{-1}A_t\mathcal R_t A_t^\top$ has positive definite limit.
To see the latter assertion, use the layer law of the previous section.
Only the layer contributes to first order, because all constraint
rows have zero conditional variance in both zeroth-order bulk laws.
The coefficient of $X$ in the two $k_2$ statistics there is respectively
$\sqrt2(Y-q_BG)$ and
$\sqrt2((2q_B-1)Y-q_BG)$. Both have strictly positive variance for
finite $B$ by considering $G<B$. In the odd class the remaining
activity statistic has positive variance and does not involve $X$.
The two classes are orthogonal by side symmetry. This proves the
claim. For $t>0$, $\Pi_t$ is an orthogonal projection for the
$\mathcal R_t^{-1}$ inner product. Extend the energy off the constraint
space by
$\widetilde{\mathcal E}_t(w)=\mathcal E_t(\Pi_t w)$.
Theorem~\ref{r3:edge-curv} gives
\begin{equation}\label{r3:uniform-hess}
 D^2(\widetilde{\mathcal E}_t-\mathcal H_t)(0)
 \preceq -bt\mathcal R_t^{-1}\preceq -b_2 t I
\end{equation}
for a fixed $b_2>0$, since $\mathcal R_t$ is bounded. Both the
extended energy and its first derivative vanish at zero.

\subsection{Resolution of the singular score covariance}

We show that on a fixed neighborhood
\begin{equation}\label{r3:uniform-F}
 \widetilde{\mathcal E}_t(x,v)
   =F_t(x,v)-\frac1{2t} k_t(x,v)^\top W_t(x,v)^{-1} k_t(x,v),
 \qquad k_0(x,0)=0,
\end{equation}
where all coefficients are smooth up to zero and $W_t$ is uniformly
positive definite. The following calculation is in the moments
after applying $\Pi_t$. Write $\langle\cdot,\cdot\rangle$ for the
site inner product, $\|\cdot\|$ for its norm, and
$\ell=\langle M,V\rangle=\eta/(sT)=O(t)$.
Use the unit directions
\[
 \widehat V=(V-\ell M)/\sqrt{1-\ell^2},\qquad
 \widehat M=(M-\ell V)/\sqrt{1-\ell^2}.
\]
Decompose the input
$d_i=b_i M_i+v_i^*\widehat V_i+\sqrt{\kappa_i}\,D_i$,
where $D_i$ is a unit vector perpendicular to $M_i,V_i$,
and $\kappa_i$ stays near one. All these directions and pairings
can be calculated smoothly in the Gram entries. The limiting field
Gram matrix is positive definite since the four fields tend to
$Z,X,\sqrt2 IZ,\sqrt2 IX$, with $I={\bf1}_{Z>0}$. At the center
$d,a$ are perpendicular to them and have limiting covariance
$\left(\begin{smallmatrix}1&1/\sqrt2\\1/\sqrt2&1\end{smallmatrix}\right)$.

Let $L_{ij}$ be the conditional mean matrix in Section~\ref{sec:upperdual}
and $s_i^*=a_i+\theta d_i-L_{ij}d_j$, where $j=3-i$.
Here $s_i^*\perp V_i$. The mean matrix depends smoothly on the scaled
fields, since with $(f,g)^\top=D(Z,H)^\top$ it is
\[
 L_{ij}= f_i\otimes M_j+V_i\otimes g_j
                  +r M_i\otimes f_j+r g_i\otimes V_j .
\]
Denote the conditional covariance of the two centered matrix outputs
on $d_j$ by $C$. The raw cost identity in the proof of
Proposition~\ref{dual:prop} gives
\begin{align}
 \mathcal E_t={}&P\log(P/p)-P+p
   +\tfrac12\sum_i[-\log D_i'+\gamma_i+\lambda\alpha_i]
    -\tfrac12\big[\langle s^*,C^\dagger s^*\rangle
                       -\langle s^*,C^\dagger s^*\rangle_{w=0}\big].
 \label{r3:uniform-raw}
\end{align}
Indeed the linear terms in the expectation of $-\log\pi$ cancel
on summing the compatibility equations. Here $P=p+j_i$ is the
common activity and $D_i'$ denotes the bulk variance given below.

For clarity we compute the singular part of the last cost. After
conditioning, the free matrix from side $j$ to $i$ maps
$M_j^\perp$ into $V_i^\perp$. Use $\widehat V_j,D_j$ extended by
common orthogonal directions as input frame and $\widehat M_i,D_i$
extended by the same remaining directions on side $i$ as output
frame. The pairing between input and output frames on each side
is diagonal with entries $-\ell,1,1,\ldots$. The Gaussian precision
restricted to a free cell and its reversed partner, in the covariance
normalization of Section~\ref{sec:upperdual}, is
\[
 \frac1{1-r^2}
 \begin{pmatrix}1&-r a b\\-r a b&1\end{pmatrix},
\]
where $a,b$ are the two corresponding frame pairings. This follows
by restricting the two Frobenius norm squares and the transpose
cross term to the free linear space. Distinct pairs are independent.
If $a=b=1$ the covariance has diagonal one and off-diagonal $r$.
For all other pairs it is $t$ times a smooth positive definite matrix
at zero. In particular the output on every remaining direction
perpendicular to $M_i,V_i,D_i$ is independent of the four special
outputs and has variance
\[
 D_j'=\kappa_j+\frac{1-r^2}{1-r^2\ell^2}(v_j^*)^2.
\]
Its reversed cells multiply zero input coordinates. This expression
also equals $D'_j$ in Section~\ref{sec:upperdual} by expanding the
squared projection.

For the four special outputs use components along $\widehat M_i$
and components along $D_i$ divided by $\sqrt{\kappa_j}$.
Only the cell pair between $D_1,D_2$ has order-one covariance.
Split the two divided components into orthonormal difference and sum.
The difference has variance $2+O(t)$ and all its covariances with the
other three coordinates are $O(t)$. Their Schur complement is $t W_t$,
with $W_t$ smooth and uniformly positive definite. Indeed the sum
receives variance $t$ from the pair between $D_1,D_2$, and at the
center the $\widehat M_i$ outputs each receive variance
$(1-r^2)/(1-r^2\ell^2)$ from the input $D_j$. Positivity follows
by continuity. Taking $k_t$ to be the remaining three components of
$s^*$ after regression on the difference proves the desired square
representation. The subtracted central cost is smooth since at the
center the two divided components equal $\chi+\theta=t\chi$ and the
two $\widehat M_i$ components vanish.

It remains to justify $k_0(x,0)=0$. The projection fixes these
displacements. They have a representation using the limiting bulk law
with $d_i=\sqrt2 I G_i$, $a_i=G_i$ and a conditional Gaussian tilt in
each half-line. Indeed the six independent coefficients per side in
Section~\ref{r3:edge} span the two linear field coefficients and one
quadratic coefficient in $G_i$ on each half-line. The moment map is
locally onto $\mathcal B$ by \eqref{r3:uniform-phi}. Write
$b_i=\langle M_i,d_i\rangle$ and $c_i=\langle V_i,d_i\rangle$.
Direct substitution into the mean matrix gives
\[
 s_i^*=(1-I)(G_i-b_j Z+c_j X).
\]
All four special components therefore vanish, since the three
directions $M_i,V_i,D_i$ are supported on the active half-line.
This finishes the proof of \eqref{r3:uniform-F}.

\subsection{Eliminating the complementary moments}

We give the details of the optimization because near $t=0$ some
of the eigenvalues of the entropy covariance vanish faster than $t$.
For each $x$ near zero solve for $u,h,y,\xi$, with $v=ty$, by
\begin{align*}
 x&=\Phi_{t,u}(u,h),&
 y&=\Phi_{t,h}(u,h)/t,\\
 W_t\xi&=k_t/t,&
 h&=\partial_v\big(F_t-\xi^\top k_t+\tfrac t2\xi^\top W_t\xi\big).
\end{align*}
The last two equations use $(x,ty)$, holding $\xi$ fixed when taking
the derivative. All terms extend smoothly by
\eqref{r3:uniform-phi} and $k_0(x,0)=0$. At $x=0$ the solution
$u=h=y=0$, $\xi=W_t(0,0)^{-1}k_t(0,0)/t$ extends to zero, by the
vanishing first derivative of the extended energy. The Jacobian at
zero is nonsingular. In the homogeneous linearization first $du=0$,
then
\[
 dy=B\,dh,\qquad W_0\,d\xi=K\,dy,\qquad
 dh=-K^\top d\xi ,
\]
where $K=\partial_v k_0(0,0)$ and
$B=\lim_{t\downarrow0}\Phi_{t,hh}(0,0)/t\succeq0$.
Thus $(W_0+KBK^\top)d\xi=0$, proving the assertion.
The implicit function theorem supplies smooth solutions on a fixed
neighborhood including the boundary $t=0$. Put $v_*=ty$ and
\[
 f_t(x)=F_t(x,v_*)-\tfrac t2\xi^\top W_t(x,v_*)\xi
                   -u^\top x-h^\top v_*+\Phi_t(u,h).
\]
At $t>0$ this equals
$(\widetilde{\mathcal E}_t-\mathcal H_t)(x,v_*)$ by equality in the
Legendre inequality. In particular $f_t(0)=0$, $Df_t(0)=0$, and
$D^2 f_t(0)\preceq-b_2 t I$ by \eqref{r3:uniform-hess}.

This profile gives an upper bound at other $v$ with a strict loss.
Put $z=v-v_*$. Testing the entropy with $(u,h+h')$ for small $h'$
and using $\Phi_{t,hh}=O(t)$ gives
\[
 \mathcal H_t(x,v)\ge \mathcal H_t(x,v_*)+h^\top z
        +c\min\{|z|^2/t,|z|\}.
\]
Indeed optimize $h'^\top z-Ct|h'|^2$ on a fixed small ball.
For the energy, replacing its negative square by
$-\xi^\top k_t+t\xi^\top W_t\xi/2$ gives an upper bound with
equality at $v_*$. This smooth expression has derivative $h$ there
and uniformly bounded second derivatives. Decreasing the fixed
neighborhood and $t_1$ absorbs the resulting $C|z|^2$ error into
half the entropy loss. Thus
\begin{equation}\label{r3:uniform-profile}
 (\widetilde{\mathcal E}_t-\mathcal H_t)(x,v)
 \le f_t(x)-\tfrac c2\min\{|v-v_*|^2/t,|v-v_*|\}.
\end{equation}

\subsection{The limiting Gaussian inequality}

We need the sign of $f_0$ on a full neighborhood, beyond its
quadratic expansion. In the conditional Gaussian representation above,
on side $i$ write the active mean of $G_i$ as $b_i Z+c_i X$ and the
inactive mean as $b_i' Z+c_i' X$. The active variance is $\kappa_i$
by the definition of $D_i$ and $d_i=\sqrt2 I G_i$.
Write the inactive variance as $l_i$. At zero the entropy cost on
this side is
\[
 \tfrac12(\mathbb E G_i^2-1)-\tfrac14\log(\kappa_i l_i),
\]
by direct Gaussian integration. In \eqref{r3:uniform-raw} the
central cost at zero is one for the two sides combined. The
remaining cost on side $i$ is
$[l_i+(b_i'-b_j)^2+(c_i'+c_j)^2]/(2\kappa_j)$, from the expression
for $s_i^*$. In taking this limit the singular squares vanish since
$v_*=O(t)$ and $k_0(x,0)=0$. The activity displacement tends to
zero. Subtracting the entropy gives exactly
\[
 f_0(x)=\frac14\sum_i\left[
  \log(l_i/\kappa_j)+1-
  \frac{l_i+(b_i'-b_j)^2+(c_i'+c_j)^2}{\kappa_j}
 \right]\le0 .
\]
Equality requires $l_i=\kappa_j$, $b_i'=b_j$, $c_i'=-c_j$ for
each $i$. In particular the limiting inequality alone leaves six
parameters free.

Finally $f_t$ is smooth up to zero, so
\[
 f_t(x)=f_0(x)+\tfrac t2 x^\top
        \big(\partial_t D^2 f_0(0)+o(1)\big)x
 \quad\text{as }(t,x)\to(0,0).
\]
Here the derivative denotes the right derivative at zero of
$D^2 f_t(0)$. On the kernel of $D^2 f_0(0)$ it is bounded above by
$-b_2 I$. Along any sequence with $x\ne0$ take a convergent subsequence
of $x/|x|$. If the limit is outside this kernel, $f_0(x)$ has a
strict negative quadratic bound on the subsequence. Otherwise use
$f_0(x)\le0$ and the strict derivative bound. Both cases imply
$f_t(x)\le-(b_2/4)t|x|^2$ on a sufficiently small fixed neighborhood.
Since $|v_*|\le Ct|x|$, \eqref{r3:uniform-profile} proves
Theorem~\ref{r3:uniform-theorem}. \hfill$\square$

\section{Bringing a competing count into the local region}\label{sec:bridge}

The upper argument will use the two projections on the \emph{same} element of the variational class in Theorem~\ref{th:tower}. A one-way transfer of high-probability events for each projection separately would not give this comparison. We restrict the support and the two unit ties first. For a sufficiently large fixed $C$ put
\[
 {\cal D}_\epsilon=\{(P,t_1,t_2): |P-1/2|+|t_1|+|t_2|\le C\epsilon\}.
\]
Corollary~\ref{cor:criticalcut} shows that the discarded count is exponentially smaller than the stationary lower bound for each sufficiently small fixed $\epsilon$. Both tie signs are allowed in this first cut. Use the stationary point of Corollary~\ref{cor:peak} and denote its value by $S_s=\mathcal S_{w_s}$ and its support fraction by $p_s$. Its field scales are $s=\sqrt q$ and $T=\sqrt\mu$.

\begin{lemma}[Localization relative to the stationary mean]\label{lem:bridge}
Along any sequence $\epsilon\downarrow0$ of tower competitors with $(P,t_1,t_2)\in\mathcal D_\epsilon$ and $\mathcal F_r\ge S_s$, one has
\[
 P=p_1+O(\epsilon^2),\qquad t_i=a_1+o(\epsilon^2).
\]
In particular the ties are eventually positive. Normalize the strategies $X_i$ to fix their opposite tie at $\nu$ and use the stored second moments of Section~\ref{sec:towcoarse}. In the common Gaussian spaces, with
$M_i=m_i^*/s$ and $d_i=X_i-m_i^*$,
\[
 \|d_i\|^2=1+o(1),\qquad
 \langle M_i,d_i\rangle=o(1).
\]
\end{lemma}

\begin{proof}
Use the one-axis bound in Section~\ref{sec:towcoarse}, initially with raw unit vectors $X_i^0$. Denote its normalized one-field mean by $U_i$ and put $b_i'=\langle X_i^0,U_i\rangle$ and $l_i=\sqrt{1-(b_i')^2}$. (Here $b_i'$ denotes a cosine.) The bound is at least $S_s>l_\epsilon=-p_1\log\rho$ for small $\epsilon$, by \eqref{eq:score-map}. Thus the proofs of Theorem~\ref{thm:sharpminus} and
Corollary~\ref{cor:third} apply along the entire sequence.
In their notation $p=p_1$, $a_*=a_1$ and the small parameter is
$\epsilon$. Their trial support is our $P$, their unit ties are
our $t_i$ and their residual ratios are $l_i/b_i'$. In particular,
\[
 P=p_1+O(\epsilon^2),\quad
 l_i/b_i'\sim\sqrt\tau,\quad
 (t_i/b_j'-a)/ (l_j/b_j')=o(\epsilon),
 \quad a=a_1\sqrt{1+\tau},
 \quad\sqrt\tau\sim\frac{3\pi}{2\sqrt2}\epsilon.
\]
The support estimate is the conclusion for trials satisfying
\eqref{eq:sharpcomp} in the proof of Theorem~\ref{thm:sharpminus}. The scale
and tie estimates use \eqref{eq:thirdheat} and the improved bound
on $R_i$ in the proof of Corollary~\ref{cor:third}. The deficiency in an active second moment does not affect their use. At fixed $\epsilon$ complete it by the uniform replacement in Section~\ref{sec:towcoarse}, preserving unit norm, support probability and scores. The residual length is positive, so all scalar quantities and the objective lower bound are approximated to arbitrary tolerance. Choose it smaller than $\epsilon^5$ along the sequence. The second moment bounds on the old score and residual allow a fixed larger mark. In particular the inequalities with the rate cut of \eqref{eq:sharpcomp} are preserved. In their notation the tie is $\nu_i=c_j(a+R_it_j)$, with $c_j=b_j'=1-O(\epsilon^2)$, $R_i=o(\epsilon)$, $t_j=O(\epsilon)$ and $a=a_1\sqrt{1+\tau}=a_1+O(\epsilon^3)$. Hence $t_i=a_1+o(\epsilon^2)$. The constants are uniform over competitors, since otherwise a violating sequence could be selected.

Return to fixed ties by $X_i=(\nu/t_j)X_i^0$. By Theorem~\ref{thm:tilt-branch} and the value of $b$ in \eqref{eq:limitw},
$\nu/s=a_1+O(\epsilon^3)$ and $s\sqrt\tau\to1$. It follows that $\nu/t_j=s+o(1)$. Thus
\begin{equation}\label{eq:bridgeone}
 \|X_i-sU_i\|^2=(\nu l_i/t_j)^2+
       (\nu b_i'/t_j-s)^2=1+o(1),\qquad
 \langle U_i,X_i-sU_i\rangle=o(1).
\end{equation}
This argument also applies to the tower realization of the stationary law itself. Indeed Proposition~\ref{pr:towcomp} applies: at $w_s$ one has $\lambda>0$ and a positive definite field covariance. The map $\mathcal B$ there is the map of \eqref{eq:signedoptimal} with $\kappa=1$ and the symmetric $H=\partial^2_{(c,h)}\log K$. So \eqref{eq:signeddiag} gives $\operatorname{spr}(\mathcal B)\le\sigma_0=1-\epsilon/2+O(\epsilon^{3/2})<1$, by the proof of Theorem~\ref{thm:tilt-branch}. Thus the proposition applies, its value is $S_s$, and its triple belongs to $\mathcal D_\epsilon$ on choosing $C$ large. Its fixed-tie conditional mean given all Gaussian coordinates is $m_i^*$ and its conditional variance averages to one. Orthogonal decomposition of \eqref{eq:bridgeone} for that law gives
\[
 1+\|m_i^*-sU_i\|^2=1+o(1).
\]
The stationary functions and the one-axis means are fixed on the same spaces independently of the competing law. Therefore the two claims about $d_i$ follow from \eqref{eq:bridgeone} by the triangle and Cauchy--Schwarz inequalities. The formal orthogonal component of a competitor is orthogonal to both means.
\end{proof}

\section{Elimination of the second projection coefficient}
\label{r3:second-axis}

The key test at the transition between the two rays is the transpose
constraint. Equal support sizes eliminate an asymmetric term in this
constraint.

\begin{proposition}\label{r3:second-lemma}
Put $t=1+r$, $\rho=1-t$, and take the stationary reference law near
zero sum from Theorem~\ref{r3:edge-curv}. For tower competitors with
positive ties, fix both raw ties at $\nu$ as in \eqref{tow:old}.
Use $E_i=\operatorname{span}(M_i,V_i)$ with $M=m^*/s$, $V=\psi^*/T$,
$s=\sqrt q$, $T=\sqrt\mu$. Write $d_i=X_i-m_i^*$ for the raw
strategy displacement. Suppose along a sequence $t\downarrow0$ that
\[
 F_E\ge\mathcal S,\qquad P=p_1+O(t^2),\qquad
 \|d_i\|^2\to1,\qquad \langle M_i,d_i\rangle\to0 .
\]
The norms include the formal orthogonal deficit of
Section~\ref{sec:towcoarse}. Then both scaled displacements
$w_i$ of Section~\ref{r3:edge} tend to zero.
\end{proposition}

\begin{proof}
Let $\widehat V=(V-\ell M)/\sqrt{1-\ell^2}$,
$\ell=\eta/(sT)=O(t)$ as before. In this proof use $H_i,W_i$ for
the two residuals in the tower and $Y_i$ for the raw score. Explicitly,
with $P_i^E$ denoting orthogonal projection, write
\begin{align*}
 Q_i&=m_i^*+b_i M_i+a_i\widehat V_i,\qquad
 X_i=Q_i+s_i H_i,\qquad \|H_i\|=1,\quad H_i\perp E_i,\\
 Y_i&=T_{ij}Q_j+s_j(R_i+W_i),\qquad
 R_i=P_i^E T_{ij}\mathbb E[H_j\mid\Omega_j],\quad W_i\perp E_i.
\end{align*}
Here $s_i>0$ is the residual length, distinct from $s$,
and $b_i$ is a projection coefficient. Thus
\begin{equation}\label{r3:second-norm}
 b_i=o(1),\qquad s_i^2+a_i^2=1+o(1),\qquad \|R_i\|\le 2 .
\end{equation}
The formal part of $H_i$ is omitted in all random variables and
expectations. Write $\Delta_i=1-\mathbb E H_i^2\ge0$.
Use $\mathcal G_i$ generated by both images of the two axes.

\paragraph{The exact entropy identity.}
Write $z_i=\mathbb E H_i W_i$, $k=\sqrt{\rho p_1}$, and choose
\[
 A=-\frac{k(z_1-z_2)}{2(k^2+p_1)},\qquad
 C=\sqrt{1+A^2},\qquad K_1=k(C+A),\quad K_2=k(C-A).
\]
Put $G_i=W_i+K_i H_i$ and let $D_i$ denote the expected conditional
relative entropy of $G_i$ given $\mathcal G_i$ with respect to a
standard normal. At fixed fields the two rays map bijectively onto
the line up to the joining point, with absolute slopes $K_i/s_i$
and $1/s_j$. Consequently
\begin{align}
 F_E={}&P(\log(P/k^2)-1)+\mathcal A_r(z)
   +\sum_i\left[\tfrac12 K_i^2(1-\Delta_i)+K_i z_i-D_i\right]\notag\\
 ={}&-P\log\rho+P\log(P/p_1)+p_1-P
   -\frac{[k(z_1+z_2)-2(p_1-k^2)C]^2}{4(p_1-k^2)}
   -\sum_i(D_i+K_i^2\Delta_i/2).
 \label{r3:second-square}
\end{align}
For the second equality use
$\mathcal A_r=-\rho(z_1+z_2)^2/(4t)
+\rho(z_1-z_2)^2/(4(1+\rho))$ and $C^2-A^2=1$.
The entropy bound for $F_E$ in the tower proof bounds
$\mathbb E W_i^2$ uniformly, so the $K_i$ are bounded above and
away from zero. Since $\mathcal S=-p_1\log\rho+O(t^3)$, we obtain
\begin{equation}\label{r3:second-kl}
 D_i+\Delta_i=O(t^3).
\end{equation}
For any measurable test bounded by a fixed quadratic envelope in
standardized Gaussian fields and $G_i$, replacing $G_i$ by an
independent standard normal in expectations costs $O(t^{3/2})$.
Indeed use the entropy inequality with the centered test and tilts
$\pm t^{3/2}$. The reference log generating function is $O(t^3)$
by the uniform exponential envelope.

\paragraph{The fields and the two thresholds.}
Write $Z=c/s$, $B=\nu-c$, $H^0=h/T$, and let $X$ be the standard
normal component of $H^0$ independent of $Z$. Here $X$ without a
subscript is a field, whereas $X_i$ is a strategy. Complete $Z,X$
to independent standard normals generating $\mathcal G_i$.
We use $T_{ij}m_j^*=g_i^*$ and
\begin{equation}\label{r3:second-images}
 T_{ij}V_j=C_{i,1}V_j-r(\lambda s/T) M_i+\chi V_i,
 \qquad
 T_{ij}^* V_i=H_j^0-(\lambda s/T)M_j-a_* V_j=:\Omega_j^0,
\end{equation}
where $a_*=-r\chi$ (here, not the threshold $a_*=a_1$ of Section~\ref{sec:bridge}). The first follows by Gaussian integration by
parts for $C_{j,2}^*\psi_j^*$, using $\mathbb E\psi_c=-\lambda$
and $\mathbb E\psi_h=\chi$. The second is the transpose identity
of the stationary construction. In particular
$C_{i,1}V_j=r H_i^0+O(\sqrt t)$ in Gaussian coefficients, by the
correlation $r$ between the images.

Use the exact thresholds $L_i=K_i Q_i/s_i$,
$J_i^0=(\nu-T_{ij}Q_j)/s_j-R_i$. Their inversion is
\begin{equation}\label{r3:second-invert}
 K_i H_i=\max(G_i-J_i^0,-L_i),\qquad
 W_i=G_i-K_iH_i,\qquad
 J_i={\bf1}_{G_i>J_i^0-L_i}.
\end{equation}
Put $q_B=\Phi(-B)$, $g_B=\varphi(B)$, $U(B)=g_B-Bq_B$ and
\[
 A_0=\sqrt{2/3},\qquad
 \vartheta=Xq_B+A_0g_B,\qquad \omega=X-\vartheta .
\]
At fixed $B$ and fixed remaining Gaussian coordinates the limits from
the layer in Section~\ref{r3:edge} and \eqref{r3:second-images} are
\begin{align}
 m^*&\to\sqrt2 U(B),&\nu-g^*&\to U(-B),&
 M&\to0,&V,\widehat V&\to\sqrt2\vartheta,\notag\\
 T_{ij}\widehat V_j&\to-\omega,&
 \Omega^0&\to\omega,&T_{ij}M_j&\to0.
 \label{r3:second-layer}
\end{align}
At fixed $Z>0$, $m^*\sim\sqrt2 sZ$, $\nu-g^*$ is exponentially
small and $T_{ij}\widehat V_j=O(\sqrt t)$ for fixed remaining
coordinates, since $V=\sqrt2 H^0+O(t)$ there.
Write $N$ for one plus the sum of the absolute values of the
independent Gaussian coordinates other than $Z$, including $G_i$
under the independent replacement. Uniformly for small $t$,
\begin{align*}
 |M|+|V|+|\widehat V|+|T_{ij}M_j|+|T_{ij}\widehat V_j|
      +|\Omega^0|+|R_i| &\le C'(N+t|B|),\\
 c_1(-B)_+-C'N\le m^*&\le C'((-B)_++N),\\
 c_1 B_+-C'N\le \nu-g^*&\le C'(B_++N).
\end{align*}
Here and below $c_1,C'$ may denote different positive constants.
For $N\le c'|B|$ with $c'$ sufficiently small and $|B|$ large,
$m^*,V$ on $B>0$ and $\nu-g^*,\Omega^0$ on $B<0$ are exponentially
small in $B^2$, up to polynomial factors.
These statements follow from the bulk replacements and the uniform
ray bounds in Section~\ref{r3:edge}. In detail,
$|h|\le C't(N+t|B|)$, $\lambda/T=O(t^2)$, and the formula for $V$
there bounds its inverse-normalizer term by a constant for
$|B|$ large and $N\le c'|B|$. On this range the bulk values are
exact up to Gaussian tails, with $\Omega^0=0$ in the active bulk.
On the complementary range the bound $1/K_*\le C'(1+|B|)$ and
the conditional mean bounds suffice. For the image estimates also
use $T_{ij}M_j=g_i^*/s$ and \eqref{r3:second-images}.

\paragraph{Residual scales.}
We show that both $s_i$ stay bounded below. Let $N_0$ denote $N$
without $|G_i|$. On $B<-C'N_0$ for sufficiently large $C'$,
one has $L_i\ge c_1 |B|$. Thus the square of $K_i H_i$ dominates
$\min\{(G_i-J_i^0)^2,c_1^2 B^2\}$ there. If $|J_i^0|\le4$ use
this lower bound directly. Its conditional expectation in an
independent standard normal is at least $1-C'e^{-c_1'B^2}$ by
Gaussian unimodality. If $|J_i^0|>4$ use instead
$\mathbf1_{|G_i|\le2}\min(4,c_1^2B^2)$ with the same expectation
bound after adjusting constants. These smaller tests have a uniform
quadratic envelope. Since $B$ has density
$s^{-1}\varphi((\nu-B)/s)\le C't$ independent of the other independent
field coordinates, their total contribution is at least $1/2-O(t)$
by \eqref{r3:second-kl}. Hence each $K_i^2\ge 1/2-O(t)$.
Reciprocity $K_1K_2=\rho p_1$ gives $K_i^2=1/2+O(t)$ individually.
If $s_i\to0$ on a subsequence, take a further limit $a_i\to\pm1$.
On bounded rectangles of $B,X$ the limiting $Q_i$ in
\eqref{r3:second-layer} is $\sqrt2(U(B)\pm\vartheta)$,
strictly negative on some bounded open rectangle with $B>0$.
The field probability there is at least a constant times $t$.
By $X_i\ge0$, this adds at least $c_1t/s_i^2$ to the previous lower
bound, a contradiction.

On fixed compact field ranges with $Z$ bounded away from zero on the
positive side, $L_i\to+\infty$ and $J_i^0$ stays bounded.
On these boxes and $|G_i|\le L$, the first entry in the maximum in
\eqref{r3:second-invert} applies for small $t$. Its product with
$G_i$ integrates to the integral of $G_i^2$ under independent
replacement by symmetry. Increasing the boxes and $L$ to infinity gives
\[
 \|K_i H_i-\mathbf1_{Z>0}G_i\|_{L^2}\longrightarrow0 .
\]
Indeed the omitted product is small by Cauchy--Schwarz and uniform
integrability of $G_i^2$ on the omitted sets by
\eqref{r3:second-kl}. The two squared norms tend to $1/2$.
Consequently $R_i=o(1)$ in its two coefficients. Pair $H_j$ with
$T_{ij}^*e$ for $e=M_i,\widehat V_i$. The term $C_{i,1}^*e$ lies in
$E_j$ and the other term is a measured Gaussian image with bounded
variance, so the last display and \eqref{r3:second-kl} apply.

\paragraph{Limiting equations.}
Pass to limits
\[
 1/s_i\to v_i>0,\qquad a_i/s_i\to u_i,\qquad
 v_i^2=1+u_i^2 .
\]
For fixed $B$ use a standard normal $G$ independent of $X$. Define
\begin{align*}
 l_i&=v_i U(B)+u_i\vartheta,&
 h_i&=v_j U(-B)+u_j\omega,\\
 F_i&=\max(G-h_i,-l_i),&
 f_i&=\mathbb E_G F_i,\qquad
 P_i(B)=\Pr\{G>h_i-l_i\}.
\end{align*}
The probability integrates over both $G$ and $X$.
The limits of $L_i,J_i^0$ are $l_i,h_i$ respectively.
Thus the layer values of $d_i,Y_i-g_i^*$ after independent replacement
tend respectively to
\begin{equation}\label{r3:second-limits}
 \frac{\sqrt2}{v_i}(F_i+u_i\vartheta),\qquad
 \frac1{v_j}(G-F_i-u_j\omega).
\end{equation}

Use equal activity and the exact transpose constraint
$\langle V_i,Y_i-g_i^*\rangle=\langle\Omega_j^0,d_j\rangle$.
Dividing by $t$ and using \eqref{r3:second-limits} gives
\begin{align}
 \int (P_1(B)-P_2(B))\,dB&=0,\notag\\
 \int \mathbb E_X[\vartheta f_i+\omega f_j]\,dB
    &=-2 u_j D_0,\qquad
 D_0=\int\mathbb E_X\vartheta\omega\,dB
       =\frac{2}{3\sqrt\pi}.\label{r3:second-equations}
\end{align}
Here $D_0$ follows from
$\mathbb E_X\vartheta\omega=q_B(1-q_B)-A_0^2g_B^2$.

We detail the limit justification. By the length bounds and
\eqref{r3:second-invert},
$|K_i H_i|+|W_i|\le C'(N+t|B|)$.
On $B>0$, $L_i$ is bounded in absolute value by this envelope
and $J_i^0$ is bounded below by its negative. On $B<0$ the
corresponding bounds hold for $J_i^0$ in absolute value
and $L_i$ from below. Thus $d_i,Y_i-g_i^*$ have the same
envelope, and $t|B|\le C'(1+|Z|)$. All products in the equations
can therefore use independent replacement with error $o(t)$.
Under this replacement for $N\le c'|B|$ and large $|B|$,
the activity is exactly $\mathbf1_{B<0}$ by the linear lower bounds.
On $B>0$ then $d_i=-m_i^*$ and $V_i$ is exponentially small,
and on $B<0$ we have $Y_i-g_i^*=\nu-g_i^*$ and
$\Omega_i^0$ exponentially small. On $N>c'|B|$ the Gaussian tail
controls every polynomial in the envelope. This gives integrable
majorants after averaging. Subtract $\mathbf1_{B<0}$ on each side
for the activity equation. The density of $B$ divided by $t$ tends
pointwise to the positive constant $\varphi(0)/u_0$, with $u_0=u_*=4/(3\sqrt2\,\pi)$ as in Section~\ref{r3:edge} (not the constant $u_0$ of Section~\ref{sec:projected}), which cancels.
This justifies both equations and the integrals below.

\paragraph{A strict scalar obstruction.}
Gaussian integration by parts in $X$ gives
\[
 \mathbb E_X X f_i
 =-u_i q_B(1-P_i(B))-u_j(1-q_B)P_i(B).
\]
Sum the two transpose equations. Since $\vartheta+\omega=X$,
the contribution proportional to $(u_1-u_2)(P_1(B)-P_2(B))$
integrates to zero. If $u_1+u_2\ne0$, division gives
\[
 2D_0=\int\left[q_B-(2q_B-1)\frac{P_1(B)+P_2(B)}2\right]dB
 \ge\int\min(q_B,1-q_B)\,dB=\sqrt{2/\pi}.
\]
This contradicts $4/3<\sqrt2$.
We must have $u_1=-u_2=u$ and $v_1=v_2=v$.
Now $h_i-l_i=vB\mp uX$ and $1+u^2=v^2$, so
$P_i(B)=q_B$. Consequently
$\mathbb E_X X(f_1-f_2)=0$ and
$\mathbb E_X(f_1-f_2)=-2A_0 u g_B$. The latter follows by
writing $F_i=(G-h_i+l_i)_+-l_i$, since the two positive
parts have the same distribution. Subtracting the two equations
in \eqref{r3:second-equations} therefore yields
\[
 4uD_0=\int\mathbb E_X[(\vartheta-\omega)(f_1-f_2)]\,dB
       =-4 A_0^2 u\int g_B^2\,dB .
\]
Hence $u=0$. We have proved $a_i\to0$ and $s_i\to1$
on every subsequence.

Finally, $d_i=\sqrt2 \mathbf1_{Z>0}G_i+o_{L^2}(1)$ and
$Y_i-g_i^*=\mathbf1_{Z<0}G_i+o_{L^2}(1)$ by the norm convergence,
the decompositions and the bounded operator norms.
Thus $Y_i-g_i^*-\theta d_i=G_i+o_{L^2}(1)$.
The deficit vanishes by \eqref{r3:second-kl}, and all field pairings
of these leading fluctuations vanish in the limit by independent
replacement. Their second moments and common activity agree in the
limit with the central statistics, as required.
\end{proof}

\subsection{A second proof by conditioning on all fields}\label{sec:hidden}
There is a second way to rule out the competing moments in Proposition~\ref{r3:second-lemma} for the laws in Lemma~\ref{lem:bridge}. It uses the full field space and one forward projection. We give it as an independent check: the proof through the transpose constraint rests on a strict first-order comparison in a region of probability only $O(\epsilon)$, although that comparison has a margin of fixed size at order $\epsilon$ against replacement errors of order $\epsilon^{3/2}$.

\begin{lemma}\label{lem:hidden}
In Lemma~\ref{lem:bridge} the full conditional means satisfy
\[
 \|\mathbb E[X_i\mid\Omega_i]-m_i^*\|_2=o(1),\qquad
 \|\mathbb E[Y_i\mid\Omega_i]-g_i^*\|_2=o(1),
\]
where $Y_i$ is the score in the fixed-tie normalization.
\end{lemma}

\begin{proof}
We compare two ways of converting the rays to an almost standard
normal variable. Write $P$ for the competing activity,
$k^2=\rho p_1$ with $k>0$ and $Q=p_1-k^2=\epsilon p_1$.
In the full tower normalization of \eqref{tow:class} set
\[
 \sigma_i=(1+\|m_i\|^2)^{-1/2},\qquad
 X_i^0=\sigma_i x_i,\quad Y_i^0=\sigma_j y_i,\qquad
 R_i=\sigma_i/l_i\le1 .
\]
Here $l_i$ and $b_i'$ denote the one-axis residual length and cosine in the proof of Lemma~\ref{lem:bridge}. The inequality holds since $l_i$ uses only the projection onto $U_i$.
We will prove $R_i\to1$.

\paragraph{Two entropy estimates.}
Let $K_i=k\lambda_i$ with $\lambda_1\lambda_2=1$, both positive, and
\[
 \frac{\lambda_1-\lambda_2}{2}=
    -\frac{k(z_1-z_2)}{2(k^2+p_1)},\qquad
 C_*=(\lambda_1+\lambda_2)/2,
\]
where $z_i$ is as in \eqref{tow:F}. Define
\[
 T_i=y_i-g_i+K_i(x_i-m_i),\qquad
 B_i=b_i-g_i-K_i m_i,\qquad
 D_i=\mathbb E D_{\rm KL}(\mathcal L(T_i\mid\Omega_i)\Vert\gamma)
\]
with $\gamma$ standard normal. In particular
$K_i x_i=(T_i-B_i)_+$ and $y_i-b_i=(T_i-B_i)_-$,
where $v_-=\min(v,0)$. The reciprocal-square identity becomes
\begin{align}
 \mathcal F_r={}&-P\log\rho+P\log(P/p_1)+p_1-P
  -\frac{[k(z_1+z_2)-2Q C_*]^2}{4Q}
  -\sum_i[D_i+K_i^2(1-V_i)/2].\label{eq:hidden-square}
\end{align}
Indeed the ray Jacobian changes the entropy by $P\log K_i$ and
$\mathbb E T_i^2=Y_i^{\rm var}+2K_i z_i+K_i^2 V_i$, where
$Y_i^{\rm var}=\mathbb E(y_i-g_i)^2$. The remaining quadratic
expansion is the one in \eqref{eq:sharpexact}.
Since $P=p_1+O(\epsilon^2)$ and $\mathcal F_r\ge S_s>l_\epsilon$,
the sum of losses is $O(\epsilon^3)$.

For the one-axis version put $G_i=T_{ij}U_j$, $\xi_i=C_{i,1}U_j$,
and use
\[
 H_i=(X_i^0-b_i'U_i)/l_i,\qquad
 W_i=(Y_i^0-b_j' G_i)/l_j,\qquad
 A_i=\mathbb E U_i W_i .
\]
Here $b_i'$ is the cosine from Lemma~\ref{lem:bridge}. Use $K_i^\circ$
defined by the same multiplier formula with $\mathbb E H_iW_i$ in
place of $z_i$. Set
\[
 T_i^\circ=W_i-A_iU_i+K_i^\circ H_i,\qquad
 u_i=(t_i-b_j' G_i)/l_j-A_iU_i-K_i^\circ b_i' U_i/l_i .
\]
The one-axis objective has the same square identity with the
one-axis moments, $D_i$ replaced by the relative entropy of
$T_i^\circ$ given $\xi_i$, and the extra nonpositive regression
terms in \eqref{eq:oneupper}. In this calculation $H_i$ denotes
the actual variable, without the formal component. Its missing
second moment contributes $-(K_i^\circ)^2(1-\mathbb E H_i^2)/2$
by the same expansion. Since the objective dominates $\mathcal F_r$,
both Gaussian replacements
\[
 T_i\mid\Omega_i\ \leadsto\ N,\qquad
 T_i^\circ\mid\xi_i\ \leadsto\ N,\qquad N\sim\gamma,
\]
have averaged total variation error $O(\epsilon^{3/2})$ by Pinsker.
The second replacement only applies to tests of the variable and
$\xi_i$. In particular we do not assume independence between
$T_i^\circ$ and the other tower fields.
By the one-axis estimates in the proof of Theorem~\ref{thm:sharpminus}, $K_i^\circ/k\to1$ and $A_i\to0$.

\paragraph{A variance identity.}
Define
\[
 D(v)=\mathbb E(N-v)_+\,\mathbb E(v-N)_+ .
\]
This equals $\Pr(N>v)-\operatorname{Var}(N-v)_+$ by integration
by parts. The full entropy estimate gives
\begin{equation}\label{eq:hidden-mass}
 P-K_i^2=\mathbb E D(B_i)+O(\epsilon^{3/2}).
\end{equation}
Indeed the positive-ray probability uses total variation. For its
variance, conditional monotone transport to the normal costs
$O(\epsilon^3)$ in mean squared distance by the Gaussian entropy
inequality used in the proof of Proposition~\ref{prop:faroverlap}. Taking positive
parts at threshold $B_i$ and conditionally centering are contractions
in $L^2$. The averaged normal conditional variance is at most one,
so the variance error is $O(\epsilon^{3/2})$. Finally
$K_i^2(1-V_i)=O(\epsilon^3)$ by \eqref{eq:hidden-square}.
Nonnegativity of $D$ and $K_1K_2=k^2$ give $K_i/k=1+O(\epsilon)$.
Thus
\begin{equation}\label{eq:hidden-sum}
 \sum_i\mathbb E D(B_i)=2(P-k^2)+o(\epsilon)=\epsilon+o(\epsilon).
\end{equation}

\paragraph{The joint law near the threshold.}
As a function of $\xi_i$, $u_i$ is decreasing with derivative
$-(1+o(1))/\sqrt\tau$ uniformly. Indeed writing
$p_\xi=\Phi((\xi-a)/\sqrt\tau)$ gives
$G_i'=1-p_\xi$ and $U_i'=p_\xi/k$.
Use Lemma~\ref{lem:bridge} in the expression for $u_i$.
At $\xi_i=a$ one has $u_i=o(1)$ since
$a-G_i=kU_i=\sqrt{\tau/(2\pi)}$ there.
Consequently the density of $u_i$ divided by $\epsilon$ is uniformly
bounded and tends on compact sets to $c_0=3\sqrt\pi/4$.
The exact relation between the two ray coordinates is
\begin{equation}\label{eq:hidden-rays}
 (T_i^\circ-u_i)_+=R_i(K_i^\circ/K_i)(T_i-B_i)_+,\qquad
 (T_i^\circ-u_i)_-=R_j(T_i-B_i)_- .
\end{equation}
For any interval of length $h$, the probability that $T_i^\circ-u_i$
lies in it is at most $C\epsilon h+O(\epsilon^{3/2})$, by the
one-axis Gaussian replacement. In particular
\[
 \Pr(|T_i-B_i|\le1)=O(\epsilon),\qquad
 \mathbb E\Pr_N(|N-B_i|\le1)=O(\epsilon).
\]
Here $\Pr_N$ integrates only an independent standard normal.
The ratio $D(v)/\Pr_N(|N-v|\le1)$ tends to zero at either infinity
by Gaussian tails. It follows that the contribution of $|B_i|>M$
to $\mathbb E D(B_i)$ divided by $\epsilon$ is uniformly small for
large $M$. If either $R_1$ or $R_2$ tends to zero, then on each
side one of the two intervals $0<\pm(T_i-B_i)<1$ has probability
$o(\epsilon)$ by \eqref{eq:hidden-rays}. On bounded $B_i$ its
conditional normal probability is bounded below, forcing
$\Pr(|B_i|\le M)=o(\epsilon)$ for each $M$. This contradicts
\eqref{eq:hidden-sum}.

Pass to limits $R_i\to r_i'>0$ on a subsequence.
For each side consider the joint measure of $(u_i,B_i)$ divided by
$\epsilon$. On bounded $u_i$ strips the masses are bounded and tight
in $B_i$. Indeed a large $|B_i|$ forces either large $|T_i|$ or
large $|T_i^\circ-u_i|$ by \eqref{eq:hidden-rays}. After division by
$\epsilon$ the two Gaussian replacements control these tails on the
strip, as $u_i$ is measurable in $\xi_i$. Conversely on bounded
$B_i$ strips there is tightness in $u_i$. There
$\Pr(|B_i|\le M)=O_M(\epsilon)$, so the full Gaussian replacement
allows restriction to bounded $|T_i|$ at arbitrarily small divided
cost. This bounds $|T_i^\circ-u_i|$ by a constant $L$.
The divided probability of $|u_i|>A$ with
$|T_i^\circ-u_i|\le L$ is bounded by
$C\int_{|u|>A}\Pr_N(|N-u|\le L)\,du+o(1)$,
which tends to zero.

Take a further subsequential limit on bounded strips by diagonal
extraction. Disintegrate the limiting measure as
$c_0\,du\,\kappa_{i,u}(dv)$. By \eqref{eq:hidden-rays} and the
Gaussian replacements, for almost every $u$ the laws
\[
 (N-u)_+/r_i'+(N-u)_-/r_j'
 \quad\text{and}\quad N'-V,\qquad
 V\sim\kappa_{i,u},\quad N'\sim\gamma\ \text{independent of }V
\]
agree. To justify this passage, test jointly with a continuous
compactly supported function of $u$, using bounded continuous tests
of the signed coordinate. The replacement errors after division
are $O(\sqrt\epsilon)$, and tightness permits passage to the limiting
slopes. The second law has continuous density, whereas the first has
one-sided density limits $r_i'\varphi(u)$ and $r_j'\varphi(u)$.
Thus $r_1'=r_2'=R$. Dividing characteristic functions now gives
$\kappa_{i,u}=N(u/R,R^{-2}-1)$, with the point mass allowed.

The tightness on bounded $B_i$ strips and the preceding weighted
tail bound justify integration of $D$. Consequently
\[
 \lim\frac{\mathbb E D(B_i)}{\epsilon}
 =c_0 R\int_{\mathbb R} D(v)\,dv
 =\frac{R}{2} .
\]
Indeed the integral is $\mathbb E(N-N')_+^3/6=2/(3\sqrt\pi)$
for independent normals. Equation~\eqref{eq:hidden-sum} gives $R=1$.

Finally $\|\mathbb E[X_i^0\mid\Omega_i]-b_i'U_i\|^2
=l_i^2-\sigma_i^2=o(\epsilon^2)$. On multiplying by $\nu/t_j$
and using \eqref{eq:bridgeone} and $\|m_i^*-sU_i\|=o(1)$ we obtain
the claimed mean estimate. The score estimate follows by
\eqref{tow:class} and $\|T_{ij}\|\le2$.
\end{proof}

\paragraph{Recovering the twelve moments by this route.}
In the notation of Lemma~\ref{lem:hidden} put $c_i=\sigma_i\nu/t_j\to1$. Thus $d_i=c_i(x_i-m_i)+o_{L^2}(1)$ in the actual random variables and the scaled deficit is $O(\epsilon^3)$ by \eqref{eq:hidden-square}. The centered score statistic $Y_i-g_i^*-\theta d_i$ equals $T_i+o_{L^2}(1)$, since $K_i\to1/\sqrt2$, $c_i,c_j\to1$ and the centered second moments stay bounded. All field pairings tend to zero by conditional centering and the mean estimates. Gaussian transport in \eqref{eq:hidden-mass} also gives $\mathbb E T_i^2\to1$ and
\[
 K_i\mathbb E[(x_i-m_i)T_i]=
 \mathbb E\Pr_N(N>B_i)+O(\epsilon^{3/2})=P+O(\epsilon^{3/2}).
\]
Indeed apply conditional covariance to $(T_i-B_i)_+$ and $T_i$, using the two centered $L^2$ approximations and Gaussian integration by parts. This gives the limiting cross moment $1/\sqrt2$. With Lemma~\ref{lem:bridge}, all scaled displacements therefore tend to zero as before.

\section{Identification and selection on an interval}\label{sec:identification}
\begin{proof}[Proof of Theorem~\ref{th:zero-law}]
Consider the closed cut $\mathcal D_\epsilon$ of Section~\ref{sec:bridge}. Its constant $C$ is chosen before $\epsilon_0$, at least as large as the constant of Corollary~\ref{cor:criticalcut} and so large that the stationary triple lies in $\mathcal D_\epsilon$. In this cut the stationary law is a maximizer of $\mathcal F_r$ for all sufficiently small fixed $\epsilon>0$. Indeed if a competitor has value at least $S_s$, it eventually has positive ties and satisfies Lemma~\ref{lem:bridge}. By \eqref{tow:subspace} its $F_E$ with both stationary axes is at least $S_s$. Hence Proposition~\ref{r3:second-lemma} puts the competitor in the fixed neighborhood of Theorem~\ref{r3:uniform-theorem}. This inference is uniform by contradiction along sequences $\epsilon\downarrow0$. There \eqref{tow:old} implies
\[
 \mathcal F_r\le S_s-b_1\epsilon\big(|w_1|^2+|w_2|^2\big).
\]
Here $w_i$ are moment displacements. Thus equality is necessary, and all displacements vanish. Conversely the stationary law attains $S_s$ by Proposition~\ref{pr:towcomp}.

Theorem~\ref{th:tower} now excludes any larger exponential rate in the cut. By Corollary~\ref{cor:criticalcut} the count outside $\mathcal D_\epsilon$ is at most $\exp\{n[\epsilon/2-(1/4+c)\epsilon^2]\}$, which is exponentially smaller than $\exp\{n(S_s-\delta)\}$ for small $\delta>0$, since $S_s=\epsilon/2-\epsilon^2/4+O(\epsilon^3)$. Together with Theorem~\ref{th:count} this proves convergence in probability to $S_s$. Boundedness of $L_n$ yields convergence of the means and in every finite $L^a$. Theorem~\ref{th:vcon} gives the almost sure assertion. The functions $S_s(\epsilon)={\cal S}_{w_s(\epsilon)}$ and $p_s(\epsilon)=p(w_s(\epsilon))$ are $C^\infty$ on $[0,\epsilon_2)$ for some $\epsilon_2>0$ by Theorem~\ref{thm:tilt-branch} and Corollary~\ref{cor:peak}. By \eqref{eq:score-map}, \eqref{eq:p-map}, $w_s=1/2+O(\epsilon)$ and $p_1=1/2-\epsilon/2+(1/2-\pi/4)\epsilon^2+O(\epsilon^3)$, their Taylor expansions are those stated, since $(3/4)(w_s-w_s^2)=3/16+O(\epsilon^2)$. Differentiating the Taylor expansions, $s'=1/2+O(\epsilon)$, $s''=-1/2+O(\epsilon)$, $p_s'=-1/2+O(\epsilon)$ and $p_s''=7/4-\pi/2+O(\epsilon)$, with $7/4-\pi/2>0$. Since $dr=d\epsilon$, the four strict signs hold on a possibly smaller interval.

\paragraph{Uniqueness and selection.}
Zero displacement fixes $P=p_s$. In the fixed-tie convention zero displacement gives the stored moments $\langle M_i,d_i\rangle=0$ and $\|d_i\|^2=1$, the latter including any formal deficit, so the stored norm is $\sqrt{1+q}$ on each side and both unit ties are $\nu/\sqrt{1+q}$. For any closed subset of the cut separated from this triple, Proposition~\ref{prop:towmax} gives a strict gap. Theorem~\ref{th:tower}, the exterior bound and the lower bound with a smaller slack give the exponentially small exceptional fraction.

There is also uniqueness at the level of conditional laws. At zero displacement, before taking the moment supremum in \eqref{tow:old}, the difference from $S_s$ is bounded above by the negative sum of the conditional divergences of the raw, fixed-tie ray laws given $(c,h)$ from $\pi$, less $L^2/2$ times the sum of the missing active second moments. To check the sign, the actual mean of $\log\pi$ exceeds the one computed with stored moments by $L^2/2$ times this deficit, since only the active square has missing mass. All other pairings are unchanged. Equality therefore gives these two conditional laws exactly and no deficit. The empirical assertion below uses only this conclusion; the rest of this paragraph is a remark that is not used later. In the larger field space $\mathcal G_i$ of Section~\ref{sec:towcoarse}, the projected inputs are now $m_i^*$ and the projections of the scores on $E_i$ agree with those of $g_i^*$. Thus the $F_E$ residuals are $X_i-m_i^*$ and $Y_i-g_i^*$ with unit input lengths. Its value is $S_s$ minus the sum of conditional mutual informations from the extra Gaussian coordinates. These must be zero. In the dense exhaustion after \eqref{tow:subspace} every next projection has $\alpha_i=\beta_i=0$ by the current conditional means, so equality in \eqref{tow:mi} forces the next mutual information to vanish. Induction and martingale convergence imply that the conditional law given all fields is the stationary law.

For the empirical assertion, apply the record argument of Theorem~\ref{th:tower} to counts with the specified empirical deviation. If there were no positive exponential gap one could select a diagonal sequence of dimensions with at least $\exp(n(S_s-o(1)))$ such equilibria on the mark, meeting the first successively many observation and tilt bounds. Indeed failure of a high-probability gap for every positive slack gives positive limsup probability at each fixed slack, so the errors of finitely many tests can be made smaller than this probability. A limiting record then gives a maximizing tower law. Its raw strategy second moments have no deficit by the preceding argument. Any escaped raw score second moment would give a strictly smaller upper bound, since it is subtracted with coefficient $1/(2\sigma_j^2)>0$ when passing to the full observations, where $\sigma_j$ is the limiting raw residual length. Cross moments pass by the tie identity. Thus both empirical laws converge in quadratic Wasserstein distance by weak convergence and convergence of second moments. This contradicts the specified deviation and proves the strict gap. Dividing strategies by their positive empirical means, and scores by the opposite strategy means, is continuous in this topology at the limiting law. This proves the stated game-first conclusion.
\end{proof}

\subsection{Exact rates throughout the moving support window}
\label{sec:exactprofile}

\begin{theorem}\label{th:exactprofile}
Fix $M<\infty$ positive. For all sufficiently small fixed $\epsilon>0$,
write $I_\epsilon=[p_1-M\epsilon^2,p_1+M\epsilon^2]$ and let
$w(P)$ be the inverse in \eqref{eq:p-map} on a fixed sufficiently
large compact interval. Then
\[
 \max_{k:\,k/n\in I_\epsilon}
 \left|n^{-1}\log Z_{n,k}(-1+\epsilon)
          -\mathcal S_{w(k/n)}\right|\longrightarrow\ 0
 \quad\text{in probability}.
\]
The corresponding statement holds along every sequence $k_n/n\to P$
with $P\in I_\epsilon$. The limiting profile on this interval is strictly
concave, with derivative $\log(P/\alpha^2)$ and second derivative
$-8/(3\epsilon)+O_M(1)$, where $\alpha$ is evaluated at $w(P)$.
\end{theorem}

\begin{proof}
We record why the upper comparison also works off the maximum.
Write $w$ for the scalar parameter in Theorem~\ref{thm:tilt-branch}
and use $P=p(w)$ in the tower test, restricting the limiting support
to this exact fraction. At $w=0$ the sequential statement follows from
Theorem~\ref{thm:negative}. For $w\ne0$ the following estimates are uniform even
along sequences $w\to0$. In the formulas using $H=h/T$, $V=\psi/T$,
use the signed scale $T=w\epsilon\sqrt N$, where $N$ is the smooth
rescaled parameter in that theorem. Thus $T^2=\mu$.
The sign change reverses the input and its corresponding axis
together and leaves the projection spaces unchanged.

First, the realization in Proposition~\ref{pr:towcomp} still holds.
It uses the field covariance, mean and derivative identities, and
the strict stability test from Theorem~\ref{thm:tilt-branch}.
In the Gaussian smoothing step the field covariance
$\operatorname{Cov}(c,h)$ is positive definite for $w\ne0$. The derivative
identities used there follow from \eqref{eq:tilted-system} and
the integrations by parts in the proof of
Theorem~\ref{thm:tilt-branch}. The assumption $\lambda>0$ of the
stationary calculation can be relaxed here. The truncated normal
bounds only require positivity of the actual ray precisions
$1,k^2+\lambda$. The covariance reduction in Section~\ref{sec:upperdual}
uses $|r|<1$ and the nonzero lengths of the projected inputs.
The latter follow at each fixed $w\ne0$ from $q\mu>\eta^2$ and the
strictly positive residual lengths in Section~\ref{sec:towcoarse}.
The value is now \eqref{eq:tilted-score}. In passing to the moment
test in \eqref{tow:old}, let $P'$ denote the trial activity. Replacing
the active weight $\sqrt P$ by $\alpha$ changes the central value
to $\mathcal S_w$ and adds the linear term
$(P'-P)\log(P/\alpha^2)$ to the energy on displacements, from the
two density factors. This term vanishes on $P'=P$. Hence for the
local test one uses the same smooth energy as in
\eqref{r3:uniform-raw}, with $p=P$, omitting that linear term
even when extending off the fixed-support space.

To check that the uniform neighborhood persists, the quantities
entering its proof satisfy
\[
 \frac{r\eta}{sT}=e_0\epsilon+O(\epsilon^2),\qquad
 \frac{\lambda s}T=\sqrt2 e_0\epsilon+O(\epsilon^2),\qquad
 \frac{T}s=O(\epsilon^2),\qquad e_0=\frac{\pi\sqrt3}{2}.
\]
The first-order bulk expansions of
Section~\ref{r3:edge} are unchanged. In its layer calculation replace
$\sqrt p$ by $\alpha$ in $V$.
Indeed $(k\alpha/(k^2+\lambda)-1)/T=2/\sqrt3+O(\epsilon)$,
smoothly through $w=0$ after cancellation of $w\epsilon$.
Thus the limiting layer, the curvature matrix in
\eqref{r3:edge-shift}, and the limiting Gaussian inequality in
Section~\ref{r3:uniform} are unchanged. The smooth tilted integral
estimates use the same positive precisions, with the displayed
cancellation for $V$. The projection and implicit function arguments
therefore hold with $w$ as a smooth parameter over the compact
interval, including the formal limiting scaled coefficients at zero.
This gives the estimate of Theorem~\ref{r3:uniform-theorem} on
$P'=P$ with a common neighborhood and constants.
To make the uniformity explicit, regard Sections~\ref{r3:edge}--\ref{r3:uniform} as statements about the family indexed by $(t,w)\in[0,t_0)\times I_w$, where $I_w$ is the fixed compact $w$ interval above. In the scaled coordinates with the signed $T=w\epsilon\sqrt N$, every quantity entering them ($r\eta/(sT)$, $\lambda s/T$, $T/s$, the layer $V$ through $(k\alpha/(k^2+\lambda)-1)/T$, and the conditional moments of the twelve statistics) is $C^\infty$ in $(t,w)$, including at $w=0$, and its value at $t=0$ does not depend on $w$. Hence $R_0$, $Q_0$, $P_0$, $L_0$, the first-order matrices $R'$, $Q_0'$, $J_*$, $W$, and the limiting objects $\Phi_0$, $W_0$, $K$, $B$ and $f_0$ do not depend on $w$. Applying the perturbation argument of Theorem~\ref{r3:edge-curv} and the implicit function and compactness arguments of Theorem~\ref{r3:uniform-theorem} on $[0,t_0)\times I_w$ gives $b,b_1,\delta,t_1$ independent of $w\in I_w$. Similarly, in Lemma~\ref{lem:bridge} and Proposition~\ref{r3:second-lemma} the contradiction is taken along sequences $(\epsilon_k,w_k)$ with $w_k\in I_w$, using the rate cut $l_\epsilon-C_M\epsilon^3$; the limits used there do not depend on $w$.

Finally the cut to $\mathcal D_\epsilon$ and the one-axis argument of
Lemma~\ref{lem:bridge} still apply. Replace the rate cutoff by
$l_\epsilon-C_M\epsilon^3$ with sufficiently large $C_M$, as justified
in the proof of Theorem~\ref{th:window}. The identities $\nu/s=a_1+O(\epsilon^3)$
and $s\sqrt\tau\to1$ persist. Apply the same comparison to the
realization of this tilted law to obtain the localization relative
to its own mean. In Proposition~\ref{r3:second-lemma} the exact
entropy identity uses $p_1$ and the trial activity. It requires only
$P=p_1+O(\epsilon^2)$ and $\mathcal S_w=l_\epsilon+O(\epsilon^3)$
for its error bound. The field equations, estimates, and the
limiting thresholds there are unchanged by the preceding scale
identities. Consequently every tower competitor in the cut with
$P'=P$ and value at least $\mathcal S_w$ lies in the uniform
neighborhood for sufficiently small $\epsilon$. The local inequality
then bounds its value by $\mathcal S_w$.

For a fixed sequence $k_n/n\to P$, use Theorem~\ref{th:tower}
with this support restriction and the cut, and Theorem~\ref{th:count}
for the lower bound. This proves convergence at the stated rate.
The simultaneous version follows by the subsequence and concentration
argument at the end of the proof of Theorem~\ref{th:window}, using continuity
and positivity of the profile at each fixed small $\epsilon$.
The derivative statements follow from Corollary~\ref{cor:peak}.
\end{proof}

\subsection{Agreement of the strategy and score limits}
The critical window and the fixed-correlation law use different count estimates. Their empirical predictions can be compared directly. Write $W_2$ for quadratic Wasserstein distance and $G_+=\max(G,0)$.

\begin{corollary}\label{cor:commonlimit}
Let $P_\epsilon$ denote the limiting law of the scaled strategy and score in Theorem~\ref{th:zero-law}. For $G\sim N(0,1)$ put
\[
 P_0=\mathcal L\big(\sqrt{2\pi}\,G_+,\sqrt\pi\min(G,0)\big).
\]
Then $W_2(P_\epsilon,P_0)=O(\epsilon)$. The measure $P_0$ is also the simultaneous limit over all equilibria along every sequence $r_n\to-1$ in Theorem~\ref{thm:minus}.
\end{corollary}
\begin{proof}
Use the stationary member of the family in Section~\ref{sec:tilts}. In the notation there let $s=\sqrt q$, $G=c/s$ and $R_*=y-c+kx$. The identities in the proof of Theorem~\ref{thm:tilt-branch} give
$\mathbb E R_*^2=1-\lambda+\mu=O(1)$. On the two rays,
\[
 kx=(c+R_*-\nu)_+,\qquad y=\min(c+R_*,\nu).
\]
Since $1/s=O(\epsilon)$, $\nu=O(1)$ and $k=1/\sqrt 2+O(\epsilon)$, the Lipschitz properties of the two truncations give
\[
 \|x/s-\sqrt2\,G_+\|_2+
 \|y/s-\min(G,0)\|_2=O(\epsilon).
\]
In particular $\mathbb E x/s=1/\sqrt\pi+O(\epsilon)$. Dividing both coordinates by this last quantity couples $P_\epsilon$ to $P_0$ with root mean square error $O(\epsilon)$. Splitting on the sign of $G$ recovers the law in Theorem~\ref{thm:minus}.
\end{proof}

\partheading{Part XI}{The typical rate at the correlation $-9/20$}
\section{A four-variable lower test at \texorpdfstring{$r=-9/20$}{r = -9/20}}\label{sec:entropy4}

Fix $r=-9/20$ and write $S=\mathcal S(-9/20)$ on the certified
branch. We first study the lower test
\eqref{eq:hardstrict}. We reduce the compact minimum in
Section~\ref{sec:fixed} without requiring
exchangeable copies or equal couplings on the two sides. In particular we
can remove a neighborhood of zero in just the two strategy overlaps,
regardless of the other six moments. Section~\ref{sec:low5} will enlarge this neighborhood and
restrict the remaining test to an explicit union of boxes. The comparison in \cite{exact} then covers the rest of the domain by a different finite partition. We retain the preliminary strip proof because its uniformity near zero is essential to that argument.

Use the $D=1$ stationary law at $r=-\rho=-9/20$, with
$k=\rho\chi$, $l=(\lambda+k^2)^{1/2}$, $B=\nu-c$, $A=(h-kB)/l$.
Write $J$ for activity and $v=\nu-y$ for slack.
Conditional on the fields, the two rays have free variables
$lx$ and $v$ with densities proportional on the positive half-line to
$e^{At-t^2/2}$ and $e^{Bt-t^2/2}$, respectively, and prefactors
$\sqrt p/l$ and $1$. Use $X=x-\mathbb E_z x$,
$Y=y-\mathbb E_z y$ and $T=Y+kX$, where $z$ denotes the fields.
Then $\mathbb E X^2=1$, $\mathbb E XT=\chi$,
$V=\mathbb E T^2=1-\lambda$ and $\zeta=\mathbb E XY=(1-\rho)\chi$, and $q=\mathbb E(\mathbb E_z x)^2$.
For each side $i$, take a coupling with the two given field-site
marginals, of information $\mathcal I_i$ as in Section~\ref{sec:fixed}.
In superscripts $1,2$ denote the two copies. Put
\[
 u_i=\mathbb E X^1 X^2,\quad t_i=\mathbb E T^1T^2,\quad
 z_i=\tfrac12\mathbb E(X^1T^2+X^2T^1),\quad
 w_i=\tfrac12\mathbb E(X^1T^2-X^2T^1).
\]
In formulas on side $i$, write $a=u_i,b=u_j$ for $j=3-i$ and
$d_i=z_i-\chi b$. Let $P_b$ have diagonals 1 and off-diagonals $b$.
Define
\[
 A_\pm=\frac{1\pm u_1u_2}{(1-u_1^2)(1-u_2^2)},\qquad
 \kappa=\frac\rho{1+\rho},\qquad \tau=\frac\rho{1-\rho}.
\]

\begin{lemma}\label{lem:rotate4}
For $|u_i|<1$, the pair gain in \eqref{eq:hardgain} equals
\begin{align}
 \mathcal G
 &=\sum_i\left[-\tfrac12\log(1-b^2)
           +\frac{b t_i-b^2 V}{1-b^2}\right]\notag\\
 &\quad+\frac{A_+}2\{\kappa(d_1-d_2)^2-\tau(d_1+d_2)^2\}
       +\frac{A_-}2\{\kappa(w_1+w_2)^2-\tau(w_1-w_2)^2\}.
 \label{eq:rotgain4}
\end{align}
\end{lemma}
\begin{proof}
Let $M_i$ be the matrix of $X$ against $T$ across the two copies,
with diagonal $\chi$ and off-diagonals $z_i\pm w_i$.
Use symmetric whitening in \eqref{eq:hardgain} in place of triangular
whitening. This multiplies the matrices in $\Psi_r$ on the left and
right by common orthogonal matrices because the second matrix is
transposed. Write $R_i=P_a^{1/2}P_b^{-1/2}$,
$C_i=P_a^{-1/2}M_i P_b^{-1/2}$.
The matrix of $X$ against $Y$ after whitening is $C_i-kR_i$.
Replacing $Y$ by $T$ in the score terms leaves the correction
\[
 \sum_i\big[k\langle C_i,R_i\rangle
    -k^2\|R_i\|_{\rm F}^2/2-2k\chi+k^2\big].
\]
Adding $\Psi_r(C_1-kR_1,(C_2-kR_2)^\top)-2r\zeta^2/(1+r)$
to this correction gives $\Psi_r(C_1-\chi R_2,(C_2-\chi R_1)^\top)$
by expansion, using $R_1R_2=I$ and $k=\rho\chi$.
In each argument before transposition the residual is
$P_a^{-1/2}(M_i-\chi P_b)P_b^{-1/2}$. In the sum and difference
basis its squared norm is $2A_+d_i^2+2A_-w_i^2$, and the inner
product across sides after transposition is
$2A_+d_1d_2-2A_-w_1w_2$. This proves \eqref{eq:rotgain4}.
\end{proof}

\subsection{An explicit strip independent of the other moments}
Use the isolated root and the $A_0,D_0,B_0$ enclosures of Section~\ref{sec:certpath}, which are computer assisted (Theorem~\ref{thm:certpath}),
at $-9/20$. For clarity, with $H=\mathbb E_z X^2$,
$K=\mathbb E_z T^2$, $C=\mathbb E_z XT$ those three inputs are
$(q/\mu)\mathbb E(K-1)^2$, $(\mu/q)\mathbb E H^2$ and $\mathbb E C^2$.
They imply
\begin{align*}
 &\mathbb E H^2<1.65,\quad \mathbb E K^2<.75,\quad
 \mathbb E(K-1)^2<.082,\quad .348<\mathbb E C^2<.35,\\
 &.524<\chi<.525,\quad .830<V<.831,\quad \sqrt\mu/k<.85,\quad
 2.012<l/k<2.014,\quad 2.45<\sqrt p/k<2.46.
\end{align*}
The activity used here can also be recovered from
$p=\lambda(1+q)-\mu- r\chi(\chi+2\eta)$.
All decimals in the inequalities denote rationals. The root box is read exactly from the six hexadecimal endpoint pairs.
For the stability inputs $A_0,D_0,B_0$ and the value $\mathcal S(0)$
used later, conversion of binary endpoints to seventeen significant
decimal digits can round inward. We widen each printed interval
by $10^{-15}$ on both sides, more than a full last decimal place
at these magnitudes. The rational check in \texttt{audit\_inputs.py}
verifies the bounds with this allowance, supplementing
\texttt{anchor.py}. The independent algebra check
\texttt{gain\_check.py} exercises both orientations of the two copies.

\begin{lemma}[Computer assisted]\label{lem:subg4}
At every coupling,
\[
 \mathcal I_i\ge\frac{z_i^2+w_i^2}{2(1.37)},\qquad
 \mathcal I_i\ge\frac{t_i^2}{2(1.37)} .
\]
\end{lemma}
\begin{proof}
We bound the conditional variance of $T$ after \emph{any} exponential
tilt by $T$. Up to translation the variable is $s=kx-v$.
With $L=l/k$, $U=\sqrt p/k$, $\beta=h/k$, its tilted density has the form
\[
 e^{b s-s^2/2}\mathbf1_{s<0}
    +U e^{(b+\beta)s-L^2s^2/2}\mathbf1_{s>0}
\]
up to normalization, for arbitrary real $b$. Let
$F(x)=\int_0^\infty e^{xt-t^2/2}\,dt$,
$m(x)=x+1/F(x)$, $v_*(x)=1-m(x)/F(x)$.
The conditional means of the positive and negative magnitudes are
$m(y)/L,m(-b)$, where $y=(b+\beta)/L$, with variances
$v_*(y)/L^2,v_*(-b)$. Write
$P=UF(y)/(UF(y)+LF(-b))$ for the probability of the positive
ray. Hence the variance is
\[
 P v_*(y)/L^2+(1-P)v_*(-b)
     +P(1-P)[m(y)/L+m(-b)]^2 .
\]
For $|b|\le10$, $|\beta|\le6$ the enclosed rational computation
\texttt{variance.py} proves an upper bound $1.2+.1\beta^2$ on 328
closed rectangles, using the entire displayed intervals for $L,U$.
Here are details for replay. Both $F$ and $m$ increase, the latter
since $m'=v_*>0$. Round arguments out to multiples of $1/512$.
For $F(x)$ sum the even and odd series starting at
$\sqrt{\pi/2},x$, each step multiplying the degree-$j$ term by
$x^2/(j+2)$. This follows from $F'=1+xF$. Round magnitudes out
at scale $10^{90}$, bounding the initial constant by the alternating
arctangent series in Machin's formula. After 401 terms of each parity,
twice the next magnitude bounds each tail since $|x|\le10$.
Bound the variance within rays by monotonic endpoints of $m,F$ and
the between-ray factor by maximizing $P(1-P)$ on its interval.
Bisect a longest side when the bound does not yet suffice.

For the tails use $m(x)\le1+x_+$ and $v_*(x)\le1$.
If $b<-10$ and $|\beta|\le6$ then $P\le 2e^{-b^2/2}$
and the variance is at most $1+2e^{-b^2/2}(|b|+2)^2$.
If $b>10$ and $|\beta|\le6$ then $y>1.9$,
$1-P\le e^{-y^2/2}/b$, so the variance is at most
$1+e^{-y^2/2}(1.5+y/2)^2/10<1.2$.
For $|\beta|>6$ use $1+16\beta^2$.
Indeed on $|b|\le2|\beta|$ the sum of means is at most
$2+2|\beta|+3|\beta|/4$. For $b<-2|\beta|$ use the same
negative-tail estimate, and for $b>2|\beta|$ one has $y>2.9$.

Consequently the function
$D(\beta)=1.2+.1\beta^2+16\beta^2\mathbf1_{|\beta|>6}$
bounds every tilted variance. Twice integrating the log moment
derivative, $\log\mathbb E_z e^{tT}\le D(\beta)t^2/2$.
As $\beta$ is centered Gaussian of standard deviation below $.85$,
$\mathbb E\beta^4<1.57$ and
$\mathbb E[\beta^4\mathbf1_{|\beta|>6}]<4\cdot10^{-9}$
by integration by parts beyond seven standard deviations.
Thus $\max(\mathbb E HD,\mathbb E KD)<1.37$ by Cauchy--Schwarz
and $\mathbb E H=1$, $\mathbb E K=V$.
Condition on the first site and fields in the entropy inequality,
testing the second site with $tX^1 T^2$ or $tT^1 T^2$.
The integrated log normalizer costs at most $1.37t^2/2$ in either case.
Optimize $t$, and average the two copy orders for the first test.
\end{proof}

\begin{theorem}[Computer assisted]\label{thm:strip4}
If $\mathcal I_1+\mathcal I_2\le\mathcal G$ and $|u_i|<1$, either
both couplings are conditionally independent or
\begin{equation}\label{eq:cuts4}
 -.58\le u_i\le1-10^{-6},\qquad
 \max_i |u_i|\ge10^{-7}.
\end{equation}
\end{theorem}
\begin{proof}
First let $e=\max_i|u_i|\le10^{-7}$.
The last line of \eqref{eq:rotgain4} is at most
$g\sum_i(d_i^2+w_i^2)$, $g=.311$, since $\kappa A_\pm\le g$.
Take $.93$ times the first lower bound of Lemma~\ref{lem:subg4}
plus $.07$ times the second. Using
$d_i^2\le1.02z_i^2+51\chi^2 b^2$, the assumed failure implies
\[
 .022\sum_i (z_i^2+w_i^2)
 \le9.75 e^2+\sum_i(1.01 e|t_i|-.0255t_i^2)\le30 e^2.
\]
Here $9.75e^2$ bounds $\sum_i[-\tfrac12\log(1-b^2)+51g\chi^2b^2]$,
and each summand $1.01e|t_i|-.0255t_i^2$ is at most
$(1.01e)^2/(4\cdot.0255)<10.001e^2$.
Thus $\sqrt{z_i^2+w_i^2}\le37e$ on each side.

Use the entropy tilt
\[
 Z_i=.3aX^1X^2+\frac{b}{1-b^2}T^1T^2
       +\frac{\alpha_i}2(X^1T^2+X^2T^1)
       +\frac{\delta_i}2(X^1T^2-X^2T^1),
 \quad (\alpha_i,\delta_i)=2g(d_i,w_i).
\]
Use the weighted norm
\[
 h_i^2=(.3a/.36)^2+[b/(1-b^2)]^2
                  +(\alpha_i^2+\delta_i^2)/.72,
 \qquad h_i\le29e .
\]
Under the field law with conditionally independent sites, denoted by
$\Pi$, we have
\begin{equation}\label{eq:cubic4}
 \log\mathbb E_\Pi e^{Z_i}
 \le\tfrac12\mathbb E_\Pi Z_i^2+.0175h_i^2 .
\end{equation}
Here is an explicit remainder estimate. For one site let
$R=(.6x,kx-v)$ and $U=\|R-\mathbb E_z R\|^2$. Then $h_i$
is the Frobenius norm of the bilinear form on the two centered
vectors, so $|Z_i|\le h_i\sqrt{U_1 U_2}$. Taylor's remainder
for the exponential costs at most
$h_i^3\mathbb E[U^3e^{h_iU}]/6$ by Cauchy--Schwarz.
Since the cosine between the rays is greater than $-.37$,
$\|R-R'\|^2\le1.37(\|R\|^2+\|R'\|^2)$.
Jensen first in an independent conditional copy $R'$ and then
on this sum bounds $\mathbb E[U^3e^{h_iU}]$ by
$\mathbb E[(2.74\|R\|^2)^3e^{2.74h_i\|R\|^2}]$.

A positive truncated unit normal of location $a$ is stochastically
bounded by $a_++|N|$, $N$ standard normal, by monotonicity for negative
locations and the upper-tail formula otherwise. Dropping the
conditional label probabilities gives an upper bound by the sum
of the two free-ray expectations with $N$ independent of the fields.
On the active ray the resulting bound on $\|R\|^2$ is
$2.53D$, where $D$ has the $\chi^2_2$ law.
Indeed $\mathbb E A<0$, $\operatorname{Var} A<.36$, and
$(.36+k^2)(1+.36)/l^2<2.53$.
On the other ray use $2.2(1+D)$ by
$\nu^2+q+1<2.2$. For $g_0(t)=t^3e^{10^{-5}t}$,
\[
 \mathbb E[g_0(2.53D)+g_0(2.2(1+D))]<1650
\]
by $\mathbb E[D^j e^{cD}]=2^j j!/(1-2c)^{j+1}$.
Since $2.74h_i<10^{-5}$ and
$2.74^3\cdot1650h_i/6<.0175$, this proves
\eqref{eq:cubic4} using $\mathbb E_\Pi Z_i=0$.

For the quadratic check put
$H_*=\mathbb E HC$, $K_*=\mathbb E KC$,
$D_\pm=\mathbb E(HK\pm C^2)/2$. Then
\[
 0\le H_*<.76,\quad -.17<K_*-\chi\le0,
 \quad 0\le D_\pm<.732 .
\]
Indeed $C\ge0$ by monotonicity of $X,T$ on the joined rays.
Two applications of Cauchy--Schwarz give
\[
 K_*^2\le\mathbb E K^2\,\mathbb E C^2<.75\cdot.35<\chi^2,\qquad
 (K_*-\chi)^2\le\mathbb E(K-1)^2\,\mathbb E C^2<.082\cdot.35<.17^2.
\]
Likewise $H_*^2\le\mathbb E H^2\,\mathbb E C^2$ and
$2D_+\le\sqrt{\mathbb E H^2\,\mathbb E K^2}+\mathbb E C^2$.
The sign of $D_-$ follows from $C^2\le HK$.
Applying the tilt, the gain minus information is bounded above by
$.0175\sum_i h_i^2$ plus the sum over $i$ of the following terms,
where $b'=b/(1-b^2)$,
\begin{align*}
 &-.3a^2-.329 b^2-(\alpha_i^2+\delta_i^2)/(4g)
   -\chi b\alpha_i +\tfrac12\mathbb E_\Pi Z_i^2,\\
 &\mathbb E_\Pi Z_i^2
  =.09 a^2\mathbb E H^2+(b')^2\mathbb E K^2+.6ab'\mathbb E C^2
   +2\alpha_i(.3 aH_*+b'K_*)+D_+\alpha_i^2+D_-\delta_i^2.
\end{align*}
Use $|b'-b|\le.0001|b|$ in the last expression, bounding
the mixed terms by $2|xy|\le x^2+y^2$ for this replacement only.
In the orthonormal sum and difference basis over sides, denote the
transformed $u,\alpha,\delta$ by $x,y,z$ in each mode. The resulting
upper bounds, before adding the $.0175$ remainder, are respectively
\[
 -.073x^2+.23|xy|-.437(y^2+z^2),\qquad
 -.178x^2+.40|xy|-.437(y^2+z^2).
\]
These follow from the bounds above, since the mixed coefficient in
the first mode is $.3H_*+K_*-\chi$, and in the second it is
$.3H_*-K_*+\chi$. Each form is at most $-.03(x^2+y^2+z^2)$
by the two-by-two determinant test. As
$\sum h_i^2\le1.70\sum_i(u_i^2+\alpha_i^2+\delta_i^2)$,
failure forces $u_i=\alpha_i=\delta_i=0$, hence
$\mathcal G=0$. Zero information gives the product on both sides.

For the opposite end, $u_i=\mathbb E x^1 x^2-q\ge-q>-.58$.
Suppose $u=u_i\ge1-10^{-6}$ and put $s=\sqrt{1-u^2}$.
Apply the exact split \eqref{eq:ray-split} with
$S=\mathcal S(-9/20)>.091$ by Theorem~\ref{thm:certpath}.
Denote by $\mathfrak b_i,\mathfrak b_j$ the label entropies of the
second site given the first and the fields on the two sides.
On side $i$ retain the term
$p\mathbb E[F_*^2(1-J^2)]/2$ of that split.
Here $J^2$ is the second activity and
$F_*=(X^2-u X^1)/s$. In particular when $J^1=1,J^2=0$,
$|F_*|\ge u x^1/s$.

On the opposite side $j$, write $W=(Y^2-uY^1)/s$ and
$W_*=W-b_* X^1-d_* F$ using the coefficients in \eqref{eq:ray-split}
and the orthonormal pair $X^1,F$ there. The diagonal cost dominates
$d_*^2/[2(1+\rho)]$. Its off-diagonal companion satisfies
\[
 \frac{(b_*-r c_*)^2}{2(1-r^2)}
 \ge \frac{\eta_* b_*^2}2
       -\frac{\eta_*r^2 c_*^2}{2(1-\eta_*(1-r^2))}
 \ge\frac{\eta_* b_*^2}2-.021,
 \qquad \eta_*=1/4 ,
\]
by $c_*^2\le\mathbb E Y^2<.64$. With $\|b_*X^1+d_*F\|_2^2
=b_*^2+d_*^2$, the two costs plus
$\mathbb E[W_*^2 J^2]/2$ dominate
$\mathbb E[W^2 J^2]/10-.021$ by completing a square.
When $J^1=0,J^2=1$, $W\ge u v^1/s$.

The two directions of disagreement have equal probabilities on
each side because the label marginals agree. Thus in bounding
$\mathfrak b_i$ minus the retained penalty, we can add $4$ on
the transition from active to inactive and subtract $4$ on its
reverse. The binary entropy inequality
$h(t)+ct\le\log(1+e^c)$ then bounds this difference by
\[
 (1-p)e^{-4}
 +\mathbb E\left[J^1\log\left(1+
        \exp\left(4-\frac{p u^2(x^1)^2}{2s^2}\right)\right)\right].
\]
On side $j$ reverse the signs of the two adjustments and obtain
the same bound for $\mathfrak b_j-\mathbb E[W^2 J^2]/10$ with
$p e^{-4}$ in the first term and $(1-J^1,v^1,1/5)$ in place of
$(J^1,x^1,p)$ in the expectation.

For a free truncated unit normal of location $a$ the density is at
most $1+(-a)_+$, by its mode and the formula for $m(a)$.
Hence the unconditional densities of the positive parts of
$x,v$ on $(0,\infty)$ are bounded, respectively, by
\[
 l\big(p+\sqrt{p\mathbb E A^2}\big)<.43,\qquad
 1-p+\tfrac12\big(\sqrt{\mathbb E B^2}-\nu\big)<.83 ,
\]
using $.334<p<.335$, $l<.475$, $\mathbb E A^2<.96$,
$\mathbb E B^2<1.17$ and $\nu>.76$.
Splitting at $\sqrt8$ and using the Gaussian tail bound on the
second part gives $\int_0^\infty\log(1+e^{4-t^2/2})\,dt<10$.
The split therefore gives
\[
 \mathcal I_1+\mathcal I_2-\mathcal G
 \ge S-.021-e^{-4}-10(s/u)(.43/\sqrt p+.83\sqrt5)>0 ,
\]
a contradiction.
\end{proof}

\subsection{An exact compact maximum and a finite-cover criterion}
Let $\mathcal B(L)$ be the single-side entropy conjugate of Section~\ref{sec:fixed} for the four moments of $(X,T)$ against its second copy.
Thus it is the supremum of
$\mathbb E (X^1,T^1)L(X^2,T^2)^\top-\mathcal I$
over all couplings with the specified conditional marginals.

\begin{proposition}\label{prop:four4}
The remaining lower test is equivalent to a strict negative maximum
over the four real coordinates $(u_1,u_2,p_+,p_-)$ subject to
\eqref{eq:cuts4}, $|p_+|\le3.1$, $|p_-|\le2$.
Use the following rule to evaluate the function being maximized.
In \eqref{eq:rotgain4} let
\[
 m_+=d_1-d_2,\quad m_-=w_1+w_2,\qquad
 n_+=d_1+d_2,\quad n_-=w_1-w_2 .
\]
Replace each $m_\pm^2$ by $2p_\pm m_\pm-p_\pm^2$ and each
$n_\pm^2$ by $2q_\pm n_\pm-q_\pm^2$. The resulting expression
is affine in $(t_i,z_i,w_i)$, say
$C_0+\sum_i(f_i t_i+g_i z_i+h_i w_i)$.
The value is
\begin{equation}\label{eq:outer4}
 \inf_{q_+,q_-,\ell_1,\ell_2\in\mathbb R}
 \left\{C_0+\sum_i\left[
 \mathcal B\!\begin{pmatrix}\ell_i&(g_i+h_i)/2\\
                         (g_i-h_i)/2& f_i\end{pmatrix}
       -\ell_i u_i\right]\right\}.
\end{equation}
In particular the inner optimization is convex and permits an
independent choice of test multipliers on each box.
\end{proposition}
\begin{proof}
The positive squares equal the maxima of their affine replacements
since $|z_i|,|w_i|\le\sqrt V$ and $\chi<.525$.
For fixed outer parameters first optimize the partially linearized
gain minus information over the two compact moment sets of Section~\ref{sec:fixed},
keeping the negative squares and enforcing the two overlaps.
To justify \eqref{eq:outer4}, allow the two actual overlaps to
vary while freezing all coefficients, and allow two additive
translations of $n_+,n_-$ in the negative squares. The optimum
as a function of the two actual overlaps and two translations
is concave and upper semicontinuous by compactness of the feasible
moment sets and lower semicontinuity of information. It is proper
by the independent couplings. Recover its value at the requested
overlaps and zero translations as the infimum of affine majorants.
Optimizing the translations in the conjugate gives the two
quadratic tangent costs with parameters $q_\pm$.
The overlap multipliers give $\ell_i$, leaving two unrestricted
single-side conjugates. This proves exactness including infeasible
overlaps and boundary points at which multipliers can diverge.
For fixed finite multipliers the displayed objective is continuous,
since the moments are bounded. Its infimum is upper semicontinuous,
so the outer maximum is attained. Theorem~\ref{thm:strip4}
removes only cases already controlled, proving the claim.
\end{proof}

There is a finite certificate format here. For quantized
$D=(X,T)^\top$ with root-mean-square error $\varepsilon$ per site,
the error in $\mathcal B(L)$ is at most
$\|L\|_{\rm op}\varepsilon(2\sqrt{1+V}+\varepsilon)$.
At each field use the finite table dual in Section~\ref{sec:fixed} with the actual
conditional cell probabilities. One can take the pointwise minimum
over a finite list of rational potential pairs, starting with zero.
Increasing the list to all such pairs converges by dominated
convergence for bounded quantization. Thus a negative maximum
would admit a finite family of strict box bounds, by continuity
at fixed test data and compactness. Conversely such a cover would
prove the lower test. The distinction between a partial and a
complete cover will matter in the next section. In particular,
discarding the negative squares can cost strictness, and fixing
$p_-=0$ would silently remove an orientation of asymmetric
couplings.

\section{The asymmetric lower comparison on a strip and a finite grid}\label{sec:low5}

The four-variable formulation separates the two orientations
of the mixed moments. We use it to bound \eqref{eq:outer4}
from above on a larger strip, including all
orientations of the two conditional couplings. The method spends part of
the quadratic cost of the two outer multipliers to control the growth of
a log moment generating function in each orientation separately.

\begin{proposition}[Computer assisted]\label{prop:low5}
In \eqref{eq:outer4}, put $e=\max(|u_1|,|u_2|)$. For $0<e\le1/50$ the
feasible inner choices $q_+=q_-=0$, $\ell_i=.3u_i$ give an upper
bound $-.08e^2$, uniformly in both real outer multipliers.
\end{proposition}

\paragraph{Reduction to a scalar tilt.}
Use the law of Section~\ref{sec:entropy4} with $D=1$, $k=.45\chi$, $X=x-\mathbb E_z x$,
$Y=\mathbb E_z v-v$ for slack $v=\nu-y$, and $T=Y+kX$.
Write $\zeta=\mathbb E XY=\chi-k$, $p$ for activity probability,
and $q=\mathbb E(\mathbb E_z x)^2$.
The subscript $z$ fixes both fields. Set
\[
 H=\mathbb E_z X^2,\quad C=\mathbb E_z XT,\quad K=\mathbb E_z T^2,\qquad
 V=\mathbb E K,\quad \chi=\mathbb E C,
\]
\[
 A_\pm=\frac{1\pm u_1u_2}{(1-u_1^2)(1-u_2^2)},\quad
 A_*=\max(A_+,A_-),\quad \kappa=9/29 .
\]
In products below $X_1,X_2$ denote copies on \emph{one} side.
For $a=u_i$, $b=u_{3-i}$ and $f=b/(1-b^2)$ let
\begin{align*}
 Z(g)&=.3a X_1 X_2+ fT_1 T_2+gX_1 T_2,\\
 B(g)&=\mathbb E_{z,1}\log\mathbb E_{2\mid z}\exp Z(g),\\
 F(g)&= B(g)-\chi b g-\frac{g^2}{4\kappa A_*}.
\end{align*}
The conditional exponential inequality bounds the entropy conjugate
for this directed test by $B(g)$. Its reverse has the same bound.
With $q_\pm=0$ the two coefficients of the symmetric and antisymmetric
mixed moments in Proposition~\ref{prop:four4} are
$g_i=(-1)^{i+1}\kappa A_+p_+$ and $h_i=\kappa A_-p_-$.
Average the directed test at $g_i+h_i$ with the reversed test at
$g_i-h_i$. The sum over both sides of the averaged quadratic costs is
\[
 \frac{\kappa}{2A_*}(A_+^2p_+^2+A_-^2p_-^2)
 \le \frac{\kappa}{2}(A_+p_+^2+A_-p_-^2).
\]
Consequently an upper bound on the indicated feasible dual is
\begin{equation}\label{eq:dir5}
 \sum_{i=1}^2\big[-\tfrac12\log(1-b^2)-bfV-.3a^2+\sup_{g\in\mathbb R}F(g)\big].
\end{equation}
No coupling was symmetrized here.

\paragraph{A global curvature bound.}
The conditional variance estimate in the proof of Lemma~\ref{lem:subg4} applies after
tilting the second copy by $Z(g)$. Indeed the change in the coefficient
of $T_2$ is unrestricted in that estimate and the new value of $\beta$
is $\beta_0+\xi X_1$ with $\beta_0=h/k$ and
$\xi=.3a/k$, $|\xi|<.026$. Hence
\[
 B''(g)\le\mathbb E X_1^2\left(1.2+.1\beta^2+
 16\beta^2\mathbf1_{\{|\beta|>6\}}\right)<1.55 .
\]
The Gaussian ray formula gives finite log normalizers of at most
quadratic growth in the fields and copy one for fixed coefficients.
The displayed integrable estimate justifies differentiation, using
convexity and finite secants for the first derivative.
Here are details of the last bound. The moment certificate below gives
$\mathbb E X^4<10$ and $\mathbb E X^8<25000$.
Since $\mathbb E H^2<1.65$ and
$\mathbb E\beta_0^4<1.57$, the $L^2$ norm of $X_1\beta$
is at most $(1.65\cdot1.57)^{1/4}+.026\sqrt{10}<1.36$.
The centered Gaussian $\beta_0$ has standard deviation below $.85$.
The probability of $|\beta_0|>5.2$ is less than $1.1\cdot10^{-9}$
and its fourth moment there is less than $8.2\cdot10^{-7}$ by Gaussian
integration by parts. On the complementary event $|\beta|>6$ requires
$|X_1|>30$. Thus $\mathbb E X_1^2\beta^2\mathbf1_{\{|\beta|>6\}}$ is at most
\[
 2\sqrt{10\cdot8.2\cdot10^{-7}}+
 2(.026)^2\sqrt{25000\cdot1.1\cdot10^{-9}}
 +50000\big(5.2^2/30^6+.026^2/30^4\big)<.008.
\]
Since $1/(2\kappa A_*)>1.60$, $F$ is strictly concave on the entire
real line. This permits a local computation to cover unbounded $g$.

\paragraph{Enclosing the local log normalizer.}
Use $U=.3X^2+T^2$, $M_j=\mathbb E_z X^jT^{3-j}$,
$Q_R=\mathbb E_z R^4\exp(.02U)$ for $R=X,T$.
In addition to the inputs of Section~\ref{sec:entropy4} we use
\begin{gather*}
 .713<\mathbb E HC<.740,\quad .394<\mathbb E KC<.410,\quad
 \mathbb E HK<.715,\\
 \|M_j\|_2\le m_j,\quad(m_0,m_1,m_2,m_3)=(.6,.35,1,2.6),\\
 \mathbb E Q_X^2<4.1^4,\quad
 \mathbb E Q_T^2<2.2^4,\quad\mathbb E Q_XQ_T<2.2^4.
\end{gather*}
For $\alpha=a/e,\ \beta'=b/e,\ z'=|g|/e\le .80$ put
$x=.3|\alpha|,\ y=1.001|\beta'|$. Define
\begin{align*}
 P_3&=\sum_{i+j\le3}\binom3i\binom{3-i}j
     x^i y^{3-i-j}(z')^j m_i m_{i+j},\\
 P_4&=(4.1x+2.2y+2.2z')^4,\qquad
 E_+=P_3/300+P_4/60000,\qquad E_-=P_3/300+P_4/7500.
\end{align*}
Then, with conditionally independent copies,
\[
 -E_-\le \big(B(g)-\tfrac12\mathbb E Z(g)^2\big)/e^2\le E_+.
\]
Indeed $|\mathbb E Z^3|\le e^3P_3$ by expansion and Cauchy--Schwarz.
On $(\sqrt{.3}X,T)$ the normalized bilinear coefficient matrix
is bounded entrywise in absolute value by the upper triangular matrix
with both diagonals $1.001$ and upper entry $.80/\sqrt{.3}$.
Its operator norm is
$\sqrt{1.001^2+.80^2/1.2}+.80/\sqrt{1.2}<2$.
Thus $|Z|\le 2e\sqrt{U_1U_2}\le.02(U_1+U_2)$.
Minkowski with weight $\exp(.02(U_1+U_2))$ gives
$\mathbb E Z^4 e^{|Z|}\le e^4P_4$.
For the upper estimate use the exponential series through degree three
and $\log t\le t-1$. For the lower estimate fix fields and the first
copy and set $L=\mathbb E_2 Z^2/2+\mathbb E_2 Z^3/6$,
$w=(\mathbb E_2 Z^4)^{1/4}$. The conditional log normalizer is at
least $L-w^4/3$. For $L\le0$ this follows from centering. For
$L>0$, $w\le1.6$ use
$\log(1+L)\ge L-L^2/2$ and
$L\le w^2/2+w^3/6$. For $w>1.6$ this last upper bound is below
$w^4/3$.

\paragraph{Finite rational maximization.}
The part of \eqref{eq:dir5} on one side, divided by $e^2$ and before
taking the supremum, is at most
\[
 P(\alpha,\beta')+L_0 z'-.447(z')^2+E_+,
\]
where
\begin{align*}
 P(\alpha,\beta')&=-.225\alpha^2+.047(\beta')^2+
 .105\alpha\beta'+.001|\alpha\beta'|,\\
 L_0&=|.218\alpha-.122\beta'|+.006|\alpha|+.010|\beta'|.
\end{align*}
Indeed the quadratic term $\mathbb E Z^2/2$ has linear coefficient in
$g$ equal to $.3a\,\mathbb E HC+f\,\mathbb E KC$ and second derivative
$\mathbb E HK$. Use
$1/(4\kappa A_*)-\mathbb E HK/2>.447$,
$1\le f/b\le1.001$ by continuous extension, the bounds in Section~\ref{sec:entropy4} on
$\mathbb E H^2,\mathbb E K^2,\mathbb E C^2$ and
$-\log(1-b^2)\le b^2/(1-b^2)$.
For each sign the difference
$(F(\pm.80e)-F(\pm.30e))/e^2$ is at most
\[
 .50L_0-.447(.80^2-.30^2)+E_+(.80)+E_-(.30)-P_3(.30)/150.
\]
In this difference compare the cubic terms directly. Each monomial
has the same sign at both arguments, so the upper bound on the
cubic difference uses $P_3(.80)-P_3(.30)$ in place of their sum.
The resulting expression is convex in each normalized overlap separately. It is below
$-.007$ on the vertices, so strict concavity of $F$ justifies restricting
its supremum to the indicated interval.

By interchange of sides and simultaneous change of signs it suffices
to check $\alpha=1$ and $-1\le\beta'\le1$, with the two arguments
exchanged on side two. Use mesh $1/50$ on this interval and on
$0\le z'\le.80$ separately for each side. Code \texttt{quad.py}
gives a sum below $-.093$ at all grid points, maximizing each side
over its own tilt. Between grid points the error in linear interpolation
is bounded above by $(.225+2\cdot.447)(.02)^2/4$ in the sum; \texttt{quad.py} also checks that this margin keeps the sum below $-.08e^2$.
Indeed in each variable all other nonaffine terms are convex, and
each negative quadratic with coefficient $-c$ costs at most
$c(.02)^2/4$. This proves Proposition~\ref{prop:low5}.

\paragraph{Moment certificate and arithmetic.}
We give details because the second derivative bound must hold
\emph{after} the field shift depending on the first site.
Write $s=\sqrt q$, $\mu=\lambda t^2$ and use independent standard
normals $z_1,z_2$ for the fields
\[
 c=sz_1,\qquad h=(r\eta/s)z_1+
 (\mu-(r\eta/s)^2)^{1/2}z_2,\qquad
 B=\nu-c,\quad A=(h-kB)/l,\quad l^2=\lambda+k^2 .
\]
For $F_j(x)=\int_0^\infty y^j e^{xy-y^2/2}\,dy$ the normalizing
constant is $(\sqrt p/l)F_0(A)+F_0(B)$. Raw positive-ray moments
are given by replacing $F_0(A)$ by $F_j(A)l^{-j}$ in the first
summand and dividing by that constant. Use the other summand for
slack. Mixed raw moments of strictly positive powers vanish.
Thus all unweighted moments require only arithmetic and $F_j$,
$j\le8$. For the exponential weight on each ray the exponent is
still quadratic. Absorb its constant term, divide the shifted
argument by the square root of the new precision, and evaluate
the fourth-degree polynomial by the same formula.

The code encloses the isolated root rectangle at $-9/20$ throughout. On
$[-10,10]^2$ it sums interval ranges times area on squares of side
$1/512$, including the Gaussian field density. Its $X^8$ row
uses the upper bound $\mathbb E_z x^8+(\mathbb E_z x)^8$.
All $F_j$ are increasing, so round arguments out to the grid
of step $1/2048$ on $[-11,11]$. The table generator uses exact
integers at scale $10^{150}$, starting the even and odd series for
$F_0$ at $\sqrt{\pi/2}$ and $x$, multiplying the degree-$i$
term by $x^2/(i+2)$ at each step. It encloses $\pi$ by Machin's
formula and consecutive alternating sums. After 501 terms of
each parity twice the next magnitude bounds the corresponding
tail. Apply $F_1=1+xF_0$ and
$F_{j+1}=xF_j+jF_{j-1}$. The code checks each interval has width
below $10^{-16}$ times its lower endpoint before storing the
rounded midpoint.

The replay assumes IEEE binary64, round to nearest, correctly rounded
basic operations, square roots, conversion of integer ratios and
decimal literals. Each interval endpoint is padded by
$2^{-50}$ times its magnitude plus $10^{-292}$, including table
reads. The sole further transcendental is the exponential. For
$|t|<200$ evaluate the degree-19 Taylor polynomial at $t/512$ by
nested multiplication, then square nine times. The Taylor error is
below $10^{-24}$, the sum of absolute terms below $1.5$, and fewer
than 60 arithmetic operations before squaring give absolute
roundoff below $1.1\cdot10^{-14}$. The value before squaring exceeds
$.67$, so propagating relative errors through the nine squares
is covered by the relative padding $10^{-10}$.

To bound all omitted tails let $R=\|(z_1,z_2)\|\ge10$. The root
interval gives $|A|\le.64R$ and $|B|\le.84R$. At either label
couple the free standardized magnitude to be at most its positive
location plus $|N|$ for an independent standard normal $N$, using
the truncated-normal tail inequality in Section~\ref{sec:entropy4}. Consequently
\[
 |X|\le1.55R+2.12|N|,\qquad |Y|\le.92R+|N|,
 \qquad |T|\le1.29R+1.51|N|.
\]
Here centering a nonnegative variable costs at most the maximum of
its raw value and mean. Squaring yields
$.04U\le.18R^2+.32N^2$.
By Jensen each omitted contribution for a product of two weighted
fourth moments is bounded by
\[
 128\int_{10}^\infty r e^{-.32r^2}
 \left[\frac{1.55^8r^8}{.6}+\frac{105(2.12)^8}{.6^9}\right]\,dr<.017.
\]
This uses the eighth power of the larger magnitude and the two
Gaussian moments. The same argument without exponential weights
bounds the remaining tails by $10^{-8}$, including the two
summands in the upper enclosure of the eighth moment. Both
integrals follow by four integrations by parts. The log
\texttt{moments512.log} gives the finite-square intervals before these
tail additions.

\subsection{Extreme overlaps}
Two further exclusions use no restriction on the other overlap.
First, for raw strategy amplitudes on one side let
$P_z(t)=\Pr_z(x\ge t)$. Layer integration for any coupling gives
\[
 q+u_i=\mathbb E x_1x_2\ \ge\
 \int_0^\infty\!\!\int_0^\infty\!
 \mathbb E\,(P_z(t)+P_z(w)-1)_+\,dt\,dw>.07977 .
\]
For $t>0$ the conditional tail is
\[
 P_z(t)=\frac{(\sqrt p/l)\exp(A lt-(lt)^2/2)F_0(A-lt)}
 {(\sqrt p/l)F_0(A)+F_0(B)} .
\]
It increases with $A$ by exponential tilting of the active magnitude,
decreases with $B$, and decreases with the standardized threshold
$lt$ at fixed other arguments. The calculation in
\texttt{marginal.cpp} integrates on the field square $[-4,4]^2$
of mesh $1/64$ and uses right endpoints of width $1/32$ on
$[0,9]^2$ for the tail integral. Omissions are nonnegative.
On each row only an initial segment of the second threshold grid
is needed, as any omitted positive term would improve the bound.
Thus $u_i\le-.494$ is infeasible since $q<.573$.

Second, $u_i\ge.9998$ gives a strict gap. We detail the improvement
to the endpoint argument of Theorem~\ref{thm:strip4}. The unconditional densities on the
open rays for $x,v$ have respective upper bounds
\[
 \Delta_x=\mathbb E\frac{\sqrt p\,e^{A_+^2/2}}{Z}<.145,\qquad
 \Delta_v=\mathbb E\frac{e^{B_+^2/2}}{Z}<.365 ,
\]
where $Z$ is the one-site normalizer and the plus sign here means
positive part of a scalar. The same program uses mesh $1/128$ on
$[-8,8]^2$. Outside, the conditional maxima are at most
$l(1+|A|)$ and $1+|B|$ by the truncated normal bound of Section~\ref{sec:entropy4}.
Cauchy--Schwarz with $\Pr(R>8)=e^{-32}$ adds less than $10^{-6}$.

Write $u=u_i$, $s=\sqrt{1-u^2}$. In the exact entropy split \eqref{eq:ray-split}, retain on side $i$ the penalty
$pF_*^2(1-J_2)/2$ in expectation, where
$F_*=(X_2-uX_1)/s$ and $J$ indicates activity. On the transition
$1\to0$ we have $|F_*|\ge u x_1/s$. On the opposite side $j$
let $W=(Y_2-uY_1)/s$ and use the split's orthonormal variables
$X_1,F$ with coefficients $b_*,d_*$ in
$W_*=W-b_*X_1-d_*F$. The off-diagonal cost involving $b_*$
dominates
\[
 \frac{b_*^2}6-\frac{r^2(.557)}{6(1-(1-r^2)/3)}
 \ge b_*^2/6-.026 .
\]
Indeed complete the square in $(b_*-r c_*)^2/(2(1-r^2))$
and use $c_*^2\le\mathbb E Y^2-\zeta^2<.557$ by orthogonality.
The diagonal cost is at least $d_*^2/(2(1+|r|))$.
Adding $\mathbb E W_*^2J_2/2$ yields at least
$\mathbb E W^2J_2/8-.026$. On the transition $0\to1$ we have
$W\ge u v_1/s$.

The two transition probabilities on each side are equal. Apply
the binary bound $h(t)+ct\le\log(1+e^c)$ as in the proof of
Theorem~\ref{thm:strip4}, with opposite
offsets $\pm3.5$ on side $i$ and $\pm2$ on side $j$, positive
on the penalized transitions. With
$H(q)=\int_0^\infty\log(1+e^{q-t^2/2})\,dt$ we obtain
\[
 \mathcal I_1+\mathcal I_2-\mathcal G
 \ \ge\ S-.026-(1-p)e^{-3.5}-pe^{-2}
 -\frac{s}{u}\left(\frac{.145}{\sqrt p}H(3.5)+.730H(2)\right)>0.
\]
Use $S>.19785$ proved below in Proposition~\ref{up:box} and
$H(q)\le2q\sqrt{2q}/3+3/\sqrt{2q}$ for $q>0$.
The last inequality follows by integrating the positive part
of $q-t^2/2$ and bounding the error by $e^{-|q-t^2/2|}$,
using linear lower bounds on the absolute exponent on either
side of $\sqrt{2q}$. The partial maximization over couplings at
fixed overlaps in Proposition~\ref{prop:four4} transfers this strict gap to \eqref{eq:outer4}.

\subsection{Bounds on the remaining four coordinates}

Use $q_\pm=0$ in \eqref{eq:outer4}. For the first bound take $\ell_i=0$. Set $g_i,h_i$ as in the
directed test above. The following two enclosures each sum their
side contributions and subtract
$\kappa(A_+p_+^2+A_-p_-^2)/2$ once. For the first, use
\begin{align*}
 &-\tfrac12\log(1-b^2)-bfV+.556 f^2\\
 &\qquad +(\mathcal C f-\chi b)g_i+.685(g_i^2+h_i^2),
 \qquad .628\le\mathcal C\le.706 .
\end{align*}
Indeed the tilted variance majorant $D$ from Lemma~\ref{lem:subg4} gives the directed
log-normalizer bound $\mathbb E D(fT_1+gX_1)^2/2$.
Here $\mathbb E DK<1.112$, $\mathbb E DH<1.37$,
$\mathcal C=\mathbb E DC\in[.628,.706]$ by the bounds of Section~\ref{sec:entropy4},
Cauchy--Schwarz and $C=kH+(\mathbb E_z x)(\mathbb E_z v)\ge0$.
Averaging the two orientations gives the formula.

For the second enclosure, a fixed-overlap bound requires care
because the entropy conjugate in \eqref{eq:outer4} allows the \emph{actual}
overlap to vary. We describe below the supporting inner
multipliers for this estimate.
For a trial actual overlap $v$ define
\[
 L(v)=\chi(v-b)-.746\sqrt{1-v^2},\quad
 U(v)=\min\{\chi(v-b)+.746\sqrt{1-v^2},\ \zeta+kv-\chi b\}.
\]
Each directed mixed moment less $\chi b$ is between these functions.
Indeed project $T_2$ off $X_2$ and $X_1$ off $X_2$, using
$\sqrt{V-\chi^2}<.746$, or reverse copies. Also
$\mathbb E X_1T_2=\zeta+kv-\mathbb E x_1v_2$ with slack $v_2\ge0$.
For a scalar $c$ use
$D_c(v)=cU(v)$ for $c\ge0$ and $D_c(v)=cL(v)$ otherwise.
This is concave in $v$. Use the side enclosure
\[
 -\tfrac12\log(1-b^2)+V\,\frac{|b|}{1+|b|}
    +\tfrac12\big[D_{g_i+h_i}(a)+D_{g_i-h_i}(a)\big].
\]
Choose $\ell_i$ to be the negative of any supporting slope at $a$
of the half sum. This cancels the linear dependence on the actual
overlap after majorization. At a tie either active branch supplies
a slope. The score term uses $|t_i|\le V$ and entropy is nonnegative.
The implementation bounds the value at $a$, so no slope needs to be
rounded. Both sets of choices may depend on the outer point within
a box.

\paragraph{Stress test of the inner choices.}
The all-zero inner choice itself fails at the admissible point
$a=b=u=10^{-7}$, $p_+=p_-=0$. Clip $T$ to $[-50,50]$ and
conditionally center the result to get $R$. In the unconstrained
conjugate on each side use the density $1+u R_1R_2$ relative to
conditional independence. This preserves both field-site marginals
and lies in $[.999,1.001]$. Write $D_z=\mathbb E_z R^2$.
Since clipping is increasing and $1$-Lipschitz,
$\mathbb E_z TR\ge D_z$ by differencing independent copies.
Moreover $\mathbb E T^4\le\|Q_T\|_2<4.84$ gives
$\mathbb E D_z\ge V-2\mathbb E T^4/50^2>.826$ by bounding both
the raw second-moment loss and the squared conditional centering
shift. Taylor's inequality for $x\log x$ bounds information by
$u^2\mathbb E D_z^2/(2\cdot.999)$. Hence the unoptimized dual per
side, divided by $u^2$, is at least
\[
 \tfrac12-\frac{.831}{1-u^2}
 +\left(1-\frac{1}{2\cdot.999}\right)(.826)^2>0 .
\]
The overlap in the unconstrained conjugate is free. This witness
rejects only the all-zero choice. Proposition~\ref{prop:low5}
certifies strict negativity at this same point after choosing
the overlap multipliers.

\paragraph{What the rectangular grid establishes.}
The file \texttt{boxes.cpp} uses interval arithmetic as above.
It encloses the logarithm by dyadic rescaling and 17 odd terms of
the inverse hyperbolic tangent series with argument below $.21$
in magnitude and error below $10^{-18}$.
The equivalent grid after side interchange and simultaneous copy
reversal has $2{,}193{,}560$ representative boxes. The first
test removes $145{,}242$ and the second a further $551{,}939$.
The remaining $1{,}496{,}379$ are listed in
\texttt{unresolved.csv}, with adjacent last-coordinate intervals
merged. Each row gives closed pairs of endpoints for $u_1,u_2$
divided by $10^4$, then $p_+,|p_-|$ divided by $10$. Include
both signs of $p_-$ and the image
$(u_1,u_2,p_+)\mapsto(u_2,u_1,-p_+)$.
Shared boundaries can occur in several boxes. This list records the limits of the two elementary tests. A nonnegative upper enclosure is not a feasible violating coupling. The proof of \cite[Theorem~5.4]{exact} uses a different covering, with a separate bound on each unordered pair of nodes; the two covers have different coordinates and counts.

The companion \cite{exact} proves the strict information comparison for all nonzero cross moments at interior overlaps: near zero overlaps by Proposition~\ref{prop:four4} and Proposition~\ref{prop:low5}, at extreme overlaps by the exclusions of Section~\ref{sec:low5}, and elsewhere by its finite comparison. Proposition~\ref{prop:branchlower} then applies at the certified root, with the same untruncated law and identical underlying noise. That proposition uses the two-field bounded approximations and the strict transfer and central tests of the computer-assisted Proposition~\ref{prop:branchcenter} and Theorem~\ref{thm:certpath}; its proof uses the spectral bound of Lemma~\ref{lem:Kspec} and the continuation in the proof of Theorem~\ref{thm:hardpair}. Section~\ref{fixed:sec} gives the resulting count. Thus the retained boxes describe only the resolution of the rectangular calculation.

\section{A quantitative exclusion for the tower at \texorpdfstring{$r=-9/20$}{r = -9/20}}
\label{up:section}
For the upper bound we return to the two admissible kernels and
the functional $\mathcal F_r$ of Theorem~\ref{th:tower}. The argument
below is independent of the lower comparison. Write $F=\mathcal F_r$, $S=\mathcal S(-9/20)$ on the
certified stationary branch, and $j=3-i$. The raw variables are
\[
 s_i=(1+\|m_i\|_2^2)^{-1/2},\quad
 X_i=s_i x_i,\qquad Y_i=s_j y_i,\qquad t_i=s_j b_i .
\]
Thus $X_iY_i=t_iX_i$, $\mathbb E X_i^2\le1$ and
$\mathbb P(J_i=1)=P$ on both sides. Use $F_K$ for the successive
objectives in the proof of Proposition~\ref{prop:towmax}, so
$F_0\ge F_1\ge\cdots\to F$. The starting entropy $F_0$ uses
unconditional raw rays. In particular, even if a second moment
was lost in passage to a limiting law, the upper estimate below applies.

\begin{proposition}[Computer assisted]\label{up:box}
Every admissible pair satisfies $F\le F_0<.202618$.
If $F\ge S$, then, writing $u=(t_1+t_2)/2$ and $w=(t_1-t_2)/2$,
\[
 .298<P<.403,\qquad .45<u<.714,\qquad |w|<.102 .
\]
In particular the two raw ties belong to $(.348,.816)$.
There is also the loss bound
\begin{equation}\label{up:budget}
 F_0-F+(.36+.34P)w^2+
 \sum_i\left[(1-P)D_i^-+\tfrac P4 D_i^+\right]<.004768 ,
\end{equation}
where $D_i^-$ is the divergence of the inactive score law from
the standard normal conditioned below $t_i$. The active loss $D_i^+$
is defined below and includes any strategy second moment deficit.
\end{proposition}

\begin{proof}
We use $S>.19785$, a consequence of the computer-assisted enclosures of Sections~\ref{sec:scalarbranch} and~\ref{sec:certpath}.
Start with $\mathcal S(0)>.27724911574$ from the scalar root
enclosure in Section~\ref{sec:scalarbranch}, with the outward
allowance described in Section~\ref{sec:entropy4}. This uses no
counting assumption. On a continuation
panel $[l,l+h]\subset[-.45,0]$ with upper bounds $A,B$ for
$\mathcal S',\mathcal S''$, respectively, subtract at most
$hA+h^2B/2$ to move from right to left. The 28 panels of Section~\ref{sec:certpath},
using the upper endpoints in the \texttt{D} lines of
\texttt{results/branch.txt} with $10^{-6}$ added to each for
printing, give $S>.197853504115$. The continuation code encloses both
derivatives throughout each panel.

\paragraph{The active comparison.}
Let $R_i$ be the law of $U_i=\sqrt P X_i$ given activity and
$a_i=\mathbb E_{R_i} U_i$. Then $\mathbb E_{R_i}U_i^2\le1$ and
$0<a_i\le1$. For a tilt $d$ define
\[
 C(d)=\min_{\ell\ge0}\left\{\log Z(d,\ell)+(\ell-1)/2\right\},
 \quad Z(d,\ell)=\sqrt{2/\pi}\int_0^\infty
                        e^{dx-\ell x^2/2}\,dx .
\]
Use only finite integrals. Let $Q_d$ be the normalized law at the
minimizing precision $\ell(d)$. This precision is zero for
$d\le-\sqrt2$ and otherwise uniquely sets the second moment to
one, by monotonicity. The function $C$ is differentiable with
$C'=\mathbb E_{Q_d}X$, including at $-\sqrt2$ by continuity.
On the exponential part $C''=1/d^2\le1/2$. Elsewhere differentiation
gives
\[
 C''=\operatorname{Var}X-
 \frac{\operatorname{Cov}(X,X^2)^2}{\operatorname{Var}(X^2)}
 \le\operatorname{Var}X\le1/2 .
\]
Indeed, the law of $X-z$ given $X>z$ has linear tilt $d-\ell z$,
so its mean is at most $\mathbb E X$. Integration in $z\ge0$ gives
$\mathbb E X^2/2\le(\mathbb E X)^2$.

Fix $k=9/11$, $b=9/29$ and
\[
 T=.576362147012,\qquad A=.787827901336,\quad
 d=-kAT^2,\quad g=T(1+kA^2).
\]
Relative to the entropy of a standard half-normal, the active
entropy difference is $C(d)-d a_i-D_i^+$, where
\[
 D_i^+=D_{\rm KL}(R_i\Vert Q_d)+
          \ell(d)(1-\mathbb E_{R_i}U_i^2)/2
 \ \ge\ (a_i-C'(d))^2.
\]
To see the inequality, compare the same entropy at tilt $d+v$,
drop its nonnegative loss and use
$C(d+v)\le C(d)+C'(d)v+v^2/4$, then optimize in $v$.
We use $|C'(d)-A|<10^{-9}$ and
$C(d)-dA-Tg/2+2\cdot10^{-9}<-.25153594$.

\paragraph{A global quadratic bound.}
Let $H$ denote binary entropy. With $\mathcal A_r$ the quadratic
form of Section~\ref{sec:tower}, the raw identity is
\begin{align*}
 F_0={}&2H(P)+\sum_i\left[(1-P)(\log\Phi(t_i)-D_i^-)
  +P\left(-\log2+C(d)-d a_i-D_i^+-t_i^2/2\right)\right]\\
 &\qquad+P\mathcal A_r(a_1t_1,a_2t_2).
\end{align*}
It follows directly by substituting the two entropy differences
in $F_0$, using the change of scale by $\sqrt P$ on the active ray.
Set $x_i'=t_i-T$, $v_i=a_i-A$, $h_i=a_it_i-AT$ and
$B_D(t)=-.25153594-g(t-T)-D(t-T)^2/2$.
After reserving a quarter of each $D_i^+$, expand the quadratic
around $AT$. Its Hessian has eigenvalues $-k,b$ in the symmetric
and antisymmetric directions. The linear terms in $v_i$ cancel.
The remaining quadratic cost, with factor $P/2$ outside, is at least
\begin{equation}\label{up:q}
 Q=\sum_i[(x_i')^2+2kATx_i'v_i+\tfrac32 v_i^2]
          +2k\bar h^2-2b(\Delta h)^2 ,
\end{equation}
where the bar is the half sum and $\Delta$ the half difference.
The $2\cdot10^{-9}$ allowance above covers replacing $C'(d)$ by $A$.
Since $h_i=a_i x_i'+T v_i$, bounding the last two terms below by
$-b\sum_i h_i^2$ gives $Q\ge.65\sum_i(x_i')^2$. In fact
\[
 1-ba_i^2-\frac{(kAT-ba_iT)^2}{3/2-bT^2}>.65
\]
by concavity and the two endpoints $a_i=0,1$. Thus
\begin{align}
 F_0+\mathcal D
 &\le\sum_i\left[H(P)+(1-P)\log\Phi(t_i)
               +P(B_{.65}(t_i)-\log2)\right]
 \le\sum_i V_{.65,0}(t_i),\label{up:sep}\\
 \mathcal D&=\sum_i[(1-P)D_i^-+P D_i^+/4],\qquad
 V_{D,L}(x)=\log\left(\Phi(x)+e^{B_D(x)+L}/2\right).\nonumber
\end{align}
The last step maximizes the two terms separately in $P$.
On the whole real line $V_{.65,0}$ increases then decreases, with
maximum below $.101309$. At $.30,.89$ the values are each below
$.19785-.101309$ and the maximum lies between these points.
This proves the first bound and restricts both ties to $(.30,.89)$
when $F\ge S$. No assumption on the original signs was needed.

\paragraph{Using the symmetric direction.}
On the restricted interval
\[
 Q\ge 2(1.05)(u-T)^2+2(.70)w^2 .
\]
For a short certificate let $H_*=\operatorname{diag}(k,-b)$,
$L_*=\left(\begin{smallmatrix}u&w\\ w&u\end{smallmatrix}\right)$,
$c=kAT$. In half sums and half differences, $h$ equals
$A x'+L_*v$. The assertion follows from positivity of
\[
 \begin{pmatrix}
 I+A^2H_*-\operatorname{diag}(1.05,.70)&cI+A H_*L_*\\
 cI+A L_*H_*&\frac32 I+L_*H_*L_*
 \end{pmatrix}.
\]
Check the sixteen grid corners $t_1,t_2\in\{.3,.5,.7,.9\}$
after subtracting $(k/100)I$ in the lower right block.
For intermediate points, round each $t_i$ randomly to adjacent
grid values preserving its mean. The expected quadratic block
exceeds its value at the mean by at most $(k/100)I$ in matrix order,
since $H_*\preceq kI$ and the two rounding variances are at most
$.01$ in the original orthogonal basis. All other blocks are affine.

Also $-(\log\Phi)''\ge.36$ on $[.3,.9]$, by the formula
$R(x)(x+R(x))$ with $R=\varphi/\Phi$ decreasing, bounding the
two factors on intervals of length $.1$. Thus, for every $L$,
\[
 F_0+\mathcal D+(.36+.34P)w^2
 \le 2[V_{1.05,L}(u)-LP].
\]
For $L=0$ the maximum on $[.3,.9]$ is below $.101309$, attained
between $.45$ and $.714$, where both endpoint values are below
$.19785/2$. For $L=-.1,.1$ the respective maxima are below $.069037$
and $.139192$. These inequalities imply the stated range of $P$,
the loss estimate and then $|w|<.102$.

\paragraph{Verification details.}
For $y=g+D(x-T)>0$, the derivative of $V_{D,L}$ has the sign of
$\log(2\varphi(x))-B_D(x)-L-\log y$. This expression has derivative
$y-x-D/y$, negative on the ranges used. For $D=.65$ use
$(g-DT)^2<4(1-D)D^2$ after multiplying by $Dy$. For $D=1.05$
check the right endpoint $.9$. For $y\le0$ the derivative of $V$
is positive. The script \texttt{check\_upper.py} brackets the
three maximizing arguments near $.576362$, $.696482$ and $.476130$,
checks the rational matrix pivots and all scalar bounds, and can
compare the derivative inputs with the continuation log. It uses
rational intervals, Machin's identity, Taylor remainders and
$\ell(d)\in .831304522353\pm10^{-10}$ by the second moment test.
\end{proof}

\subsection{The first Gaussian exposure}
The loss in \eqref{up:budget} also constrains the joint law with a
Gaussian pair. Use the constant as the first axis in Section~\ref{sec:towmono}.
Write $Z_i$ and $\widehat Z_i$ for the two fresh coordinates of
correlation $r$, and $G_i=(Z_i,(\widehat Z_i-rZ_i)/\sqrt{1-r^2})$.
Define
\[
 \begin{aligned}
 \alpha_i&=\mathbb E X_i, &R_i&=\sqrt{1-\alpha_i^2},
 &H_i&=(X_i-\alpha_i)/R_i,\\
 \beta_i&=\mathbb E Y_i,& w_i&=\mathbb E H_iY_i,
 &\gamma_i&=\mathbb E H_i Z_i,\\
 \delta_i&=\mathbb E H_i\widehat Z_i=\beta_j/R_i,&
 c_i&=(\gamma_i-\alpha_j w_i)/R_j,&
 k_i&=(\delta_i-r\gamma_i)/\sqrt{1-r^2}.
 \end{aligned}
\]
The relation for $\delta_i$ uses the transpose observation. Set
$L_i=\operatorname{diag}(R_j,1)$ and
\[
 M_i=(\alpha_j(Y_i-\beta_i)+R_j c_i H_i,\ k_i H_i)^\top,
 \qquad U_i'=L_i^{-1}(G_i-M_i).
\]
Let $\Pi_i$ first draw a ray with activity $P$ from the two reference
laws of Proposition~\ref{up:box}, undoing the active rescaling, then
draw $G_i$ conditionally as $N(M_i,L_i^2)$.

\begin{corollary}[Computer assisted]\label{up:first}
If $F\ge S$ then, with $\Pi_i^0$ the true joint law of
$(X_i,Y_i,G_i)$, one has
\[
 \sum_i D_{\rm KL}(\Pi_i^0\Vert\Pi_i)<.019072,\qquad
 \sum_i\big(\operatorname{tr} A_i-2-\log\det A_i\big)<.009536,
 \qquad A_i=\mathbb E U_i'(U_i')^\top .
\]
In particular each total variation distance is below $.098$ and
$\sum_i k_i^4<.019072$. The matrices $A_i$ require only moments
through order two.
\end{corollary}
\begin{proof}
Write $d_i$ for the expected divergence of the actual posterior of
$G_i$ given the ray from $N(M_i,L_i^2)$. The one-step entropy bound
in \eqref{tow:mi} can retain this divergence. In detail, if $I_i$ is
the mutual information of $G_i$ with the ray, then
$2I_i=2d_i-2\log R_j+2-\mathbb E\|U_i'\|^2$. With
$W_i'=(Y_i-\alpha_j Z_i-\beta_i)/R_j$, expansion gives
\[
 2I_i=2d_i-2\log R_j+\mathbb E Y_i^2-\mathbb E(W_i')^2
       -\beta_i^2+(2-\mathbb E H_i^2)(c_i^2+k_i^2).
\]
Substitution in the paired rotation inequality \eqref{tow:rot} leaves
$F_0-F_1\ge\sum_i[d_i+(1-\mathbb E H_i^2)(c_i^2+k_i^2)/2]$.
In particular $\sum d_i\le F_0-F$. The chain rule now bounds the
joint divergences by $\sum_i[d_i+(1-P)D_i^-+P D_i^+]$.
Apply \eqref{up:budget} and Pinsker's inequality.

For the second assertion, $d_i$ dominates the divergence of the
unconditional innovation $U_i'$ from a standard Gaussian pair.
The latter is at least half the displayed trace cost, by the
Gaussian entropy bound. Projecting onto its second coordinate
gives the analogous scalar bound with second moment
$1-(2-\mathbb E H_i^2)k_i^2$. Use $\mathbb E H_i^2\le1$ and
$-x-\log(1-x)\ge x^2/2$ for $0\le x<1$.
\end{proof}

\subsection{Excluding singular residuals quantitatively}
\begin{corollary}[Computer assisted]\label{up:residual}
In Proposition~\ref{up:box} suppose $F\ge S$. Then
$s_i>1/4000$. After fixing the positive ties as in Proposition~\ref{dual:prop}, its residual condition satisfies
\[
 D_i-u_{m i}^2/q>.012
\]
on each side, computed with the stored second moment $1$ of the unit-norm strategy, as in Proposition~\ref{dual:prop}.
\end{corollary}
\begin{proof}
First $\mathbb E(y_j-g_j)^2<6$. Indeed the covariance correction
is nonpositive since the two within-field strategy--score covariances
average to nonnegative numbers and $r<0$. The conditional entropy
estimate of Section~\ref{sec:tower} gives, with $B=\mathbb E(y_j-g_j)^2$,
\[
 F\le 2H(P)-\tfrac12[B-(1-P)-(1-P)\log(B/(1-P))].
\]
Here one may bound the inactive within-label variance by $B$
in the logarithm. The right side is negative for $B\ge6$.
The same argument at $F_0$, with positive ties, gives
$\mathbb E Y_j^2<6$.

If $s_i\le1/4000$, predict activity on side $i$ when
$\mathbb E[X_i\mid\Omega_i]>.004$, and on side $j$ when
$t_j-\mathbb E[Y_j\mid\Omega_j]<.0075$.
The sum of error probabilities is at most
\[
 \mathbb P(0<X_i\le.008)+\mathbb P(0<t_j-Y_j\le.015)
 +4s_i^2(.008^{-2}+6\cdot.015^{-2}).
\]
Indeed the mean square prediction errors of the two continuous
variables are at most $s_i^2$ and $6s_i^2$, respectively. Under
the reference laws in Proposition~\ref{up:box} the respective
conditional densities of positive strategy and positive slack are
bounded by $.64$. For the former, $Q_d$ has decreasing density
starting below one, and $\sqrt P<.64$. For the latter use
$\varphi(0)/\Phi(.348)<.64$. For an event of reference mass $q_0$
and actual mass $p_0$, $a p_0\le D_{\rm KL}+q_0(e^a-1)$; we apply it to the active law (with $D^+$) on side $i$ and to the inactive law (with $D^-$) on side $j$.
Using $a=2,1/2$ respectively and \eqref{up:budget}, the sum of the
two small-value probabilities is at most
\[
 2(.004768)+.403(.64)(.008)(3.2)+.702(.64)(.015)(1.3).
\]
Thus the total error is below $.036$. The sum of conditional
binary entropies bounds $F$ from above by Section~\ref{sec:tower}, and is
at most $2H(.018)<.19785$ by the binary error inequality and
concavity, a contradiction.

For the second assertion let $m^*$ be the stationary strategy mean
in the two Gaussian fields $(c,h)$ of Section~\ref{sec:upperdual}. The strategy entering the
fixed-tie comparison is $d_i X_i$ with $d_i=\nu/t_j>.93$.
Since $\mathbb E X_i^2\le1$ and $X_i$ vanishes off activity,
\[
 D_i-u_{m i}^2/q=d_i^2\big[1-(\mathbb E X_i m^*)^2/q\big]
 \ge \frac{d_i^2}{q}\mathbb E[(m^*)^2\mathbf1_{\{J_i=0\}}].
\]
No independence of the label and fields is assumed. The following
bounds use the certified anchor at $-9/20$. Each row gives
$m^*>m_0$ on $c\ge-c_0,h\ge-h_0$ and an inactive mass on that
event greater than $p_0$.
\[
\begin{array}{c|ccccc}
 c_0&.85&.60&.40&.32&.20\\
 h_0&.36&.31&.265&.22&.22\\
 m_0&.05&.10&.15&.18&.22\\
 p_0&.43&.32&.20&.12&.065
\end{array}
\]
Indeed the marginal standard deviations are below $.757,.20$,
so use $\Phi(c_0/.757)+\Phi(h_0/.20)-1-.403$. For the mean, write
$J(z)=\Phi(z)/\varphi(z)$ and put
$B=.764+c_0$, $A=-(h_0+.236B)/.474$. The active integral gives
\[
 m^*\ge \frac{1.21 J'(A)}{.475[1.21 J(A)+J(B)]}.
\]
This uses $.763<\nu<.764$, $-.236<\theta<0$,
$.474<\sqrt{\lambda+\theta^2}<.475$,
$\sqrt p/\sqrt{\lambda+\theta^2}>1.21$, and monotonicity
of the mean in the active linear tilt and weight, with opposite
monotonicity in the inactive integral. Multiplying successive
increments of $m_0^2$ by $p_0$ gives a lower bound $.008203$ for
the inactive second moment. With $q<.757^2$ this proves the claim.
The same rational script checks both residual estimates.
\end{proof}

These cuts admit the fixed-tie comparison of Section~\ref{sec:tower} everywhere
on the remaining superlevel. The raw support, tie and entropy estimates
do not yet imply the local moment hypothesis of Proposition~\ref{dual:cert}.
Section~\ref{r5:upper} gives an explicit neighborhood in a
projection retaining both Gaussian images of the stationary axes.

\subsection{Consequences for the unsmoothed count}
\begin{corollary}[Computer assisted]\label{up:count}
Let $\mathcal D$ be the closed set of triples $(P,t_1,t_2)$
violating at least one of the strict bounds on $P,u,w$ in
Proposition~\ref{up:box}. Denote by $N_n(\mathcal D)$ the exact
count with those restrictions, using the raw ties against unit
directions. Then at $r=-9/20$ there is an $\varepsilon>0$ such that
\[
 \Pr\!\left\{ L_n(r)\ge .202618-\varepsilon
 \ \text{or}\ n^{-1}\log(1+N_n(\mathcal D))\ge S-\varepsilon\right\}
 \longrightarrow0 .
\]
In particular $\limsup_n a_n(r)<.202618$.
\end{corollary}
\begin{proof}
The strict uniform scalar maximum in \eqref{up:sep}
is below $.202618$ by a fixed amount. Apply Theorem~\ref{th:tower},
at a threshold strictly between that bound and $.202618$.
For the restricted count one can replace $S$ throughout the
localization proof by $.19785$. The inequalities still give the
same strict bounds on $P,u,w$ because the numerical bounds have
strict slack. Since $S>.19785$, choose a threshold strictly between
these two numbers and use Theorem~\ref{th:tower}, on the closed set
$\mathcal D$. The unit floor changes no positive exponential
threshold in this argument. Boundedness gives the assertion for
$a_n(r)$. The estimate on $\mathcal D$ uses no matching lower
bound for $N_n$.
\end{proof}

\section{A twelve-parameter upper comparison at \texorpdfstring{$r=-9/20$}{r = -9/20}}
\label{r5:upper}
Proposition~\ref{up:box} restricts a competitor with
$F\ge S$ to positive raw ties, $.298<P<.403$ and a small raw
entropy loss. The remaining comparison in \eqref{tow:gap} must hold for
two possibly different laws. Here we keep both Gaussian images
of each of the two stationary axes. This gives a direct test of
that comparison, with an explicit region of validity for its sign.
The radius is computed directly, independently of the local
existence assertion in Proposition~\ref{dual:cert}.

\paragraph{Projection and normalization.}
We use $\rho$ below for a distance in the projected parameters.
The correlation remains fixed at $-9/20$. In the notation of
Section~\ref{sec:tower}, write
$m,\psi,g$ for the stationary functions, $s=\sqrt q$,
$\theta=r\chi$, $L^2=\lambda+\theta^2$ and
\[
 e=\left(m/s,\ (\psi-\eta m/q)/w_2\right)^\top,\quad
 a=(s,0)^\top,\qquad w=(\eta/s,\sqrt{\mu-\eta^2/q})^\top,
 \qquad D=w+\theta a .
\]
The entries of $e$ are orthonormal. On each side use Gaussian vectors
$Z_1,Z_2$ of length two obtained by applying $C_{i,1},C_{i,2}$
to the opposite $e$ entrywise. Their covariance blocks are $I,rI,I$.
Suppress the side index on these fields. Then
$c=a^\top Z_1$, $h=w^\top Z_2$ and $g=c+D^\top e$.
Let $B=\mathbb E[e Z_1^\top]$, $\bar e=\mathbb E e$.

For a competitor pass to $F_E\ge F$ in \eqref{tow:subspace} with
$E=\operatorname{span}(e)$ on each side, retaining all four
Gaussian coordinates. Divide strategies and opposite scores by
the respective residual lengths, so these lengths become one.
Use $X_i,Y_i$ for these variables and $v_i$ for the new score tie.
The construction in Section~\ref{sec:towcoarse} guarantees positive
lengths and includes any strategy second moment deficit in the stored norm. Define
\[
 \begin{aligned}
 a_i&=\mathbb E[e X_i]=a+\alpha_i,&
 D_i&=\mathbb E[Z_2 X_j]=D+\beta_i,& v_i&=\nu+\gamma_i,\\
 c_i'&=Z_1^\top a_j,& W_i&=Y_i-c_i'-e^\top D_i,&
 z_i&=\mathbb E[X_i(Y_i-c_i')]-a_i^\top D_i .
 \end{aligned}
\]
Here $j=3-i$ and $Z_2$ in $D_i$ belongs to side $j$.
By the tower mean relation $W_i\perp e$.
The stored second moment of $X_i$ is $1+|a_i|^2$ and
$z_i=\mathbb E[(X_i-e^\top a_i)W_i]$.
The Gaussian cost in $F_E$ is
$-\tfrac12\sum_i[\mathbb E(Y_i-c_i')^2-|D_i|^2]+\mathcal A_r(z)$.

\paragraph{A global dual inequality.}
Set $\delta=P-p$, $b=-r/(1-r)$, $u_1=-u_2=b(z_1-z_2)/2$ and
$\Delta_i=\gamma_i-Z_1^\top\alpha_j$. On the common rays write
$Y^0_i=Y_i-\gamma_i$, $d=X_i-m$, $A=Y^0_i-g-\theta d$.
Let $\pi$ denote the stationary law conditional on the Gaussian
fields and $p_*=\mathbb E_\pi J$ its field-dependent active probability.
For arbitrary two-vectors $U_i,G_i,H_i$ and scalars $k_i$, form
\begin{align*}
 T_i&=-\Delta_i A+u_i(\nu-c)d
 +U_i^\top e\,d+G_i^\top e(A+\theta d)
 +H_i^\top Z_2\,d+k_i(J-p_*),\qquad R_i=u_i\Delta_i d,\\
 C_i&=(L^2-1)|\alpha_i|^2+|\beta_i|^2
 -2\theta\alpha_i^\top\beta_i-\gamma_i^2-u_i^2/b
 +2u_i(\mathbb E m\Delta_i-D^\top\alpha_i-a^\top\beta_i)\\
 &\quad -2\big[U_i^\top\alpha_i+
 G_i^\top(\beta_i+B\alpha_j-\bar e\gamma_i)
       +H_i^\top\beta_j+k_i\delta\big].
\end{align*}
Then
\begin{equation}\label{r5:dual}
 F-S\le P\log(P/p)-P+p+
 \sum_i\left[\tfrac12 C_i-u_i\alpha_i^\top\beta_i+
  \mathbb E\log\mathbb E_\pi e^{T_i+R_i}\right].
\end{equation}
Only $(\alpha_i,\beta_i,\gamma_i)_{i=1,2},\delta,u_1$
are needed to choose and evaluate this upper test.
The inner integral is on the two original rays and is finite
at all these tilts, as they are linear on each ray.

\begin{proof}
Let $K_i$ be the expected divergence of the ray law conditional
on the four fields from $\pi$, in the common coordinates.
Substitute the density of $\pi$ in $F_E$ as in \eqref{tow:gap}.
Writing $z_*=(1+r)\chi$ and
$\varepsilon_i=1+|a_i|^2-\mathbb E X_i^2$, this gives
\begin{align*}
 F_E-S={}&P\log(P/p)-P+p+\mathcal A_r(z-z_*)\\
 &+\sum_i\left[
 \tfrac12\big((L^2-1)|\alpha_i|^2+|\beta_i|^2
 -2\theta\alpha_i^\top\beta_i-\gamma_i^2-L^2\varepsilon_i\big)
 -\mathbb E[A\Delta_i]-K_i\right].
\end{align*}
Indeed $Y_i-c_i'=Y_i^0-c+\Delta_i$, and the first derivatives
of $\mathcal A_r$ at the center are both $\theta$.
The linear terms cancel by $\mathbb E[Z_1\psi]=-\lambda a+\theta w$,
$D=w+\theta a$ and $\mathbb E\psi=0$.
Dropping the nonpositive symmetric square gives
$\mathcal A_r(z-z_*)\le\sum_i[u_i(z_i-z_*)-u_i^2/(2b)]$.
Now
\[
 z_i-z_*=\mathbb E[(\nu-c+\Delta_i)d]+\mathbb E[m\Delta_i]
             -D^\top\alpha_i-a^\top\beta_i-\alpha_i^\top\beta_i .
\]
Use $\mathbb E[e(Y_i^0-g)]=\beta_i+B\alpha_j-\bar e\gamma_i$
and $\mathbb E[Z_2 d]=\beta_j$. The entropy inequality for
$T_i+R_i$ and $\varepsilon_i\ge0$ give \eqref{r5:dual}.
\end{proof}

\begin{proposition}[Certified projected neighborhood, computer assisted]\label{r5:ball}
Let $x_+$ consist of the half sums of $\alpha_i,\beta_i,\gamma_i$,
followed by $\delta$, and $x_-$ of their half differences,
followed by $u_1$. There are explicit six-dimensional quadratic forms
$M_+,M_-$ with $I/2\prec M_\pm\prec 50I$. Put
$\rho^2=x_+^\top M_+x_++x_-^\top M_-x_-$.
Whenever $\rho\le10^{-5}$,
\[
                 F-S\le -\rho^2/500 .
\]
This is uniform over the unrecorded conditional laws and any stored
deficit. In particular it holds for $|x_+|^2+|x_-|^2\le2\cdot10^{-12}$.
\end{proposition}

\begin{proof}
In each mode choose the seven multipliers in the order
$(U,G,H,k)$ by multiplying the mode vector by the rational
matrix \texttt{plus} or \texttt{minus} in
\texttt{upper/certify.py}, divided by $1000$.
Add these mode outputs on side one and subtract the odd output
from the even one on side two.
Define $M_\pm$ by
$\rho^2=-\delta^2/(2p)-\tfrac12\sum_i C_i$.
Even--odd cross terms vanish in the side sum.
For $\|T\|_{\rm av}^2=\tfrac12\sum_i\mathbb E\mathbb E_\pi T_i^2$,
the script certifies $\|T\|_{\rm av}^2<.965\rho^2$ for $\rho>0$, and in each mode it certifies that the seven dual row norms are bounded by
\[
 (.9,.9,1.8,1.4,.9,1.3,2.6).
\]
By Cauchy--Schwarz across modes,
\[
 (|U_i|,|G_i|,|H_i|,|k_i|)\le(1.8,3.25,2.25,3.7)\rho .
\]

\paragraph{Verification of the quadratic forms.}
Use the certified conditional covariance from
Section~\ref{sec:upperdual} for
\[(cd,hd,md,\psi d,cA,hA,mA,\psi A,d^2,dA,A^2,J)\]
at the first anchor in \texttt{dual\_intervals.txt}.
For the two missing linear statistics use $Z=\nu-Y_i^0$ and
$U=Z^2-(\nu-c)Z-(1-J)$. Inactive integration by parts gives
$\mathbb E_\pi[U f]=\mathbb E_\pi[Z\partial_Z f]$,
differentiating only on the inactive ray. Hence the additional
covariance column and variance use only second moments.
Modulo field functions,
\begin{align*}
 \nu d&=dA+\theta d^2+(c+\psi+2\theta m)d+m A,\\
 \nu(A+\theta d)&=(A+\theta d)^2+
      (c+2\psi+2\theta m)(A+\theta d)+J-U .
\end{align*}
These follow from $X_i Z=0$ and expansion of $U$.
Use $\nu\mathbb E m=z_*+(1+r)(\chi q+\eta)$.
Regress $Z_1,Z_2$ onto $(c,h)$ and add the independent
Gaussian residual variance using
$\mathbb E\mathbb E_\pi(d^2,dA,A^2)=(1,\chi,1-\lambda)$.
The script polarizes with outward dyadic intervals. For a symmetric
interval matrix, subtracting row sums of radii from the diagonal
of the midpoint gives a lower bound in quadratic form order.
The script prints the exact Schur pivots for $.965M_\pm$ minus the corresponding
variance form, which exceed $.038$ and $.55$, respectively, and asserts that they are positive.

\paragraph{Remainder.}
Represent the four fields by four independent standard normals.
Using one further independent standard normal for a stochastic
upper bound on the free coordinate, let $R$ be their joint radius.
A positive normal of unit variance and location $t$, conditioned
positive, is stochastically bounded by $t_++|N(0,1)|$.
For $t\le0$ use monotone tilting, and for $t>0$ use
$\Phi(t)\ge1/2$ in the tail. This coupling works conditionally
on the label. The active location in $LX$ is
$(h+\theta(\nu-c))/L$, with negative constant and Gaussian part
of standard deviation below $.60$. The inactive location is
$\nu-c$. Thus the certified anchor gives
\[
 |d|\le2.12+2.47R,\quad |A+\theta d|\le1.764+1.26R,\quad
 |e|\le7.9+6.3R .
\]
For the last inequality use $m\le2.12+1.27R$,
$|\psi|\le1.27+1.06R$, $s>.756$, $|\eta|/q<.061$, $w_2>.193$.
Since $|\Delta_i|\le2\rho(1+R)$ and $|u_i|,|\delta|\le\sqrt2\rho$,
substitution gives
$|R_i|\le 8\rho^2(1+R)^2$ and
$|T_i+R_i|\le100\rho(1+R)^2$.
Now $\mathbb E(1+R)^4\le8(1+35)$, so
$\|T+R_\cdot\|_{\rm av}^2\le(\sqrt{.965}+136\rho)^2\rho^2
 <.968\rho^2$ for $0<\rho\le10^{-5}$.

Both tilts are conditionally centered. Bound $\log t\le t-1$
and use Taylor's inequality for $e^x$.
On $R\le8$ one has $|x|\le.081$ and the cubic remainder is at
most $.03x^2/2$. On $R>8$ use $|x|^3e^{|x|}/6$.
The joint radius has density bounded by $R^4e^{-R^2/2}$ and
\[
 (9/8)^6\int_8^\infty t^{10}e^{-.498t^2}\,dt
 \le\frac{(9/8)^6 8^9e^{-.498\cdot64}}{.996-9/64}< 5\cdot10^{-6}.
\]
Hence the sum of log terms is at most
$1.03(.968)\rho^2+2\rho^3$.
The cubic product and activity remainder in \eqref{r5:dual}
together cost below $10\rho^3$, using $P>.33$.
This proves the claim. At $\rho=0$ take zero tilts.
\end{proof}

\begin{corollary}[Equality in the projected region, computer assisted]\label{r5:equal}
If $\rho\le10^{-5}$ and $F\ge S$, both full tower laws coincide
with the stationary laws.
\end{corollary}
\begin{proof}
The proposition forces $\rho=0$. The exact identity for $F_E-S$
then forces both conditional divergences and stored deficits to
vanish, with $F_E=F=S$. The laws given the four Gaussian coordinates
are therefore $\pi$. Append the original axes as in Section~\ref{sec:towcoarse}.
At each step where the old conditional laws are $\pi$, the
strategy and score residuals have zero old conditional mean.
Their pairings with each new axis, measurable in the old fields,
are zero. The one-step updates in Section~\ref{sec:towmono} thus leave lengths and
residuals unchanged. The loss in objective is exactly the sum
of the two conditional mutual informations. Monotonicity and
$F_E=F$ force both to vanish. Induction and martingale convergence
give the conclusion for all coordinates. The projected and full
normalizations agree since the residual lengths never changed.
\end{proof}

\subsection{Stability of the unobserved conditional means}
\label{r5:hid}
The preceding equality argument has a quantitative extension.
Even near equality, the means cannot retain a fixed amount of
variation in arbitrarily late Gaussian coordinates. We use a
different covariance map from the one constructing the stationary
fields in Section~\ref{sec:tower}.

\begin{proposition}[Computer assisted]\label{r5:hidpr}
In the region of Proposition~\ref{r5:ball}, write $\zeta=S-F$
and keep its projected normalization. Let $K_i^\infty$ be the
expected conditional divergence on the common rays from $\pi$
given the entire tower. As $\zeta\downarrow0$,
\[
 \sum_i\big(K_i^\infty+\|\mathbb E[X_i\mid\Omega_i]-m\|_2^2+
            \|\mathbb E[Y_i\mid\Omega_i]-g\|_2^2\big)
     =O\big(\zeta\log(1/\zeta)\big).
\]
\end{proposition}
\begin{proof}
First, $\rho=O(\sqrt\zeta)$ and $0\le F_E-F\le\zeta$
since the proof of Proposition~\ref{r5:ball} bounds $F_E$.
Also $\sum_i(K_i+\varepsilon_i)=O(\zeta)$.
To see this, apply the entropy bound to twice the tilts in
\eqref{r5:dual}, with factor $1/2$ outside. This retains half
the divergence and the original deficit term, with all upper
costs $O(\rho^2)$ by the same exponential envelope.

Append axes $f_{i,k}$ in the order of Section~\ref{sec:towcoarse}, omitting
dependencies. They are measurable in the preceding fields.
Use $Z_{i,1,k}, Z_{i,2,k}$ for the fresh Gaussian pairs. Write
$W_i^0=Y_i-c_i'-e^\top D_i$. For a finite prefix put
\[
 A_{i,k}=\langle f_{i,k},X_i\rangle,\quad
 B_{i,k}=\left\langle f_{i,k},
 W_i^0-\sum_{l<k} A_{j,l}Z_{i,1,l}\right\rangle,\quad
 V_{i,k}=B_{i,k}-z_*A_{i,k},\quad
 t^2=\sum_{i,k}(A_{i,k}^2+B_{i,k}^2).
\]
These are unnormalized coefficients. In fact the strategy and
score residuals after this prefix, before division by the residual
lengths, are
\[
 X_i-e^\top a_i-\sum_k A_{i,k} f_{i,k},\qquad
 W_i^0-\sum_k(A_{j,k}Z_{i,1,k}+B_{i,k}f_{i,k}).
\]
This follows from the one-step update in Section~\ref{sec:towmono} and the independence
of each fresh image from its old fields.

\paragraph{Comparison experiment for a prefix.}
Draw the initial fields and ray from the stationary law.
Conditional on them, draw the independent standard pairs
$(Z_{i,1,k},(Z_{i,2,k}-r Z_{i,1,k})/\sqrt{1-r^2})$ with their
means shifted by
\[
 M_{i,k}^\circ=\big(A_{j,k}(Y_i^0-g)+r V_{j,k}d,\
                          \sqrt{1-r^2}\,(B_{j,k}-\theta A_{j,k})d\big).
\]
For all sufficiently small $t$ the sum of the two divergences of
the actual prefix laws from this experiment is $O(\zeta+t^4)$,
uniformly in prefix length.

Here are details of that estimate. Use temporarily the one-step
notation $\alpha_i$, $\beta_i$, $\gamma_i$, $\delta_i$, $R_i$, $w_i$, $H'_i$, $W_i$
of Proposition~\ref{prop:towmax}, and set
$c_i^0=(\gamma_i-\alpha_j w_i)/R_j$.
Up to the current step, all residual lengths are $1+O(t^2)$.
Thus $\alpha_i,\beta_i$ differ from $A_{i,k},B_{i,k}$
respectively by relative $O(t^2)$. The $L^2$ distances of
$H_i'$ and $W_i$ from $d$ and $Y_i^0-g$ are $O(t+\sqrt\zeta)$
by the residual formulas and Bessel's inequality.
Consequently $w_i=z_*+O(t+\sqrt\zeta)$.
For the initial mixed moment here, use the two-sided entropy
inequality with tilt $\pm\sqrt\zeta$ on the centered product
$d(Y_i^0-g)$, which has a uniform exponential moment under $\pi$
by the Gaussian envelope.

Retaining the posterior loss in the one-step bound \eqref{tow:mi} gives
divergences $d_{i,k}$ from the conditional Gaussian references
with covariances $\operatorname{diag}(R_j^2,1)$ and means
\[
 M_{i,k}=\left(
 \alpha_j(W_i-\beta_i f_{i,k})+R_j c_i^0 H_i', (\delta_i-r\gamma_i)H_i'/\sqrt{1-r^2}\right).
\]
Their sum is at most $F_E-F$. This follows by the same
completion as in Corollary~\ref{up:first}, conditionally on the old fields,
using $f_{i,k}$ for the unit axis; when $\|H_i'\|_2<1$ the cross term
of the completion is $(1-\|H_i'\|_2^2)$ times a square, hence nonnegative.
The rotation loss in \eqref{tow:rot} also gives
\[
 \sum_{i,k}
 \big[R_i c_i^0-\alpha_i\alpha_j\delta_j
          -r(R_j\beta_j-\alpha_j w_j)\big]^2=O(\zeta).
\]
Indeed these are the off-crossing residuals of the paired
two-by-two cost in the bases $(\alpha_i,R_i)$ and $(R_i,-\alpha_i)$.
Since $\delta_i=\beta_j/R_i$ and $\gamma_i=R_j c_i^0+\alpha_j w_i$,
we get $c_i^0=rV_{j,k}$, $\delta_i=B_{j,k}$ and
$\gamma_i=rV_{j,k}+z_*A_{j,k}$, hence
\[
 \frac{\delta_i-r\gamma_i}{\sqrt{1-r^2}}
 =\frac{(1-r^2)V_{j,k}+(1-r)z_*A_{j,k}}{\sqrt{1-r^2}}
 =\sqrt{1-r^2}\,(B_{j,k}-\theta A_{j,k}),
\]
all up to errors of total squared size $O(\zeta+t^4)$. The last
equality uses $z_*=(1+r)\chi$ and $\theta=r\chi$.
Substitution gives
$\sum_{i,k}\mathbb E|M_{i,k}-M_{i,k}^\circ|^2=O(\zeta+t^4)$.

To change the Gaussian reference to identity covariance and
the new mean, the cost per step is at most
$O(d_{i,k}+\alpha_j^4+\mathbb E|M_{i,k}-M_{i,k}^\circ|^2)$.
Indeed the standardized old innovation has squared conditional
mean averaging at most $2d_{i,k}$ and its first coordinate has
second moment at least $1-2\sqrt{d_{i,k}}$ by the scalar
Gaussian entropy inequality. Expand the log density ratio,
bound the cross term by Cauchy--Schwarz and
use $-\log(1-\alpha_j^2)-\alpha_j^2=O(\alpha_j^4)$.
The divergence chain rule proves the prefix estimate.

\paragraph{Response of the two means.}
Set $U_i'=\sum_k A_{j,k} Z_{i,1,k}$ and
$V_i'=\sum_k (B_{j,k}-\theta A_{j,k}) Z_{i,2,k}$.
Under the actual field marginal these are centered Gaussian
independent of the initial fields. Given the fields, the
experiment's posterior on the ray is $\pi$ tilted by
\[
 (Y_i^0-g-\theta d)U_i'+dV_i'-\tfrac12\sum_k|M_{i,k}^\circ|^2.
\]
Let $X,Y,C$ in this paragraph and the next denote the field-dependent
$\operatorname{Var}_\pi X_i$, $\operatorname{Cov}_\pi(X_i,Y_i^0)$
and $\operatorname{Var}_\pi Y_i^0-1$, respectively.
Put $l(x)=x\log(1/x)$ near zero, $l(0)=0$. With bars denoting
actual conditional expectations given the prefix,
\begin{equation}\label{r5:response}
 \binom{\overline d}{\overline{Y_i^0-g}-U_i'-\theta\overline d}
  = H\binom{U_i'}{V_i'}+O_{L^2}(\sqrt{l(\zeta+t^4)}),\qquad
 H=\begin{pmatrix}Y-\theta X&X\\ C-2\theta Y+\theta^2X&Y-\theta X\end{pmatrix}.
\end{equation}
Indeed the entries of $H$ are the $\pi$-covariances of $d$ and
$Y_i^0-g-\theta d$ with the two tilt variables $Y_i^0-g-\theta d$ and $d$.
For the experiment, Taylor expansion gives this formula
with $O_{L^2}(t^2)$ error. Indeed $U_i'/t,V_i'/t$ have bounded
Gaussian variances. Scale the linear tilt by $v/t$ and the
quadratic by $(v/t)^2$, $0\le v\le t$. Both ray precisions
stay bounded below. Derivatives through order two of the two
means are bounded by a fixed polynomial in the initial fields
and the two standardized inputs, by the truncated normal moment
bounds. At $t=0$ interpret the perturbation as zero.

For clarity, the change to the actual posterior costs
$O(\sqrt{l(\zeta+t^4)})$ in $L^2$ without any fourth moment
assumption on the competitor. Let $D$ here denote the conditional
divergence from the experiment and $R$ one plus the norm of the
initial fields and the two standardized inputs. The pointwise
squared difference of means is bounded both by $C_0 R^2 D$
and by $C_0(R^2+D)$ for a fixed constant $C_0$.
For $D\le1$, tilt the experiment by $\pm\sqrt D/R$ on the
individual centered coordinates. Along these tilts the second
moments are $O(R^2)$, proving the first bound. The second follows
by a fixed small positive tilt of the squared coordinates, since
the log moment is $O(R^2)$. For $D>1$ the second implies the first.
Split at $R=C_1\sqrt{\log(1/(\zeta+t^4))}$, with $C_1$ large
enough that the tail second moment is $O(\zeta+t^4)$ by the
bounded Gaussian variances. Use $\mathbb E D=O(\zeta+t^4)$
to prove \eqref{r5:response}.

\paragraph{A contraction and a first crossing.}
For symmetric two-by-two matrices let
$\mathcal R$ keep both diagonal entries and multiply the off-diagonal
by $r$, and put $\mathcal J(K)=\mathbb E[H\mathcal R(K)H^\top]$, a positive map.
Differentiating the ray density of $\pi$ in the fields gives
$m_h=X$, $m_c=\psi_h=Y-\theta X$ and $\psi_c=C-2\theta Y+\theta^2X$.
Hence $H=\Pi\,\partial_{(c,h)}(\psi,m)$, where $\Pi$ interchanges the two
rows, and $\mathcal J(K)=\Pi\,\mathcal B(\Pi K\Pi)\,\Pi$ with $\mathcal B$ the map of
Proposition~\ref{pr:towcomp}. In the coordinates $(K_{11},K_{12},K_{22})$
the matrix of $\mathcal J$ is the three-by-three block of \eqref{eq:hardK}
with $(A,C,V)=(m_h,m_c,\psi_c)$. By \eqref{eq:signeddiag} with $r<0$ and
Theorem~\ref{thm:certpath}, as in the remark following
Proposition~\ref{pr:towcomp} (see also Lemma~\ref{lem:Kspec}), $\operatorname{spr}(\mathcal J)\le
\operatorname{spr}(\mathcal B)\le\sigma_0<.96$. Hence
$W=\sum_{k\ge0}(.97)^{-k}\mathcal J^k(I)$ is positive definite and
$\mathcal J(W)=.97(W-I)\prec .97W$.

The additional test in \texttt{upper/certify.py} uses the same
covariance as Proposition~\ref{r5:ball} and certifies directly
$\mathcal J(W_1)\prec .9\,W_1$ for
$W_1=\left(\begin{smallmatrix}1&.131\\.131&.335\end{smallmatrix}\right)$.
To reproduce the products of $X,Y,C$, put
$B_0=\nu-c$, $b_0=\nu-g$. Use
$Y=mb_0$, $C=-p_*+b_0(B_0-b_0)$ and
$X=(p_*+(h+\theta B_0)m)/L^2-m^2$.
The only label-weighted terms needed are
\[
 \mathbb E[p_* X]=1-\mathbb E\operatorname{Cov}_\pi(J,d^2+md),\qquad
 \mathbb E[p_* C]=-p-\mathbb E\operatorname{Cov}_\pi
            (J,(A+\theta d)^2-b_0(A+\theta d)).
\]
These follow by expanding the squares and using $JX_i=X_i$,
$J(\nu-Y_i^0)=0$.

Suppose some prefix first reaches $t\ge\zeta^{1/4}$
along a sequence $\zeta\downarrow0$.
At the preceding prefix, \eqref{r5:response} gives
$O(\zeta^{1/4})$ distances of both conditional means
from stationarity. The next axes are measurable there, so
the definitions of $A_{i,k}, B_{i,k}$ show the crossing still has
$t=O(\zeta^{1/4})$. Apply \eqref{r5:response} at this prefix
with error $o(t)$. Pair its two components with each $f_{i,k}$.
The resulting coefficients are $(A_{i,k},B_{i,k}-\theta A_{i,k})$ up to
total $\ell^2$ error $O(\sqrt\zeta)$, since current and
future images are orthogonal to $f_{i,k}$, and the initial
score displacement is $O(\sqrt\zeta)$ in $L^2$.
Let $K$ be the sum over both sides and all prefix axes of the
outer products of these coefficient pairs
$(A_{i,k},B_{i,k}-\theta A_{i,k})$.
Bessel's inequality and independence in \eqref{r5:response} yield
$K\preceq \mathcal J(K)+o(t^2)I$; indeed $(U_i',V_i')$ is independent of
$H$ with covariance $\mathcal R$ of the side-$j$ summand of $K$.
But $\operatorname{tr} K\asymp t^2$, so a subsequential limit of
$K/t^2$ is nonzero, positive semidefinite and dominated by its own
image. This contradicts geometric contraction in the order interval
generated by $W$. Thus all prefixes have $t^4\le\zeta$.

For any such prefix, the same Bessel comparison and
\eqref{r5:response} yield
\[
 K\preceq 1.02\,\mathcal J(K)+O(l(\zeta))I
\]
by the squared sum inequality, since the total squared error
is $O(l(\zeta))$. Iterate this bound, using $1.02(.97)<1$,
to get $t^2=O(l(\zeta))$. Thus the two mean errors squared
are $O(l(\zeta))$ uniformly in the prefix. The divergence
from $\pi$ times independent fresh pairs is the divergence from
the comparison experiment plus the actual expectation of
\[
 (Y_i^0-g-\theta d)U_i'+dV_i'-\tfrac12\sum_k |M_{i,k}^\circ|^2.
\]
Conditioning the linear terms on the prefix and applying
Cauchy--Schwarz bounds this expectation above by $O(l(\zeta))$.
The actual fields have the original Gaussian marginal, so
this divergence is the expected conditional divergence from $\pi$.
Martingale convergence of the means and increasing relative
entropy on the exhausting fields finish the proof.
\end{proof}

\paragraph{From local to global.}
The estimate on $\rho\le10^{-5}$ supplies an equality case. Its use
outside this region would require a separate bound on the displacement.
The argument in \cite{exact} changes the observations continuously.
A strict upper estimate on the boundary of a moving ellipsoid
keeps the projected moments inside it until a region of strict
local comparison is reached. We describe the implication for the
count next.

\subsection{Identification at the certified interior point}\label{fixed:sec}

Let $r_0=-9/20$. The compact minimum of Section~\ref{sec:fixed}
and the upper problem of Section~\ref{sec:tower} pose different
global questions. The first tests two copies of a particular
conditional law against arbitrary couplings. The second tests
an arbitrary pair of conditional laws on the two players'
Gaussian spaces. Both are settled at $r_0$, with computer assistance,
in our text \cite{exact}. We state exactly which conclusions from
\cite{exact} we use. Its proofs use the preceding sections of this
paper, independently of the present subsection.

\paragraph{The global inputs.}
In the $D=1$ normalization at $r_0$, let $S=\mathcal S(r_0)$ and
$p$ be the stationary value and activity from
Theorem~\ref{thm:certpath}, and put
\[
            v_*=(p,\nu/\sqrt{1+q},\nu/\sqrt{1+q}).
\]
The following are proved with computer assistance in \cite{exact},
under the analytic inputs and the arithmetic hypotheses specified there.
\begin{enumerate}
 \item[(i)] $.1981269210<S<.1981269238$ and $.33469910<p<.33469922$
 \cite[Proposition~5.2]{exact}.
 \item[(ii)] The strict comparison \eqref{eq:hardstrict}, in the form
 required in Proposition~\ref{prop:branchlower}, holds for all couplings
 with $|u_i|<1$ and a nonzero cross moment on some side; in the notation
 of Section~\ref{sec:fixed}, $\mathcal G(a_1,a_2)<I(a_1)+I(a_2)$ for
 every feasible nonzero moment vector with $|u_i|<1$
 (proof of \cite[Theorem~5.4]{exact}).
 \item[(iii)] $\mathcal F_{r_0}(Q)\le S$ on the entire class \eqref{tow:class},
 and up to null sets the stationary pair is the only pair with
 $\mathcal F_{r_0}(Q)\ge S$ \cite[Theorem~2.1]{exact}. In particular
 every maximizer has the triple $v_*$.
 \item[(iv)] For each $\delta>0$ there are $b,h>0$ such that, for every $M>0$,
 \[
 \sup_{|r-r_0|\le h}
 \Pr\Big\{\min_{|k/n-p|\le b}Z_{n,k}(r)<e^{n(S-\delta)}\Big\}=O_{\delta,M}(n^{-M})
 \]
 \cite[Corollary~5.5]{exact}. This follows from (ii) with
 Proposition~\ref{prop:branchlower}, Theorem~\ref{th:vcon} and
 Corollary~\ref{cor:vequi} for counts marked by the support size.
\end{enumerate}

For the lower test, Proposition~\ref{prop:low5} treats small
overlaps uniformly. The companion proof covers the rest by
a finite comparison on unordered pairs of nodes. Its largest
upper enclosure is below $-3.15069\cdot10^{-6}$. The reduction
allows different couplings on the two sides. For the upper test,
one starts with the raw restrictions of Proposition~\ref{up:box}.
The identity in Section~\ref{sec:towcoarse} permits a continuous
change from affine to stationary observations while keeping the
competing law fixed. All superlevel laws enter an initial
ellipsoid. A strict bound along the entire moving boundary prevents
a first contact, so each such law reaches a region of strict
local comparison. This argument controls the asymmetric directions
without a stability assumption on a competing law.

\begin{theorem}[The ordinary count at correlation $-9/20$, computer assisted]\label{fixed:rate}
Assume (i)--(iv). For every prescribed deterministic sequence $r_n\to r_0$,
\[
 a_n(r_n)\longrightarrow S,\qquad
 L_n(r_n)\longrightarrow S
 \quad\text{almost surely and in every finite }L^a.
\]
For every such sequence and every deterministic integer sequence
$1\le k_n\le n$ with $k_n/n\to p$, $n^{-1}\log Z_{n,k_n}(r_n)\to S$
almost surely. At $r_0$, for every fixed $\varepsilon>0$ there is $c>0$
such that, with probability tending to one, the fraction of equilibria
with $\|(k/n,t_1,t_2)-v_*\|_\infty\ge\varepsilon$ is at most $e^{-cn}$.
Here $k$ is the common support size and $t_1,t_2$ are the ties of
Theorem~\ref{th:tower}.
\end{theorem}
\begin{proof}
By (ii) the hypothesis of Proposition~\ref{prop:branchlower} holds at
$r_0$, a point covered by Proposition~\ref{prop:branchcenter}. Hence for
every deterministic $k_n/n\to p$ and every $\delta>0$, with probability
tending to one at $r_0$,
\[
           e^{n(S-\delta)}\le Z_{n,k_n}\le N_n .
\]
If $\Pr\{N_n\ge e^{n(S+\delta)}\}$ stayed bounded away from zero along
a subsequence, Theorem~\ref{th:tower}, with no restriction on ties or
support, would give a feasible pair with $\mathcal F_{r_0}\ge S+\delta$,
contrary to (iii). Thus $L_n(r_0)\to S$ in probability, and
$a_n(r_0)\to S$ since $0\le L_n\le\log4$. Corollary~\ref{cor:interior}
now gives, for every deterministic $r_n\to r_0$ and all $a,D>0$,
$\Pr\{|L_n(r_n)-S|>a\}=O(n^{-D})$. This proves almost sure convergence
under any coupling across dimensions, convergence in every finite $L^a$
and $a_n(r_n)\to S$.

For the prescribed support sizes apply (iv) with $M=2$ for each of a
countable sequence of tolerances $\delta$ decreasing to zero. Eventually
$|r_n-r_0|\le h$ and $|k_n/n-p|\le b$, so the Borel--Cantelli lemma gives
$\liminf_n n^{-1}\log Z_{n,k_n}(r_n)\ge S$ almost surely. The bound
$Z_{n,k_n}\le N_n$ gives the upper limit.

For the last statement let $E$ be the closed set of triples
$(P,t_1,t_2)$ with $\|(P,t_1,t_2)-v_*\|_\infty\ge\varepsilon$. By (iii)
every unrestricted maximizer has value $S>0$ and triple $v_*\notin E$,
so Proposition~\ref{prop:towmax} gives $\sup_E\mathcal F_{r_0}<S$.
Choose $0<c<S/2$ with $\sup_E\mathcal F_{r_0}<S-2c$. Theorem~\ref{th:tower}
with $D_n=E$ shows that with probability tending to one fewer than
$e^{n(S-2c)}$ equilibria have their triple in $E$. The lower bound
above with $\delta=c$ gives $N_n\ge e^{n(S-c)}$ with probability tending
to one. The fraction is then at most $e^{-cn}$.
\end{proof}

\begin{corollary}[An interval of identification, computer assisted]\label{fixed:interval}
Assume (i)--(iv) and, in addition, the extension of both comparisons to
nearby correlations in \cite[Theorem~14.1]{exact}. There is an open interval
$I\subset(-3/5,0)$ containing $r_0$, whose length the proof does not give,
with the following properties. For each $r\in I$ the typical rate $s(r)$
exists and equals $\mathcal S(r)$, and the conclusion about the fraction
of equilibria in Theorem~\ref{fixed:rate} holds at $r$ with the stationary
triple $v_*(r)$ of the branch of Theorem~\ref{thm:certpath}. On $I$,
\[
       .05<s'(r)<.31,\qquad s''(r)<-.036,\qquad p_{\rm stat}'(r)<-.003 .
\]
The functions $a_n$ converge to $s$ uniformly on compact subsets of $I$.
For every prescribed deterministic $r_n\to r\in I$, $L_n(r_n)\to s(r)$
almost surely and in every finite $L^a$.
\end{corollary}
\begin{proof}
By \cite[Theorem~14.1]{exact} and its proof there is such an interval on which, for
each fixed $r$, the stationary pair uniquely maximizes $\mathcal F_r$ on
\eqref{tow:class}, with value $\mathcal S(r)$, and the strict comparison
required in Proposition~\ref{prop:branchlower} holds at the root of the
branch (the paragraph on the lower comparison in that proof). There, in the
lower problem compactness controls couplings away from the product law and
strict curvature controls nearby moments; in the upper problem every
sequence of competing laws approaching the maximum as $r\to r_0$ must
approach the unique maximizing moments at $r_0$, where a strict local bound
applies at the varying parameters. The argument of
Theorem~\ref{fixed:rate} at each fixed $r\in I$ gives $L_n(r)\to\mathcal S(r)$
in probability and the statement about the fraction of equilibria.
Hence $s=\mathcal S$ on the open set $I$. By Theorem~\ref{thm:certpath}
the function $\mathcal S$ is real analytic there, so $s'=\mathcal S'$ and
$s''=\mathcal S''$ on $I$, and the three bounds are those of
Theorem~\ref{thm:certpath}, which hold on $[-3/5,1]\supset I$.
Pointwise convergence on $I$ and the equicontinuity of
Corollary~\ref{cor:vequi} give uniform convergence on each compact
subinterval by a finite net. Corollary~\ref{cor:interior} gives the last
assertion.
\end{proof}

\paragraph{Three sampling rules.}
At $r_0$ we can now distinguish all three exponents
without an unspecified ordinary-game limit. Theorem~\ref{fixed:rate},
Theorem~\ref{th:growth} and Theorem~\ref{intro:weighted} give
\[
         \mathcal S(r_0)=s(r_0)<\beta(r_0)<c_\star(r_0).
\]
The first is seen in a typical game, the middle describes growth
of the mean count, and the last is seen in a game drawn with
probability proportional to its count. In particular, averaging
games after selecting an equilibrium uniformly within each game
gives support fraction converging in probability to $p$.
The statement about the proportion does not exclude exceptional
equilibria in an individual game.

\clearpage
\section{The remaining identification problem}\label{sec:outlook}

\paragraph{Scope of the exact law.}
At $r=-1$ the game is zero sum, so the product structure of the two convex optimal-strategy sets and generic finiteness give $N_n=1$ almost surely. On an interval to the right of that point, Theorem~\ref{th:zero-law} identifies the exponent and the selected support. Theorem~\ref{th:exactprofile} gives more than localization of the maximum. For instance moving from $p_1$ to $p_1+x\epsilon^2$ adds $(x-4x^2/3)\epsilon^3+O_M(\epsilon^4)$ to the normalized log count in the dimension limit. The quadratic term is a loss on either side of the optimum. The interval is existential because several exclusions proceed by contradiction as $\epsilon\to0$.

\paragraph{Interior correlations.}
For every fixed $|r|<1$, a remaining necessary and sufficient condition for convergence in probability is
\[
 \lim_{m\to\infty}\ \sup_{n\ge m}
   |\mathbb E L_n(r)-\mathbb E L_m(r)|=0 .
\]
Sufficiency follows from Theorem~\ref{th:vcon} and necessity from boundedness. Theorem~\ref{th:vexp} controls ratios tending to one, and Corollary~\ref{cor:vequi} gives compactness in correlation. Neither controls all larger dimensions. For example a small positive multiple of $\sin(\log n)$ plus a positive constant obeys the dimension continuity and increment bounds, yet has distinct subsequential limits. The uniform bounds of Corollary~\ref{cor:interior} still separate all subsequential limits from zero and the exponent of the mean on compact interior sets. Corollary~\ref{gl:osc} and \eqref{main:osc} reduce this condition to a one-sided estimate on the signed block integral \eqref{gl:J}.

\paragraph{Comparing arbitrarily distant dimensions.}
The quantitative comparison \eqref{main:osc} reduces the convergence of $a_n(r)$ to an integrated negative part. A vanishing bound on a dense set of correlations would suffice: by \cite[Corollary~8.1]{concentration}, convergence of $a_n$ on a dense subset of $(-1,1)$ is equivalent to uniform convergence on $[-1,1]$, including $r=1$. At fixed positive smoothing Theorem~\ref{g5:th} gives a direct result in the high-noise range: the smoothed pressure converges when $(1-s^2)(1+|r|)\le s^2$, and by Proposition~\ref{g5:center} slightly beyond. At smaller noise it would suffice to prove \eqref{g5:pc} along a sequence of smoothing levels decreasing to zero, with the cutoffs chosen as in Corollary~\ref{gl:osc}. Section~\ref{g5:rare} gives a weaker test involving only two multipliers and allowing exceptional interpolation parameters. The obstruction at the end of Section~\ref{gl:section} concerns a pointwise sign. An estimate after averaging remains possible.

\paragraph{A test at $r=-9/20$.} At this point, the lower comparison reduces to the attained compact minimum in Section~\ref{sec:fixed}. For the upper comparison a sufficient condition is that \eqref{tow:gap} be nonpositive on the remaining admissible class. This includes negative ties. Attainment and the local test alone leave possible distant optimizers. The method here proves the necessary upper exclusion close to zero sum by restricting tower competitors and then using \eqref{tow:old}. The unrestricted inequality \eqref{dual:test} on arbitrary projected moments remains open. Both comparisons are proved at this point, by other routes and with computer assistance, in \cite[Theorems~2.1 and~5.4]{exact}; Section~\ref{fixed:sec} draws the consequences.

\paragraph{What the interior identification gives.}
Theorem~\ref{fixed:rate} determines the typical rate at $r_0=-9/20$, conditionally on the computer-assisted comparisons of \cite{exact}. In particular the gap from the mean exponent at that correlation is $\beta(r_0)-\mathcal S(r_0)>0$ by Theorem~\ref{th:growth}. The upper estimate now equals the stationary value; it comes from the comparison on the full class of tower laws in \cite[Theorem~2.1]{exact} and replaces the preliminary bound $\limsup_n a_n(-9/20)<.202618$ of Corollary~\ref{up:count}. The methods of Part~XI alone leave the lower comparison open on $1{,}496{,}379$ boxes and the upper comparison outside a projected neighborhood of radius $10^{-5}$. Corollary~\ref{fixed:interval} proves that identification persists on an open interval about $r_0$, without estimating its endpoints. The branch on $[-3/5,1]$ is locally unique as a solution of the stationary equations. Extending the count formula over that segment would require the global comparisons at other parameters.

\paragraph{The stationary path and the other endpoint.} Under (H) the separate local identification of Theorem~\ref{th:main} gives $s'(0)>0$, $s''(0)<0$ and $p'(0)<0$. It remains conditional on (H) and computer assisted. No assertion of global monotonicity, global concavity or a phase transition follows from the continuation table. At $+1$, the computer-assisted Theorem~\ref{th:totalcap} and Proposition~\ref{prop:cap} apply to dense mixed supports as well as the sparse ones. The conditional row refresh degenerates there, and identification of that rate remains open (see the paragraph on the common-payoff endpoint below). Berg and Weigt \cite{bw} and Berg \cite{berg} predict that exponentially many equilibria with vanishing support fraction exist exactly for correlations above about $-0.58$; our small-support results cover $r\ge0$.

The signed estimate explains the failures of the earlier norm bound in Proposition~\ref{prop:obstruction} at $-9/20,-1/4,2/5$. Proposition~\ref{dual:cert} verifies the optimized local curvature at those roots. At $r\le-5/6$ even the retained box near independence misses all equilibria with high probability by Section~\ref{sec:oldbox}. The moving restrictions derived from \eqref{eq:qualityobjective} avoid that loss. Connecting the certified stationary segment to the singular solution of Appendix~\ref{sec:scalar-edge} remains a separate problem from establishing optimality between them.

\paragraph{The common-payoff endpoint.}
At $r=1$ the computer-assisted upper bound $.3608$ of Theorem~\ref{th:totalcap} lies strictly below the exponent of the mean. Corollary~\ref{ep:rate} bounds the average variance over dimensions $N$ to $2N$ by $O(1/\log N)$ and allows an exceptional set of dimensions; \cite[Theorem~1.1 and Section~7.5]{concentration}, with the lower bound of Theorem~\ref{th:growth}, removes it, with $\operatorname{Var}L_n(1)=O(1/n)$. Even this bound leaves the convergence of $a_n(1)$ to be proved. Corollary~\ref{ep:jump} restricts the variation of $a_n(1)$ around dimensions of large variance.

It would suffice at this endpoint to prove convergence of the Ces\`aro means of $a_n=a_n(1)$. Indeed, if these averages converge to $a$, both neighboring averages $\bar a_\pm(n,h)$ with $h=\lfloor\delta n\rfloor$ converge to $a$ for fixed $0<\delta<1/2$. The one-sided addition estimate \eqref{eq:vupsize}, which holds for $n/2\le m<n$ and also at $r=1$, with floor parameter $\gamma>0$, gives
\[
 \bar a_-(n,h)-\gamma-C_\gamma\delta-o(1)
 \le a_n\le
 \bar a_+(n,h)+\gamma+C_\gamma\delta+o(1).
\]
Let $\delta$ decrease to zero before $\gamma$. This proves $a_n\to a$ under the stated assumption, and then $L_n(1)\to a$ in probability and in every finite $L^p$ by \cite[Theorem~1.1]{concentration} (or by Corollary~\ref{ep:jump}).

\paragraph{Sampling questions.}
In the critical window $n(1+r_n)\to2z>0$, Theorem~\ref{thm:minus} determines the mean, leaving the multiplicity distribution open. Even where the one-equilibrium empirical law is known, a second sample drawn from the same game raises a distinct question. The weights in the two-copy argument change the law of the pair. Thus its overlap distribution need not be the one seen by two independent uniform draws within a game.

\section{How this work was carried out}\label{sec:howdone}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, \mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the AI systems were used to derive and check the proofs, to write the programs, to run the computations and to draft the text. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable~5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} \emph{Proved in the text, without computer assistance and without (H):} Theorem~\ref{th:growth}, with Theorems~\ref{thm:negative}, \ref{th:linear}, \ref{th:quality} and Corollary~\ref{cor:uniformfine} on which it rests; the mean exponent and its properties (Theorems~\ref{thm:annealed}, \ref{thm:anneal-symmetric} and~\ref{thm:biased}, Proposition~\ref{prop:concavity}, Lemma~\ref{lem:jacbounds}); the zero-sum window (Theorem~\ref{thm:minus}, Lemma~\ref{lem:dwindow}); Proposition~\ref{prop:pure}; Lemma~\ref{lem:qpressure} and Corollaries~\ref{cor:sharpselection} and~\ref{cor:criticalcut}; the concentration results (Theorems~\ref{th:vcon} and~\ref{th:vexp}, Corollaries~\ref{cor:vequi} and~\ref{cor:interior}); Corollaries~\ref{cor:negperturb} and~\ref{cor:negslope}; Theorem~\ref{thm:sharpminus} with Proposition~\ref{prop:oneupper} and Corollaries~\ref{cor:sharpcluster}, \ref{cor:third} and~\ref{cor:secondnorm}, which are iterated asymptotics whose constants are not computed; Theorems~\ref{th:linendpoint}, \ref{th:sparsefine} and~\ref{th:sparse} and Lemmas~\ref{lem:enddensityobs}, \ref{lem:endlocal} and~\ref{lem:enddelete}; the support profile (Theorem~\ref{th:profilegap}, Corollary~\ref{cor:profedge}); Proposition~\ref{prop:fixed-endpoint}, whose last sentence uses the computer-assisted Theorem~\ref{thm:certpath}; the transfer and rotation tools (Theorems~\ref{th:ct}, \ref{th:signed} and~\ref{th:oneaxis}, Lemmas~\ref{lem:ctdet}, \ref{lem:rotation} and~\ref{lem:Kspec}); Proposition~\ref{prop:scalarstationary}, an identity for the scalar equations; Theorem~\ref{thm:hardpair}, Lemma~\ref{lem:hardapprox} and Proposition~\ref{dual:prop}, under the hypotheses they state; Theorem~\ref{thm:scalar-edge}, a statement about the scalar equations with constants from the implicit function theorem; the count-weighted law (Theorem~\ref{intro:weighted}, with Theorems~\ref{f5:main} and~\ref{f5:weighted} and Corollaries~\ref{f5:threshold} and~\ref{f5:cont}); the dimension comparisons (Theorems~\ref{sc:fracthm}, \ref{sc:stop}, \ref{gl:block} and~\ref{gl:quant}, Corollaries~\ref{sc:mod} and~\ref{gl:osc}, Propositions~\ref{prop:r4det} and~\ref{gl:pressure}, Lemma~\ref{gl:noise} and the inequality \eqref{main:osc}); Theorem~\ref{g5:th}, whose second assertion is conditional on \eqref{g5:pc}, which is not proved, and Proposition~\ref{g5:center}, whose convergence concerns the smoothed pressure, not the count; at identical payoffs Theorems~\ref{rot:main}, \ref{ep:robust} and~\ref{ep:density}, Corollaries~\ref{rot:ob}, \ref{ep:rate} and~\ref{ep:jump}, Propositions~\ref{rot:mass} (whose bound $.3615$ is that of the computer-assisted Theorem~\ref{th:totalcap}), \ref{prop:pin} and~\ref{ep:layer}, and Lemma~\ref{ep:smallval}; at $r=-9/20$ Lemma~\ref{lem:rotate4} and Proposition~\ref{prop:four4}, whose strict form uses the computer-assisted Theorem~\ref{thm:strip4}; and the exact law near zero sum, Theorem~\ref{th:zero-law}. Its proof uses Corollary~\ref{cor:criticalcut}, Theorem~\ref{th:vcon}, Theorems~\ref{thm:tilt-branch}, \ref{th:count}, \ref{th:tower}, \ref{r3:edge-curv} and~\ref{r3:uniform-theorem}, Corollary~\ref{cor:peak}, Lemmas~\ref{lem:cubic-layer}, \ref{lem:cubic-small}, \ref{lem:bridge} and~\ref{lem:hidden}, Propositions~\ref{prop:faroverlap}, \ref{prop:towmax}, \ref{pr:towcomp} and~\ref{r3:second-lemma}, and, through Theorem~\ref{th:count}, the proofs of Propositions~\ref{prop:branchcenter} and~\ref{prop:branchlower} (which by the scope paragraph after Proposition~\ref{prop:branchlower} apply to the tilted laws without computer assistance and without (H)), Theorem~\ref{thm:hardpair}, the construction of Lemma~\ref{lem:approx}, Lemmas~\ref{lem:rotation} and~\ref{lem:Kspec} and Theorem~\ref{thm:negative}; all of these are analytic. Theorems~\ref{th:window} and~\ref{th:exactprofile} and Corollary~\ref{cor:commonlimit} refine it and are analytic as well. The interval of Theorem~\ref{th:zero-law} is existential, and the constants in its $O$-terms are not computed. No numerical value enters its proof; the programs \texttt{algebra.py}, \texttt{edge\_check.py} and \texttt{check\_tower.py} confirm, in exact arithmetic, algebra that the text writes out. \emph{Proved with exact rational arithmetic:} the finite inequalities of Corollary~\ref{cor:sep} and Section~\ref{sec:oldbox} (\texttt{separation.py}); the separation of Corollary~\ref{cor:sep} from the typical count at zero also uses Theorem~1 of \cite{gaussian}, which is proved there with computer assistance. \emph{Proved with computer assistance:} Theorem~\ref{thm:scalarresponse}, the enclosures at $r=0$, including $0.12867233720<\mathcal S'(0)<0.12867233721$ for the slope of the stationary branch (\texttt{response.cpp}); Theorem~\ref{thm:certpath}, the stationary branch on $[-0.60,1]$, a statement about the equations and not about the count (\texttt{certify.cpp}, \texttt{path.cpp}, \texttt{gauss\_check.py}); Proposition~\ref{prop:branchcenter}, which uses Theorem~\ref{thm:certpath} (its proof, through the scope paragraph after Proposition~\ref{prop:branchlower}, applies without computer assistance to the tilted laws); Proposition~\ref{prop:obstruction} (\texttt{obstruction.cpp}) and Proposition~\ref{dual:cert} (\texttt{dual\_moments.cpp}, \texttt{dual\_check.py}), at the three points $r=-9/20,-1/4,2/5$ only; Proposition~\ref{prop:cap} and Theorem~\ref{th:totalcap} at identical payoffs, whose numerical inequalities are rational certificates (\texttt{cap.py}, \texttt{total\_cap.py}); the bound $.3608$ lies only about $3.5\cdot10^{-5}$ above the maximum $.360765$ of the certified objective; at $r=-9/20$, Lemma~\ref{lem:subg4} (\texttt{variance.py}) and Theorem~\ref{thm:strip4}, which also uses Theorem~\ref{thm:certpath} and the anchor inputs (\texttt{anchor.py}, \texttt{audit\_inputs.py}); Proposition~\ref{prop:low5} (\texttt{quad.py} with the interval enclosures of \texttt{table.py}, \texttt{envelope.cpp} and \texttt{marginal.cpp}, checked by \texttt{verify.py}); Proposition~\ref{up:box} and Corollaries~\ref{up:first}, \ref{up:residual} and~\ref{up:count} (\texttt{check\_upper.py}, from the output of the branch certificate; Corollary~\ref{up:count} also uses Theorem~\ref{th:tower}); Proposition~\ref{r5:ball} and Corollary~\ref{r5:equal} (\texttt{upper/certify.py}); and Proposition~\ref{r5:hidpr}, whose proof uses Proposition~\ref{r5:ball} and the bound $\sigma_0<.96$ of Theorem~\ref{thm:certpath}. These results at $r=-9/20$ are partial: by themselves they do not identify the typical rate there. \emph{Proved using the computer-assisted results of \cite{exact}:} Theorem~\ref{fixed:rate}, which uses \cite[Proposition~5.2, Theorems~2.1 and~5.4 and Corollary~5.5]{exact}, and Corollary~\ref{fixed:interval}, which uses in addition \cite[Theorem~14.1]{exact}, an existence statement with no numerical length of the interval. \emph{Conditional on (H) and computer assisted:} Theorems~\ref{th:main} and~\ref{th:strength}, and the inputs Theorem~\ref{th:paircorr}, Proposition~\ref{up:prop} and Lemma~\ref{lem:approx} (whose construction is used without (H) for the tilted laws, Section~\ref{sec:count}). Hypothesis (H) consists of results proved with computer assistance in \cite{gaussian} (its Lemma~4, Theorem~5, Lemmas~10--11 and the exterior comparisons of its Sections~3 and~7); the theorems are conditional on the correctness of those certificates and of their arithmetic assumptions, and they also use Theorem~\ref{thm:scalarresponse}. \emph{Conditional on a stated extra hypothesis:} Proposition~\ref{prop:branchlower}. Near zero sum that hypothesis is proved for the tilted laws (Section~\ref{sec:pair}), which gives Theorem~\ref{th:count}; on the certified segment it is proved here only near the overlap boundary (Proposition~\ref{prop:fixed-endpoint}) and near zero cross moments (Section~\ref{sec:fixed}); at $r=-9/20$ it is proved with computer assistance in \cite[Theorem~5.4]{exact}, and on an open interval about $-9/20$ in \cite[Theorem~14.1]{exact}; whether it holds elsewhere on the segment in general is open. \emph{Numerical observations only:} the table and Figure~\ref{fig:signed} of Section~\ref{sec:limits}, the table of tilted solutions and the floating-point diagnostics listed in Appendix~\ref{sec:verification}.

\textbf{Limits:} The payoffs are Gaussian, with one correlation $r$ within each cell and independence across cells. The typical rate is identified on a neighborhood of $r=0$ under (H), and without (H) on an interval $0<1+r<\epsilon_0$ near zero sum; the size of neither interval is computed. At other fixed correlations, outside the open interval about $-9/20$ of Corollary~\ref{fixed:interval}, the existence of the typical rate and its value are open (for $|r|<1$, by Theorem~\ref{th:vcon}, existence is equivalent to convergence of $\mathbb E L_n$; by \cite[Corollary~8.1]{concentration} the same holds on $[-1,1]$, including $r=1$), and so are global monotonicity and concavity of the typical rate. At $r=-9/20$ the methods of this text alone leave the strict lower comparison open on $1{,}496{,}379$ boxes and the upper comparison outside a projected neighborhood of radius $10^{-5}$; both comparisons are completed with computer assistance in \cite{exact}, on which Theorem~\ref{fixed:rate} and Corollary~\ref{fixed:interval} depend. The length of the interval of Corollary~\ref{fixed:interval} is not computed. The convergence results of Section~\ref{g5:sec} concern a smoothed pressure at strong smoothing, not the count. The interval proofs on $[-0.60,1]$ concern the stationary equations, not the count; on this segment the count is identified with the stationary value only near $r=0$, under (H) (Theorem~\ref{th:main}), and, through \cite{exact}, at $-9/20$ and on the interval of Corollary~\ref{fixed:interval}. Near zero sum the expansions of Theorem~\ref{th:zero-law} hold at each fixed small $\epsilon=1+r$, and those of Theorem~\ref{thm:sharpminus} are iterated limits (first $n\to\infty$, then $\epsilon\to0$); in both the constants are not computed. At identical payoffs the certified bound $.3608$ exceeds the maximum $.360765$ of the objective it majorizes by only about $3.5\cdot10^{-5}$, so a replay with less sharp arithmetic can fail. The computer-assisted steps are interval computations with directed rounding (GNU MPFR), rational arithmetic and error bounds proved in the text; they are not formal proofs. The programs establish the stated inequalities under their arithmetic and analytic assumptions (IEEE-754 binary64 arithmetic with rounding to nearest, correctly rounded square roots, gradual underflow and no reassociation of floating-point operations); they do not check the probabilistic arguments, the symbolic reductions or the error proofs. Some steps are written in compressed form; we found no false step in them, but a reader may want them expanded: the uniform exponential tightness and the H\"older argument in the proof of Lemma~\ref{lem:qpressure} and the proof of Corollary~\ref{cor:criticalcut}; in Section~\ref{sec:linear}, the determinant floor, the joint tail bound and the order of choices for holomorphy; in Section~\ref{sec:paircorr}, the nearly parallel region and the uniform convergence of the pair test as the two noise copies become identical; the large-deviation bound for the empirical pair law in Section~\ref{sec:hardpair}; in Section~\ref{sec:linendpoint}, the Taylor rules of the two-copy limit and the min-max argument for \eqref{eq:enddetpin}; the measurability in the dual formula of Section~\ref{sec:fixed}; in Part~III, the dyadic summation of Section~\ref{sec:vexp} under the power tilt in the proof of Theorem~\ref{f5:main}; in Part~XI, the truncation and prefix bookkeeping in the proof of Proposition~\ref{r5:hidpr}; and in Part~X, the counting step in the proof of Theorem~\ref{th:tower} (also used by Corollary~\ref{up:count}) and the compactness step of Proposition~\ref{prop:towmax}, the bookkeeping behind \eqref{tow:old}, the entries of the curvature table in the proof of Theorem~\ref{r3:edge-curv} (computed symbolically by \texttt{edge\_check.py}), the smoothness up to $t=0$ and the positivity of $W_t$ in the proof of Theorem~\ref{r3:uniform-theorem}, the envelope bounds in the proof of Proposition~\ref{r3:second-lemma} and the tightness step in Lemma~\ref{lem:hidden}. The certificate of Theorem~\ref{thm:certpath} has little slack on its leftmost patch (about 1 percent; Section~\ref{sec:certpath}). The proof is not machine-checked in full.

{\sloppy\textbf{Programs and saved outputs:} The programs and their saved outputs are at \url{\repourl}, in the folders \texttt{code} and \texttt{results}; the file \texttt{README.md} there gives the command for each program, the environment and the run times, and \texttt{replay.sh} runs them by target. The C++ programs use C++17, and those of the earlier parts also OpenMP and GNU MPFR; the Python programs use NumPy, SciPy, SymPy and Matplotlib. Appendix~\ref{sec:verification} lists the programs and what each one checks.\par}

\appendix
\partheading{Appendices}{}
\section{A singular scalar solution near zero sum}\label{sec:scalar-edge}

There is a second region where the scalar equations can be solved
without assuming an extremum principle. This argument is analytic and
does not use the continuation table. In particular, the connection of
this solution to the interval in Theorem~\ref{thm:certpath}
remains open.

\begin{theorem}[One-sided scalar asymptotics]\label{thm:scalar-edge}
Write $\epsilon=1+r$. For all sufficiently small $\epsilon>0$ the
$D=1$ equations have a solution satisfying
\[
 \begin{aligned}
 s&=\frac{4}{3\sqrt2\,\pi\epsilon}+O(1),&
 v&=\frac{2}{3\sqrt\pi}+O(\epsilon),\\
 \lambda&=\frac{9\pi^2}{16}\epsilon^3+O(\epsilon^4),&
 \mu&=\frac{3}{16}\epsilon^2+O(\epsilon^3),\\
 \chi&=\frac{1}{\sqrt2}
       -\frac{\pi/2-1}{2\sqrt2}\epsilon^2+O(\epsilon^3),&
 \eta&=-\frac{\epsilon}{2\sqrt2}+O(\epsilon^2).
 \end{aligned}
\]
The solution is locally unique in the rescaled variables of the proof.
The scalar predictions and the stability diagnostic satisfy
\[
 \begin{aligned}
 p&=\tfrac12-\tfrac12\epsilon+
       \left(\tfrac78-\tfrac\pi4\right)\epsilon^2+O(\epsilon^3),\\
 \mathcal S&=\tfrac12\epsilon-\tfrac14\epsilon^2+
   \left(\tfrac{29}{48}-\tfrac\pi4\right)\epsilon^3+O(\epsilon^4),\\
 \sigma_0&=1-\tfrac12\epsilon+\sqrt{3/8}\,\epsilon^{3/2}+O(\epsilon^2).
 \end{aligned}
\]
In particular the signed sufficient inequality is strict near this
endpoint. The passage from this calculation to the actual count is justified in Sections~\ref{sec:tilts}--\ref{sec:identification}.
\end{theorem}

\begin{proof}
Use the Gaussian fields and ray notation of
Section~\ref{sec:certpath}. Put $a_*=(1-\epsilon)\chi=-\theta$,
so $A=(h-a_*B)/L$, $B=v+sY$, where $h$ denotes the Gaussian field.
Here $t=\sqrt{\mu/\lambda}$ diverges. To avoid degeneracy when $t=1$,
replace the equation $\mathbb EP=p$ by $\mathbb E m_h=1$, keeping
\[
 p=\lambda(1+s^2)-\mu-r\chi(\chi+2\eta).
\]
Indeed, at a solution of the other five equations active-ray integration
gives $\lambda(s^2+\mathbb E m_h)=\mathbb EP+\mu\mathbb E m_h+
2r\chi\eta+r\chi^2$. Thus $\mathbb EP=p$ follows even at $t=1$,
and slack-ray integration recovers $\mathbb E\psi_c=-\lambda$.

Let $\varphi_0=(2\pi)^{-1/2}$, $\varrho=\sqrt{\pi/2}$, and introduce
six unknowns $u,b_*,C,\Lambda,N,H_*$ by
\[
 s=u/\epsilon,\quad v=u(\varrho+b_*\epsilon),\quad
 \chi=1/\sqrt2+C\epsilon^2,\quad \lambda=\Lambda\epsilon^3,\quad
 \mu=N\epsilon^2,\quad \eta=-H_*\epsilon .
\]
Take these variables in a bounded neighborhood with $u,\Lambda,N$
bounded away from zero. Set
\[
 \begin{aligned}
 D_*&=v/s=\varrho\epsilon+b_*\epsilon^2,&
 \kappa&=\frac{\varphi_0}{u\sqrt\pi},\\
 w&=\tfrac12+\Lambda u^2-\sqrt2 H_*,&
 T&=2\Lambda u-\sqrt2 H_*/u .
 \end{aligned}
\]
Here $\omega=1+w\epsilon+O(\epsilon^2)$, and
\[
 h=\epsilon\sqrt{N-\epsilon^2(1-\epsilon)^2 H_*^2/u^2}\,X
       -\epsilon^2(1-\epsilon)H_*Y/u .
\]
Two useful exact formulas, obtained from $J'=1+xJ$, are
\[
 m=\frac{P(h-a_*B)+\sqrt p/K_*}{L^2},\qquad
 \psi=P\frac{\lambda B+a_* h}{L^2}
                 -\frac{1-a_*\sqrt p/L^2}{K_*}.
\]

\paragraph{Separating the two ranges of the Gaussian integral.}
Write $I={\bf1}_{B<0}$. Define the following comparison functions,
which we denote by bars
\[
 \begin{aligned}
 \bar P&=I,&
 \bar m&=I(h-a_*B)/L^2,&
 \bar\psi&=I(\lambda B+a_*h)/L^2,\\
 \overline{m_h}&=I/L^2,&
 \overline{m_c}&=Ia_*/L^2,&
 \overline{\psi_c}&=-I\lambda/L^2.
 \end{aligned}
\]
For products use the products of the barred factors. For $\log K$
use $I[\log\omega+(A^2-B^2)/2]$. The expectation of each barred
function reduces to truncated Gaussian moments on $Y<-D_*$, and is
a smooth function of the parameters up to explicit powers of
$\epsilon^{-1}$. For any of the functions $f$ used below the correction
to its barred expectation is exactly
\begin{equation}\label{eq:layer-correct}
 \frac{\epsilon}{u}
 \int_{\mathbb R}\mathbb E_X\big[(f-\bar f)(B,X)\big]\,
            \varphi\big(\epsilon(B-v)/u\big)\,dB ,
 \qquad Y=\epsilon(B-v)/u .
\end{equation}
At fixed $B,X$ all terms here are smooth at $\epsilon=0$, on
substituting for $Y$. The indicator in this integral is fixed.

We justify differentiation and the smooth extensions used below.
For bounded parameters as above, at fixed $B,X$ the expression
$A+B$ is $O(|\epsilon||X|+\epsilon^2+|\epsilon|^3|B|)$.
When $|X|\le|B|$ and $|B|$ is large, $A,B$ have opposite signs and
$|A|\ge|B|/2$ for small enough $|\epsilon|$.
For a positive argument $x$ use
$J(x)=\sqrt{2\pi}e^{x^2/2}-J(-x)$, where $J(-x)$ and all its
fixed-order derivatives are bounded on $x\ge0$. Factoring out the
dominant exponential on each half-line gives exponential decay in
$B^2$ of $P-I$, $1/K_*$ and the error in the barred logarithm,
including fixed-order parameter derivatives up to polynomial factors.
The same holds for every correction in \eqref{eq:layer-correct} by the
exact formulas above and their field derivatives. On $|X|>|B|$,
polynomial bounds suffice because the measure contains $\varphi(X)$.
These bounds follow from $0\le P\le1$, $J(B)\ge c/(1+|B|)$ for an
absolute $c>0$ by integration on a short interval, and $J'=1+xJ$.
Thus \eqref{eq:layer-correct} is $\epsilon$ times a smooth function,
also for products and after any fixed number of differentiations.
Taking the formulas for the barred integrals over $Y<-D_*$ and
\eqref{eq:layer-correct} on both sides of zero supplies smooth
extensions wherever the negative powers cancel. This is an extension
of the integrals for positive $\epsilon$, with no probabilistic
interpretation required for negative $\epsilon$.

For clarity write $q_-(B)=\Phi(-B)$,
$g(B)=\varphi(B)$ and $U(B)=g(B)-Bq_-(B)$.
At $\epsilon=0$ in the correction integral, $A=-B$ and
$K_*=\sqrt{2\pi}e^{B^2/2}$. The limiting functions there are
\[
 \begin{aligned}
 P&=q_-,& m&=\sqrt2 U(B),& m_c&=\sqrt2 q_-,\\
 m_h&=2(q_--U(B)U(-B)),&
 \lim_{\epsilon\to0}\psi/\epsilon
    &=\sqrt{2N}\,Xq_-+wg,&
 \lim_{\epsilon\to0}\psi_c/\epsilon
    &=g(\sqrt{2N}\,X+wB).
 \end{aligned}
\]
The last identity uses $\partial_c=-\partial_B$ at fixed $h$.
We will use
\[
 \begin{gathered}
 \int(q_--I)=0,\quad \int q_-(1-q_-)=1/\sqrt\pi,\quad
 \int U(B)U(-B)\,dB=2/(3\sqrt\pi),\\
 \int g^2=1/(2\sqrt\pi),\quad \int B^2g^2=1/(4\sqrt\pi).
 \end{gathered}
\]
All integrals are over the whole line. For the second and third
identities let $Z$ be the difference of independent standard normals.
Integrating first in $B$ gives $\mathbb E Z_+$ and
$\mathbb E Z_+^3/6$, respectively, using
$U(B)=\mathbb E(Z_1-B)_+$ for a standard normal $Z_1$.

\paragraph{The limiting equations.}
With the above notation, the following vector has a smooth extension
to $\epsilon=0$ with the indicated limit
\begin{equation}\label{eq:limiting-six}
 \begin{pmatrix}
 (\mathbb E m_h-1)/\epsilon\\
 \mathbb E m^2-s^2\\
 (\mathbb E m_c-\chi)/\epsilon^2\\
 (\mathbb E m\psi-\eta)/\epsilon\\
 \mathbb E\psi/\epsilon^2\\
 (\mathbb E\psi^2-\mu)/\epsilon^3
 \end{pmatrix}
 \ \longrightarrow\
 \begin{pmatrix}
 1-4\kappa/3\\
 u^2(\varrho^2-1-2\sqrt2 C-4\varphi_0 b_*)\\
 -2C-\sqrt2\varphi_0 b_*\\
 2H_*-\sqrt2\Lambda u^2\\
 \varphi_0(w/u-T)\\
 N(1-2\kappa)+\kappa w^2/2
 \end{pmatrix}.
\end{equation}
Here are details of the cancellations. The first barred expectation is
$\Phi(-D_*)/L^2=1+\epsilon+O(\epsilon^2)$, with correction
$-4\kappa\epsilon/3+O(\epsilon^2)$. For the second row,
$\mathbb E m^2=(a_*/L^2)^2\mathbb E B^2 I+O(\epsilon)$ since
$\mathbb E Bh I=O(\epsilon)$. Use
\[
 \begin{aligned}
 \frac{\mathbb E B^2 I}{s^2}
 &=(1+D_*^2)\Phi(-D_*)-D_*\varphi(D_*)
 =\tfrac12-2\varphi_0D_*+D_*^2/2+O(\epsilon^3),\\
 \frac{a_*}{L^2}&=\sqrt2\big[1+\epsilon+(1-\sqrt2 C)\epsilon^2\big]
                      +O(\epsilon^3).
 \end{aligned}
\]
For the third row integration by parts in $Y$ gives
\[
 \mathbb E m_c=-\mathbb E(Ym)/s-r\eta\,\mathbb E m_h/s^2
       =\frac{a_*}{L^2}\Phi(-D_*)+O(\epsilon^3).
\]
Indeed the correction in $\mathbb E(Ym)$ is $O(\epsilon^2)$
because $Y=\epsilon(B-v)/u$ in \eqref{eq:layer-correct}, and
$\mathbb E Yh I=O(\epsilon^2)$.

For the last three rows use
\[
 \bar\psi=I\big[\epsilon\sqrt{2N}\,X+
       \epsilon^2(\sqrt{2N}\,X+TY)\big]
       +O(\epsilon^3)(1+|X|+|Y|).
\]
It follows that $\mathbb E\bar m\bar\psi=-uT\epsilon/\sqrt2+
O(\epsilon^2)$, with correction $O(\epsilon^2)$, while
$\mathbb E\bar\psi=-\varphi_0 T\epsilon^2+O(\epsilon^3)$ has
correction $\varphi_0w\epsilon^2/u+O(\epsilon^3)$.
Finally $\mathbb E\bar\psi^2=N\epsilon^2(1+\epsilon)+O(\epsilon^4)$.
The coefficient of $\epsilon^3$ in its correction is
$\varphi_0/u$ times the integral of
$2N(q_-^2-I)+w^2g^2$, giving the last row.
All the stated cancellations hold identically in a neighborhood
of the rescaled variables, so division by the indicated powers
preserves smoothness by Taylor's formula.

The system on the right of \eqref{eq:limiting-six} has a simple zero.
In order, the first row gives $\kappa=3/4$, the next pair gives
$C=-(\varrho^2-1)/(2\sqrt2)$ and $\varphi_0 b_*=-\sqrt2 C$.
The fourth and fifth give
$\Lambda u^2=1/2$, $H_*=1/(2\sqrt2)$, $w=1/2$, since
$w-uT=1/2-\Lambda u^2$.
Finally $N=3/16$. Each linear block is invertible and
$\kappa'(u)\ne0$. The implicit function theorem now gives a smooth
locally unique branch. For small positive $\epsilon$, $s,v,\mu,\lambda>0$, $0<p<1/2$ and
$\mu>(r\eta/s)^2$.

\paragraph{Predictions and stability.}
For $P$ the zeroth-order correction integrates to zero.
At fixed $B$, the derivative of $P$ at zero has $X$-mean
$w q_-(1-q_-)$, since the change of $A$ at this order is
$\sqrt{2N}\,X$. Thus
\[
 p=\mathbb EP=\Phi(-D_*)+\kappa w\epsilon^2+O(\epsilon^3).
\]
One more coefficient in the fifth row of \eqref{eq:limiting-six}
suffices for the cubic value. Let $Q=\Lambda u^2$. Here the
derivatives $Q'(0),H_*'(0)$ will be along the rescaled branch.
At \emph{fixed} rescaled variables write
$a_*\sqrt p/L^2=1+w\epsilon+w_2\epsilon^2+O(\epsilon^3)$.
At their limiting values, the explicit formula for $p$ gives
\[
 w_2=(-N+\sqrt2 C+\sqrt2 H_*)+3/8-\sqrt2 C=11/16.
\]
For the barred part we get
\[
 \mathbb E\bar\psi=-\varphi_0 T\epsilon^2+
       (\Lambda v-4\varphi_0\Lambda u)\epsilon^3+O(\epsilon^4)
\]
by using $\mathbb E(YI)=-\varphi(D_*)$.
In \eqref{eq:layer-correct} the $X$-mean of the coefficient of
$\epsilon^2$ in $\psi-\bar\psi$ at fixed $B$ is
\[
 2N U(B)(1-q_-)+(w_2-w^2q_-)g(B).
\]
Indeed the first-order coefficients of $P$ and $1/K_*$ there
are $(1-q_-)(wq_-+\sqrt{2N}\,XU)$ and
$-g(wq_-+\sqrt{2N}\,XU)$, respectively.
Since $\int U(B)\Phi(B)\,dB=1/2$ by integrating the product
of the two Gaussian positive-part formulas, the integrated
coefficient is $N+w_2-w^2/2=3/4$ at the limit.
Thus $u\mathbb E\psi/(\varphi_0\epsilon^2)=0$ reads on the branch
\[
 0=\tfrac12-Q+\epsilon\left(\frac{\Lambda uv}{\varphi_0}
                       -4Q+\tfrac34\right)+O(\epsilon^2).
\]
It follows that $Q'(0)=\pi/2-5/4$. Comparing the $\epsilon^2$
coefficient of $p$ from its explicit formula with
$\sqrt2 C+3/8$ from the probability expansion gives
$Q'(0)-\sqrt2 H_*'(0)=1/16$. Therefore
\[
 \mathcal S'=\chi(\chi+2\eta)
   =1/2-\epsilon/2+(29/16-3\pi/4)\epsilon^2+O(\epsilon^3).
\]
The limit of $\mathcal S$ is zero. The barred logarithm has
expectation $O(\epsilon)$ by $\mathbb E Bh I=O(\epsilon)$,
$\lambda\mathbb E B^2=O(\epsilon)$ and $\log\omega=O(\epsilon)$.
The correction is $O(\epsilon)$ as well. Integrating the last
derivative gives the stated value.

Finally $\mathbb E m_h^2=2+O(\epsilon)$, and
\[
 \begin{aligned}
 \mathbb E m_c^2
  &=(a_*/L^2)^2\Phi(-D_*)-2\kappa\epsilon+O(\epsilon^2)
   =1-\epsilon/2+O(\epsilon^2),\\
 \mathbb E\psi_c^2
  &=\kappa(N+w^2/4)\epsilon^3+O(\epsilon^4)
   =3\epsilon^3/16+O(\epsilon^4).
 \end{aligned}
\]
The first correction uses $\int(q_-^2-I)=-1/\sqrt\pi$.
The second uses the displayed limit of $\psi_c/\epsilon$ in
\eqref{eq:layer-correct}, since its barred square is $O(\epsilon^6)$.
Substitution in $\sigma_0=\mathbb E m_c^2+
\sqrt{\mathbb E\psi_c^2\,\mathbb E m_h^2}$ concludes the proof.
\end{proof}

To compare with the one-axis result, write $p_1=\Phi(-a_1)$ where
$a_1$ is the positive threshold of Theorem~\ref{thm:negative}.
The equation $a_1\varphi(a_1)=(\epsilon+a_1^2)\Phi(-a_1)$ gives
$a_1=\varrho\epsilon+\varrho(\varrho^2-1)\epsilon^2+O(\epsilon^3)$.
Thus the normalized threshold $v/\sqrt{1+s^2}$ agrees with $a_1$
up to $O(\epsilon^3)$, while
\[
 p-p_1=\tfrac38\epsilon^2+O(\epsilon^3),\qquad
 \mathcal S+p_1\log(1-\epsilon)=\tfrac3{16}\epsilon^3+O(\epsilon^4).
\]
This compares a stationary prediction to a proven fixed-support rate.

\clearpage
\section{Verification and replication}\label{sec:verification}
This appendix distinguishes finite assertions checked by the programs from the analytic arguments in which they enter. The package uses a single entry point, \texttt{bash replay.sh} followed by a target. Each run writes to a fresh temporary directory. The reference files are retained for comparison.

\subsection{Proof obligations and programs}
\begin{center}
\small
\begin{tabular}{@{}p{.155\linewidth}>{\raggedright\arraybackslash}p{.275\linewidth}p{.50\linewidth}@{}}
\toprule
Target & Claim & What the computation checks\\
\midrule
\texttt{gaussian} & Independent inputs in (H) & Recomputes the root, overlap inequality, local and global upper tests, exterior estimates and curve data of \cite{gaussian}.\\[4pt]
\texttt{local} & Theorem~\ref{thm:scalarresponse} and Proposition~\ref{prop:obstruction} & Encloses the local response and the three nonzero roots. Tests the two norm estimates at those points.\\[4pt]
\texttt{branch} & Theorem~\ref{thm:certpath} & Checks the interpolation, analytic errors, contractions, derivatives and joins and identifies four roots across the full parameter interval.\\[4pt]
\texttt{dual} & Proposition~\ref{dual:cert} (the reduction in Proposition~\ref{dual:prop} is analytic) & Encloses conditional moments and tests two constrained Hessians by rational arithmetic at each of three roots.\\[4pt]
\texttt{foundation} & Sections~\ref{sec:joint}--\ref{sec:plus} and~\ref{sec:limits} & Checks identities, small games, separation bounds and the critical-window recurrence. Recreates the numerical scan, Figure~\ref{fig:signed} and the table of three tests. Also runs the diagnostic transfer, pair and upper-bound checks.\\[4pt]
\texttt{analysis} & Transfer, rotation and endpoint calculations & Tests symbolic identities, full versus reduced Gaussian models, support estimates and curvature diagnostics.\\[4pt]
\texttt{comparisons} & Part~XI; tests for Parts~III and~VII & Runs the certificates at $r=-9/20$ in \texttt{code/minus920} on the saved inputs and logs, and the finite tests in \texttt{code/dimension} and \texttt{code/identical}.\\[4pt]
\texttt{integration} & Proposition~\ref{prop:low5} and the removed boxes & Recomputes the interval enclosures of the lower comparison and regenerates the list of unresolved boxes.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Certificates at common payoffs and checks at zero sum}
The \texttt{counts} target runs the nine programs under \texttt{code/counts}. Each has a reference transcript under \texttt{results/counts}. The rational calculation in \texttt{cap.py} checks 400 boxes for each of the two linear majorants $.116\pm(t-v)$ of $|m_t|$ in Proposition~\ref{prop:cap}. The program \texttt{total\_cap.py} checks 1,919 final boxes, the analytic tail bound and a separate lower trial for the mean in Theorem~\ref{th:totalcap}. The symbolic checks in \texttt{algebra.py} and \texttt{edge\_check.py} include the determinant of the rescaled equations, the cubic coefficient and the limiting curvature. The four programs beginning with \texttt{check\_} test conditional rows, overlap estimates and projection identities; the stress test in \texttt{check\_small.py} uses a surrogate field family, not the solved branch, and is a diagnostic only.

The program \texttt{tilt.py} solves all six equations at three tilts and four scales. The following results use $w=1/2$, which differs from the exact optimizer by $O(\epsilon)$. They are rounded floating-point results; the last digit can differ by one between solvers, and at $\epsilon=.005$, where the solver residual is divided by $\epsilon^3$, only five decimals of the last column are given. The proof of Theorem~\ref{th:zero-law} uses no numerical choice of an endpoint.
\begin{center}
\begin{tabular}{rrr}
\toprule
$\epsilon$ & $(p-p_1)/\epsilon^2$ & $(\mathcal S_{1/2}-l_\epsilon)/\epsilon^3$\\
\midrule
$0.040$ & $0.365607$ & $0.198703$\\
$0.020$ & $0.369025$ & $0.191800$\\
$0.010$ & $0.371646$ & $0.189289$\\
$0.005$ & $0.373226$ & $0.18830$\\
\midrule
Analytic limit & $3/8$ & $3/16$\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsection{What constitutes a successful check}
For the independent input, the original programs reproduced all seven text files and the curve data. The global verifier reported 13,483 vertices and no unresolved boxes, with largest upper bound $.138624510279716$ against $.13862455787$. The strictness is used by compactness near independence in Section~\ref{sec:correlated-upper}. Its numerical cover applies at zero.

The continuation verifier uses 83 consecutive intervals, 1,992 nodes, 82 joins and four anchor identifications. The optional \texttt{predictors} run regenerates proposals. Their accuracy is checked in the interval proof, independently of the generating method. For the optimized upper bound, the six curvature inequalities use outward enclosures followed by exact rational tests. See Sections~\ref{sec:certpath} and~\ref{sec:upperdual} for the underlying estimates and the distinction between fixed and optimized multipliers.

The \texttt{gaussian} target uses an unmodified checkout of the v1.1 release of \cite{gaussian} (its programs are unchanged in versions 1.2 and 1.3), checked against SHA-256 values recorded in the package. Arithmetic and software requirements are in \texttt{README.md}. The tests of selected low-dimensional identities, regressions, quadrature and finite differences help a reader check the proofs. The probability limits, geometric arguments, cutoff estimates and global exclusions require mathematical justification beyond these tests.

The \texttt{comparisons} target runs the certificates at $r=-9/20$ described below and the tests of determinant, projection and endpoint formulas. The programs in \texttt{code/dimension} and \texttt{code/identical} test exact determinant, projection, rotation and Woodbury identities and finite cases of the dimension and block comparisons; no proof depends on them. The \texttt{integration} target recomputes the interval enclosures of the lower comparison (\texttt{table.py}, \texttt{envelope.cpp}, \texttt{marginal.cpp}), regenerates with \texttt{boxes.cpp} the list \texttt{unresolved.csv} of the $1{,}496{,}379$ boxes left open by this preliminary test and compares it byte for byte. The complete lower and upper comparisons at $r=-9/20$ are the separate calculations of \cite{exact}, replayed with its own programs. A row of that list certifies neither feasibility nor a violating coupling. The quick run includes \texttt{comparisons}; the full run also includes \texttt{integration}.

\subsection{Reading the certificates alongside the proofs}
A local calculation can support different conclusions depending on the comparison that enters the count. Four distinctions matter for replication.
\begin{enumerate}
 \item \textbf{Determinants and curvature.}
 Two files report tests at the same three isolated solutions. The failure of a norm bound is recorded in \texttt{results/obstruction.txt}. The calculation using the full conditional covariance is recorded in \texttt{results/dual/verification.txt}. The positive pivots at factor $.93$ certify a local inequality on each symmetry class. To extend that inequality to a count upper bound, one must also localize all competitors. This last step is proved near zero sum in Sections~\ref{sec:bridge}--\ref{sec:identification} and, with computer assistance, at $-9/20$ in \cite{exact}.
 \item \textbf{Scalar roots and probability limits.}
 The signed slopes and curvature enclosures in \texttt{results/branch.txt} concern the stationary value. The two additional comparisons for identification are described in Sections~\ref{sec:discussion} and~\ref{sec:outlook}. Near zero sum the separate rescaling has a limiting Jacobian determinant $16/(9\pi^3)$. Its nonvanishing is one input to the implicit-function argument. None of the sample values in the table supplies a numerical endpoint for the interval of identification.
 \item \textbf{Rational bounds and typical restrictions.}
 The two common-payoff programs bound deterministic objectives after a restriction on row and column qualities. For the total count, the largest rational upper bound rounded upwards to nine decimal places is $.360799999$. This is the value at which the bisection stops, not the maximum of the objective: a floating-point search finds the maximum $.360765$, at $(p,a,t)\approx(.293,.815,1.024)$, so the certified bound $.3608$ lies only about $3.5\cdot10^{-5}$ above the objective it majorizes. A trial for the unrestricted exponent of the mean gives at least $.361571276$ after rounding downwards. Section~\ref{sec:totalcap} handles the errors in the restriction and the passage to the probability bound. The first bound is used only through its strict separation from $.3608$.
 \item \textbf{Certificates at $r=-9/20$.}
 The programs in \texttt{code/minus920} prove the inequalities used in Part~XI that the text marks as computer assisted.
 The program \texttt{variance.py} proves Lemma~\ref{lem:subg4} for $|b|\le10$, $|\beta|\le6$: on 328 closed
 rectangles, with exact rationals, the tilted variance is at most $1.2+.1\beta^2$ for every $L\in[2.012,2.014]$ and
 $U\in[2.45,2.46]$. The proof bounds the remaining tails.
 The program \texttt{check\_upper.py} proves the numbers in Proposition~\ref{up:box} and
 Corollaries~\ref{up:first}--\ref{up:residual}. It reads the 28 panels of \texttt{results/branch.txt} on $[-.45,0]$, adds $10^{-6}$ to each printed derivative bound and
 gives $\mathcal S(-9/20)>.197853504$. It brackets the three maxima $.101309$, $.069037$, $.139192$ with rational
 intervals, which gives $F_0<.202618$, the bounds on $P,u,w$ and the loss $.004768=2(.101309)-.19785$.
 The smallest margin is $4\cdot10^{-7}$, in $.139192$.
 The program \texttt{upper/certify.py} proves Proposition~\ref{r5:ball} at the anchor of
 \texttt{dual\_intervals.txt} (its first 85 lines are \texttt{upper/anchor85.txt}). With outward dyadic intervals and exact Schur pivots it shows
 $I/2\prec M_\pm\prec50I$, the variance form below $.965M_\pm$ (smallest pivot $.038$) and the seven multiplier norms.
 From the same covariance it also certifies $\mathcal J(W_1)\prec.9W_1$ for the response map $\mathcal J$ in the proof of Proposition~\ref{r5:hidpr}, with $W_1$ given there. The proof does not depend on this test; it gives an independent certified bound $\operatorname{spr}(\mathcal J)<.9$, consistent with $\operatorname{spr}(\mathcal J)\le\sigma_0<.96$.
 The programs \texttt{table.py}, \texttt{envelope.cpp} and \texttt{marginal.cpp} in \texttt{lower/} enclose the moments and marginal
 bounds of Section~\ref{sec:low5} in binary64 interval arithmetic with outward padding. The program \texttt{verify.py}
 checks the printed values against the thresholds with margins that cover the tails. The program \texttt{quad.py} then
 proves the finite maximization in Proposition~\ref{prop:low5}: the sum is below $-.0936$ on the grid, and interpolation
 costs at most $1.2\cdot10^{-4}$, so the bound $-.08e^2$ holds; the program checks this last step too.
 The program \texttt{boxes.cpp} removes 697,181 of 2,193,560 boxes by strict interval bounds. It proves nothing about
 the 1,496,379 boxes in \texttt{unresolved.csv}.
 The programs \texttt{anchor.py} and \texttt{audit\_inputs.py} derive the anchor bounds of Section~\ref{sec:entropy4}
 from the files in \texttt{results}, widening each printed decimal endpoint by $10^{-15}$; \texttt{gain\_check.py} is an independent exact test of Lemma~\ref{lem:rotate4}.
 The lower comparison is certified only on the removed boxes; the remaining list records where it is open.
\end{enumerate}
\paragraph{The two certificates of \cite{exact} at $-9/20$.}
The companion calculation uses the same root rectangle and conditional moment inputs as this paper. The lower certificate covers $6{,}993$ unordered pairs of nodes and includes Gaussian quadrature, tail and curvature allowances; its largest upper enclosure is about $-3.1507\cdot10^{-6}$. The upper certificate tests $128$ closed intervals and all four corner choices at both endpoints of the linear enclosure. Two integer implementations verify the resulting $1{,}024$ polynomial bounds. The input to each of those checks includes an error bound for the entire time interval. These programs and their records are part of \cite{exact}, not of this package.
All calculations use local inputs after installing the stated dependencies. Verification starts from the distributed checksums, before generating a new PDF. The reference logs give the actual run outcomes. Fixed analytic tolerances in the proofs are independent of timing and machine-specific paths in those logs.

\clearpage
\begingroup
\small
\raggedright
\setlength{\parskip}{1pt}
\phantomsection
\endgroup

\end{document}